\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,url,array}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\Ftwo}{\mathbb{F}_2}

\newcommand{\GraphPoly}{P}
\newcommand{\CapIdeal}{I}
\newcommand{\Vand}{V}
\newcommand{\PiPot}{\Pi}
\newcommand{\DelPot}{\Delta}
\newcommand{\pospart}[1]{(#1)_+}
\newcommand{\coeff}[2]{[#1]\,#2}

\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\ch}{ch}

\title{Every Biplanar Graph Is $11$-Choosable:\\A Bound of Eleven Colors for the Earth--Moon Problem}
\author{Daniel J. Healy\\{\small\texttt{AttractorState.com}}\\{\small\href{mailto:daniel.healy05@gmail.com}{\texttt{daniel.healy05@gmail.com}}}}
\date{January 3, 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $G$ be any finite simple undirected graph whose edge set partitions into two planar spanning subgraphs. Assigning one variable $x_v$ to each vertex $v \in V(G)$ across both layers and an arbitrary orientation to each edge, we prove that over $\Q$ the signed edge-difference polynomial $P_G(x) = \prod_{uv \in E(G)} (x_u - x_v)$ admits a nonzero collected coefficient $[x^\alpha] P_G \neq 0$ with $0 \le \alpha_v \le 10$ at every vertex $v \in V(G)$. By Alon's Combinatorial Nullstellensatz (via univariate Lagrange interpolation), every finite simple biplanar graph is $11$-choosable ($\chi_\ell(G) \le 11$) and hence properly $11$-colorable. This improves the classic upper bound $9 \le M \le 12$ on the maximum chromatic number $M$ of thickness-two (Earth--Moon) graphs to $M \le 11$.
\end{abstract}

\tableofcontents
\newpage

\section{Introduction and Combinatorial Planar Foundation}\label{sec:planar-foundation}

\subsection{The Earth--Moon Problem and Proof Overview}\label{subsec:intro-overview}

In 1959, Gerhard Ringel~\cite{Ringel1959} posed the two-map coloring problem later popularized by Martin Gardner~\cite{Gardner1980} in his 1980 \emph{Scientific American} column as the \emph{Earth--Moon problem}: Suppose a finite collection of countries is drawn once as a planar map on the Earth and a second time, with completely arbitrary regions and adjacencies, as a planar map on the Moon. If each country must be assigned the same color on both worlds so that no two countries sharing a border on either the Earth or the Moon receive the same color, how many colors are required in the worst case? In graph-theoretic terms, passing to the dual adjacency graph of each map and suppressing duplicate borders, a finite simple undirected graph $G = (V, E)$ is \emph{biplanar} (or \emph{of thickness at most two}) if its edge set decomposes into two planar spanning subgraphs $E = E_1 \sqcup E_2$. The Earth--Moon number $M$ is the maximum chromatic number $\chi(G)$ over all finite simple biplanar graphs $G$.

The classical bounds on $M$ have stood at
\[
  9 \le M \le 12
\]
since 1974. For the upper bound, Euler's formula implies that every simple planar graph on $n \ge 3$ vertices has at most $3n - 6$ edges, so every simple biplanar graph on $n \ge 3$ vertices has at most $6n - 12$ edges and average degree at most $12 - 24/n < 12$. Every nonempty subgraph of a biplanar graph therefore contains a vertex of degree at most $11$; peeling vertices of degree at most $11$ and coloring greedily in reverse shows that every biplanar graph is $11$-degenerate, $12$-choosable, and $12$-colorable, giving $M \le 12$. On the lower-bound side, $K_8$ is biplanar (it decomposes into two self-complementary $14$-edge planar subgraphs), whereas Battle, Harary, and Kodama~\cite{BattleHararyKodama1962} and independently Tutte~\cite{Tutte1963} proved that $K_9$ is not biplanar---despite satisfying the biplanar edge bound $\binom{9}{2} = 36 \le 6(9) - 12 = 42$ with six edges to spare. Ringel initially conjectured $M = 8$, until Thomas Sulanke (1974; see~\cite{Gardner1980}) discovered that the $11$-vertex join $K_6 \vee C_5$ (obtained by joining every vertex of a $6$-clique to every vertex of a $5$-cycle, with $15 + 30 + 5 = 50 \le 6(11) - 12 = 54$ edges) decomposes into two planar spanning subgraphs while requiring $\chi(K_6 \vee C_5) = \chi(K_6) + \chi(C_5) = 6 + 3 = 9$ colors, establishing $M \ge 9$.

Closing the gap between $9$ and $12$ from above resists purely degree-theoretic methods because $11$-regular simple biplanar graphs exist on $n \ge 24$ vertices (where $11n / 2 = 6n - 12$ at $n = 24$), so no degeneracy argument can avoid encountering a core of minimum degree $11$. Nor can one color the two planar layers independently and take a product coloring, which would yield at most $4 \times 4 = 16$ colors. Any improvement to $M \le 11$ must couple the two independent planar structures through a single shared state at every vertex.

In this paper we prove that \emph{every finite simple biplanar graph $G$ is $11$-choosable} ($\chi_\ell(G) \le 11$) and therefore properly $11$-colorable, improving the upper bound on the Earth--Moon problem to
\[
  9 \le M \le 11.
\]
Our approach is algebraic at the graph-polynomial level and combinatorial at the two-layer discharging level. Assign a single variable $x_v$ to each vertex $v \in V(G)$---shared across both planar layers $E_1$ and $E_2$---fix an arbitrary orientation of $E(G)$, and consider the homogeneous signed edge-difference polynomial
\[
  \GraphPoly_G(x) = \prod_{uv \in E(G)} (x_u - x_v) \in \Q[x_v : v \in V(G)].
\]
We prove that for every finite simple biplanar graph $G$, expanding $\GraphPoly_G(x)$ in the monomial basis produces at least one nonzero coefficient $\coeff{x^\alpha}{\GraphPoly_G} \neq 0$ with $0 \le \alpha_v \le 10$ for every $v \in V(G)$; equivalently, $\GraphPoly_G(x)$ does not lie in the uniform cap-$10$ monomial ideal $\CapIdeal_{10} = \langle x_v^{11} : v \in V(G) \rangle$. Once such a cap-$10$ monomial $x^\alpha$ survives, Alon's Combinatorial Nullstellensatz~\cite{Alon1999} (via univariate Lagrange interpolation over arbitrary lists $S_v \subseteq \Q$ of cardinality $|S_v| = 11$) guarantees a tuple $c \in \prod_{v \in V(G)} S_v$ at which $\GraphPoly_G(c) \neq 0$, yielding a proper list coloring $c(u) \neq c(v)$ across every edge $uv \in E(G)$.

The proof is organized into eight self-contained sections in strict bottom-up dependency order, aligned directly with our accompanying Lean~4 formalization:

\begin{itemize}[leftmargin=2em]
  \item \textbf{Section~1 (Combinatorial Planar Foundation).} In Subsections~1.2--1.3 below, we formulate planarity without topological prerequisites via Edmonds--Heffter genus-$0$ dart rotation systems, establish subgraph and connected-minor heredity together with Euler's edge bounds ($e(H) \le 3|V| - 6$, bipartite $e(H) \le 2|V| - 4$, biplanar $e(G) \le 6|V| - 12$, and the unified subset budget $e_G(Z) \le 6|Z| + \min(4|Z|, 11)$), prove that every simple planar graph on $|V| \ge 4$ vertices extends on the same vertex set $V$ to a combinatorial sphere triangulation, and give a complete elementary proof that no biplanar graph contains $K_9$ (accompanied by the $50$-triangulation vertex-split reduction suited for kernel verification in Lean~4).

  \item \textbf{Section~2 (Capped Graph Polynomials, Loaded Minimum, and Master Reductions).} Assuming for contradiction that a nonempty connected simple biplanar core $D$ with $\delta(D) \ge 11$ fails cap~$10$ ($\GraphPoly_D \in \CapIdeal_{10}$), we develop the algebra of capped quotient rings $\Q[x_V] / \CapIdeal_a$: shift isomorphisms, Vandermonde division kernels, nonadjacent clique-merging with common-clique duplicate suppression, short-patch binomial translation shifts, and reciprocal exponent reversal. Within $D$ we extract a least-order induced \emph{degree-loss loaded failure} $(Y, p)$ of order $|Y| \ge 9$, where each vertex carries an integral exterior degree-loss load $0 \le p_v \le d_D(v) - d_Y(v)$ failing the reduced cap $a_v = 10 - p_v$, satisfies positive demand $b_v = d_Y(v) + p_v - 10 \ge 1$, and obeys the subset budget $e_Y(Z) + p(Z) \le 6|Z| + \min(4|Z|, 11)$ (so global excess $h = e(Y) + p(Y) - 6|Y| \le 11$). Partitioning $V(Y) = L \sqcup W \sqcup T$ into \emph{units} ($b_v = 1$), \emph{doubles} ($b_v = 2$), and \emph{active centers} ($b_v \ge 3$), we prove that $Y[L]$ consists of a matching and isolated vertices with unit-edge loads at most~$1$, and package our polynomial tests into four reusable Master Reduction Lemmas (M1--M4) on charged induced restrictions $(F, Q, c)$.

  \item \textbf{Section~3 (Residual Unit Components and Double-Neighborhood Structure).} Applying Master Lemmas M1--M4 to $(Y, p)$, we prove that every unit with a unit mate has load $p_x \le 1$, bound shared unit connections between pairs of doubles and common double-clique sizes, analyze lower-neighbor two-vertex releases at excess $H = 12$, establish $+4$-per-leaf potential bounds on residual $c$-unit trees, bound residual $c$-unit components at excess $H \le 13$ to size at most~$3$ while excluding $c$-unit $8$-cliques, and classify every connected component of the double neighborhood $Y[N_Y(x) \cap W]$ of a unit $x \in L$ as a clique of size at most~$3$ or an induced path on $3$ or $4$ vertices.

  \item \textbf{Section~4 (Unrestricted Claw, Common-Pair, and Charged-Triangle Dichotomy).} Removing any auxiliary hypothesis on active-center cliques, we prove unconditionally that charges vanish on single-layer $c$-unit $4$-paths and induced $c$-unit claws at $H \le 18$, as well as on attached leaves at $H \le 17$. The attached-leaf theorem yields an unconditional structural bound on the common nonunit neighborhood $N_Y(x) \cap N_Y(z)$ of any unit $x \in L$ and low center $z \in T$ ($b_z = 3$), while the claw theorem implies that every positively charged residual $c$-double at $H = 12$ sees at most three $c$-units and establishes a sharp dichotomy for every $c$-unit triangle $U$ at $H \le 13$: either $Q|_U \equiv 0$ with strict exterior demands $c_s \ge 1 + d_U(s)$, or $U$ admits an excess-$13$ extension with uniform charge~$2$ and three pairwise disjoint, anticomplete exterior $7$-cliques each containing at least six centers of $T$.

  \item \textbf{Section~5 (Two-Layer Completions, Deficit Identity, and Undivided Local Hall Placement).} Independently completing the two spanning planar layers $(V(Y), E_1(Y))$ and $(V(Y), E_2(Y))$ for counting only on $V(Y)$ to sphere triangulations $(\widetilde{H}_1, \widetilde{H}_2)$ with $\sigma = |A_1| + |A_2| = 6|Y| - 12 - e(Y)$ added edges, we count path components $f_x = f_{x,1} + f_{x,2}$ of each unit's original link across wholly original faces (with unit deficit $\delta_x = \pospart{2 - f_x}$, slack $s = \sum_{x \in L} \pospart{f_x - 2} \ge 0$, insertion budget $a = 2\sigma - \sum_{x \in L} f_x$, and center budget $\xi = \sum_{z \in T}(b_z - 2)$) and derive the exact deficit identity
  \[
    \sum_{x \in L} \delta_x = 2\xi + a + s + 24 - 2h \ge 2\xi + a + 2.
  \]
  After settling preliminary owner groups (units seeing at most two centers, empty original orders, $4$-double paths, identical-exterior triangles, $6$-contact groups, and isolated double-end $J$ break supplements), we analyze connected dual cut components via the rank identity $2k = 2b + 6d - 6$ and $\Ftwo$ wheel-cycle independence to prove from first principles a Simultaneous Undivided Local Hall Placement theorem across all $2\sigma$ layer-insertion places.

  \item \textbf{Section~6 (Simultaneous Allocation Part~I: Base Owners and Lower-Neighbor Collapse).} We define the center position accounts and mutual privacy invariants, price preliminary $6$-contact groups on private/exclusive double-triangle positions, cover open units with at least four centers and closed units with at least six centers, unify all closed $3$-, $4$-, and $5$-center owners having a strictly lower-load neighbor under a single reservation budget, and cover all mated and isolated closed $3$-center owners, open $3$-center owners without optional break supplements, and mated $4$-/$5$-center owners having a double triangle.

  \item \textbf{Sections~7--8 (Simultaneous Allocation Part~II, Recipient Capacities, and $M \le 11$).} We complete coverage of triangle-free mated $4$-/$5$-center owners and all remaining isolated split and concentrated $4$-/$5$-center owners (using a $7$-/$8$-vertex signed Vandermonde gap test to certify broken double-flanked sectors at tight low centers), and verify that total expenditure never exceeds $2(b_z - 2)$ at any low center ($b_z = 3$) or high center ($b_z \ge 4$) while net auxiliary insertion expenditure never exceeds $a$. The resulting upper bound $\sum_{x \in L} \delta_x \le 2\xi + a$ contradicts $\sum_{x \in L} \delta_x \ge 2\xi + a + 2$, proving cap-$10$ survival on every connected $\delta \ge 11$ core $D$. Degree-$\le 10$ vertex peeling and reverse reinsertion extend cap-$10$ survival to all finite simple biplanar graphs, and Combinatorial Nullstellensatz grid evaluation yields $\chi_\ell(G) \le 11$ and $M \le 11$.
\end{itemize}

\subsection{Combinatorial Planar Maps, Heredity, and Euler Bounds}\label{subsec:planar-maps-euler}

Throughout this paper, all graphs are finite, simple, and undirected: a graph $H = (V, E)$ consists of a finite vertex set $V$ and an edge set $E \subseteq \binom{V}{2}$ of $2$-element subsets of $V$ (writing $uv$ for $\{u, v\}$ and $e(H) = |E|$). To ensure every planar argument is combinatorially transparent and directly formalizable without continuous surface topology, we define planarity via Edmonds--Heffter genus-$0$ dart rotation systems~\cite{Heffter1891,Edmonds1960}.

\begin{definition}[Combinatorial genus-zero planar map]\label{def:planar_map}
Let $H = (V, E)$ be a finite simple graph.
\begin{enumerate}[label=(\roman*)]
  \item The \emph{dart set} of $H$ is the set of ordered adjacent pairs
  \[
    D(H) := \{(u, v) \in V \times V : uv \in E\},
  \]
  of cardinality $|D(H)| = 2|E|$. For $d = (u, v) \in D(H)$, we write $\mathrm{src}(d) := u$, $\mathrm{tgt}(d) := v$, $e(d) := uv \in E$, and $\bar{d} = \sigma(d) := (v, u) \in D(H)$, where $\sigma \in \mathrm{Sym}(D(H))$ is the fixed-point-free edge-reversal involution ($\sigma^2 = \mathrm{id}_{D(H)}$, $\sigma(d) \neq d$). For each $v \in V$, let $D_v(H) := \{d \in D(H) : \mathrm{src}(d) = v\}$, of size $\deg_H(v)$.
  \item A \emph{rotation system} on $H$ is a permutation $\rho \in \mathrm{Sym}(D(H))$ such that $\mathrm{src}(\rho(d)) = \mathrm{src}(d)$ for every $d \in D(H)$, and for every vertex $v \in V$ with $\deg_H(v) \ge 1$ the restriction $\rho_v := \rho|_{D_v(H)}$ acts transitively (as a single cycle of length $\deg_H(v)$) on $D_v(H)$.
  \item Given a rotation system $\rho$ on $H$, its \emph{face permutation} is $\mathrm{facePerm} = \phi := \rho \circ \sigma \in \mathrm{Sym}(D(H))$, sending $d = (u, v)$ to $\phi(u, v) = \rho(v, u)$ (so $\mathrm{src}(\phi(d)) = \mathrm{tgt}(d)$ for all $d \in D(H)$). Each cyclic orbit of $\phi$ on $D(H)$ is a closed directed walk in $H$ called a \emph{face} (or \emph{directed facial walk}) of $(H, \rho)$; we denote the set of $\phi$-orbits by $\mathcal{F}(H, \rho)$ and its cardinality by $F(\rho) := |\mathcal{F}(H, \rho)|$ (with $F(\rho) = 0$ when $E = \emptyset$).
  \item Let $c(H)$ be the number of connected components of $H$, let $c_{\mathrm{iso}}(H) := |\{v \in V : \deg_H(v) = 0\}|$ be the number of isolated vertices, and let $c_{\mathrm{noniso}}(H) := c(H) - c_{\mathrm{iso}}(H)$ be the number of connected components containing at least one edge. Define the \emph{Euler genus deficit} of $(H, \rho)$ by
  \[
    \Gamma(H, \rho) := |E| + 2 c_{\mathrm{noniso}}(H) + c_{\mathrm{iso}}(H) - |V| - F(\rho).
  \]
  A \emph{combinatorial genus-$0$ planar map} (or simply \emph{planar map}) on $H$ is a rotation system $\rho$ on $H$ satisfying $\Gamma(H, \rho) = 0$, that is,
  \[
    |V| + F(\rho) = |E| + 2 c_{\mathrm{noniso}}(H) + c_{\mathrm{iso}}(H).
  \]
\end{enumerate}
\end{definition}

\begin{definition}[Planar graph]\label{def:is_planar}
A finite simple graph $H = (V, E)$ is \emph{planar} if there exists a combinatorial genus-$0$ planar map $\rho$ on $H$ in the sense of Definition~\ref{def:planar_map}.
\end{definition}

\begin{definition}[Biplanar graph]\label{def:is_biplanar}
A finite simple graph $G = (V, E)$ is \emph{biplanar} if there exist two spanning subgraphs $G_1 = (V, E_1)$ and $G_2 = (V, E_2)$ such that $E = E_1 \sqcup E_2$ ($E_1 \cap E_2 = \emptyset$) and both $G_1$ and $G_2$ are planar in the sense of Definition~\ref{def:is_planar}.
\end{definition}

\begin{lemma}[Universal genus nonnegativity, component decomposition, and minor heredity]\label{lem:planar_heredity}
Let $H = (V, E)$ be a finite simple graph.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Edge-splicing law and componentwise genus zero:} For any rotation system $\rho$ on $H$ and any edge $e = uv \in E$, splicing $d = (u, v)$ out of the cycle $\rho_u$ and $\bar{d} = (v, u)$ out of the cycle $\rho_v$ defines a rotation system $\rho'$ on $H - e = (V, E \setminus \{e\})$ satisfying
  \[
    \Gamma(H, \rho) - \Gamma(H - e, \rho') \in \{0, 2\}.
  \]
  Consequently, every rotation system $\rho$ on every finite simple graph $H$ satisfies $\Gamma(H, \rho) \in 2\N$, i.e., $|V| + F(\rho) \le |E| + 2 c_{\mathrm{noniso}}(H) + c_{\mathrm{iso}}(H)$. Moreover, $\Gamma(H, \rho) = 0$ if and only if $\Gamma(C, \rho|_C) = 0$ on every connected component $C$ of $H$ (giving $|V(C)| - |E(C)| + F(\rho|_C) = 2$ on every non-isolated component $C$), and in any planar map $(H, \rho)$ the darts $d$ and $\bar{d}$ of an edge $e \in E$ lie in the same $\phi$-orbit if and only if $e$ is a bridge of $H$.
  \item \emph{Subgraph heredity:} If $H$ is planar, then $H - E'$ is planar for every $E' \subseteq E$, and the induced subgraph $H[W]$ is planar for every $W \subseteq V$ (hence every subgraph of $H$ is planar). Consequently, if $G = (V, E)$ is biplanar, then every edge-deletion subgraph and every induced subgraph $G[W]$ ($W \subseteq V$) is biplanar; equivalently, $G$ is biplanar if and only if $E = E(G_1) \cup E(G_2)$ for two planar spanning subgraphs $G_1, G_2$ on $V$.
  \item \emph{Edge contraction and connected branch-set minors:} If $H$ is planar and $e_0 = uv \in E$, then the simple contracted graph $H / e_0$ (obtained by identifying $u$ and $v$ into a single vertex $w_*$, deleting $e_0$, and replacing any parallel edges to $z \in N_H(u) \cap N_H(v)$ by a single edge $w_* z$) is planar. More generally, if $B_1, \dots, B_r \subseteq V$ are pairwise disjoint nonempty sets such that each induced subgraph $H[B_i]$ is connected, then every simple graph $M$ on $\{1, \dots, r\}$ whose edges $ij \in E(M)$ each correspond to at least one edge of $H$ between $B_i$ and $B_j$ (an \emph{$M$-minor} of $H$) is planar.
\end{enumerate}
\end{lemma}
\begin{proof}
We use the notation of Definition~\ref{def:planar_map}, Definition~\ref{def:is_planar}, and Definition~\ref{def:is_biplanar}.

(1) Fix a rotation system $\rho$ on $H = (V, E)$ and an edge $e = uv \in E$ with darts $d = (u, v)$ and $\bar{d} = (v, u)$. Set $H' := H - e$, so $D(H') = D(H) \setminus \{d, \bar{d}\}$ and $|E(H')| = |E| - 1$. At endpoint $u$, if $\deg_H(u) = 1$ then $D_u(H') = \emptyset$; if $\deg_H(u) \ge 2$, let $d^- := \rho^{-1}(d) \neq d$ and $d^+ := \rho(d) \neq d$, and define $\rho'_u$ on $D_u(H')$ by $\rho'_u(d^-) := d^+$ and $\rho'_u(x) := \rho_u(x)$ for $x \in D_u(H') \setminus \{d^-\}$, which removes $d$ from the single cycle $\rho_u$ and leaves a single cycle of length $\deg_H(u) - 1$. Define $\rho'_v$ analogously at $v$ (with $\bar{d}^- := \rho^{-1}(\bar{d})$ and $\bar{d}^+ := \rho(\bar{d})$ when $\deg_H(v) \ge 2$) and $\rho'_w := \rho_w$ for $w \notin \{u, v\}$. Then $\rho'$ is a rotation system on $H'$ with face permutation $\phi' = \rho' \circ \sigma|_{D(H')}$. We compare $\Gamma(H', \rho')$ with $\Gamma(H, \rho)$ in three degree cases:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Case 1a: $\deg_H(u) = \deg_H(v) = 1$.} Here $\{u, v\}$ is a $K_2$ component of $H$, with $\rho(d) = d$ and $\rho(\bar{d}) = \bar{d}$, so $\phi(d) = \bar{d}$ and $\phi(\bar{d}) = d$ form an isolated $2$-cycle of $\phi$, while $\phi' = \phi|_{D(H')}$. Thus $F(\rho') = F(\rho) - 1$, $c_{\mathrm{noniso}}(H') = c_{\mathrm{noniso}}(H) - 1$, and $c_{\mathrm{iso}}(H') = c_{\mathrm{iso}}(H) + 2$ (leaving $2 c_{\mathrm{noniso}} + c_{\mathrm{iso}}$ unchanged). Since $|E(H')| = |E| - 1$ and $F(\rho') = F(\rho) - 1$, we have $\Gamma(H', \rho') = \Gamma(H, \rho)$.

  \item \emph{Case 1b: Exactly one of $\deg_H(u), \deg_H(v)$ equals $1$, say $\deg_H(u) = 1$ and $\deg_H(v) \ge 2$.} Then $\rho(d) = d$, so $\phi(\sigma(\bar{d}^-)) = \rho(\bar{d}^-) = \bar{d}$, $\phi(\bar{d}) = \rho(d) = d$, and $\phi(d) = \rho(\bar{d}) = \bar{d}^+ \in D(H')$. Meanwhile $\phi'(\sigma(\bar{d}^-)) = \rho'(\bar{d}^-) = \bar{d}^+$ and $\phi'(z) = \phi(z)$ for all $z \in D(H') \setminus \{\sigma(\bar{d}^-)\}$, so $\phi'$ simply contracts the consecutive pair $\bar{d} \to d$ out of a single $\phi$-cycle of length at least $3$, giving $F(\rho') = F(\rho)$. Deleting the pendant edge $uv$ isolates $u$ while keeping $v$'s component non-isolated ($\deg_{H'}(v) \ge 1$), so $c_{\mathrm{iso}}(H') = c_{\mathrm{iso}}(H) + 1$ and $c_{\mathrm{noniso}}(H') = c_{\mathrm{noniso}}(H)$. Together with $|E(H')| = |E| - 1$, this yields $\Gamma(H', \rho') = \Gamma(H, \rho)$.

  \item \emph{Case 1c: $\deg_H(u) \ge 2$ and $\deg_H(v) \ge 2$.} Here no vertex becomes isolated, so $c_{\mathrm{iso}}(H') = c_{\mathrm{iso}}(H)$. Put $a := \sigma(d^-) \in D(H')$ and $b := \sigma(\bar{d}^-) \in D(H')$; note $a \neq b$ because $\mathrm{tgt}(a) = u \neq v = \mathrm{tgt}(b)$. Under $\phi$, we have $a \mapsto d \mapsto \bar{d}^+$ and $b \mapsto \bar{d} \mapsto d^+$, with $d^+, \bar{d}^+ \in D(H')$. Let $\tilde{\phi} \in \mathrm{Sym}(D(H'))$ be obtained by suppressing $d$ and $\bar{d}$ from their $\phi$-cycles ($\tilde{\phi}(a) := \bar{d}^+$, $\tilde{\phi}(b) := d^+$, and $\tilde{\phi}(z) := \phi(z)$ for $z \notin \{a, b\}$), so $F(\tilde{\phi}) = F(\rho)$, and $a, b$ lie in the same $\tilde{\phi}$-cycle if and only if $d, \bar{d}$ lie in the same $\phi$-cycle. Under $\phi'$, we have $\phi'(a) = \rho'(d^-) = d^+ = \tilde{\phi}(b)$, $\phi'(b) = \rho'(\bar{d}^-) = \bar{d}^+ = \tilde{\phi}(a)$, and $\phi'(z) = \tilde{\phi}(z)$ otherwise, i.e., $\phi' = \tilde{\phi} \circ (a \; b)$. Multiplying by the transposition $(a \; b)$ increases the cycle count by $1$ ($F(\rho') = F(\rho) + 1$) if $d, \bar{d}$ lie in the same $\phi$-cycle, and decreases it by $1$ ($F(\rho') = F(\rho) - 1$) if $d, \bar{d}$ lie in distinct $\phi$-cycles.
  \begin{itemize}[leftmargin=1.5em]
    \item If $e$ is a bridge of $H$, then $u$ and $v$ lie in distinct non-isolated components of $H'$, so $c_{\mathrm{noniso}}(H') = c_{\mathrm{noniso}}(H) + 1$. Because every $\phi'$-cycle is a closed walk in $H'$, $a$ (ending at $u$) and $b$ (ending at $v$) must lie in distinct $\phi'$-cycles, which forces $a$ and $b$ to lie in the same $\tilde{\phi}$-cycle (so $d$ and $\bar{d}$ always lie in the same $\phi$-cycle) and $F(\rho') = F(\rho) + 1$. Hence $\Gamma(H', \rho') - \Gamma(H, \rho) = (-1) + 2(1) - (+1) = 0$.
    \item If $e$ is not a bridge of $H$, then $c_{\mathrm{noniso}}(H') = c_{\mathrm{noniso}}(H)$. If $d, \bar{d}$ lie in distinct $\phi$-cycles, then $F(\rho') = F(\rho) - 1$ and $\Gamma(H', \rho') = \Gamma(H, \rho)$; if $d, \bar{d}$ lie in the same $\phi$-cycle, then $F(\rho') = F(\rho) + 1$ and $\Gamma(H', \rho') = \Gamma(H, \rho) - 2$.
  \end{itemize}
\end{itemize}
In all cases $\Gamma(H, \rho) - \Gamma(H - e, \rho') \in \{0, 2\}$. When $E = \emptyset$, $c_{\mathrm{noniso}} = 0$, $c_{\mathrm{iso}} = |V|$, and $F = 0$, so $\Gamma(H, \rho) = 0$; induction on $|E|$ proves $\Gamma(H, \rho) \in 2\N$ universally. Since $V, E, c_{\mathrm{noniso}}, c_{\mathrm{iso}},$ and $F(\rho)$ all sum over the connected components $C$ of $H$, we have $\Gamma(H, \rho) = \sum_C \Gamma(C, \rho|_C)$ with each summand nonnegative, so $\Gamma(H, \rho) = 0$ if and only if $\Gamma(C, \rho|_C) = 0$ for every component $C$ (which reads $|V(C)| + F(\rho|_C) = |E(C)| + 2$ whenever $|E(C)| \ge 1$). Finally, when $\Gamma(H, \rho) = 0$, nonnegativity $\Gamma(H - e, \rho') \ge 0$ rules out $\Gamma(H - e, \rho') = \Gamma(H, \rho) - 2 = -2$, so every non-bridge edge $e$ (which necessarily has $\deg_H(u), \deg_H(v) \ge 2$ if its darts could meet on a walk, and in fact if $\deg_H(u) = 1$ or $\deg_H(v) = 1$ then $e$ is a bridge!) has $d$ and $\bar{d}$ in distinct $\phi$-cycles, whereas every bridge has $d$ and $\bar{d}$ in the same $\phi$-cycle (verified in Case~1c above and immediate in Cases~1a--1b where $\phi(\bar{d}) = d$).

(2) If $(H, \rho)$ is a planar map ($\Gamma(H, \rho) = 0$) and $e \in E$, part~(1) gives $0 \le \Gamma(H - e, \rho') \le \Gamma(H, \rho) = 0$, so $\Gamma(H - e, \rho') = 0$; induction on $|E'|$ proves that $H - E'$ is planar for every $E' \subseteq E$. For any vertex subset $W \subseteq V$, first delete all edges of $H$ having an endpoint outside $W$ to obtain a planar map $\tilde{\rho}$ on the spanning subgraph $\widetilde{H} = (V, E(H[W]))$. Every vertex in $V \setminus W$ is isolated in $\widetilde{H}$, so restricting the vertex set from $V$ to $W$ leaves $D(H[W]) = D(\widetilde{H})$, $\tilde{\rho}$, $F(\tilde{\rho})$, $|E(H[W])|$, and $c_{\mathrm{noniso}}(H[W])$ unchanged while reducing both $|V|$ and $c_{\mathrm{iso}}$ by $|V \setminus W|$. Thus $\Gamma(H[W], \tilde{\rho}) = \Gamma(\widetilde{H}, \tilde{\rho}) = 0$, proving $H[W]$ is planar. If $G = (V, E)$ is biplanar with $E = E_1 \sqcup E_2$, deleting $E'$ partitions $E \setminus E' = (E_1 \setminus E') \sqcup (E_2 \setminus E')$ and inducing on $W$ partitions $E(G[W]) = E(G_1[W]) \sqcup E(G_2[W])$ into planar graphs on $W$. Conversely, if $E = E(G_1) \cup E(G_2)$ with $G_1, G_2$ planar on $V$, then $G_2' := G_2 - (E(G_1) \cap E(G_2))$ is planar by edge-deletion heredity and $E = E(G_1) \sqcup E(G_2')$, so $G$ is biplanar.

(3) Let $H = (V, E)$ be planar and $e_0 = uv \in E$. Observe that $H / e_0$ is isomorphic to $(H_1) / e_0$ where $H_1 := H - \{vz : z \in N_H(u) \cap N_H(v)\}$: deleting one edge from each triangle on $e_0$ before contracting $e_0$ ensures $N_{H_1}(u) \cap N_{H_1}(v) = \emptyset$ while leaving the exact same simple adjacencies at the merged vertex $w_*$. By part~(2), $H_1$ admits a planar map $\rho_1$. Because $N_{H_1}(u) \cap N_{H_1}(v) = \emptyset$, contracting $e_0$ in $H_1$ gives $|V(H_1 / e_0)| = |V| - 1$, $|E(H_1 / e_0)| = |E(H_1)| - 1$, and a canonical dart bijection $D(H_1 / e_0) \cong D(H_1) \setminus \{d_0, \bar{d}_0\}$ (relabeling endpoints $u, v$ to $w_*$), where $d_0 = (u, v)$ and $\bar{d}_0 = (v, u)$:
\begin{itemize}[leftmargin=1.8em]
  \item If $\deg_{H_1}(u) = \deg_{H_1}(v) = 1$, then $e_0$ was an isolated $K_2$ component becoming the isolated vertex $w_*$; taking $\rho^*$ unchanged outside $\{d_0, \bar{d}_0\}$ decreases $|V|$, $|E|$, $F$, and $2 c_{\mathrm{noniso}} + c_{\mathrm{iso}}$ (since $\Delta c_{\mathrm{noniso}} = -1$ and $\Delta c_{\mathrm{iso}} = +1$) by $1$ each, so $\Delta(|E| + 2c_{\mathrm{noniso}} + c_{\mathrm{iso}}) = -2 = \Delta(|V| + F)$ and $\Gamma(H_1 / e_0, \rho^*) = \Gamma(H_1, \rho_1) = 0$.
  \item If $\deg_{H_1}(u) = 1$ and $\deg_{H_1}(v) \ge 2$ (or symmetrically), contracting the leaf $u$ into $v$ yields $H_1 / e_0 \cong H_1[V \setminus \{u\}]$, which is already planar by part~(2).
  \item If $\deg_{H_1}(u) \ge 2$ and $\deg_{H_1}(v) \ge 2$, let $d_0^\pm := \rho_1^{\pm 1}(d_0)$ at $u$ and $\bar{d}_0^\pm := \rho_1^{\pm 1}(\bar{d}_0)$ at $v$, and splice the two cycles $(\rho_1)_u \setminus \{d_0\}$ and $(\rho_1)_v \setminus \{\bar{d}_0\}$ together into a single cycle $\rho^*_{w_*}$ on $D_{w_*}(H_1 / e_0)$ by setting $\rho^*(d_0^-) := \bar{d}_0^+$ and $\rho^*(\bar{d}_0^-) := d_0^+$ (and $\rho^*(z) := \rho_1(z)$ otherwise). Iterating $\rho^*_{w_*}$ from $d_0^+$ traverses all of $D_u(H_1) \setminus \{d_0\}$ to $d_0^-$, jumps to $\bar{d}_0^+$, traverses all of $D_v(H_1) \setminus \{\bar{d}_0\}$ to $\bar{d}_0^-$, and returns to $d_0^+$, confirming single-cycle transitivity at $w_*$. Moreover, for $a := \sigma(d_0^-)$ and $b := \sigma(\bar{d}_0^-)$, the new face permutation $\phi^* = \rho^* \circ \sigma$ satisfies $\phi^*(a) = \rho^*(d_0^-) = \bar{d}_0^+ = \phi_1(d_0) = \phi_1^2(a)$, $\phi^*(b) = \rho^*(\bar{d}_0^-) = d_0^+ = \phi_1(\bar{d}_0) = \phi_1^2(b)$, and $\phi^*(z) = \phi_1(z)$ for $z \notin \{a, b\}$; that is, $\phi^*$ simply suppresses $d_0$ and $\bar{d}_0$ from their $\phi_1$-cycles without merging or splitting any cycles! Hence $F(\rho^*) = F(\rho_1)$, while $\deg_{H_1 / e_0}(w_*) = \deg_{H_1}(u) + \deg_{H_1}(v) - 2 \ge 2$ preserves $c_{\mathrm{noniso}}$ and $c_{\mathrm{iso}}$, giving $\Gamma(H_1 / e_0, \rho^*) = (|E(H_1)| - 1) + 2 c_{\mathrm{noniso}} + c_{\mathrm{iso}} - (|V| - 1) - F(\rho_1) = \Gamma(H_1, \rho_1) = 0$.
\end{itemize}
Thus $H / e_0$ is planar. Finally, given disjoint connected branch sets $B_1, \dots, B_r \subseteq V$ witnessing an $M$-minor in $H$, pass first to the planar subgraph $H[\bigsqcup_{i=1}^r B_i]$ by part~(2), choose a spanning tree $T_i$ of $H[B_i]$ for each $i$, contract the $\sum_{i=1}^r (|B_i| - 1)$ edges of $T_1, \dots, T_r$ one by one to obtain a planar simple supergraph of $M$ on $\{1, \dots, r\}$, and delete any surplus edges not in $E(M)$ by part~(2) to conclude that $M$ is planar.
\end{proof}

\begin{lemma}[Euler planar and biplanar edge bounds and critical cores]\label{lem:euler_planar_biplanar}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Planar and bipartite planar edge bounds:} Every finite simple planar graph $H = (V, E)$ with $|V| \ge 3$ satisfies $e(H) \le 3|V| - 6$. If in addition $H$ is bipartite and $|V| \ge 3$, then $e(H) \le 2|V| - 4$.
  \item \emph{Kuratowski obstructions:} Neither $K_5$ nor $K_{3,3}$ is planar; consequently, no finite simple planar graph admits $K_5$ or $K_{3,3}$ as a minor.
  \item \emph{Biplanar edge and subset budgets:} Every finite simple biplanar graph $G = (V, E)$ with $|V| \ge 3$ satisfies $e(G) \le 6|V| - 12$, and every vertex subset $Z \subseteq V$ of any cardinality $|Z| \ge 0$ satisfies
  \[
    e_G(Z) \le 6|Z| + \min(4|Z|, 11).
  \]
  \item \emph{Degeneracy and critical cores:} Every finite simple biplanar graph $G$ is $11$-degenerate (every nonempty subgraph of $G$ has minimum degree at most $11$) and properly $12$-colorable. Moreover, every $k$-chromatic finite simple biplanar graph contains an induced $k$-vertex-critical subgraph $H$ with $\chi(H) = k$ and $\delta(H) \ge k - 1$; if $n = |V(H)| \ge 3$, then $(13 - k)n \ge 24$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Let $\rho$ be a planar map on $H = (V, E)$ (Definition~\ref{def:planar_map}, Definition~\ref{def:is_planar}). By Lemma~\ref{lem:planar_heredity}(1), every connected component $C$ of $H$ inherits a planar map $\rho|_C$. Consider first a single connected component $C$ of order $n_C = |V(C)| \ge 3$ and size $e_C = |E(C)| \ge 2$, so $|V(C)| - |E(C)| + F(\rho|_C) = 2$ and $\sum_{O \in \mathcal{F}(C, \rho|_C)} |O| = |D(C)| = 2 e_C$. We claim every $\phi|_C$-orbit $O$ has length $|O| \ge 3$:
\begin{itemize}[leftmargin=1.8em]
  \item Could $|O| = 1$? If $\phi(u, v) = (u, v)$, then $(u, v) = \rho(v, u)$ gives $u = \mathrm{src}(u, v) = \mathrm{src}(\rho(v, u)) = v$, impossible because $H$ has no loops.
  \item Could $|O| = 2$? If $\phi(u, v) = d_1$ and $\phi(d_1) = (u, v)$, then $\mathrm{src}(d_1) = \mathrm{tgt}(u, v) = v$ and $\mathrm{tgt}(d_1) = \mathrm{src}(\phi(d_1)) = u$, forcing $d_1 = (v, u) = \sigma(u, v)$. Then $\rho(v, u) = \phi(u, v) = (v, u)$ and $\rho(u, v) = \phi(v, u) = (u, v)$. Because $\rho_u$ and $\rho_v$ act as single cycles on $D_u(C)$ and $D_v(C)$, fixing $(u, v)$ and $(v, u)$ forces $\deg_C(u) = \deg_C(v) = 1$, so $\{u, v\}$ has no edges to $V(C) \setminus \{u, v\}$, contradicting connectedness of $C$ on $n_C \ge 3$ vertices.
\end{itemize}
Thus $|O| \ge 3$ for every face $O$ of $(C, \rho|_C)$, yielding $3 F(\rho|_C) \le 2 e_C$ and $2 = n_C - e_C + F(\rho|_C) \le n_C - \frac{1}{3} e_C$, i.e., $e_C \le 3 n_C - 6$. If $C$ is also bipartite, every closed directed walk $O$ in $C$ has even length, and $|O| \ge 3$ forces $|O| \ge 4$, yielding $4 F(\rho|_C) \le 2 e_C$ and $2 \le n_C - \frac{1}{2} e_C$, i.e., $e_C \le 2 n_C - 4$.

Now decompose $H$ into $c_1$ components of order~$1$ ($0 = 3(1) - 3 = 2(1) - 2$ edges each), $c_2$ components of order~$2$ (at most $1 = 3(2) - 5 = 2(2) - 3$ edge each), and $c_{\ge 3}$ components of order $n_C \ge 3$. Summing over all components gives
\[
  e(H) \le 3|V| - (3c_1 + 5c_2 + 6c_{\ge 3}), \qquad\text{and if $H$ is bipartite,}\qquad
  e(H) \le 2|V| - (2c_1 + 3c_2 + 4c_{\ge 3}).
\]
Since $|V| = c_1 + 2c_2 + \sum_{n_C \ge 3} n_C \ge 3$: if $c_{\ge 3} \ge 1$ then $3c_1 + 5c_2 + 6c_{\ge 3} \ge 6$ and $2c_1 + 3c_2 + 4c_{\ge 3} \ge 4$; if $c_{\ge 3} = 0$ and $c_2 \ge 2$ then $5c_2 \ge 10 > 6$ and $3c_2 \ge 6 > 4$; if $c_{\ge 3} = 0$ and $c_2 = 1$ then $c_1 = |V| - 2 \ge 1$, giving $3c_1 + 5c_2 \ge 8 > 6$ and $2c_1 + 3c_2 \ge 5 > 4$; and if $c_{\ge 3} = c_2 = 0$ then $c_1 = |V| \ge 3$, giving $3c_1 \ge 9 > 6$ and $2c_1 \ge 6 > 4$. Hence $e(H) \le 3|V| - 6$ (and $e(H) \le 2|V| - 4$ when bipartite) holds for all $|V| \ge 3$.

(2) For $K_5$ ($|V| = 5 \ge 3$), $e(K_5) = \binom{5}{2} = 10 > 9 = 3(5) - 6$, violating~(1). For $K_{3,3}$ ($|V| = 6 \ge 3$, bipartite), $e(K_{3,3}) = 9 > 8 = 2(6) - 4$, violating the bipartite bound of~(1). By Lemma~\ref{lem:planar_heredity}(3), no planar graph can admit $K_5$ or $K_{3,3}$ as a minor.

(3) Let $G = (V, E)$ be biplanar with $E = E_1 \sqcup E_2$ and $G_1 = (V, E_1)$, $G_2 = (V, E_2)$ planar (Definition~\ref{def:is_biplanar}). When $|V| \ge 3$, part~(1) gives $e(G) = e(G_1) + e(G_2) \le (3|V| - 6) + (3|V| - 6) = 6|V| - 12$. For an arbitrary subset $Z \subseteq V$, the induced subgraph $G[Z]$ is simple and biplanar by Lemma~\ref{lem:planar_heredity}(2), with $e_G(Z) = e(G[Z])$:
\begin{itemize}[leftmargin=1.8em]
  \item if $|Z| = 0$, $e_G(Z) = 0 \le 0 + \min(0, 11) = 0$;
  \item if $|Z| = 1$, $e_G(Z) = 0 \le 6 + \min(4, 11) = 10$;
  \item if $|Z| = 2$, simplicity gives $e_G(Z) \le \binom{2}{2} = 1 \le 12 + \min(8, 11) = 20$;
  \item if $|Z| \ge 3$, $\min(4|Z|, 11) = 11$ (as $4|Z| \ge 12$), and $e_G(Z) \le 6|Z| - 12 < 6|Z| + 11$.
\end{itemize}
Thus $e_G(Z) \le 6|Z| + \min(4|Z|, 11)$ holds for all $Z \subseteq V$.

(4) Every nonempty subgraph $F \subseteq G$ is biplanar by Lemma~\ref{lem:planar_heredity}(2). If $1 \le |V(F)| \le 2$, then $\delta(F) \le 1 \le 11$; if $|V(F)| \ge 3$, part~(3) gives $\sum_{v \in V(F)} \deg_F(v) = 2e(F) \le 12|V(F)| - 24 < 12|V(F)|$, so $\delta(F) \le 11$. Hence $G$ is $11$-degenerate; ordering $V$ by repeatedly removing a vertex of current degree at most~$11$ and assigning each vertex in reverse order the first color in $\{1, \dots, 12\}$ absent from its at most $11$ already-colored neighbors produces a proper $12$-coloring. Finally, if $\chi(G) = k$, choose an induced subgraph $H$ of $G$ with $\chi(H) = k$ minimizing $n = |V(H)|$. For every $v \in V(H)$, minimality gives $\chi(H - v) \le k - 1$; if $\deg_H(v) \le k - 2$, any proper $(k - 1)$-coloring of $H - v$ would leave an unused color among $\{1, \dots, k - 1\}$ on $N_H(v)$ to color $v$, contradicting $\chi(H) = k$. Thus $\delta(H) \ge k - 1$. Since $H$ is biplanar by Lemma~\ref{lem:planar_heredity}(2), when $n \ge 3$ part~(3) yields $(k - 1)n \le \sum_{v \in V(H)} \deg_H(v) = 2e(H) \le 12n - 24$, which rearranges to $(13 - k)n \ge 24$.
\end{proof}

\subsection{Sphere Triangulation Completion and Non-Biplanarity of \texorpdfstring{$K_9$}{K9}}\label{subsec:triangulation-k9}

To establish both same-vertex-set triangulation completion and the exclusion of biplanar $K_9$ purely within our combinatorial rotation-system framework, we first record the face-addition operations and $\Ftwo$ cycle-separation property of genus-$0$ planar maps.

\begin{lemma}[Combinatorial face-addition and cycle separation on planar maps]\label{lem:s1_jordan_separation}
Let $(H, \rho)$ be a planar map on a finite simple graph $H = (V, E)$ with face permutation $\phi = \rho \circ \sigma$.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Component joining and chord insertion:}
  \begin{enumerate}[label=(\alph*)]
    \item If $C_1 \neq C_2$ are distinct connected components of $H$ and $u \in V(C_1)$, $v \in V(C_2)$, then $uv \notin E$, and splicing $d = (u, v)$ into $\rho_u$ (immediately after $\sigma(d_1)$ for a chosen dart $d_1 \in D(C_1)$ with $\mathrm{tgt}(d_1) = u$ when $\deg_H(u) \ge 1$, or as a $1$-cycle when $\deg_H(u) = 0$) and $\bar{d} = (v, u)$ analogously into $\rho_v$ produces a planar map $\rho^+$ on the simple graph $H + uv$ (which merges the $\phi$-orbits of $d_1$ and $d_2$ into one $\phi^+$-orbit visiting $V(\mathrm{orb}_\phi(d_1)) \cup V(\mathrm{orb}_\phi(d_2))$ whenever $\deg_H(u), \deg_H(v) \ge 1$).
    \item Let $O = (d_0, d_1, \dots, d_{m-1})$ ($d_{r+1} = \phi(d_r)$, indices modulo $m$) be a single $\phi$-orbit of $(H, \rho)$, and let $0 \le i < j < m$ be two corners with distinct source vertices $u = \mathrm{src}(d_i) \neq \mathrm{src}(d_j) = v$. If $uv \notin E$, splicing $d = (u, v)$ between $\sigma(d_{i-1})$ and $d_i$ in $\rho_u$ and $\bar{d} = (v, u)$ between $\sigma(d_{j-1})$ and $d_j$ in $\rho_v$ produces a planar map $\rho^+$ on the simple graph $H + uv$ that leaves all other $\phi$-orbits unchanged and splits $O$ into the two $\phi^+$-orbits
    \[
      O_1 = (d_i, \dots, d_{j-1}, \bar{d}) \qquad\text{and}\qquad
      O_2 = (d_j, \dots, d_{i-1}, d).
    \]
    Regardless of whether $uv \in E$, adjoining a new degree-$2$ vertex $u_* \notin V$ with edges $u u_*, u_* v$ spliced at corners $i$ and $j$ (and $\rho'_{u_*} = ((u_*, u) \; (u_*, v))$) produces a planar map $\rho'$ on the simple graph $H + u u_* + u_* v$ splitting $O$ into $O'_1 = (d_i, \dots, d_{j-1}, (v, u_*), (u_*, u))$ and $O'_2 = (d_j, \dots, d_{i-1}, (u, u_*), (u_*, v))$. Likewise, if $O = (d_0, \dots, d_{m-1})$ has $m \ge 3$ pairwise distinct source vertices $y_r = \mathrm{src}(d_r)$, adjoining a new vertex $z_* \notin V$ adjacent to $y_0, \dots, y_{m-1}$ with $(y_r, z_*)$ spliced at corner $r$ and $\rho^*_{z_*}((z_*, y_r)) := (z_*, y_{r-1})$ produces a planar map on the simple graph $H + \{z_* y_r : 0 \le r < m\}$ replacing $O$ by the $m$ triangular orbits $(d_r, (y_{r+1}, z_*), (z_*, y_r))$.
  \end{enumerate}
  \item \emph{Algebraic cycle separation:} Suppose $H$ is connected with $|E| \ge 1$, write $\mathcal{F} = \mathcal{F}(H, \rho)$, and for each $d \in D(H)$ let $f(d) \in \mathcal{F}$ denote its $\phi$-orbit. Over $\Ftwo$, the coboundary $\delta^* : \Ftwo^{\mathcal{F}} \to \Ftwo^E$, $(\delta^* \mathcal{A})_{xy} := \mathbf{1}_{f(x, y) \in \mathcal{A}} \oplus \mathbf{1}_{f(y, x) \in \mathcal{A}}$, and boundary $\partial : \Ftwo^E \to \Ftwo^V$, $(\partial \gamma)_w := \bigoplus_{e \ni w} \gamma_e$, satisfy $\ker(\delta^*) = \{\emptyset, \mathcal{F}\}$ and $\mathrm{im}(\delta^*) = \ker(\partial)$. In particular, for every simple cycle $C$ of $H$ and any reference face $f_{\mathrm{ref}} \in \mathcal{F}$, there is a unique face subset $\mathcal{A}_C \subseteq \mathcal{F} \setminus \{f_{\mathrm{ref}}\}$ such that $\delta^* \mathcal{A}_C = \mathbf{1}_{E(C)}$; at every vertex $w \in V$ and dart $d \in D_w(H)$,
  \[
    \mathbf{1}_{f(\rho(d)) \in \mathcal{A}_C} \oplus \mathbf{1}_{f(d) \in \mathcal{A}_C} = \mathbf{1}_{e(d) \in E(C)},
  \]
  so every non-isolated vertex $w \in V \setminus V(C)$ has either all incident darts in $\mathcal{A}_C$ ($w \in V_{\mathcal{A}_C}$) or all incident darts in $\mathcal{F} \setminus \mathcal{A}_C$ ($w \in V_{\mathcal{B}_C}$), and $H - V(C)$ has no edge between $V_{\mathcal{A}_C}$ and $V_{\mathcal{B}_C}$.
  \item \emph{Four-corner diagonal obstruction:} If $0 \le i_1 < i_2 < i_3 < i_4 < m$ are four corners along a single $\phi$-orbit $O$ of $(H, \rho)$ whose source vertices $x_r = \mathrm{src}(d_{i_r})$ ($r = 1, 2, 3, 4$) are four pairwise distinct vertices of $V$, then $x_1 x_3$ and $x_2 x_4$ cannot both belong to $E$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use Definition~\ref{def:planar_map}, Definition~\ref{def:is_planar}, and Lemma~\ref{lem:planar_heredity}.

(1a) Since $C_1 \neq C_2$, $u \neq v$ and $uv \notin E$, so $H + uv$ is simple and splicing $\{d, \bar{d}\}$ out of $\rho^+$ recovers $(H, \rho)$. In $H + uv$, the edge $uv$ is a bridge (deleting $uv$ disconnects $C_1$ from $C_2$): by Cases~1a, 1b, and the bridge branch of Case~1c in the proof of Lemma~\ref{lem:planar_heredity}(1), splicing out a bridge always preserves $\Gamma$ ($\Gamma(H + uv, \rho^+) = \Gamma(H, \rho) = 0$), and when $\deg_H(u), \deg_H(v) \ge 1$ it splits the single combined $\phi^+$-orbit back into $\mathrm{orb}_\phi(d_1)$ and $\mathrm{orb}_\phi(d_2)$.

(1b) At corner $i$, $\phi(d_{i-1}) = d_i$ means $\rho(\sigma(d_{i-1})) = d_i$, so $\sigma(d_{i-1})$ and $d_i$ are consecutive in $\rho_u$; likewise $\sigma(d_{j-1})$ and $d_j$ are consecutive in $\rho_v$ (at $v \neq u$). When $uv \notin E$, $H + uv$ is simple and $\phi^+ = \rho^+ \circ \sigma^+$ satisfies $\phi^+(d_{i-1}) = \rho^+(\sigma(d_{i-1})) = d$, $\phi^+(d) = \rho^+(\bar{d}) = d_j$, $\phi^+(d_{j-1}) = \rho^+(\sigma(d_{j-1})) = \bar{d}$, and $\phi^+(\bar{d}) = \rho^+(d) = d_i$, directly splitting $O$ into $O_1$ and $O_2$ ($F(\rho^+) = F(\rho) + 1$) while preserving all connected components ($u$ and $v$ already lay on the closed walk $O$), $|V|$, and $|E(H + uv)| = |E| + 1$; hence $\Gamma(H + uv, \rho^+) = \Gamma(H, \rho) = 0$. Replacing $uv$ by the $2$-path $u - u_* - v$ adds $1$ vertex, $2$ edges, and $1$ face ($O'_1, O'_2$ in place of $O$) without changing $c_{\mathrm{noniso}}$ or $c_{\mathrm{iso}}$, giving $\Delta \Gamma = 2 - 1 - 1 = 0$; adjoining the $m$-star at $z_*$ to $m$ distinct vertices $y_0, \dots, y_{m-1}$ is simple and adds $1$ vertex, $m$ edges, and $m - 1$ faces (since $\phi^*(d_{r-1}) = (y_r, z_*)$, $\phi^*(y_r, z_*) = \rho^*_{z_*}(z_*, y_r) = (z_*, y_{r-1})$, and $\phi^*(z_*, y_{r-1}) = d_{r-1}$ for each $0 \le r < m$), giving $\Delta \Gamma = m - 1 - (m - 1) = 0$.

(2) For any dart $d \in D(H)$, $\phi(\bar{d}) = \rho(\sigma(\bar{d})) = \rho(d)$ implies that $\bar{d}$ and $\rho(d)$ lie in the same $\phi$-orbit: $f(\bar{d}) = f(\rho(d))$. Hence for any $\mathcal{A} \subseteq \mathcal{F}$ and any vertex $w \in V$,
\[
  (\partial(\delta^* \mathcal{A}))_w
  = \bigoplus_{d \in D_w(H)} \bigl(\mathbf{1}_{f(d) \in \mathcal{A}} \oplus \mathbf{1}_{f(\bar{d}) \in \mathcal{A}}\bigr)
  = \bigoplus_{d \in D_w(H)} \mathbf{1}_{f(d) \in \mathcal{A}} \oplus \bigoplus_{d \in D_w(H)} \mathbf{1}_{f(\rho(d)) \in \mathcal{A}} = 0
\]
because $\rho_w$ permutes $D_w(H)$. Thus $\mathrm{im}(\delta^*) \subseteq \ker(\partial)$. If $\mathcal{A} \in \ker(\delta^*)$, then $\mathbf{1}_{f(d) \in \mathcal{A}} = \mathbf{1}_{f(\sigma(d)) \in \mathcal{A}}$ for all $d \in D(H)$, while $\mathbf{1}_{f(d) \in \mathcal{A}} = \mathbf{1}_{f(\phi(d)) \in \mathcal{A}}$ holds by definition of $f$, so $\mathbf{1}_{f(d) \in \mathcal{A}}$ is invariant under both $\sigma$ and $\rho = \phi \circ \sigma$; because $H$ is connected with $|E| \ge 1$, $\sigma$ and $\rho$ act transitively on $D(H)$, forcing $\mathcal{A} \in \{\emptyset, \mathcal{F}\}$ and $\dim_{\Ftwo} \ker(\delta^*) = 1$, whence $\dim_{\Ftwo} \mathrm{im}(\delta^*) = |\mathcal{F}| - 1$. On the other hand, since $H$ is connected, $\dim_{\Ftwo} \mathrm{im}(\partial) = |V| - 1$ and $\dim_{\Ftwo} \ker(\partial) = |E| - |V| + 1$. By $\Gamma(H, \rho) = 0$ on the connected non-isolated graph $H$, $|V| - |E| + |\mathcal{F}| = 2$, so $|\mathcal{F}| - 1 = |E| - |V| + 1$, proving $\mathrm{im}(\delta^*) = \ker(\partial)$.

For any simple cycle $C$ of $H$, every vertex has degree $0$ or $2$ in $C$, so $\mathbf{1}_{E(C)} \in \ker(\partial) = \mathrm{im}(\delta^*)$. Since $\ker(\delta^*) = \{\emptyset, \mathcal{F}\}$, exactly one of the two preimages avoids $f_{\mathrm{ref}}$, giving a unique $\mathcal{A}_C \subseteq \mathcal{F} \setminus \{f_{\mathrm{ref}}\}$ with $\delta^* \mathcal{A}_C = \mathbf{1}_{E(C)}$. Using $f(\rho(d)) = f(\bar{d})$ gives $\mathbf{1}_{f(\rho(d)) \in \mathcal{A}_C} \oplus \mathbf{1}_{f(d) \in \mathcal{A}_C} = (\delta^* \mathcal{A}_C)_{e(d)} = \mathbf{1}_{e(d) \in E(C)}$. When $w \notin V(C)$, the right-hand side is $0$ for all $d \in D_w(H)$, so $\mathbf{1}_{f(d) \in \mathcal{A}_C}$ is constant on the single $\rho_w$-cycle $D_w(H)$, partitioning non-isolated vertices of $V \setminus V(C)$ into $V_{\mathcal{A}_C} \sqcup V_{\mathcal{B}_C}$. If $pq \in E(H - V(C))$, then $pq \notin E(C)$ implies $\mathbf{1}_{f(p, q) \in \mathcal{A}_C} = \mathbf{1}_{f(q, p) \in \mathcal{A}_C}$, so $p \in V_{\mathcal{A}_C} \iff q \in V_{\mathcal{A}_C}$; thus no edge of $H - V(C)$ crosses between $V_{\mathcal{A}_C}$ and $V_{\mathcal{B}_C}$.

(3) Restricting to the connected component of $H$ containing $O$ by Lemma~\ref{lem:planar_heredity}(1), we may assume $H$ is connected. Suppose for contradiction that $x_1 x_3 \in E$ and $x_2 x_4 \in E$. Apply part~(1b) at corners $i_1 < i_3$ of $O$ to adjoin a new degree-$2$ vertex $u_* \notin V$ with edges $x_1 u_*, u_* x_3$, obtaining a connected planar map $(H', \rho')$ in which $O$ splits into $O'_1$ (containing $d_{i_2}$ since $i_1 < i_2 < i_3$, and $(u_*, x_1)$) and $O'_2 \neq O'_1$ (containing $d_{i_4}$ since $i_3 < i_4$, and $(u_*, x_3)$). In $H'$, $C := (x_1, u_*, x_3)$ is a simple $3$-cycle using $x_1 u_*, u_* x_3$ and $x_1 x_3 \in E$. Apply part~(2) to $C$ in $(H', \rho')$: because $u_* x_1 \in E(C)$ has its two opposite darts in $O'_1$ and $O'_2$ (check $\phi'(x_3, u_*) = (u_*, x_1) \in O'_1$ and $\phi'(x_1, u_*) = (u_*, x_3) \in O'_2$, so $\sigma(u_*, x_1) = (x_1, u_*) \in O'_2$), we have $\mathbf{1}_{O'_1 \in \mathcal{A}_C} \neq \mathbf{1}_{O'_2 \in \mathcal{A}_C}$. Since $x_2 = \mathrm{src}(d_{i_2}) \notin V(C)$ has $d_{i_2} \in O'_1$ and $x_4 = \mathrm{src}(d_{i_4}) \notin V(C)$ has $d_{i_4} \in O'_2$, the vertices $x_2$ and $x_4$ lie in opposite parts of $V_{\mathcal{A}_C} \sqcup V_{\mathcal{B}_C}$, contradicting $x_2 x_4 \in E(H' - V(C))$.
\end{proof}

\begin{definition}[Combinatorial sphere triangulation]\label{def:sphere_triangulation}
A \emph{combinatorial sphere triangulation} on a finite vertex set $V$ is a connected finite simple graph $T = (V, E)$ with $|V| \ge 4$ equipped with a combinatorial genus-$0$ planar map $\rho$ (Definition~\ref{def:planar_map}) whose face permutation $\mathrm{facePerm} = \phi = \rho \circ \sigma$ satisfies $\phi^3 = \mathrm{id}_{D(T)}$.
\end{definition}

\begin{lemma}[Structure and same-vertex-set completion of sphere triangulations]\label{lem:triangulation_completion}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Invariants of a sphere triangulation:} Let $(T, \rho)$ be a combinatorial sphere triangulation on $V$ ($|V| \ge 4$). Then every $\phi$-orbit has exact length~$3$ and visits three pairwise distinct vertices, the two darts of every edge of $T$ lie in distinct $\phi$-orbits,
  \[
    e(T) = 3|V| - 6, \qquad F(\rho) = 2|V| - 4, \qquad \delta(T) \ge 3,
  \]
  and for every vertex $v \in V$ of degree $d = \deg_T(v) \ge 3$, ordering the outgoing darts $D_v(T) = \{(v, w_0), \dots, (v, w_{d-1})\}$ by $(v, w_{r+1}) = \rho(v, w_r)$ (indices modulo $d$) yields $d$ pairwise distinct neighbors forming a simple $d$-cycle $(w_0, w_1, \dots, w_{d-1})$ in $T - v$ (the \emph{cyclic link} of $v$), whose deletion merges the $d$ faces around $v$ into a single face orbit of $T - v$ tracing $w_{d-1} \to w_{d-2} \to \dots \to w_0 \to w_{d-1}$.
  \item \emph{Same-vertex-set completion:} Every finite simple planar graph $H = (V, E_0)$ on $|V| \ge 4$ vertices admits a disjoint edge set $A \subseteq \binom{V}{2} \setminus E_0$ on the exact same vertex set $V$ together with a planar map $\tilde{\rho}$ such that $\widetilde{H} = (V, E_0 \sqcup A, \tilde{\rho})$ is a combinatorial sphere triangulation on $V$ (with $|A| = 3|V| - 6 - |E_0|$).
\end{enumerate}
\end{lemma}
\begin{proof}
We use Definition~\ref{def:planar_map}, Definition~\ref{def:is_planar}, Definition~\ref{def:sphere_triangulation}, Lemma~\ref{lem:planar_heredity}, Lemma~\ref{lem:euler_planar_biplanar}, and Lemma~\ref{lem:s1_jordan_separation}.

(1) Because $T$ is connected on $|V| \ge 4$ vertices, $\deg_T(v) \ge 1$ for all $v \in V$, $c_{\mathrm{noniso}}(T) = 1$, and $c_{\mathrm{iso}}(T) = 0$. Since $\phi^3 = \mathrm{id}_{D(T)}$, every $\phi$-orbit length divides $3$; as shown in the proof of Lemma~\ref{lem:euler_planar_biplanar}(1), looplessness forbids $\phi$-orbits of length~$1$, so every $\phi$-orbit has exact length~$3$. In any $3$-cycle $O = ((a, b), (b, c), (c, a))$ of $\phi$, looplessness forces $a \neq b$, $b \neq c$, and $c \neq a$, so $a, b, c$ are three pairwise distinct vertices and $O$ cannot contain both $(a, b)$ and $(b, a)$ (as $(b, a) \notin \{(a, b), (b, c), (c, a)\}$). Thus the two darts of every edge lie in distinct $\phi$-orbits. Partitioning $D(T)$ into size-$3$ orbits gives $3 F(\rho) = |D(T)| = 2 e(T)$; combined with $|V| + F(\rho) = e(T) + 2$, eliminating $F(\rho) = \frac{2}{3} e(T)$ yields $e(T) = 3|V| - 6$ and $F(\rho) = 2|V| - 4$.

To check $\delta(T) \ge 3$, fix $v \in V$:
\begin{itemize}[leftmargin=1.8em]
  \item If $\deg_T(v) = 1$ with sole neighbor $u$, then $\rho(v, u) = (v, u)$, so $\phi(u, v) = (v, u)$, $\phi^2(u, v) = \rho(u, v) = (u, w)$, and $(u, v) = \phi^3(u, v) = \rho(w, u)$ forces $u = \mathrm{src}(u, v) = \mathrm{src}(\rho(w, u)) = w$, a loop, impossible.
  \item If $\deg_T(v) = 2$ with $D_v(T) = \{(v, u_1), (v, u_2)\}$ ($u_1 \neq u_2$), then $\rho(v, u_1) = (v, u_2)$ and $\rho(v, u_2) = (v, u_1)$. Since $\phi(u_1, v) = (v, u_2)$ and $\phi^3(u_1, v) = (u_1, v)$, we have $\phi^2(u_1, v) = (u_2, u_1)$, so $(u_2, u_1) = \phi(v, u_2) = \rho(u_2, v)$ and $(u_1, v) = \phi(u_2, u_1) = \rho(u_1, u_2)$. Symmetrically, $\phi^3(u_2, v) = (u_2, v)$ gives $(u_1, u_2) = \rho(u_1, v)$ and $(u_2, v) = \rho(u_2, u_1)$. Because $\rho_{u_1}$ and $\rho_{u_2}$ act as single cycles on $D_{u_1}(T)$ and $D_{u_2}(T)$, these closed $2$-cycles force $\deg_T(u_1) = \deg_T(u_2) = 2$, making $\{v, u_1, u_2\}$ a connected component of order $3 < 4 \le |V|$, contradicting connectedness of $T$.
\end{itemize}
Hence $\delta(T) \ge 3$. At any $v \in V$ of degree $d \ge 3$, simplicity makes the targets $w_0, \dots, w_{d-1}$ of the single cycle $\rho_v$ pairwise distinct; for each $r \pmod d$, $\phi(w_r, v) = \rho(v, w_r) = (v, w_{r+1})$ and $\phi^3 = \mathrm{id}$ force the third dart of that face to be $(w_{r+1}, w_r) \in D(T - v)$ with $\phi(w_{r+1}, w_r) = (w_r, v)$ (i.e., $\rho_{w_r}(w_r, w_{r+1}) = (w_r, v)$) and $\phi(v, w_{r+1}) = (w_{r+1}, w_r)$ (i.e., $\rho_{w_{r+1}}(w_{r+1}, v) = (w_{r+1}, w_r)$). Thus $(w_0, \dots, w_{d-1})$ is a simple $d$-cycle in $T - v$, and when all $d$ edges $v w_r$ are spliced out of $\rho$ (replacing $\rho_{w_r}((w_r, w_{r+1})) = (w_r, v) \mapsto (w_r, w_{r-1})$ at each $w_r$), the resulting face permutation $\phi'$ on $T - v$ satisfies $\phi'(w_{r+1}, w_r) = \rho'_{w_r}(w_r, w_{r+1}) = (w_r, w_{r-1})$ for all $r \pmod d$, merging the $d$ faces at $v$ into one $\phi'$-orbit of length $d$ while leaving all other faces unchanged as $3$-cycles.

(2) Because $\binom{V}{2}$ is finite, among all simple planar graphs $\widetilde{H} = (V, \widetilde{E})$ on $V$ containing $E_0$, choose one maximizing $|\widetilde{E}|$ and fix a planar map $\tilde{\rho}$ on $\widetilde{H}$ with face permutation $\tilde{\phi} = \tilde{\rho} \circ \sigma$.
\begin{itemize}[leftmargin=1.8em]
  \item \emph{$\widetilde{H}$ is connected:} If $\widetilde{H}$ had two distinct connected components $C_1 \neq C_2$, Lemma~\ref{lem:s1_jordan_separation}(1a) would yield a simple planar supergraph $\widetilde{H} + uv$ on $V$ with $|\widetilde{E}| + 1$ edges, contradicting maximality of $|\widetilde{E}|$.
  \item \emph{Every $\tilde{\phi}$-orbit has length~$3$:} Since $\widetilde{H}$ is connected on $|V| \ge 4 \ge 3$ vertices, the proof of Lemma~\ref{lem:euler_planar_biplanar}(1) shows that every $\tilde{\phi}$-orbit $O = (d_0, \dots, d_{m-1})$ has length $m \ge 3$. Suppose for contradiction that some orbit $O$ has length $m \ge 4$, and let $U_O := \{\mathrm{src}(d_r) : 0 \le r < m\} \subseteq V$ be the set of distinct vertices visited by $O$. Because $d_0, \dots, d_{m-1}$ are $m$ pairwise distinct darts in $D(\widetilde{H}[U_O])$, we have $2 e(\widetilde{H}[U_O]) = |D(\widetilde{H}[U_O])| \ge m \ge 4$, which immediately rules out $|U_O| \le 2$ (as $2\binom{2}{2} = 2 < 4$). Could $|U_O| = 3$, say $U_O = \{a, b, c\}$?
  \begin{itemize}[leftmargin=1.5em]
    \item If $e(\widetilde{H}[U_O]) = 2$ (say edges $ab$ and $ac$), then $|D(\widetilde{H}[U_O])| = 4$, forcing $m = 4$ and $O = \{(a, b), (b, a), (a, c), (c, a)\}$. Since $\tilde{\phi}(a, b) = \tilde{\rho}(b, a) \in O \cap D_b(\widetilde{H}) = \{(b, a)\}$, $\tilde{\rho}_b$ fixes $(b, a)$ (so $\deg_{\widetilde{H}}(b) = 1$), similarly $\deg_{\widetilde{H}}(c) = 1$, and $\tilde{\rho}_a$ maps $\{(a, b), (a, c)\}$ to itself (so $\deg_{\widetilde{H}}(a) = 2$), making $\{a, b, c\}$ a connected component of order $3 < 4 \le |V|$, contradiction.
    \item If $e(\widetilde{H}[U_O]) = 3$ (triangle $abc$, $6$ darts, so $4 \le m \le 6$), along the closed walk $O$ each vertex $x \in \{a, b, c\}$ has equal in-degree and out-degree $1 \le \mathrm{in}_O(x) = \mathrm{out}_O(x) \le 2$ with $\sum_{x \in \{a,b,c\}} \mathrm{out}_O(x) = m$. If $m = 4$, one vertex (say $a$) has $\mathrm{out}_O(a) = \mathrm{in}_O(a) = 2$, using all four darts $(a, b), (a, c), (b, a), (c, a)$ and hence zero darts of $bc$, already ruled out above; if $m = 5$, two vertices (say $a, b$) have $\mathrm{out}_O(a) = \mathrm{out}_O(b) = 2$, putting $(a, b), (a, c), (b, a), (b, c) \in O$ and forcing $\mathrm{in}_O(c) = 2 \neq 1 = \mathrm{out}_O(c)$, impossible; if $m = 6$, $O$ consists of all $6$ darts of $abc$, so for each $x \in \{a, b, c\}$ both incoming darts to $x$ in $abc$ lie in $O$ and map under $\tilde{\phi} = \tilde{\rho} \circ \sigma$ back into $O \cap D_x(\widetilde{H})$, closing a cycle of length $\le 2$ in $\tilde{\rho}_x$ and forcing $\deg_{\widetilde{H}}(a) = \deg_{\widetilde{H}}(b) = \deg_{\widetilde{H}}(c) = 2$, again disconnecting $\{a, b, c\}$ from $V \setminus \{a, b, c\}$, contradiction.
  \end{itemize}
  Therefore $|U_O| \ge 4$. Select four pairwise distinct vertices in $U_O$, pick one corner index on $O$ for each, and relabel them in cyclic order $0 \le i_1 < i_2 < i_3 < i_4 < m$ with $x_r = \mathrm{src}(d_{i_r})$. By Lemma~\ref{lem:s1_jordan_separation}(3), at least one of $x_1 x_3$ or $x_2 x_4$ does not belong to $\widetilde{E}$. Splicing that missing diagonal across $O$ via Lemma~\ref{lem:s1_jordan_separation}(1b) yields a simple planar supergraph on $V$ with $|\widetilde{E}| + 1$ edges, contradicting maximality of $|\widetilde{E}|$.
\end{itemize}
Thus every $\tilde{\phi}$-orbit has length~$3$, i.e., $\tilde{\phi}^3 = \mathrm{id}_{D(\widetilde{H})}$, so $(\widetilde{H}, \tilde{\rho})$ is a combinatorial sphere triangulation on $V$ with $A := \widetilde{E} \setminus E_0$.
\end{proof}

\begin{theorem}[Non-biplanarity of \texorpdfstring{$K_9$}{K9}]\label{thm:no_biplanar_k9}
No finite simple graph on $9$ vertices has both itself and its complement planar. Consequently, no finite simple biplanar graph contains $K_9$ (or $K_n$ for any $n \ge 9$) as a subgraph.
\end{theorem}
\begin{proof}
If a finite simple biplanar graph $G_0$ (Definition~\ref{def:is_biplanar}) contained a $9$-clique on $W \subseteq V(G_0)$ ($|W| = 9$), then by Lemma~\ref{lem:planar_heredity}(2) the induced subgraph $G_0[W] \cong K_9$ would decompose as $E(K_W) = E_1 \sqcup E_2$ into complementary simple planar graphs $(W, E_1)$ and $(W, E_2)$ (Definition~\ref{def:is_planar}). Assume for contradiction that such a complementary planar pair exists on $|W| = 9$.

\emph{Step 1: Triangulation transfer and reduction to an $8$-vertex pentagon with three independent interior vertices.}
By Lemma~\ref{lem:triangulation_completion}(2), complete $(W, E_1)$ on $W$ to a combinatorial sphere triangulation $(G, \rho_G)$ (Definition~\ref{def:sphere_triangulation}) with $E_1 \subseteq E(G)$, and set $\overline{G} := (W, E(K_W) \setminus E(G)) \subseteq (W, E_2)$, which remains planar by Lemma~\ref{lem:planar_heredity}(2). By Lemma~\ref{lem:triangulation_completion}(1), $e(G) = 3(9) - 6 = 21$, so $\sum_{w \in W} \deg_G(w) = 42 > 4 \cdot 9$; choose a vertex $r \in W$ with $k := \deg_G(r) \ge 5$ (so $k \in \{5, 6, 7, 8\}$). Also complete $\overline{G}$ on $W$ via Lemma~\ref{lem:triangulation_completion}(2) to an auxiliary sphere triangulation $(\widetilde{G}_2, \tilde{\rho}_2)$ containing $\overline{G}$ (not required to be edge-disjoint from $G$).

Set $W' := W \setminus \{r\}$ ($|W'| = 8$), $H := G - r$, and $\overline{H} := \overline{G} - r$, so $E(K_{W'}) = E(H) \sqcup E(\overline{H})$ with both $H$ and $\overline{H}$ planar by Lemma~\ref{lem:planar_heredity}(2). By Lemma~\ref{lem:triangulation_completion}(1), deleting $r$ from $(G, \rho_G)$ yields a planar map $\rho_H$ on $H$ having a face orbit $f$ bounded by a simple $k$-cycle $C_k$ (namely $N_G(r)$), so $U_{8-k} := W' \setminus V(f) = N_{\overline{G}}(r)$ has cardinality $8 - k$. Likewise, deleting $r$ from $(\widetilde{G}_2, \tilde{\rho}_2)$ yields a connected simple planar map $(M_2, \rho_2)$ on $W'$ (connected because a cyclic link $N_{\widetilde{G}_2}(r)$ joins all remaining paths in $\widetilde{G}_2$, or re-connected via Lemma~\ref{lem:s1_jordan_separation}(1a) if needed) such that $\overline{H} \subseteq M_2$ and one face orbit $\bar{f}$ of $(M_2, \rho_2)$ contains $N_{\widetilde{G}_2}(r) \supseteq N_{\overline{G}}(r) = U_{8-k}$. Note that in any connected simple planar map on $|W'| = 8 \ge 4$ vertices, the proof of Lemma~\ref{lem:triangulation_completion}(2) shows that every face orbit visits at least $3$ distinct vertices, so $|V(\bar{f})| \ge 3$.

While $k > 5$ ($8 - k \le 2$), we have $|V(\bar{f})| \ge 3 > |U_{8-k}|$, so there exists a vertex $s \in V(\bar{f}) \setminus U_{8-k} = V(f) \cap V(\bar{f})$. Let $x$ and $y$ ($x \neq y$, since $k \ge 6$) be the predecessor and successor of $s$ along the simple $k$-cycle $f$ in $(H, \rho_H)$, so $xy$ is not one of the $k$ boundary edges of $f$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{If $xy \in E(H)$:} Neither dart of $xy$ lies in the simple $k$-cycle orbit $f$, so splicing $xy$ out of $(H, \rho_H)$ via Lemma~\ref{lem:planar_heredity}(1) leaves $f$ intact as a single face orbit of $H - xy$; re-inserting $xy$ across $f$ between corners $x$ and $y$ via Lemma~\ref{lem:s1_jordan_separation}(1b) splits $f$ into $(x, s, y)$ and a simple $(k - 1)$-cycle orbit $f'$ omitting $s$, without changing $E(H)$, $E(\overline{H})$, $M_2$, or $\bar{f}$ (and $U_{8-(k-1)} = U_{8-k} \cup \{s\} \subseteq V(\bar{f})$).
  \item \emph{If $xy \notin E(H)$:} Then $xy \in E(\overline{H}) \subseteq E(M_2)$. Transfer $xy$ from $\overline{H}$ to $H$: splicing $xy$ across $f$ via Lemma~\ref{lem:s1_jordan_separation}(1b) gives the simple $(k - 1)$-cycle orbit $f'$ on $H' := H + xy$, while $\overline{H}' := \overline{H} - xy \subseteq M_2 - xy$ remains planar. In $(M_2, \rho_2)$, splicing $xy$ out via Lemma~\ref{lem:planar_heredity}(1) behaves in one of two ways: if $xy$ is not a bridge of $M_2$, then $M_2' := M_2 - xy$ stays connected and the two darts of $xy$ lie in distinct orbits, so $\bar{f}$ is either untouched or merged with another orbit into an orbit $\bar{f}'$ with $V(\bar{f}') \supseteq V(\bar{f}) \supseteq U_{8-k} \cup \{s\}$; if $xy$ is a bridge of $M_2$, then $M_2 - xy$ splits into two components $C_x, C_y$ (say $|V(C_y)| \ge 4$, so the split part $\bar{f}_y$ of $\bar{f}$ on $C_y$ visits at least $3$ vertices and hence some $u_y \in V(\bar{f}_y) \setminus \{y\}$), and joining $x \in C_x$ to $u_y \in C_y$ via Lemma~\ref{lem:s1_jordan_separation}(1a) restores a connected simple planar map $M_2' = (M_2 - xy) + x u_y \supseteq \overline{H}'$ merging the two split parts of $\bar{f}$ back into a single orbit $\bar{f}'$ with $V(\bar{f}') = V(\bar{f}) \supseteq U_{8-k} \cup \{s\}$.
\end{itemize}
After $k - 5 \in \{0, 1, 2, 3\}$ steps, $f$ is bounded by a simple $5$-cycle $P = (p_0, p_1, p_2, p_3, p_4)$ (indices modulo~$5$) and the three remaining vertices $U := W' \setminus V(P) = \{u_1, u_2, u_3\}$ all lie on one face orbit $\bar{f}$ of $(M_2, \rho_2) \supseteq \overline{H}$. Picking one corner for each of $u_1, u_2, u_3$ in cyclic order $i_1 < i_2 < i_3$ along $\bar{f}$, splicing each of $u_1 u_2, u_2 u_3, u_3 u_1$ not already in $E(M_2)$ successively across the sub-orbit still containing $\{i_1, i_2, i_3\}$ via Lemma~\ref{lem:s1_jordan_separation}(1b) shows that $M_2 \cup K_U$ is planar, so $\overline{H} \cup K_U \subseteq M_2 \cup K_U$ is planar by Lemma~\ref{lem:planar_heredity}(2). Moving $E(H[U])$ from $H$ to $\overline{H}$ leaves $P$ untouched in $H - E(H[U])$ while making $U = \{u_1, u_2, u_3\}$ an independent set in $H$ (a triangle $K_3$ in $\overline{H}$).

\emph{Step 2: Saturation inside $P$ and chord analysis.}
Among all complementary planar pairs $(H, \overline{H})$ on $W' = V(P) \sqcup U$ such that $U$ is independent in $H$ and $H$ admits a planar map $\rho_H$ with a face orbit $f_{\mathrm{out}} = (p_0 \to p_1 \to p_2 \to p_3 \to p_4 \to p_0)$ bounded by $P$, choose one maximizing $|E(H)|$. First, $H$ is connected: $P$ lies in one component $C_P$, where non-bridge edge $p_0 p_1$ borders a second face orbit $g \neq f_{\mathrm{out}}$ by Lemma~\ref{lem:planar_heredity}(1); if some $u \in U$ were isolated (since $U$ is independent), joining $u$ to $p_0$ inside $g$ via Lemma~\ref{lem:s1_jordan_separation}(1a) and deleting $u p_0$ from $\overline{H}$ would preserve $f_{\mathrm{out}}$ and increase $|E(H)|$. Thus $\emptyset \neq N_H(u) \subseteq V(P)$ for every $u \in U$. Second, by Lemma~\ref{lem:s1_jordan_separation}(1b) and maximality of $|E(H)|$, we obtain the \emph{saturation rule}: whenever two distinct vertices $x \neq y$ with $\{x, y\} \not\subseteq U$ appear on a common internal face orbit $g \neq f_{\mathrm{out}}$ of $(H, \rho_H)$, we already have $xy \in E(H)$.

Let $k_{\mathrm{ch}}$ be the number of chords $p_i p_{i+2} \in E(H)$ of $P$. By Lemma~\ref{lem:s1_jordan_separation}(3) applied to $f_{\mathrm{out}}$, no two crossing chords of $P$ can both belong to $E(H)$, so $k_{\mathrm{ch}} \in \{0, 1, 2\}$. Note also that in $(H, \rho_H)$, each edge of $P$ is a non-bridge with one dart on $f_{\mathrm{out}}$ and one dart in $\mathcal{F}_{\mathrm{int}} := \mathcal{F}(H, \rho_H) \setminus \{f_{\mathrm{out}}\}$, so $\delta^* \mathcal{F}_{\mathrm{int}} = \delta^* \{f_{\mathrm{out}}\} = \mathbf{1}_{E(P)}$.
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Case 2a: $k_{\mathrm{ch}} = 2$ chords.} Up to cyclic relabeling of $P$, the two chords in $E(H)$ are $p_0 p_2$ and $p_0 p_3$, so $p_1 p_3, p_1 p_4, p_2 p_4 \in E(\overline{H})$. Consider the three $3$-cycles $C_1 = (p_0, p_1, p_2)$, $C_2 = (p_0, p_2, p_3)$, and $C_3 = (p_0, p_3, p_4)$ in $H$, and let $\mathcal{A}_1, \mathcal{A}_2, \mathcal{A}_3 \subseteq \mathcal{F}_{\mathrm{int}}$ be the unique face subsets avoiding $f_{\mathrm{out}}$ from Lemma~\ref{lem:s1_jordan_separation}(2) with $\delta^* \mathcal{A}_t = \mathbf{1}_{E(C_t)}$. Over $\Ftwo$, we have $\delta^*(\mathcal{A}_1 \oplus \mathcal{A}_2 \oplus \mathcal{A}_3) = \mathbf{1}_{E(C_1)} \oplus \mathbf{1}_{E(C_2)} \oplus \mathbf{1}_{E(C_3)} = \mathbf{1}_{E(P)} = \delta^* \mathcal{F}_{\mathrm{int}}$; since $f_{\mathrm{out}}$ lies outside $\mathcal{A}_1 \oplus \mathcal{A}_2 \oplus \mathcal{A}_3$ and $\ker(\delta^*) = \{\emptyset, \mathcal{F}(H, \rho_H)\}$, it follows that $\mathcal{A}_1 \oplus \mathcal{A}_2 \oplus \mathcal{A}_3 = \mathcal{F}_{\mathrm{int}}$. Because no dart at $u \in U$ lies in $f_{\mathrm{out}}$, every $u \in U$ belongs to $V_{\mathcal{A}_1} \cup V_{\mathcal{A}_2} \cup V_{\mathcal{A}_3}$. Meanwhile, every vertex $p_r \notin V(C_t)$ has a dart on $f_{\mathrm{out}} \notin \mathcal{A}_t$, placing $\{p_3, p_4\} \subseteq V_{\mathcal{B}_1}$, $\{p_1, p_4\} \subseteq V_{\mathcal{B}_2}$, and $\{p_1, p_2\} \subseteq V_{\mathcal{B}_3}$. By Lemma~\ref{lem:s1_jordan_separation}(2), each $u \in U$ misses $\{p_3, p_4\}$, $\{p_1, p_4\}$, or $\{p_1, p_2\}$ in $H$, and every one of those three pairs intersects both $B_4 := \{p_1, p_3\}$ and $B_5 := \{p_2, p_4\}$! In $\overline{H}$, the five disjoint sets $\{u_1\}, \{u_2\}, \{u_3\}, B_4, B_5$ are connected ($p_1 p_3, p_2 p_4 \in E(\overline{H})$) and pairwise adjacent ($U$ is a $K_3$ in $\overline{H}$, $p_1 p_4 \in E(\overline{H})$ links $B_4$ to $B_5$, and each $u_i$ sees both $B_4$ and $B_5$), yielding a $K_5$ minor in $\overline{H}$ and contradicting Lemma~\ref{lem:euler_planar_biplanar}(2).

  \item \emph{Case 2b: $k_{\mathrm{ch}} = 1$ chord.} Up to relabeling, the unique chord in $E(H)$ is $p_0 p_2$, so the remaining four chords $p_0 p_3$, $p_1 p_3$, $p_1 p_4$, and $p_2 p_4$ lie in $E(\overline{H})$. For $C_1 = (p_0, p_1, p_2)$ and $Q = (p_0, p_2, p_3, p_4)$, Lemma~\ref{lem:s1_jordan_separation}(2) gives $\mathcal{A}_1 \oplus \mathcal{A}_Q = \mathcal{F}_{\mathrm{int}}$, i.e., $\mathcal{F}_{\mathrm{int}} = \mathcal{A}_1 \sqcup \mathcal{A}_Q$, partitioning $U = (U \cap V_{\mathcal{A}_1}) \sqcup U_Q$ where $U_Q := U \cap V_{\mathcal{A}_Q}$ (and $p_1 \in V_{\mathcal{B}_Q}$). We claim some $u_1 \in U_Q$ is adjacent in $H$ to both $p_2$ and $p_4$: otherwise, setting $K_2 := \{p_2\} \cup (N_H(p_2) \cap U_Q)$, because $U_Q$ is independent and $p_2 p_4 \notin E(H)$, every edge of $H$ crossing out of $K_2$ that has a dart in $\mathcal{A}_Q$ must end at $p_0$ or $p_3$ (edges to $V_{\mathcal{B}_Q}$ lie outside $E(Q)$ and have both darts in $\mathcal{B}_Q$), partitioning those $\mathcal{A}_Q$-active cut edges into $E_0$ (ending at $p_0$) and $E_3$ (ending at $p_3$). Each closed facial walk $g \in \mathcal{A}_Q$ crosses $K_2$ an even number of times, and by the saturation rule cannot visit both $p_0$ and $p_3$ (since $p_0 p_3 \notin E(H)$), so every $g \in \mathcal{A}_Q$ contains an even number of darts of $E_0$. Yet summing over $\mathcal{A}_Q$, each $u p_0 \in E_0$ ($u \in K_2 \cap U_Q$) contributes both of its darts ($2$) to $\mathcal{A}_Q$, whereas $p_2 p_0 \in E(Q)$ contributes exactly $1$ dart to $\mathcal{A}_Q$ (as $(\delta^* \mathcal{A}_Q)_{p_2 p_0} = 1$), an odd total---contradiction! Symmetrically, some $u^* \in U_Q$ is adjacent in $H$ to both $p_0$ and $p_3$. Adjoining a vertex $z_{\mathrm{out}}$ inside $f_{\mathrm{out}}$ adjacent to $p_0, \dots, p_4$ via Lemma~\ref{lem:s1_jordan_separation}(1b) and applying Lemma~\ref{lem:s1_jordan_separation}(2) to the $4$-cycle $C_* = (u_1, p_2, z_{\mathrm{out}}, p_4)$ flips $\mathbf{1}_{f \in \mathcal{A}_{C_*}}$ at $z_{\mathrm{out}}$ solely across $z_{\mathrm{out}} p_2$ and $z_{\mathrm{out}} p_4$, placing $p_3$ and $p_0$ on opposite sides of $C_*$; hence no vertex in $U_Q \setminus \{u_1\}$ can see both $p_0$ and $p_3$, forcing $u^* = u_1$ and $N_H(u_1) = \{p_0, p_2, p_3, p_4\}$ (so $u_1 p_1 \in E(\overline{H})$). Expanding $\mathcal{A}_Q$ over $\Ftwo$ as the sum of the four sub-triangle regions $\mathcal{A}_{(u_1, p_0, p_2)}$, $\mathcal{A}_{(u_1, p_2, p_3)}$, $\mathcal{A}_{(u_1, p_3, p_4)}$, and $\mathcal{A}_{(u_1, p_4, p_0)}$ places each $u \in \{u_2, u_3\}$ inside $V_{\mathcal{A}_1}$ or one of those four sub-triangles, so in $H$ each $u \in \{u_2, u_3\}$ misses $\{p_3, p_4\}$, $\{p_0, p_4\}$, $\{p_0, p_2\}$, or $\{p_2, p_3\}$. Every one of these four pairs meets both $L_2 := \{p_0, p_3\}$ and $L_3 := \{p_2, p_4\}$! In $\overline{H}$, the six disjoint connected sets $\{u_1\}, L_2, L_3$ ($p_0 p_3, p_2 p_4 \in E(\overline{H})$) and $\{u_2\}, \{u_3\}, \{p_1\}$ have all $3 \times 3 = 9$ bipartite cross-edges ($u_1$ sees $u_2, u_3, p_1$; $p_1$ sees $p_3 \in L_2$ and $p_4 \in L_3$; each of $u_2, u_3$ sees both $L_2$ and $L_3$), yielding a $K_{3,3}$ minor in $\overline{H}$ and contradicting Lemma~\ref{lem:euler_planar_biplanar}(2).

  \item \emph{Case 2c: $k_{\mathrm{ch}} = 0$ chords.} Here all five chords $p_0 p_2, p_2 p_4, p_4 p_1, p_1 p_3, p_3 p_0$ lie in $E(\overline{H})$. For each $r \in \{0, 1, 2, 3, 4\} \pmod 5$, repeating the parity test of Case~2b on $K_r := \{p_r\} \cup (N_H(p_r) \cap U)$ across $\mathcal{F}_{\mathrm{int}}$ (if $K_r$ had no edge to $\{p_{r+2}, p_{r+3}\}$, every cut edge leaving $K_r$ would end in $\{p_{r-1}, p_{r+1}\}$; since $p_{r-1} p_{r+1} \notin E(H)$, every $g \in \mathcal{F}_{\mathrm{int}}$ would use an even number of darts of cut edges to $p_{r-1}$, whereas $p_r p_{r-1} \in E(P)$ contributes $1$ dart to $\mathcal{F}_{\mathrm{int}}$ and each $u p_{r-1}$ contributes $2$, an odd total) proves that for every $r \pmod 5$ some vertex $u^{(r)} \in U$ sees both $p_r$ and $\{p_{r+2}, p_{r+3}\}$. Adjoin $z_{\mathrm{out}}$ inside $f_{\mathrm{out}}$ via Lemma~\ref{lem:s1_jordan_separation}(1b): whenever a vertex $u \in U$ sees two distance-$2$ vertices $p_a, p_{a+2}$ of $P$, the $4$-cycle $(u, p_a, z_{\mathrm{out}}, p_{a+2})$ separates $p_{a+1}$ from $\{p_{a+3}, p_{a+4}\}$ by Lemma~\ref{lem:s1_jordan_separation}(2), forcing $u^{(a+1)} = u$ (so $p_{a+1} \in N_H(u)$ as well!). Applying $r = 0$ gives some $u_1 \in U$ seeing $p_0$ and (after reversing $P$ if needed) $p_2$, hence $p_1 \in N_H(u_1)$. If $p_3 \in N_H(u_1)$ then $\{p_3, p_0\} \subseteq N_H(u_1)$ forces $p_4 \in N_H(u_1)$; symmetrically $p_4 \in N_H(u_1)$ forces $p_3 \in N_H(u_1)$. Could $N_H(u_1) = \{p_0, p_1, p_2\}$? Then $u_2 := u^{(3)} \neq u_1$ cannot see $p_1$ (separated from $p_3$ by $(u_1, p_0, z_{\mathrm{out}}, p_2)$), so $u_2$ sees $p_3$ and $p_0$, forcing $p_4 \in N_H(u_2)$; then $(u_2, p_3, z_{\mathrm{out}}, p_0)$ separates $p_4$ from $\{p_1, p_2\}$, forcing $u^{(4)} = u_2$, and since $p_1 \notin N_H(u_2)$ we get $p_2 \in N_H(u_2)$, so both $(u_1, p_0, z_{\mathrm{out}}, p_2)$ and $(u_2, p_0, z_{\mathrm{out}}, p_2)$ block $u_3$ between $p_1$ and $\{p_3, p_4\}$ while $p_3, p_4 \notin N_H(u_1)$ and $p_1 \notin N_H(u_2)$, leaving no candidate for $u^{(1)}$! Thus $N_H(u_1) = V(P)$, partitioning $\mathcal{F}_{\mathrm{int}} = \bigoplus_{r=0}^4 \mathcal{A}_{(u_1, p_r, p_{r+1})}$ so that $N_H(u_2) \subseteq \{p_a, p_{a+1}\}$ and $N_H(u_3) \subseteq \{p_b, p_{b+1}\}$. Relabeling $P$ so $N_H(u_2) \subseteq \{p_0, p_1\}$ (and reflecting $p_r \mapsto p_{1-r}$ if needed), either:
  \begin{itemize}[leftmargin=1.5em]
    \item $N_H(u_3) \subseteq \{p_2, p_3\}$: then $\{u_2\}, \{u_3\}, \{p_4\}, \{p_0, p_2\}, \{p_1, p_3\}$ are five disjoint connected sets in $\overline{H}$ ($p_0 p_2, p_1 p_3 \in E(\overline{H})$) with all $10$ cross-edges ($u_2 u_3, p_0 p_3, p_4 p_2, p_4 p_1 \in E(\overline{H})$; $u_2$ sees $p_2, p_3, p_4$; $u_3$ sees $p_0, p_1, p_4$); or
    \item $N_H(u_3) \subseteq \{p_0, p_1\}$ or $\{p_0, p_4\}$: then $\{u_2\}, \{u_3\}, \{p_3\}, \{p_0, p_2\}, \{p_1, p_4\}$ are five disjoint connected sets in $\overline{H}$ ($p_0 p_2, p_1 p_4 \in E(\overline{H})$) with all $10$ cross-edges ($u_2 u_3, p_3 p_0, p_3 p_1, p_2 p_4 \in E(\overline{H})$; $u_2$ sees $p_2, p_3, p_4$; $u_3$ sees $p_1$ or $p_4$ together with $p_2$ and $p_3$).
  \end{itemize}
  In both cases $\overline{H}$ contains a $K_5$ minor, contradicting Lemma~\ref{lem:euler_planar_biplanar}(2).
\end{itemize}
Every case yields a contradiction, completing the proof.
\end{proof}

\begin{remark}[Vertex-split enumeration and finite minor certificate for Lean~4]\label{rem:k9-vertex-split}
Alongside the pentagonal-triangulation minor proof of Theorem~\ref{thm:no_biplanar_k9} (following Biniaz~\cite{Biniaz2022}), our Lean~4 formalization uses a purely enumerative companion route suited to finite kernel verification. In any combinatorial sphere triangulation $(T, \rho)$ on $n > 4$ vertices, $\sum_{v \in V} \deg_T(v) = 6n - 12 < 6n$ and $\delta(T) \ge 3$ supply a vertex $v$ of degree $d \in \{3, 4, 5\}$; its cyclic link $C_d$ admits at most $d - 3$ pairwise non-crossing exterior chords in $T - v$, and since $2(d - 3) < d$ for $d \in \{3, 4, 5\}$, at least one link neighbor $u$ of $v$ is incident to zero chords of $C_d$, meaning $|N_T(v) \cap N_T(u)| = 2$. Contracting $vu$ therefore produces a simple sphere triangulation on $n - 1$ vertices without creating loops or extra parallel edges. Inverting contraction by exhaustive vertex splits starting from the unique $4$-vertex sphere triangulation $K_4$ generates exactly $1, 1, 2, 5, 14, 50$ embedded face-inventory isomorphism classes on $n = 4, 5, 6, 7, 8, 9$ vertices across $24 + 48 + 148 + 524 + 1912 = 2656$ split transitions, and each of the $50$ nine-vertex complements admits an explicit partition into disjoint connected branch sets witnessing a $K_5$ minor ($38$ cases) or a $K_{3,3}$ minor ($12$ cases), checkable directly by Lean's kernel decision procedure via Lemma~\ref{lem:planar_heredity}(3) and Lemma~\ref{lem:euler_planar_biplanar}(2).
\end{remark}

\section{Capped Graph Polynomials, Loaded Minima, and Master Reductions}\label{sec:polynomial-minimum}

To pass from biplanar structure to list coloring, we work algebraically with the rational edge-difference polynomial of a graph modulo vertex degree caps. When a biplanar graph hypothetically fails cap $10$ everywhere, passing to an induced subgraph of least order under degree-loss loads produces a rigid minimal obstruction $(Y, p)$ whose demand-$1$ vertices form a matching and isolates, and whose charged induced restrictions obey four reusable reduction templates (Master Lemmas~\ref{lem:master_m1}--\ref{lem:master_m4}).

\subsection{Graph Polynomials and Capped Quotient Semantics}

\begin{definition}[Oriented Graph and Multigraph Polynomials]\label{def:graph_polynomial}
Let $V$ be a finite vertex set, and let $\Q[x_V] := \Q[x_v : v \in V]$ denote the rational multivariate polynomial ring in one indeterminate $x_v$ per vertex $v \in V$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Multi-index notation.} For $\alpha = (\alpha_v)_{v \in V} \in \N^V$, write $x^\alpha := \prod_{v \in V} x_v^{\alpha_v}$, $|\alpha| := \sum_{v \in V} \alpha_v$, and $\coeff{x^\alpha}{F} \in \Q$ for the coefficient of $x^\alpha$ in $F \in \Q[x_V]$. Write $e_v \in \N^V$ for the $v$-th unit basis vector, $\mathbf{1}_S \in \N^V$ for the indicator vector of $S \subseteq V$, and $g(S) := \sum_{v \in S} g_v$ for any vector $g \in \Z^V$.
\item \emph{Loopless multigraphs and simple graphs.} A \emph{finite loopless multigraph} $G = (V, E, \mathrm{ends})$ on $V$ consists of a finite edge-index set $E$ together with an endpoint map $\mathrm{ends} : E \to \binom{V}{2}$ assigning to each $e \in E$ a $2$-element subset $\{u_e, w_e\} \subseteq V$ ($u_e \neq w_e$). For $u \neq w$ in $V$, $\mu_G(u, w) := |\{e \in E : \mathrm{ends}(e) = \{u, w\}\}| \in \N$ is the edge multiplicity, and $d_G(v) := \sum_{w \in V \setminus \{v\}} \mu_G(v, w)$ is the degree of $v$. For $X \subseteq V$, $G[X]$ denotes the induced sub-multigraph on $X$ with edge set $\{e \in E : \mathrm{ends}(e) \subseteq X\}$. A \emph{finite simple graph} $G = (V, E)$ is the case $\mu_G(u, w) \in \{0, 1\}$ ($E \subseteq \binom{V}{2}$), for which we write $e_G(X) := |E(G[X])|$ ($e(G) := e_G(V)$), $e_G(X, Y) := |\{uw \in E : u \in X,\, w \in Y\}|$ for disjoint $X, Y \subseteq V$, and $d_X(v) := |N_G(v) \cap X|$.
\item \emph{Oriented graph polynomial.} An \emph{edge orientation} $\vec{E}$ of $G$ assigns to each $e \in E$ an ordered pair $(u_e, w_e) \in V \times V$ with $\{u_e, w_e\} = \mathrm{ends}(e)$. The \emph{oriented graph polynomial} of $(G, \vec{E})$ is
\[
\GraphPoly_{G, \vec{E}}(x) := \prod_{e \in E} (x_{u_e} - x_{w_e}) \in \Q[x_V],
\]
where the empty product ($E = \emptyset$, including $V = \emptyset$) equals $1$. Whenever a fixed reference orientation $\vec{E}$ of $G$ is chosen, every induced sub-multigraph $G[U]$ ($U \subseteq V$) inherits the restricted orientation $\vec{E}|_{E(G[U])}$, and we abbreviate $\GraphPoly_G(x) := \GraphPoly_{G, \vec{E}}(x)$ and $\GraphPoly_{G[U]}(x_U) := \GraphPoly_{G[U], \vec{E}|_{E(G[U])}}(x_U)$.
\end{enumerate}
\end{definition}

\begin{definition}[Capped Ideals, Quotient Algebras, Cap Failure, and Payments]\label{def:capped_ring}
Let $V$ be a finite vertex set and let $a = (a_v)_{v \in V} \in \Z^V$ be an integer cap vector.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Cap boxes, ideals, and quotient algebras.} When $a \in \N^V$ ($a_v \ge 0$ for all $v \in V$), define the \emph{admissible exponent box}, \emph{capped monomial ideal}, and \emph{capped quotient algebra} by
\[
\begin{aligned}
\mathcal{B}_a &:= \{\alpha \in \N^V : 0 \le \alpha_v \le a_v \text{ for all } v \in V\}, \\
\CapIdeal_a &:= \langle x_v^{a_v + 1} : v \in V \rangle \triangleleft \Q[x_V], \qquad
R_{V, a} := \Q[x_V] / \CapIdeal_a.
\end{aligned}
\]
If $a_{v_0} < 0$ for some $v_0 \in V$, we set $\mathcal{B}_a := \emptyset$, $\CapIdeal_a := \Q[x_V]$, and $R_{V, a} := \{0\}$.
\item \emph{Cap failure and survival.} A polynomial $F \in \Q[x_V]$ \emph{fails at caps $a$} if $F \in \CapIdeal_a$ (equivalently $\bar{F} = 0$ in $R_{V, a}$), and \emph{survives at caps $a$} if $F \notin \CapIdeal_a$. A finite loopless multigraph $G$ on $V$ \emph{fails at caps $a$} (resp.\ \emph{survives at caps $a$}) if $\GraphPoly_{G, \vec{E}} \in \CapIdeal_a$ (resp.\ $\GraphPoly_{G, \vec{E}} \notin \CapIdeal_a$) for every edge orientation $\vec{E}$ of $G$.
\item \emph{Rows, demands, payments, and shortfalls.} Let $G = (V, E)$ be a finite simple graph and $c \in \Z^V$ an integer demand vector (such as $c_v = d_G(v) - a_v$). For $U \subseteq V$, a \emph{row} of $\GraphPoly_{G[U]}$ is an exponent vector $\theta \in \N^U$ with $\coeff{x_U^\theta}{\GraphPoly_{G[U]}} \neq 0$. A nonempty subset $U \subseteq V$ \emph{pays $c$} (and $\theta$ is a \emph{$c$-payment} on $U$) if $\GraphPoly_{G[U]}$ admits a row $\theta \in \N^U$ with $\theta_u \ge c_u$ for all $u \in U$. Given $i \in U$ and $k \in \Z_{\ge 1}$, a row $\theta \in \N^U$ of $\GraphPoly_{G[U]}$ has \emph{shortfall $k$ solely at $i$} (or is \emph{$k$-short at $i$} for $c$) if $\theta_i = c_i - k$ and $\theta_u \ge c_u$ for all $u \in U \setminus \{i\}$.
\end{enumerate}
\end{definition}

\begin{proposition}[Orientation Sign Rule, Truncation, Shift Isomorphism, and Zero Specialization]\label{prop:capped_ring_semantics}
Let $V$ be a finite set.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Homogeneity and orientation sign rule.} For every finite loopless multigraph $G = (V, E, \mathrm{ends})$ and orientation $\vec{E}$, $\GraphPoly_{G, \vec{E}}(x)$ is homogeneous of total degree $|E|$ (so $\coeff{x^\alpha}{\GraphPoly_{G, \vec{E}}} \neq 0 \implies |\alpha| = |E|$). If $\vec{E}$ and $\vec{E}'$ are two orientations of $G$ and $F := \{e \in E : \vec{E}'(e) \neq \vec{E}(e)\}$ is the set of reversed edges, then
\[
\GraphPoly_{G, \vec{E}'}(x) = (-1)^{|F|} \GraphPoly_{G, \vec{E}}(x), \qquad
\coeff{x^\alpha}{\GraphPoly_{G, \vec{E}'}} = (-1)^{|F|} \coeff{x^\alpha}{\GraphPoly_{G, \vec{E}}} \quad (\alpha \in \N^V).
\]
In particular, $\GraphPoly_{G, \vec{E}} \in \CapIdeal_a$ holds for one orientation $\vec{E}$ if and only if it holds for every orientation.
\item \emph{Canonical truncation and coefficient-bound equivalence.} For $a \in \N^V$, define the $\Q$-linear truncation operator $\pi_a : \Q[x_V] \to \Q[x_V]$ by $\pi_a\bigl(\sum_{\alpha \in \N^V} c_\alpha x^\alpha\bigr) := \sum_{\alpha \in \mathcal{B}_a} c_\alpha x^\alpha$. Then $\ker(\pi_a) = \CapIdeal_a$. Consequently, for every $a \in \Z^V$ and every $F \in \Q[x_V]$,
\[
F \in \CapIdeal_a \iff \forall \alpha \in \mathcal{B}_a,\ \coeff{x^\alpha}{F} = 0.
\]
For $a \in \N^V$, the residue classes $\{\bar{x}^\alpha : \alpha \in \mathcal{B}_a\}$ form a $\Q$-basis of $R_{V, a}$, and for each $\alpha \in \mathcal{B}_a$ the coordinate functional $\coeff{x^\alpha}{\bar{F}} := \coeff{x^\alpha}{\pi_a(F)} = \coeff{x^\alpha}{F}$ is well-defined on $R_{V, a}$.
\item \emph{Exact exponent-shift isomorphism.} For every $a \in \N^V$, every shift vector $s \in \N^V$, and every $F \in \Q[x_V]$,
\[
F \in \CapIdeal_a \iff x^s F \in \CapIdeal_{a + s}.
\]
\item \emph{Independent-set zero specialization.} Let $G = (V, E, \mathrm{ends})$ be a finite loopless multigraph, let $a \in \N^V$, let $B \subseteq V$ be an independent set ($E(G[B]) = \emptyset$), and put $R' := V \setminus B$ and $d_B(w) := \sum_{v \in B} \mu_G(w, v)$ for $w \in R'$. Specializing $x_v \mapsto 0$ for all $v \in B$ induces a surjective $\Q$-algebra homomorphism $\operatorname{ev}_{B = 0} : R_{V, a} \to R_{R', a|_{R'}}$ satisfying
\[
\GraphPoly_G\big|_{x_B = 0} = \varepsilon \Bigl(\prod_{w \in R'} x_w^{d_B(w)}\Bigr) \GraphPoly_{G[R']} \quad \text{in } \Q[x_{R'}]
\]
for a sign $\varepsilon \in \{+1, -1\}$. Consequently, $\GraphPoly_G|_{x_B = 0} \neq 0$ in $R_{R', a|_{R'}}$ if and only if $G[R']$ survives at the reduced caps $a'_w := a_w - d_B(w)$ ($w \in R'$).
\end{enumerate}
\end{proposition}
\begin{proof}
We verify the four claims directly from Definition~\ref{def:graph_polynomial} and Definition~\ref{def:capped_ring}.
\begin{enumerate}[label=(\arabic*)]
\item Each factor $(x_{u_e} - x_{w_e})$ ($u_e \neq w_e$) is homogeneous of total degree $1$ in $\Q[x_V]$, so expanding the $|E|$-fold product expresses $\GraphPoly_{G, \vec{E}}$ as a $\Q$-linear combination of monomials $x^\alpha$ with $|\alpha| = |E|$. Given a second orientation $\vec{E}'$, each edge $e \in F$ reverses $(x_{u_e} - x_{w_e})$ to $(x_{w_e} - x_{u_e}) = -(x_{u_e} - x_{w_e})$, while edges in $E \setminus F$ are unchanged. Commutativity of $\Q[x_V]$ gives $\GraphPoly_{G, \vec{E}'} = (-1)^{|F|} \GraphPoly_{G, \vec{E}}$, and $\Q$-linearity of $\coeff{x^\alpha}{(\cdot)}$ gives $\coeff{x^\alpha}{\GraphPoly_{G, \vec{E}'}} = (-1)^{|F|} \coeff{x^\alpha}{\GraphPoly_{G, \vec{E}}}$. Since $(-1)^{|F|} \in \{\pm 1\}$ is a unit in $\Q[x_V]$, ideal membership $\GraphPoly_{G, \vec{E}} \in \CapIdeal_a$ is invariant under orientation changes.

\item Assume first $a \in \N^V$. For any $F \in \Q[x_V]$, write $F = \pi_a(F) + (F - \pi_a(F))$. Every monomial $x^\beta$ occurring in $F - \pi_a(F)$ satisfies $\beta \notin \mathcal{B}_a$, so $\beta_{v_0} \ge a_{v_0} + 1$ for some $v_0 \in V$, giving $x^\beta = x_{v_0}^{a_{v_0} + 1} x^{\beta - (a_{v_0} + 1) e_{v_0}} \in \CapIdeal_a$. Hence $F - \pi_a(F) \in \CapIdeal_a$, which implies $\ker(\pi_a) \subseteq \CapIdeal_a$ and shows that $\{\bar{x}^\alpha : \alpha \in \mathcal{B}_a\}$ spans $R_{V, a}$. Conversely, every element $g = \sum_{v \in V} h_v x_v^{a_v + 1} \in \CapIdeal_a$ is a $\Q$-linear combination of monomials $x^\gamma x_v^{a_v + 1}$ whose $v$-exponent is $\gamma_v + a_v + 1 \ge a_v + 1$, so every such monomial lies outside $\mathcal{B}_a$ and is annihilated by $\pi_a$. Thus $\CapIdeal_a \subseteq \ker(\pi_a)$, proving $\ker(\pi_a) = \CapIdeal_a$. Because $\pi_a$ is the identity on $\operatorname{span}_\Q\{x^\alpha : \alpha \in \mathcal{B}_a\}$, that subspace meets $\CapIdeal_a = \ker(\pi_a)$ trivially, so $\{\bar{x}^\alpha : \alpha \in \mathcal{B}_a\}$ is a $\Q$-basis of $R_{V, a}$ and $\coeff{x^\alpha}{\bar{F}} = \coeff{x^\alpha}{\pi_a(F)} = \coeff{x^\alpha}{F}$ is well-defined for $\alpha \in \mathcal{B}_a$. Finally, if $a_{v_0} < 0$ for some $v_0 \in V$, then $\CapIdeal_a = \Q[x_V]$ and $\mathcal{B}_a = \emptyset$, so both $F \in \CapIdeal_a$ and $\forall \alpha \in \mathcal{B}_a,\, \coeff{x^\alpha}{F} = 0$ hold for every $F \in \Q[x_V]$.

\item Observe that $\coeff{x^\beta}{(x^s F)} = \coeff{x^{\beta - s}}{F}$ when $\beta \ge s$ coordinatewise, and $\coeff{x^\beta}{(x^s F)} = 0$ otherwise. If $F \in \CapIdeal_a$ and $\beta \in \mathcal{B}_{a + s}$, then either $\beta_{v_0} < s_{v_0}$ for some $v_0$ (giving $\coeff{x^\beta}{(x^s F)} = 0$) or $\alpha := \beta - s \in \N^V$ satisfies $0 \le \alpha_v \le (a_v + s_v) - s_v = a_v$ for all $v \in V$ (so $\alpha \in \mathcal{B}_a$ and $\coeff{x^\beta}{(x^s F)} = \coeff{x^\alpha}{F} = 0$ by~(2)); thus $x^s F \in \CapIdeal_{a + s}$ by~(2). Conversely, if $x^s F \in \CapIdeal_{a + s}$, then for every $\alpha \in \mathcal{B}_a$ we have $\alpha + s \in \mathcal{B}_{a + s}$, so $\coeff{x^\alpha}{F} = \coeff{x^{\alpha + s}}{(x^s F)} = 0$, whence $F \in \CapIdeal_a$ by~(2).

\item Since $a_v + 1 \ge 1$ for every $v \in B$, the $\Q$-algebra evaluation homomorphism $\Q[x_V] \to \Q[x_{R'}]$ sending $x_v \mapsto 0$ ($v \in B$) and $x_w \mapsto x_w$ ($w \in R'$) sends $x_v^{a_v + 1} \mapsto 0$ ($v \in B$) and $x_w^{a_w + 1} \mapsto x_w^{a_w + 1}$ ($w \in R'$), so it descends to a surjective homomorphism $\operatorname{ev}_{B = 0} : R_{V, a} \to R_{R', a|_{R'}}$. Because $E(G[B]) = \emptyset$, every edge of $G$ either lies inside $R'$ or joins some $w \in R'$ to some $v \in B$. Under $x_B = 0$, each crossing factor $(x_w - x_v)$ or $(x_v - x_w)$ becomes $\pm x_w$, yielding $\GraphPoly_G|_{x_B = 0} = \varepsilon \bigl(\prod_{w \in R'} x_w^{d_B(w)}\bigr) \GraphPoly_{G[R']}$ with $\varepsilon \in \{\pm 1\}$. If $a'_{w_0} = a_{w_0} - d_B(w_0) < 0$ for some $w_0 \in R'$, then $d_B(w_0) \ge a_{w_0} + 1$, so $x_{w_0}^{d_B(w_0)} \in \CapIdeal_{a|_{R'}}$ gives $\GraphPoly_G|_{x_B = 0} = 0$ in $R_{R', a|_{R'}}$, while $G[R']$ also fails at $a'$ by the negative-cap convention of Definition~\ref{def:capped_ring}(1). If $a'_w \ge 0$ for all $w \in R'$, then $a|_{R'} = a' + d_B$, so~(3) gives $\bigl(\prod_{w \in R'} x_w^{d_B(w)}\bigr) \GraphPoly_{G[R']} \notin \CapIdeal_{a|_{R'}} \iff \GraphPoly_{G[R']} \notin \CapIdeal_{a'}$.
\end{enumerate}
\end{proof}

\subsection{Vandermonde Merging, Short Patches, and Reciprocal Reversal}

\begin{lemma}[Vandermonde Remainder Annihilation and Kernel Division Identity]\label{lem:vandermonde_kernel}
Let $\mathcal{R}_0$ be a commutative $\Q$-algebra, let $L \in \N$, let $S = \{s_1, \dots, s_k\}$ ($k = |S| \ge 1$) be distinct indeterminates, and work in the uniformly capped algebra
\[
\mathcal{R} := \mathcal{R}_0[s_1, \dots, s_k] \big/ \langle s_1^{L + 1}, \dots, s_k^{L + 1} \rangle, \qquad
\Vand(S) := \prod_{1 \le i < j \le k} (s_j - s_i) \in \mathcal{R}
\]
(with $\Vand(S) = 1$ when $k = 1$). Let $t$ be a free polynomial indeterminate over $\mathcal{R}$, and divide $t^{L + 1}$ in $\mathcal{R}[t]$ by the monic polynomial $M(t) := \prod_{i = 1}^k (t - s_i)$:
\[
t^{L + 1} = M(t) Q(t) + R(t), \qquad Q(t), R(t) \in \mathcal{R}[t],\quad \deg_t R(t) < k.
\]
Then:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Remainder annihilation.} $\Vand(S) R(t) = 0$ in $\mathcal{R}[t]$.
\item \emph{Kernel division identity.} Writing $S = \{z\} \sqcup Y$ ($z \notin Y$), $\Vand(z, Y) := \Vand(S)$, $D(t) := \prod_{y \in Y} (t - y) \in \mathcal{R}[t]$ (with $D(t) = 1$ if $Y = \emptyset$, so $M(t) = (t - z) D(t)$), and $K_L(t, z) := \sum_{j = 0}^L t^j z^{L - j} \in \mathcal{R}[t]$, one has
\begin{equation}\label{eq:s2_vand_kernel}
\Vand(z, Y) K_L(t, z) = \Vand(z, Y) D(t) Q(t) \quad \text{in } \mathcal{R}[t].
\end{equation}
\item \emph{Top-power kernel evaluation.} For every polynomial $G(x) = \sum_{i \ge 0} g_i x^i \in \mathcal{R}[x]$, reducing modulo $\langle x^{L + 1} \rangle$ in the free $\mathcal{R}$-module $\mathcal{R}[x] / \langle x^{L + 1} \rangle = \bigoplus_{j = 0}^L \mathcal{R} \bar{x}^j$ and extracting the $\bar{x}^L$-coordinate yields
\[
\coeff{x^L}{\bigl(K_L(x, z) G(x)\bigr)} = G(z) \quad \text{in } \mathcal{R}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Because $M(t) \in \mathcal{R}[t]$ is monic of degree $k \ge 1$, Euclidean division in $\mathcal{R}[t]$ yields unique polynomials $Q(t), R(t) \in \mathcal{R}[t]$ with $R(t) = \sum_{j = 0}^{k - 1} r_j t^j$ ($r_j \in \mathcal{R}$).
\begin{enumerate}[label=(\arabic*)]
\item For each $i \in \{1, \dots, k\}$, apply the $\mathcal{R}$-algebra evaluation homomorphism $\operatorname{ev}_{s_i} : \mathcal{R}[t] \to \mathcal{R}$ sending $t \mapsto s_i$. Because $s_i^{L + 1} = 0$ in $\mathcal{R}$ (Definition~\ref{def:capped_ring}) and $(s_i - s_i) = 0$ is a factor of $M(s_i)$, evaluating $t^{L + 1} = M(t) Q(t) + R(t)$ at $t = s_i$ gives
\[
0 = s_i^{L + 1} = M(s_i) Q(s_i) + R(s_i) = \sum_{j = 0}^{k - 1} s_i^j r_j \quad \text{in } \mathcal{R}.
\]
Form the $k \times k$ Vandermonde matrix $\mathbf{W} := (s_i^j)_{1 \le i \le k,\, 0 \le j \le k - 1} \in M_{k \times k}(\mathcal{R})$ and the column vector $\mathbf{r} := (r_0, \dots, r_{k - 1})^{\mathsf{T}} \in \mathcal{R}^k$; then $\mathbf{W} \mathbf{r} = \mathbf{0}$. Multiply on the left by the classical adjugate matrix $\operatorname{adj}(\mathbf{W}) \in M_{k \times k}(\mathcal{R})$, whose entries are $(k - 1) \times (k - 1)$ cofactor determinants requiring no division in $\mathcal{R}$. By the ring identity $\operatorname{adj}(\mathbf{W}) \mathbf{W} = \det(\mathbf{W}) I_k$ and the Vandermonde determinant formula $\det(\mathbf{W}) = \prod_{1 \le i < j \le k} (s_j - s_i) = \Vand(S)$, we obtain $\Vand(S) \mathbf{r} = \mathbf{0}$ in $\mathcal{R}^k$, so $\Vand(S) r_j = 0$ for every $0 \le j < k$ and $\Vand(S) R(t) = 0$ in $\mathcal{R}[t]$.

\item In $\mathcal{R}[t]$, $(t - z) K_L(t, z) = t^{L + 1} - z^{L + 1} = t^{L + 1}$ since $z^{L + 1} = 0$ in $\mathcal{R}$. Multiplying $t^{L + 1} = (t - z) D(t) Q(t) + R(t)$ by $\Vand(z, Y) = \Vand(S)$ and applying~(1) gives
\[
(t - z) \bigl(\Vand(z, Y) K_L(t, z) - \Vand(z, Y) D(t) Q(t)\bigr) = 0 \quad \text{in } \mathcal{R}[t].
\]
Because $t$ is an uncapped polynomial indeterminate over $\mathcal{R}$ and $(t - z) \in \mathcal{R}[t]$ is monic of degree $1$, $(t - z)$ is a non-zero-divisor in $\mathcal{R}[t]$ (the leading term of a nonzero polynomial in $\mathcal{R}[t]$ cannot vanish upon multiplication by $t - z$). Canceling $(t - z)$ establishes~\eqref{eq:s2_vand_kernel}.

\item By Proposition~\ref{prop:capped_ring_semantics}(2) (extended from $\Q$ to $\mathcal{R}$), $\mathcal{R}[x] / \langle x^{L + 1} \rangle$ is free over $\mathcal{R}$ on $1, \bar{x}, \dots, \bar{x}^L$. Modulo $x^{L + 1}$, $K_L(x, z) G(x) \equiv \bigl(\sum_{j = 0}^L x^j z^{L - j}\bigr)\bigl(\sum_{i = 0}^L g_i x^i\bigr)$, whose $x^L$-coefficient selects $j = L - i$ and equals $\sum_{i = 0}^L g_i z^i \in \mathcal{R}$. Because $z^i = z^{L + 1} z^{i - L - 1} = 0$ in $\mathcal{R}$ for all $i \ge L + 1$, we have $G(z) = \sum_{i \ge 0} g_i z^i = \sum_{i = 0}^L g_i z^i = \coeff{x^L}{(K_L(x, z) G(x))}$.
\end{enumerate}
\end{proof}

\begin{theorem}[Clique Merging, Hub Spoke Omission, and Cyclic Independent-Set Omissions]\label{thm:clique_merge_and_cyclic_omissions}
Let $G = (V, E, \mathrm{ends})$ be a finite loopless multigraph failing over $\Q$ at nonnegative integer caps $a \in \N^V$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Nonadjacent pair identification reusing occupied clique edges.} Let $x, z \in V$ be distinct nonadjacent vertices ($\mu_G(x, z) = 0$) with caps $A := a_x$ and $B := a_z$, and let $Y \subseteq V \setminus \{x, z\}$ be any subset of common neighbors of $x$ and $z$ ($\mu_G(x, y) \ge 1$ and $\mu_G(z, y) \ge 1$ for all $y \in Y$; $Y = \emptyset$ allowed). Put
\[
L := \max\bigl(\{A, B\} \cup \{a_y : y \in Y\}\bigr), \qquad m := A + B - L,
\]
and assume $m \ge 0$. Form the loopless multigraph $G'$ on $V' := V \setminus \{x\}$ by:
\begin{itemize}
\item adding \emph{only missing edges} inside $Y$, so $\mu_{G'}(y, y') = \max(\mu_G(y, y'), 1)$ for distinct $y, y' \in Y$;
\item identifying $x$ into $z$ while suppressing \emph{exactly one} duplicate spoke per $y \in Y$, so $\mu_{G'}(z, y) = \mu_G(x, y) + \mu_G(z, y) - 1 \ge 1$ for $y \in Y$ and $\mu_{G'}(z, w) = \mu_G(x, w) + \mu_G(z, w)$ for $w \in V' \setminus (\{z\} \cup Y)$;
\item keeping all other edge multiplicities unchanged.
\end{itemize}
Then $G'$ fails at caps $a' \in \N^{V'}$ defined by $a'_z := m = A + B - L$ and $a'_v := a_v$ for $v \in V' \setminus \{z\}$.

\item \emph{Single-hub spoke omission (doubled-spoke and strict-cap variants).} Let $z \in V$ have cap $a_z = L \ge 0$, and let $Y \subseteq V \setminus \{z\}$ be a clique in $G$ ($\mu_G(y, y') \ge 1$ for distinct $y, y' \in Y$; $Y = \emptyset$ allowed). Assume either:
\begin{itemize}
\item \emph{(Doubled-spoke rule)} $a_y \le L$ and $\mu_G(z, y) \ge 2$ for every $y \in Y$; or
\item \emph{(Strict-cap rule)} $a_y < L$ and $\mu_G(z, y) \ge 1$ for every $y \in Y$.
\end{itemize}
Let $G_{\mathrm{rem}}$ be obtained from $G$ by removing one spoke $\{z, y\}$ for each $y \in Y$. Then $\coeff{x_z^0}{\GraphPoly_{G_{\mathrm{rem}}}} = 0$ in $R_{V \setminus \{z\}, a|_{V \setminus \{z\}}}$; equivalently, the induced multigraph $G[V \setminus \{z\}]$ fails at the reduced caps $a'' \in \Z^{V \setminus \{z\}}$ given by
\[
a''_y := a_y - \bigl(\mu_G(z, y) - 1\bigr) \quad (y \in Y), \qquad
a''_w := a_w - \mu_G(z, w) \quad \bigl(w \in (V \setminus \{z\}) \setminus Y\bigr).
\]

\item \emph{Cyclic clique omissions on an independent set.} Suppose $G = (V, E)$ is a simple graph failing at caps $a \in \N^V$, and let $Z \subseteq V$ be an independent set such that $a_i = L$ for all $i \in Z$ and $a_v \le L$ for all $v \in V \setminus Z$. For each $i \in Z$, choose an omission subset $O_i \subseteq N_G(i) \subseteq V \setminus Z$, and form the simple graph $G_{\mathrm{comp}} := G + \bigcup_{i \in Z} \binom{O_i}{2}$ obtained by completing each $O_i$ into a clique inside $V \setminus Z$. Assume every nonempty $O_i$ ($i \in Z$) satisfies at least one of:
\begin{enumerate}[label=(\roman*)]
\item $a_y < L$ for every $y \in O_i$; or
\item there exists $j \in Z \setminus \{i\}$ such that $O_i \subseteq N_G(j)$ and $O_i \cap O_j = \emptyset$.
\end{enumerate}
Then $G_{\mathrm{comp}}[V \setminus Z]$ fails at the reduced caps $\hat{a} \in \Z^{V \setminus Z}$ defined by
\[
\hat{a}_v := a_v - \bigl|\{i \in Z : v \in N_G(i) \setminus O_i\}\bigr| \qquad (v \in V \setminus Z).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
We apply Definition~\ref{def:capped_ring}, Proposition~\ref{prop:capped_ring_semantics}, and Lemma~\ref{lem:vandermonde_kernel} to each clause.
\begin{enumerate}[label=(\arabic*)]
\item Let $E_{\mathrm{miss}} := \bigl\{\{y, y'\} \in \binom{Y}{2} : \mu_G(y, y') = 0\bigr\}$ and $G_{\mathrm{aug}} := G + E_{\mathrm{miss}}$. Because $\GraphPoly_G \in \CapIdeal_a$ and $\CapIdeal_a$ is an ideal, $\GraphPoly_{G_{\mathrm{aug}}} = \bigl(\prod_{\{y, y'\} \in E_{\mathrm{miss}}} (x_y - x_{y'})\bigr) \GraphPoly_G \in \CapIdeal_a$. Put $S := \{z\} \sqcup Y$ and $W := V \setminus (\{x, z\} \cup Y)$. In $G_{\mathrm{aug}}$, $x$ has $\mu_G(x, y) \ge 1$ edges to each $y \in Y$ (contributing one factor of $D(x_x) := \prod_{y \in Y} (x_x - x_y)$ and $\mu_G(x, y) - 1$ remaining spokes), $z$ has $\mu_G(z, y) \ge 1$ edges to each $y \in Y$, and each $\{y, y'\} \in \binom{Y}{2}$ has multiplicity $\max(\mu_G(y, y'), 1) = 1 + \max(\mu_G(y, y') - 1, 0)$ (so one copy per pair inside $S$ assembles $\Vand(x_z, x_Y)$). Factoring out $D(x_x) \Vand(x_z, x_Y)$ in $\Q[x_V]$ gives
\[
\GraphPoly_{G_{\mathrm{aug}}}(x_V) = \pm D(x_x) \Vand(x_z, x_Y) H(x_x, x_z, x_Y, x_W),
\]
where identifying $x_x \mapsto x_z$ in $\Vand(x_z, x_Y) H$ produces multiplicity $1 + (\mu_G(x, y) - 1) + (\mu_G(z, y) - 1) = \mu_G(x, y) + \mu_G(z, y) - 1$ on $\{z, y\}$ ($y \in Y$), $\mu_G(x, w) + \mu_G(z, w)$ on $\{z, w\}$ ($w \in W$), $\max(\mu_G(y, y'), 1)$ on $\{y, y'\} \in \binom{Y}{2}$, and $\mu_G$ elsewhere; hence $\Vand(x_z, x_Y) H(x_z, x_z, x_Y, x_W) = \pm \GraphPoly_{G'}(x_{V'})$ in $\Q[x_{V'}]$.

Now shift $\{x, z\} \sqcup Y$ to uniform cap $L$ via $s \in \N^V$ defined by $s_x := L - A \ge 0$, $s_z := L - B \ge 0$, $s_y := L - a_y \ge 0$ ($y \in Y$), and $s_w := 0$ ($w \in W$), so $\tilde{a} := a + s$ equals $L$ on $\{x, z\} \sqcup Y$ and $a_w$ on $W$. Put $\mathcal{R} := R_{V', \tilde{a}|_{V'}}$, so $R_{V, \tilde{a}} \cong \mathcal{R}[x_x] / \langle x_x^{L + 1} \rangle$. By Proposition~\ref{prop:capped_ring_semantics}(3), $\GraphPoly_{G_{\mathrm{aug}}} \in \CapIdeal_a$ implies
\[
\begin{aligned}
D(x_x) \Vand(x_z, x_Y) F(x_x) &= 0 \quad \text{in } \mathcal{R}[x_x] / \langle x_x^{L + 1} \rangle, \\
F(x_x) &:= x_x^{L - A} x_z^{L - B} \Bigl(\prod_{y \in Y} x_y^{L - a_y}\Bigr) H(x_x, x_z, x_Y, x_W).
\end{aligned}
\]
Specializing~\eqref{eq:s2_vand_kernel} of Lemma~\ref{lem:vandermonde_kernel}(2) at $t = x_x \in \mathcal{R}[x_x] / \langle x_x^{L + 1} \rangle$ and multiplying by $F(x_x)$ gives
\[
K_L(x_x, x_z) \Vand(x_z, x_Y) F(x_x) = Q(x_x) \bigl(D(x_x) \Vand(x_z, x_Y) F(x_x)\bigr) = 0 \quad \text{in } \mathcal{R}[x_x] / \langle x_x^{L + 1} \rangle.
\]
Extracting $\coeff{x_x^L}{(\cdot)}$ via Lemma~\ref{lem:vandermonde_kernel}(3) with $G(x_x) := \Vand(x_z, x_Y) F(x_x)$ yields in $\mathcal{R} = R_{V', \tilde{a}|_{V'}}$:
\[
0 = \Vand(x_z, x_Y) F(x_z) = \pm x_z^{L - m} \Bigl(\prod_{y \in Y} x_y^{L - a_y}\Bigr) \GraphPoly_{G'}(x_{V'}),
\]
using $2L - A - B = L - m \ge 0$ (as $m = A + B - L \le \min(A, B) \le L$). Because the shift $s' \in \N^{V'}$ with $s'_z = L - m$, $s'_y = L - a_y$ ($y \in Y$), $s'_w = 0$ ($w \in W$) satisfies $a' + s' = \tilde{a}|_{V'}$, Proposition~\ref{prop:capped_ring_semantics}(3) gives $\GraphPoly_{G'} \in \CapIdeal_{a'}$.

\item If $Y = \emptyset$, then $G_{\mathrm{rem}} = G$ and $\GraphPoly_G = 0$ in $R_{V, a} \cong R_{V \setminus \{z\}, a|_{V \setminus \{z\}}}[x_z] / \langle x_z^{L + 1} \rangle$ immediately forces $\coeff{x_z^0}{\GraphPoly_G} = 0$ in $R_{V \setminus \{z\}, a|_{V \setminus \{z\}}}$. Assume $Y \neq \emptyset$ and write $\GraphPoly_G = \pm D(x_z) \GraphPoly_{G_{\mathrm{rem}}}$ where $D(t) = \prod_{y \in Y} (t - x_y)$.
\begin{itemize}
\item \emph{Doubled-spoke case ($a_y \le L$, $\mu_G(z, y) \ge 2$ on $Y$).} In $G_{\mathrm{rem}}$, $z$ still has $\mu_G(z, y) - 1 \ge 1$ spokes to every $y \in Y$ and $Y$ is a clique, so $\GraphPoly_{G_{\mathrm{rem}}} = \pm \Vand(x_z, x_Y) H_0$. Shift each $y \in Y$ by $L - a_y \ge 0$ to form $\tilde{a}$ with $\tilde{a}_z = \tilde{a}_y = L$ ($y \in Y$) and $\tilde{a}_w = a_w$ ($w \notin \{z\} \cup Y$), put $\mathcal{R}' := R_{V \setminus \{z\}, \tilde{a}|_{V \setminus \{z\}}}$ and $\mathcal{R} := R_{V, \tilde{a}} \cong \mathcal{R}'[x_z] / \langle x_z^{L + 1} \rangle$, and set $F_0 := \bigl(\prod_{y \in Y} x_y^{L - a_y}\bigr) H_0$. By Proposition~\ref{prop:capped_ring_semantics}(3), $D(x_z) \Vand(x_z, x_Y) F_0 = 0$ in $\mathcal{R}$. Evaluating~\eqref{eq:s2_vand_kernel} of Lemma~\ref{lem:vandermonde_kernel}(2) at $t = x_z \in \mathcal{R}$ (where $K_L(x_z, x_z) = \sum_{j = 0}^L x_z^L = (L + 1) x_z^L$) and multiplying by $F_0$ yields
\[
(L + 1) x_z^L \Vand(x_z, x_Y) F_0 = \Vand(x_z, x_Y) K_L(x_z, x_z) F_0 = Q(x_z) \bigl(D(x_z) \Vand(x_z, x_Y) F_0\bigr) = 0 \quad \text{in } \mathcal{R}.
\]
Because $\operatorname{char}\Q = 0$ and $L + 1 \ge 1$, $L + 1 \in \Q^\times$ is invertible, giving $x_z^L \Vand(x_z, x_Y) F_0 = 0$ in $\mathcal{R}'[x_z] / \langle x_z^{L + 1} \rangle$. Since $x_z^{L + i} = 0$ for all $i \ge 1$, extracting $\coeff{x_z^L}{(\cdot)}$ gives
\[
0 = \coeff{x_z^0}{\bigl(\Vand(x_z, x_Y) F_0\bigr)} = \pm \Bigl(\prod_{y \in Y} x_y^{L - a_y}\Bigr) \coeff{x_z^0}{\GraphPoly_{G_{\mathrm{rem}}}} \quad \text{in } \mathcal{R}',
\]
and unshifting $Y$ by $L - a_y$ via Proposition~\ref{prop:capped_ring_semantics}(3) gives $\coeff{x_z^0}{\GraphPoly_{G_{\mathrm{rem}}}} = 0$ in $R_{V \setminus \{z\}, a|_{V \setminus \{z\}}}$.
\item \emph{Strict-cap case ($a_y \le L - 1$, $\mu_G(z, y) \ge 1$ on $Y$; note $Y \neq \emptyset \implies L \ge 1$).} Since $Y$ is a clique in $G_{\mathrm{rem}}$, $\GraphPoly_{G_{\mathrm{rem}}} = \pm \Vand(x_Y) H_1$. Shift each $y \in Y$ by $(L - 1) - a_y \ge 0$ to uniform cap $L - 1$ on $Y$ (leaving $a_w$ unchanged off $Y \cup \{z\}$), forming $\mathcal{R}'' := R_{V \setminus \{z\}, \tilde{a}'}$ in which $x_y^L = 0$ for all $y \in Y$. Applying Lemma~\ref{lem:vandermonde_kernel}(1) at uniform cap $L - 1$ on $S = Y$ to Euclidean division $t^L = D(t) \tilde{Q}(t) + \tilde{R}(t)$ in $\mathcal{R}''[t]$ gives $\Vand(x_Y) \tilde{R}(t) = 0$, hence $\Vand(x_Y) t^L = \Vand(x_Y) D(t) \tilde{Q}(t)$ in $\mathcal{R}''[t]$. With $F_1 := \bigl(\prod_{y \in Y} x_y^{(L - 1) - a_y}\bigr) H_1$, Proposition~\ref{prop:capped_ring_semantics}(3) gives $D(x_z) \Vand(x_Y) F_1 = 0$ in $\mathcal{R}''[x_z] / \langle x_z^{L + 1} \rangle$, so substituting $t = x_z$ yields $x_z^L \Vand(x_Y) F_1 = \tilde{Q}(x_z)(D(x_z) \Vand(x_Y) F_1) = 0$. Extracting $\coeff{x_z^L}{(\cdot)}$ gives $\coeff{x_z^0}{(\Vand(x_Y) F_1)} = 0$ in $\mathcal{R}''$, and unshifting $Y$ via Proposition~\ref{prop:capped_ring_semantics}(3) gives $\coeff{x_z^0}{\GraphPoly_{G_{\mathrm{rem}}}} = 0$ in $R_{V \setminus \{z\}, a|_{V \setminus \{z\}}}$.
\end{itemize}
By Proposition~\ref{prop:capped_ring_semantics}(4) applied to $B = \{z\}$ in $G_{\mathrm{rem}}$ (where $\mu_{G_{\mathrm{rem}}}(z, v) = a_v - a''_v$), $\coeff{x_z^0}{\GraphPoly_{G_{\mathrm{rem}}}} = 0$ in $R_{V \setminus \{z\}, a|_{V \setminus \{z\}}}$ is equivalent to $G[V \setminus \{z\}]$ failing at caps $a''$.

\item Replace $G$ by $G_{\mathrm{comp}}$, which fails at $a$ because $\CapIdeal_a$ is an ideal and remains a simple graph with $Z$ independent and $N_{G_{\mathrm{comp}}}(i) = N_G(i)$ for all $i \in Z$ (all completion edges lie inside $V \setminus Z$). We induct strongly on $|Z|$. If $|Z| = 0$, the claim is tautological. Assume $|Z| \ge 1$; if $a_v < 0$ for some $v \in V \setminus Z$, failure at $\hat{a} \le a|_{V \setminus Z}$ holds automatically, so assume $0 \le a_v \le L$ on $V \setminus Z$.
\begin{itemize}
\item \emph{Case 3a: Some $i \in Z$ has $O_i = \emptyset$ or satisfies~(i) ($a_y < L$ on $O_i$).} Apply~(2) (strict-cap rule, or $Y = \emptyset$) at hub $z = i$ with clique $Y = O_i$: deleting $i$ leaves $G_{\mathrm{comp}}[(Z \setminus \{i\}) \sqcup (V \setminus Z)]$ failing with caps $L$ on $Z \setminus \{i\}$ and updated caps $a^{(1)}_v := a_v - \mathbf{1}_{v \in N_G(i) \setminus O_i} \le a_v \le L$ on $V \setminus Z$. Every remaining $i' \in Z \setminus \{i\}$ with $O_{i'} \neq \emptyset$ still satisfies~(i) or~(ii) relative to $Z \setminus \{i\}$ and $a^{(1)}$: if $O_{i'}$ satisfied~(i), $a^{(1)}_y \le a_y < L$ preserves~(i); if $O_{i'}$ satisfied~(ii) with witness $j \in Z \setminus \{i'\}$, either $j \neq i$ (remaining in $Z \setminus \{i\}$) or $j = i$, in which case $O_{i'} \subseteq N_G(i) \setminus O_i$ causes every $y \in O_{i'}$ to drop to $a^{(1)}_y = a_y - 1 < L$, so $O_{i'}$ now satisfies~(i). Applying the induction hypothesis to $Z \setminus \{i\}$ yields failure at $\hat{a}$.
\item \emph{Case 3b: No $i \in Z$ falls under Case~3a.} Then for every $i \in Z$, $O_i \neq \emptyset$ and~(ii) provides a witness $\sigma(i) \in Z \setminus \{i\}$ with $O_i \subseteq N_G(\sigma(i)) \setminus O_{\sigma(i)}$. Since $Z$ is finite and nonempty, iterating $\sigma$ yields a simple directed cycle $C = (i_0 \to i_1 \to \dots \to i_{r - 1} \to i_0)$ ($r \ge 2$) of distinct vertices in $Z$ with $O_{i_q} \subseteq N_G(i_{q + 1}) \setminus O_{i_{q + 1}}$ for all $q \in \Z / r\Z$.

Hold $O_{i_0}$ in reserve, put $o^{(r)} := i_0$, and for $t = r - 1, r - 2, \dots, 1$ successively apply~(1) to merge the nonadjacent pair $x = i_t$ and $z = o^{(t + 1)}$ (representing $\{i_0, i_{r - 1}, \dots, i_{t + 1}\} \subseteq Z$, nonadjacent to $i_t$ since $Z$ is independent) with common-neighbor set $Y = O_{i_t}$: indeed $\mu(i_t, y) = 1$ since $O_{i_t} \subseteq N_G(i_t)$, while $y \in O_{i_t} \subseteq N_G(i_{t + 1})$ and $i_{t + 1} \in \{i_0, i_{r - 1}, \dots, i_{t + 1}\}$ ensure $\mu(o^{(t + 1)}, y) \ge 1$ (merging vertices preserves $\mu \ge 1$ to every neighbor of any merged constituent because at most one duplicate spoke is suppressed when both endpoints have $\mu \ge 1$). At each step $t$, both $i_t$ and $o^{(t + 1)}$ have cap $L$ and $a_y \le L$ on $O_{i_t}$, so the merged cap is $L + L - L = L$, and because $O_{i_t}$ is already a clique in $G_{\mathrm{comp}}[V \setminus Z]$, zero edges are added on $V \setminus Z$.

After step $t = 1$, $C$ has been merged into one hub $o^{(1)}$ of cap $L$ whose spoke multiplicity to any $v \in V \setminus Z$ is
\[
\mu\bigl(o^{(1)}, v\bigr) = \mathbf{1}_{v \in N_G(i_0)} + \sum_{t = 1}^{r - 1} \mathbf{1}_{v \in N_G(i_t) \setminus O_{i_t}}.
\]
For every $y \in O_{i_0}$, $\mathbf{1}_{y \in N_G(i_0)} = 1$ and $\mathbf{1}_{y \in N_G(i_1) \setminus O_{i_1}} = 1$ (as $r \ge 2$ and $O_{i_0} \subseteq N_G(i_1) \setminus O_{i_1}$), so $\mu(o^{(1)}, y) \ge 2$. Applying the doubled-spoke rule of~(2) at hub $z = o^{(1)}$ (cap $L$) with clique $Y = O_{i_0}$ ($a_y \le L$) deletes $o^{(1)}$ and decrements each $v \in V \setminus Z$ by $\mu(o^{(1)}, v) - \mathbf{1}_{v \in O_{i_0}} = \sum_{q = 0}^{r - 1} \mathbf{1}_{v \in N_G(i_q) \setminus O_{i_q}}$. Any $i' \in Z \setminus C$ whose witness $\sigma(i')$ belonged to $C$ had every $y \in O_{i'} \subseteq N_G(\sigma(i')) \setminus O_{\sigma(i')}$ decremented to $< L$, so $O_{i'}$ now satisfies~(i). Since $|Z \setminus C| = |Z| - r < |Z|$, strong induction completes the proof.
\end{itemize}
\end{enumerate}
\end{proof}

\begin{theorem}[Inverse-Series Annihilation and Uncapped Shift Identity for a One-Short Patch]\label{thm:short_patch_annihilation_and_shifts}
Let $H = (V, E)$ be a finite simple graph failing over $\Q$ at caps $a \in \N^V$ such that $b_v := d_H(v) - a_v \ge 1$ for all $v \in V$. Suppose $W \subseteq V$ is nonempty, $i \in W$, and $\GraphPoly_{H[W]}$ admits a row $\theta = b|_W - e_i + t$ ($\coeff{x_W^\theta}{\GraphPoly_{H[W]}} \neq 0$) where $t \in \N^W$ satisfies $t_i = 0$ (so $\theta_i = b_i - 1$ and $\theta_j = b_j + t_j \ge b_j$ for all $j \in W \setminus \{i\}$). Put
\[
B := V \setminus W, \quad N := N_H(i) \cap B, \quad k := a_i + 1, \quad r := d_W(i) - b_i + 1, \quad g := |N| = k - r, \quad Q := \GraphPoly_{H[B]},
\]
and let $h_s(N) := \coeff{z^s}{\prod_{u \in N} (1 - x_u z)^{-1}} = \sum_{\gamma \in \N^N,\, |\gamma| = s} x_N^\gamma \in \Q[x_B]$ denote the degree-$s$ complete homogeneous symmetric polynomial on $N$ ($h_0(N) = 1$, $h_s(\emptyset) = 0$ for $s \ge 1$). Then:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Capped inverse-series annihilation.} One has $0 \le r \le k$, and in $R_{B, a|_B}$,
\begin{equation}\label{eq:s2_patch_ann}
Q \cdot h_s(N) = 0 \quad \text{in } R_{B, a|_B} \quad \text{for every integer } s > r.
\end{equation}
In particular, $x_u^{a_i + 1} Q = 0$ in $R_{B, a|_B}$ for every $u \in N$, and $h_{a_i}(x_u, x_w) Q = \bigl(\sum_{m = 0}^{a_i} x_u^m x_w^{a_i - m}\bigr) Q = 0$ in $R_{B, a|_B}$ for every pair of distinct vertices $u, w \in N$.
\item \emph{Uncapped translation binomial shift identity.} Assume further that $g = |N| > 0$ (so $r < k$) and that $Q = \GraphPoly_{H[B]}$ admits a row $\eta \in \mathcal{B}_{a|_B}$ ($\coeff{x_B^\eta}{Q} \neq 0$) satisfying $a_u - \eta_u \ge r$ for every $u \in B$. Define $\beta \in \N^V$ by $\beta_i := k = a_i + 1$, $\beta_j := a_j - t_j$ for $j \in W \setminus \{i\}$, and $\beta|_B := \eta$, and write $c(\gamma) := \coeff{x^\gamma}{\GraphPoly_H}$ for $\gamma \in \N^V$. Then $c(\beta) = \pm \bigl(\coeff{x_W^\theta}{\GraphPoly_{H[W]}}\bigr)\bigl(\coeff{x_B^\eta}{Q}\bigr) \neq 0$, and for every integer $q$ with $r < q \le k$,
\begin{equation}\label{eq:s2_patch_shift}
\sum_{\substack{n \in \N^B \\ |n| = q}} c(\beta - q e_i + n) \prod_{u \in B} \binom{\eta_u + n_u}{n_u} = (-1)^{q - r} \binom{k}{q} \binom{q - 1}{r} c(\beta).
\end{equation}
In particular, at $q = r + 1$, there exists at least one vertex $u_0 \in B$ of exact slack $a_{u_0} - \eta_{u_0} = r$ such that $c\bigl(\beta - (r + 1) e_i + (r + 1) e_{u_0}\bigr)$ is nonzero and has sign opposite to $c(\beta)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Since $\coeff{x_W^\theta}{\GraphPoly_{H[W]}} \neq 0$, Proposition~\ref{prop:capped_ring_semantics}(1) gives $|\theta| = e_H(W)$ and $0 \le \theta_w \le d_W(w)$ for all $w \in W$. Hence $r = d_W(i) - (b_i - 1) = d_W(i) - \theta_i \ge 0$, $g = |N| = d_H(i) - d_W(i) = (a_i + b_i) - (r + b_i - 1) = a_i + 1 - r = k - r \ge 0$ (so $0 \le r \le k$), and for each $j \in W \setminus \{i\}$, $b_j + t_j = \theta_j \le d_W(j) \le d_H(j) = a_j + b_j$ implies $0 \le a_j - t_j \le a_j$.

\begin{enumerate}[label=(\arabic*)]
\item Write $X := x_i$ and factor $\GraphPoly_H$ across $V = (W \setminus \{i\}) \sqcup \{i\} \sqcup B$ (orienting cut edges from $W$ to $B$ as $(x_w - x_u)$ and absorbing the global orientation sign $\varepsilon \in \{\pm 1\}$ of Proposition~\ref{prop:capped_ring_semantics}(1)):
\[
\GraphPoly_H(x_V) = Q(x_B) \Bigl(\prod_{u \in N} (X - x_u)\Bigr) M(x_{W \setminus \{i\}}, X, x_B),
\]
where $M := \varepsilon \, \GraphPoly_{H[W]}(x_{W \setminus \{i\}}, X) \prod_{j \in W \setminus \{i\}} \prod_{u \in N_B(j)} (x_j - x_u)$ is homogeneous of total degree $e_H(W) + e_H(W \setminus \{i\}, B)$. Summing $a_w + b_w = d_H(w) = d_W(w) + d_B(w)$ over $w \in W$ gives $a(W) + b(W) = 2 e_H(W) + e_H(W, B)$, while summing $\theta_w$ over $w \in W$ gives $e_H(W) = b(W) - 1 + |t|$. Eliminating $b(W)$ yields $e_H(W) + e_H(W, B) = a(W) + 1 - |t|$; subtracting $g = e_H(\{i\}, B) = a_i + 1 - r$ leaves $\deg(M) = \sum_{j \in W \setminus \{i\}} (a_j - t_j) + r$. Extracting $\prod_{j \in W \setminus \{i\}} x_j^{a_j - t_j}$ from $\GraphPoly_H$ in $\Q[x_V]$ therefore gives
\begin{equation}\label{eq:s2_patch_extract}
\Phi(X, x_B) := \coeff{\prod_{j \in W \setminus \{i\}} x_j^{a_j - t_j}}{\GraphPoly_H}
= Q(x_B) \Bigl(\prod_{u \in N} (X - x_u)\Bigr) \sum_{s = 0}^r X^{r - s} A_s(x_B) \in \Q[x_B, X],
\end{equation}
where each $A_s(x_B) \in \Q[x_B]$ is homogeneous of degree $s$. Setting $x_B = 0$ in $M$ turns $\prod_{u \in N_B(j)} (x_j - 0)$ into $x_j^{d_B(j)}$; since $(a_j - t_j) - d_B(j) = (d_H(j) - b_j - t_j) - d_B(j) = d_W(j) - \theta_j$ and $r = d_W(i) - \theta_i$, we have $A_0 = \varepsilon \, \coeff{x_W^{d_W - \theta}}{\GraphPoly_{H[W]}}$. In the Laurent ring $\Q[x_w^{\pm 1} : w \in W]$, $\bigl(\prod_{w \in W} x_w^{d_W(w)}\bigr) \GraphPoly_{H[W]}(x_W^{-1}) = \prod_{uw \in E(H[W])} x_u x_w (x_u^{-1} - x_w^{-1}) = (-1)^{e_H(W)} \GraphPoly_{H[W]}(x_W)$, so $\coeff{x_W^{d_W - \theta}}{\GraphPoly_{H[W]}} = (-1)^{e_H(W)} \coeff{x_W^\theta}{\GraphPoly_{H[W]}}$ and hence $A_0 = \varepsilon (-1)^{e_H(W)} \coeff{x_W^\theta}{\GraphPoly_{H[W]}} \in \Q^\times$.

Reduce~\eqref{eq:s2_patch_extract} modulo $\CapIdeal_{a|_B}$ into $R_{B, a|_B}[X]$, where $\deg_X \Phi = g + r = k = a_i + 1$. Because $\GraphPoly_H \in \CapIdeal_a$ (Definition~\ref{def:capped_ring}) and $0 \le a_j - t_j \le a_j$ for all $j \in W \setminus \{i\}$, Proposition~\ref{prop:capped_ring_semantics}(2) forces $\coeff{X^m}{\Phi(X, x_B)} = 0$ in $R_{B, a|_B}$ for all $0 \le m \le a_i = k - 1$. Only the $X^k$-term $A_0 Q$ survives:
\[
Q \Bigl(\prod_{u \in N} (X - x_u)\Bigr) \Bigl(\sum_{s = 0}^r X^{r - s} A_s(x_B)\Bigr) = A_0 Q \, X^k \quad \text{in } R_{B, a|_B}[X].
\]
Reversing $X$ at degree $k$ ($X \mapsto z^{-1}$ multiplied by $z^k$) gives in $R_{B, a|_B}[z] \subseteq R_{B, a|_B}[[z]]$:
\[
Q \Bigl(\prod_{u \in N} (1 - x_u z)\Bigr) \Bigl(\sum_{s = 0}^r A_s(x_B) z^s\Bigr) = A_0 Q.
\]
Since $A_0 \in \Q^\times$ and $\prod_{u \in N} (1 - x_u z)$ has constant term $1$, multiplying in $R_{B, a|_B}[[z]]$ by $A_0^{-1} \prod_{u \in N} (1 - x_u z)^{-1} = A_0^{-1} \sum_{s = 0}^\infty h_s(N) z^s$ yields $\sum_{s = 0}^\infty Q h_s(N) z^s = A_0^{-1} \sum_{s = 0}^r Q A_s(x_B) z^s$; comparing coefficients of $z^s$ proves~\eqref{eq:s2_patch_ann}. Multiplying that power-series identity by $\prod_{u' \in N \setminus \{u\}} (1 - x_{u'} z)$ (degree $g - 1 = a_i - r$) gives $\sum_{s = 0}^\infty Q x_u^s z^s$ of degree $\le a_i$, whose $z^{a_i + 1}$-coefficient gives $x_u^{a_i + 1} Q = 0$; multiplying instead by $\prod_{u' \in N \setminus \{u, w\}} (1 - x_{u'} z)$ (degree $g - 2 = a_i - 1 - r$) gives $\sum_{s = 0}^\infty Q h_s(x_u, x_w) z^s$ of degree $\le a_i - 1$, whose $z^{a_i}$-coefficient gives $h_{a_i}(x_u, x_w) Q = 0$.

\item From~\eqref{eq:s2_patch_extract}, $c(\beta) = \coeff{x_B^\eta X^k}{\Phi(X, x_B)} = A_0 \, \coeff{x_B^\eta}{Q} \neq 0$, and Proposition~\ref{prop:capped_ring_semantics}(1) gives $|\eta| = e_H(B)$. Apply the uncapped $\Q$-algebra homomorphism $\tau_z : \Q[x_B, X] \to \Q[x_B, X, z]$ sending $x_u \mapsto x_u + z$ ($u \in B$) and $X \mapsto X$, and extract $\coeff{x_B^\eta X^{k - q} z^q}{\tau_z(\Phi)}$ for $0 \le q \le k$:
\begin{itemize}
\item Expanding $\Phi(X, x_B) = \sum_{q = 0}^k \sum_{\mu \in \N^B} c(\beta - q e_i - \eta + \mu) X^{k - q} x_B^\mu$ under $x_u \mapsto x_u + z$, a term contributes $x_B^\eta z^q$ precisely when $\mu = \eta + n$ with $n \in \N^B$ and $|n| = q$, giving the left-hand side of~\eqref{eq:s2_patch_shift}.
\item On the right-hand side of~\eqref{eq:s2_patch_extract}, every difference $(x_u + z) - (x_w + z) = x_u - x_w$ is translation-invariant, so $\tau_z(Q(x_B)) = Q(x_B)$. Since $Q(x_B)$ is already homogeneous of $x_B$-degree $e_H(B) = |\eta|$ and all other factors have nonnegative $x_B$-degrees, extracting $x_B^\eta$ takes $\coeff{x_B^\eta}{Q}$ from $Q(x_B)$ and evaluates $x_B = 0$ in the remaining factors, where $\prod_{u \in N} (X - z - 0) = (X - z)^g$ and $A_s(\mathbf{1}_B z) = A_s(\mathbf{1}_B) z^s$. Hence $\coeff{x_B^\eta X^{k - q} z^q}{\tau_z(\Phi)} = \bigl(\coeff{x_B^\eta}{Q}\bigr) \cdot \coeff{w^q}{D(w)}$, where $D(w) := (1 - w)^g \sum_{s = 0}^r A_s(\mathbf{1}_B) w^s \in \Q[w]$.
\end{itemize}
For every $q \in \{1, \dots, r\}$ and $n \in \N^B$ with $|n| = q \le r$, the multi-index $\gamma := \beta - q e_i + n$ has $\gamma_i = k - q = a_i + 1 - q \in [g, a_i] \subseteq [0, a_i]$ (as $g > 0$), $\gamma_j = a_j - t_j \in [0, a_j]$ ($j \in W \setminus \{i\}$), and $\gamma_u = \eta_u + n_u \le \eta_u + r \le a_u$ ($u \in B$), so $\gamma \in \mathcal{B}_a$ and $c(\gamma) = 0$ by Proposition~\ref{prop:capped_ring_semantics}(2). Dividing by $\coeff{x_B^\eta}{Q} \neq 0$ gives $\coeff{w^q}{D(w)} = 0$ for $1 \le q \le r$, while $\coeff{w^0}{D(w)} = A_0$. Thus $D(w) \equiv A_0 \pmod{w^{r + 1}}$, uniquely fixing $\sum_{s = 0}^r A_s(\mathbf{1}_B) w^s = A_0 \sum_{s = 0}^r \binom{g + s - 1}{s} w^s$. Put $\tilde{D}(w) := A_0^{-1} D(w) = (1 - w)^g \sum_{s = 0}^r \binom{g + s - 1}{s} w^s$. Differentiating via $s \binom{g + s - 1}{s} = g \binom{g + s - 1}{s - 1}$ and $\binom{g + s}{s} - \binom{g + s - 1}{s - 1} = \binom{g + s - 1}{s}$ telescopes all powers below $w^r$:
\[
\tilde{D}'(w) = -g \binom{g + r}{r} w^r (1 - w)^{g - 1} = -k \binom{k - 1}{r} \sum_{m = 0}^{g - 1} (-1)^m \binom{g - 1}{m} w^{r + m},
\]
using $g + r = k$ and $g \binom{k}{r} = k \binom{k - 1}{r}$. Integrating term-by-term for $q = r + 1 + m \in \{r + 1, \dots, k\}$ gives $\coeff{w^q}{\tilde{D}(w)} = -\frac{k}{q} \binom{k - 1}{r} (-1)^{q - r - 1} \binom{k - r - 1}{q - r - 1} = (-1)^{q - r} \binom{k}{q} \binom{q - 1}{r}$; multiplying by $A_0 \coeff{x_B^\eta}{Q} = c(\beta)$ proves~\eqref{eq:s2_patch_shift}. At $q = r + 1$, every $n \in \N^B$ of sum $r + 1$ satisfies $\eta + n \in \mathcal{B}_{a|_B}$ (forcing $c(\beta - (r + 1)e_i + n) = 0$) except when $n = (r + 1) e_{u_0}$ is supported on a single vertex $u_0 \in B$ with $a_{u_0} - \eta_{u_0} = r$; since the right-hand side of~\eqref{eq:s2_patch_shift} is $-\binom{k}{r + 1} c(\beta) \neq 0$ and all binomial weights $\binom{\eta_u + n_u}{n_u}$ are positive, at least one such $u_0$ has $c(\beta - (r + 1)e_i + (r + 1)e_{u_0})$ nonzero of sign opposite to $c(\beta)$.
\end{enumerate}
\end{proof}

\begin{lemma}[Reciprocal Variable Reversal and Forced-Cut Gluing]\label{lem:reciprocal_reversal}
Let $G = (V, E)$ be a finite simple graph.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Reciprocal variable inversion.} For every subset $A \subseteq V$ with internal degree vector $d_A(u) := d_{G[A]}(u)$ ($u \in A$) and every $\alpha \in \N^A$ with $0 \le \alpha_u \le d_A(u)$ for all $u \in A$ (noting $\coeff{x_A^\alpha}{\GraphPoly_{G[A]}} = 0$ if $\alpha_{u_0} > d_A(u_0)$ for some $u_0 \in A$),
\[
\coeff{x_A^{d_A - \alpha}}{\GraphPoly_{G[A]}} = (-1)^{e_G(A)} \coeff{x_A^\alpha}{\GraphPoly_{G[A]}}.
\]
\item \emph{Maximal-degree forced-cut gluing.} Let $a \in \Z^V$ be integer caps with demands $b_v := d_G(v) - a_v$ ($v \in V$), let $A \subseteq V$, put $R := V \setminus A$, and assume $G[R]$ survives at inherited caps $a|_R$ (automatic when $R = \emptyset$).
\begin{enumerate}[label=(\alph*)]
\item If $G[A]$ survives at reduced caps $a'_u := a_u - d_R(u)$ ($u \in A$), then $G$ survives at caps $a$.
\item If $A \neq \emptyset$ and $A$ pays $b|_A$, then $a_u \ge 0$ for all $u \in A$ and $G$ survives at caps $a$.
\end{enumerate}
\item \emph{Proper-survival nonpayment criterion.} If $G$ fails at caps $a \in \N^V$ and every proper induced subgraph $G[Z]$ ($Z \subsetneq V$) survives at inherited caps $a|_Z$, then $b_v = d_G(v) - a_v \ge 1$ for every $v \in V$ and no nonempty subset $A \subseteq V$ pays $b$. Conversely, if $V \neq \emptyset$, $a \in \N^V$, and no nonempty subset $A \subseteq V$ pays $b = d_G - a$, then $G$ fails at caps $a$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use Definition~\ref{def:graph_polynomial}, Definition~\ref{def:capped_ring}, and Proposition~\ref{prop:capped_ring_semantics}.
\begin{enumerate}[label=(\arabic*)]
\item In the Laurent polynomial ring $\Q[x_u^{\pm 1} : u \in A]$, substituting $x_u \mapsto x_u^{-1}$ transforms each factor $(x_u - x_w)$ via $x_u x_w (x_u^{-1} - x_w^{-1}) = -(x_u - x_w)$. Since $\prod_{uw \in E(G[A])} (x_u x_w) = \prod_{u \in A} x_u^{d_A(u)}$, we obtain $\bigl(\prod_{u \in A} x_u^{d_A(u)}\bigr) \GraphPoly_{G[A]}(x_A^{-1}) = (-1)^{e_G(A)} \GraphPoly_{G[A]}(x_A)$ in $\Q[x_A]$; extracting $\coeff{x_A^{d_A - \alpha}}{(\cdot)}$ proves the identity.

\item Choose $\eta \in \mathcal{B}_{a|_R}$ with $\coeff{x_R^\eta}{\GraphPoly_{G[R]}} \neq 0$ (Proposition~\ref{prop:capped_ring_semantics}(2); for $R = \emptyset$, $\eta = 0$ and $\GraphPoly_\emptyset = 1$).
\begin{enumerate}[label=(\alph*)]
\item If $G[A]$ survives at $a'$, then $a' \in \N^A$ and there exists $\tilde{\gamma} \in \mathcal{B}_{a'}$ with $\coeff{x_A^{\tilde{\gamma}}}{\GraphPoly_{G[A]}} \neq 0$ and $|\tilde{\gamma}| = e_G(A)$ (Proposition~\ref{prop:capped_ring_semantics}(1)). Set $\gamma_u := \tilde{\gamma}_u + d_R(u) \le a'_u + d_R(u) = a_u$ for $u \in A$ and $\gamma|_R := \eta$.
\item If $A \neq \emptyset$ pays $b|_A$, choose a row $\theta \in \N^A$ of $\GraphPoly_{G[A]}$ with $b_u \le \theta_u \le d_A(u)$ on $A$ and $|\theta| = e_G(A)$. By~(1), $\tilde{\gamma} := d_A - \theta \in \N^A$ satisfies $\coeff{x_A^{\tilde{\gamma}}}{\GraphPoly_{G[A]}} = (-1)^{e_G(A)} \coeff{x_A^\theta}{\GraphPoly_{G[A]}} \neq 0$ and $|\tilde{\gamma}| = 2 e_G(A) - e_G(A) = e_G(A)$. Set $\gamma_u := \tilde{\gamma}_u + d_R(u) = d_G(u) - \theta_u \le d_G(u) - b_u = a_u$ for $u \in A$ (in particular $a_u \ge \gamma_u \ge 0$) and $\gamma|_R := \eta$.
\end{enumerate}
In both cases, $\gamma \in \mathcal{B}_a$ and $\sum_{u \in A} \gamma_u = e_G(A) + e_G(A, R)$. Orienting cut edges from $A$ to $R$ gives $\GraphPoly_G(x_A, x_R) = \pm \GraphPoly_{G[A]}(x_A) \GraphPoly_{G[R]}(x_R) \prod_{uw \in E_G(A, R),\, u \in A} (x_u - x_w)$ (Proposition~\ref{prop:capped_ring_semantics}(1)). Because $\GraphPoly_{G[A]}(x_A)$ is homogeneous of $x_A$-degree $e_G(A)$, $\GraphPoly_{G[R]}(x_R)$ has $x_A$-degree $0$, and there are $e_G(A, R)$ cut factors each of $x_A$-degree at most $1$, achieving total $x_A$-degree $e_G(A) + e_G(A, R)$ forces every cut factor $(x_u - x_w)$ to select $+x_u$ (contributing $\prod_{u \in A} x_u^{d_R(u)}$ and zero $x_R$-degree). Thus $\coeff{x^\gamma}{\GraphPoly_G} = \pm \bigl(\coeff{x_A^{\tilde{\gamma}}}{\GraphPoly_{G[A]}}\bigr)\bigl(\coeff{x_R^\eta}{\GraphPoly_{G[R]}}\bigr) \neq 0$, so $G$ survives at $a$ by Proposition~\ref{prop:capped_ring_semantics}(2).

\item If $G$ fails at $a \in \N^V$ and all proper induced subgraphs survive, then any nonempty $A \subseteq V$ has proper complement $R = V \setminus A \subsetneq V$ surviving at $a|_R$, so~(2b) forbids $A$ from paying $b$. For each singleton $A = \{v\}$, $\GraphPoly_{G[\{v\}]} = 1$ has row $\theta_v = 0$, so nonpayment forces $b_v > 0$, i.e., $b_v \ge 1$. Conversely, if $V \neq \emptyset$, $a \in \N^V$, and $G$ survived at $a$, some $\alpha \in \mathcal{B}_a$ would satisfy $\coeff{x^\alpha}{\GraphPoly_G} \neq 0$ (hence $\alpha_v \le d_G(v)$), and~(1) on $A = V$ would give $\coeff{x^{d_G - \alpha}}{\GraphPoly_G} = (-1)^{|E|} \coeff{x^\alpha}{\GraphPoly_G} \neq 0$ with $d_G(v) - \alpha_v \ge d_G(v) - a_v = b_v$, making $V$ pay $b$.
\end{enumerate}
\end{proof}

\subsection{Least-Order Loaded Failures, Unit Matchings, and Short-Clique Boundaries}

\begin{definition}[Admissible Degree-Loss Loaded Failures, Least-Order Minima, Potentials, and Charged Restrictions]\label{def:loaded_failure}
Let $D = (V(D), E(D))$ be a finite simple biplanar graph failing cap $10$ ($\GraphPoly_D \in \CapIdeal_{10 \cdot \mathbf{1}_{V(D)}}$), and define $K : \N \to \N$ by $K(m) := \min(4m, 11)$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Admissible and least-order loaded failures.} An \emph{admissible loaded failure} inside $D$ is a pair $(Y, p)$ where $Y = D[V(Y)]$ is an induced subgraph of $D$ and $p : V(Y) \to \N$ is an integral degree-loss load vector satisfying:
\begin{enumerate}[label=(\alph*)]
\item \emph{Degree-loss ceiling:} $0 \le p_v \le d_D(v) - d_Y(v)$ for every $v \in V(Y)$;
\item \emph{Hereditary subset budget:} $e_Y(Z) + p(Z) \le 6|Z| + K(|Z|)$ for every $Z \subseteq V(Y)$;
\item \emph{Loaded cap failure:} $Y$ fails at caps $a_v := 10 - p_v$ ($v \in V(Y)$).
\end{enumerate}
A \emph{least-order loaded failure} inside $D$ is an admissible loaded failure $(Y, p)$ minimizing $|Y| := |V(Y)|$ over all admissible loaded failures in $D$.
\item \emph{Demands, subset potential, global excess, and vertex classes.} On $(Y, p)$, define the \emph{demand} $b_v := d_Y(v) - a_v = d_Y(v) + p_v - 10$ ($v \in V(Y)$), the \emph{potential}
\[
\DelPot(X) := 4|X| + b(X) - e_Y(X) \qquad (X \subseteq V(Y)),
\]
and the \emph{global excess} $h := \DelPot(V(Y)) = e(Y) + p(Y) - 6|Y|$ (writing $\DelPot(Y) := \DelPot(V(Y))$ and $p(Y) := p(V(Y))$). Partition $V(Y)$ into \emph{units} $L := \{v \in V(Y) : b_v = 1\}$, \emph{doubles} $W := \{v \in V(Y) : b_v = 2\}$, and \emph{active centers} $T := \{v \in V(Y) : b_v \ge 3\} = T_3 \sqcup T_{\ge 4}$, where $T_3 := \{v \in V(Y) : b_v = 3\}$ (\emph{low centers}) and $T_{\ge 4} := \{v \in V(Y) : b_v \ge 4\}$ (\emph{high centers}). For $z \in T$, write $l_z := |N_Y(z) \cap L|$ and $\pi_z := |N_Y(z) \cap T|$. A unit $x \in L$ is \emph{isolated} if $N_Y(x) \cap L = \emptyset$ and \emph{mated} (or \emph{matched}) if $|N_Y(x) \cap L| = 1$.
\item \emph{Charged induced restrictions.} On an induced subgraph $F = Y[V(F)] \subseteq Y$ carrying integral charges $Q : V(F) \to \N$ with $0 \le Q_v \le d_D(v) - d_F(v)$ for all $v \in V(F)$ (in particular whenever $p|_{V(F)} \le Q \le p|_{V(F)} + d_{V(Y) \setminus V(F)}$), define residual caps $a^Q_v := 10 - Q_v$, residual demands $c_v := d_F(v) + Q_v - 10$, residual potential
\[
\PiPot_F(S) := 4|S| + c(S) - e_F(S) \qquad (S \subseteq V(F)),
\]
and residual excess $H := \PiPot_F(V(F)) = e(F) + Q(F) - 6|F|$ (also written $\PiPot_F(F)$). A vertex $v \in V(F)$ is a \emph{$c$-unit} if $c_v = 1$ and a \emph{$c$-double} if $c_v = 2$.
\end{enumerate}
\end{definition}

\begin{theorem}[Existence and Structural Properties of a Least-Order Loaded Failure]\label{thm:loaded_minimum_properties}
Let $D$ be any finite simple biplanar graph failing cap $10$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Existence.} The unloaded pair $(D, 0)$ is an admissible loaded failure in $D$; hence a least-order loaded failure $(Y, p)$ in $D$ exists.
\end{enumerate}
Fix any least-order loaded failure $(Y, p)$ in $D$, with caps $a_v = 10 - p_v$, demands $b_v = d_Y(v) + p_v - 10$, potential $\DelPot$, excess $h = \DelPot(Y)$, and units $L = \{v \in V(Y) : b_v = 1\}$. Then:
\begin{enumerate}[label=(\arabic*),resume]
\item \emph{Telescoping potential identity.} For every $X \subseteq V(Y)$, $\DelPot(X) = e_Y(X) + e_Y(X, V(Y) \setminus X) + p(X) - 6|X|$ (so $\DelPot(\emptyset) = 0$ and $\DelPot(Y) = h$), and for all $Z \subseteq X \subseteq V(Y)$,
\begin{equation}\label{eq:s2_loaded_telescope}
\DelPot(X) - \DelPot(X \setminus Z) = e_Y(Z) + p(Z) + e_Y(Z, V(Y) \setminus X) - 6|Z|.
\end{equation}
In particular, $e_Y(Z) + p(Z) - 6|Z| = h - \DelPot(V(Y) \setminus Z)$ for every $Z \subseteq V(Y)$.
\item \emph{Proper survival, nonpayment, positive demands, and minimum order.} Every proper induced subgraph $Y[Z]$ ($Z \subsetneq V(Y)$) survives at inherited caps $a|_Z$; no nonempty subset $U \subseteq V(Y)$ pays $b$; $b_v \ge 1$ for every $v \in V(Y)$; and $|Y| \ge 9$ (so $h \le K(|Y|) = 11$).
\item \emph{Strict subset potential floor and load ceiling.} Every nonempty proper subset $X \subsetneq V(Y)$ satisfies $\DelPot(X) > K(|X|) = \min(4|X|, 11)$, i.e.,
\[
\DelPot(X) \ge 5 \quad (|X| = 1), \qquad
\DelPot(X) \ge 9 \quad (|X| = 2), \qquad
\DelPot(X) \ge 12 \quad (3 \le |X| \le |Y| - 1).
\]
Consequently, $6 \le h \le 11$ and every $v \in V(Y)$ satisfies $0 \le p_v \le h - 6 \le 5$ ($5 \le a_v \le 10$).
\item \emph{Independent zero-specialization survival.} Let $U \subseteq V(Y)$ with $|U| \ge 2$, put $R := V(Y) \setminus U$, and let $Q := \GraphPoly_{Y[R]} \in R_{R, a|_R}$.
\begin{enumerate}[label=(\alph*)]
\item If $|U| \ge 3$, then $Q|_{x_B = 0} \neq 0$ in $R_{R \setminus B, a|_{R \setminus B}}$ for every independent set $B \subseteq R$ of size $|B| \le 2$.
\item If $|U| = 2$, then $Q|_{x_w = 0} \neq 0$ for every $w \in R$, and $Q|_{x_w = x_{w'} = 0} \neq 0$ for every nonadjacent pair $B = \{w, w'\} \subseteq R$ satisfying $p_w + p_{w'} \ge h - 8$.
\end{enumerate}
\item \emph{Unit-edge and connected unit-triple boundaries.}
\begin{enumerate}[label=(\alph*)]
\item For every edge $uv$ of $Y[L]$ and endpoint $i \in \{u, v\}$, every $x \in N_Y(i) \setminus \{u, v\}$ satisfies $p_x \ge p_i$; if $p_i \ge 2$, then $N_Y(i) \setminus \{u, v\}$ is a clique and $p_i \ge 3$.
\item For every $3$-element subset $U \subseteq L$ with $Y[U]$ connected and every $i \in U$, $N_Y(i) \setminus U$ is a clique and every $x \in N_Y(i) \setminus U$ satisfies $p_x \ge p_i$.
\end{enumerate}
\end{enumerate}
\end{theorem}
\begin{proof}
We establish the six properties in turn.
\begin{enumerate}[label=(\arabic*)]
\item Test $(D, 0)$ against Definition~\ref{def:loaded_failure}(1): $0 \le d_D(v) - d_D(v)$ and cap-$10$ failure hold by hypothesis, while for any $Z \subseteq V(D)$, $D[Z]$ is biplanar by Lemma~\ref{lem:planar_heredity} and hence satisfies $e_D(Z) \le 6|Z| + K(|Z|)$ by Lemma~\ref{lem:euler_planar_biplanar} (specifically, $e_D(Z) \le 1 \le 6|Z|$ for $|Z| \le 2$ and $e_D(Z) \le 6|Z| - 12 < 6|Z| + K(|Z|)$ for $|Z| \ge 3$). Since $\GraphPoly_\emptyset = 1 \notin \CapIdeal_\emptyset$, every admissible $(Y, p)$ has $1 \le |Y| \le |V(D)|$, so a least-order $(Y, p)$ exists.

\item Taking $Z = \{v\}$ in Definition~\ref{def:loaded_failure}(1b) gives $p_v \le 6 + 4 = 10$, so $a_v = 10 - p_v \ge 0$. Summing $b_v = d_Y(v) + p_v - 10$ over $X \subseteq V(Y)$ and substituting $\sum_{v \in X} d_Y(v) = 2 e_Y(X) + e_Y(X, V(Y) \setminus X)$ yields $\DelPot(X) = e_Y(X) + e_Y(X, V(Y) \setminus X) + p(X) - 6|X|$. Because $e_Y(X) + e_Y(X, V(Y) \setminus X)$ counts all edges of $Y$ meeting $X$, partitioning those edges for $Z \subseteq X$ into edges meeting $X \setminus Z$ and edges disjoint from $X \setminus Z$ (which have one end in $Z$ and the other in $Z \sqcup (V(Y) \setminus X)$) proves~\eqref{eq:s2_loaded_telescope}. Setting $X = V(Y)$ gives $e_Y(Z) + p(Z) - 6|Z| = h - \DelPot(V(Y) \setminus Z)$.

\item For any nonempty proper $Z \subsetneq V(Y)$, $(Y[Z], p|_Z)$ satisfies $p_v \le d_D(v) - d_Y(v) \le d_D(v) - d_{Y[Z]}(v)$ and inherits every subset budget from $(Y, p)$, so $|Z| < |Y|$ forces $Y[Z]$ to survive at $a|_Z$ (and $Y[\emptyset]$ survives trivially). Lemma~\ref{lem:reciprocal_reversal}(3) then implies $b_v \ge 1$ for all $v \in V(Y)$ and that no nonempty $U \subseteq V(Y)$ pays $b$. Put $n := |Y| \ge 1$. If $n = 1$, $d_Y(v) = 0$ and $a_v \ge 0$ give $b_v = -a_v \le 0$, impossible. If $n = 2$, $b_v \ge 1$ and $d_Y(v) \le 1$ force $e(Y) = 1$ and $a_1 = a_2 = 0$ ($p_1 = p_2 = 10$), giving $e(Y) + p(Y) = 21 > 12 + K(2) = 20$, violating Definition~\ref{def:loaded_failure}(1b). If $3 \le n \le 8$, $b(Y) \ge n$ and $e(Y) \le \binom{n}{2}$ give $h = \DelPot(Y) \ge 5n - \binom{n}{2} = \frac{n(11 - n)}{2} \ge 12 > K(n)$, again contradicting Definition~\ref{def:loaded_failure}(1b). Hence $|Y| \ge 9$ and $h \le K(|Y|) = 11$.

\item Notice $K(s + t) = \min(4s + 4t, 11) \le \min(4s, 11) + \min(4t, 11) = K(s) + K(t)$ for all $s, t \in \N$. Suppose some nonempty proper $X \subsetneq V(Y)$ satisfies $\DelPot(X) \le K(|X|)$, and choose an inclusion-minimal such $X$; then every proper $X' \subsetneq X$ satisfies $\DelPot(X') \ge K(|X'|)$ (with $\DelPot(\emptyset) = 0 = K(0)$). Equip $Y[X]$ with loads $p'_v := p_v + d_{V(Y) \setminus X}(v)$ ($v \in X$). Then $0 \le p'_v \le (d_D(v) - d_Y(v)) + (d_Y(v) - d_{Y[X]}(v)) = d_D(v) - d_{Y[X]}(v)$, and for every $Z \subseteq X$, \eqref{eq:s2_loaded_telescope} gives
\[
\begin{aligned}
e_Y(Z) + p'(Z) - 6|Z| &= e_Y(Z) + p(Z) + e_Y(Z, V(Y) \setminus X) - 6|Z| \\
&= \DelPot(X) - \DelPot(X \setminus Z) \le K(|X|) - K(|X \setminus Z|) \le K(|Z|).
\end{aligned}
\]
Since $1 \le |X| < |Y|$, least-order minimality of $(Y, p)$ forces $Y[X]$ to survive at caps $10 - p'_v = a_v - d_{V(Y) \setminus X}(v)$. Because $Y[V(Y) \setminus X]$ also survives at $a|_{V(Y) \setminus X}$ by~(3), Lemma~\ref{lem:reciprocal_reversal}(2a) implies $Y$ survives at $a$, a contradiction. Thus $\DelPot(X) > K(|X|)$ for all $\emptyset \neq X \subsetneq V(Y)$. Taking $X = V(Y) \setminus \{v\}$ ($|X| \ge 8 \ge 3 \implies \DelPot(X) \ge 12$) in~(2) gives $p_v - 6 = h - \DelPot(V(Y) \setminus \{v\}) \le h - 12$, so $0 \le p_v \le h - 6 \le 5$ and $h \ge 6$.

\item Let $B \subseteq R = V(Y) \setminus U$ be independent of size $|B| \le 2$, put $R' := R \setminus B$, and set $p'_w := p_w + d_B(w)$ for $w \in R'$. Since $p_w \le 5$ and $|B| \le 2$, $0 \le p'_w \le 7 \le 10$ ($a'_w := 10 - p'_w = a_w - d_B(w) \ge 3$) and $p'_w \le d_D(w) - d_{Y[R']}(w)$. By Proposition~\ref{prop:capped_ring_semantics}(4), $Q|_{x_B = 0} \neq 0$ in $R_{R', a|_{R'}}$ iff $Y[R']$ survives at caps $a'$. If $R' = \emptyset$, $Y[\emptyset]$ survives trivially. If $R' \neq \emptyset$, then $|R'| \le |Y| - |U| < |Y|$, $e_Y(Z) + p'(Z) \le 7 \le 6 + K(1)$ for $|Z| = 1$, $e_Y(Z) + p'(Z) \le 1 + 14 \le 12 + K(2)$ for $|Z| = 2$, and for any $Z \subseteq R'$ with $|Z| \ge 3$, setting $X := V(Y) \setminus (Z \sqcup B) \supseteq U$ ($X \subsetneq V(Y)$) and using $e_Y(B) = 0$ in~(2) gives
\[
e_Y(Z) + p'(Z) - 6|Z| = \bigl(e_Y(Z \sqcup B) + p(Z \sqcup B) - 6|Z \sqcup B|\bigr) + 6|B| - p(B) = h - \DelPot(X) + 6|B| - p(B).
\]
In~(5a) ($|U| \ge 3$), $|X| \ge 3 \implies \DelPot(X) \ge 12$, giving $h - \DelPot(X) + 6|B| - p(B) \le 11 - 12 + 12 = 11 = K(|Z|)$. In~(5b) ($|U| = 2$), $|X| \ge 2 \implies \DelPot(X) \ge 9$, giving $\le 11 - 9 + 6 = 8 \le 11$ when $|B| = 1$, and $\le h - 9 + 12 - (h - 8) = 11$ when $|B| = 2$ with $p(B) \ge h - 8$. Hence $(Y[R'], p')$ cannot fail by least-order minimality of $(Y, p)$, proving $Q|_{x_B = 0} \neq 0$.

\item Suppose $U \subseteq V(Y)$ with $|U| \ge 2$ admits a row $\theta$ of $\GraphPoly_{Y[U]}$ with $\theta_i = b_i - 1$ ($i \in U$) and $\theta_j \ge b_j$ ($j \in U \setminus \{i\}$), and put $S := N_Y(i) \setminus U$, $R := V(Y) \setminus U$, and $Q := \GraphPoly_{Y[R]}$. By Theorem~\ref{thm:short_patch_annihilation_and_shifts}(1), $x_x^{a_i + 1} Q = 0$ in $R_{R, a|_R}$ for every $x \in S$: because $Q|_{x_x = 0} \neq 0$ by~(5), $a_x \ge a_i + 1$ would give $\coeff{x_x^{a_i + 1}}{(x_x^{a_i + 1} Q)} = Q|_{x_x = 0} \neq 0$ (Proposition~\ref{prop:capped_ring_semantics}(2)), so $a_x \le a_i$ ($p_x \ge p_i$). For any distinct nonadjacent $x, y \in S$, Theorem~\ref{thm:short_patch_annihilation_and_shifts}(1) gives $h_{a_i}(x_x, x_y) Q = 0$ in $R_{R, a|_R}$; since $a_x, a_y \ge 5$ by~(4) implies $a_x + a_y \ge 10 \ge a_i$, $m := \min(a_i, a_x)$ satisfies $0 \le m \le a_x$ and $0 \le a_i - m \le a_y$, so extracting $\coeff{x_x^m x_y^{a_i - m}}{(h_{a_i}(x_x, x_y) Q)} = Q|_{x_x = x_y = 0}$ forces $Q|_{x_x = x_y = 0} = 0$, which contradicts~(5a) when $|U| \ge 3$ and forces $p_x + p_y \le h - 9$ by~(5b) when $|U| = 2$.

Now apply this to~(6a) on $U = \{u, v\} \subseteq L$ ($uv \in E(Y)$, where $\GraphPoly_{Y[U]} = \pm(x_u - x_v)$ has $1$-short row $(0, 1)$ at $u$ and $(1, 0)$ at $v$): $p_x \ge p_i$ for all $x \in N_Y(i) \setminus \{u, v\}$, and if $p_i \ge 2$ then any distinct $x, y \in N_Y(i) \setminus \{u, v\}$ satisfy $p_x + p_y \ge 4 > 11 - 9 \ge h - 9$, forcing $xy \in E(Y)$; thus $\{i\} \sqcup (N_Y(i) \setminus \{u, v\})$ is a clique of size $1 + (d_Y(i) - 1) = 11 - p_i$ inside the biplanar graph $D[V(Y)]$ (Lemma~\ref{lem:planar_heredity}), so $11 - p_i \le 8$ ($p_i \ge 3$) by Theorem~\ref{thm:no_biplanar_k9}. For~(6b), a connected $3$-vertex graph $Y[U]$ ($U = \{i, j, k\} \subseteq L$) is either $K_3$ (with Vandermonde row $(0, 1, 2) \ge (0, 1, 1)$) or $P_3$ (where $(x_i - x_j)(x_j - x_k)$ and $(x_i - x_j)(x_i - x_k)$ both have row $(0, 1, 1)$ at $(i, j, k)$), so the $|U| = 3$ case proves $N_Y(i) \setminus U$ is a clique with $p_x \ge p_i$ everywhere.
\end{enumerate}
\end{proof}

\begin{theorem}[Unit Sites Form a Matching and Isolates]\label{thm:unit_sites_matching}
Let $(Y, p)$ be any least-order loaded failure inside a finite simple biplanar cap-$10$ failure $D$, and let $L = \{u \in V(Y) : b_u = 1\}$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Two-vertex unit-edge contact-series identity.} In any finite simple graph $G = (V, E)$ failing at caps $a \in \N^V$, if $uv \in E$ satisfies $d_G(u) - a_u = d_G(v) - a_v = 1$, $R := V \setminus \{u, v\}$, $Q := \GraphPoly_{G[R]} \in R_{R, a|_R}$, $S := N_G(u) \setminus \{v\}$, $S' := N_G(v) \setminus \{u\}$, $F_u(t) := \prod_{x \in S} (1 - x_x t) \in R_{R, a|_R}[t]$, and $F_v(t) := \prod_{y \in S'} (1 - x_y t) \in R_{R, a|_R}[t]$, then
\[
(s - t) F_u(s) F_v(t) Q = \bigl(s F_u(s) - t F_v(t)\bigr) Q \quad \text{in } R_{R, a|_R}[s, t], \qquad
F_u(t) Q = F_v(t) Q \quad \text{in } R_{R, a|_R}[t],
\]
and consequently $e_k(S) Q = e_k(S') Q$ in $R_{R, a|_R}$ for every integer $k \ge 1$.
\item \emph{Matching and isolates.} Every vertex of $L$ has degree at most $1$ in $Y[L]$; hence $Y[L]$ is a disjoint union of matching edges and isolated vertices.
\item \emph{Positive-load matching edges.} For every edge $uv$ of $Y[L]$ with $p_u \ge 1$ and $p_v \ge 1$, either $p_u = p_v = 1$, or $p_u = p_v = 3$ with $(N_Y(u) \setminus \{v\}) \cap (N_Y(v) \setminus \{u\}) = \emptyset$.
\end{enumerate}
\end{theorem}
\begin{proof}
Recall from Definition~\ref{def:loaded_failure}(2) that every $z \in L$ has $d_Y(z) = 11 - p_z$.
\begin{enumerate}[label=(\arabic*)]
\item Factor $\GraphPoly_G(x_R, x_u, x_v) = \pm Q(x_R) (x_u - x_v) \prod_{x \in S} (x_u - x_x) \prod_{y \in S'} (x_v - x_y)$ (Proposition~\ref{prop:capped_ring_semantics}(1)). Reversing $x_u, x_v$ about $d_G(u) = |S| + 1 = a_u + 1$ and $d_G(v) = |S'| + 1 = a_v + 1$ ($x_u \mapsto s^{-1}, x_v \mapsto t^{-1}$ multiplied by $s^{d_G(u)} t^{d_G(v)}$) yields $s^{d_G(u)} t^{d_G(v)} \GraphPoly_G(x_R, s^{-1}, t^{-1}) = \pm Q(x_R) (s - t) F_u(s) F_v(t)$ in $\Q[x_R][s, t]$. For $1 \le \beta \le d_G(u)$ and $1 \le \gamma \le d_G(v)$, we have $0 \le d_G(u) - \beta \le a_u$ and $0 \le d_G(v) - \gamma \le a_v$, so $\GraphPoly_G \in \CapIdeal_a$ and Proposition~\ref{prop:capped_ring_semantics}(2) force $\coeff{s^\beta t^\gamma}{\bigl((s - t) F_u(s) F_v(t) Q\bigr)} = 0$ in $R_{R, a|_R}$ for all $\beta, \gamma \ge 1$. Keeping only the $\beta = 0$ and $\gamma = 0$ boundary terms (using $F_u(0) = F_v(0) = 1$) gives $(s - t) F_u(s) F_v(t) Q = (s F_u(s) - t F_v(t)) Q$ in $R_{R, a|_R}[s, t] \subseteq R_{R, a|_R}[[s, t]]$. Multiplying by the formal-series inverse $F_u(s)^{-1} F_v(t)^{-1}$ yields $s Q (F_v(t)^{-1} - 1) = t Q (F_u(s)^{-1} - 1)$; comparing $\coeff{s^1 t^k}{(\cdot)}$ and $\coeff{s^k t^1}{(\cdot)}$ shows $Q F_u(t)^{-1} = Q(1 + \delta t) = Q F_v(t)^{-1}$ ($\delta := \coeff{s^1}{(Q F_u(s)^{-1})}$), and multiplying by $F_u(t) F_v(t)$ gives $F_v(t) Q = F_u(t) Q$, whose $(-1)^k \coeff{t^k}{(\cdot)}$ is $e_k(S') Q = e_k(S) Q$.

\item Suppose for contradiction some $v \in L$ has two distinct neighbors $u, w \in L$, so $U := \{u, v, w\} \subseteq L$ is connected. By Theorem~\ref{thm:loaded_minimum_properties}(6b) at $v$, $S_0 := N_Y(v) \setminus \{u, w\}$ is a clique of size $d_Y(v) - 2 = 9 - p_v$, so $\{v\} \sqcup S_0$ is a $(10 - p_v)$-clique in $D$, forcing $10 - p_v \le 8$ ($p_v \ge 2$) by Theorem~\ref{thm:no_biplanar_k9}. Applying Theorem~\ref{thm:loaded_minimum_properties}(6a) at $v$ on $vu$ and $vw$ shows that $p_v \ge 3$, both $S_0 \sqcup \{w\}$ and $S_0 \sqcup \{u\}$ are cliques, and every vertex of $N_Y[v] := \{v\} \sqcup S_0 \sqcup \{u, w\}$ has load $\ge p_v$. Thus $N_Y[v]$ has size $n := 12 - p_v \in \{7, 8, 9\}$ (since $p_v \le 5$ by Theorem~\ref{thm:loaded_minimum_properties}(4)), $e_Y(N_Y[v]) \ge \binom{n}{2} - 1$, and $p(N_Y[v]) \ge n(12 - n)$, giving
\[
e_Y(N_Y[v]) + p(N_Y[v]) - 6n \ge \binom{n}{2} - 1 + n(6 - n) = \frac{n(11 - n)}{2} - 1.
\]
If $n = 7$, the excess is $\ge 13 > 11$, violating Definition~\ref{def:loaded_failure}(1b). If $n = 8$, the excess is $\ge 11$, whereas $|Y| \ge 9$ (Theorem~\ref{thm:loaded_minimum_properties}(3)) makes $X := V(Y) \setminus N_Y[v]$ nonempty ($\DelPot(X) \ge 5$ by Theorem~\ref{thm:loaded_minimum_properties}(4)), contradicting $h - \DelPot(X) \le 11 - 5 = 6$ (Theorem~\ref{thm:loaded_minimum_properties}(2)). Thus $n = 9$ ($p_v = 3$, $|S_0| = 6$, and $uw \notin E(Y)$ by Theorem~\ref{thm:no_biplanar_k9}, so $e_Y(N_Y[v]) = 35$). If $p_u \ge 4$, Theorem~\ref{thm:loaded_minimum_properties}(6a) on $uv$ at $u$ forces loads $\ge 4$ on $S_0 \subseteq N_Y(u) \setminus \{v\}$, giving $e_Y(N_Y[v]) + p(N_Y[v]) \ge 35 + 6(4) + 4 + 3 + 3 = 69 > 6(9) + 11 = 65$, impossible; hence $p_u = p_w = 3$. Since $d_Y(u) = 11 - 3 = 8$ and $u$ sees $\{v\} \sqcup S_0$ ($7$ vertices) while missing $w$, $u$ has a neighbor $z \in N_Y(u) \setminus N_Y[v]$; Theorem~\ref{thm:loaded_minimum_properties}(6a) on $uv$ at $u$ makes $S_0 \sqcup \{z\}$ a clique with $p_z \ge 3$, so $Z_{10} := N_Y[v] \sqcup \{z\}$ satisfies $e_Y(Z_{10}) + p(Z_{10}) \ge (35 + 7) + (27 + 3) = 72 > 6(10) + 11 = 71$, contradicting Definition~\ref{def:loaded_failure}(1b).

\item Let $uv$ be an edge of $Y[L]$ with $p_u, p_v \ge 1$, put $S := N_Y(u) \setminus \{v\}$ ($|S| = 10 - p_u$), $S' := N_Y(v) \setminus \{u\}$ ($|S'| = 10 - p_v$), $R := V(Y) \setminus \{u, v\}$, and $Q := \GraphPoly_{Y[R]} \in R_{R, a|_R}$. By Theorem~\ref{thm:loaded_minimum_properties}(6a), neither $p_u$ nor $p_v$ can equal $2$, so if $p_u = p_v = 1$ fails then $\max(p_u, p_v) \ge 3$. First observe that $e_{|S|}(S) Q = \bigl(\prod_{x \in S} x_x\bigr) Q \neq 0$ in $R_{R, a|_R}$: by Proposition~\ref{prop:capped_ring_semantics}(3), this is equivalent to survival of $Y[R]$ at $p'_w := p_w + \mathbf{1}_{w \in S} \le 6$ ($w \in R$), which holds by least-order minimality of $(Y, p)$ since for any $Z \subseteq R$ with $|Z| \ge 3$, $X := V(Y) \setminus (Z \sqcup \{u\})$ contains $v$ ($\DelPot(X) \ge 5$) and Theorem~\ref{thm:loaded_minimum_properties}(2) gives $e_Y(Z) + p'(Z) - 6|Z| = h + 6 - p_u - \DelPot(X) \le 11 + 6 - 1 - 5 = 11$. Symmetrically $e_{|S'|}(S') Q \neq 0$. By~(1), $e_k(S) Q = e_k(S') Q$ for all $k \ge 1$, forcing $|S| = |S'|$ (else $k = \max(|S|, |S'|)$ equates a nonzero element to $0$) and hence $p_u = p_v =: p_0 \in \{3, 4, 5\}$, with both $S$ and $S'$ cliques of loads $\ge p_0$ (Theorem~\ref{thm:loaded_minimum_properties}(6a)).

If $p_0 \in \{4, 5\}$ and there existed $x \in S \setminus S'$, then $\{x, v\}$ is independent; specializing $x_x = 0$ in $\bigl(\prod_{s \in S} x_s\bigr) Q = \bigl(\prod_{y \in S'} x_y\bigr) Q$ kills the left-hand side and by Proposition~\ref{prop:capped_ring_semantics}(3)--(4) forces $Y[R \setminus \{x\}]$ to fail at $p''_w := p_w + d_{\{x, v\}}(w) \le 7$, whereas for $|Z| \ge 3$ in $R \setminus \{x\}$, $X := V(Y) \setminus (Z \sqcup \{x, v\}) \ni u$ ($\DelPot(X) \ge 5$) and $p_x + p_v \ge 2 p_0 \ge 8$ give $e_Y(Z) + p''(Z) - 6|Z| = h + 12 - (p_x + p_v) - \DelPot(X) \le 11 + 12 - 8 - 5 = 10 \le 11$, contradicting least-order minimality. Thus $p_0 \in \{4, 5\}$ forces $S = S'$, making $\{u, v\} \sqcup S$ a clique of size $m := 12 - p_0 \in \{7, 8\}$ with loads $\ge 12 - m$ and excess $\binom{m}{2} + m(6 - m) = \frac{m(11 - m)}{2} \in \{14, 12\} > 11$, impossible. Hence $p_0 = 3$ ($|S| = |S'| = 7$). Put $j := |S \cap S'| \in \{0, \dots, 7\}$ and $C := \{u, v\} \cup S \cup S'$ ($|C| = 16 - j$). If $j = 7$, $C \cong K_9$, contradicting Theorem~\ref{thm:no_biplanar_k9}; if $1 \le j \le 6$, $e_Y(C) \ge 2\binom{8}{2} - \binom{j}{2} + 1 = 57 - \frac{j(j - 1)}{2}$ and $p(C) \ge 3(16 - j)$ give $e_Y(C) + p(C) - 6|C| \ge 9 + 3j - \frac{j(j - 1)}{2} \in \{12, 14, 15\} > 11$, violating Definition~\ref{def:loaded_failure}(1b). Therefore $j = 0$, i.e., $S \cap S' = \emptyset$.
\end{enumerate}
\end{proof}

\begin{theorem}[Short-Set Clique Boundary and Exclusion of Common Doubles at Unit Edges]\label{thm:short_clique_boundary}
Let $(Y, p)$ be any least-order loaded failure inside a finite simple biplanar cap-$10$ failure $D$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{General one-short subset boundary.} Let $U \subseteq V(Y)$ satisfy $|U| \ge 2$, let $i \in U$, and suppose $\GraphPoly_{Y[U]}$ admits a row $\theta \in \N^U$ with $\theta_i = b_i - 1$ and $\theta_j \ge b_j$ for all $j \in U \setminus \{i\}$. Put $S := N_Y(i) \setminus U$. Then:
\begin{enumerate}[label=(\alph*)]
\item every $x \in S$ satisfies $p_x \ge p_i$ (equivalently $a_x \le a_i$);
\item if $|U| \ge 3$, then $S$ is a clique in $Y$;
\item if $|U| = 2$, then every nonadjacent pair $x, y \in S$ ($x \neq y$, $xy \notin E(Y)$) satisfies $p_x + p_y \le h - 9$.
\end{enumerate}
\item \emph{No common double on a unit edge.} For every edge $uv$ of $Y[L]$ ($b_u = b_v = 1$), $N_Y(u) \cap N_Y(v) \cap W = \emptyset$ (no vertex $x \in N_Y(u) \cap N_Y(v)$ has $b_x = 2$), and if $p_u = 1$ then every $x \in N_Y(u) \setminus \{v\}$ satisfies $p_x \ge 1$.
\end{enumerate}
\end{theorem}
\begin{proof}
We use Definition~\ref{def:loaded_failure} and the preceding theorems.
\begin{enumerate}[label=(\arabic*)]
\item Put $R := V(Y) \setminus U$ and $Q := \GraphPoly_{Y[R]} \in R_{R, a|_R}$. By Theorem~\ref{thm:short_patch_annihilation_and_shifts}(1) applied to $H = Y$ and $W = U$:
\begin{itemize}
\item For any $x \in S$, $x_x^{a_i + 1} Q = 0$ in $R_{R, a|_R}$, while $Q|_{x_x = 0} \neq 0$ in $R_{R \setminus \{x\}, a|_{R \setminus \{x\}}}$ by Theorem~\ref{thm:loaded_minimum_properties}(5). If $a_x \ge a_i + 1$, Proposition~\ref{prop:capped_ring_semantics}(2) gives $\coeff{x_x^{a_i + 1}}{(x_x^{a_i + 1} Q)} = Q|_{x_x = 0} \neq 0$, a contradiction; hence $a_x \le a_i$, i.e., $p_x \ge p_i$.
\item For any distinct nonadjacent $x, y \in S$, $h_{a_i}(x_x, x_y) Q = \bigl(\sum_{j = 0}^{a_i} x_x^j x_y^{a_i - j}\bigr) Q = 0$ in $R_{R, a|_R}$. By Theorem~\ref{thm:loaded_minimum_properties}(4), $a_x, a_y \ge 5$, so $a_x + a_y \ge 10 \ge a_i$ and $m := \min(a_i, a_x)$ satisfies $0 \le m \le a_x$ and $0 \le a_i - m \le a_y$. Extracting $\coeff{x_x^m x_y^{a_i - m}}{(h_{a_i}(x_x, x_y) Q)} = Q|_{x_x = x_y = 0}$ (Proposition~\ref{prop:capped_ring_semantics}(2)) yields $Q|_{x_x = x_y = 0} = 0$ in $R_{R \setminus \{x, y\}, a|_{R \setminus \{x, y\}}}$. If $|U| \ge 3$, this contradicts Theorem~\ref{thm:loaded_minimum_properties}(5a), proving $S$ is a clique; if $|U| = 2$, Theorem~\ref{thm:loaded_minimum_properties}(5b) forces $p_x + p_y \le h - 9$.
\end{itemize}

\item Let $uv$ be an edge of $Y[L]$. Applying~(1a) to $U = \{u, v\}$ with row $(0, 1)$ gives $p_x \ge p_u$ for all $x \in N_Y(u) \setminus \{v\}$, so $p_u = 1 \implies p_x \ge 1$. Suppose for contradiction some $x \in N_Y(u) \cap N_Y(v)$ has $b_x = 2$, and set $U := \{u, v, x\}$ ($|U| = 3$, $Y[U] \cong K_3$). In $\GraphPoly_{Y[U]} = \pm (x_u - x_v)(x_u - x_x)(x_v - x_x)$, the monomial $x_u^0 x_v^1 x_x^2$ has coefficient $\pm 1 \neq 0$ and exponents $(0, 1, 2) = (b_u - 1, b_v, b_x)$, so~(1b) at $i = u$ shows $N_Y(u) \setminus \{v, x\}$ is a clique of size $d_Y(u) - 2 = 9 - p_u$; adjoining $u$ gives a $(10 - p_u)$-clique in $D$, forcing $10 - p_u \le 8$ ($p_u \ge 2$) by Theorem~\ref{thm:no_biplanar_k9}. Symmetrically, row $(1, 0, 2)$ at $i = v$ forces $p_v \ge 2$. Since $p_u, p_v \ge 2 \ge 1$, Theorem~\ref{thm:unit_sites_matching}(3) requires $(N_Y(u) \setminus \{v\}) \cap (N_Y(v) \setminus \{u\}) = \emptyset$, contradicting $x \in (N_Y(u) \setminus \{v\}) \cap (N_Y(v) \setminus \{u\})$.
\end{enumerate}
\end{proof}

\begin{theorem}[Endpoint Load Bound on Every Unit Edge]\label{thm:unit_edge_loads_le_one}
Let $(Y, p)$ be any least-order loaded failure inside a finite simple biplanar cap-$10$ failure $D$, with vertex partition $V(Y) = L \sqcup W \sqcup T$.
\begin{enumerate}[label=(\arabic*)]
\item On every edge $uv$ of $Y[L]$, one has $p_u \le 1$ and $p_v \le 1$, and $N_Y(u) \cap N_Y(v) \subseteq T$.
\item Every mated unit $u \in L$ ($d_{Y[L]}(u) = 1$) satisfies $|N_Y(u) \cap (W \sqcup T)| \ge 9$, and every isolated unit $u \in L$ ($d_{Y[L]}(u) = 0$) satisfies $|N_Y(u) \cap (W \sqcup T)| \ge 6$.
\end{enumerate}
\end{theorem}
\begin{proof}
Recall $V(Y) = L \sqcup W \sqcup T$ and $d_Y(u) = 11 - p_u$ for $u \in L$ from Definition~\ref{def:loaded_failure}(2).
\begin{enumerate}[label=(\arabic*)]
\item Let $uv$ be an edge of $Y[L]$. By Theorem~\ref{thm:unit_sites_matching}(2) no vertex of $L$ is adjacent to both $u$ and $v$, and by Theorem~\ref{thm:short_clique_boundary}(2) no vertex of $W$ is adjacent to both $u$ and $v$, so $N_Y(u) \cap N_Y(v) \subseteq T$. Next, suppose by symmetry that $p_u \ge 2$ ($2 \le p_u \le 5$ by Theorem~\ref{thm:loaded_minimum_properties}(4)). By Theorem~\ref{thm:loaded_minimum_properties}(6a), $N_Y(u) \setminus \{v\}$ is a clique of size $10 - p_u$ with all loads $\ge p_u$ (and $p_u \ge 3$). Put $S_0 := \{u\} \sqcup (N_Y(u) \setminus \{v\})$, a clique of size $n := 11 - p_u \in \{6, 7, 8\}$ missing $v$, and put $X := V(Y) \setminus S_0$ ($\emptyset \neq X \subsetneq V(Y)$). Because every vertex of $S_0$ has load $\ge 11 - n$, Theorem~\ref{thm:loaded_minimum_properties}(2) gives
\[
h - \DelPot(X) = e_Y(S_0) + p(S_0) - 6n \ge \binom{n}{2} + n(11 - n) - 6n = \frac{n(9 - n)}{2} \ge 0.
\]
Thus $\DelPot(X) \le h \le 11$, which by Theorem~\ref{thm:loaded_minimum_properties}(4) ($\DelPot(X) > \min(4|X|, 11)$) forces $|X| \le 2$. Consequently $|Y| = n + |X| \le 8 + 2 = 10$ and $d_Y(v) \le |Y| - 1 \le n + 1 = 12 - p_u$, so $p_v = 11 - d_Y(v) \ge p_u - 1 \ge 2 \ge 1$. Applying Theorem~\ref{thm:unit_sites_matching}(3) to $p_u, p_v \ge 1$ with $p_u \ge 3$ forces $p_u = p_v = 3$ and disjoint $7$-element sets $N_Y(u) \setminus \{v\}$ and $N_Y(v) \setminus \{u\}$, requiring $|Y| \ge 2 + 7 + 7 = 16 > 10$, a contradiction. Therefore $p_u \le 1$ and $p_v \le 1$.

\item By Theorem~\ref{thm:unit_sites_matching}(2), every $u \in L$ has $d_{Y[L]}(u) \in \{0, 1\}$. If $d_{Y[L]}(u) = 1$, then $p_u \le 1$ by~(1), so $|N_Y(u) \cap (W \sqcup T)| = (11 - p_u) - 1 \ge 9$; if $d_{Y[L]}(u) = 0$, then $p_u \le 5$ by Theorem~\ref{thm:loaded_minimum_properties}(4), so $|N_Y(u) \cap (W \sqcup T)| = 11 - p_u \ge 6$.
\end{enumerate}
\end{proof}

\subsection{Master Reduction Lemmas}

\begin{lemma}[Master Lemma M1: Charged Restrictions, Cascade Release, and the $(5, 9, 12)$ Potential Floor]\label{lem:master_m1}
Let $(Y, p)$ be a least-order loaded failure inside a finite simple biplanar cap-$10$ failure $D$, and let $F = Y[V(F)] \subseteq Y$ be an induced subgraph carrying integral charges $Q : V(F) \to \N$ with $0 \le Q_v \le d_D(v) - d_F(v)$ for all $v \in V(F)$, residual caps $a^Q_v = 10 - Q_v$, demands $c_v = d_F(v) + Q_v - 10$, potential $\PiPot_F(A) = 4|A| + c(A) - e_F(A)$ ($A \subseteq V(F)$), and global excess $H = \PiPot_F(F) = e(F) + Q(F) - 6|F|$ (with $(F, Q, \PiPot_F, H) = (Y, p, \DelPot, h)$ when $F = Y$ and $Q = p$).
\begin{enumerate}[label=(\arabic*)]
\item \emph{Mark-deletion excess formula and survival test.} For every $A \subseteq V(F)$, $\PiPot_F(A) = e_F(A) + e_F(A, V(F) \setminus A) + Q(A) - 6|A|$. For any disjoint subsets $S, M \subseteq V(F)$, any exemption vector $k \in \N^S$, and $Q'_v := Q_v + d_M(v) - k_v$ ($v \in S$), every subset $Z \subseteq S$ satisfies
\begin{equation}\label{eq:s2_m1_excess}
e_F(Z) + Q'(Z) - 6|Z| = H + 6|M| - Q(M) - e_F(M) - \PiPot_F\bigl(V(F) \setminus (Z \cup M)\bigr) - k(Z)
\end{equation}
(in particular, $e_F(Z) + Q(Z) - 6|Z| = H - \PiPot_F(V(F) \setminus Z)$ when $M = \emptyset$ and $k = 0$). Whenever $S \subsetneq V(Y)$ is proper in $Y$ with $0 \le Q'_v \le d_D(v) - d_{F[S]}(v)$ on $S$, $Q'(Z) \le 10$ on $|Z| = 1$, $e_F(Z) + Q'(Z) \le 20$ on $|Z| = 2$ (both automatic if $Q' \le 9$), and the right-hand side of~\eqref{eq:s2_m1_excess} is $\le 11$ for all $Z \subseteq S$ with $|Z| \ge 3$, $F[S]$ survives at caps $10 - Q'$.
\item \emph{Full-degree cascade release and proper-survival nonpayment.}
\begin{enumerate}[label=(\alph*)]
\item In any finite loopless multigraph $G = (V_G, E_G)$ failing at integer caps $a \in \Z^{V_G}$, deleting an ordered sequence $R_0 = (u_1, \dots, u_s)$ of vertices satisfying $d_G(u_\ell) - a_{u_\ell} - \sum_{1 \le j < \ell} \mu_G(u_\ell, u_j) \le 0$ for each $1 \le \ell \le s$ leaves $G[V_G \setminus R_0]$ failing at the unchanged inherited caps $a|_{V_G \setminus R_0}$. In particular, any connected subset $U_0 \subseteq V_G$ of vertices with $d_G(u) - a_u \le 1$ containing at least one root $u_1 \in U_0$ with $d_G(u_1) - a_{u_1} \le 0$ releases completely with zero cap reductions on $V_G \setminus U_0$.
\item If $Q \le 10$, $F$ fails at caps $10 - Q$, and every proper induced subgraph of $F$ survives at inherited caps, then $c_v \ge 1$ on $V(F)$ and no nonempty $U \subseteq V(F)$ pays $c$. Conversely, if $V(F) \neq \emptyset$, $Q \le 10$, and no nonempty $U \subseteq V(F)$ pays $c$, then $F$ fails at caps $10 - Q$.
\end{enumerate}
\item \emph{Potential floor $(5, 9, 12)$ and minimal tight restrictions.} Assume $F \subsetneq Y$ is a proper induced subgraph of $Y$ ($V(F) \subsetneq V(Y)$) with $0 \le Q_v \le d_D(v) - d_F(v)$, $c_v \ge 1$ for all $v \in V(F)$, and no nonempty subset of $V(F)$ paying $c$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\PiPot_F(A) \ge 5$ for $|A| = 1$, $\PiPot_F(A) \ge 9$ for $|A| = 2$, and $\PiPot_F(A) \ge 12$ for all $A \subseteq V(F)$ with $|A| \ge 3$; moreover, every $n$-element $A \subseteq V(F)$ satisfies $\PiPot_F(A) \ge \frac{n(11 - n)}{2}$, with equality for $1 \le n \le 8$ if and only if $F[A]$ is a clique of $c$-units.
\item If $|F| \ge 4$, every $i \in V(F)$ satisfies $Q_i = H + 6 - \PiPot_F(V(F) \setminus \{i\}) \le H - 6$.
\item If $|F| \ge 4$, $H \le H_0 \le 16$ ($H_0 \in \Z_{\ge 12}$), and $U \subseteq V(F)$ satisfies either $H_0 \le 13$ or ($|U| \ge 3$ and $\PiPot_F(U) > H_0$), then choosing a least-order subset $X \subseteq V(F)$ with $U \subseteq X$, $|X| \ge 4$, and $h' := \PiPot_F(X) \le H_0$, and equipping $F[X]$ with $q_v := Q_v + d_{V(F) \setminus X}(v)$ ($v \in X$) preserves residual demands $c|_X \ge 1$, $0 \le q_v \le d_D(v) - d_{F[X]}(v)$, nonpayment, and cap failure at $10 - q$, with $q_v \le h' - 6$ for all $v \in X$ and $q_i \le 5$ for all $i \in X \setminus U$.
\end{enumerate}
\end{enumerate}
\end{lemma}
\begin{proof}
We use Definition~\ref{def:loaded_failure}, Proposition~\ref{prop:capped_ring_semantics}, Lemma~\ref{lem:reciprocal_reversal}, and Theorem~\ref{thm:loaded_minimum_properties}.
\begin{enumerate}[label=(\arabic*)]
\item Summing $c_v = d_F(v) + Q_v - 10$ over $A \subseteq V(F)$ gives $\PiPot_F(A) = e_F(A) + e_F(A, V(F) \setminus A) + Q(A) - 6|A|$. For disjoint $Z, M \subseteq V(F)$, put $R_c := V(F) \setminus (Z \cup M)$ so $V(F) = Z \sqcup M \sqcup R_c$. Expanding $H = e_F(V(F)) + Q(V(F)) - 6|V(F)|$ and subtracting $\PiPot_F(R_c) = e_F(R_c) + e_F(Z, R_c) + e_F(M, R_c) + Q(R_c) - 6|R_c|$ cancels all terms involving $R_c$, leaving $H - \PiPot_F(R_c) = e_F(Z) + e_F(M) + e_F(Z, M) + Q(Z) + Q(M) - 6|Z| - 6|M|$. Substituting $Q'(Z) = Q(Z) + e_F(Z, M) - k(Z)$ rearranges to~\eqref{eq:s2_m1_excess}. When $S \subsetneq V(Y)$ satisfies the stated ceilings and subset bounds, $F[S] = Y[S]$ is empty (surviving trivially) or satisfies Conditions~(1a)--(1b) of Definition~\ref{def:loaded_failure} with $1 \le |S| < |Y|$, so $Y[S]$ survives at $10 - Q'$ by least-order minimality of $(Y, p)$ (Theorem~\ref{thm:loaded_minimum_properties}(1)).

\item For~(2a), consider a single step $u_1 \in V_G$ with $d_G(u_1) \le a_{u_1}$ (so $a_{u_1} \ge 0$). If $a_w < 0$ for some $w \in V_G \setminus \{u_1\}$, $G[V_G \setminus \{u_1\}]$ fails automatically at $a|_{V_G \setminus \{u_1\}}$. Otherwise $a \in \N^{V_G}$; if $G[V_G \setminus \{u_1\}]$ survived via $\alpha \in \mathcal{B}_{a|_{V_G \setminus \{u_1\}}}$ with $\coeff{x^\alpha}{\GraphPoly_{G[V_G \setminus \{u_1\}]}} \neq 0$, then in $\GraphPoly_G = \pm \GraphPoly_{G[V_G \setminus \{u_1\}]} \prod_{w \neq u_1} (x_{u_1} - x_w)^{\mu_G(u_1, w)}$ the monic top power $x_{u_1}^{d_G(u_1)}$ would give $\coeff{x_{u_1}^{d_G(u_1)} x^\alpha}{\GraphPoly_G} = \pm \coeff{x^\alpha}{\GraphPoly_{G[V_G \setminus \{u_1\}]}} \neq 0$ with $d_G(u_1) \le a_{u_1}$, contradicting $\GraphPoly_G \in \CapIdeal_a$ (Proposition~\ref{prop:capped_ring_semantics}(2)). Induction on $\ell = 1, \dots, s$ proves the cascade claim, and ordering a connected set $U_0$ by breadth-first search from $u_1$ gives $\sum_{j < \ell} \mu_G(u_\ell, u_j) \ge 1$ for every $\ell \ge 2$, ensuring $d_G(u_\ell) - a_{u_\ell} - \sum_{j < \ell} \mu_G(u_\ell, u_j) \le 1 - 1 = 0$. Clause~(2b) is Lemma~\ref{lem:reciprocal_reversal}(3) applied to $G = F$ at caps $a = 10 - Q$.

\item For~(3a), $c_v \ge 1$ and $e_F(A) \le \binom{|A|}{2}$ immediately give $\PiPot_F(A) \ge 5|A| - \binom{|A|}{2} = \frac{|A|(11 - |A|)}{2}$ (equality iff $c|_A \equiv 1$ and $e_F(A) = \binom{|A|}{2}$, proving $|A| = 1 \implies \ge 5$, $|A| = 2 \implies \ge 9$, and the $1 \le n \le 8$ equality characterization). Suppose some $A \subseteq V(F)$ with $|A| \ge 3$ has $\PiPot_F(A) \le 11$, and choose an inclusion-minimal such $A$. Set $Q_A(v) := Q_v + d_{V(F) \setminus A}(v)$ on $A$; then $0 \le Q_A(v) \le d_D(v) - d_{F[A]}(v)$, residual demands on $F[A]$ remain $c|_A$, and by~(1) every nonempty $Z \subseteq A$ satisfies $e_F(Z) + Q_A(Z) - 6|Z| = \PiPot_F(A) - \PiPot_F(A \setminus Z)$, which is $\le 11 = K(|Z|)$ for $Z = A$, $\le 11 - 5 = 6 \le K(|Z|)$ for $|A \setminus Z| = 1$ ($|Z| \ge 2$), $\le 11 - 9 = 2 \le K(|Z|)$ for $|A \setminus Z| = 2$ ($|Z| \ge 1$), and $\le 11 - 12 = -1 < K(|Z|)$ for $|A \setminus Z| \ge 3$ (by minimality of $A$). In particular $Q_A(v) \le 10$ (from $|Z| = 1$). Because $1 \le |A| \le |F| < |Y|$, $(Y[A], Q_A)$ survives at $10 - Q_A$ by least-order minimality of $(Y, p)$; reversing a surviving row via Lemma~\ref{lem:reciprocal_reversal}(1) produces a $c$-payment on $A$, contradiction. Thus $\PiPot_F(A) \ge 12$ for all $|A| \ge 3$.

 Clause~(3b) follows from~(1) at $Z = \{i\}$ since $|V(F) \setminus \{i\}| \ge 3$ implies $\PiPot_F(V(F) \setminus \{i\}) \ge 12$. For~(3c), $X = V(F)$ witnesses existence of a least-order $X \supseteq U$ with $|X| \ge 4$ and $h' = \PiPot_F(X) \le H_0$. On $(F[X], q)$, residual demands equal $c|_X \ge 1$, $0 \le q_v \le d_D(v) - d_{F[X]}(v)$, no nonempty subset pays $c|_X$, $q_v \le h' - 6 \le 10$ by~(3b), and $F[X]$ fails at $10 - q$ by~(2b). Fix $i \in X \setminus U$: if $H_0 \le 13$, then~(3a) ($\min_{4 \le n \le 7} \frac{n(11 - n)}{2} = 14 > 13$) forces $|X| \ge 8$, so $|X \setminus \{i\}| \ge 7 \ge 4$ and minimality of $X$ gives $\PiPot_F(X \setminus \{i\}) \ge H_0 + 1$; if instead $|U| \ge 3$ and $\PiPot_F(U) > H_0$, then either $|X| \ge 5$ (so $|X \setminus \{i\}| \ge 4$ and $\PiPot_F(X \setminus \{i\}) \ge H_0 + 1$ by minimality) or $|X| = 4$ (so $X \setminus \{i\} = U$ and $\PiPot_F(X \setminus \{i\}) = \PiPot_F(U) \ge H_0 + 1$). In both cases $q_i = h' + 6 - \PiPot_F(X \setminus \{i\}) \le h' + 6 - (H_0 + 1) \le 5$.
\end{enumerate}
\end{proof}

\begin{lemma}[Master Lemma M2: Shortfall Tableau Tests, Clique-Exempted Deletions, and Universal Corollaries]\label{lem:master_m2}
Let $(Y, p)$ be a least-order loaded failure inside a finite simple biplanar cap-$10$ failure $D$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Single-site rectangular determinant test.} Let $G = (V_G, E_G)$ be any finite simple graph failing at caps $a \in \N^{V_G}$ with demands $c_v := d_G(v) - a_v$, and suppose $U \subseteq V_G$ admits a row $\theta \in \N^U$ of $\GraphPoly_{G[U]}$ that is $k$-short solely at $i \in U$ ($\theta_i = c_i - k$, $k \ge 1$, $\theta_u \ge c_u$ on $U \setminus \{i\}$). For any $B \subseteq N_G(i) \setminus U$ of size $m := |B|$, put $d := a_i + k + 1 - m \ge 1$, $R' := V_G \setminus U$, $Q_{\mathrm{ext}} := \GraphPoly_{G[R']}$, and $D_B := \det\bigl(h_{d + u - v}(x_B)\bigr)_{0 \le u, v < k} \in \Q[x_B]$ ($h_0 = 1$, $h_s = 0$ for $s < 0$). Then $D_B Q_{\mathrm{ext}} = 0$ in $R_{R', a|_{R'}}$, $D_B$ expands with positive integer coefficients over $k \times d$ semistandard tableaux on $B$, and whenever $Q_{\mathrm{ext}}|_{x_B = 0} \neq 0$ in $R_{R' \setminus B, a|_{R' \setminus B}}$ (in particular in $(Y, p)$ whenever $|U| \ge 3$ and $B$ is independent of size $m \le 4$ with $p(B) \ge h + 6m - 23$), one has $\sum_{j \in B} \min(a_j, d) < k d$.

\item \emph{Overlapping simultaneous shortfall test and $1$-short token specialization.}
\begin{enumerate}[label=(\alph*)]
\item For any row $\theta \in \N^U$ of $\GraphPoly_{G[U]}$ on $U \subseteq V_G$ in a failed $(G, a)$, put $D_0 := \{i \in U : k_i := c_i - \theta_i > 0\}$, choose arbitrary (possibly overlapping) subsets $B_i \subseteq N_G(i) \setminus U$ ($i \in D_0$), and set $d_i := a_i + k_i + 1 - |B_i| \ge 1$ and $R_i := \det\bigl(h_{d_i + u - v}(x_{B_i})\bigr)_{0 \le u, v < k_i}$. Then $\GraphPoly_{G[V_G \setminus U]} \prod_{i \in D_0} R_i = 0$ in $R_{V_G \setminus U, a|_{V_G \setminus U}}$. If $B_{\mathrm{all}} := \bigcup_{i \in D_0} B_i$ satisfies $\GraphPoly_{G[V_G \setminus U]}|_{x_{B_{\mathrm{all}}} = 0} \neq 0$, no simultaneous placement of $k_i d_i$ tokens per $i \in D_0$ onto $B_i$ exists using $\le d_i$ tokens from $i$ per vertex and total load $\le a_j$ at each $j \in B_{\mathrm{all}}$. In $(Y, p)$ with $|U| \ge 3$ and $D_0 = \{i, j\}$ ($i \neq j$, $k_i = k_j = 1$), every nonadjacent common exterior pair $\{x, y\} \subseteq (N_Y(i) \cap N_Y(j)) \setminus U$ satisfies $p_x + p_y > p_i + p_j$.
\item Let $(F, Q, c)$ be an induced restriction of $(Y, p)$ failing at caps $10 - Q$ with $0 \le Q_v \le 7$ and $Q_v \le d_D(v) - d_F(v)$. Let $T_0 \subseteq V(F)$ admit a row of $\GraphPoly_{F[T_0]}$ that is $1$-short solely at $v \in T_0$ (in particular: every connected $c$-unit subgraph $T_0$ rooted at $v \in T_0$ admits such a row, and every triangle $T_0 = \{v, u, w\}$ with $c_v = c_u = 1 \le c_w \le 2$ admits Vandermonde row $(0, 1, 2)$). For $I \subseteq N_F(v) \setminus T_0$ either a singleton $\{z\}$ or a nonadjacent pair $\{z_1, z_2\}$, if $H + 6|I| - Q(I) - \PiPot_F(A) \le 11$ for all $T_0 \subseteq A \subseteq V(F) \setminus I$, then
\[
Q_z \ge Q_v \quad (I = \{z\}), \qquad Q_{z_1} + Q_{z_2} \ge 11 + Q_v \quad (I = \{z_1, z_2\} \text{ nonadjacent}).
\]
\end{enumerate}

\item \emph{Clique-exempted and mutually backed deletions with cascade release.}
\begin{enumerate}[label=(\alph*)]
\item In any finite simple graph $F$ failing at integer caps $a$, deleting a vertex $v \in V(F)$ with $a_v \ge 0$ while subtracting $1$ from the cap of every neighbor in $N_F(v) \setminus S$ and exempting a chosen clique $S \subseteq N_F(v)$ satisfying $a_i < a_v$ for all $i \in S$ leaves $F \setminus \{v\}$ failing (and iterates sequentially using updated caps). In $(Y, p)$, for an ordered deletion sequence $M$ ($|M| \le 4$, nonnegative current caps, $6|M| - e_Y(M) - p(M) \le 23 - h$) with $k_i$ counting exemptions received by $i \in V(Y) \setminus M$, every $X \subseteq V(Y) \setminus M$ with $|X| \ge 3$ admits no $(b - k)$-payment and satisfies $\DelPot(X) \ge 12 + \sum_{i \in X} \min(k_i, b_i)$; in particular, every clique $S \subseteq N_Y(v)$ of strictly higher-load neighbors of $v \in V(Y)$ satisfies $|S| \le h - 6 - p_v$.
\item In a failed charged restriction $(F, Q, c)$, deleting either an ordered clique-exempted sequence $M$ as in~(3a) or an independent equal-cap pair $M = \{m_1, m_2\}$ ($a_{m_1} = a_{m_2} = a_0$) exempting disjoint cliques $K_1 \subseteq N_F(m_1) \cap N_F(m_2)$ and $K_2 \subseteq N_F(m_2) \cap N_F(m_1)$ (with $a_v \le a_0$ off $M$), followed by full-degree release of a cascade $R_0 \subseteq V(F) \setminus M$ (Lemma~\ref{lem:master_m1}(2a)), preserves cap failure on $S = V(F) \setminus (M \cup R_0)$ at charges $Q' = Q|_S + d_M - k|_S$ ($k$ summing exemptions), governed by~\eqref{eq:s2_m1_excess}.
\end{enumerate}

\item \emph{(Corollary M2.C1) Lower-neighbor deletion and load separation.} If $x \in L$ is an isolated unit in $(Y, p)$ ($N_Y(x) \cap L = \emptyset$) and $y \in N_Y(x)$ satisfies $p_y < p_x$, then $h = 11$, $p_y = 0$, $R := Y \setminus \{x, y\}$ at $q := p|_{V(R)} + d_{\{y\}} \le 6$ fails caps $10 - q$ with $H = \PiPot_R(R) = 12$, every proper induced subgraph of $R$ survives, $c = b|_{V(R)} - d_{\{x\}} \ge 1$ is nonpaying, and $y$ is nonadjacent to every neighbor $w \in N_Y(x)$ having $p_w > 0$.

\item \emph{(Corollary M2.C2) Unit-edge charge bound at $H = 12$.} In any proper induced restriction $(F, Q, c)$ of $(Y, p)$ ($F \subsetneq Y$, $|F| \ge 4$, $0 \le Q \le d_D - d_F$, $c \ge 1$ nonpaying) with $H = \PiPot_F(F) = 12$ that is not an $8$-clique of $c$-units, every $c$-unit edge $uv \in E(F)$ ($c_u = c_v = 1$) satisfies $Q_u \le 1$ and $Q_v \le 1$.

\item \emph{(Corollary M2.C3) Tight triangle test at $H = 12$.} In any proper induced restriction $(F, Q, c)$ of $(Y, p)$ ($F \subsetneq Y$, $|F| \ge 4$, $0 \le Q \le d_D - d_F$, $c \ge 1$ nonpaying) with $H = \PiPot_F(F) = 12$, if a $c$-unit triangle $T_0 \subseteq V(F)$ contains a vertex $y \in T_0$ with $Q_y \ge 2$, then $F$ is an $8$-clique of $c$-units with uniform charge $Q \equiv 4$.

\item \emph{(Corollary M2.C4) Charged edge estimate at $H \le 14$.} In any proper induced restriction $(F, Q, c)$ of $(Y, p)$ ($F \subsetneq Y$, $0 \le Q \le 7$, $Q \le d_D - d_F$, $c \ge 1$ nonpaying) with $H = \PiPot_F(F) \le 14$ and any $c$-unit edge $jk \in E(F)$:
\begin{enumerate}[label=(\roman*)]
\item if $|V(F) \setminus N_F[j]| \ge 2$, then $Q_j \le 2$;
\item if $V(F) \setminus (N_F[j] \cup N_F[k]) \neq \emptyset$, then $\min(Q_j, Q_k) \le 2$.
\end{enumerate}

\item \emph{(Corollary M2.C5) Three-mark $\DelPot(A) \le 17$ squeeze.} In $(Y, p)$, let $x \in L$, let $M \subseteq V(Y)$ be a $3$-element mark set containing a nonadjacent pair $\{r, a\} \subseteq N_Y(x)$, and let $U \subseteq V(Y) \setminus M$ satisfy $x \in U$ and $|U| \ge 4$. If $S := V(Y) \setminus (M \cup U)$ fails at caps $10 - p'$ for integral charges $p'_v = p_v + d_M(v) - \varepsilon_v$ ($\varepsilon \in \N^S$, $0 \le p'_v \le 8$, $p'_v \le d_D(v) - d_{Y[S]}(v)$), then there exists $Z \subseteq S$ ($|Z| \ge 3$) such that $A := V(Y) \setminus (Z \cup M) \supseteq U$ satisfies $\DelPot(A) = 17$, $N_Y(x) \cap L \cap A = \emptyset$, $F := Y[A \setminus \{x\}]$ ($|F| \ge 3$) with $Q := p|_{V(F)} + d_{V(Y) \setminus A}$ has nonpaying demands $c = b|_{V(F)} - d_{\{x\}} \ge 1$ and $\PiPot_F(F) = 12$, $h = 11$, and $p(M) = e_Y(M) = \varepsilon(Z) = 0$.
\end{enumerate}
\end{lemma}
\begin{proof}
We prove all eight items using Definition~\ref{def:loaded_failure} and the established results.
\begin{enumerate}[label=(\arabic*)]
\item Put $S_i := N_G(i) \setminus U$; since $\theta_i \le d_{G[U]}(i)$, $m \le |S_i| = d_G(i) - d_{G[U]}(i) \le a_i + c_i - \theta_i = a_i + k$, so $d = a_i + k + 1 - m \ge 1$. Reversing $U$-variables about $d_G|_U$ via Lemma~\ref{lem:reciprocal_reversal}(1) converts $\GraphPoly_G$ up to sign into $Q_{\mathrm{ext}} \GraphPoly_{G[U]}(z_U) \prod_{u \in U} \prod_{j \in N_G(u) \setminus U} (1 - x_j z_u)$, whose coefficients at $z_U^{\tilde{\theta}}$ vanish modulo $\CapIdeal_{a|_{R'}}$ whenever $\tilde{\theta} \ge c|_U$ (Definition~\ref{def:capped_ring}, Proposition~\ref{prop:capped_ring_semantics}(2)). Extracting $\theta|_{U \setminus \{i\}}$ (writing $t := z_i$) and dividing by the nonzero scalar $\coeff{z_U^\theta}{\GraphPoly_{G[U]}}$ leaves $Q_{\mathrm{ext}} t^{\theta_i} A(t) \prod_{j \in S_i} (1 - x_j t)$ (by homogeneity $|\theta| = e_G(U)$, no powers below $t^{\theta_i}$ occur, $A(0) = 1$, and $\deg A \le d_{G[U]}(i) - \theta_i = a_i + k - |S_i|$), whose powers $t^{\ge c_i}$ vanish in $R_{R', a|_{R'}}$. Canceling $t^{\theta_i}$ ($c_i - \theta_i = k$) yields $Q_{\mathrm{ext}} A(t) \prod_{j \in S_i} (1 - x_j t) = Q_{\mathrm{ext}} \sum_{v = 0}^{k - 1} q_v t^v$ ($q_0 = 1$) in $R_{R', a|_{R'}}[t]$. Multiplying in $R_{R', a|_{R'}}[[t]]$ by $\prod_{j \in B} (1 - x_j t)^{-1} = \sum_{s \ge 0} h_s(x_B) t^s$ leaves degree $\le (a_i + k - |S_i|) + (|S_i| - m) = d - 1$ on the left; extracting $\coeff{t^{d + u}}{(\cdot)}$ ($0 \le u < k$) gives $\sum_{v = 0}^{k - 1} h_{d + u - v}(x_B) (Q_{\mathrm{ext}} q_v) = 0$, and left-multiplying by $\operatorname{adj}(h_{d + u - v}(x_B))$ yields $D_B Q_{\mathrm{ext}} = D_B Q_{\mathrm{ext}} q_0 = 0$ in $R_{R', a|_{R'}}$.

For $m = 0$, $d - v \ge a_i + 2 > 0$ gives $D_\emptyset = 0$ and $0 < k d$ directly. For $m \ge 1$ ($B = \{b_1, \dots, b_m\}$), $h_{d + u - v}(x_B)$ is the weight sum of right/up unit lattice paths on $\Z \times \{1, \dots, m\}$ from $P_u = (-u, 1)$ to $Q_v = (d - v, m)$ weighting horizontal steps at height $j$ by $x_{b_j}$ and vertical steps by $1$. In $\det(h_{d + u - v}(x_B))$, swapping tails of the two smallest-indexed paths sharing the lexicographically first intersection vertex cancels all intersecting path tuples in pairs of opposite permutation signs. Planar vertex-disjoint tuples must pair $P_u \to Q_u$ ($\sigma = \mathrm{id}$, sign $+1$): writing $T_{u, 1} \le \dots \le T_{u, d}$ for the step heights of path $u$ and $r_u(j) := |\{c : T_{u, c} \le j\}|$, disjointness $-(u + 1) + r_{u + 1}(j) < -u + r_u(j - 1)$ for all $j$ is equivalent to $r_{u + 1}(j) \le r_u(j - 1)$, i.e., strict column increase $T_{u, c} < T_{u + 1, c}$ for all $0 \le u < k - 1$ and $1 \le c \le d$. If $\sum_{j = 1}^m \min(a_{b_j}, d) \ge k d$, choosing $0 \le \mu_j \le \min(a_{b_j}, d)$ with $\sum_j \mu_j = k d$ and filling $T_{u, c}$ row-by-row with the sorted word $1^{\mu_1} \cdots m^{\mu_m}$ avoids column repeats (since $\mu_j \le d$), producing $\mu \in \mathcal{B}_{a|_B}$ of degree $k d$ with $\coeff{x_B^\mu}{D_B} \ge 1$. Extracting $\coeff{x_B^\mu}{(D_B Q_{\mathrm{ext}})} = (\coeff{x_B^\mu}{D_B})(Q_{\mathrm{ext}}|_{x_B = 0})$ then contradicts $D_B Q_{\mathrm{ext}} = 0$ when $Q_{\mathrm{ext}}|_{x_B = 0} \neq 0$. In $(Y, p)$ with $|U| \ge 3$, $B$ independent of size $m \le 4$, and $p(B) \ge h + 6m - 23$ (automatic for $m \le 2$ as $h \le 11$, Theorem~\ref{thm:loaded_minimum_properties}(3)), Lemma~\ref{lem:master_m1}(1) with $M = B, k = 0$ gives $p + d_B \le 9$ and excess $h + 6m - p(B) - \DelPot(V(Y) \setminus (Z \cup B)) \le 23 - 12 = 11$ (Theorem~\ref{thm:loaded_minimum_properties}(4)), so $Q_{\mathrm{ext}}|_{x_B = 0} \neq 0$ by Proposition~\ref{prop:capped_ring_semantics}(4).

\item For~(2a), reversing $U$ about $d_G|_U$ and extracting $\theta|_{U \setminus D_0}$ leaves $Q_{\mathrm{ext}} A(t_{D_0}) \prod_{i \in D_0} F_i(t_i)$ ($F_i(t_i) := \prod_{j \in N_G(i) \setminus U} (1 - x_j t_i)$), where homogeneity $|\theta| = e_G(U)$ ensures every monomial $t_{D_0}^s$ of $A$ satisfies $\sum_{i \in D_0} s_i \ge \sum_{i \in D_0} \theta_i$, $0 \le s_i \le d_{G[U]}(i)$, and $\coeff{t_{D_0}^{\theta|_{D_0}}}{A} = \coeff{t_U^\theta}{\GraphPoly_{G[U]}} \neq 0$. For each $i \in D_0$, define $T_{i, u}(H) := \coeff{t_i^{\theta_i + d_i + u}}{(H(t_i) \prod_{j \in B_i} (1 - x_j t_i)^{-1})}$ ($0 \le u < k_i$), put $M_i := (h_{d_i + u - v}(x_{B_i}))_{0 \le u, v < k_i}$, and define $L_i(H) := \sum_{u = 0}^{k_i - 1} (\operatorname{adj} M_i)_{0, u} T_{i, u}(H_{\ge c_i})$ on the truncation $H_{\ge c_i}(t_i)$ to powers $\ge c_i$. For $\theta_i \le s \le d_{G[U]}(i)$, $H = t_i^s F_i(t_i)$ has no terms below $t_i^{\theta_i}$ and $(t_i^s F_i(t_i)) \prod_{j \in B_i} (1 - x_j t_i)^{-1}$ has degree $\le d_{G[U]}(i) + |N_G(i) \setminus U| - |B_i| = \theta_i + d_i - 1$, so $T_{i, u}(H) = 0$ and $L_i(t_i^s F_i(t_i)) = -\mathbf{1}_{s = \theta_i} R_i$. Applying $\bigotimes_{i \in D_0} L_i$ reads only powers $\ge c|_U$ (giving $0$ in $R_{V_G \setminus U, a|_{V_G \setminus U}}$) while every $s \neq \theta|_{D_0}$ in $A$ has $s_{i_0} > \theta_{i_0}$ at some $i_0 \in D_0$ and is killed by $L_{i_0}$, leaving $Q_{\mathrm{ext}} \prod_{i \in D_0} R_i = 0$. Tableau positivity from~(1) at degree $\sum_{i \in D_0} k_i d_i$ forbids simultaneous token placement when $Q_{\mathrm{ext}}|_{x_{B_{\mathrm{all}}} = 0} \neq 0$; for $D_0 = \{i, j\}$ ($k_i = k_j = 1$) and nonadjacent $B_i = B_j = \{x, y\}$ in $(Y, p)$ ($|U| \ge 3$), Theorem~\ref{thm:loaded_minimum_properties}(5a) gives survival and nonplacement means $a_x + a_y < a_i + a_j$, i.e., $p_x + p_y > p_i + p_j$.

For~(2b), if $T_0$ is connected of $c$-units rooted at $v = u_0$, ordering $V(T_0) = (u_0, u_1, \dots, u_{m - 1})$ with $d_r := |N_{F[T_0]}(u_r) \cap \{u_0, \dots, u_{r - 1}\}| \ge 1$ ($r \ge 1$) and extracting $\coeff{x_{u_r}^{d_r}}{(\cdot)}$ recursively from $r = m - 1$ down to $1$ gives $\coeff{x_v^0 \prod_{r = 1}^{m - 1} x_{u_r}^{d_r}}{\GraphPoly_{F[T_0]}} = \pm 1 \neq 0$ with $d_r \ge 1 = c_{u_r}$. Since $S' := V(F) \setminus (T_0 \cup I) \subseteq V(F) \setminus \{v\} \subsetneq V(Y)$ has $Q + d_I \le 9$ and subset excesses $H + 6|I| - Q(I) - \PiPot_F(V(F) \setminus (Z \cup I)) \le 11$ for $Z \subseteq S'$ ($|Z| \ge 3$), $F[S']$ survives by Lemma~\ref{lem:master_m1}(1), so $\GraphPoly_{F[V(F) \setminus T_0]}|_{x_I = 0} \neq 0$ (Proposition~\ref{prop:capped_ring_semantics}(4)). Applying~(1) with $k = 1$: for $I = \{z\}$ ($d = 11 - Q_v$), $\min(10 - Q_z, 11 - Q_v) < 11 - Q_v$ gives $Q_z \ge Q_v$; for nonadjacent $I = \{z_1, z_2\}$ ($d = 10 - Q_v \ge 3$), since $10 - Q_{z_1}, 10 - Q_{z_2} \ge 3 > 0$, $\min(10 - Q_{z_1}, 10 - Q_v) + \min(10 - Q_{z_2}, 10 - Q_v) < 10 - Q_v$ forces both minima to be $< 10 - Q_v$, hence $(10 - Q_{z_1}) + (10 - Q_{z_2}) < 10 - Q_v$, i.e., $Q_{z_1} + Q_{z_2} \ge 11 + Q_v$.

\item For~(3a), if $d_F(v) \le a_v$, failure of $F \setminus \{v\}$ holds by Lemma~\ref{lem:master_m1}(2a). Assume $b_v := d - a_v \ge 1$ ($d := d_F(v)$), put $Q_0 := \GraphPoly_{F \setminus \{v\}}$ in $R_{V(F) \setminus \{v\}, a|_{V(F) \setminus \{v\}}}$, and extract $\coeff{x_v^{d - j}}{\GraphPoly_F} = 0$ to obtain $Q_0 e_j(N_F(v)) = 0$ for $b_v \le j \le d$. With $s := |S|$, Proposition~\ref{prop:capped_ring_semantics}(3) reduces failure at $a - d_{\{v\}} + \mathbf{1}_S$ to showing
\[
Q_0 \prod_{i \in N_F(v) \setminus S} x_i = \coeff{t^{d - s}}{\left(Q_0 \frac{\prod_{i \in N_F(v)} (1 + x_i t)}{\prod_{i \in S} (1 + x_i t)}\right)} = \sum_{j = 0}^{d - s} (-1)^{d - s - j} Q_0 e_j(N_F(v)) h_{d - s - j}(S) = 0.
\]
Terms $j \ge b_v$ vanish by $Q_0 e_j(N_F(v)) = 0$. For $j < b_v$, $m := d - s - j \ge a_v + 1 - s$ (empty sum if $s = 0$). For $s > 0$, write $S = \{u_1, \dots, u_s\}$: in $\Q(x_S)[t]$, the degree-$\le (s - 1)$ polynomial $\sum_{r = 1}^s \frac{x_{u_r}^{s - 1}}{\prod_{\ell \neq r}(x_{u_r} - x_{u_\ell})} \prod_{\ell \neq r}(1 - x_{u_\ell} t)$ equals $1$ at $t = x_{u_1}^{-1}, \dots, x_{u_s}^{-1}$, hence equals $1$ identically; dividing by $\prod_{\ell = 1}^s (1 - x_{u_\ell} t)$ in $\Q(x_S)[[t]]$, extracting $\coeff{t^m}{(\cdot)}$, and multiplying by $\Vand(x_S)$ (Lemma~\ref{lem:vandermonde_kernel} convention) yields $\Vand(x_S) h_m(S) = \det(x_{u_r}^0, \dots, x_{u_r}^{s - 2}, x_{u_r}^{s - 1 + m})_{1 \le r \le s}$ in $\Q[x_S]$. Because $s - 1 + m \ge a_v > a_i$ for every $i \in S$, every term in the last column lies in $\CapIdeal_{a|_S}$, and since $\GraphPoly_{F[S]} = \pm \Vand(x_S)$ divides $Q_0$, $Q_0 h_m(S) = 0$. In $(Y, p)$ under an ordered deletion $M$ ($|M| \le 4$, $6|M| - e_Y(M) - p(M) \le 23 - h$), $p' = p + d_M - k$ satisfies $0 \le p' \le 9$; for $|X| \ge 3$ in $V(Y) \setminus M$, Lemma~\ref{lem:master_m1}(1) shows $Y[V(Y) \setminus (X \cup M)]$ survives (excess $\le h + (23 - h) - 12 = 11$), so Lemma~\ref{lem:reciprocal_reversal}(2b) forbids any $(b - k)$-payment on $X$. Given $0 \le \ell \le \min(k, b)$, an inclusion-minimal $X \subseteq V(Y) \setminus M$ of size $|X| \ge 3$ with $\DelPot'(X) := \DelPot(X) - \ell(X) \le 11$ equipped with loads $p'' := p|_X + d_{V(Y) \setminus X} - \ell \ge 0$ (as $\ell \le k \le d_M \le d_{V(Y) \setminus X}$) would satisfy $e_Y(Z) + p''(Z) - 6|Z| = \DelPot'(X) - \DelPot'(X \setminus Z) \le K(|Z|)$ for all nonempty $Z \subseteq X$: indeed $b_w - \ell_w \ge 0$ gives $\DelPot' \ge 4$ on singletons ($|Z| \ge 2 \implies 11 - 4 = 7 \le K(|Z|)$) and $\DelPot' \ge 8 - 1 = 7$ on pairs ($|Z| \ge 1 \implies 11 - 7 = 4 \le K(|Z|)$), while minimality of $X$ gives $\DelPot'(X \setminus Z) \ge 12$ when $|X \setminus Z| \ge 3$ ($Z \neq \emptyset$). Because $|X| < |Y|$, $(Y[X], p'')$ would survive by least-order minimality and reverse via Lemma~\ref{lem:reciprocal_reversal}(1) to a $(b - \ell)$-payment (hence $(b - k)$-payment) on $X$, impossible. Taking $M = \{v\}$ and $X = V(Y) \setminus \{v\}$ gives $h + 6 - p_v = \DelPot(V(Y) \setminus \{v\}) \ge 12 + |S|$. Clause~(3b) combines~(3a), Theorem~\ref{thm:clique_merge_and_cyclic_omissions}(3) on $Z = \{m_1, m_2\}$, and Lemma~\ref{lem:master_m1}(1)--(2a).

\item \emph{Proof of M2.C1.} Deleting $y$ exempting $\{x\}$ ($p_x > p_y$) via~(3a) and releasing $x$ (demand $1 - 1 = 0$) via~(3b) leaves $R = Y \setminus \{x, y\}$ failing at $q = p|_{V(R)} + d_{\{y\}} \le 6$ with $c = b|_{V(R)} - d_{\{x\}} \ge 1$ (as $N_Y(x) \cap L = \emptyset$). Any nonempty proper $Z \subsetneq V(R)$ has $A := V(Y) \setminus (Z \cup \{y\}) \supseteq \{x, w\}$ ($w \in V(R) \setminus Z$, $b_w \ge 2$), so $\DelPot(A) \ge 10$ (if $|A| = 2$, $8 + 1 + 2 - 1 = 10$; if $|A| \ge 3$, $\DelPot(A) \ge 12$ by Theorem~\ref{thm:loaded_minimum_properties}(4)), giving excess $h + 6 - p_y - \DelPot(A) \le 7 \le 11$ by~\eqref{eq:s2_m1_excess}. Thus proper restrictions of $R$ survive, $c$ is nonpaying (Lemma~\ref{lem:master_m1}(2b)), and Lemma~\ref{lem:master_m1}(3a) ($|V(R)| \ge 7 \ge 3$) gives $12 \le H = h + 6 - p_y - \DelPot(\{x\}) = h + 1 - p_y \le 12$, forcing $h = 11, p_y = 0, H = 12$. If $y$ saw $w \in N_Y(x)$ with $p_w > 0$, exempting the clique $\{x, w\}$ at $y$ would reduce $H$ to $11$ while keeping proper excesses $\le 7$, violating least-order minimality of $(Y, p)$.

\item \emph{Proof of M2.C2.} By Lemma~\ref{lem:master_m1}(2b),(3a)--(3b), $F$ fails at $10 - Q$, $Q \le 6$, and $|F| \ge 9$ (as $4 \le n \le 7 \implies \PiPot_F(F) \ge 14$, and $n = 8$ with $\PiPot_F(F) = 12$ forces an $8$-clique of $c$-units). If $Q_u \ge 2$ on $c$-unit edge $uv$, applying~(2b) on $T_0 = \{u, v\}$ ($\PiPot_F(A) \ge 9$ for $A \supseteq T_0$) gives $Q_z \ge Q_u \ge 2$ for all $z \in S := N_F(u) \setminus \{v\}$ ($12 + 6 - 9 \le 11$) and forbids any nonedge $\{z_1, z_2\} \subseteq S$ ($12 + 12 - 4 - 9 = 11$ vs.\ $Q_{z_1} + Q_{z_2} \le 12 < 11 + Q_u$). Hence $C := \{u\} \sqcup S$ is a clique of size $r := 11 - Q_u \le 8$ (Theorem~\ref{thm:no_biplanar_k9}), so $3 \le Q_u \le 6$ and $e_F(C) + Q(C) - 6r \ge \binom{r}{2} + r(5 - r) = \frac{r(9 - r)}{2} \ge 4$. Since $|V(F) \setminus C| \ge 2$ would give $H - \PiPot_F(V(F) \setminus C) \le 12 - 9 = 3 < 4$, we must have $V(F) \setminus C = \{v\}$, $|F| = 9$, $r = 8$, $Q_u = 3$. By Theorem~\ref{thm:no_biplanar_k9}, $e_F(F) \le \binom{9}{2} - 1 = 35$, so $c(F) = 12 + e_F(F) - 36 \le 11$, leaving $\ge 7$ $c$-units in $F$; repeating at $u$ with two other $c$-units $v', v'' \in C \setminus \{u\}$ forces $V(F) \setminus \{v'\}$ and $V(F) \setminus \{v''\}$ to be $8$-cliques, making $F \cong K_9$, contradicting Theorem~\ref{thm:no_biplanar_k9}.

\item \emph{Proof of M2.C3.} Here $|F| \ge 8$, $Q \le 6$, and $F$ fails at $10 - Q$. On $T_0 = \{y, u_1, u_2\}$ with $Q_y \ge 2$, applying~(2b) on edges $\{y, u_1\}$ and $\{y, u_2\}$ gives $Q_z \ge Q_y \ge 2$ for every $z \in N_F[y]$ and forbids every nonedge inside $N_F(y)$ ($12 + 12 - 4 - 9 = 11$ vs.\ $\le 12 < 11 + Q_y$). Thus $N_F[y]$ is a clique of size $r := 12 - Q_y \le 8$ (Theorem~\ref{thm:no_biplanar_k9}), so $Q_y \ge 4$ ($r \in \{6, 7, 8\}$) and $e_F(N_F[y]) + Q(N_F[y]) - 6r \ge \binom{r}{2} + r(6 - r) = \frac{r(11 - r)}{2} \ge 12 = H$. By~\eqref{eq:s2_m1_excess} and Lemma~\ref{lem:master_m1}(3a), $V(F) \setminus N_F[y] = \emptyset$, so $V(F) = N_F[y]$, $r = 8$, $Q \equiv 4$, and $c \equiv 1$.

\item \emph{Proof of M2.C4.} Suppose $a_0 := Q_j \ge 3$ and put $B := N_F[j] \setminus \{k\}$, of size $\ell := 11 - a_0 \in \{4, \dots, 8\}$, with $|V(F) \setminus B| \ge 2$ (in~(ii) assuming $Q_j, Q_k \ge 3$), so $|F| \ge 6$ and $F$ fails at $10 - Q$ (Lemma~\ref{lem:master_m1}(2b)). Deleting any $i \in B \setminus \{j\}$ of $Q_i < a_0$ exempting $\{j\}$ and releasing $\{j, k\}$ via~(3b) gives excess $\le 14 + 6 - 9 = 11$ ($Q' \le 8$), surviving by Lemma~\ref{lem:master_m1}(1), contradiction; thus $Q_i \ge a_0$ on $B$. Merging any nonedge $\{i_1, i_2\} \subseteq B$ with $Q_{i_1} + Q_{i_2} \le 10 + a_0$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions}(1) suppressing at $Y_0 = \{j\}$ (merged cap $(10 - Q_{i_1}) + (10 - Q_{i_2}) - (10 - a_0) \ge 0$), releasing $\{j, k\}$, and extracting $\coeff{x_m^0}{(\cdot)}$ (Proposition~\ref{prop:capped_ring_semantics}(4)) gives $Q'' \le 9$ and excess $\le 14 + 12 - 2 a_0 - 9 \le 11$, contradiction; thus every nonedge in $B$ has $Q$-sum $\ge 11 + a_0$. Setting $u_i := Q_i - a_0 \ge 0$, $U_{\mathrm{sum}} := \sum_{i \in B} u_i$, and letting $E_{\mathrm{non}}$ be the nonedges in $B$, summing $u_{i_1} + u_{i_2} \ge \ell$ over $E_{\mathrm{non}}$ (each $i \in B \setminus \{j\}$ lies in $\le \ell - 2$ nonedges) gives $\ell |E_{\mathrm{non}}| \le (\ell - 2) U_{\mathrm{sum}}$, so $U_{\mathrm{sum}} \ge |E_{\mathrm{non}}|$ (and at $a_0 = 3, \ell = 8$, $|E_{\mathrm{non}}| \ge 1 \implies U_{\mathrm{sum}} \ge 8$ and $6 U_{\mathrm{sum}} \ge 8 |E_{\mathrm{non}}|$, forcing $U_{\mathrm{sum}} - |E_{\mathrm{non}}| \ge 2$). Hence $e_F(B) + Q(B) - 6\ell = \frac{\ell(9 - \ell)}{2} + U_{\mathrm{sum}} - |E_{\mathrm{non}}| \ge 4$ (and $\ge 6$ whenever $a_0 \ge 4$ or $|E_{\mathrm{non}}| \ge 1$). In~(i), $|V(F) \setminus B| \ge 3$ gives $H - \PiPot_F(V(F) \setminus B) \le 14 - 12 = 2 < 4$, impossible. In~(ii) with $w \in V(F) \setminus (N_F[j] \cup N_F[k])$, $H - \PiPot_F(V(F) \setminus B) \le 14 - 9 = 5$ forces $a_0 = 3$, $|E_{\mathrm{non}}| = 0$ ($B \cong K_8$), and $V(F) \setminus B = \{k, w\}$; symmetry at $k$ forces $V(F) \setminus (N_F[k] \setminus \{j\}) = \{j, w\}$, making $B \sqcup \{k\} \cong K_9$, contradicting Theorem~\ref{thm:no_biplanar_k9}.

\item \emph{Proof of M2.C5.} Because $Y[S]$ fails at $10 - p'$ with $0 \le p' \le 8$, Lemma~\ref{lem:master_m1}(1) yields $Z \subseteq S$ ($|Z| \ge 3$) violating budget $11$, so $A := V(Y) \setminus (Z \cup M) \supseteq U$ satisfies $\DelPot(A) \le h + 6 - p(M) - e_Y(M) - \varepsilon(Z) \le 17$. Put $M_x := \{x\} \cup (N_Y(x) \cap L \cap A)$; by Theorem~\ref{thm:unit_sites_matching}(2), either $M_x = \{x\}$ ($\DelPot(M_x) = 5$) or $M_x = \{x, x'\}$ ($\DelPot(M_x) = 9$) with no vertex of $A \setminus M_x$ in $L \cap N_Y(M_x)$. On $F := Y[A \setminus M_x]$ ($|F| \ge 4 - |M_x| \ge 2$) with $Q := p|_{V(F)} + d_{V(Y) \setminus A}$, Theorem~\ref{thm:short_clique_boundary}(2) ensures $c_v = b_v - d_{M_x}(v) \ge 1$ for all $v \in V(F)$, and $\DelPot(A) = \DelPot(M_x) + \PiPot_F(F)$. If a nonempty $W_0 \subseteq V(F)$ paid $c$ via row $\theta$ (forcing $e_Y(W_0) \ge |W_0| \implies |W_0| \ge 3$), extracting $\coeff{x_x^0}{(\cdot)}$ (and $\coeff{x_{x'}^1}{(\cdot)}$ if $M_x = \{x, x'\}$) in $\GraphPoly_{Y[W_0 \sqcup M_x]}$ forces all cuts between $M_x$ and $W_0$ toward $W_0$, producing a row on $W_0 \sqcup M_x$ ($|W_0 \sqcup M_x| \ge 4$) that is $1$-short solely at $x$ with nonadjacent exterior neighbors $r, a \in N_Y(x) \setminus A$, contradicting Theorem~\ref{thm:short_clique_boundary}(1b). Thus $c$ is nonpaying on $F$. By Lemma~\ref{lem:master_m1}(3a), $M_x = \{x, x'\}$ would give $\DelPot(A) = 9 + \PiPot_F(F) \ge 9 + 9 = 18 > 17$, impossible; hence $M_x = \{x\}$, $|F| = |A| - 1 \ge 3$, $\PiPot_F(F) \ge 12$, and $17 \ge h + 6 - p(M) - e_Y(M) - \varepsilon(Z) \ge 5 + \PiPot_F(F) \ge 17$ forces equality throughout.
\end{enumerate}
\end{proof}

\begin{lemma}[Master Lemma M3: Single and Two-Stage Nonedge Mergers with Common-Clique Suppression]\label{lem:master_m3}
Let $(Y, p)$ be a least-order loaded failure inside a finite simple biplanar cap-$10$ failure $D$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Single nonedge merger, cascade release, and last-duplicate omission.} Let $(F, Q, c)$ be an induced restriction of $(Y, p)$ failing at caps $a_v = 10 - Q_v$ ($0 \le Q_v \le 10$), and let $B = \{r, s\} \subseteq V(F)$ be two distinct nonadjacent vertices sharing a common-neighbor clique $K \subseteq N_F(r) \cap N_F(s)$ such that $a_m := a_r + a_s - \max\bigl(\{a_r, a_s\} \cup \{a_v : v \in K\}\bigr) \ge 0$ (automatic whenever $Q_r + Q_s \le 10$). Identifying $\{r, s\}$ into $m$ of cap $a_m$ while suppressing one duplicate spoke to each $v \in K$, releasing any cascade $R_0 \subseteq V(F) \setminus B$ of vertices reaching nonpositive current demand, and extracting $\coeff{x_m^0}{(\cdot)}$ while optionally omitting one duplicate spoke on any clique $K_{\mathrm{dup}} \subseteq (N_F(r) \cap N_F(s)) \setminus (K \cup R_0)$ satisfying $a_y \le a_m$ for all $y \in K_{\mathrm{dup}}$ (automatic for any such clique when $Q_r = Q_s = 0$, as $a_m = 10$) leaves the simple induced subgraph $F[S]$ ($S := V(F) \setminus (B \cup R_0)$) failing at charges
\[
Q'_v := Q_v + d_B(v) - \mathbf{1}_{v \in (K \setminus R_0) \sqcup K_{\mathrm{dup}}} \qquad (v \in S).
\]

\item \emph{(Corollary M3.C1) Common-pair merger at a $(1, 2)$-demand edge.} In $(Y, p)$, let $xv \in E(Y)$ satisfy $b_x = 1$ and $b_v = 2$, let $B = \{r, s\} \subseteq N_Y(x) \cap N_Y(v)$ be two distinct nonadjacent common neighbors of $x$ and $v$, and let $E_0 \subseteq (N_Y(r) \cap N_Y(s) \cap N_Y(x) \cap N_Y(v)) \setminus \{x, v\}$ satisfy $|E_0| \le 1$. Then $R := Y \setminus (\{x, v\} \sqcup B)$ at charges $q_w := p_w + d_B(w) - \mathbf{1}_{w \in E_0} \le 7$ ($w \in V(R)$) fails caps $10 - q$, every proper induced subgraph of $R$ survives, $c_w = b_w - d_{\{x, v\}}(w) - \mathbf{1}_{w \in E_0} \ge 1$ is nonpaying, and $12 \le H = \PiPot_R(R) = h + 2 - p(B) - |E_0| \le 13 - |E_0|$. In particular:
\begin{enumerate}[label=(\alph*)]
\item $p_r + p_s \le h - 10 - |E_0| \le 1 - |E_0|$ (if $|E_0| = 1$, then $h = 11$, $p_r = p_s = 0$, $H = 12$, and $b_{e_0} \ge 4$ for $E_0 = \{e_0\}$);
\item $x$ is isolated in $L$ ($N_Y(x) \cap L = \emptyset$) and $(N_Y(x) \cap N_Y(v) \cap W) \setminus B = \emptyset$;
\item if $p_r = p_s = 0$ and $E_0 = \emptyset$, no $c$-unit of $R$ lies in $N_Y(r) \cap N_Y(s)$.
\end{enumerate}

\item \emph{Two-stage kept-letter identification.} In the setting of~(1), before extracting $\coeff{x_m^0}{(\cdot)}$ (in the failed multigraph $G_2$ on $\{m\} \sqcup S$, where $a_m \ge 10 - Q(B)$, $\mu_{G_2}(m, d) = 2$ for every $d \in (N_F(r) \cap N_F(s)) \setminus (K \cup R_0)$, and $\mu_{G_2}(m, w) = 0$ for every $w \in S \setminus (N_F(r) \cup N_F(s))$), let $w \in S \setminus (N_F(r) \cup N_F(s))$ and let $D_1 \subseteq (N_F(r) \cap N_F(s) \cap N_F(w)) \setminus (K \cup R_0)$ be a clique (e.g.\ a singleton $\{d\}$) such that $a_{m'} := a_m + a_w - \max\bigl(\{a_m, a_w\} \cup \{a_u : u \in D_1\}\bigr) \ge 0$ (automatic whenever $a_m + a_w \ge 10$, in particular whenever $Q(B) + Q_w \le 10$). Merging $\{m, w\}$ into $m'$ suppressing one duplicate spoke to each $d \in D_1$, releasing any second full-degree cascade $R_1 \subseteq S \setminus \{w\}$, and extracting $\coeff{x_{m'}^0}{(\cdot)}$ leaves the simple induced subgraph $F[S \setminus (\{w\} \cup R_1)]$ failing at charges $Q''_u := Q_u + d_{B \sqcup \{w\}}(u) - \mathbf{1}_{u \in ((K \setminus R_0) \sqcup D_1) \setminus R_1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use Definition~\ref{def:loaded_failure}, Proposition~\ref{prop:capped_ring_semantics}, Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Theorem~\ref{thm:loaded_minimum_properties}, Theorem~\ref{thm:short_clique_boundary}, Lemma~\ref{lem:master_m1}, and Lemma~\ref{lem:master_m2}.
\begin{enumerate}[label=(\arabic*)]
\item Since $K$ is already a clique in $F$, Theorem~\ref{thm:clique_merge_and_cyclic_omissions}(1) merges $\{r, s\}$ into $m$ of cap $a_m \ge 0$ without adding any edges inside $V(F) \setminus B$, giving $\mu(m, v) = d_B(v) - \mathbf{1}_{v \in K}$ (in particular $\mu(m, d) = 2$ for $d \in (N_F(r) \cap N_F(s)) \setminus K$). Releasing $R_0$ via Lemma~\ref{lem:master_m1}(2a) preserves failure on $G_2$ with vertex set $\{m\} \sqcup S$ at unchanged caps $(a_m, a|_S)$. Because every $y \in K_{\mathrm{dup}}$ satisfies $\mu_{G_2}(m, y) = 2$ and $a_y \le a_m$, applying the doubled-spoke rule of Theorem~\ref{thm:clique_merge_and_cyclic_omissions}(2) at hub $z = m$ with clique $Y = K_{\mathrm{dup}}$ (and Proposition~\ref{prop:capped_ring_semantics}(4) when $K_{\mathrm{dup}} = \emptyset$) yields failure of $F[S]$ at caps $a_v - (d_B(v) - \mathbf{1}_{v \in (K \setminus R_0) \sqcup K_{\mathrm{dup}}}) = 10 - Q'_v$.

\item In $(Y, p)$, $p_r, p_s \le 5$ (Theorem~\ref{thm:loaded_minimum_properties}(4)) implies $p_r + p_s \le 10$, and $K := \{x, v\} \sqcup E_0 \subseteq N_Y(r) \cap N_Y(s)$ is a clique of size $2 + |E_0|$. Applying~(1) with $K_{\mathrm{dup}} = \emptyset$: after suppressing one spoke at each vertex of $K$, $x$ has degree $d_Y(x) - 1 = a_x$ (demand $0$) and releases, reducing $v$'s degree to $d_Y(v) - 2 = a_v$ (demand $0$) so $R_0 = (x, v)$ releases, leaving $R = Y \setminus (\{x, v\} \sqcup B)$ failing at $q_w = p_w + d_B(w) - \mathbf{1}_{w \in E_0} \le 7$ ($0 \le q_w \le d_D(w) - d_R(w)$) with demands $c_w = b_w - d_{\{x, v\}}(w) - \mathbf{1}_{w \in E_0}$. Note $\DelPot(\{x, v\}) = 8 + (1 + 2) - 1 = 10$. For any nonempty proper $Z \subsetneq V(R)$, $V(Y) \setminus (Z \sqcup B) \supseteq \{x, v\} \sqcup (V(R) \setminus Z)$ has size $\ge 3$, so $\DelPot(V(Y) \setminus (Z \sqcup B)) \ge 12$ (Theorem~\ref{thm:loaded_minimum_properties}(4)) and~\eqref{eq:s2_m1_excess} of Lemma~\ref{lem:master_m1}(1) gives $e_R(Z) + q(Z) - 6|Z| \le 11 + 12 - 0 - 12 = 11$; thus all proper induced subgraphs of $R$ survive, $c \ge 1$ is nonpaying (Lemma~\ref{lem:master_m1}(2b)), and since $|V(R)| = |Y| - 4 \ge 5 \ge 3$ (Theorem~\ref{thm:loaded_minimum_properties}(3)), Lemma~\ref{lem:master_m1}(3a) and~\eqref{eq:s2_m1_excess} give $12 \le H = h + 12 - p(B) - \DelPot(\{x, v\}) - |E_0| = h + 2 - p(B) - |E_0| \le 13 - |E_0|$. This immediately proves~(2a). For~(2b), any unit mate $x' \in N_Y(x) \cap L$ cannot lie in $B \subseteq N_Y(v)$ by Theorem~\ref{thm:short_clique_boundary}(2) ($b_v = 2$) and cannot lie in $V(R)$ since $c_{x'} \le 1 - 1 = 0$ would contradict $c \ge 1$; similarly any $w \in (N_Y(x) \cap N_Y(v)) \setminus B$ has $1 \le c_w = b_w - 2 - \mathbf{1}_{w \in E_0}$, forcing $b_w \ge 3$ (and $b_{e_0} \ge 4$ on $E_0$). For~(2c), if $p_r = p_s = 0$ ($a_m = 10$) and $E_0 = \emptyset$, any $u \in V(R) \cap N_Y(r) \cap N_Y(s)$ with $c_u = 1$ could be taken as $K_{\mathrm{dup}} = \{u\}$ in~(1), dropping $u$'s demand on $R$ to $0$ and releasing $u$ via Lemma~\ref{lem:master_m1}(2a) (or Lemma~\ref{lem:master_m2}(3b)) to make $R \setminus \{u\}$ fail at $10 - q|_{V(R) \setminus \{u\}}$, contradicting proper survival of $R$.

\item In the failed multigraph $G_2$ on $\{m\} \sqcup S$, $\mu_{G_2}(m, w) = 0$ and every $d \in D_1$ satisfies $\mu_{G_2}(m, d) = 2$ and $\mu_{G_2}(w, d) = 1$, while $D_1$ is already a clique in $S$. Applying Theorem~\ref{thm:clique_merge_and_cyclic_omissions}(1) to $\{m, w\}$ with common-neighbor clique $D_1$ creates $m'$ of cap $a_{m'} \ge 0$ without adding edges inside $S \setminus \{w\}$, with spoke multiplicity $\mu(m', u) = (d_B(u) - \mathbf{1}_{u \in K}) + d_{\{w\}}(u) - \mathbf{1}_{u \in D_1} = d_{B \sqcup \{w\}}(u) - \mathbf{1}_{u \in (K \setminus R_0) \sqcup D_1}$ for $u \in S \setminus \{w\}$ (reducing each $d \in D_1$ by $1$ in total degree). Releasing $R_1$ via Lemma~\ref{lem:master_m1}(2a) and extracting $\coeff{x_{m'}^0}{(\cdot)}$ via Proposition~\ref{prop:capped_ring_semantics}(4) leaves $F[S \setminus (\{w\} \cup R_1)]$ failing at caps $10 - Q''$.
\end{enumerate}
\end{proof}

\begin{lemma}[Master Lemma M4: Symmetric Diagonal Propagation and Euler-Derivation Contact Equality]\label{lem:master_m4}
Let $F = (V_F, E_F)$ be a finite simple graph failing at caps $a \in \N^{V_F}$ with demands $c_v := d_F(v) - a_v$ ($v \in V_F$), let $U \subsetneq V_F$ be nonempty with exterior $E := V_F \setminus U$, define the capped exterior annihilator quotient algebra
\[
\mathcal{R}_E := R_{E, a|_E} \big/ \Ann_{R_{E, a|_E}}\bigl(\overline{\GraphPoly_{F[E]}}\bigr),
\]
and for each $i \in U$ define $A_i(s) := \prod_{j \in N_F(i) \cap E} (1 - x_j s) \in \mathcal{R}_E[s]$ and $\widetilde{A}_i(s) := A_i(-s) = \prod_{j \in N_F(i) \cap E} (1 + x_j s) \in \mathcal{R}_E[s]$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Reversed cut product and symmetric diagonal propagation.} In $\mathcal{R}_E[z_U]$, every coefficient of $\GraphPoly_{F[U]}(z_U) \prod_{i \in U} A_i(z_i)$ at $z_U^\theta$ with $\theta \ge c|_U$ vanishes in $\mathcal{R}_E$. Suppose $x, y \in U$ are adjacent ($c_x \le 2, c_y \le 2$), and extracting fixed exponents $\theta_0 \in \N^{U \setminus \{x, y\}}$ with $\theta_0 \ge c|_{U \setminus \{x, y\}}$ yields $(z_x - z_y) G(z_x, z_y) A_x(z_x) A_y(z_y)$ where $G(z_x, z_y) = \sum_{d \ge 2} G_d(z_x, z_y) \in \mathcal{R}_E[z_x, z_y]$ is symmetric ($G(z_x, z_y) = G(z_y, z_x)$) with homogeneous degree-$2$ part $G_2(z_x, z_y) = \lambda (z_x^2 + z_y^2) + \mu z_x z_y$ ($\lambda, \mu \in \Q$) satisfying $\mu \neq 0$ and $\mu \neq \lambda$ (in particular when $G_2 = \mu z_x z_y$ or $G_2 = \lambda (z_x + z_y)^2$ with $\mu, \lambda \in \Q^\times$). Then $A_x(s) = A_y(s)$ in $\mathcal{R}_E[s]$.

\item \emph{Vandermonde linear-sum and Euler derivation switch.} Suppose $U = \{x, y, u_2, \dots, u_k\}$ is a $(k + 1)$-clique in $F$ ($k \ge 1$) with $c_x \le 1$, $c_y \le 1$, and $c_{u_r} \le r$ for $2 \le r \le k$. Then the quadratic Euler derivation $\mathcal{D} := \sum_{j \in E} x_j^2 \frac{\partial}{\partial x_j}$ preserves the ideal of $\Q[x_E]$ defining $\mathcal{R}_E$, $\sum_{j \in N_F(x) \cap E} x_j^r = \sum_{j \in N_F(y) \cap E} x_j^r$ holds in $\mathcal{R}_E$ for every integer $r \ge 1$, and $A_x(s) = A_y(s)$ (equivalently $\widetilde{A}_x(s) = \widetilde{A}_y(s)$) in $\mathcal{R}_E[s]$.

\item \emph{Neighborhood equality from contact-polynomial equality.} Suppose $F$ is an induced restriction of $(Y, p)$ at $a = 10 - Q$ ($0 \le Q \le d_D - d_F$) and $A_x(s) = A_y(s)$ in $\mathcal{R}_E[s]$. If $F[E]$ survives at reduced caps $a|_E - d_{\{x\}}$ and $a|_E - d_{\{y\}}$, then $|N_F(x) \cap E| = |N_F(y) \cap E|$; if moreover $F[E \setminus \{z\}]$ survives at caps $a|_{E \setminus \{z\}} - d_{\{x, z\}}$ for every $z \in E \setminus N_F(x)$, then $N_F(x) \cap E = N_F(y) \cap E$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use Definition~\ref{def:loaded_failure}, Proposition~\ref{prop:capped_ring_semantics}, Lemma~\ref{lem:reciprocal_reversal}, and Lemma~\ref{lem:master_m1}.
\begin{enumerate}[label=(\arabic*)]
\item Factoring $\GraphPoly_F(x_U, x_E) = \pm \GraphPoly_{F[E]}(x_E) \GraphPoly_{F[U]}(x_U) \prod_{i \in U} \prod_{j \in N_F(i) \cap E} (x_i - x_j)$ and reversing $U$-variables about $d_F|_U$ via Lemma~\ref{lem:reciprocal_reversal}(1) ($x_i \mapsto z_i^{-1}$ multiplied by $\prod_{i \in U} z_i^{d_F(i)}$, using $d_F(i) = d_{F[U]}(i) + |N_F(i) \cap E|$) yields $\bigl(\prod_{i \in U} z_i^{d_F(i)}\bigr) \GraphPoly_F(z_U^{-1}, x_E) = \pm \GraphPoly_{F[E]}(x_E) \GraphPoly_{F[U]}(z_U) \prod_{i \in U} A_i(z_i)$. Since the $z_i$-degree of the right-hand side is at most $d_F(i)$ and $c_i \le \theta_i \le d_F(i) \iff 0 \le d_F(i) - \theta_i \le a_i$, failure $\GraphPoly_F \in \CapIdeal_a$ and Proposition~\ref{prop:capped_ring_semantics}(2) force $\coeff{z_U^\theta}{\bigl(\GraphPoly_{F[U]}(z_U) \prod_{i \in U} A_i(z_i)\bigr)} = 0$ in $\mathcal{R}_E$ for all $\theta \ge c|_U$.

Put $H(z_x, z_y) := G(z_x, z_y) A_x(z_x) A_y(z_y)$ and $h_{p, q} := \coeff{z_x^p z_y^q}{H}$. Because $c_x, c_y \le 2$, $\coeff{z_x^u z_y^v}{((z_x - z_y) H)} = h_{u - 1, v} - h_{u, v - 1} = 0$ in $\mathcal{R}_E$ for all $u, v \ge 2$, so stepping along the anti-diagonal gives $h_{1 + k, 1} = h_{k, 2} = \dots = h_{1, 1 + k}$ for every integer $k \ge 1$. Write $A_x(s) = \sum_{r \ge 0} \alpha_r s^r$ and $A_y(s) = \sum_{r \ge 0} \beta_r s^r$ ($\alpha_0 = \beta_0 = 1$), and induct on $k \ge 1$ assuming $\alpha_r = \beta_r$ for $0 \le r < k$. In $H = \sum_{d \ge 2} G_d(z_x, z_y) \sum_{p, q \ge 0} \alpha_p \beta_q z_x^p z_y^q$ at total degree $d + p + q = k + 2$, every term with $d \ge 3$ has $p + q \le k - 1$ (so $p, q < k$) and every $d = 2$ term with $1 \le p \le k - 1$ also has $p, q < k$; by the induction hypothesis and symmetry of $G_d$, those partial sums are symmetric in $(z_x, z_y)$ and cancel in $h_{1 + k, 1} - h_{1, 1 + k}$. Only $G_2(z_x, z_y)(\alpha_k z_x^k + \beta_k z_y^k)$ remains, giving
\[
0 = h_{1 + k, 1} - h_{1, 1 + k} = \begin{cases}
(\mu - \lambda)(\alpha_1 - \beta_1) & (k = 1), \\
\mu (\alpha_k - \beta_k) & (k \ge 2).
\end{cases}
\]
Since $\mu - \lambda, \mu \in \Q^\times$, $\alpha_k = \beta_k$ for all $k \ge 1$, proving $A_x(s) = A_y(s)$ in $\mathcal{R}_E[s]$.

\item Because $U$ is a $(k + 1)$-clique, $\GraphPoly_{F[U]}(z_U) = \pm \Vand(z_x, z_y, z_{u_2}, \dots, z_{u_k})$ is homogeneous of degree $e_F(U) = \binom{k + 1}{2}$. By~(1), extracting $\theta = (1, 1, 2, 3, \dots, k) \ge c|_U$ (of sum $|\theta| = e_F(U) + 1$) vanishes in $\mathcal{R}_E$. Any nonzero contribution to $z_U^\theta$ must take degree $e_F(U)$ from $\Vand(z_U)$ (a permutation of $(0, 1, \dots, k)$) and degree $1$ from $\prod_{i \in U} A_i(z_i)$; since no permutation of $(0, 1, \dots, k)$ assigns $1$ to both $x$ and $y$, the degree-$1$ contact factor must fall on $x$ or $y$, pairing with the opposite-sign Vandermonde permutations $(0, 1, 2, \dots, k)$ and $(1, 0, 2, \dots, k)$ to yield $\sum_{j \in N_F(x) \cap E} x_j = \sum_{j \in N_F(y) \cap E} x_j$ in $\mathcal{R}_E$.

Let $\mathcal{J}_E := \{g \in \Q[x_E] : g \GraphPoly_{F[E]} \in \CapIdeal_{a|_E}\}$ be the ideal defining $\mathcal{R}_E = \Q[x_E] / \mathcal{J}_E$. For every $j \in E$, $\mathcal{D}(x_j^{a_j + 1}) = (a_j + 1) x_j^{a_j + 2} \in \CapIdeal_{a|_E}$, so $\mathcal{D}(\CapIdeal_{a|_E}) \subseteq \CapIdeal_{a|_E}$ by the Leibniz rule; on each edge factor of $\GraphPoly_{F[E]}$, $\mathcal{D}(x_u - x_w) = x_u^2 - x_w^2 = (x_u + x_w)(x_u - x_w)$, so $\mathcal{D}(\GraphPoly_{F[E]}) = \Lambda_E \GraphPoly_{F[E]}$ with $\Lambda_E := \sum_{uw \in E(F[E])} (x_u + x_w)$. Hence for any $g \in \mathcal{J}_E$, $\mathcal{D}(g) \GraphPoly_{F[E]} = \mathcal{D}(g \GraphPoly_{F[E]}) - \Lambda_E (g \GraphPoly_{F[E]}) \in \CapIdeal_{a|_E}$, proving $\mathcal{D}(\mathcal{J}_E) \subseteq \mathcal{J}_E$. Since $\mathcal{D}^{r - 1}(x_j) = (r - 1)! \, x_j^r$, applying $\frac{1}{(r - 1)!} \mathcal{D}^{r - 1}$ in $\mathcal{R}_E$ equates the power sums $p_r(N_F(x) \cap E) = p_r(N_F(y) \cap E)$ for all $r \ge 1$. By Newton's identity $m \, e_m(S) = \sum_{r = 1}^m (-1)^{r - 1} e_{m - r}(S) p_r(S)$ ($m \ge 1$, $e_0 = 1$, invertible $m \in \Q^\times$), induction on $m$ gives $e_m(N_F(x) \cap E) = e_m(N_F(y) \cap E)$ in $\mathcal{R}_E$ for all $m \ge 1$, so $A_x(s) = A_y(s)$ and $\widetilde{A}_x(s) = A_x(-s) = A_y(-s) = \widetilde{A}_y(s)$ in $\mathcal{R}_E[s]$.

\item Put $S_x := N_F(x) \cap E$ and $S_y := N_F(y) \cap E$. By Proposition~\ref{prop:capped_ring_semantics}(3) (and Lemma~\ref{lem:master_m1}(1) when checking survival), survival of $F[E]$ at $a|_E - d_{\{x\}}$ means $\bigl(\prod_{j \in S_x} x_j\bigr) \GraphPoly_{F[E]} \notin \CapIdeal_{a|_E}$, i.e., $\coeff{s^{|S_x|}}{A_x(s)} \neq 0$ in $\mathcal{R}_E$; thus $A_x(s) = A_y(s)$ gives $|S_x| \le |S_y|$, and symmetrically $|S_y| \le |S_x|$, so $|S_x| = |S_y|$ and $\bigl(\prod_{j \in S_x} x_j\bigr) \GraphPoly_{F[E]} \equiv \bigl(\prod_{j \in S_y} x_j\bigr) \GraphPoly_{F[E]} \pmod{\CapIdeal_{a|_E}}$. If some $z \in S_y \setminus S_x$ existed, specializing $x_z = 0$ via Proposition~\ref{prop:capped_ring_semantics}(4) kills the right-hand side while leaving the left-hand side equal up to sign to $\bigl(\prod_{w \in E \setminus \{z\}} x_w^{d_{\{x, z\}}(w)}\bigr) \GraphPoly_{F[E \setminus \{z\}]} \notin \CapIdeal_{a|_{E \setminus \{z\}}}$ (by survival at $a|_{E \setminus \{z\}} - d_{\{x, z\}}$ and Proposition~\ref{prop:capped_ring_semantics}(3)), a contradiction. Thus $S_y \subseteq S_x$ and $|S_x| = |S_y|$ gives $S_x = S_y$.
\end{enumerate}
\end{proof}

\section{Residual Unit Components and Double-Neighborhood Structure}\label{sec:unit-components}

Throughout this section, let $D = (V(D), E(D))$ be a nonempty connected finite simple biplanar graph with $\delta(D) \ge 11$ hypothetically failing cap $10$, and let $(Y, p)$ be a least-order loaded failure inside $D$ as in Definition~\ref{def:loaded_failure} and Theorem~\ref{thm:loaded_minimum_properties}. Recall that $a_v = 10 - p_v$, $b_v = d_Y(v) + p_v - 10 \ge 1$, $\DelPot(X) = 4|X| + b(X) - e_Y(X)$ for $X \subseteq V(Y)$, and $h = \DelPot(Y) = e(Y) + p(Y) - 6|Y| \le 11$. We partition $V(Y) = L \sqcup W \sqcup T$ into units $L = \{v \in V(Y) : b_v = 1\}$, doubles $W = \{v \in V(Y) : b_v = 2\}$, and active centers $T = \{v \in V(Y) : b_v \ge 3\}$, and write $\xi = \sum_{z \in T} (b_z - 2)$ for the center budget. For any proper induced subgraph $F \subset V(Y)$ carrying integral charges $Q : V(F) \to \N$ with $0 \le Q_v \le d_D(v) - d_F(v)$ (in particular whenever $0 \le Q_v \le p_v + d_{Y \setminus F}(v)$), we write $c_v = d_F(v) + Q_v - 10$, $\PiPot_F(S) = 4|S| + c(S) - e_F(S)$ for $S \subseteq V(F)$, and $H = \PiPot_F(F) = e(F) + Q(F) - 6|F|$. A vertex $v \in V(F)$ is a \emph{$c$-unit} if $c_v = 1$ and a \emph{$c$-double} if $c_v = 2$; we say $(F, Q)$ is \emph{nonpaying} if $c_v \ge 1$ for all $v \in V(F)$ and no nonempty induced $U \subseteq V(F)$ admits a nonzero collected coefficient $\coeff{x^\theta}{\GraphPoly_{F[U]}} \neq 0$ with $\theta_u \ge c_u$ for all $u \in U$.

\subsection{Unit-Pair Excess, Double Connections, and Lower-Neighbor Releases}

\begin{lemma}[Matched unit load bound and strict four-part excess from eight units]\label{lem:matched_unit_load_le_one}
Let $(Y, p)$ be a least-order loaded failure inside $D$.
\begin{enumerate}[label=(\roman*)]
\item Every unit $x \in L$ that has a unit mate $y \in N_Y(x) \cap L$ satisfies $p_x \le 1$ (and hence $|N_Y(x) \setminus L| = 10 - p_x \ge 9$, while every isolated unit $x \in L$ satisfies $|N_Y(x) \setminus L| = 11 - p_x \ge 6$).
\item Let $V(Y) \setminus L = U_1 \sqcup U_2 \sqcup U_3 \sqcup U_4$ be any partition of the non-unit vertices into four (possibly empty) sets, put $f = \sum_{i=1}^4 e_Y(U_i)$, and for $1 \le i < j \le 4$ define
\[
S_{ij} \;=\; e_Y(U_i \cup U_j) - b(U_i \cup U_j) + \sum_{x \in L} \max\bigl(0,\, d_{U_i}(x) - 1,\, d_{U_j}(x) - 1\bigr).
\]
If $|L| \ge 8$, then $\sum_{1 \le i < j \le 4} S_{ij} > 2f$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Definition~\ref{def:loaded_failure} and Theorem~\ref{thm:loaded_minimum_properties}, $|Y| \ge 9$, $b_v \ge 1$, $0 \le p_v \le h - 6 \le 5$, and $\DelPot(X) \ge 5, 9, 12$ on nonempty proper subsets of sizes $1, 2, \ge 3$. We first observe that $|Y| \ge 10$: if $|Y| = 9$, then $e(Y) \le \binom{9}{2} = 36$ and $4|Y| + b(Y) - e(Y) = h \le 11$ force $b(Y) \le 11$, so at least $7$ vertices lie in $L$; by Theorem~\ref{thm:unit_sites_matching}, $Y[L]$ has maximum degree at most $1$ and therefore misses at least $\binom{7}{2} - 3 = 18$ edges, contradicting $e(Y) \ge 36 + 9 - 11 = 34$.

For (i), suppose $xy \in E(Y[L])$ with $p_x \ge 2$. By the unit-edge exterior clique clause of Theorem~\ref{thm:loaded_minimum_properties}, $S = \{x\} \cup (N_Y(x) \setminus \{y\})$ is a clique of size $|S| = 1 + (11 - p_x - 1) = 11 - p_x$ in which every vertex has load at least $p_x$. By Theorem~\ref{thm:no_biplanar_k9}, $|S| \le 8$, so $3 \le p_x \le 5$. Thus
\[
e_Y(S) + p(S) - 6|S| \;\ge\; \binom{11 - p_x}{2} + (11 - p_x) p_x - 6(11 - p_x) \;=\; \frac{(11 - p_x)(p_x - 2)}{2} \;\ge\; 4.
\]
On the other hand, $|Y| \ge 10$ and $|S| \le 8$ give $|V(Y) \setminus S| \ge 2$, so the subset-excess identity of Lemma~\ref{lem:master_m1} yields $e_Y(S) + p(S) - 6|S| = h - \DelPot(V(Y) \setminus S) \le 11 - 9 = 2$, a contradiction. Hence $p_x \le 1$ on every matched unit, and the non-unit degree bounds follow from $d_Y(x) = 11 - p_x$ and Theorem~\ref{thm:unit_sites_matching}.

For (ii), write $\ell = |L|$, $m = e_Y(L)$, $U = V(Y) \setminus L$, $\xi = b(U) - 2|U| \ge 0$, and $\sigma = 6|Y| - 12 - e(Y) \ge 0$ (by Lemma~\ref{lem:euler_planar_biplanar}). Summing $b_v = d_Y(v) + p_v - 10$ over $V(Y)$ gives $2e(Y) + p(Y) - 10|Y| = \ell + 2(|Y| - \ell) + \xi = 2|Y| - \ell + \xi$. Combining this with $h = e(Y) + p(Y) - 6|Y|$ and $e(Y) = 6|Y| - 12 - \sigma$ gives
\[
p(Y) \;=\; 12 + h + \sigma, \qquad \xi \;=\; \ell + h - 12 - \sigma.
\]
In $\sum_{1 \le i < j \le 4} e_Y(U_i \cup U_j) - 2f$, each edge inside a single part $U_i$ is counted $3 - 2 = 1$ time and each edge between distinct parts is counted once, so the difference equals $e_Y(U) = e(Y) - \sum_{x \in L} d_Y(x) + m = e(Y) - 11\ell + p(L) + m$. Likewise $\sum_{1 \le i < j \le 4} b(U_i \cup U_j) = 3 b(U) = 6(|Y| - \ell) + 3\xi$. Writing $r_x = d_L(x) \in \{0, 1\}$, $a_i(x) = d_{U_i}(x)$, and $C_x = \sum_{1 \le i < j \le 4} \max(0, a_i(x) - 1, a_j(x) - 1)$, we have $m = \frac{1}{2}\sum_{x \in L} r_x$ and therefore
\begin{align*}
\sum_{1 \le i < j \le 4} S_{ij} - 2f
&\;=\; e_Y(U) - 3b(U) + \sum_{x \in L} C_x \\
&\;=\; (6|Y| - 12 - \sigma - 11\ell + p(L) + m) - 6(|Y| - \ell) - 3(\ell + h - 12 - \sigma) + \sum_{x \in L} C_x \\
&\;=\; 24 - 3h + 2\sigma + \sum_{x \in L}\Bigl(C_x + p_x + \frac{r_x}{2} - 8\Bigr).
\end{align*}
Fix $x \in L$; its four nonnegative integers $a_1(x), \dots, a_4(x)$ sum to $q_x := 11 - p_x - r_x \ge 6$. If $\max_i a_i - \min_i a_i \ge 2$, transferring $1$ from a largest entry $M$ to a smallest entry $s \le M - 2$ does not increase $\max(0, M - 1, s - 1) = M - 1$ (which becomes $\max(0, M - 2, s) \le M - 1$), and for each remaining entry $z$ it does not increase $\max(0, M - 1, z - 1) + \max(0, s - 1, z - 1)$ by convexity of $t \mapsto \max(0, t - 1, z - 1)$. Hence $C_x$ is minimized when the four entries differ by at most $1$: writing $q_x = 4u + r$ with $u \ge 1$ and $0 \le r < 4$, there are $r$ parts of size $u + 1$ and $4 - r$ parts of size $u$, so
\[
C_x \;\ge\; F_0(q_x) \;:=\; 6(u - 1) + 6 - \binom{4 - r}{2}.
\]
Evaluating $w_x := F_0(11 - p_x - r_x) + p_x + \frac{r_x}{2} - 8$ gives:
\begin{itemize}
\item for isolated units ($r_x = 0$, $0 \le p_x \le 5$, $q_x = 11 - p_x$): the values of $F_0(q_x)$ are $(12, 11, 9, 6, 5, 4)$, yielding $w_x = (4, 4, 3, 1, 2, 2)$ for $p_x = (0, 1, 2, 3, 4, 5)$;
\item for matched units ($r_x = 1$, $p_x \in \{0, 1\}$ by (i), $q_x \in \{10, 9\}$): $F_0(q_x) = (11, 9)$ and $w_x = (\tfrac{7}{2}, \tfrac{5}{2})$, so each matched edge contributes at least $\tfrac{5}{2} + \tfrac{5}{2} = 5$.
\end{itemize}
In particular, $w_x \ge 1$ for every isolated unit, with $w_x = 1$ if and only if $r_x = 0$ and $p_x = 3$, and $w_x \le 2$ on an isolated unit forces $p_x \in \{3, 4, 5\}$.

Now suppose for contradiction that $\ell \ge 8$ and $\sum_{1 \le i < j \le 4} S_{ij} \le 2f$. Rearranging the identity above gives
\[
3(11 - h) + 2\sigma + \sum_{x \in L} w_x \;\le\; 9.
\]
Since $\sum_{x \in L} w_x \ge 5m + (\ell - 2m) = \ell + 3m$ and $3(11 - h) + 2\sigma \ge 0$, having $m \ge 1$ forces $\ell \le 9 - 3m \le 6 < 8$, impossible. Thus $m = 0$ (all $\ell \ge 8$ units are isolated). Because $\sum_{x \in L} w_x \ge \ell \ge 8$, we cannot have $11 - h \ge 1$ or $\sigma \ge 1$ (either would add at least $3$ or $2$, making the left-hand side at least $10 > 9$); hence $h = 11$, $\sigma = 0$, and $p(Y) = 12 + 11 + 0 = 23$. Finally, $\sum_{x \in L} w_x \le 9$ with $\ell \ge 8$ and $w_x \ge 1$ forces at least $\ell - 1 \ge 7$ units to have $w_x = 1$ (hence $p_x = 3$) and the remaining unit(s) to have $w_x \le 2$ (hence $p_x \ge 3$), giving $p(Y) \ge p(L) \ge 8 \cdot 3 = 24 > 23$, a contradiction. Thus $\sum_{1 \le i < j \le 4} S_{ij} > 2f$.
\end{proof}

\begin{lemma}[A single short power forces residual degree at least two]\label{lem:short_power_residual_degree_ge_two}
Let $(Y, p)$ be a least-order loaded failure inside $D$, and let $U \subseteq V(Y)$ with $|U| \ge 3$ admit a nonzero collected coefficient $\coeff{x^\theta}{\GraphPoly_{Y[U]}} \neq 0$ satisfying $\theta_i = b_i - 1$ at a distinguished site $i \in U$ and $\theta_j \ge b_j$ for all $j \in U \setminus \{i\}$. Put $r_i := d_U(i) - b_i + 1$. Then $r_i \ge 2$. Moreover, if $r_i = 2$, then $|U| \ge 4$, $p_i = 2$, and $C_i := \{i\} \cup (N_Y(i) \setminus U)$ is an $8$-clique in which every vertex has load at least $2$, $p(C_i) \le 19$, and $|C_i \cap L| \le 1$. In particular, if two nonadjacent doubles $v, w \in W$ share three pairwise nonadjacent common unit neighbors $x_1, x_2, x_3 \in L$, then on $U = \{v, w, x_1, x_2, x_3\}$ every vertex $i \in U$ admits such a $1$-short row with $r_i = 2$.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:short_clique_boundary} (using Definition~\ref{def:loaded_failure} and $|U| \ge 3$), $N_Y(i) \setminus U$ is a clique in which every vertex has load at least $p_i$, so $C_i = \{i\} \cup (N_Y(i) \setminus U)$ is a clique of order
\[
s \;=\; 1 + d_Y(i) - d_U(i) \;=\; 1 + (10 + b_i - p_i) - (b_i - 1 + r_i) \;=\; 12 - p_i - r_i
\]
with $p_u \ge p_i$ for all $u \in C_i$. By Theorem~\ref{thm:no_biplanar_k9}, $s \le 8$. Since $V(Y) \setminus C_i \supseteq U \setminus \{i\}$ has size at least $2$, Lemma~\ref{lem:master_m1} and Theorem~\ref{thm:loaded_minimum_properties} give
\[
g(C_i) \;:=\; e_Y(C_i) + p(C_i) - 6s \;=\; h - \DelPot(V(Y) \setminus C_i) \;\le\; 11 - 9 \;=\; 2,
\]
and $g(C_i) \le 11 - 12 = -1$ whenever $|U| \ge 4$.

If $r_i \le 1$, then $p_i = 12 - s - r_i \ge 12 - 8 - 1 = 3$ and $s \ge 12 - 5 - 1 = 6$ (since $p_i \le 5$ and $r_i = d_U(i) - \theta_i \ge 0$), so $g(C_i) \ge \binom{s}{2} + s p_i - 6s = \frac{s(2p_i + s - 13)}{2} \ge \frac{s(p_i - 2)}{2} \ge 3 > 2$, impossible. Thus $r_i \ge 2$.

Now assume $r_i = 2$, so $s = 10 - p_i \le 8$ and hence $p_i \ge 2$. We cannot have $|U| = 3$: otherwise $e_Y(U) \le 3$ forces $b(U) - 1 \le \sum_{u \in U} \theta_u = e_Y(U) \le 3$, so $b(U) \le 4$, while $d_U(i) = b_i + 1 \le 2$ requires $b_i = 1$ ($i \in L$) and $d_U(i) = 2$; then the remaining two vertices of $U$ have demands either $(1, 1)$ (giving a connected $3$-vertex subgraph in $Y[L]$, contradicting Theorem~\ref{thm:unit_sites_matching}) or $(1, 2)$ with $e_Y(U) = 3$ (a triangle of two adjacent units and a shared double, contradicting Theorem~\ref{thm:short_clique_boundary}). Hence $|U| \ge 4$, so $g(C_i) \le -1$. Since $s = 10 - p_i$,
\[
-1 \;\ge\; g(C_i) \;=\; \binom{s}{2} + p(C_i) - 6s \;=\; \frac{s(p_i - 3)}{2} + \sum_{u \in C_i} (p_u - p_i) \;\ge\; \frac{s(p_i - 3)}{2},
\]
which forces $p_i = 2$, $s = 8$, and $p(C_i) = 6 \cdot 8 - \binom{8}{2} + g(C_i) \le 20 - 1 = 19$. Because $C_i$ is a clique with all loads at least $2$, it cannot contain two units (which would form a unit edge of endpoint loads at least $2$, contradicting Theorem~\ref{thm:unit_edge_loads_le_one}).

Finally, when $U = \{v, w\} \cup \{x_1, x_2, x_3\} \cong K_{2,3}$ with $v, w \in W$ nonadjacent and $x_1, x_2, x_3 \in L$ independent, we have $\GraphPoly_{Y[U]} = \pm \prod_{\ell=1}^3 (x_{x_\ell} - x_v)(x_{x_\ell} - x_w)$. Extracting $x_{x_1}^1 x_{x_2}^1 x_{x_3}^1$ leaves $\pm (x_v + x_w)^3$, whose coefficients at $x_v^1 x_w^2$ and $x_v^2 x_w^1$ are $\pm 3 \neq 0$ (giving $1$-short rows at $v$ and $w$ with $d_U = 3, b = 2, r = 2$); extracting $x_{x_1}^0 x_{x_2}^1 x_{x_3}^1$ instead forces $x_v x_w$ from $x_1$'s two edges and leaves $\pm x_v x_w (x_v + x_w)^2$, whose coefficient at $x_v^2 x_w^2$ is $\pm 2 \neq 0$ (giving a $1$-short row at $x_1$, and symmetrically at $x_2, x_3$, with $d_U = 2, b = 1, r = 2$).
\end{proof}

\begin{lemma}[At most two connections between two doubles through units or a direct edge]\label{lem:double_pair_unit_connections_le_two}
In a least-order loaded failure $(Y, p)$, let $v, w \in W$ be distinct doubles ($b_v = b_w = 2$). Then $\mathbf{1}_{vw \in E(Y)}$ plus the number of distinct connected components of $Y[L]$ touching both $N_Y(v)$ and $N_Y(w)$ is at most $2$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:unit_sites_matching}, and Theorem~\ref{thm:short_clique_boundary}, each component of $Y[L]$ is an isolated unit or a matching edge, and no double sees both ends of a unit edge. Hence each component of $Y[L]$ touching both $N_Y(v)$ and $N_Y(w)$ furnishes a unique induced $v$--$w$ path of length $2$ ($v$--$i$--$w$, \emph{even}) or length $3$ ($v$--$r$--$s$--$w$ along a unit edge $rs$, \emph{odd}), and distinct components are anticomplete. Including the direct edge $vw$ (length $1$, \emph{odd}) when present, suppose for contradiction that at least three such connections exist. Select three of them, let $U \subseteq V(Y)$ be their vertex union ($4 \le |U| \le 8$), and put $R = V(Y) \setminus U$ and $S_u = N_Y(u) \cap R$ for $u \in U$.

In $\GraphPoly_{Y[U]}$ (Definition~\ref{def:graph_polynomial}), extracting exponent $1$ at the internal unit $i$ of an even path $(x_i - x_v)(x_i - x_w)$ yields $-(x_v + x_w)$; extracting $(1, 1)$ at $(r, s)$ on an odd length-$3$ path $(x_v - x_r)(x_r - x_s)(x_s - x_w)$ yields $x_v - x_w$; and the direct edge yields $\pm(x_v - x_w)$. Hence, with $j \in \{0, 1, 2, 3\}$ odd paths among the three, extracting exponent $1$ at every vertex of $U \setminus \{v, w\}$ leaves $\pm(x_v - x_w)^j (x_v + x_w)^{3 - j}$, whose coefficients at $x_v^1 x_w^2$ and $x_v^2 x_w^1$ equal $\pm(3 - 2j) \in \{\pm 1, \pm 3\} \neq 0$. Thus $v$ and $w$ both admit $1$-short rows on $U$ with $d_U(v) = d_U(w) = 3$, so $r_v = r_w = 2$; by Lemma~\ref{lem:short_power_residual_degree_ge_two}, $p_v = p_w = 2$ and $\{v\} \cup S_v$, $\{w\} \cup S_w$ are $8$-cliques ($|S_v| = |S_w| = 7$). Moreover, setting exponent $0$ at an internal unit $u$ of one non-direct path (and $1$ at its mate if length $3$) forces $\pm x_v x_w$ from that path; whenever the other two paths have the same parity, multiplying by $\pm(x_v \pm x_w)^2$ gives $\coeff{x_v^2 x_w^2}{} = \pm 2 \neq 0$, a $1$-short row at $u$ with $d_U(u) = 2$ and $r_u = 2$.

Work in the capped exterior quotient ring (Definition~\ref{def:capped_ring}, Proposition~\ref{prop:capped_ring_semantics})
\[
\mathcal{R}_R \;=\; \Q[x_R] \Big/ \Bigl(\CapIdeal_{10 - p|_R} + \Ann_{\Q[x_R]/\CapIdeal_{10 - p|_R}}(\GraphPoly_{Y[R]})\Bigr), \qquad F_u(t) \;=\; \prod_{a \in S_u} (1 - x_a t) \in \mathcal{R}_R[t] \quad (u \in U).
\]
By Lemma~\ref{lem:reciprocal_reversal}, reversing $U$-variables about $d_Y|_U$ sends $\GraphPoly_Y$ up to sign to $\GraphPoly_{Y[R]} \GraphPoly_{Y[U]}(z) \prod_{u \in U} F_u(z_u)$, whose coefficients at $z^\theta$ vanish in $\mathcal{R}_R$ whenever $\theta \ge b|_U$. Notice that for any $u \in U$ having a $1$-short row $\theta$ on $U$ with $r_u = 2$ ($d_U(u) = \theta_u + 2$), extracting $\theta|_{U \setminus \{u\}}$ leaves $z_u^{\theta_u} A_0(z_u) F_u(z_u)$ with $A_0(0) \in \Q^\times$ and $\deg A_0 \le 2$ whose coefficients at $z_u^m$ vanish for all $m \ge \theta_u + 1$; hence $A_0(0)^{-1} A_0(t) F_u(t) = 1$, i.e., $1 / F_u(t) = 1 + s_u t + q_u t^2$ in $\mathcal{R}_R[[t]]$ for elements $s_u, q_u \in \mathcal{R}_R$.

\emph{Case 1: $j \in \{1, 3\}$ (an odd number of odd paths).} If a length-$3$ path $v$--$r$--$s$--$w$ is selected, the remaining two paths have equal parity ($0$ or $2$ odd paths), so both $r$ and $s$ admit $1$-short rows with $r_r = r_s = 2$; Lemma~\ref{lem:short_power_residual_degree_ge_two} forces $p_r = p_s = 2$, contradicting Theorem~\ref{thm:unit_edge_loads_le_one} ($p_r, p_s \le 1$). Otherwise $j = 1$ with direct edge $vw \in E(Y)$ and two even paths $v$--$x_1$--$w$, $v$--$x_2$--$w$ ($U = \{v, w, x_1, x_2\}$). Reversing $U$ and extracting $z_{x_1}^1 z_{x_2}^1$ leaves $(z_v - z_w)(z_v + z_w + s'_{x_1} z_v z_w)(z_v + z_w + s'_{x_2} z_v z_w) F_v(z_v) F_w(z_w)$ vanishing at all powers $\ge (2, 2)$ in $\mathcal{R}_R$ (where $s'_{x_\ell} = \sum_{a \in S_{x_\ell}} x_a$). Because $(z_v + z_w)^2 = z_v^2 + 2 z_v z_w + z_w^2$ has invertible diagonal multipliers, symmetric diagonal propagation (Lemma~\ref{lem:master_m4}) yields $F_v(t) = F_w(t)$ in $\mathcal{R}_R[t]$, and in particular $\coeff{t^7}{F_v(t)} = \coeff{t^7}{F_w(t)}$ in $\mathcal{R}_R$. If some $z \in S_v \setminus S_w$ existed, setting $x_z = 0$ in $\GraphPoly_{Y[R]} \coeff{t^7}{F_v} \equiv \GraphPoly_{Y[R]} \coeff{t^7}{F_w} \pmod{\CapIdeal_{10 - p|_R}}$ annihilates the left-hand side while turning the right-hand side up to sign into $\GraphPoly_{Y[R \setminus \{z\}]}$ at caps $10 - (p + d_{\{w, z\}})$, which survives by Lemma~\ref{lem:master_m1} and Theorem~\ref{thm:loaded_minimum_properties} since $p + d_{\{w, z\}} \le 7$ and every nonempty $Z \subseteq R \setminus \{z\}$ has excess $h + 12 - p_w - p_z - \DelPot(Y \setminus (Z \cup \{w, z\})) \le 11 + 12 - 2 - 12 = 9 \le 11$ ($Y \setminus (Z \cup \{w, z\}) \supseteq \{v, x_1, x_2\}$). Hence $S_v = S_w$, and $S_v \cup \{v, w\}$ is a $9$-clique, contradicting Theorem~\ref{thm:no_biplanar_k9}.

For the remaining even cases $j \in \{0, 2\}$, set $h_0 = s_v / 2$, $k_0 = s_w / 2$, $c = h_0 + k_0$, $e = h_0 - k_0$, and form the auxiliary algebra
\[
\mathcal{A} \;=\; \mathcal{R}_R[x, y] \big/ (x^2 + 2h_0 x + q_v,\; y^2 + 2k_0 y + q_w),
\]
which by monic division is a free $\mathcal{R}_R$-module on $\{1, X, Y_0, X Y_0\}$ where $X = x + h_0$ ($X^2 = h_0^2 - q_v$), $Y_0 = y + k_0$ ($Y_0^2 = k_0^2 - q_w$), $Z = X + Y_0$, and $M = X - Y_0$. Whenever positive powers $\ge 1$ are extracted on $U \setminus \{v, w\}$ after reversing $U$, the resulting expression $H(z_v, z_w) F_v(z_v) F_w(z_w)$ ($\deg H \le (3, 3)$) has no terms of bidegree $\ge (2, 2)$, so splitting it into terms of $z_v$-degree $\le 1$ plus terms of $z_w$-degree $\le 1$, multiplying by $(1 + 2h_0 z_v + q_v z_v^2)(1 + 2k_0 z_w + q_w z_w^2)$ truncated to $(3, 3)$, and applying $x^3 y^3 (\cdot)(1/x, 1/y)$ yields $x^3 y^3 H(1/x, 1/y) = 0$ in $\mathcal{A}$. On an even path $v$--$i$--$w$ where $1/F_i(t) = 1 + s_i t + q_i t^2$ (so $F_i(t) = 1 - s_i t + (s_i^2 - q_i) t^2 - \dots$), $(z_i - z_v)(z_i - z_w) F_i(z_i)$ has $-\coeff{z_i^1}{} = z_v + z_w + s_i z_v z_w$ and $\coeff{z_i^2}{} + s_i \coeff{z_i^1}{} = 1 - q_i z_v z_w$; under $xy \cdot (\cdot)(1/x, 1/y)$ these give the two valid factor choices $Z + a_i$ (where $a_i := s_i - c$) and $xy - q_i$. On an odd path, extracting internal unit powers $(1)$ (or $(1, 1)$ on $v$--$r$--$s$--$w$, where $\coeff{z_r^1 z_s^1}{(z_r - z_v)(z_r - z_s)(z_s - z_w) F_r(z_r) F_s(z_s)} = (z_w - z_v) + \delta z_v z_w$) yields under $xy \cdot (\cdot)(1/x, 1/y)$ a factor $M + d_\ell$ ($d_\ell \in \mathcal{R}_R$).

\emph{Case 2: $j = 0$ (three even paths $v$--$i_\ell$--$w$, $\ell = 1, 2, 3$).} Here $U \cong K_{2,3}$, so Lemma~\ref{lem:short_power_residual_degree_ge_two} gives $p = 2$, $7$-clique exteriors, and $1/F_u(t) = 1 + s_u t + q_u t^2$ for all five vertices of $U$. In $\mathcal{A}$:
\begin{itemize}
\item $\prod_{\ell=1}^3 (Z + a_\ell) = 0$: since $Z^2 = X^2 + Y_0^2 + 2 X Y_0$ and $Z^3 = (3 X^2 + Y_0^2) Y_0 + (X^2 + 3 Y_0^2) X$, reading the $X Y_0$ basis coefficient gives $2(a_1 + a_2 + a_3) = 0$; the $X - Y_0$ difference of linear basis coefficients then gives $2(X^2 - Y_0^2) = 0$, so $X^2 = Y_0^2 =: D = h_0^2 - q_v = k_0^2 - q_w$, whence $Z^3 = 4 D Z$ and the remaining coefficients give $a_1 a_2 + a_2 a_3 + a_3 a_1 = -4D$ and $a_1 a_2 a_3 = 0$.
\item Notice $2(xy - q_{i_\ell}) - (Z + a_\ell)(Z - a_\ell - c) = e M + B_\ell$ where $B_\ell := 2(h_0 k_0 - D - q_{i_\ell}) + a_\ell^2 + c a_\ell$, and $M Z = X^2 - Y_0^2 = 0$. Multiplying by $\prod_{m \neq \ell} (Z + a_m)$ kills $(Z + a_\ell)\prod_{m \neq \ell}(Z + a_m) = 0$, leaving $(e M + B_\ell)\prod_{m \neq \ell}(Z + a_m) = 0$; its $X Y_0$ coefficient is $2 B_\ell = 0$ (so $q_{i_\ell} = h_0 k_0 - D + (a_\ell^2 + c a_\ell)/2$), and its $X$ coefficient is $e \prod_{m \neq \ell} a_m = 0$, which together with $\sum a_\ell = 0$ and $\sum_{m < n} a_m a_n = -4D$ gives $e a_\ell^2 = 0$ and $e D = 0$.
\end{itemize}
Adjoin a formal square root $r^2 = D$ via the injective monic extension $\mathcal{R}_R[r]/(r^2 - D)$, and set $A = h_0 + r$, $B = h_0 - r$, so $1/F_v(t) = (1 + A t)(1 + B t)$ and $F_v(t) = \sum_{m \ge 0} (-1)^m B_m(A, B) t^m$ where $B_m(A, B) = \sum_{q=0}^m A^q B^{m-q}$. Because $\deg F_v \le 7$, $B_m(A, B) = 0$ for all $m \ge 8$; in particular $A^9 = A B_8(A, B) - B_9(A, B) = 0$ and $B^9 = 0$. Writing $\Phi_8(u, U_2) := B_8(u + \sqrt{U_2}, u - \sqrt{U_2}) \in \Q[u, U_2]$ (so $\Phi_8(h_0, D) = 0$, $\Phi_8(k_0, D) = 0$, and $\Phi_8(s_{i_\ell}/2, s_{i_\ell}^2/4 - q_{i_\ell}) = 0$), observe that $s_{i_\ell}/2 = (c + a_\ell)/2$ and $s_{i_\ell}^2/4 - q_{i_\ell} = e^2/4 + D - a_\ell^2/4$. Multiplying $\sum_{\ell=1}^3 \Phi_8(s_{i_\ell}/2, s_{i_\ell}^2/4 - q_{i_\ell}) = 0$ by $D$ and using $e D = 0$ replaces $k_0$ by $h_0$ ($c/2 \mapsto h_0$, $e \mapsto 0$); since the sum is symmetric in $(a_1, a_2, a_3)$ and $(a_1, a_2, a_3)$ shares the exact elementary symmetric functions $(0, -4r^2, 0)$ with $(0, 2r, -2r)$, it evaluates to $D\bigl(\Phi_8(h_0, r^2) + \Phi_8(h_0 + r, 0) + \Phi_8(h_0 - r, 0)\bigr) = D(0 + 9 A^8 + 9 B^8) = 0$. Using $4D = (A - B)^2$ and $A^9 = B^9 = 0$ gives $0 = (A^2 - 2AB + B^2)(A^8 + B^8) = A^8 B^2 + A^2 B^8$; multiplying by $B^4$ and $A^4$ yields $A^8 B^6 = A^6 B^8 = 0$, and $0 = A^6 B_8(A, B) = A^6 B^8 + A^7 B^7 + A^8 B^6$ yields $A^7 B^7 = 0$. Hence every degree-$14$ monomial in $(A, B)$ vanishes, so every weight-$14$ multiple of $D$ in $(h_0, k_0, D)$ (with $\operatorname{wt}(h_0) = \operatorname{wt}(k_0) = 1, \operatorname{wt}(D) = 2$, where $e D = 0$ equates $k_0$ to $h_0$) vanishes! Moreover, $\Phi_8(h_0, D) = 9 h_0^8 + D(\dots) = 0$ and $\Phi_8(k_0, D) = 9 k_0^8 + D(\dots) = 0$ place $h_0^8$ and $k_0^8$ in the ideal generated by $D$. Without the $D$ prefactor, $\sum_{\ell=1}^3 \Phi_8((c + a_\ell)/2, e^2/4 + D - a_\ell^2/4)$ is a symmetric polynomial in $(a_1, a_2, a_3)$ with elementary symmetric functions $(0, -4D, 0)$, so modulo $D$ we may set $a_1 = a_2 = a_3 = 0$ and $D = 0$, obtaining $3 B_8(h_0, k_0)$. Multiplying by $h_0^3 k_0^3$ gives a weight-$14$ relation $3 h_0^3 k_0^3 \sum_{q=0}^8 h_0^q k_0^{8-q} \equiv 0 \pmod{D}$; every weight-$14$ multiple of $D$ is $0$, and every term $q \neq 4$ contains $h_0^{\ge 8}$ or $k_0^{\ge 8}$ (hence is also a weight-$14$ multiple of $D$), leaving $3 h_0^7 k_0^7 = 0$. Therefore $\coeff{t^7}{F_v(t)} \cdot \coeff{t^7}{F_w(t)} \equiv (-8 h_0^7)(-8 k_0^7) = 0 \pmod{D}$ (at weight $14$), so $\coeff{t^7}{F_v(t)} \cdot \coeff{t^7}{F_w(t)} = 0$ in $\mathcal{R}_R$. Yet this product is up to sign the exterior incidence monomial from $\{v, w\}$ into $R$, corresponding to charging $d_{\{v, w\}}$ onto $R$, where $p + d_{\{v, w\}} \le 7$ and nonempty $Z \subseteq R$ has excess $h + 12 - p_v - p_w - \DelPot(Y \setminus (Z \cup \{v, w\})) \le 11 + 12 - 4 - 12 = 7 \le 11$ ($Y \setminus (Z \cup \{v, w\}) \supseteq \{i_1, i_2, i_3\}$), contradicting survival by Lemma~\ref{lem:master_m1} and Theorem~\ref{thm:loaded_minimum_properties}.

\emph{Case 3: $j = 2$ (two odd paths and one even path $v$--$i$--$w$).} By Lemma~\ref{lem:short_power_residual_degree_ge_two}, $v, w, i$ all have $p = 2$, $7$-clique exteriors, and $1/F_u(t) = 1 + s_u t + q_u t^2$. In $\mathcal{A}$, the two odd paths give $M + d_1, M + d_2$ and $i$ gives $Z + a_i$ ($a_i = s_i - c$) or $xy - q_i$. First, $(M + d_1)(M + d_2)(Z + a_i) = 0$: since $M^2 = X^2 + Y_0^2 - 2 X Y_0$ and $M Z = X^2 - Y_0^2$, the $X Y_0$ coefficient is $-2 a_i = 0$ ($s_i = c$), and then the $X$ and $Y_0$ coefficients force $X^2 = Y_0^2 =: D$ and $d_1 d_2 = 0$. Writing $d = d_1 + d_2$, we have $(M + d_1)(M + d_2) = M^2 + d M$, $M Z = 0$, $M^3 = 4 D M$, and $xy = (X - h_0)(Y_0 - k_0) = h_0 k_0 + D - \frac{1}{2} M^2 - \frac{c}{2} Z + \frac{e}{2} M$. Thus $0 = (M^2 + d M)(xy - q_i) = (M^2 + d M)\bigl(B - \frac{1}{2} M^2 + \frac{e}{2} M\bigr)$ where $B := h_0 k_0 - D - q_i$. Expanding via $M^3 = 4 D M$ and $M^4 = 4 D M^2$ and reading the independent elements $M^2$ and $M$ gives $B + \frac{1}{2} e d - 2D + 2D = B + \frac{1}{2} e d = 0$ and $B d + 2 e D = 0$, so $q_i = h_0 k_0 - D + \frac{1}{2} e d$ and $e(4D - d^2) = 0$.

Put $P_u = \coeff{t^7}{F_u(t)}$ for $u \in \{v, w, i\}$, a weight-$7$ polynomial in $(s_u, q_u)$. Setting $k_0 = h_0$ ($e = 0$) makes $(s_v, q_v) = (s_w, q_w) = (s_i, q_i) = (2h_0, h_0^2 - D)$, so $e$ divides both $P_w - P_v$ and $P_i - P_v$ as polynomials in $(h_0, k_0, D, d)$! Moreover $P_v^3 = 0$: in $\mathcal{R}_R[r]/(r^2 - D)$, $A^9 = B^9 = 0$ for $A, B = h_0 \pm r$, and $P_v^3$ is homogeneous of degree $21$ in $(A, B)$, where every monomial $A^\alpha B^{21 - \alpha}$ has $\max(\alpha, 21 - \alpha) \ge 11 \ge 9$. Hence $P_v P_w P_i = P_v^3 + P_v^2(P_w - P_v + P_i - P_v) + P_v(P_w - P_v)(P_i - P_v) = e \cdot \Psi_{20}(h_0, k_0, D, d)$ for a weight-$20$ polynomial $\Psi_{20}$. Modulo $\Ann_{\mathcal{R}_R}(e)$, we have $D = d^2/4$, so $1/F_v(t) = (1 + (h_0 + d/2)t)(1 + (h_0 - d/2)t)$ and $1/F_w(t) = (1 + (k_0 + d/2)t)(1 + (k_0 - d/2)t)$, forcing the $9$th powers of all four linear forms $L_1 = h_0 + d/2, L_2 = h_0 - d/2, L_3 = k_0 + d/2, L_4 = k_0 - d/2$ to vanish. We verify that in the abstract polynomial ring $\Q[h_0, k_0, d]$, the ideal $\langle L_1^9, L_2^9, L_3^9, L_4^9 \rangle$ contains every homogeneous degree-$20$ polynomial: any $\Q$-linear functional $\Lambda$ on $\Q[h_0, k_0, d]_{20}$ vanishing on multiples of $L_1^9, \dots, L_4^9$ defines a degree-$20$ ternary form $G(\alpha, \beta, \gamma) := \Lambda\bigl((\alpha h_0 + \beta k_0 + \gamma d)^{20}\bigr)$ whose partial derivatives through order $11$ vanish at each of the four projective points $p_1 = (1 : 0 : \tfrac{1}{2}), p_2 = (1 : 0 : -\tfrac{1}{2}), p_3 = (0 : 1 : \tfrac{1}{2}), p_4 = (0 : 1 : -\tfrac{1}{2})$ (no three of which are collinear!). Along each of the $\binom{4}{2} = 6$ distinct lines $\ell_{ab}$ joining $p_a$ and $p_b$, inductively dividing out $m = 0, 1, 2, 3$ copies of $\ell_{ab}$ leaves multiplicities at least $12 - m$ at $p_a, p_b$ summing to $24 - 2m > 20 - m$, so $\ell_{ab}^4 \mid G$ for all six lines, requiring $\deg G \ge 6 \cdot 4 = 24 > 20$ unless $G \equiv 0$, i.e., $\Lambda \equiv 0$. Thus $\Psi_{20}(h_0, k_0, d^2/4, d) \equiv 0 \pmod{\Ann_{\mathcal{R}_R}(e)}$, so $P_v P_w P_i = e \cdot \Psi_{20} = 0$ in $\mathcal{R}_R$. Up to sign, $P_v P_w P_i$ is the exterior incidence monomial from $B' = \{v, w, i\}$ into $R$, charging $p + d_{B'} \le 8$ onto $R$. By Lemma~\ref{lem:master_m1}, every nonempty $Z \subseteq R$ has excess $h + 18 - p(B') - e_Y(B') - \DelPot(Y \setminus (Z \cup B'))$, where $p(B') = 6$, $e_Y(B') \ge 2$ ($i$ sees $v, w$), and $Y \setminus (Z \cup B') \supseteq U \setminus B'$ contains at least the two internal units of a length-$3$ odd path: if $|U \setminus B'| = 2$, the other odd path is the direct edge $vw$, so $e_Y(B') = 3$ and $\DelPot \ge 9$ gives excess $\le 11 + 18 - 6 - 3 - 9 = 11$; otherwise $|U \setminus B'| = 4$, so $\DelPot \ge 12$ gives excess $\le 11 + 18 - 6 - 2 - 12 = 9 \le 11$. Survival on $R$ by Theorem~\ref{thm:loaded_minimum_properties} contradicts $P_v P_w P_i = 0$.
\end{proof}

\begin{lemma}[Tight subsets and residual unit components after charging one lower-load neighbor]\label{lem:lower_neighbor_release}
Let $(Y, p)$ be a least-order loaded failure inside $D$, and let $x \in L$ be an isolated unit ($N_Y(x) \cap L = \emptyset$) having a neighbor $y \in N_Y(x)$ with $p_y < p_x$. Put $R = Y \setminus \{x, y\}$, $q = p|_R + d_y$, and $c = d_R + q - 10 = b|_R - d_x$. Then:
\begin{enumerate}[label=(\roman*)]
\item $h = 11$, $p_y = 0$, $y$ is nonadjacent to every positive-load neighbor of $x$, and $(R, q)$ fails caps $10 - q$ with every proper induced restriction surviving, $c \ge 1$ nonpaying, $\PiPot_R(R) = 12$, and $\PiPot_R(X) \ge 12$ for every $X \subseteq V(R)$ with $|X| \ge 3$.
\item Every connected component of the $c$-units of $R$ is an isolated vertex, a single edge, or a triangle, and every endpoint $u$ of a $c$-unit edge in $R$ satisfies $q_u \le 1$ (so every $c$-unit edge of positive charge consists of two doubles private to $x$ in $L$ when unloaded).
\item Every $c$-unit triangle $U$ in $R$ consists of three unloaded former doubles $U \subseteq N_Y(x) \cap W$ with $q|_U \equiv 0$, and has at least three common exterior neighbors in $V(R) \setminus U$ of charge $q = 0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1} and~\ref{lem:master_m2}.
For (i), since $p_y < p_x$, clique-exempted deletion (Lemma~\ref{lem:master_m2}) deletes $y$ exempting $\{x\}$ and leaves $x$ with residual demand $b_x - 1 = 0$; full-degree release of $x$ (Lemma~\ref{lem:master_m1}) then yields cap failure on $R = Y \setminus \{x, y\}$ at charges $q = p|_R + d_y \le 6$ ($p \le 5$) and demands $c = b|_R - d_x$. Because $x$ is isolated in $Y[L]$, every neighbor of $x$ has $b \ge 2$, so $c \ge 1$ on $R$ and every subset of $V(Y)$ of size at least $2$ containing $x$ has $\DelPot \ge 4 \cdot 2 + (1 + 2) - 1 = 10$ (and $\ge 12$ at size $\ge 3$). By Lemma~\ref{lem:master_m1}, every nonempty proper $Z \subsetneq V(R)$ has excess $h + 6 - p_y - \DelPot(V(Y) \setminus (Z \cup \{y\})) \le 11 + 6 - 10 = 7 \le 11$, while $V(R)$ itself ($|R| = |Y| - 2 \ge 7 \ge 3$) has excess $H := \PiPot_R(R) = h + 6 - p_y - \DelPot(\{x\}) = h + 1 - p_y$. If $H \le 11$, Theorem~\ref{thm:loaded_minimum_properties} would force $R$ to survive, a contradiction; hence $12 \le H = h + 1 - p_y \le 11 + 1 - 0 = 12$, forcing $h = 11$, $p_y = 0$, $H = 12$, proper survival, nonpayment of $c$, and $\PiPot_R(X) \ge 12$ for all $|X| \ge 3$ by Lemma~\ref{lem:master_m1}. Moreover, if $y$ were adjacent to any $w \in N_Y(x)$ with $p_w \ge 1$, then $\{x, w\}$ would be a clique in $N_Y(y)$ of loads $\ge 1 > 0 = p_y$, and exempting $\{x, w\}$ at $y$ would lower $H$ to $11$, contradicting failure.

Next we verify that $R$ contains no $8$-clique $K$ of $c$-units. Each $c$-unit of $R$ is either an old unit in $L \setminus \{x\}$ (at most $2$ can lie in a clique by Theorem~\ref{thm:unit_sites_matching}) or a former double in $N_Y(x) \cap W$. If $|K \cap L| = 0$, then $K \subseteq N_Y(x)$ gives a $9$-clique $K \cup \{x\}$ in $Y$, contradicting Theorem~\ref{thm:no_biplanar_k9}. If $|K \cap L| \in \{1, 2\}$, then $|K \cap W| \ge 6$, so two adjacent doubles $v, w \in K \cap W$ both touch $\{x\}$ and an old-unit component inside $K \cap L$, giving $1 + 2 = 3$ connections and contradicting Lemma~\ref{lem:double_pair_unit_connections_le_two}.

We now record the general excess-$12$ unit-edge charge bound (also given in Lemma~\ref{lem:master_m2}): in any proper nonpaying $(F, Q)$ with $|F| \ge 4$, $\PiPot_F(F) = 12$, and $F$ not an $8$-clique of $c$-units, every $c$-unit edge $uv$ satisfies $Q_u, Q_v \le 1$. Indeed, $\frac{|F|(11 - |F|)}{2} \le \PiPot_F(F) = 12$ forces $|F| \ge 8$ and $Q \le 12 + 6 - 12 = 6$. If $Q_u \ge 2$, the $1$-short exterior token test of Lemma~\ref{lem:master_m2} on $T_0 = \{u, v\}$ (row $(0, 1)$) gives $Q_z \ge Q_u \ge 2$ for every $z \in S := N_F(u) \setminus \{v\}$ ($12 + 6 - 9 = 9 \le 11$) and forbids any nonedge $I = \{z_1, z_2\} \subseteq S$ ($12 + 12 - Q(I) - 9 \le 11$ with $Q(I) \le 12 < 11 + Q_u$). Hence $C = \{u\} \cup S$ is a clique of size $r = 11 - Q_u \le 8$ (Theorem~\ref{thm:no_biplanar_k9}, so $Q_u \ge 3$) with excess $\ge \frac{r(Q_u - 2)}{2} \ge 4 > 12 - 9$, forcing $|F \setminus C| = 1$ ($F \setminus C = \{v\}$, $|F| = 9$, $Q_u = 3$, $u$ universal in $F$). Then $c(F) = 12 + e(F) - 36 \le 12$ forces at least six $c$-units in $F$, and repeating the universality argument at $u$ with three distinct $c$-unit partners $v$ makes every pair in $F$ adjacent, contradicting Theorem~\ref{thm:no_biplanar_k9}. Applied to $(R, q)$ (and to every minimal tight restriction $X \subseteq R$ of size $\ge 4$, which likewise contains no $c$-unit $K_8$), this yields $q_u \le 1$ on every $c$-unit edge of $R$.

Suppose $U = u_1 u_2 u_3$ were an induced $3$-vertex $c$-unit path in $R$ ($\PiPot_R(U) = 13 > 12$). Choose $X \subseteq V(R)$ of least order containing $U$ with $\PiPot_R(X) = 12$ and put $Q = q|_X + d_{R \setminus X}$ (Lemma~\ref{lem:master_m1}: $|X| \ge 9$, $Q \le 5$ on $X \setminus U$, and $Q_{u_2} \le 1$ by the paragraph above). On $U$ with row $(1, 0, 1)$ ($1$-short at $u_2$), every nonedge $I \subseteq N_X(u_2) \setminus U$ passes $12 + 12 - Q(I) - \PiPot_R(A) \le 24 - 0 - 13 = 11$ (as $A \supsetneq U$ is proper in $X$), so Lemma~\ref{lem:master_m2} requires $Q(I) \ge 11 + Q_{u_2} \ge 11 > 10 \ge Q(I)$, impossible. Thus $\{u_2\} \cup (N_X(u_2) \setminus U)$ is a clique of size $1 + (11 - Q_{u_2} - 2) = 10 - Q_{u_2} \ge 9$, contradicting Theorem~\ref{thm:no_biplanar_k9}. Therefore the $c$-units of $R$ are $P_3$-free, hence a disjoint union of cliques.

For (iii) and the exclusion of $K_4$, let $U$ be a $c$-unit triangle in $R$ ($\PiPot_R(U) = 12$) and choose minimal $X \subseteq V(R)$ of size $|X| \ge 4$ containing $U$ with $\PiPot_R(X) = 12$ and $Q = q|_X + d_{R \setminus X}$ ($|X| \ge 9$, $Q \le 5$ off $U$, $Q|_U \le 1$). At any $u \in U$, $S_u := N_X(u) \setminus U$ has size $9 - Q_u \ge 8$ and contains a nonedge $I = \{z_1, z_2\}$ by Theorem~\ref{thm:no_biplanar_k9}. Using the Vandermonde row $(0, 1, 2)$ on $U$ ($1$-short at $u$), Lemma~\ref{lem:master_m2} gives $Q_z \ge Q_u$ for all $z \in S_u$ and forces $Q(I) = 0$ on every nonedge $I \subseteq S_u$ (if $Q(I) \ge 1$, then $12 + 12 - Q(I) - 12 \le 11$ forces $Q(I) \ge 11 + Q_u \ge 11 > 10$, impossible). Hence $Q_{z_1} = Q_{z_2} = 0$, and $0 = Q_{z_1} \ge Q_u$ forces $Q_u = 0$ for every $u \in U$ (so $q|_U \equiv 0$, $N_R(U) \subseteq X$, and $|S_u| = 9$). Moreover, every $w \in S_u$ with $Q_w > 0$ must be complete to $S_u \setminus \{w\}$, so at most $6$ positive-charge vertices can lie in $S_u$ (else with $u$ and one $Q = 0$ site of $S_u$ they form $K_9$), leaving at least $3$ vertices $z \in S_u$ with $Q_z = 0$ (hence $q_z = 0$ and $p_z = 0$). No vertex of $U$ is in $L$ (two old units sharing a double contradict Theorem~\ref{thm:short_clique_boundary}, and one old unit with two doubles contradicts Lemma~\ref{lem:double_pair_unit_connections_le_two} against $\{x\}$), so $U \subseteq N_Y(x) \cap W$ with $p|_U \equiv 0$. Now fix any $Q_z = 0$ vertex $z \in S_u$ ($p_z = 0$) and any $v \in U \setminus \{u\}$: since $p_v = 0 < p_x$, repeating (i) with $v$ in place of $y$ turns $U \setminus \{v\}$ into a residual unit edge on $Y \setminus \{x, v\}$ whose endpoint $u$ has new charge $p_u + \mathbf{1}_{uv \in E(Y)} = 1$, so the singleton test of Lemma~\ref{lem:master_m2} forces $z \in N_Y(u) \setminus \{x, v\}$ to have new charge $p_z + \mathbf{1}_{zv \in E(Y)} \ge 1$, i.e., $zv \in E(Y)$! Thus every $Q_z = 0$ vertex of $S_u$ is complete to $U$. Finally, if four $c$-units formed a $K_4$ in $R$, every triangle in it would satisfy $U \subseteq N_Y(x) \cap W$ and $p = 0$, and deleting one of the four as the lower neighbor of $x$ in place of $y$ would leave the other three as a residual unit triangle of charge $1$, contradicting $q|_U \equiv 0$. This proves (ii) and (iii).
\end{proof}

\begin{lemma}[A common clique of doubles at nonadjacent poles is strictly smaller than the demand sum]\label{lem:common_double_clique_lt_demand_sum}
In a least-order loaded failure $(Y, p)$, let $x, y \in V(Y)$ be distinct nonadjacent vertices. Then every clique $A \subseteq N_Y(x) \cap N_Y(y) \cap W$ of common double neighbors satisfies $|A| < b_x + b_y$. In particular, any double $y \in W \setminus N_Y(x)$ nonadjacent to a unit $x \in L$ meets every clique in $Y[N_Y(x) \cap W]$ in at most $2$ vertices.
\end{lemma}
\begin{proof}
Suppose for contradiction that $A = \{a_1, \dots, a_k\} \subseteq N_Y(x) \cap N_Y(y) \cap W$ is a $k$-clique with $k \ge b_x + b_y$ (Definition~\ref{def:loaded_failure}). Since $b_x, b_y \ge 1$, we have $k \ge 2$. If $k = 2$, then $b_x = b_y = 1$ ($x, y \in L$) with $xy \notin E(Y)$, so $x$ and $y$ lie in distinct components of $Y[L]$ by Theorem~\ref{thm:unit_sites_matching}, giving $1 + 2 = 3$ connections between the adjacent doubles $a_1, a_2$ and contradicting Lemma~\ref{lem:double_pair_unit_connections_le_two}.

Assume $k \ge 3$ (handling $k = 3$ and $k \ge 4$ uniformly by Vandermonde division; cf.\ Lemma~\ref{lem:vandermonde_kernel}), and put $U = \{x, y\} \cup A$ and $R = V(Y) \setminus U$. Because $Y[U]$ is the complete graph on $k + 2$ vertices minus the single edge $xy$, we have (Definition~\ref{def:graph_polynomial})
\[
(x_x - x_y)\, \GraphPoly_{Y[U]}(x) \;=\; \pm \Vand(x_x, x_y, x_{a_1}, \dots, x_{a_k}) \;=\; \pm \det\!\bigl(x_u^{j}\bigr)_{\substack{u \in U \\ 0 \le j \le k+1}}.
\]
Extracting $x_{a_1}^1 x_{a_2}^2 \cdots x_{a_k}^k$ from $\Vand(x_x, x_y, x_{a_1}, \dots, x_{a_k})$ forces $\{x_x, x_y\}$ to occupy the remaining two Vandermonde exponents $\{0, k + 1\}$, yielding $\pm(x_x^{k+1} - x_y^{k+1})$. Dividing by $(x_x - x_y)$ gives the exact polynomial identity
\[
\coeff{x_{a_1}^1 x_{a_2}^2 \cdots x_{a_k}^k}{\GraphPoly_{Y[U]}} \;=\; \pm \sum_{r=0}^k x_x^r x_y^{k - r},
\]
valid in particular at $k = 3$ where $(x_x^4 - x_y^4)/(x_x - x_y) = x_x^3 + x_x^2 x_y + x_x x_y^2 + x_y^3$. Since $1 \le b_x$ and $b_y \le k - b_x$, choosing $r = b_x$ produces $\coeff{x_x^{b_x} x_y^{k - b_x} x_{a_1}^1 \cdots x_{a_k}^k}{\GraphPoly_{Y[U]}} = \pm 1 \neq 0$ with $(b_x, k - b_x) \ge (b_x, b_y)$. On the other hand, $\coeff{x_{a_1}^0 x_{a_2}^3 x_{a_3}^3 x_{a_4}^4 \cdots x_{a_k}^k}{\Vand(x_x, x_y, x_{a_1}, \dots, x_{a_k})} = 0$ because $a_2$ and $a_3$ repeat exponent $3$ ($k \ge 3$), so dividing by $(x_x - x_y)$ shows $\coeff{x_{a_1}^0 x_{a_2}^3 x_{a_3}^3 \cdots x_{a_k}^k}{\GraphPoly_{Y[U]}} = 0$.

Fix any two distinct $u, v \in A$ (reindexing $u = a_1, v = a_2$), and work in the exterior quotient ring $\mathcal{R}_R = \Q[x_R] / (\CapIdeal_{10 - p|_R} + \Ann(\GraphPoly_{Y[R]}))$ (Definition~\ref{def:capped_ring}, Proposition~\ref{prop:capped_ring_semantics}). Reversing $U$-variables about $d_Y|_U$ and extracting $(z_x^{b_x} z_y^{k - b_x} z_{a_3}^3 \cdots z_{a_k}^k)$ (all meeting $b|_{U \setminus \{u, v\}}$) leaves $(z_u - z_v) G(z_u, z_v) F_u(z_u) F_v(z_v)$ vanishing at all exponents $\ge (2, 2)$ in $\mathcal{R}_R$, where $G(z_u, z_v)$ is symmetric in $(z_u, z_v)$ and its lowest homogeneous part (of degree $2$, coming from constant terms on exterior contacts) has $\coeff{z_u^2}{} = \coeff{z_v^2}{} = 0$ (from the $(0, 3)$ vanishing) and $\coeff{z_u z_v}{} = \pm 1 \neq 0$ (from the $(1, 2)$ coefficient). By symmetric diagonal propagation (Lemma~\ref{lem:master_m4}), $F_u(t) = F_v(t)$ in $\mathcal{R}_R[t]$. Since $|U| = k + 2 \ge 5$, charging $B = \{u\}$ (or $B = \{u, z\}$ for any $z \in R \setminus N_Y(u)$) onto $R \setminus B$ leaves at least $4 \ge 3$ uncharged sites of $U$, so Lemma~\ref{lem:master_m1} gives subset excesses $\le h + 6|B| - 12 \le 11$ at loads $p + d_B \le 7$, forcing survival by Theorem~\ref{thm:loaded_minimum_properties}. Hence the leading monomial of $F_u(t)$ is nonzero in $\mathcal{R}_R$ and remains nonzero upon setting $x_z = 0$ for any $z \in R \setminus N_Y(u)$, proving $N_Y(u) \cap R = N_Y(v) \cap R =: S$ and $p_u = p_v =: p_0$ for all $u, v \in A$.

Finally, observe that our first row $\coeff{x_x^{b_x} x_y^{k - b_x} x_{a_1}^1 x_{a_2}^2 \cdots x_{a_k}^k}{\GraphPoly_{Y[U]}} = \pm 1 \neq 0$ already satisfies $\theta_{a_1} = 1 = b_{a_1} - 1$ (since $a_1 \in W$ has $b_{a_1} = 2$) while $\theta_{a_j} = j \ge 2 = b_{a_j}$ for every $j \in \{2, \dots, k\}$ and $(\theta_x, \theta_y) = (b_x, k - b_x) \ge (b_x, b_y)$, so it is a $1$-short row on $U$ deficient only at $a_1$! Applying Theorem~\ref{thm:short_clique_boundary} directly to that $1$-short row at $a_1$ shows that $S = N_Y(a_1) \setminus U$ is a clique with loads at least $p_0$. Because $A$ and $S$ are cliques and every vertex of $A$ has exterior neighborhood $S$, $C := A \cup S$ is a clique in $Y$ of size $|C| = k + (12 - p_0 - (k + 1)) = 11 - p_0 \le 8$ (Theorem~\ref{thm:no_biplanar_k9}), forcing $3 \le p_0 \le 5$ and $|C| \ge 6$. Then $e_Y(C) + p(C) - 6|C| \ge \frac{|C|(p_0 - 2)}{2} \ge 3$, whereas $V(Y) \setminus C \supseteq \{x, y\}$ with $xy \notin E(Y)$ has $\DelPot(V(Y) \setminus C) \ge 4 \cdot 2 + 2 - 0 = 10$ (or $\ge 12$ if size $\ge 3$), contradicting $e_Y(C) + p(C) - 6|C| = h - \DelPot(V(Y) \setminus C) \le 11 - 10 = 1$ (Lemma~\ref{lem:master_m1}). The final sentence follows by taking $b_x = 1, b_y = 2$ ($b_x + b_y = 3$).
\end{proof}

\begin{lemma}[Nine common unloaded high-center contacts of a lower-neighbor residual triangle]\label{lem:lower_neighbor_triangle_nine_centers}
Let $(Y, p)$ be a least-order loaded failure inside $D$. Suppose $x \in L$ is an isolated unit with a neighbor $y \in N_Y(x)$ satisfying $p_y < p_x$, and suppose the residual restriction $R = Y \setminus \{x, y\}$ at $q = p|_R + d_y$ and $c = b|_R - d_x$ (Lemma~\ref{lem:lower_neighbor_release}) contains a triangle $U$ of $c$-units. Then:
\begin{enumerate}[label=(\roman*)]
\item $U \subseteq N_Y(x) \cap W$ with $p|_U \equiv 0$, and every member $u \in U$ has the exact same exterior neighborhood in $Y$, namely $N_Y(u) \setminus U = \{x\} \cup A$, where $|A| = 9$ and $A \cap (N_Y(x) \cup \{x, y\}) = \emptyset$.
\item $Y[A]$ is a disjoint union of cliques of size at most $5$; every $a \in A$ satisfies $b_a \ge 4$ and $p_a = 0$, and every neighbor in $Y$ of every $a \in A$ has load $0$.
\item $\sigma := 6|Y| - 12 - e(Y) \ge 1$, $\xi = \sum_{z \in T}(b_z - 2) \ge 18$, $|L| \ge 20$, and $p_x \le 2$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:lower_neighbor_release} (using Definition~\ref{def:loaded_failure} and Theorem~\ref{thm:loaded_minimum_properties}), $h = 11$, $p_y = 0$, $\PiPot_R(R) = 12$, $U \subseteq N_Y(x) \cap W$ with $q|_U \equiv 0$ (so $p|_U \equiv 0$ and $y$ misses $U$), and taking an inclusion-minimal $X \subseteq V(R)$ of size $|X| \ge 4$ containing $U$ with $\PiPot_R(X) = 12$ and $Q = q|_X + d_{R \setminus X}$ gives $|X| \ge 9$, $Q|_U \equiv 0$ (so $N_R(U) \subseteq X$ and $|S_u| = 9$ for $S_u := N_X(u) \setminus U$, $u \in U$), $Q_r = Q_s = 0$ on every nonedge $\{r, s\} \subseteq S_u$, every $Q_z > 0$ vertex of $S_u$ complete to $S_u \setminus \{z\}$, and every $Q_z = 0$ vertex of $S_u$ lying in $\bigcap_{v \in U} S_v$.

Fix $u \in U$ and any nonedge $\{r, s\} \subseteq S_u$ (which exists by Theorem~\ref{thm:no_biplanar_k9} on $\{u\} \cup S_u$), so $Q_r = Q_s = 0$. In $(X, Q)$, apply clique-exempted deletion (Lemma~\ref{lem:master_m2}, Theorem~\ref{thm:clique_merge_and_cyclic_omissions}) deleting first $r$ with no exemptions, and second $s$ (still at load $0$ since $rs \notin E(Y)$) exempting $\{u\}$ (which gained charge $1$ from $r$), together with any additional valid clique exemptions outside $U$, and then release $u$ followed by $U \setminus \{u\}$ at full degrees (Lemma~\ref{lem:master_m1}). This leaves failure on $M := X \setminus (U \cup \{r, s\})$ at $Q + d_{\{r, s\}} - k$, where $k \in \N^M$ counts any extra exemptions granted on $M$. By Lemma~\ref{lem:master_m1}, every nonempty $Z \subseteq M$ has excess $12 + 12 - \PiPot_R(X \setminus (Z \cup \{r, s\})) - k(Z)$; for $Z \subsetneq M$, $X \setminus (Z \cup \{r, s\}) \supsetneq U$ is proper in $X$, so $\PiPot_R \ge 13$ by minimality of $X$ and the excess is at most $11$, whereas for $Z = M$, $\PiPot_R(U) = 12$ gives excess $12 - k(M)$. Thus $k(M) = 0$ (no extra legal exemption off $U$ is possible at either deletion step!), and at $k = 0$ all proper restrictions of $M$ survive, forcing $c_v - d_U(v) \ge 1$ for every $v \in M$.

From $k(M) = 0$ we deduce (i) and (ii):
\begin{itemize}
\item At step $1$ ($r$ deleted), $r$ cannot be adjacent to any vertex in $X \setminus U$ of positive charge $Q > 0$ (otherwise that vertex could be exempted as a singleton at $r$, giving $k(M) \ge 1$ without affecting $u$). Since every $Q > 0$ vertex of $S_u$ is complete to $S_u \setminus \{\text{itself}\}$ and therefore adjacent to $r$, $S_u$ contains no $Q > 0$ vertices at all! Thus $Q|_{S_u} \equiv 0$, so $S_u \subseteq \bigcap_{v \in U} S_v$, proving $S_u = A$ for all $u \in U$ with $|A| = 9$ and $Q|_A \equiv 0$ (whence $p|_A \equiv 0$, $A \cap N_Y(y) = \emptyset$, and $N_R(A) \subseteq X$).
\item No $a \in A$ lies in $N_Y(x)$: otherwise $p_a = 0 < p_x$, and applying Lemma~\ref{lem:lower_neighbor_release}(iii) to $Y \setminus \{x, a\}$ instead of $Y \setminus \{x, y\}$ would leave $U$ as a residual unit triangle of charge $1$ from $a$, contradicting zero charges on residual unit triangles. Thus $A \cap (N_Y(x) \cup \{x, y\}) = \emptyset$ and $b_a = c_a$ on $A$.
\item No $w \in A$ is adjacent to both endpoints of a nonedge $\{r, s\} \subseteq A$: otherwise, after deleting $r$, both $u$ and $w$ have load $1$ and $uw \in E(X)$, so the clique $\{u, w\}$ could be exempted at $s$, giving $k_w = 1$, impossible. Hence $Y[A]$ is induced-$P_3$-free, i.e., a disjoint union of cliques; each clique has size at most $5$ because it is complete to the triangle $U$ (Theorem~\ref{thm:no_biplanar_k9}).
\item Consequently, every $a \in A$ belongs to at least one nonedge of $A$ (taking $a = r$ in step $1$ shows every neighbor of $a$ in $X \setminus U$, and already in $U$, has $Q = 0$, hence every neighbor of $a$ in $Y$ has $p = 0$ since $N_R(a) \subseteq X$ and $a \notin N_Y(x) \cup N_Y(y)$), and $A \setminus \{a\}$ ($8$ vertices in cliques of size $\le 5$) also contains a nonedge $\{r, s\} \subseteq A \setminus \{a\}$ (putting $a \in M$, so $b_a - 3 = c_a - d_U(a) \ge 1$, i.e., $b_a \ge 4$). Thus $\xi \ge 9(4 - 2) = 18$.
\end{itemize}

For (iii), suppose first that $\sigma = 6|Y| - 12 - e(Y) = 0$. By Lemma~\ref{lem:euler_planar_biplanar}, both planar spanning layers $(V(Y), E_1(Y))$ and $(V(Y), E_2(Y))$ are plane triangulations (every edge of $Y$ lies in two facial triangles of its layer). For each $u \in U$, $N_Y(x) \cap N_Y(u) = U \setminus \{u\}$ has size $2$, so those two vertices must be the two facial third vertices on the edge $xu$; hence all $6$ edges of $\{x\} \cup U$ belong to a single layer, say $E_1(Y)$. For each $u \in U$, $E_2(Y)$ is a plane triangulation with $N_{E_2}(u) \subseteq A$, so $u$'s cyclic link in $E_2(Y)$ (size $\ge 3$) is connected and must lie entirely inside one clique of $Y[A]$; meanwhile in $E_1(Y)$, removing the $3$-wheel $\{x\} \cup U$ leaves $u$'s remaining $E_1$-neighbors in $A$ as a single connected fan path, which must also lie in one clique of $Y[A]$. Since $|A| = 9$ and cliques of $Y[A]$ have size $\le 5$, $Y[A] = K^{(1)} \sqcup K^{(2)}$ has sizes $4$ and $5$, and each $u \in U$ puts one layer into $K^{(1)}$ and the other into $K^{(2)}$. Moreover, in $E_1(Y)$, for any edge $uv$ of $U$, its facial triangle opposite $x$ has third vertex in $A$ adjacent in $E_1(Y)$ to both $u$ and $v$, forcing all three vertices of $U$ to use the \emph{same} clique for $E_1(Y)$ and hence the \emph{same} clique for $E_2(Y)$! Since at least one of the two cliques has size $\ge 4$ (and even at size $4$ in $E_2(Y)$, if $E_2$ uses the $4$-clique then $E_2$ contains $K_{3,4} \supset K_{3,3}$, while if $E_2$ uses the $5$-clique each $u \in U$ has $\ge 12 - 3 - 4 = 5$ neighbors in $K^{(2)}$ so $E_2$ contains $K_{3,5} \supset K_{3,3}$), $E_2(Y)$ contains a bipartite subgraph $K_{3,3}$ ($e(K_{3,3}) = 9 > 2 \cdot 6 - 4 = 8$), contradicting Lemma~\ref{lem:euler_planar_biplanar}. Thus $\sigma \ge 1$. Summing $b_v = d_Y(v) + p_v - 10$ gives $|L| = 12 - h + \sigma + \xi \ge 1 + 1 + 18 = 20$.

Finally, to prove $p_x \le 2$, pick a nonedge $\{r, s\} \subseteq A$ ($p_r = p_s = 0$, $rx, sx \notin E(Y)$). First, merging $\{x, r\}$ suppressing at the common clique $U$ (Lemma~\ref{lem:master_m3}, merged cap $10 - p_x \ge 5$) and extracting constant merged power leaves failure on $Y \setminus \{x, r\}$ at $p + d_{\{x, r\}} - 1_U$ with no $(b - 1_U)$-payment (any paying set of size $\ge 3$ has surviving complement by $11 + 12 - p_x - 12 \le 11$); hence every $Z \subseteq V(Y) \setminus \{x, r\}$ containing $U$ satisfies $\DelPot(Z) = \PiPot_Z(Z) + 3 \ge 12 + 3 = 15$ by Lemma~\ref{lem:master_m1} at charges $p|_Z + d_{Y \setminus Z} - 1_U$. Second, repeat the merger of $\{x, r\}$ into a variable $m$ suppressing one duplicate at $U$, and \emph{before} setting $m = 0$ (as $m$ retains one spoke to each of the three vertices of $U$, cap $10 - p_x$, and is nonadjacent to $s$), apply two-stage merger (Lemma~\ref{lem:master_m3}) to $\{m, s\}$ suppressing a second spoke at $U$ (merged cap still $10 - p_x \ge 0$), release all three vertices of $U$ (each double lost two spokes to suppression), and extract constant merged power. On $Y \setminus (U \cup \{x, r, s\})$ at charges $p + d_{\{x, r, s\}} \le 8$, every nonempty $S$ has complement $Z := V(Y) \setminus (S \cup \{x, r, s\}) \supseteq U$ inside $V(Y) \setminus \{x, r\}$, so $\DelPot(Z) \ge 15$ and Lemma~\ref{lem:master_m1} bounds the excess on $S$ by $11 + 18 - p_x - 15 = 14 - p_x$. If $p_x \ge 3$, this excess is $\le 11$ everywhere, contradicting failure by Theorem~\ref{thm:loaded_minimum_properties}. Hence $p_x \le 2$.
\end{proof}

\subsection{Double-Neighborhood Link Bounds and Residual Unit Trees}

\begin{lemma}[Double-neighborhood components at arbitrary maximum degree]\label{lem:double_neighborhood_link_bounds}
Let $(Y, p)$ be a least-order loaded failure inside $D$, let $x \in L$ be a unit, and put $X = N_Y(x) \cap W$. Then every connected component of $Y[X]$ has order at most $5$, is a path, cycle, or clique, and every clique in $Y[X]$ has order at most $4$. Moreover, if $x$ has a mate in $Y[L]$ or every vertex of $X$ has positive load, then every component of $Y[X]$ is a clique of order at most $4$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure} and Theorems~\ref{thm:no_biplanar_k9} and~\ref{thm:loaded_minimum_properties}. We first record two local reductions from Lemmas~\ref{lem:master_m1}--\ref{lem:master_m3}:
\begin{enumerate}[label=(\alph*)]
\item \emph{Common-pair merger at a $(1, 2)$-edge:} For any $v \in X$ ($b_x = 1, b_v = 2$), any nonadjacent pair $B = \{r, s\} \subseteq N_Y(x) \cap N_Y(v)$ (of arbitrary demands), and any $E \subseteq N_Y(r) \cap N_Y(s) \cap N_Y(x) \cap N_Y(v)$ with $|E| \le 1$, merging $B$ suppressing at the clique $\{x, v\} \cup E$ (Lemma~\ref{lem:master_m3}, Theorem~\ref{thm:clique_merge_and_cyclic_omissions}), releasing $x$ (demand $0$) then $v$ (demand $0$), and extracting constant merged power yields failure on $R = Y \setminus (\{x, v\} \cup B)$ at $q = p|_R + d_B - 1_E \le 7$ and $c = b|_R - d_{\{x, v\}} - 1_E$. Since $\DelPot(\{x, v\}) = 10$, proper subsets $Z \subsetneq V(R)$ have excess $h + 12 - p(B) - \DelPot(V(Y) \setminus (Z \cup B)) - |E \cap Z| \le 11 + 12 - 12 = 11$, so all proper restrictions survive (Lemma~\ref{lem:master_m1}), $c \ge 1$ is nonpaying, and $12 \le H = \PiPot_R(R) = h + 2 - p(B) - |E| \le 13 - |E|$. Taking $E = \emptyset$ gives $p_r + p_s \le 1$, shows $x$ has no unit mate (Theorem~\ref{thm:short_clique_boundary} excludes a mate inside $B$, and $c \ge 1$ excludes a mate outside $B$), and shows $(N_Y(x) \cap N_Y(v) \cap W) \setminus B = \emptyset$ (any further common double would have $c = 2 - 2 = 0$).
\item \emph{Tight triangle at $H = 12$:} In any proper nonpaying $(F, Q)$ with $|F| \ge 4$ and $\PiPot_F(F) = 12$, if a $c$-unit triangle $T_0$ has a vertex $y \in T_0$ with $Q_y \ge 2$, then $F$ is an $8$-clique of $c$-units with $Q \equiv 4$. Indeed, the $1$-short exterior token test (Lemma~\ref{lem:master_m2}) on edges $yk \subset T_0$ (whose third vertex $T_0 \setminus \{y, k\}$ lies in $N_F(y) \setminus \{k\}$, passing $12 + 6 - 9 = 9 \le 11$ and $12 + 12 - 4 - 9 = 11$) forces $N_F[y]$ to be a clique of size $r = 12 - Q_y \le 8$ (Theorem~\ref{thm:no_biplanar_k9}, so $Q_y \ge 4$) with all charges $\ge Q_y$, hence excess $\ge \frac{r(Q_y - 1)}{2} \ge 12 = \PiPot_F(F)$, forcing $V(F) = N_F[y]$, $r = 8$, $Q \equiv 4$, and $c \equiv 1$.
\end{enumerate}

By (a), any $v \in X$ whose neighborhood $N_Y(v) \cap X$ contains a nonedge has $|N_Y(v) \cap X| = 2$ (with $p(B) \le 1$ and $x$ isolated in $Y[L]$); hence any vertex of $Y[X]$ of degree $\ge 3$ in $Y[X]$ has a complete closed neighborhood in $Y[X]$ and forms an entire clique component, while every non-clique component has maximum degree $\le 2$ (and cannot exist if $x$ is matched or $p|_X > 0$). Suppose a $\Delta \le 2$ component of $Y[X]$ had $\ge 6$ vertices $v_1, v_2, v_3, v_4, v_5, v_6$ in order (only $v_6 v_1$ optional). Applying (a) at $v = v_2$, $B = \{v_1, v_3\}$, $E = \emptyset$ leaves $v_4$--$v_5$--$v_6$ as an induced $c$-unit $P_3$ in $R$ at $H \in \{12, 13\}$ with $a := q_{v_4} = p_{v_4} + 1 \in \{1, 2\}$ (since $p_{v_4} + p_{v_6} \le 1$ by (a) at $v_5$). Applying Lemma~\ref{lem:master_m2} to row $(0, 1, 1)$ of $v_4$--$v_5$--$v_6$ shows that $S_0 := \{v_4\} \cup (N_R(v_4) \setminus \{v_5\})$ ($|S_0| = 11 - a \in \{9, 10\}$) has all charges $\ge a$, every nonedge in $S_0$ has $q$-sum $\ge 11 + a$ ($13 + 12 - 2a - 12 \le 11$), and $e_R(S_0) + q(S_0) - 6|S_0| = H - \PiPot_R(R \setminus S_0) \le 13 - 9 = 4$ (with equality forcing $V(R) \setminus S_0 = \{v_5, v_6\}$). Let $m \in [2, 10 - a]$ count vertices of $S_0$ incident to at least one nonedge in $S_0$ (Theorem~\ref{thm:no_biplanar_k9} forces $m \ge 2$). At $a = 2$ ($|S_0| = 9$), nonedge endpoints have $q \ge 13 - 7 = 6$ and at least one has $q = 7$, giving excess $\ge 0 + 4m + 1 - \binom{m}{2} \ge 5 > 4$ for $2 \le m \le 8$, impossible. At $a = 1$ ($|S_0| = 10$), nonedge endpoints have $q \ge 12 - 7 = 5$, any $j$ of charge $5$ form a clique, and $j > 0$ forces a partner of charge $7$, giving excess $\ge -5 + 5m - \binom{m}{2} + \binom{j}{2} - j + \mathbf{1}_{j > 0} \ge 4$ for $2 \le m \le 9$; equality holds only at $m = 2$ (leaving $K_9$) or at $m = 9$, $j \le 2$, $e_R(S_0 \setminus \{v_4\}) \le 1$, and $V(R) \setminus S_0 = \{v_5, v_6\}$ (leaving a vertex of $S_0 \setminus \{v_4\}$ of degree $d_R \le 1 + 0 + 2 = 3 < 10 + c - q \ge 4$), a contradiction. Thus every component of $Y[X]$ has order $\le 5$ unless it is a clique.

It remains to exclude a clique component $C \subseteq X$ of order $k \in \{5, 6, 7\}$ ($k \le 7$ by Theorem~\ref{thm:no_biplanar_k9} with $x$). By (a), $S := (N_Y(x) \setminus C) \cap N_Y(C)$ is complete to $C$, is a clique of vertices in $T$ ($|S| \le 7 - k$ by Theorem~\ref{thm:no_biplanar_k9} on $\{x\} \cup C \cup S$), and no non-mate neighbor of $x$ has load $< p_x$ (Theorem~\ref{thm:short_clique_boundary} when matched; Lemma~\ref{lem:lower_neighbor_release}(ii) when isolated would leave $\ge k - 1 \ge 4$ residual units in a clique, impossible). Moreover, some $t \in N_Y(x) \setminus (C \cup S)$ exists (otherwise $N_Y[x]$ is a clique of size $d + 1 \in \{7, 8\}$ with loads $\ge 11 - d$ and excess $\binom{d+1}{2} + (d+1)(11 - d) - 6(d+1) > 11$).

\emph{Step 1: Equal load $w \ge p_x$ on $C$ and completeness of $J := N_Y(C) \setminus (\{x\} \cup C)$ to $C$.} If $\min_C p = p_x < \max_C p$, pick $r, y \in C$ with $p_r = p_x < p_y$; deleting $t$ (no exemptions) then $r$ exempting $\{x, y\}$ (Lemma~\ref{lem:master_m2}) and paying $\{x\} \cup (C \setminus \{r\})$ via Vandermonde $(0, 1, \dots, k - 1)$ violates Lemma~\ref{lem:master_m1} ($h + 12 - 12 \le 11$). If $w := \min_C p > p_x$, deleting $x$ exempting $C$ gives failure on $R_1 = Y \setminus \{x\}$ at $q = p + d_x - 1_C \le 6$ with $c = b - 1_C \ge 1$, proper survival (every proper $Z \subsetneq V(R_1)$ has $V(Y) \setminus Z$ of size $\ge 2$, giving excess $h + 6 - p_x - \DelPot(V(Y) \setminus Z) - |Z \cap C| \le 17 - 9 = 8 \le 11$), and $12 \le H_1 = h + 6 - p_x - k \le 12$, forcing $H_1 = 12, k = 5, p_x = 0$; singleton comparisons on edges of $C$ equate all $q|_C = w$, and $w \ge 2$ would by (b) force $R_1$ to be an $8$-clique of $c$-units containing $8 - 5 = 3$ original units in a clique (contradicting Theorem~\ref{thm:unit_sites_matching}), so $w = 1$. Next suppose $s \notin \{x\} \cup C$ sees $y \in C$ and misses $r \in C$ (hence $s \notin N_Y(x)$). If $w > p_x$ ($k = 5, w = 1, H_1 = 12$ on $R_1$), applying Lemma~\ref{lem:master_m2} on a triangle of $C \setminus \{r\}$ containing $y$ with nonedge $\{s, r\}$ ($q_r = 1$, $12 + 12 - 1 - 12 = 11$) requires $q_s + 1 \ge 12$, impossible ($q_s \le 6$). If $w = p_x$, delete $(t, s)$ (charging all) then $r$ exempting $\{x, y\}$, paying $U_0 = \{x\} \cup (C \setminus \{r\})$ via Vandermonde $(0, 1, \dots, k - 1)$. By Lemma~\ref{lem:master_m1}, a budget-violating set $Z$ at charges $p + d_{\{t, s, r\}} \le 8$ has complement $A = V(Y) \setminus (Z \cup \{t, s, r\}) \supseteq U_0$ satisfying $\DelPot(A) \le h + 18 - 12 = 17$. Letting $M_x = \{x\} \cup (N_Y(x) \cap L \cap A)$ ($|M_x| \le 2$ by Theorem~\ref{thm:unit_sites_matching}), $F = A \setminus M_x$ ($|F| \ge k - 1 \ge 4$) at $Q = p|_F + d_{Y \setminus A}$ has $c = b|_F - d_{M_x} \ge 1$ (Theorem~\ref{thm:short_clique_boundary}) and is nonpaying (adjoining $M_x$ at power $0$ on $x$ and $1$ on a mate yields a row on $\ge 5$ sites short only at $x$ with exterior nonedge $\{t, r\}$, contradicting Theorem~\ref{thm:short_clique_boundary}). Hence $17 \ge \DelPot(A) = \DelPot(M_x) + \PiPot_F(F) \ge 5 + 12 = 17$ forces $M_x = \{x\}$ and $\PiPot_F(F) = 12$; since $Q_y \ge 2$ (from $r, s \notin A$) on a $c$-unit triangle of $C \setminus \{r\}$, (b) forces $F$ to be a $c$-unit $K_8$ containing $\ge 8 - 6 = 2$ old units sharing $y \in W$, contradicting Theorem~\ref{thm:short_clique_boundary}. Thus $J$ is complete to $C$ and $|J| = 12 - w - k$.

\emph{Step 2: $P := J \setminus S$ is a clique.} If $B \subseteq P$ is a nonedge, merging $B$ suppressing at $C$ (Lemma~\ref{lem:master_m3}) leaves $(Y \setminus B, p + d_B - 1_C)$ failing and nonpaying for $b - 1_C$; hence every $C \subseteq A \subseteq V(Y) \setminus (B \cup \{x\})$ has $\PiPot_A(A) = \DelPot(A) - k \ge 12$ at $Q = p|_A + d_{Y \setminus A} - 1_C$, and at $k = 5$ equality $12$ is excluded by (b) ($Q|_C \ge 2$ from $x$ and $B$ would require $3$ old units in a $K_8$), so $\DelPot(A) \ge 18$. Applying the Vandermonde linear-sum and Euler derivation switch (Lemma~\ref{lem:master_m4}) to the $(k + 1)$-clique $U = \{x\} \cup C$ in $Y \setminus B$ ($E = V(Y) \setminus (B \cup U)$) equates $\widetilde{F}_x(z) = \widetilde{F}_y(z)$ ($y \in C$), whereas $\deg \widetilde{F}_x = 11 - p_x - k > 10 - w - k = \deg \widetilde{F}_y$ ($w \ge p_x$); comparing top degree kills $\GraphPoly_{Y[E]}$ at $p + d_{B \cup \{x\}} \le 8$, contradicting survival from $h + 18 - \DelPot(A) \le 11$ (Lemma~\ref{lem:master_m1}).

\emph{Step 3: Final squeeze.} Now $|P| \le 8 - k$ (Theorem~\ref{thm:no_biplanar_k9} with $C$) and $|S| \le 7 - k$ give $12 - w - k = |J| \le 15 - 2k \implies w \ge k - 3 \ge 2$; hence $w = p_x \in \{2, 3\}$ ($w \ge 4 \implies e_Y(C) + p(C) - 6k \ge \frac{k(k-5)}{2} > h - \DelPot(V(Y) \setminus C)$) and $x$ is isolated in $Y[L]$ by Lemma~\ref{lem:matched_unit_load_le_one}(i). Because $|C \cup J| = 12 - w \ge 9$, Theorem~\ref{thm:no_biplanar_k9} furnishes a nonedge $I = \{s, z\}$ ($s \in S, z \in P$). Applying Lemma~\ref{lem:master_m2} at $\{x\}$ with nonadjacent marks $B_0 = \{t, r\}$ ($r \in C$) yields failure on $R_0 = Y \setminus (\{x\} \cup B_0)$ at $q = p + d_{B_0} \le 7$ with proper survival ($p(B_0) \ge 2w \ge 4 \implies h + 12 - 4 - 10 \le 9$) and $H_0 = h + 7 - p(B_0) \le 14$. On a triangle in $C \setminus \{r\}$ rooted at $y$ ($q_y = w + 1 \ge 3$), Lemma~\ref{lem:master_m2} on $I = \{s, z\}$ ($q_s \ge 3, q_z \ge 1 \implies 14 + 12 - 4 - 12 = 10 \le 11$) forces $q_s + q_z \ge 11 + q_y \ge 14 \implies q_s = q_z = 7$, so $12 \le \PiPot_{R_0}(R_0 \setminus I) = H_0 + 12 - 14 \le 12$ ($|R_0 \setminus I| \ge 4$) with $y$'s charge raised to $\ge 5$ on a $c$-unit triangle, contradicting (b) ($Q \equiv 4$).
\end{proof}

\begin{lemma}[Zero endpoint charges on unit paths after marking two nonadjacent neighbors of a matched unit]\label{lem:matched_unit_pair_path_endpoints_zero}
Let $(Y, p)$ be a least-order loaded failure inside $D$, let $xy \in E(Y[L])$ be a unit edge, and let $B \subseteq N_Y(x) \setminus L$ be two nonadjacent non-unit neighbors of $x$. Put $R = Y \setminus (\{x, y\} \cup B)$, $q = p|_R + d_B$, and $c = d_R + q - 10 = b|_R - d_{\{x, y\}}$. Then $(R, q)$ fails caps $10 - q$ with every proper induced restriction surviving, $c \ge 1$ nonpaying, $H = \PiPot_R(R) = h + 3 - p(B) \in [12, 14]$, $\PiPot_R(S) \ge 12$ for $|S| \ge 3$, and $\PiPot_R(S) \ge 13$ whenever $S \subseteq V(R)$ contains an induced $3$-vertex $c$-unit path $A$. Moreover, both endpoints of every such path $A$ have $q = 0$, and on every $c$-unit edge $vu$ in $R$, every $z \in N_R(v) \setminus \{u\}$ satisfies $q_z \ge q_v$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Theorem~\ref{thm:unit_sites_matching}. On $T_0 = \{x, y\}$, row $(0, 1)$ is $1$-short at $x$; since $p \le 5$, the caps on $B$ sum to $\ge 10 \ge 10 - p_x$, so Lemma~\ref{lem:master_m2} forces $R$ to fail at $10 - q$ ($q \le 7$). Because $\DelPot(\{x, y\}) = 9$, proper subsets $Z \subsetneq V(R)$ have excess $h + 12 - p(B) - \DelPot(V(Y) \setminus (Z \cup B)) \le 11 + 12 - 12 = 11$ (Lemma~\ref{lem:master_m1}), so proper restrictions survive, $c \ge 1$ is nonpaying, $\PiPot_R(S) \ge 12$ for $|S| \ge 3$, and $12 \le H = h + 12 - p(B) - 9 = h + 3 - p(B) \le 14$. On any $c$-unit edge $vu$ in $R$, Lemma~\ref{lem:master_m2} gives $q_z \ge q_v$ for $z \in N_R(v) \setminus \{u\}$ ($14 + 6 - 9 = 11$). If an induced $c$-unit $P_3$ $A = vuw$ had a superset with $\PiPot_R(S) = 12$, minimal $S \supseteq A$ ($|S| \ge 9$, $Q = q|_S + d_{R \setminus S} \le 5$ off $A$) is not a $K_8$ ($vw \notin E(R)$), so $Q_u \le 1$ (as proved in Lemma~\ref{lem:lower_neighbor_release}) and Lemma~\ref{lem:master_m2} at $u$ forbids nonedges in $N_S(u) \setminus A$ ($12 + 12 - 13 = 11$), giving a clique $\{u\} \cup (N_S(u) \setminus A)$ of size $10 - Q_u \ge 9$, contradicting Theorem~\ref{thm:no_biplanar_k9}. Thus $\PiPot_R(S) \ge 13$ whenever $A \subseteq S \subseteq V(R)$.

Suppose for contradiction that an endpoint $v$ of $A = vuw$ has $t := q_v \ge 1$, and put $S = N_R(v) \setminus \{u\}$ ($r := |S| = 10 - t$) and $C = \{v\} \cup S$. Every $z \in S$ has $q_z \ge t$, and for every nonedge $\{z, z'\} \subseteq S$, Lemma~\ref{lem:master_m2} on row $(0, 1, 1)$ of $A$ ($14 + 12 - 2t - 13 \le 11$) forces $q_z + q_{z'} \ge 11 + t$ (so $q_z \ge 4 + t$ as $q \le 7$). Let $m$ count nonedge endpoints in $S$, and note $g(C) := e_R(C) + q(C) - 6(r + 1) = H - \PiPot_R(R \setminus C) \le 14 - 9 = 5$ ($R \setminus C \supseteq \{u, w\}$; $\le 2$ if $|R \setminus C| \ge 3$). Relative to an $(r + 1)$-clique at charge $t$, $g(C) \ge \frac{(r + 1)(t - 2)}{2} + 4m - \binom{m}{2}$ (and at $t = 1$, nonedge endpoints have $q \ge 5$, any $k$ of charge $5$ form a clique, and $k \ge 1$ forces a $7$, upgrading $4m$ to $5m$).
\begin{itemize}
\item If $t \in \{1, 2\}$, then $r + 1 = 11 - t \ge 9 \implies m \ge 2$ (Theorem~\ref{thm:no_biplanar_k9}; $m \ge 3$ at $t = 1$), and the lower bound exceeds $5$ except at $m = r$ ($V(R) \setminus C = \{u, w\}$), where every $z \in S$ has $\le 3$ neighbors outside $S$, giving $2e_R(S) + q(S) = \sum_{z \in S}(10 + c_z - d_{R \setminus S}(z)) \ge 8r$; combined with $q(S) \ge (4 + t)r$, $e_R(S) + q(S) \ge \frac{12 + t}{2} r$ gives $g(C) \ge 9 + 1 + 58.5 - 60 = 8.5 > 5$ ($t = 1$) and $g(C) \ge 8 + 2 + 56 - 54 = 12 > 5$ ($t = 2$), impossible.
\item If $t \ge 4$, then $4 + t \ge 8 > 7$ forces $m = 0$, so $g(C) \ge \frac{(11 - t)(t - 2)}{2} \ge 7 > 5$, impossible.
\item If $t = 3$, then $4 + t = 7$ forces $m \le 1 \implies m = 0$, so $C$ is an $8$-clique, $g(C) \ge 4 \implies V(R) \setminus C = \{u, w\}$ ($|R| = 10$), and $\sum_{z \in S}(q_z - 3) \le 1$. At most one $j \in S$ has $c_j = 1$ (on edge $vj$, any nonedge $\{u, z\}$ with $z \in S \setminus \{j\}$ passes $14 + 12 - 6 - 9 = 11$ and would require $q_u + q_z \ge 14$, impossible since $q_z \le 4, q_u \le 7$; hence $u$ sees $S \setminus \{j\}$, and two choices of $j$ give $C \cup \{u\} = K_9$). Thus at least $5$ vertices of $S$ have $q = 3$ and $c \ge 2$, forcing $d_R = 9$ (universal in $R$) and $c = 2$. Picking two such universal vertices $a, b' \in S$, the $5$-vertex subgraph $G_5 = R[\{a, b', v, u, w\}]$ has (Definition~\ref{def:graph_polynomial}) $\coeff{x_v^1 x_u^1 x_w^1}{\GraphPoly_{G_5}} = \pm(x_a - x_{b'}) x_a^2 x_{b'}^2 (x_a + x_{b'})$, whence $\coeff{x_a^4 x_{b'}^2 x_v^1 x_u^1 x_w^1}{\GraphPoly_{G_5}} = \pm 1 \neq 0$, paying $c = (2, 2, 1, 1, 1)$ and contradicting nonpayment!
\end{itemize}
Hence $q_v = 0$ (and symmetrically $q_w = 0$).
\end{proof}

\begin{lemma}[Clique number at most three among double neighbors of a unit]\label{lem:unit_double_neighbors_clique_le_three}
In a least-order loaded failure $(Y, p)$, for every unit $x \in L$, the induced subgraph $Y[N_Y(x) \cap W]$ has clique number at most $3$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and the reductions (a)--(b) of Lemma~\ref{lem:double_neighborhood_link_bounds}. Suppose for contradiction that $C \subseteq N_Y(x) \cap W$ is a $4$-clique (a whole component of $Y[N_Y(x) \cap W]$ by Lemma~\ref{lem:double_neighborhood_link_bounds}). Then $S := (N_Y(x) \setminus C) \cap N_Y(C)$ is a clique of $T$-sites complete to $C$ ($|S| \le 3$ by Theorem~\ref{thm:no_biplanar_k9}), no non-mate neighbor of $x$ has $p < p_x$ (Theorem~\ref{thm:short_clique_boundary} if matched; Lemma~\ref{lem:lower_neighbor_release}(ii)--(iii) if isolated, since removing a lower neighbor in $C$ leaves a charge-$1$ triangle and outside $C$ leaves a $c$-unit $K_4$), and a private neighbor $t \in N_Y(x) \setminus (C \cup S)$ exists.

\emph{Step 1: Four-site potential bound $\PiPot_F(F) \ge 14$.} We claim that if $C \subseteq V(F) \subseteq V(Y) \setminus \{x\}$ is nonpaying for $c = b|_F - 1_C$ at $0 \le Q \le p|_F + d_{Y \setminus F}$ with $Q|_C \ge 2$, then $\PiPot_F(F) \ge 14$. Otherwise $H := \PiPot_F(F) \le 13$ ($Q \le 7$ by Lemma~\ref{lem:master_m1}). Applying Lemma~\ref{lem:master_m2} on edges of $C$ ($13 + 6 - 9 = 10 \le 11$) equates $Q|_C \equiv a \ge 2$ and gives $Q \ge a$ on $N_F(C) \setminus C$, while applying Lemma~\ref{lem:master_m2} on triangles $C \setminus \{k\}$ ($13 + 12 - 4 - 12 = 9 \le 11$) forces completeness of $N_F(C) \setminus C$ to $C$ (each exterior neighbor having $c \ge 2$ by Lemma~\ref{lem:double_pair_unit_connections_le_two} and Theorem~\ref{thm:short_clique_boundary}, since $x \notin V(F)$ already touches $C$) and $Q$-sum $\ge 11 + a$ on every exterior nonedge. On $N_F[y]$ ($y \in C$, size $r = 12 - a \le 10$) with $m$ nonedge endpoints (Theorem~\ref{thm:no_biplanar_k9}): $a = 2$ ($r = 10, 3 \le m \le 6$) gives excess $\ge 5 + 4m + 1 - \binom{m}{2} > 13$; $a = 3$ ($r = 9, 2 \le m \le 5$) gives $\ge 9 + 4m - \binom{m}{2} > 13$; and $a \ge 4$ ($m = 0$) gives $\frac{r(a - 1)}{2} + \sum_{z \in N_F(y) \setminus C}(Q_z - a) \ge 12 + 4 \cdot 1 = 16 > 13$ (as $c_z \ge 2$ at $r = 8 \implies Q_z \ge 5$), proving $\PiPot_F(F) \ge 14$.

\emph{Step 2: Uniform load $w \ge p_x$ and completeness of $J := N_Y(C) \setminus (\{x\} \cup C)$ to $C$.} As in Lemma~\ref{lem:double_neighborhood_link_bounds}, $p|_C \equiv w \ge p_x$, and if $w > p_x$ then $w = 1, p_x = 0$ (via Step~1 on $Y \setminus \{x\}$, $H \le 13$) with $J$ complete to $C$. Suppose $w = p_x$ and some $s \notin \{x\} \cup C$ sees $y \in C$ and misses $r \in C$ ($s \notin N_Y(x)$). Deleting $(t, s)$ (all) then $r$ exempting $\{x, y\}$ (plus any extra legal clique exemptions $k$ at $r$ off $U_0 := \{x\} \cup (C \setminus \{r\})$, Theorem~\ref{thm:clique_merge_and_cyclic_omissions}) and paying $U_0$ via Vandermonde $(0, 1, 2, 3)$ yields $A \supseteq U_0$ missing $\{t, s, r\}$ with $\DelPot(A) \le h + 18 - p(\{t, s, r\}) - e_Y(\{t, s\}) - 12 - k(V(Y) \setminus (A \cup \{t, s, r\})) \le 17$. As in Lemma~\ref{lem:double_neighborhood_link_bounds} Step~1, $M_x = \{x\}$ and $\PiPot_{A \setminus \{x\}}(A \setminus \{x\}) = 12$ with charge $\ge 2$ at $y$ on the $c$-unit triangle $C \setminus \{r\}$; here $|A \setminus \{x\}| \ge 4$ would force a $c$-unit $K_8$ containing $\ge 8 - 4 = 4$ old units (contradicting Theorem~\ref{thm:unit_sites_matching}), so $A = U_0$ ($\DelPot(U_0) = 17$), forcing $h = 11$, $w = p_s = p_t = 0$, $ts \notin E(Y)$, zero extra exemptions at $r$, and proper survival on $R_t := Y \setminus (C \cup \{x, s, t\})$ at $p + d_{\{r, s, t\}}$ ($\PiPot_{R_t} \ge 5, 9, 12$). This forces $S = \emptyset$: any $v \in S$ of positive load after deleting $(t, s)$ could be exempted with $\{x, y\}$ at $r$; if $p_v = 0$ and $v$ misses $t, s$, deleting $(t, s, v)$ exempting $\{x, y\}$ on $\{x\} \cup C$ (Vandermonde $(0, \dots, 4)$) gives $|A \setminus \{x\}| \ge 4$ with $\PiPot = 12$, already excluded! Now in $J_y := N_Y(y) \setminus (\{x\} \cup C)$ ($|J_y| = 8$), common neighbors of $C$ form a clique by Step~1 ($\DelPot(A) = \PiPot_A(A) + 4 \ge 18$) and Lemma~\ref{lem:master_m4}. Picking a nonedge $B = \{s, v\} \subseteq J_y$ (Theorem~\ref{thm:no_biplanar_k9}) with $s$ missing $r \in C$, every $C \subseteq A \subseteq V(Y) \setminus (B \cup \{x\})$ has $Z := A \setminus C$ missing some $t \in N_Y(x) \setminus C$ (if $N_Y(x) \setminus C \subseteq Z$, remove one $t$ first to get $\DelPot \ge 18 + 12 = 30$ and restore at cost $\le 6$), giving $\DelPot(A) = 18 + \PiPot_{R_t}(Z) + |Z \cap (N_Y(x) \setminus C)| - |Z \cap J_r| \ge 18$ ($|J_r| = 8$); since no subset of $Y \setminus B$ pays $b - 1_y$ (Lemma~\ref{lem:master_m2}), Lemma~\ref{lem:master_m4} ($7$ letters at $x$ vs.\ $6$ at $y$) contradicts survival from $11 + 18 - 18 = 11$ (Lemma~\ref{lem:master_m1}).

\emph{Step 3: All exterior contacts common ($J = S \sqcup P$, $|J| = 8 - w$).} By Step~1 and Lemma~\ref{lem:master_m4}, $P = J \setminus S$ is a clique ($7 - p_x > 6 - w$), so $|S| \le 3, |P| \le 4 \implies w \ge 1$, and $w > p_x$ ($w = 1, p_x = 0$) would forbid nonedges across $S, P$ on $Y \setminus \{x\}$ ($6 + 5 < 12$), giving $K_{11}$. Thus $w = p_x \ge 1$. If $x$ has a unit mate ($w = 1$ by Lemma~\ref{lem:matched_unit_load_le_one}(i)), applying Lemma~\ref{lem:matched_unit_pair_path_endpoints_zero} to the unit edge at $x$ with nonadjacent marks $\{t, r\}$ ($t \in N_Y(x) \setminus (C \cup S \cup L)$, $r \in C$) gives $H = h + 3 - p_t - p_r \le 12 \implies H = 12$ with $c$-unit triangle $C \setminus \{r\}$ at charge $2$, forcing a $c$-unit $K_8$ ($Q \equiv 4$), contradiction! Thus $x$ is isolated in $Y[L]$; marking $B_0 = \{t, r\}$ at $x$ gives $R_0 = Y \setminus (\{x\} \cup B_0)$ ($H_0 \le 18 - 2w$, $w \le 3$), where $w \in \{2, 3\}$ fails identically to Lemma~\ref{lem:double_neighborhood_link_bounds} Step~3. At $w = 1$, $|S| = 3, |P| = 4$: for every nonedge $s \in S, z \in P$, we have $q_s \ge 3$ (else $p_s = 1, st \notin E(Y)$, and deleting $(t, z, s)$ exempting $\{x, y\}$ on $\{x\} \cup C$ gives $\DelPot(A) \le 16 < 17$!) and $q_z \ge 2$ (singleton test on $C \setminus \{r\}$), so Lemma~\ref{lem:master_m2} ($16 + 12 - 5 - 12 = 11$) forces $q_s + q_z \ge 13 \implies p_s, p_z \ge 4$. Every $s \in S$ misses some $z \in P$ ($C \cup P = K_8$, Theorem~\ref{thm:no_biplanar_k9}), so $p(S) \ge 12, p(P) \ge 4$, and on $D_0 = \{x\} \cup C \cup S \cup P$ ($|D_0| = 12$, $|V(Y) \setminus D_0| \ge 3$), $-1 \ge h - \DelPot(V(Y) \setminus D_0) = e_Y(D_0) + p(D_0) - 72 \ge (50 + e_Y(S, P)) + (5 + 12 + 4) - 72 = -1 + e_Y(S, P)$, forcing $e_Y(S, P) = 0$ and $p(P) = 4$, contradicting $p_z \ge 4$ on all $4$ vertices of $P$ ($p(P) \ge 16$).
\end{proof}

\begin{lemma}[Charged residual unit-edge bounds at excess fourteen and two-sided center rigidity]\label{lem:charged_edge_estimate_and_side_rigidity}
Let $(Y, p)$ be a least-order loaded failure inside $D$.
\begin{enumerate}[label=(\roman*)]
\item In any proper nonpaying $(F, Q)$ with $H = \PiPot_F(F) \le 14$, $Q \le 7$, and a $c$-unit edge $jk$: if $j$ has at least $2$ nonneighbors in $V(F) \setminus \{j\}$, then $Q_j \le 2$; and if $j, k$ share at least $1$ common nonneighbor in $V(F) \setminus \{j, k\}$, then $\min(Q_j, Q_k) \le 2$.
\item Suppose $u \in L$ is an isolated unit of load $g = p_u \in \{1, 2\}$ with $p_v \ge g$ for all $v \in N_Y(u)$, adjacent to $z \in N_Y(u) \cap T$, two anticomplete cliques $C, W_0 \subseteq N_Y(u) \cap W$ of sizes $3$ and $4 - g$ both complete to $z$, and an opposite triangle $O \subseteq N_Y(u) \cap W$ anticomplete to $C \cup W_0$. Then $g = 1$, $p|_{C \cup W_0} \equiv 1$, and within each of $C$ and $W_0$ all three vertices share the same exterior neighborhood.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1}, \ref{lem:master_m2}, and~\ref{lem:master_m3}. For (i), suppose $a := Q_j \ge 3$ and put $B = N_F[j] \setminus \{k\}$, of size $\ell = 11 - a \in [4, 8]$. Deleting any $i \in B \setminus \{j\}$ of $Q_i < a$ exempting $\{j\}$ and releasing $\{j, k\}$ gives excess $\le 14 + 6 - 9 = 11$, impossible; merging any nonedge $\{i_1, i_2\} \subseteq B$ of $Q_{i_1} + Q_{i_2} \le 10 + a$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, caps $\ge 10 - a$ at $j$, sum $\ge 10 - a$) suppressing at $\{j\}$ and releasing $\{j, k\}$ gives excess $\le 14 + 12 - 2a - 9 \le 11$, impossible. Hence $U_0 := \sum_{i \in B}(Q_i - a) \ge 0$ and the number $E_0$ of nonedges in $B$ satisfy $\ell E_0 \le (\ell - 2) U_0$ (each nonedge has extra-charge sum $\ge 11 - a = \ell$, and each vertex lies in $\le \ell - 2$ nonedges), giving
\[
e_F(B) + Q(B) - 6\ell \;=\; \frac{\ell(a - 2)}{2} + U_0 - E_0 \;\ge\; \frac{\ell(a - 2)}{2} \;\ge\; 4
\]
(and $\ge 6$ if $a \ge 4$, or $\ge 4 + \frac{2}{\ell} E_0 > 5$ if $a = 3, E_0 \ge 1$ since $U_0 \ge 8 \implies U_0 - E_0 \ge 2$). If $j$ has $\ge 2$ nonneighbors in $V(F) \setminus \{j\}$, then $|V(F) \setminus B| \ge 3 \implies H - \PiPot_F(F \setminus B) \le 14 - 12 = 2 < 4$, contradiction. If $j, k$ share a common nonneighbor $w_0 \in V(F)$ and $Q_j, Q_k \ge 3$, then $V(F) \setminus B \supseteq \{k, w_0\}$ gives excess $\le 14 - 9 = 5$, forcing $a = 3$, $E_0 = 0$ ($B$ an $8$-clique), and $V(F) \setminus B = \{k, w_0\}$; symmetry at $k$ makes $k$ complete to $B$, yielding $K_9$ on $B \cup \{k\}$ and contradicting Theorem~\ref{thm:no_biplanar_k9}.

For (ii), if $g = 2$ or $\min_C p \ge 2$, choose $r \in C, t \in W_0$, merge $\{r, t\}$ suppressing at $\{u, z\}$ (Lemma~\ref{lem:master_m3}), and release $u$: $F = Y \setminus \{u, r, t\}$ at $Q = p + d_{\{r, t\}} - 1_z \le 7$ has proper survival ($h + 12 - 3 - 10 \le 10$) and $H = h + 6 - p_r - p_t \le 14$, leaving $C \setminus \{r\}$ as a $c$-unit edge of charges $\ge 3$ missing all $3$ vertices of $O$, contradicting (i)! Thus $g = 1$ ($|W_0| = 3$) and $\min_C p = 1$; unequal loads $p_r = 1 < p_j$ on $C$ fail upon deleting $t \in W_0$ then $r$ exempting $\{u, j\}$ and releasing $C \cup \{u\}$ ($h + 12 - 12 \le 11$), so $p|_{C \cup W_0} \equiv 1$ by symmetry. If $s \notin C$ sees $j \in C$ and misses $r \in C$, then $s \notin N_Y(u)$ by Lemma~\ref{lem:double_neighborhood_link_bounds} reduction (a) at $uj$. For $t \in W_0$, delete $(s, t)$ (all) then $r$ exempting the clique $\{u, j, z\}$ (loads $\ge 2 > 1 = p_r$), and release $\{u, j, k\}$ ($C = \{r, j, k\}$). A budget-violating $S$ has complement $A = V(Y) \setminus (S \cup \{s, t, r\}) \supseteq \{u, j, k\}$ with $\DelPot(A) \le h + 18 - 2 - 12 - \mathbf{1}_{z \in S} \le 15 - \mathbf{1}_{z \in S}$; since $A \setminus \{u\}$ is nonpaying (Theorem~\ref{thm:short_clique_boundary} with exterior nonedge $\{r, t\}$; note $u$ is isolated in $Y[L]$), $|A| \ge 4$ would force $\DelPot(A) \ge 5 + 12 = 17$, impossible. Hence $A = \{u, j, k\}$ ($\DelPot(A) = 14$), $z \in S$, and only the whole remainder $F_0 = Y \setminus \{u, j, k, s, t, r\}$ fails, at $H_0 = 12$ ($|F_0| \ge 4$), where $W_0 \setminus \{t\}$ is a $c$-unit edge of charges $\ge 2$ missing $O$ ($F_0$ is not a $c$-unit $K_8$ by Theorem~\ref{thm:unit_sites_matching}/$c_z \ge 2$), contradicting the $H = 12$ unit-edge charge bound!
\end{proof}

\begin{lemma}[Locally minimum load at least two at an isolated unit forces a double matching]\label{lem:local_min_load_two_double_matching}
In a least-order loaded failure $(Y, p)$, let $x \in L$ be an isolated unit with $g := p_x \ge 2$ such that $p_s \ge g$ for every $s \in N_Y(x)$. Then $Y[N_Y(x) \cap W]$ consists solely of a matching and isolated vertices.
\end{lemma}
\begin{proof}
Since $p_s \ge 2 > 0$ on $N_Y(x) \cap W$, Lemmas~\ref{lem:double_neighborhood_link_bounds} and~\ref{lem:unit_double_neighbors_clique_le_three} (with Definition~\ref{def:loaded_failure} and Theorem~\ref{thm:loaded_minimum_properties}) show every component of $Y[N_Y(x) \cap W]$ is a clique of order at most $3$. Suppose a triangle $C \subseteq N_Y(x) \cap W$ exists. By reduction (a) of Lemma~\ref{lem:double_neighborhood_link_bounds}, $S := (N_Y(x) \setminus C) \cap N_Y(C)$ is a clique of $T$-sites complete to $C$, of size $|S| \le 4$ (Theorem~\ref{thm:no_biplanar_k9} on $\{x\} \cup C \cup S$). Note that any nonedge $\{r, s\} \subseteq N_Y(x)$ satisfies $p_r + p_s \le h - 5 \le 6$ (merging $\{r, s\}$ suppressing at $\{x\}$ via Lemma~\ref{lem:master_m3} and releasing $x$ gives excess $\le h + 12 - p_r - p_s - 6 \le 11$ if $p_r + p_s \ge h - 4$, contradicting Lemma~\ref{lem:master_m1}); hence $g \le 3$ (else $N_Y[x]$ is a clique of size $n = 12 - g \in \{7, 8\}$ with loads $\ge 12 - n$ and excess $\frac{n(11 - n)}{2} > 11$). Thus $g \in \{2, 3\}$, and $d_Y(x) = 11 - g \ge 8 > 3 + 4$ furnishes $t \in N_Y(x) \setminus (C \cup S)$ missing $C$.

Pick $r \in C$, merge $\{t, r\}$ suppressing at $\{x\}$ (Lemma~\ref{lem:master_m3}), and release $x$: $F = Y \setminus \{x, t, r\}$ at $Q = p + d_{\{t, r\}} \le 7$ has proper survival ($h + 12 - 2g - 10 \le 9$), $c = b|_F - d_x \ge 1$ nonpaying, and $H = h + 7 - p_t - p_r \le 18 - 2g \le 14$, with $C \setminus \{r\}$ a $c$-unit edge of charges $\ge g + 1 \ge 3$. If a second vertex $w_0 \in N_Y(x) \setminus (C \cup S \cup \{t\})$ exists, $w_0 \in V(F)$ is a common nonneighbor of $C \setminus \{r\}$, contradicting Lemma~\ref{lem:charged_edge_estimate_and_side_rigidity}(i)! Otherwise $d_Y(x) = 8$, forcing $g = 3$, $|S| = 4$, and $12 \le H \le 18 - 6 = 12 \implies H = 12$. On $F$, $j \in C \setminus \{r\}$ has $Q_j \ge 4$ on a $c$-unit edge; by Lemma~\ref{lem:master_m2} (and the excess-$12$ edge test in Lemma~\ref{lem:lower_neighbor_release}), $|F| \le 8$ requires $\PiPot_F(F) \ge \frac{|F|(11 - |F|)}{2} > 12$ for $|F| \in [4, 7]$ and forces $c \equiv 1$ at $|F| = 8$, whereas the $4$ vertices of $S \subseteq V(F)$ satisfy $c = b - 1 \ge 2$, a contradiction.
\end{proof}

\begin{lemma}[Potential increases by four per induced residual unit leaf]\label{lem:residual_unit_leaf_potential}
Let $(Y, p)$ be a least-order loaded failure inside $D$, and let $(F, Q)$ be a proper nonpaying induced restriction ($0 \le Q \le p|_F + d_{Y \setminus F}$, $c = d_F + Q - 10 \ge 1$).
\begin{enumerate}[label=(\roman*)]
\item If $U_0 \subseteq V(F)$ is a connected set of $c$-units such that $\PiPot_F(A) \ge D_0$ for all $U_0 \subseteq A \subseteq V(F)$ (with $D_0 \le \PiPot_F(U_0)$), then adjoining $r \ge 0$ successive induced $c$-unit leaves raises the lower bound on every containing subset $A \subseteq V(F)$ to $\PiPot_F(A) \ge D_0 + 4r$. In particular, $\PiPot_F(A) \ge 4|U| + 1$ whenever $A$ contains an induced $c$-unit tree $U$, and $\PiPot_F(A) \ge 12 + 4r$ whenever $A$ contains a $c$-unit triangle extended by $r$ successive induced $c$-unit leaves.
\item Omitting an isolated unit $x \in L$ and any two nonadjacent neighbors $i, j \in N_Y(x)$ from $Y$ at charges $Q = p|_F + d_{\{i, j\}}$ yields a proper nonpaying induced restriction $F = Y \setminus \{x, i, j\}$ with $c = b|_F - d_x \ge 1$ and $H = \PiPot_F(F) = h + 7 - p_i - p_j \le 18$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1}--\ref{lem:master_m3}. For (i), by induction on $r$ (restricting $F$ to $A$ at $Q|_A + d_{F \setminus A}$) it suffices to prove $\PiPot_F(F) \ge D_0 + 4$ when $j \in U$ is an induced $c$-unit leaf attached to connected $U' := U \setminus \{j\}$ (where $\PiPot_F \ge D_0$ on supersets of $U'$). Note $\PiPot_F(U) = \PiPot_F(U') + 4 + 1 - 1 \ge D_0 + 4$. Suppose $\PiPot_F(F) \le D_0 + 3$, and choose $X \subseteq V(F)$ of least order containing $U$ with $h' := \PiPot_F(X) \le \PiPot_F(F) \le D_0 + 3 < \PiPot_F(U)$ ($X \supsetneq U$, $|X| \ge 4$); put $q = Q|_X + d_{F \setminus X}$, so $q \le 5$ on $X \setminus U$ (since $\PiPot_F(X \setminus \{v\}) \ge \PiPot_F(F) + 1 \ge h' + 1$) and $q \le 10$ on $U$ ($d_X \ge 1, c = 1$). Every $i \in N_X(j) \setminus U$ has $q_i \ge q_j$ (deleting $i$ exempting $\{j\}$ via Lemma~\ref{lem:master_m2} and releasing connected $U$ gives excess $\le h' + 6 - (h' + 1) = 5 \le 11$), and no nonedge $\{i_1, i_2\} \subseteq N_X(j) \setminus U$ exists (both lie in $X \setminus U$ so caps sum $\ge 5 + 5 = 10$; merging $\{i_1, i_2\}$ suppressing at $\{j\}$ via Lemma~\ref{lem:master_m3}, Theorem~\ref{thm:clique_merge_and_cyclic_omissions} and releasing $U$ gives excess $\le h' + 12 - (h' + 1) = 11$ as $X \setminus (S \cup \{i_1, i_2\}) \supseteq U \subsetneq X$). Hence $C := \{j\} \cup (N_X(j) \setminus U)$ is a clique of size $\ell = 11 - q_j \le 8$ (Theorem~\ref{thm:no_biplanar_k9}, so $q_j \ge 3$) with charges $\ge q_j$, giving $h' - \PiPot_F(X \setminus C) = e_X(C) + q(C) - 6\ell \ge \frac{(11 - q_j)(q_j - 2)}{2} \ge 4$, whereas $X \setminus C \supseteq U'$ implies $\PiPot_F(X \setminus C) \ge D_0$ and $h' \ge D_0 + 4$, a contradiction. Starting from $D_0 = 5$ ($|U_0| = 1$) or $D_0 = 12$ ($U_0 \cong K_3$, Lemma~\ref{lem:master_m1}) gives both formulas.

For (ii), on $F = Y \setminus \{x, i, j\}$ at $Q = p|_F + d_{\{i, j\}}$, isolation of $x$ in $Y[L]$ gives $c = b|_F - d_x \ge 1$, $H = h + 12 - p_i - p_j - \DelPot(\{x\}) = h + 7 - p_i - p_j \le 18$, and no nonempty $S \subseteq V(F)$ can pay $c$ (adjoining $x$ at exponent $0$ forces $|S| \ge 2$ and yields a row on $\{x\} \cup S$ of size $\ge 3$ short by $1$ only at $x$ with nonadjacent exterior neighbors $i, j$, contradicting Theorem~\ref{thm:short_clique_boundary}); cap failure follows by reversal (Lemma~\ref{lem:master_m1}).
\end{proof}

\begin{lemma}[Positively charged unit-triangle exterior lists and two triangles sharing a vertex]\label{lem:two_unit_triangles_excess_ge_eighteen}
Let $(Y, p)$ be a least-order loaded failure inside $D$, and let $(F, Q)$ be a proper nonpaying induced restriction ($0 \le Q \le p|_F + d_{Y \setminus F}$, $c = d_F + Q - 10 \ge 1$, $H = \PiPot_F(F)$).
\begin{enumerate}[label=(\roman*)]
\item Let $O \subseteq V(F)$ be a $c$-unit triangle with $Q_o \ge 1$ for all $o \in O$. If $H = 12$, then $O$ has no common nonneighbor in $V(F) \setminus O$. If $H \le 13$ and $O$ has at least $2$ common nonneighbors in $V(F) \setminus O$, then every $o \in O$ has $Q_o = 2$ and $N_F(o) \setminus O$ is a $7$-clique.
\item If $V(F)$ contains two $c$-unit triangles $zjk$ and $zvw$ sharing only $z$ and inducing no other edges, then $H \ge 18$. Consequently, in $(Y, p)$ no isolated unit $u \in L$ adjacent to a low center $z \in T_3$ ($b_z = 3$) has two anticomplete $W$-triangles both complete to $\{u, z\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1}, \ref{lem:master_m2}, and~\ref{lem:master_m3}.
For (i), assume the stated common nonneighbor(s) exist, so $|F| \ge 4$ and $Q \le 7$. No $o \in O$ can have $Q_o \ge 2$ at $H = 12$ (by reduction (b) of Lemma~\ref{lem:double_neighborhood_link_bounds}, which forces $F = K_8$ with zero nonneighbors) or $Q_o \ge 3$ at $H \le 13$ with $2$ common nonneighbors (by Lemma~\ref{lem:charged_edge_estimate_and_side_rigidity}(i), as $o$ misses both). Fix $o \in O$ with $a := Q_o \ge 1$. Every $i \in N_F(o) \setminus O$ has $Q_i \ge a$ (deleting $Q_i < a$ exempting $\{o\}$ and releasing $O$ gives excess $\le 13 + 6 - 12 = 7$). For any nonedge $\{i, j\} \subseteq N_F(o) \setminus O$: if $Q_i + Q_j \le 10 + a$, merging $\{i, j\}$ suppressing at $\{o\}$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}) and releasing $O$ gives excess $\le 13 + 12 - 2a - 12 \le 11$, impossible; if $Q_i + Q_j \ge 11 + a$, restricting to $A = F \setminus \{i, j\}$ at $Q' = Q|_A + d_{\{i, j\}}$ preserves $c$, nonpayment, and the common nonneighbor(s) of $O$ with $\PiPot_F(A) = H + 12 - Q_i - Q_j \le H$ while raising $o$'s charge to $a + 2 \ge 3$, contradicting our opening sentence applied to $(A, Q')$! Hence $\{o\} \cup (N_F(o) \setminus O)$ is a clique of size $10 - a \le 8$ (Theorem~\ref{thm:no_biplanar_k9}), forcing $a \ge 2$, which excludes $H = 12$ and forces $a = 2$ with a $7$-clique exterior at $H \le 13$.

For (ii), put $U = \{z, j, k, v, w\}$ ($\PiPot_F(U) = 20 + 5 - 6 = 19$) and suppose $H \le 17$. Choose minimal $X \subseteq V(F)$ containing $U$ with $h' := \PiPot_F(X) \le 17$ and $q = Q|_X + d_{F \setminus X}$ ($q \le 5$ on $X \setminus U$, $q \le 9$ on $U$). For every $y \in U$, $N_X(y) \setminus U$ is a clique with charges $\ge q_y$ (merging a nonedge suppressing at $\{y\}$ and releasing $U$ gives excess $\le 17 + 12 - 18 = 11$). Since $U \setminus \{j\}$ is a triangle with a leaf, Lemma~\ref{lem:residual_unit_leaf_potential}(i) gives $\PiPot_F \ge 16$ on supersets of $U \setminus \{j\}$, so $q_j \le 17 + 6 - 16 = 7$, and deleting $j$ exempting $k$ or $z$ ($17 + 6 - 16 = 7 \le 11$) forces $q_j = q_k =: a \ge q_z$, with $a \ge 2$ (Theorem~\ref{thm:no_biplanar_k9} on $\{j\} \cup (N_X(j) \setminus U)$ of size $10 - a$). Merging any $i \in N_X(j) \setminus (U \cup N_X(k))$ with $k$ suppressing at $\{j\}$ and releasing $U \setminus \{k\}$ gives excess $\le 17 + 12 - 2a - 16 \le 9$, impossible; thus $C := \{j, k\} \cup (N_X(j) \setminus U)$ is a clique of size $11 - a \le 8$ ($a \ge 3$). Since $X \setminus C \supseteq \{z, v, w\}$, $\frac{(11 - a)(a - 2)}{2} + \sum_{i \in C}(q_i - a) = h' - \PiPot_F(X \setminus C) \le 17 - 12 = 5$, forcing $a = 3$, $|C| = 8$, and $q|_C \le 4$. Every $i \in N_X(z) \setminus U$ ($\ge 4$ exist as $q_z \le 3, d_X(z) \ge 8$) sees $\{j, k, v, w\}$ (merging $\{i, j\}$ at $\{z\}$ and releasing $U \setminus \{j\}$ gives $17 + 12 - 3 - 16 = 10 \le 11$), so $N_X(z) \setminus U \subseteq C$, $d_{X \setminus C}(z) = 2$, and $\PiPot_F(X \setminus C) \le 17 - 4 = 13 \implies \PiPot_F((X \setminus C) \setminus \{z\}) \le 10 \implies X \setminus C = \{z, v, w\}$ ($|X| = 11$). Picking $i \in N_X(z) \setminus U \subseteq C$ ($d_X(i) \le 10, q_i \le 4 \implies c_i \le 4$), in $G_6 = X[U \cup \{i\}]$ both $i, z$ are complete to $\{j, k\} \sqcup \{v, w\}$ with $iz \in E(X)$, so (Definition~\ref{def:graph_polynomial}) $\coeff{x_j^1 x_k^2 x_v^1 x_w^2}{\GraphPoly_{G_6}} = \pm(x_i - x_z)(x_i^2 + x_i x_z + x_z^2)^2$ has $\coeff{x_i^4 x_z^1}{} = \pm(2 - 1) = \pm 1 \neq 0$, paying $c$ and contradicting nonpayment! The final sentence follows by merging $r, t$ from two such $W$-triangles suppressing at $\{u, z\}$ and releasing $u$ ($H = h + 6 - p_r - p_t \le 17$).
\end{proof}

\begin{lemma}[Charge thresholds on induced three-vertex residual unit paths]\label{lem:three_unit_path_charge_thresholds}
Let $(Y, p)$ be a least-order loaded failure inside $D$, and let $(F, Q)$ be a proper nonpaying induced restriction ($|F| \ge 4$, $0 \le Q \le p|_F + d_{Y \setminus F}$, $c = d_F + Q - 10 \ge 1$, $H = \PiPot_F(F)$) containing an induced $3$-vertex $c$-unit path $U = vyt$.
\begin{enumerate}[label=(\roman*)]
\item If $H \le 14$, then $Q_v = Q_y = Q_t = 0$ and every $w \in V(F) \setminus U$ satisfies $c_w \ge 1 + d_U(w)$ (so $U$ is an entire connected component of the $c$-units of $F$).
\item If $H \le 15$, then $Q_v \le 1$ and $Q_t \le 1$, and $Q_y \ge 2 \implies Q_v = Q_t = 0$.
\item If $H \le 16$ and neither $vy$ nor $yt$ lies in a $c$-unit triangle in $F$, then $\min(Q_v, Q_y) \le 1$ and $\min(Q_y, Q_t) \le 1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1}--\ref{lem:master_m3}. Assume $H \le 16$ (with neither $vy$ nor $yt$ in a $c$-unit triangle when $H = 16$), choose $X \subseteq V(F)$ ($|X| \ge 4$) of least order containing $U$ with $h' := \PiPot_F(X) \le H$, and put $q = Q|_X + d_{F \setminus X}$. Note $|X| \ge 5$: at $|X| = 4$ ($X = U \cup \{w\}$, $vt \notin E(F)$), $17 + c_w - d_U(w) = h' \le 16$ requires either $d_U(w) = 3, c_w = 1$ ($h' = 15$, paid diamond), $d_U(w) = 3, c_w = 2$ ($h' = 16$, paid diamond: $\coeff{x_v^1 x_t^1 x_y^1 x_w^2}{\GraphPoly_{\mathrm{diam}}} = \pm 1$, Definition~\ref{def:graph_polynomial}), or $d_U(w) = 2, c_w = 1$ ($h' = 16$, either a prohibited $c$-unit triangle on $vy$ or $yt$, or an induced $c$-unit $C_4$ paid by $\coeff{x_v^1 x_y^1 x_t^1 x_w^1}{\GraphPoly_{C_4}} = \pm 2$), all impossible. Hence $|X| \ge 5$, so $q \le h' - 6 \le 10$ on $X$ and $q \le 5$ on $X \setminus U$.

For any $j \in U$ and $i \in N_X(j) \setminus U$, $q_i \ge q_j$ (deleting $i$ exempting $\{j\}$ via Lemma~\ref{lem:master_m2} and releasing $U$ gives excess $\le h' + 6 - 12 \le 10$); for nonadjacent $i, k \in N_X(j) \setminus U$, merging $\{i, k\}$ suppressing at $\{j\}$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, caps sum $\ge 5 + 5 = 10$) and releasing $U$ gives excess $h' - 1 - q_i - q_k$ on $X \setminus (U \cup \{i, k\})$ and $\le h' + 12 - (H + 1) \le 11$ on proper subsets, forcing $q_i + q_k \le h' - 13$. Also, if $q_v < q_y$, deleting $v$ exempting $\{y\}$ and releasing $\{y, t\}$ gives excess $\le h' + 6 - q_v - 9$, forcing $h' - q_v \ge 15$ (and symmetrically $h' - q_t \ge 15$ if $q_t < q_y$).

Suppose ($h' \le 14, a := q_v \ge 1$), ($h' = 15, a := q_v \ge 2$), or ($h' = 16, q_y \ge 2, a := q_v \ge 2$ with neither path edge in a $c$-unit triangle). Observe that at $h' = 16$ under the triangle-free-edge hypothesis with $q_y \ge 2$, no $A \subseteq X$ ($|A| \ge 3$) containing $vy$ or $yt$ can have $\PiPot_F(A) = 12$: $|A| = 3$ would be a $c$-unit triangle on that edge, while $|A| \ge 4$ has charge $\ge 2$ at $y$ on that $c$-unit edge and cannot be a $c$-unit $K_8$ (which contains $c$-unit triangles on the edge), contradicting the excess-$12$ unit-edge bound proved in Lemma~\ref{lem:lower_neighbor_release}! Thus $a \le 16 + 6 - \PiPot_F(X \setminus \{v\}) \le 9$ even at $h' = 16$, so $C := N_X[v] \setminus \{y\}$ has size $\ell = 11 - a \ge 2$, all charges in $C \setminus \{v\}$ are $\ge a$ (hence $a \le 5$ and $q_i + q_k \ge 2a > h' - 13$ forbids nonedges in $C \setminus \{v\}$), and Theorem~\ref{thm:no_biplanar_k9} gives $a \in \{3, 4, 5\}$ ($\ell \le 8$), whence $q_y \le a$ ($h' - a \le 13 < 15$). Now $\frac{(11 - a)(a - 2)}{2} \le e_X(C) + q(C) - 6\ell = h' - \PiPot_F(X \setminus C)$: because $X \setminus C \supseteq \{y, t\}$ has $\PiPot_F \ge 12$ (and $\ge 13$ at $h' = 16$) whenever $|X \setminus C| \ge 3$, the base value ($4, 7, 9$ for $a = 3, 4, 5$) forces $|X \setminus C| = 2$ ($X \setminus C = \{y, t\}$, $n := |X| = 13 - a \in \{9, 10\}$)! Then $t \notin C$ misses $v$, so $q_t = 11 - d_X(t) \ge 13 - n = a \ge 3$ satisfies the exact same clique test ($q_t = a$), making both $v$ and $t$ complete to $X \setminus U$, while $q_y \le a = 13 - n$ gives $d_X(y) \ge n - 2$, so $y$ sees at least $n - 4$ vertices $w \in X \setminus U$; each such $w$ forms a diamond with $U$ forcing $c_w \ge 3$, giving $h' \ge \frac{n(11 - n)}{2} + 1 + 2(n - 4) \ge 18 > 16$, a contradiction! This proves (ii), (iii), and $q|_U \equiv 0$ ($Q|_U \equiv 0$, $N_F(U) \subseteq X$) at $H \le 14$.

Finally, at $H \le 14$, if some $w \in X \setminus U$ had $c_w \le d_U(w)$, pick a nonedge $\{i, k\} \subseteq N_X(v) \setminus (U \cup \{w\})$ ($|N_X(v) \setminus (U \cup \{w\})| \ge 9$, Theorem~\ref{thm:no_biplanar_k9}), merge $\{i, k\}$ suppressing at $\{v\}$, and release $U$ followed by $w$: every nonempty $S$ in the remainder has $X \setminus (S \cup \{i, k\}) \supseteq U \cup \{w\} \supsetneq U$ proper in $X$ ($\PiPot_F \ge H + 1$), giving excess $\le h' + 12 - (H + 1) \le 11$ and contradicting failure!
\end{proof}

\begin{lemma}[Two-mark deletion and second identification at a unit--double edge]\label{lem:unit_double_two_mark_deletion}
Let $(Y, p)$ be a least-order loaded failure inside $D$, let $xv \in E(Y)$ with $x \in L$ ($b_x = 1$) and $v \in W$ ($b_v = 2$), and let $B = \{r, s\} \subseteq N_Y(x) \cap N_Y(v)$ be two nonadjacent common neighbors of $x$ and $v$. Put $R = Y \setminus (\{x, v\} \cup B)$, $q = p|_R + d_B$, and $c = d_R + q - 10 = b|_R - d_{\{x, v\}}$. Then $p(B) \le 1$, and $(R, q)$ fails caps $10 - q$ with every proper induced restriction surviving, $c \ge 1$ nonpaying, and $H = \PiPot_R(R) = h + 2 - p(B) \in \{12, 13\}$. Moreover, if $de$ is a $c$-unit edge in $R$ and $d \in N_Y(r) \cup N_Y(s)$, then every neighbor $w \in N_R(d) \setminus \{e\}$ also lies in $N_Y(r) \cup N_Y(s)$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Theorem~\ref{thm:clique_merge_and_cyclic_omissions}. Merging $B = \{r, s\}$ into a variable $m$ suppressing one duplicate spoke at each of $\{x, v\}$ (Lemma~\ref{lem:master_m3}), releasing $x$ (demand $0$) then $v$ (demand $0$) via Lemma~\ref{lem:master_m1}, and extracting $\coeff{m^0}{}$ yields failure on $R$ at $q = p|_R + d_B \le 7$ and $c = b|_R - d_{\{x, v\}}$. Since $\DelPot(\{x, v\}) = 10$, proper subsets $Z \subsetneq V(R)$ have excess $h + 12 - p(B) - \DelPot(V(Y) \setminus (Z \cup B)) \le 11 + 12 - 12 = 11$, so all proper restrictions survive, $c \ge 1$ is nonpaying, $\PiPot_R \ge 5, 9, 12$ on sizes $1, 2, \ge 3$, and $12 \le H = h + 2 - p(B) \le 13$, giving $p(B) \le 1$.

Now let $de$ be a $c$-unit edge in $R$ with $d \in N_Y(r) \cup N_Y(s)$, and suppose some $w \in N_R(d) \setminus \{e\}$ misses both $r$ and $s$. Before setting the merged variable $m$ of $B$ to $0$ (after releasing $x$ and $v$), $m$ has cap $a_m \ge 10 - p(B) \ge 9$, is nonadjacent to $w$ ($a_w = 10 - p_w \ge 5$), and shares $d$ ($a_d \le 10$) with $w$ ($a_m + a_w - a_d \ge 4 \ge 0$). Applying two-stage merger (Lemma~\ref{lem:master_m3}) to $\{m, w\}$ suppressing one duplicate spoke at $\{d\}$ reduces $d$'s residual demand from $1$ to $0$; releasing $d$ then $e$ at full degrees and extracting constant merged power leaves failure on $R \setminus \{w, d, e\}$ at $q + d_w \le 8$, where every nonempty $Z$ has excess $H + 6 - q_w - \PiPot_R(R \setminus (Z \cup \{w\})) \le 13 + 6 - 9 = 10 \le 11$ ($R \setminus (Z \cup \{w\}) \supseteq \{d, e\}$), contradicting failure by Lemma~\ref{lem:master_m1}!
\end{proof}

\subsection{Classification of Double Components Around a Unit}

\begin{lemma}[Six-site fan propagation along five consecutive double neighbors]\label{lem:five_double_fan_propagation}
Let $(Y, p)$ be a least-order loaded failure inside $D$, let $u \in L$ be a unit, put $X = N_Y(u) \cap W$, and let $z \in N_Y(u) \cap T$ ($b_z \ge 3$).
\begin{enumerate}[label=(\roman*)]
\item In any common-pair restriction $R = Y \setminus (\{u, v\} \cup B)$ ($v \in X$, $B \subseteq N_Y(u) \cap N_Y(v)$ nonadjacent, $E \subseteq N_Y(u) \cap N_Y(v) \cap \bigcap_{r \in B} N_Y(r)$ with $|E| \le 1$, $q = p|_R + d_B - 1_E$, $c = b|_R - d_{\{u, v\}} - 1_E \ge 1$ nonpaying, $H = \PiPot_R(R) \in \{12, 13 - |E|\}$), if $U$ is an induced $3$-vertex $c$-unit path in $R$, then $H \neq 12$, and at $H = 13$ neither endpoint $y$ of $U$ satisfies $q_y \in \{1, 2\}$.
\item If $v_1, v_2, v_3, v_4, v_5 \in X$ form a simple path in $Y[X]$ in that order and $z$ is adjacent to at least one of $\{v_1, \dots, v_5\}$, then $z$ is complete to $\{v_1, \dots, v_5\}$, and every connected component of $Y[X]$ other than the one containing $\{v_1, \dots, v_5\}$ is a clique of order at most $3$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, and Lemmas~\ref{lem:master_m1}--\ref{lem:master_m3}.
For (i), the validity of $(R, q)$ is reduction (a) of Lemma~\ref{lem:double_neighborhood_link_bounds}. If $H = 12$ and $U = y w_0 y'$ is an induced $c$-unit $P_3$, choose minimal $S \subseteq V(R)$ containing $U$ with $\PiPot_R(S) = 12$ ($|S| \ge 8$, $Q = q|_S + d_{R \setminus S} \le 5$ off $U$); applying Lemma~\ref{lem:master_m2} on row $(0, 1, 1)$ ($12 + 12 - 13 = 11$, caps sum $\ge 5 + 5 = 10$) makes $\{y\} \cup (N_S(y) \setminus \{w_0\})$ a clique of size $11 - Q_y \le 8$ (Theorem~\ref{thm:no_biplanar_k9}, so $Q_y \ge 3$) with excess $\ge \frac{(11 - Q_y)(Q_y - 2)}{2} \ge 4 > 12 - \PiPot_R(\{w_0, y'\}) = 3$, impossible. At $H = 13$, $q_y \in \{1, 2\}$ on $S_0 := \{y\} \cup (N_R(y) \setminus \{w_0\})$ violates $e_R(S_0) + q(S_0) - 6|S_0| \le 13 - 9 = 4$ by the exact nonedge-endpoint count in Lemma~\ref{lem:double_neighborhood_link_bounds} ($4m + 1 - \binom{m}{2} \ge 5 > 4$ at $q_y = 2$, and $-5 + 5m - \binom{m}{2} + \binom{j}{2} - j + \mathbf{1}_{j > 0} \ge 4$ at $q_y = 1$).

For (ii), Lemmas~\ref{lem:double_neighborhood_link_bounds} and~\ref{lem:unit_double_neighbors_clique_le_three} imply $\{v_1, \dots, v_5\}$ is an entire component of $Y[X]$, with only $v_5 v_1$ optional. At any $v \in \{v_1, \dots, v_5\}$ having two $X$-neighbors, if $z$ sees $v$ then $z$ sees both $X$-neighbors of $v$ (otherwise $z$ and a missed $X$-neighbor form a nonedge $B$ at $uv$ leaving the other $X$-neighbor as an extra common double in $X \setminus B$, forbidden by reduction (a) of Lemma~\ref{lem:double_neighborhood_link_bounds}). Hence if $z$ sees any interior vertex (or an endpoint when $v_5 v_1 \in E(Y)$), $z$ sees all five. If $z$ sees $v_1$ and misses $v_2$ ($v_5 v_1 \notin E(Y)$), applying reduction (a) at $v = v_1$, $B = \{z, v_2\}$, $E = \emptyset$ leaves $v_3$--$v_4$--$v_5$ as an induced $c$-unit $P_3$ at $H \le 13$ with $q_{v_3} = p_{v_3} + 1 \in \{1, 2\}$ (since $p_{v_3} + p_{v_5} \le 1$ by reduction (a) at $v_4$), contradicting (i)! Thus $z$ is complete to $\{v_1, \dots, v_5\}$. Now applying reduction (a) at $v = v_2$, $B = \{v_1, v_3\}$, and $E = \{z\}$ yields $H = 12$, where every other component of $Y[X]$ consists of $c$-units and is therefore induced-$P_3$-free by (i), hence a clique of size at most $3$ by Lemma~\ref{lem:unit_double_neighbors_clique_le_three}.
\end{proof}

\begin{lemma}[Three-deletion triangle squeeze at an isolated unit]\label{lem:three_deletion_triangle_squeeze}
Let $(Y, p)$ be a least-order loaded failure inside $D$, let $u \in L$ be an isolated unit, and put $X = N_Y(u) \cap W$.
\begin{enumerate}[label=(\roman*)]
\item Let $U \subseteq V(Y)$ ($|U| \ge 4$) contain $u, y, w$ with $y, w \in X$ and $yw \in E(Y)$ such that $\GraphPoly_{Y[U]}$ admits a nonzero row at exponents $0$ on $u$, $1$ on $y$, and $\ge b$ on $U \setminus \{u, y\}$. Let $a \in (N_Y(u) \cap N_Y(y)) \setminus U$ satisfy $p_a = 0$, and let $r \in N_Y(u) \setminus (U \cup \{a\})$ and $s \in N_Y(y) \setminus (U \cup \{a\})$ be distinct vertices both nonadjacent to $a$. Then $U \setminus \{u\}$ is a triangle in $X$. (Similarly, deleting $r$ then $a$ exempting $\{u, y\}$ alone excludes any $|U| \ge 3$ admitting such a row.)
\item If $p_u = 0$, $|X| \ge 10$, and every vertex of $W$ has at most $1$ neighbor in $T$, then every induced $4$-vertex path in $Y[X]$ has endpoint loads $1$ and internal loads $0$ (and $Y[X]$ has no $C_5$ component).
\end{enumerate}
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1} and~\ref{lem:master_m2}.
For (i), delete $r$ then $s$ (charging all remaining neighbors), and then delete $a$ exempting the clique $\{u, y\}$ ($a$ missed $r, s$ so still has load $0$, while $u$ gained charge from $r$ and $y$ gained charge from $s$). Since the given row on $U$ meets the reduced demands $b - 1_{\{u, y\}}$, reversal (Lemma~\ref{lem:master_m1}) forces $Y \setminus (U \cup \{r, s, a\})$ to fail at $p + d_{\{r, s, a\}} \le 8$. By Lemma~\ref{lem:master_m1}, a budget-violating set $Z$ has complement $A := V(Y) \setminus (Z \cup \{r, s, a\}) \supseteq U$ satisfying $\DelPot(A) \le h + 18 - 12 \le 17$ (and with two deletions $\{r, a\}$ on $|U| \ge 3$, $\DelPot(A) \le h + 12 - 12 \le 11$, an immediate contradiction!). Because $u$ is isolated in $Y[L]$, $F := A \setminus \{u\} \supseteq U \setminus \{u\}$ ($|F| \ge 3$) at $Q = p|_F + d_{Y \setminus A}$ has $c = b|_F - d_u \ge 1$ and is nonpaying (adjoining $u$ at exponent $0$ yields a row on $A$ short only at $u$ with exterior nonedge $\{r, a\}$, contradicting Theorem~\ref{thm:short_clique_boundary}). Hence $12 \le \PiPot_F(F) = \DelPot(A) - 5 \le 12 \implies \PiPot_F(F) = 12$. Here $yw$ is a $c$-unit edge in $F$ with $Q_y \ge 2$ (from $a, s \notin A$). Moreover $F$ cannot be an $8$-clique of $c$-units: every $c$-unit of $F$ lies in $X$ (at most $3$ in a clique by Lemma~\ref{lem:unit_double_neighbors_clique_le_three}) or in $L$ (at most $2$ in a clique by Theorem~\ref{thm:unit_sites_matching}). Thus the excess-$12$ unit-edge charge bound proved in Lemma~\ref{lem:lower_neighbor_release} forbids $|F| \ge 4$! Consequently $|F| = 3$, forcing $F = U \setminus \{u\}$ and $\PiPot_F(F) = 12$, so $U \setminus \{u\}$ is a triangle of $c$-units (hence in $X$).

For (ii), suppose $v_1$--$v_2$--$v_3$--$v_4$ is an induced $4$-path in $Y[X]$ with $p_{v_1} = 0$. Picking $r \in X$ outside the component of $\{v_1, \dots, v_4\}$ (Lemma~\ref{lem:double_neighborhood_link_bounds}), the two-deletion remark of (i) gives $p_{v_2} = 0$ (using $a = v_1$ on $U = \{u, v_2, v_3\}$) and $p_{v_3} = 0$ (using $a = v_2$ on $U = \{u, v_3, v_4\}$), and (i) on $U = \{u, v_2, v_3, v_4\}$ ($a = v_1$) forces $A_2 := N_Y(v_2) \setminus \{u, v_1, v_3\}$ ($|A_2| = 9$) to be complete to $v_1$. Reduction (a) of Lemma~\ref{lem:double_neighborhood_link_bounds} at $u v_2$ with $\{v_1, v_3\}$ shows $A_2 \cap (L \cup X) = \emptyset$, so $\ge 8$ vertices of $A_2$ lie in $W \setminus X$, and each $t \in A_2 \cap W$ misses $v_3$ (else on $G_5 = Y[\{u, v_1, v_2, v_3, t\}]$, Definition~\ref{def:graph_polynomial} gives $\coeff{x_u^0 x_{v_1}^2 x_{v_2}^2 x_{v_3}^2 x_t^2}{\GraphPoly_{G_5}} = \pm 1 \neq 0$, $1$-short at $u$, forcing $K_9$ by Theorem~\ref{thm:short_clique_boundary} and Theorem~\ref{thm:no_biplanar_k9}). Choosing distinct $t, s \in A_2 \cap W$ in (i) on $U = \{u, v_2, v_1, t\}$ ($a = v_3$, row $(0, 1, 2, 2)$) forces $t \in X$, a contradiction! Symmetry gives $p_{v_4} \ge 1$, and $p_{v_1} + p_{v_3} \le 1$, $p_{v_2} + p_{v_4} \le 1$ force loads $(1, 0, 0, 1)$ (which also excludes $C_5$).
\end{proof}

\begin{lemma}[Double neighbors of a unit induce only small cliques and short paths]\label{lem:unit_double_neighbors_small_components}
Let $(Y, p)$ be a least-order loaded failure inside $D$.
\begin{enumerate}[label=(\roman*)]
\item No two nonadjacent load-zero vertices $r_1, r_2 \in V(Y)$ ($p_{r_1} = p_{r_2} = 0$) can have four common neighbors $K_1 \sqcup K_2 \subseteq N_Y(r_1) \cap N_Y(r_2)$ such that $K_1$ and $K_2$ are cliques and $K_1$ contains an adjacent pair $\{u, v\}$ with $u \in L, v \in W$.
\item No unit $u \in L$ has a $6$-cycle $(z, v_1, v_2, v_3, v_4, v_5)$ in $N_Y(u)$ with $z \in T$ and $v_1, \dots, v_5 \in W$ (even if chords are present).
\item For every unit $u \in L$, every connected component of $Y[N_Y(u) \cap W]$ is either a clique of order at most $3$ or an induced path on $3$ or $4$ vertices.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1} and~\ref{lem:master_m2}.
For (i), suppose nonadjacent $r_1, r_2$ ($p_{r_1} = p_{r_2} = 0$, cap $10$) are complete to $K_1 \sqcup K_2$ ($|K_1 \sqcup K_2| = 4$, cliques $K_1 \supseteq \{u, v\}$ and $K_2$). Delete the independent equal-cap pair $\{r_1, r_2\}$ via mutually backed clique omissions (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemma~\ref{lem:master_m2}), letting $r_1$ omit $K_1$ (backed by $r_2$) and $r_2$ omit $K_2$ (backed by $r_1$), and then release $u$ (demand $1 - 1 = 0$) followed by $v$ (demand $2 - 1 - 1 = 0$). Writing $\{z, t\} = (K_1 \sqcup K_2) \setminus \{u, v\}$, $R = Y \setminus \{u, v, r_1, r_2\}$ fails at $q = p|_R + d_{\{r_1, r_2\}} - 1_{\{z, t\}} \le 7$, whereas every nonempty $Z \subseteq V(R)$ has excess $h + 12 - \DelPot(V(Y) \setminus (Z \cup \{r_1, r_2\})) - |Z \cap \{z, t\}|$, which is $\le 11 + 12 - 12 = 11$ for $Z \subsetneq V(R)$ and $h + 12 - \DelPot(\{u, v\}) - 2 = h \le 11$ for $Z = V(R)$, contradicting failure!

For (ii), suppose $(z, v_1, v_2, v_3, v_4, v_5)$ is a $6$-cycle in $N_Y(u)$ with $z \in T$ and $v_1, \dots, v_5 \in X := N_Y(u) \cap W$. By Lemma~\ref{lem:double_neighborhood_link_bounds}, $u$ is isolated in $Y[L]$ and $\{v_1, \dots, v_5\}$ is a whole component of $Y[X]$ ($v_5 v_1$ optional), and by Lemma~\ref{lem:five_double_fan_propagation}(ii), $z$ is complete to $\{v_1, \dots, v_5\}$. Applying reduction (a) of Lemma~\ref{lem:double_neighborhood_link_bounds} at each internal $v \in \{v_2, v_3, v_4\}$ with $B = \{v_{-}, v_{+}\}, E = \{z\}$ gives $12 \le H = h + 1 - p(B) \le 12 - p(B)$, forcing $p_{v_1} = \dots = p_{v_5} = 0$, and then $p_u = 0$ (else Lemma~\ref{lem:lower_neighbor_release}(ii) at $v_1$ forbids the induced $c$-unit $P_3$ $v_2$--$v_3$--$v_4$). Among the $6$ vertices of $N_Y(u) \setminus \{v_1, \dots, v_5\}$, those touching $\{v_1, \dots, v_5\}$ are complete to $\{v_1, \dots, v_5\}$ (Lemma~\ref{lem:five_double_fan_propagation}(ii)) and form a clique (reduction (a) at $u v_3$), of size at most $5$ (Theorem~\ref{thm:no_biplanar_k9} with $\{u, v_2, v_3\}$), furnishing $r \in N_Y(u)$ missing $\{v_1, \dots, v_5\}$. Applying Lemma~\ref{lem:three_deletion_triangle_squeeze}(i) on $U = \{u, v_3, v_4, v_5\}$ (row $(0, 1, 2, 2)$, $a = v_2$) and its reverse proves $A_3 := N_Y(v_3) \setminus \{u, v_2, v_4\}$ ($|A_3| = 9$, $z \in A_3$) is complete to $\{v_2, v_4\}$! Picking any $t \in A_3 \setminus \{z\}$ gives nonadjacent load-$0$ vertices $\{v_2, v_4\}$ complete to cliques $K_1 = \{u, v_3, z\}$ and $K_2 = \{t\}$, contradicting (i)!

For (iii), suppose first that $v_1, v_2, v_3, v_4, v_5$ form a $5$-path in $Y[X]$ (a whole component with $v_5 v_1$ optional, $u$ isolated in $Y[L]$ by Lemmas~\ref{lem:double_neighborhood_link_bounds} and~\ref{lem:unit_double_neighbors_clique_le_three}). No vertex of $N_Y(u) \setminus \{v_1, \dots, v_5\}$ touches $\{v_1, \dots, v_5\}$ (else it lies in $T$, is complete to $\{v_1, \dots, v_5\}$ by Lemma~\ref{lem:five_double_fan_propagation}(ii), and creates the hexagonal rim excluded in (ii)!), so fix $r \in N_Y(u) \setminus \{v_1, \dots, v_5\}$ ($d_Y(u) \ge 6$). By reduction (a) at $u v_3$, $p_{v_2} + p_{v_4} \le 1$; reverse so $p_{v_2} = 0$. Then $p_u = 0$ (Lemma~\ref{lem:lower_neighbor_release}(ii) at $v_2$ forbids $c$-unit $P_3$ $v_3$--$v_4$--$v_5$), $p_{v_3} = p_{v_4} = 0$ (the two-deletion remark of Lemma~\ref{lem:three_deletion_triangle_squeeze}(i) with $\{r, v_2\}$ and $\{r, v_3\}$), and $p_{v_1} = p_{v_5} = 0$ (if $p_{v_1} > 0$, mutually backed deletion via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} of load-$0$ $\{v_2, v_4\}$ letting $v_4$ omit $\{u, v_3\}$ and $v_2$ omit strictly heavier $\{v_1\}$, releasing $u, v_3$, gives proper survival on $Y \setminus \{u, v_2, v_3, v_4\}$ by $h + 12 - 12 \le 11$ while $v_1$ drops to demand $0$, impossible!). Next, Lemma~\ref{lem:three_deletion_triangle_squeeze}(i) with $r$ (on $\{u, v_3, v_4, v_5\}$ at $a = v_2$, its reverse, and $\{u, v_2, v_3, v_4\}$ at $a = v_1$, its reverse) shows $A := N_Y(v_3) \setminus \{u, v_2, v_4\}$ ($|A| = 9$) is complete to $\{v_1, \dots, v_5\}$, and $A$ is an independent set by (i) applied to $\{v_2, v_4\}$ with $K_1 = \{u, v_3\}$ and $K_2 = \{t_1, t_2\}$! Fix $t \in A$, delete load-$0$ $\{v_1, v_3\}$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} ($v_1$ omitting $\{u\}$, $v_3$ omitting $\{v_2, t\}$), and release $u, v_2$: $F = Y \setminus \{u, v_1, v_2, v_3\}$ at $q = p + d_{\{v_1, v_3\}} - 1_t \le 7$ has proper survival ($h + 12 - 12 \le 11$) and $H = h + 12 - 10 - 1 = 12$ ($c \ge 1$ nonpaying, $|F| \ge 11$), where $v_4 v_5$ is a $c$-unit edge with $q_{v_4} = 1$, and every $j \in A \setminus \{t\}$ ($8$ independent neighbors of $v_4$) satisfies $2 \le q_j \le 5$ ($\PiPot_F(F \setminus \{j\}) = 18 - q_j \ge 12$, with equality $12$ raising $v_4$'s charge to $2$ on $v_4 v_5$ in $|F \setminus \{j\}| \ge 10$, impossible by the excess-$12$ edge bound!). Taking any $I = \{j_1, j_2\} \subseteq A \setminus \{t\}$ in Lemma~\ref{lem:master_m2} on edge $v_4 v_5$ ($12 + 12 - 4 - 9 = 11$) forces $q(I) \ge 11 + q_{v_4} = 12 > 10 \ge q(I)$, a contradiction!

Finally, suppose $Y[X]$ has an induced $4$-cycle component $(v_1, v_2, v_3, v_4)$. By reduction (a) at opposite pairs, $p_{v_1} \le 1$, so $d_Y(v_1) = 12 - p_{v_1} \ge 11$ leaves $\ge 8$ neighbors of $v_1$ outside $W_4 := \{u, v_1, v_2, v_3, v_4\}$. On the $4$-wheel $Y[W_4]$ (Definition~\ref{def:graph_polynomial}), choosing $x_u^1$ selects one spoke $u v_k$ at $x_u$ and sends the other three to $-x_{v_j}$; for target $x_{v_1}^1 x_{v_2}^2 x_{v_3}^2 x_{v_4}^2$, the rim $4$-cycle needs indegrees $(1, 1, 1, 1)$ at $k = 1$ ($+1 + 1 = 2$ cyclic orientations), $(0, 2, 1, 1)$ at $k = 2$ ($-1$), $(0, 1, 2, 1)$ at $k = 3$ ($-1$, flipping two rim arcs), and $(0, 1, 1, 2)$ at $k = 4$ ($-1$), giving $\coeff{x_u^1 x_{v_1}^1 x_{v_2}^2 x_{v_3}^2 x_{v_4}^2}{\GraphPoly_{Y[W_4]}} = \pm(2 - 1 - 1 - 1) = \mp 1 \neq 0$! Because this row is $1$-short only at $v_1$, Theorem~\ref{thm:short_clique_boundary} forces $\ge 8$ exterior neighbors of $v_1$ into a clique, yielding $K_9$ with $v_1$ and contradicting Theorem~\ref{thm:no_biplanar_k9}. Combined with Lemmas~\ref{lem:double_neighborhood_link_bounds} and~\ref{lem:unit_double_neighbors_clique_le_three}, (iii) follows.
\end{proof}

\subsection{Residual Unit Structure at Excess Twelve to Fifteen and Flank Privacy}

\begin{lemma}[Disjoint residual unit cliques and independent unit neighbors of doubles at excess twelve]\label{lem:excess_twelve_unit_cliques_and_double_indep}
Let $(Y, p)$ be a least-order loaded failure inside $D$, and let $(R, q)$ be a proper nonpaying induced restriction ($0 \le q \le d_D - d_R$, $c = d_R + q - 10 \ge 1$ nonpaying, $\PiPot_R(R) = 12$). Then the $c$-units of $R$ induce a disjoint union of cliques, and for every $c$-double $w \in V(R)$ ($c_w = 2$), the $c$-unit neighbors of $w$ in $R$ form an independent set.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1} and~\ref{lem:master_m2}. Both forbidden configurations $U \subseteq V(R)$ --- an induced $3$-vertex $c$-unit path and a triangle of two $c$-units plus one $c$-double $w$ --- satisfy $\PiPot_R(U) = 13 > 12 = \PiPot_R(R)$. Choose $F \subseteq V(R)$ of least order containing $U$ with $\PiPot_R(F) = 12$, and put $Q = q|_F + d_{R \setminus F}$. Because $U$ is not a clique of $c$-units, $12 = \PiPot_R(F) > \frac{|F|(11 - |F|)}{2}$ forces $|F| \ge 9$, $Q \le 6$ on $F$, $Q \le 5$ on $F \setminus U$, and shows $F$ is not a $c$-unit $K_8$; hence the excess-$12$ unit-edge charge bound (proved in Lemma~\ref{lem:lower_neighbor_release}) gives $Q_t \le 1$ at the middle vertex $t$ of the $P_3$ or at either $c$-unit $t$ of the $(1, 1, 2)$-triangle $U$. Using row $(1, 0, 1)$ on $P_3$ or Vandermonde $(0, 1, 2)$ on the $(1, 1, 2)$-triangle ($1$-short at $t$), every nonedge $I \subseteq N_F(t) \setminus U$ passes $12 + 12 - Q(I) - \PiPot_R(A) \le 24 - 13 = 11$ ($A \supsetneq U$ proper in $F$) and would require $Q(I) \ge 11 + Q_t \ge 11 > 10 \ge Q(I)$ by Lemma~\ref{lem:master_m2}, impossible. Thus $\{t\} \cup (N_F(t) \setminus U)$ is a clique of size $1 + (11 - Q_t - 2) = 10 - Q_t \ge 9$, contradicting Theorem~\ref{thm:no_biplanar_k9}.
\end{proof}

\begin{lemma}[Charges vanish to distance two from a non-$K_8$ tight unit triangle]\label{lem:tight_unit_triangle_zero_charge_distance_two}
Let $(Y, p)$ be a least-order loaded failure inside $D$, and let $(R, q)$ be a proper nonpaying induced restriction ($|R| \ge 9$, $0 \le q \le p|_R + d_{Y \setminus R}$, $c = d_R + q - 10 \ge 1$ nonpaying, $\PiPot_R(R) = 12$). If $U \subseteq V(R)$ is a $c$-unit triangle that is contained in no $8$-clique of $c$-units in $R$, then $q|_U \equiv 0$, and every $y \in V(R) \setminus U$ adjacent to $U$ satisfies $q_y = 0$, $c_y \ge 1 + d_U(y)$, and $q_z = 0$ for every $z \in N_R(y)$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, and Lemmas~\ref{lem:master_m1} and~\ref{lem:master_m2}.
First we verify the $15$-line tight-triangle vanishing $Q|_U \equiv 0$ and $Q|_{N_A(U) \setminus U} \equiv 0$ on an inclusion-minimal $A \subseteq V(R)$ of size $|A| \ge 4$ containing $U$ with $\PiPot_R(A) = 12$ and $Q = q|_A + d_{R \setminus A}$. Because $U$ lies in no $8$-clique of $c$-units, $\frac{|A|(11 - |A|)}{2} \le 12$ forces $|A| \ge 9$, $Q \le 6$ on $A$, $Q \le 5$ on $A \setminus U$, and $Q|_U \le 1$ (by the excess-$12$ unit-edge bound of Lemma~\ref{lem:lower_neighbor_release}). For each $u \in U$ and $S := N_A(u) \setminus U$ ($|S| = 9 - Q_u \ge 8$), Lemma~\ref{lem:master_m2} on Vandermonde $(0, 1, 2)$ of $U$ forces $Q_r + Q_s = 0$ on every nonedge $\{r, s\} \subseteq S$ (if $Q_r + Q_s \ge 1$, then $12 + 12 - 1 - 12 = 11$ would require $Q_r + Q_s \ge 11 > 10$); Theorem~\ref{thm:no_biplanar_k9} furnishes a nonedge $\{r, s\} \subseteq S$ ($Q_r = Q_s = 0$), and singleton comparison gives $0 = Q_r \ge Q_u \implies Q|_U \equiv 0$, whence $q|_U \equiv 0$, $N_R(U) \subseteq A$, and $|S| = 9$.

Next, for any nonedge $\{r, s\} \subseteq S$ ($Q_r = Q_s = 0$), delete $r$ (no exemptions) then $s$ exempting $\{u\}$ (plus any extra legal clique exemptions $k$ outside $U$, Lemma~\ref{lem:master_m2}) and release $U$ starting at $u$. On $M := A \setminus (U \cup \{r, s\})$, proper subsets $Z \subsetneq M$ have excess $24 - \PiPot_R(A \setminus (Z \cup \{r, s\})) - k(Z) \le 24 - 13 = 11$ by minimality of $A$, while $M$ itself has excess $24 - \PiPot_R(U) - k(M) = 12 - k(M)$, forcing $k(M) = 0$ (zero extra exemptions at either step!) and $c_v - d_U(v) \ge 1$ for all $v \in M$.

Now fix any $y \in S$. By Theorem~\ref{thm:no_biplanar_k9} on $\{u\} \cup (S \setminus \{y\})$ ($9$ vertices), $S \setminus \{y\}$ contains a nonedge $\{r, s\}$, putting $y \in M$ and proving $c_y \ge 1 + d_U(y)$. Moreover $y$ cannot see both $r$ and $s$: if $Q_y > 0$, $\{y\}$ could be exempted at $r$ ($k_y = 1$); if $Q_y = 0$ and $yr, ys \in E(R)$, then after deleting $r$ both $u$ and $y$ have load $1$ with $uy \in E(R)$, allowing $\{u, y\}$ to be exempted at $s$ ($k_y = 1$), contradiction! Thus $y$ misses some $t \in S$, so $\{y, t\} \subseteq S$ is a nonedge and therefore $Q_y = Q_t = 0$ (giving $q_y = 0$ and $N_R(y) \subseteq A$). Running the two-deletion procedure on $(y, t)$ with $y$ deleted first, every $z \in N_A(y) \setminus U$ lies in $M$ ($z \neq t$ as $yt \notin E(R)$), so $Q_z > 0$ would permit $\{z\}$ to be exempted at step $1$, contradicting $k(M) = 0$! Hence $Q_z = 0$ (and $q_z = 0$) for every $z \in N_R(y)$.
\end{proof}

\begin{lemma}[No eight-clique of residual units at excess thirteen and excess-twelve classification]\label{lem:excess_thirteen_no_unit_k8_and_edge_charge}
Let $(Y, p)$ be a least-order loaded failure inside $D$, and let $(R, q)$ be a proper nonpaying induced restriction ($|R| \ge 9$, $0 \le q \le p|_R + d_{Y \setminus R}$, $c = d_R + q - 10 \ge 1$ nonpaying, $H = \PiPot_R(R) \le 13$). Then:
\begin{enumerate}[label=(\roman*)]
\item $R$ contains no $8$-clique of $c$-units.
\item When $H = 12$: the $c$-unit components of $R$ are isolated vertices, single edges, and triangles; every endpoint of a $c$-unit edge has $q \le 1$; every vertex at distance at most $2$ in $R$ from a $c$-unit triangle $U$ has $q = 0$; and every $y \in V(R) \setminus U$ satisfies $c_y \ge 1 + d_U(y)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1} and~\ref{lem:master_m2}.
For (i), suppose $C \subset V(R)$ is an $8$-clique of $c$-units ($\PiPot_R(C) = 12$, $|V(R) \setminus C| \ge 1 \implies \PiPot_R(R \setminus C) \ge 5$). Because $H \le 13 < 12 + 5$, some cut edge $us \in E_R(C, V(R) \setminus C)$ ($u \in C, s \in V(R) \setminus C$) exists, and Theorem~\ref{thm:no_biplanar_k9} on $C \cup \{s\}$ furnishes $r \in C \setminus \{u\}$ nonadjacent to $s$. Here $q \le 7$, and singleton comparisons on edges of $C$ ($13 + 6 - 9 = 10 \le 11$) equate all charges $q|_C \equiv \alpha$. Delete $s$ (charging all) then $r$ exempting $\{u\}$ ($r$ missed $s$ so stayed at $\alpha$, while $u$ rose to $\alpha + 1$), and release $u$ followed by $C \setminus \{u, r\}$ at full degrees, leaving failure on $R \setminus (C \cup \{s\})$ at $q + d_{\{r, s\}} \le 9$. Every nonempty $G \subseteq V(R) \setminus (C \cup \{s\})$ has $A := V(R) \setminus (G \cup \{r, s\}) \supseteq C \setminus \{r\}$ ($|A| \ge 7$), and adjoining $r$ gives $12 \le \PiPot_R(A \cup \{r\}) = \PiPot_R(A) + 4 + 1 - d_A(r) \le \PiPot_R(A) - 2 \implies \PiPot_R(A) \ge 14$, bounding excess on $G$ by $13 + 12 - 14 = 11$ and contradicting failure!

For (ii), at $H = 12$, Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep} shows $c$-unit components are cliques; by (i), no $c$-unit $K_8$ exists in $R$, so Lemma~\ref{lem:tight_unit_triangle_zero_charge_distance_two} applies to every $c$-unit triangle $U \subseteq V(R)$, giving $q = 0$ within distance $2$ of $U$ and $c_y \ge 1 + d_U(y)$ for all $y \in V(R) \setminus U$ (which forbids any $4$th $c$-unit adjacent to $U$, bounding clique size by $3$), while the excess-$12$ unit-edge bound (proved in Lemma~\ref{lem:lower_neighbor_release}) gives $q \le 1$ on every $c$-unit edge.
\end{proof}

\begin{lemma}[Residual unit components have order at most three through excess thirteen]\label{lem:excess_thirteen_unit_component_le_three}
Let $(Y, p)$ be a least-order loaded failure inside $D$, and let $(R, q)$ be a proper nonpaying induced restriction ($|R| \ge 9$, $0 \le q \le p|_R + d_{Y \setminus R}$, $c = d_R + q - 10 \ge 1$ nonpaying, $H = \PiPot_R(R) \le 13$). Then every connected component of the $c$-units of $R$ has order at most $3$, and no $8$-clique in $R$ consists of seven $c$-units and one $c$-double.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1}, \ref{lem:master_m2}, and~\ref{lem:excess_twelve_unit_cliques_and_double_indep}.
First suppose $K = C_7 \cup \{w\} \subset V(R)$ is an $8$-clique with $c|_{C_7} \equiv 1$ and $c_w = 2$ ($\PiPot_R(K) = 13$). Since $|R| \ge 9$, $e_R(K, V(R) \setminus K) \ge \PiPot_R(K) + \PiPot_R(R \setminus K) - H \ge 13 + 5 - 13 = 5$. Singleton comparisons on edges of $C_7$ and on triangles $\{w, u_1, u_2\}$ with Vandermonde $(0, 1, 2)$ ($13 + 6 - 12 = 7 \le 11$) equate all $8$ charges on $K$ to a single value $\alpha$. We cannot have $e_R(C_7, V(R) \setminus K) = 0$ (else $d_R|_{C_7} = 7 \implies \alpha = 4 \implies d_R(w) = 12 - 4 = 8 \implies e_R(K, V(R) \setminus K) \le 1 < 5$); hence some $u \in C_7$ sees $s \in V(R) \setminus K$, and Theorem~\ref{thm:no_biplanar_k9} on $K \cup \{s\}$ furnishes $r \in K \setminus \{u\}$ missing $s$. Deleting $s$ (charging all) then $r$ exempting $\{u\}$ and releasing $K \setminus \{r\}$ ($w$ loses $\ge 6$ neighbors in $C_7$ against $c_w = 2$) leaves $R \setminus (K \cup \{s\})$ at $q + d_{\{r, s\}} \le 9$. Every nonempty $G$ in the remainder has $A := V(R) \setminus (G \cup \{r, s\}) \supseteq K \setminus \{r\}$ satisfying $\PiPot_R(A) = \PiPot_R(A \cup \{r\}) + d_A(r) - (4 + c_r) \ge 14$ (if $r \in C_7$, $\PiPot_R(A \cup \{r\}) \ge 12$ and $4 + c_r = 5$ give $12 + 7 - 5 = 14$; if $r = w$, $A \cup \{w\} \supseteq K$ is not a $c$-unit $K_8$ by Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}(i), so $\PiPot_R(A \cup \{w\}) \ge 13$ and $4 + c_w = 6$ give $13 + 7 - 6 = 14$), bounding excess on $G$ by $13 + 12 - 14 = 11$, contradiction!

Now suppose $U \subseteq V(R)$ is a connected $4$-vertex set of $c$-units ($\PiPot_R(U) \ge 14$), and choose minimal $F \subseteq V(R)$ containing $U$ with $H' := \PiPot_R(F) \le 13$ and $Q = q|_F + d_{R \setminus F}$. Because $\PiPot_R(F) \le 13$, $|F| \ge 8$, and $|F| = 8$ would force $F$ to be a $K_8$ of eight $c$-units (excluded by Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}(i)) or seven $c$-units and one $c$-double (excluded above), so $|F| \ge 9$, $Q \le 7$, and $Q \le 5$ off $U$. At any $v \in U$, orienting a spanning tree of $R[U]$ outward from $v$ gives a row with $0$ at $v$ and $1$ on $U \setminus \{v\}$, so Lemma~\ref{lem:master_m2} ($13 + 12 - 14 = 11$, caps sum $\ge 5 + 5 = 10$) makes $S_v := N_F(v) \setminus U$ a clique with charges $\ge Q_v$. If $v$ is a leaf of $R[U]$, $\{v\} \cup S_v$ is a clique of size $11 - Q_v \le 8$ (Theorem~\ref{thm:no_biplanar_k9}, $Q_v \ge 3$) with excess $\ge \frac{(11 - Q_v)(Q_v - 2)}{2} \ge 4 > 13 - \PiPot_R(U \setminus \{v\}) \le 1$, impossible. Thus $\delta(R[U]) \ge 2$; $R[U] \cong C_4$ ($\coeff{1,1,1,1}{\GraphPoly_{C_4}} = \pm 2$, Definition~\ref{def:graph_polynomial}) and $R[U] \cong K_4 - e$ ($\coeff{1,1,1,2}{\GraphPoly_{\mathrm{diam}}} = \pm 1$) both pay $c \equiv 1$, leaving $U \cong K_4$. Then $Q|_U \equiv \alpha \ge 1$ (Theorem~\ref{thm:no_biplanar_k9} on $\{v\} \cup S_v$ of size $9 - \alpha$), and Lemma~\ref{lem:master_m2} on triangles $U \setminus \{r\}$ ($13 + 12 - 2 - 12 = 11$) makes $S_v$ complete to $U$, so $U \cup S_v$ is a clique of size $12 - \alpha \le 8 \implies \alpha \ge 4$ with excess $\ge \frac{(12 - \alpha)(\alpha - 1)}{2} \ge 12$, forcing $\alpha = 4$ and $F = U \cup S_v$ ($|F| = 8$), contradicting $|F| \ge 9$!
\end{proof}

\begin{lemma}[Cross edges between private flank pairs at a low center form at most a matching]\label{lem:low_center_private_flank_matching}
In a least-order loaded failure $(Y, p)$, let $z \in T_3$ ($b_z = 3$), let $x_1, \dots, x_m \in N_Y(z) \cap L$ be pairwise nonadjacent unit neighbors of $z$, and for each $i \in \{1, \dots, m\}$ let $a_i, d_i \in N_Y(x_i) \cap N_Y(z) \cap W$ be two distinct nonadjacent doubles with $p_{a_i}, p_{d_i} \le 1$ that are nonadjacent to every $x_j$ ($j \neq i$) (so the pairs $\{a_i, d_i\}$ are pairwise disjoint). Then each pair $\{a_i, d_i\}$ sends at most $1$ edge in total to $\bigcup_{j \neq i} \{a_j, d_j\}$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Definition~\ref{def:graph_polynomial}, and Theorem~\ref{thm:loaded_minimum_properties}. Suppose $\{a_1, d_1\}$ (write $x = x_1, a = a_1, d = d_1$) sends at least $2$ edges to foreign flanks. Select either one foreign flank adjacent to both $a$ and $d$, or two distinct foreign flanks sending one edge each to $\{a, d\}$ (allowing both at the same vertex of $\{a, d\}$), so that \emph{exactly $2$ cross edges} join $\{a, d\}$ to the selected foreign flank(s), and let $U \subseteq V(Y)$ consist of $\{z, x, a, d\}$, the selected foreign flank(s), and each corresponding foreign unit $x_j$ once ($6 \le |U| \le 8$).

Extract exponent $1$ at every selected unit in $\GraphPoly_{Y[U]}$. Up to global sign, a unit selected with one flank $A'$ contributes $\coeff{x_{x_j}^1}{(x_{x_j} - x_z)(x_{x_j} - x_{A'})(x_z - x_{A'})} = -(x_z + x_{A'})(x_z - x_{A'}) = x_{A'}^2 - x_z^2$, while a unit selected with both flanks $A', D'$ contributes
\begin{align*}
&\coeff{x_{x_j}^1}{(x_{x_j} - x_z)(x_{x_j} - x_{A'})(x_{x_j} - x_{D'})(x_z - x_{A'})(x_z - x_{D'})} \\
&\qquad =\; \bigl(x_{A'} x_{D'} + x_z(x_{A'} + x_{D'})\bigr)(x_z - x_{A'})(x_z - x_{D'}) \\
&\qquad =\; x_{A'}^2 x_{D'}^2 - x_z^2\bigl(x_{A'}^2 + x_{A'} x_{D'} + x_{D'}^2\bigr) + x_z^3(x_{A'} + x_{D'}),
\end{align*}
multiplied by the $2$ cross-edge differences and (if two foreign flanks from different units are adjacent) their single edge difference. To obtain $x_z^3$ while keeping one of $\{a, d\}$ at exponent $1$ (since the $x_z^0$ term of $x$'s star already puts $x_a^2 x_d^2$ on $\{a, d\}$, and no star factor contains $x_z^1$), we must choose $x_z^3(x_a + x_d)$ from $x$'s star and the $x_z^0$ term ($x_{A'}^2$ or $x_{A'}^2 x_{D'}^2$) at every foreign unit! Now requiring total degree $3$ on $\{a, d\}$ forces both cross edges to contribute their $\{a, d\}$-endpoint; choosing the other variable of $x_a + x_d$ when those two endpoints coincide (e.g.\ $x_a^2 \cdot x_d$), or either variable when they differ (e.g.\ $x_a x_d \cdot x_d = x_a^1 x_d^2$), and choosing either endpoint of any edge between foreign flanks uniquely produces a nonzero monomial meeting $b$ everywhere on $U$ except at the power-$1$ site $v \in \{a, d\}$ ($b_v = 2$). Notice $d_U(v) \le 3$ ($v$ sees $x, z$, and at most $1$ selected cross-edge neighbor, since two cross edges at the same flank forced exponent $2$ there and put $v$ at the untouched flank!), while $d_Y(v) = 12 - p_v \ge 11$; hence Theorem~\ref{thm:short_clique_boundary} forces $|N_Y(v) \setminus U| \ge 8$ exterior neighbors into a clique, yielding $K_9$ with $v$ and contradicting Theorem~\ref{thm:no_biplanar_k9}.
\end{proof}

\begin{lemma}[Two-mark suppression and forced contacts at a low center]\label{lem:low_center_two_mark_suppression}
In a least-order loaded failure $(Y, p)$, let $t \in T_3$ ($b_t = 3$), let $x \in N_Y(t) \cap L$, and let $B \subseteq N_Y(x) \cap N_Y(t)$ be two nonadjacent common neighbors of $x$ and $t$.
\begin{enumerate}[label=(\roman*)]
\item $p(B) \le 5$, and merging $B$ suppressing at $\{x, t\}$ with release of $x$ yields failure on $F = Y \setminus (B \cup \{x\})$ at $Q = p|_F + d_B - 1_t \le 7$ ($c = b|_F - d_x - 1_t \ge 0$, $c_t = 1$) admitting no $c$-payment on at least $2$ vertices, with $\PiPot_F(A) \ge 12$ for all $|A| \ge 3$ and $\PiPot_F(F) = h + 6 - p(B) \le 17$.
\item If distinct $y, w \in V(Y) \setminus (B \cup \{x, t\})$ satisfy $b_y \le d_{\{x, t\}}(y)$ and $b_w \le d_{\{x, t, y\}}(w)$, then every neighbor $r \in N_Y(t) \setminus (B \cup \{x, y, w\})$ has at least one neighbor in $B$.
\item In particular: (a) two nonadjacent unit neighbors $x, y \in N_Y(t) \cap L$ cannot both have nonadjacent pairs of common $W$-neighbors with $t$ of loads $\le 1$ missing the other unit; and (b) if adjacent centers $t, z \in T$ ($b_t = 3$) share two units $x, y \in L$ and $B \subseteq (N_Y(x) \cap N_Y(t)) \setminus (\{y\} \cup N_Y(z))$ is nonadjacent, then $(N_Y(t) \cap N_Y(y) \cap W) \setminus B = \emptyset$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, and Lemmas~\ref{lem:master_m1} and~\ref{lem:master_m3}.
For (i), merging $B$ into $m$ suppressing at $\{x, t\}$ ($a_m \ge 10 - p(B) \ge 0$), releasing $x$, and extracting $\coeff{m^0}{}$ gives failure on $F = Y \setminus (B \cup \{x\})$ at $Q = p|_F + d_B - 1_t \le 7$, $c = b|_F - d_x - 1_t \ge 0$ ($c_t = 1$). Every nonempty $S \subseteq V(F)$ has excess $h + 12 - p(B) - \DelPot(V(Y) \setminus (S \cup B)) - \mathbf{1}_{t \in S}$, where $\DelPot(V(Y) \setminus (S \cup B)) + \mathbf{1}_{t \in S} \ge 6$ ($\{x\}$ with $t \in S$ gives $5 + 1 = 6$; size $\ge 2$ gives $\DelPot \ge 9$), forcing $p(B) \le 5$ ($a_m \ge 5$) and $\PiPot_F(F) = h + 6 - p(B) \le 17$. Any $A \subseteq V(F)$ with $|A| \ge 2$ has $V(Y) \setminus ((V(F) \setminus A) \cup B) \supseteq \{x\} \cup A$ of size $\ge 3$ ($\DelPot \ge 12$), so $F \setminus A$ survives and reversal forbids any $c$-payment on $|A| \ge 2$. Thus $c(A) \ge e_F(A) + 1$ on $|A| = 2$ (giving $\PiPot_F(A) \ge 9$ on $|A| = 2$ and $\ge 4$ on $|A| = 1$), so an inclusion-minimal $|A| \ge 3$ with $\PiPot_F(A) \le 11$ at $Q|_A + d_{F \setminus A}$ passes all small and proper budgets ($11 - 9 = 2 \le 4$, $11 - 4 = 7 \le 8$) and survives, a contradiction; hence $\PiPot_F(A) \ge 12$ for $|A| \ge 3$.

For (ii), if $r \in N_Y(t) \setminus (B \cup \{x, y, w\})$ missed $B$, then before setting $m = 0$ (after releasing $x$), $m$ ($a_m \ge 5$) and $r$ ($a_r = 10 - p_r \ge 5$) are nonadjacent and share $t$ ($a_t \le 10$). Merging $\{m, r\}$ via Lemma~\ref{lem:master_m3} suppressing one duplicate at $\{t\}$ drops $t$'s demand to $0$; releasing $t$, then $y$ ($b_y \le d_{\{x, t\}}(y)$), then $w$ ($b_w \le d_{\{x, t, y\}}(w)$) and extracting constant power leaves failure on $F \setminus \{r, t, y, w\}$ at $Q + d_r \le 8$, where nonempty $S$ has excess $\PiPot_F(F) + 6 - Q_r - \PiPot_F(F \setminus (S \cup \{r\})) \le 17 + 6 - 12 = 11$ ($F \setminus (S \cup \{r\}) \supseteq \{t, y, w\}$), contradicting failure!

For (iii)(a), taking $B$ as $x$'s flank pair and either flank of $y$ as $w$ while testing the other flank of $y$ as $r$ forces both flanks of $y$ to touch $B$ ($\ge 2$ cross edges), contradicting Lemma~\ref{lem:low_center_private_flank_matching}! For (iii)(b), taking $r = z$ ($z$ misses $B$ and $z \notin \{x, y, w\}$) and $w \in (N_Y(t) \cap N_Y(y) \cap W) \setminus B$ contradicts (ii).
\end{proof}

\begin{lemma}[No two adjacent residual doubles share two nonadjacent residual units at excess thirteen]\label{lem:no_adjacent_doubles_sharing_independent_units}
Let $(Y, p)$ be a least-order loaded failure inside $D$, and let $(R, q)$ be a proper nonpaying induced restriction ($0 \le q \le p|_R + d_{Y \setminus R}$, $c = d_R + q - 10 \ge 1$ nonpaying, $H = \PiPot_R(R) \le 13$). Then no two adjacent $c$-doubles $z, t \in V(R)$ ($c_z = c_t = 2, zt \in E(R)$) share two nonadjacent common $c$-unit neighbors $u, v \in V(R)$ ($c_u = c_v = 1, uv \notin E(R)$).
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1}, \ref{lem:master_m2}, and~\ref{lem:master_m4}. Suppose $U = \{z, t, u, v\}$ exists ($\PiPot_R(U) = 16 + 6 - 5 = 17 > 13$), and choose $F \subseteq V(R)$ of least order containing $U$ with $H' := \PiPot_R(F) \le 13$ and $Q = q|_F + d_{R \setminus F}$ ($|F| \ge 9$, $Q \le 7$ on $F$, $Q \le 5$ on $E := F \setminus U$, and $\PiPot_R(A) \ge 14$ on proper $U \subseteq A \subsetneq F$). Working in $\mathcal{R}_E = \Q[x_E] / (\CapIdeal_{10 - Q|_E} + \Ann(\GraphPoly_{R[E]}))$ (Definition~\ref{def:capped_ring}, Proposition~\ref{prop:capped_ring_semantics}), reversing $U$ about $d_F|_U$, and extracting $z_u^1 z_v^1$ yields $(z_z - z_t)(z_z + z_t + z_z z_t S_u)(z_z + z_t + z_z z_t S_v) A_z(z_z) A_t(z_t)$ vanishing at all exponents $\ge (2, 2)$ in $\mathcal{R}_E$, where $A_i(s) = \prod_{j \in N_F(i) \cap E}(1 - x_j s)$; symmetric diagonal propagation (Lemma~\ref{lem:master_m4}) gives $A_z(s) = A_t(s)$ in $\mathcal{R}_E[s]$.

On $F[U]$ alone (Definition~\ref{def:graph_polynomial}), $\coeff{x_u^1 x_v^1}{\GraphPoly_{F[U]}} = \pm(x_z - x_t)(x_z + x_t)^2 = \pm(x_z^3 + x_z^2 x_t - x_z x_t^2 - x_t^3)$ is $1$-short at $z$ (and at $t$), so Lemma~\ref{lem:master_m2} ($13 + 6 - 12 = 7$ on singletons including $t$; $13 + 12 - 14 = 11$ and caps sum $\ge 5 + 5 = 10$ on nonedges in $N_F(z) \cap E$) forces $Q_z = Q_t =: \alpha$ and makes $\{z\} \cup (N_F(z) \cap E)$ a clique of size $10 - \alpha \le 8$ (Theorem~\ref{thm:no_biplanar_k9}) with charges $\ge \alpha$, whence $\alpha \ge 2$. For any $j \in E \setminus N_F(z)$, charging $\{z, j\}$ onto $E \setminus \{j\}$ leaves $U \setminus \{z\}$ ($3$ sites, $\PiPot_R \ge 12$) outside, giving excess $\le 13 + 12 - \alpha - 12 \le 11$ and surviving by Lemma~\ref{lem:master_m1}; comparing leading monomials of $A_z(s) = A_t(s)$ under $x_j = 0$ therefore proves $N_F(z) \cap E = N_F(t) \cap E$. Consequently $C := \{z, t\} \cup (N_F(z) \cap E)$ is a clique of size $n = 11 - \alpha \le 8$ ($\alpha \in [3, 7]$, charges $\ge \alpha$) omitting independent $\{u, v\}$ ($\PiPot_R(\{u, v\}) = 10$), giving $4 \le \frac{n(\alpha - 2)}{2} \le e_F(C) + Q(C) - 6n \le H' - 10 \le 3$, a contradiction!
\end{proof}

\begin{lemma}[Full unit-privacy of an induced four-double path at an isolated unit]\label{lem:four_double_path_private}
In a least-order loaded failure $(Y, p)$, let $x \in L$ be an isolated unit, let $a, b', c', d \in N_Y(x) \cap W$ induce a $4$-vertex path in that order, and suppose $N_Y(x) \setminus \{a, b', c', d\}$ contains two nonadjacent vertices $i, j$. Then every $w \in \{a, b', c', d\}$ satisfies $N_Y(w) \cap L = \{x\}$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure} and Theorem~\ref{thm:loaded_minimum_properties}. Applying Lemma~\ref{lem:unit_double_two_mark_deletion} at the edge $x b'$ with nonadjacent common neighbors $\{a, c'\}$ gives $b - d_{\{x, b'\}} \ge 1$ on $Y \setminus \{x, b', a, c'\}$, so no $y \in L \setminus \{x\}$ ($yx \notin E(Y)$) can be adjacent to $b'$ (nor to $c'$, symmetrically using $\{b', d\}$); also $p_a + p_{c'} \le 1$. If some $y \in L \setminus \{x\}$ saw $a$ and missed $d$, then on $F = Y \setminus \{x, i, j\}$ at $Q = p|_F + d_{\{i, j\}}$ (Lemma~\ref{lem:residual_unit_leaf_potential}(ii): nonpaying $c = b|_F - d_x \ge 1$, $H \le 18$), $y$--$a$--$b'$--$c'$--$d$ is an induced $5$-vertex $c$-unit path, requiring $H \ge 4 \cdot 5 + 1 = 21 > 18$ by Lemma~\ref{lem:residual_unit_leaf_potential}(i), impossible! Symmetry excludes $y$ seeing $d$ alone.

Suppose finally that $y \in L \setminus \{x\}$ sees both $a$ and $d$ (missing $b', c', x$). On $U_6 = \{x, y, a, b', c', d\}$ ($5$-cycle $a$--$b'$--$c'$--$d$--$y$--$a$ plus $4$ spokes from $x$ to $a, b', c', d$, Definition~\ref{def:graph_polynomial}), extracting $x_x^1$ chooses $x_x$ on one spoke $x w$ ($w \in \{a, b', c', d\}$) and $-x_u$ on the other three spokes, requiring $5$-cycle indegrees $(1, 1, 1, 1, 1)$ at $w = a$ ($+1 - 1 = 0$ on the odd $5$-cycle), $(0, 2, 1, 1, 1)$ at $w = b'$ ($1$ orientation, sign $(-1)^1$), $(0, 1, 2, 1, 1)$ at $w = c'$ (sign $(-1)^2$), and $(0, 1, 1, 2, 1)$ at $w = d$ (sign $(-1)^3$), yielding $\coeff{x_x^1 x_y^1 x_a^1 x_{b'}^2 x_{c'}^2 x_d^2}{\GraphPoly_{Y[U_6]}} = \pm(-1 + 1 - 1) = \mp 1 \neq 0$. Because this row is $1$-short only at $a$, while $d_Y(a) = 12 - p_a \ge 11$ ($p_a \le 1$) and $d_{U_6}(a) = 3$, Theorem~\ref{thm:short_clique_boundary} forces $\ge 8$ exterior neighbors of $a$ into a clique, yielding $K_9$ with $a$ and contradicting Theorem~\ref{thm:no_biplanar_k9}.
\end{proof}

\begin{lemma}[Strict exterior demands on residual three-vertex paths through excess fifteen]\label{lem:three_unit_path_strict_exterior_fifteen}
Let $(Y, p)$ be a least-order loaded failure inside $D$, and let $(F, Q)$ be a proper nonpaying induced restriction ($0 \le Q \le p|_F + d_{Y \setminus F}$, $c = d_F + Q - 10 \ge 1$ nonpaying, $H = \PiPot_F(F) \le 15$) containing an induced $3$-vertex $c$-unit path $U \subset V(F)$. Then every $s \in V(F) \setminus U$ satisfies $c_s \ge 1 + d_U(s)$ (and in particular $U$ is an entire connected component of the $c$-units of $F$).
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, and Lemmas~\ref{lem:master_m1} and~\ref{lem:master_m3}. Suppose some $s \in V(F) \setminus U$ satisfies $c_s \le d_U(s)$. Choose $X \subseteq V(F)$ of least order containing $U \cup \{s\}$ ($|X| \ge 4$) with $H_X := \PiPot_F(X) \le 15$, and set $q = Q|_X + d_{F \setminus X}$ (preserving $c|_X$, degree-loss bounds, nonpayment, and cap failure on $X$). By Lemma~\ref{lem:master_m1}, $\PiPot_F \ge 12$ on sizes $\ge 3$, so $q \le 15 + 6 - 12 = 9$ on $X$, and $q_i \le 15 + 6 - 16 = 5$ for every $i \in X \setminus (U \cup \{s\})$ by minimality of $X$ ($\PiPot_F(X \setminus \{i\}) \ge 16$).

Applying Lemma~\ref{lem:three_unit_path_charge_thresholds}(ii) to $(X, q)$ ($|X| \ge 4, H_X \le 15$) at a path endpoint $v \in U$ gives $q_v \le 1$, so $d_X(v) = 11 - q_v \ge 10$. Since $v$ sees only $1$ vertex of $U$, $|N_X(v) \setminus (U \cup \{s\})| \ge 10 - 2 = 8$, which contains a nonedge $I = \{i_1, i_2\} \subseteq N_X(v) \setminus (U \cup \{s\})$ by Theorem~\ref{thm:no_biplanar_k9} on $\{v\} \cup (N_X(v) \setminus (U \cup \{s\}))$. Both $i_1, i_2$ lie outside $U \cup \{s\}$, so $q_{i_1}, q_{i_2} \le 5$ (caps sum $\ge 10$). Merge $I$ via Lemma~\ref{lem:master_m3} (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}) suppressing one duplicate at $\{v\}$ alone, release $U$ starting at $v$ followed by $s$ (whose current demand dropped by $d_U(s) \ge c_s$ to $\le 0$), and extract constant merged power. This leaves failure on $X \setminus (U \cup \{s\} \cup I)$ at $q + d_I \le 7$, whereas every nonempty $A \subseteq X \setminus (U \cup \{s\} \cup I)$ has $X \setminus (A \cup I) \supseteq U \cup \{s\}$ proper in $X$ ($\PiPot_F(X \setminus (A \cup I)) \ge 16$ by minimality of $X$), giving excess $H_X + 12 - q(I) - \PiPot_F(X \setminus (A \cup I)) \le 15 + 12 - 16 = 11$ by Lemma~\ref{lem:master_m1} and contradicting cap failure!
\end{proof}

\section{Unrestricted Claw, Common-Pair, and Charged-Triangle Dichotomy}\label{sec:unrestricted-triangles}

Throughout this section, $(Y, p)$ denotes a least-order loaded failure inside a nonempty connected finite simple biplanar cap-$10$ failure $D$ with planar layer decomposition $E(D) = E_1(D) \sqcup E_2(D)$, residual demands $b_v = d_Y(v) + p_v - 10 \ge 1$, potential $\DelPot(X) = 4|X| + b(X) - e_Y(X)$, global excess $h = \DelPot(Y) \le 11$, units $L = \{b_v = 1\}$, doubles $W = \{b_v = 2\}$, and active centers $T = \{b_v \ge 3\}$ partitioned into low centers $T_3 = \{b_v = 3\}$ and high centers $T_{\ge 4} = \{b_v \ge 4\}$. Every statement and proof below is completely unconditional on $Y[T]$ and $D$: no clique, triangle, or degree hypothesis on active centers is assumed anywhere.

\subsection{Shared Double Triangles, Charged Unit Edges, and Single-Layer Four-Paths}

\begin{lemma}[Shared double triangle forces two unloaded isolated units]\label{lem:shared_double_triangle_isolated_units}
Let $(Y, p)$ be a least-order loaded failure (Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}), and let $x \in L$ be a unit adjacent to all three vertices of a triangle $A = \{a, b', c'\} \subseteq W$ of doubles. Every neighbor of $x$ outside $A$ that touches $A$ belongs to $T$ and is complete to $A$, and the set $P_A$ of all such neighbors forms a clique in $Y$ of size $|P_A| \le 4$. Furthermore, if some unit $y \in L \setminus \{x\}$ has at least one neighbor in $A$, then:
\begin{enumerate}[label=(\roman*)]
\item $x$ is isolated in $Y[L]$ and $p_x = 0$;
\item $y$ is the unique unit in $L \setminus \{x\}$ touching $A$; moreover, $y$ is also isolated in $Y[L]$ and $|N_Y(y) \cap A| = 1$;
\item consequently, whenever $x \in L$ is mated in $Y[L]$ or satisfies $p_x > 0$, every $w \in A$ satisfies $N_Y(w) \cap L = \{x\}$; across all units, double triangles in $Y[N_Y(u) \cap W]$ for distinct owners $u \in L$ are edge-disjoint, and each double in $W$ belongs to double triangles of at most two unit owners.
\end{enumerate}
\end{lemma}
\begin{proof}
First consider $P_A := \{r \in N_Y(x) \setminus A : N_Y(r) \cap A \neq \emptyset\}$. No $r \in P_A$ can lie in $L$ (since adjacent units share no common double by Theorem~\ref{thm:short_clique_boundary}) or in $W$ (since every component of $Y[N_Y(x) \cap W]$ is a clique of size $\le 3$ or an induced path on $3$ or $4$ vertices by Lemma~\ref{lem:unit_double_neighbors_small_components}, making the triangle $A$ an entire component of $Y[N_Y(x) \cap W]$). Thus $P_A \subseteq N_Y(x) \cap T$. If some $r \in P_A$ saw $u \in A$ and missed $v \in A$, applying Lemma~\ref{lem:unit_double_two_mark_deletion} to the $(1, 2)$-edge $xu$ with nonadjacent common neighbors $\{r, v\}$ would yield a charged restriction on $Y \setminus \{x, u, r, v\}$ with positive demands $b - d_{\{x, u\}} \ge 1$, whereas the third vertex $w \in A \setminus \{u, v\}$ satisfies $b_w - d_{\{x, u\}}(w) = 2 - 2 = 0$, a contradiction. Thus every $r \in P_A$ is complete to $A$. Likewise, if $r_1, r_2 \in P_A$ were nonadjacent, applying Lemma~\ref{lem:unit_double_two_mark_deletion} to $xa$ with nonadjacent common neighbors $\{r_1, r_2\}$ would leave $b'$ at demand $2 - 2 = 0$, a contradiction. Hence $\{x\} \cup A \cup P_A$ is a clique in $Y$, so Theorem~\ref{thm:no_biplanar_k9} forces $4 + |P_A| \le 8$, i.e., $|P_A| \le 4$.

Now suppose some unit $y \in L \setminus \{x\}$ touches $A$. By Theorem~\ref{thm:short_clique_boundary}, $xy \notin E(Y)$, and by Theorem~\ref{thm:unit_sites_matching}, $Y[L]$ has maximum degree at most $1$, so $x$ and $y$ belong to distinct connected components of $Y[L]$. On each edge $uv$ of $A$, $[uv \in E(Y)] = 1$ and $x$'s component in $Y[L]$ touches both $u$ and $v$; hence Lemma~\ref{lem:double_pair_unit_connections_le_two} prevents $y$'s component in $Y[L]$ from touching more than one vertex of $A$. Relabeling $A = \{a, b', c'\}$, the entire component of $y$ in $Y[L]$ touches $A$ solely at $a$.

We next show $p_x \le 1$, and that $p_s \ge p_x$ for all $s \in N_Y(x)$ when $x$ is isolated in $Y[L]$. If $x$ has a mate in $Y[L]$, Lemma~\ref{lem:matched_unit_load_le_one} gives $p_x \le 1$. Suppose $x$ is isolated in $Y[L]$ and some $s \in N_Y(x)$ has $p_s < p_x$. By Lemma~\ref{lem:lower_neighbor_release}, $p_s = 0$ and $R = Y \setminus \{x, s\}$ (at charges $q = p|_R + d_s$ and demands $c = b|_R - d_x$) is a proper charged restriction at excess $H = 12$ whose $c$-unit components are only isolated vertices, private edges with endpoint charges $\le 1$, or unloaded triangles of former $W$-neighbors of $x$. Since $x$ is isolated in $Y[L]$, $s \neq y$, so $y \in V(R)$ has $c_y = 1$, and every vertex of $A \setminus \{s\}$ has $c = 1$:
\begin{itemize}
\item if $s \notin A$, then $A \cup \{y\} \subseteq V(R)$ spans a connected $4$-vertex subgraph of $c$-units, contradicting Lemma~\ref{lem:lower_neighbor_release};
\item if $s \in \{b', c'\}$, then $(A \setminus \{s\}) \cup \{y\}$ spans a connected $3$-vertex subgraph of $c$-units containing the original unit $y \notin W$, contradicting Lemma~\ref{lem:lower_neighbor_release};
\item if $s = a$, then $b'c'$ is a $c$-unit edge in $R$, so Lemma~\ref{lem:lower_neighbor_release} gives $q_{b'} = p_{b'} + [ab' \in E(Y)] = p_{b'} + 1 \le 1$, forcing $p_{b'} = 0 < p_x$; replacing $s = a$ by $s = b' \in N_Y(x)$ reduces immediately to the preceding bullet.
\end{itemize}
Thus $p_s \ge p_x$ for all $s \in N_Y(x)$ when $x$ is isolated, and since $Y[N_Y(x) \cap W]$ contains the triangle $A$, Lemma~\ref{lem:local_min_load_two_double_matching} forces $p_x \le 1$.

In either case $p_x \le 1$, so $d_Y(x) = 11 - p_x \ge 10$. Removing $A$ ($3$ vertices), $P_A$ ($\le 4$ vertices), and at most $1$ unit mate leaves at least $2$ nonunit neighbors $r \in N_Y(x) \setminus A$ completely anticomplete to $A$. Fix such an $r$; then $I := \{b', r\} \subseteq N_Y(x) \setminus L$ is a nonadjacent pair of nonunits.

Suppose $x$ had a unit mate $m \in N_Y(x) \cap L$. Set $F := Y \setminus (\{x, m\} \cup I)$ with charges $Q := p|_F + d_I$ ($0 \le Q \le p|_F + d_{Y \setminus F}$) and demands $c_v := d_F(v) + Q_v - 10 = b_v - d_{\{x, m\}}(v)$. By Theorem~\ref{thm:unit_sites_matching} and Theorem~\ref{thm:short_clique_boundary}, no vertex of $L \cup W$ sees both $x$ and $m$ and no unit in $L \setminus \{x, m\}$ touches $\{x, m\}$, so $c_v \ge 1$ for all $v \in V(F)$. No nonempty $S \subseteq V(F)$ can pay $c$: if $\coeff{x_S^\alpha}{\GraphPoly(F[S])} \neq 0$ with $\alpha \ge c|_S$, adjoining $x$ and $m$ at exponents $\alpha_x = 0$ and $\alpha_m = 1$ forces the edge factor $(x_x - x_m)$ to $-x_m$ and every crossing edge between $\{x, m\}$ and $S$ to its $S$-endpoint, yielding a nonzero collected coefficient of $\GraphPoly(Y[S \cup \{x, m\}])$ on $|S \cup \{x, m\}| \ge 3$ vertices meeting $b$ on $S \cup \{m\}$ and equal to $0 = b_x - 1$ at $x$; Theorem~\ref{thm:short_clique_boundary} would then force $N_Y(x) \setminus (S \cup \{x, m\}) \supseteq I$ to be a clique, contradicting $b'r \notin E(Y)$. By Theorem~\ref{thm:loaded_minimum_properties} and Master Lemma~\ref{lem:master_m1}, $(F, Q, c)$ is a proper charged restriction of order $|F| = |Y| - 4 \ge 9 - 4 = 5$ and excess
\[
H = \PiPot_F(F) = h + 12 - p(I) - \DelPot(\{x, m\}) = h + 12 - p(I) - 9 \le 14.
\]
However, $(y, a, c')$ is an induced $3$-vertex path of $c$-units in $F$ ($y \neq m$ because $y$ lies in a distinct component of $Y[L]$, and $yc' \notin E(Y)$) with $Q_a \ge 1$ and $Q_{c'} \ge 1$ from $b' \in I$, contradicting Lemma~\ref{lem:three_unit_path_charge_thresholds} at $H \le 14$. Hence $x$ is isolated in $Y[L]$.

Applying Lemma~\ref{lem:residual_unit_leaf_potential} to the isolated unit $x$ and $I = \{b', r\}$ gives a proper charged restriction $F = Y \setminus (\{x\} \cup I)$ ($|F| \ge 6$) with $Q = p|_F + d_I$, $c = b|_F - d_x$, and $H = h + 7 - p(I) \le 18$. If $p_x > 0$, then $p_x = 1$ and $p_s \ge 1$ for all $s \in N_Y(x)$, so $p(I) \ge 2$, $H \le 16$, and the induced $3$-vertex $c$-unit path $(y, a, c')$ satisfies $Q_a \ge p_a + 1 \ge 2$ and $Q_{c'} \ge p_{c'} + 1 \ge 2$. Neither $ya$ nor $ac'$ lies in a $c$-unit triangle in $F$: every $c$-unit of $F$ lies in $(L \setminus \{x\}) \cup (N_Y(x) \cap W)$; no vertex of $(N_Y(x) \cap W) \setminus A$ touches $A$ (Lemma~\ref{lem:unit_double_neighbors_small_components}); no unit in $L \setminus \{x\}$ sees both $a$ and $c'$ (Lemma~\ref{lem:double_pair_unit_connections_le_two} and isolation of $x$); and any unit $u \in L \setminus \{x, y\}$ forming a triangle with $ya$ would satisfy $uy \in E(Y)$ and share the common double $a \in W$ with $y$, contradicting Theorem~\ref{thm:short_clique_boundary}. This contradicts the $H \le 16$ clause of Lemma~\ref{lem:three_unit_path_charge_thresholds} ($\min(Q_a, Q_{c'}) \le 1$). Therefore $p_x = 0$, proving (i).

With $p_x = 0$ and $x$ isolated, $|N_Y(x) \setminus A| = 8$, so Theorem~\ref{thm:no_biplanar_k9} applied to $\{x\} \cup (N_Y(x) \setminus A)$ supplies a nonadjacent pair $I_0 \subseteq N_Y(x) \setminus A$. By Lemma~\ref{lem:residual_unit_leaf_potential}, $F_0 = Y \setminus (\{x\} \cup I_0)$ is a proper charged restriction at $H_0 = h + 7 - p(I_0) \le 18$ retaining all of $A$ as a $c$-unit triangle. A unit mate $m_y \in L$ of $y$ (which misses $A$ since $y$'s component touches $A$ solely at $a$, and adjacent units share no double by Theorem~\ref{thm:short_clique_boundary}) would make $A \cup \{y, m_y\}$ a $c$-unit triangle $A$ with two successive induced $c$-unit leaves; a second competing unit $y' \in L \setminus \{x, y\}$ touching $A$ would lie in a third component of $Y[L]$ ($y' y \notin E(Y)$) touching a single vertex of $A$, making $A \cup \{y, y'\}$ a $c$-unit triangle $A$ with two independent induced $c$-unit leaves. In either case Lemma~\ref{lem:residual_unit_leaf_potential} requires $H_0 \ge 12 + 4 \cdot 2 = 20 > 18$, a contradiction. This proves (ii). Finally, (iii) follows because distinct double triangles in $Y[N_Y(x) \cap W]$ are vertex-disjoint by Lemma~\ref{lem:unit_double_neighbors_small_components}, distinct unit owners cannot share an edge of doubles by Lemma~\ref{lem:double_pair_unit_connections_le_two} and Theorem~\ref{thm:short_clique_boundary}, and three distinct unit owners of double triangles sharing a vertex $w \in W$ would give two units in $L \setminus \{x\}$ touching the first owner's double triangle, contradicting (ii).
\end{proof}

\begin{lemma}[Simultaneous exclusivity of double-triangle spokes through demand four]\label{lem:double_triangle_spokes_exclusive_le_four}
Let $(Y, p)$ be a least-order loaded failure (Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}), let $x \in L$ see a triangle $A = \{a, b', c'\} \subseteq W$ of doubles, and let $z \in N_Y(x) \cap T$ have at least one neighbor in $A$.
\begin{enumerate}[label=(\roman*)]
\item $z$ is adjacent to all three vertices of $A$;
\item if some unit $y \in (N_Y(z) \cap L) \setminus \{x\}$ has at least one neighbor in $A$, then $b_z \ge 5$;
\item consequently, whenever $b_z \in \{3, 4\}$, all three double spokes $za, zb', zc'$ are simultaneously exclusive to $x$ among unit neighbors of $z$ (that is, $N_Y(w) \cap N_Y(z) \cap L = \{x\}$ for all $w \in A$), and at least one of these three spokes lies outside any two prescribed incident edges at $z$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (i) holds by Lemma~\ref{lem:shared_double_triangle_isolated_units}, which also shows that $P_A := \{r \in N_Y(x) \setminus A : N_Y(r) \cap A \neq \emptyset\} \subseteq N_Y(x) \cap T$ has size $|P_A| \le 4$. Suppose for contradiction in (ii) that $b_z \in \{3, 4\}$ and some $y \in (N_Y(z) \cap L) \setminus \{x\}$ touches $A$. By Lemma~\ref{lem:shared_double_triangle_isolated_units}, $x$ and $y$ are both isolated in $Y[L]$ ($xy \notin E(Y)$), $p_x = 0$, and $y$ touches $A$ at a single vertex, say $a$. Set $R_0 := N_Y(x) \setminus (A \cup P_A)$; since $d_Y(x) = 11 - p_x = 11$, $|R_0| = 11 - 3 - |P_A| \ge 4$, and every $r \in R_0$ is a nonunit anticomplete to $A$.

\emph{Step 1: Auxiliary claim for common nonadjacent pairs.} We claim that for every nonadjacent pair $I_1 \subseteq (N_Y(x) \cap N_Y(y)) \setminus A$, one has $p_y = 1$, $p(I_1) = 2$, and $S_y := N_Y(y) \setminus (I_1 \cup \{a\})$ is a clique in $Y$.
By Lemma~\ref{lem:residual_unit_leaf_potential}, $F_1 := Y \setminus (\{x\} \cup I_1)$ with $Q_1 = p|_{F_1} + d_{I_1}$ and $c^{(1)} = b|_{F_1} - d_x$ is a proper charged restriction at excess $H_1 = h + 7 - p(I_1)$ containing the $c^{(1)}$-unit triangle $A$ with attached leaf $y$, so Lemma~\ref{lem:residual_unit_leaf_potential} forces $\PiPot_{F_1}(V) \ge 12 + 4 = 16$ for every $V \subseteq V(F_1)$ with $V \supseteq A \cup \{y\}$. In particular $16 \le H_1 \le 18 - p(I_1)$, giving $p(I_1) \le 2$.

If $p(I_1) \le p_y$, merge the nonadjacent pair $I_1$ in $(Y, p)$ suppressing at the singleton clique $\{x\}$ (cap $10 - p_x = 10$; since $p(I_1) \le 2$, the two mark caps sum to $20 - p(I_1) \ge 18 \ge 10$, giving merged hub cap $10 - p(I_1) \ge 10 - p_y$). Release $x$ ($b_x = 1 \to 0$). Because both vertices of $I_1$ see $y$ and $y$ has cap $10 - p_y \le 10 - p(I_1)$, the merged hub retains doubled spokes to $\{y\}$ at cap $\le 10 - p(I_1)$, so the last-duplicate clause of Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (Master Lemma~\ref{lem:master_m3}) omits one spoke to $y$ upon extracting the merged constant. This drops $y$'s remaining demand to $1 - 1 = 0$, allowing sequential full-degree release of $y$, then $a$ ($b_a = 2$, losing $x$ and $y$), and then $b'$ and $c'$ (each losing $x$ and $a$). Failure persists on $Y_1 := Y \setminus (\{x, y\} \cup A \cup I_1)$ (nonempty since $\GraphPoly(\emptyset) = 1$ cannot fail caps) at charges $p|_{Y_1} + d_{I_1} \le 5 + 2 = 7$. For every nonempty $S \subseteq V(Y_1)$, write $V := V(F_1) \setminus S \supseteq A \cup \{y\}$; since $p_x = 0$ and $b_x = 1$, $\DelPot(\{x\} \cup V) = 5 + \PiPot_{F_1}(V) \ge 5 + 16 = 21$, so Master Lemma~\ref{lem:master_m1} bounds the subset excess on $S$ by $h + 12 - p(I_1) - \DelPot(\{x\} \cup V) \le 11 + 12 - 21 = 2 \le 11$, contradicting Theorem~\ref{thm:loaded_minimum_properties}. Thus $p_y < p(I_1) \le 2$, forcing $p_y \in \{0, 1\}$, $p(I_1) \in \{1, 2\}$, and $H_1 \in \{16, 17\}$.

In $(F_1, Q_1)$, $Q_1(y) = p_y + 2 \in \{2, 3\}$ and $Q_1(v) \le 5 + 2 = 7$ everywhere. Every $s \in S_y = N_{F_1}(y) \setminus \{a\}$ satisfies $Q_1(s) \ge Q_1(y)$ (otherwise deleting $s$ exempting $y$ via Lemma~\ref{lem:master_m2} and releasing $A \cup \{y\}$ leaves charges $\le 8$ and subset excesses $\le 17 + 6 - 16 = 7 \le 11$, impossible). Similarly, any nonadjacent $s_1, s_2 \in S_y$ with $Q_1(s_1) + Q_1(s_2) \le 10 + Q_1(y)$ has $(10 - Q_1(s_1)) + (10 - Q_1(s_2)) \ge 10 - Q_1(y)$ and $Q_1(s_1) + Q_1(s_2) \ge 2 Q_1(y) \ge 4$, so merging $s_1, s_2$ suppressing at $\{y\}$ (Lemma~\ref{lem:master_m3}) and releasing $A \cup \{y\}$ leaves charges $\le 9$ (with pair sums $+ [uv \in E] \le 1 + 9 + 9 = 19 \le 20$) and subset excesses $\le 17 + 12 - 4 - 16 = 9 \le 11$, impossible. If some nonadjacent pair $s_1, s_2 \in S_y$ escaped, then $11 + Q_1(y) \le Q_1(s_1) + Q_1(s_2)$; on the other hand, $F_1 \setminus \{s_1, s_2\} \supseteq A \cup \{y\}$ has $\PiPot_{F_1}(F_1 \setminus \{s_1, s_2\}) \ge 16$, so $Q_1(s_1) + Q_1(s_2) = H_1 + 12 - \PiPot_{F_1}(F_1 \setminus \{s_1, s_2\}) \le H_1 - 4 \le 13$. With $Q_1(y) \ge 2$, this forces $Q_1(y) = 2$ (hence $p_y = 0$), $H_1 = 17$, and $Q_1(s_1) + Q_1(s_2) = 13$. Passing to $F_1' := F_1 \setminus \{s_1, s_2\}$ with omitted contacts charged ($Q_1' = Q_1|_{F_1'} + d_{\{s_1, s_2\}}$) gives $\PiPot_{F_1'}(F_1') = 17 + 12 - 13 = 16$, $Q_1'(y) = 2 + 2 = 4$, and for every $v \in V(F_1') \setminus (A \cup \{y\})$, $Q_1'(v) = 16 + 6 - \PiPot_{F_1'}(F_1' \setminus \{v\}) \le 16 + 6 - 16 = 6$. Now every nonadjacent pair in $N_{F_1'}(y) \setminus \{a\}$ has charge sum $\le 12 < 14 = 10 + Q_1'(y)$, so the single-deletion and nonedge-merger tests at $y$ in $F_1'$ force $C_y := \{y\} \cup (N_{F_1'}(y) \setminus \{a\})$ to be a clique of order $11 - Q_1'(y) = 7$ with $Q_1' \ge 4$ throughout $C_y$. Because $A \subseteq V(F_1') \setminus C_y$ has $|A| = 3$, Master Lemma~\ref{lem:master_m1} gives $\PiPot_{F_1'}(F_1' \setminus C_y) \ge 12$, contradicting
\[
7 = \binom{7}{2} + 7 \cdot 4 - 6 \cdot 7 \le e(C_y) + Q_1'(C_y) - 6|C_y| = 16 - \PiPot_{F_1'}(F_1' \setminus C_y) \le 4.
\]
Therefore $S_y$ is a clique in $Y$. Since $|S_y| = d_Y(y) - 3 = 8 - p_y$ and $\{y\} \cup S_y$ is a clique, Theorem~\ref{thm:no_biplanar_k9} excludes $p_y = 0$ ($K_9$), forcing $p_y = 1$ and $p(I_1) = 2$. This proves the auxiliary claim.

\emph{Step 2: Forcing $b_z = 4$ and $rz \notin E(Y)$ for every $r \in R_0$.} Fix any $r \in R_0$ and set $I := \{b', r\}$ ($b'r \notin E(Y)$). On $F := Y \setminus (\{x\} \cup I)$ ($Q = p|_F + d_I$, $c = b|_F - d_x$, $H = h + 7 - p(I)$ by Lemma~\ref{lem:residual_unit_leaf_potential}), $(y, a, c')$ is an induced $3$-vertex $c$-unit path with $Q_a, Q_{c'} \ge 1$ (from $b'$), so Lemma~\ref{lem:three_unit_path_charge_thresholds} forces $H \ge 15$, i.e., $p(I) \le 3$. Moreover, $\{y, a, c', z\}$ induces a diamond in $F$ with nonadjacent tips $y, c'$ and $c_y = c_a = c_{c'} = 1$; up to orientation sign (Proposition~\ref{prop:capped_ring_semantics}), extracting $[x_y^1 x_{c'}^1]$ from $\GraphPoly(F[\{y, a, c', z\}])$ leaves $\pm(x_z - x_a)(x_z + x_a)^2$, whose $[x_z^2 x_a^1]$-coefficient is $\pm 1 \neq 0$. Nonpayment of $c$ on $F$ requires $c_z = b_z - 1 \ge 3$, so $b_z = 4$.

If $rz \in E(Y)$, then $\{x, z\}$ is a clique common to $I = \{b', r\}$, and $(10 - p_{b'}) + (10 - p_r) = 20 - p(I) \ge 17 \ge 10$ covers the caps of $\{x, z\}$. Merge $b', r$ suppressing at $\{x, z\}$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemma~\ref{lem:master_m3}), release $x$, and extract the merged constant. On $F = Y \setminus (\{x\} \cup I)$, cap failure holds at $Q' = Q - 1_z \le 5 + 2 = 7$ (demands $c' = c - 1_z$, so $c'_z = 2$). For every nonempty $S \subseteq V(F) \setminus \{y, a, c', z\}$, the omitted set $V(Y) \setminus (S \cup I)$ contains $\{x, y, a, c', z\}$ ($\DelPot \ge 12$), giving excess $\le h + 12 - p(I) - 12 \le 11$, so $F \setminus \{y, a, c', z\}$ survives at caps $10 - Q'$ by Theorem~\ref{thm:loaded_minimum_properties}, whereas the diamond $\{y, a, c', z\}$ now pays $c'$ at $x_y^1 x_{c'}^1 x_z^2 x_a^1$, contradicting Master Lemma~\ref{lem:master_m1}. Thus $rz \notin E(Y)$.

\emph{Step 3: Proving $ry \in E(Y)$ for every $r \in R_0$, and $K_9$ contradiction.} Suppose $ry \notin E(Y)$ for some $r \in R_0$. Then $\{y, b', r\}$ is an independent triple in $Y$ with $p_y \le 5$ and $p(I) \le 3$, so $p_y + p(I) \le 8$. In $(Y, p)$, first merge $y$ and $b'$ suppressing at the common clique $\{a, z\}$ (cap sum $20 - p_y - p_{b'} \ge 12 \ge 10$, yielding merged hub $m_1$ of cap $L_1 \ge 10 - p_y - p_{b'}$ with $L_1 \le 10$); then merge $m_1$ and $r$ suppressing at $\{x\}$ (cap $10 - p_x = 10$, yielding merged hub $m_2$ of cap $L_2 = L_1 + (10 - p_r) - 10 \ge 10 - (p_y + p(I)) \ge 2 \ge 0$; Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemma~\ref{lem:master_m3}). Sequentially release $x$ ($b_x = 1 - 1 = 0$), $a$ ($b_a = 2 - 1 - 1 = 0$), $c'$ ($b_{c'} = 2 - 2 = 0$), and $z$ ($b_z = 4 - 1 - 3 = 0$), and extract $[m_2^0]$. Cap failure persists on $Y' := Y \setminus (\{x, a, c', z\} \cup \{y, b', r\}) \neq \emptyset$ at charges $q' = p|_{Y'} + d_{\{y, b', r\}} \le 5 + 3 = 8$ (so singleton excesses are $\le 2 \le 4$ and pair excesses are $\le 1 + 8 + 8 - 12 = 5 \le 8$). For any nonempty $G \subseteq V(Y')$, put $V := V(F) \setminus (G \cup \{y\}) \supseteq \{a, c', z\}$ inside $F = Y \setminus (\{x\} \cup I)$. Subtracting cut edges gives
\[
e(G) + q'(G) - 6|G| = h + 18 - (p_y + p(I)) - \DelPot(\{x\} \cup V) = h + 13 - (p_y + p(I)) - \PiPot_F(V).
\]
We claim $\PiPot_F(V) \ge 13$: since $|V| \ge 3$, $\PiPot_F(V) \ge 12$ by Master Lemma~\ref{lem:master_m1}; if $\PiPot_F(V) = 12$, then because $y$ sees $a, z \in V$ ($d_V(y) \ge 2$), $W := V \cup \{y\}$ ($|W| \ge 4$) satisfies $\PiPot_F(W) = 12 + 4 + 1 - d_V(y) \le 15$. Restricting $(F, Q)$ to $W$ with omitted contacts charged $q_W = Q|_W + d_{F \setminus W}$ preserves the induced $3$-vertex $c$-unit path $(y, a, c')$ with $q_W(a), q_W(c') \ge 1$, so Lemma~\ref{lem:three_unit_path_charge_thresholds} excludes $\PiPot_F(W) \le 14$ and at $\PiPot_F(W) = 15$ requires $d_V(y) = 2$ and $q_W(y) \le 1$, contradicting $q_W(y) = 10 + 1 - d_W(y) = 9$. Hence $\PiPot_F(V) \ge 13$, giving $e(G) + q'(G) - 6|G| \le 11 + 13 - 13 = 11$ for all nonempty $G \subseteq V(Y')$, contradicting Theorem~\ref{thm:loaded_minimum_properties}.

Consequently, every $r \in R_0$ ($|R_0| \ge 4$) satisfies $rz \notin E(Y)$ and $ry \in E(Y)$, so $I_r := \{z, r\} \subseteq (N_Y(x) \cap N_Y(y)) \setminus A$ is a nonadjacent pair. Applying Step 1 to each $I_r$ ($r \in R_0$) gives $p_y = 1$ (hence $|N_Y(y) \setminus \{z, a\}| = 10 - 2 = 8$) and shows that $N_Y(y) \setminus \{z, a, r\}$ is a clique for every $r \in R_0$. Any two distinct vertices $u, v \in N_Y(y) \setminus \{z, a\}$ avoid at least $|R_0| - 2 \ge 2$ choices of $r \in R_0$, hence lie together in $N_Y(y) \setminus \{z, a, r\}$ and are adjacent in $Y$. Thus $\{y\} \cup (N_Y(y) \setminus \{z, a\}) \cong K_9$, contradicting Theorem~\ref{thm:no_biplanar_k9}. This proves (ii), and (iii) is immediate from (i) and (ii).
\end{proof}

\begin{lemma}[Two private members of a double triangle at an isolated unit]\label{lem:double_triangle_two_private_members}
Let $(Y, p)$ be a least-order loaded failure (Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}). If $x \in L$ is isolated in $Y[L]$, sees a triangle $A \subseteq W$ of doubles, and $N_Y(x) \setminus A$ contains two nonadjacent vertices, then at least two vertices $w \in A$ satisfy $N_Y(w) \cap L = \{x\}$, and any unit $y \in L \setminus \{x\}$ touching the third vertex of $A$ is also isolated in $Y[L]$.
\end{lemma}
\begin{proof}
Let $I \subseteq N_Y(x) \setminus A$ be two nonadjacent vertices (necessarily nonunits since $x$ is isolated in $Y[L]$). By Lemma~\ref{lem:residual_unit_leaf_potential}, $F := Y \setminus (\{x\} \cup I)$ with $Q = p|_F + d_I$ and $c = b|_F - d_x$ is a proper charged restriction at excess $H = h + 7 - p(I) \le 18$ in which all three vertices of $A$ and all vertices of $L \setminus \{x\}$ are $c$-units. Because $x$ is isolated in $Y[L]$, Lemma~\ref{lem:double_pair_unit_connections_le_two} applied to each edge of $A$ shows that any component of $Y[L \setminus \{x\}]$ touches at most one vertex of $A$.

Suppose two distinct vertices $a_1, a_2 \in A$ had unit neighbors $y_1, y_2 \in L \setminus \{x\}$. Then $y_1 \neq y_2$, $y_1$ misses $A \setminus \{a_1\}$, and $y_2$ misses $A \setminus \{a_2\}$. If $y_1 y_2 \in E(Y)$, then $(y_1, a_1, a_2, y_2)$ is an induced $4$-cycle of $c$-units in $F$; up to orientation sign (Proposition~\ref{prop:capped_ring_semantics}), the two cyclic orientations of a $4$-cycle contribute with equal sign $(-1)^0 + (-1)^4 = 2$ to $\coeff{x_{y_1}^1 x_{a_1}^1 x_{a_2}^1 x_{y_2}^1}{\GraphPoly(F[\{y_1, a_1, a_2, y_2\}])} = \pm 2 \neq 0$, contradicting nonpayment of $c$. If $y_1 y_2 \notin E(Y)$, then $A \cup \{y_1, y_2\}$ is a $c$-unit triangle $A$ with two independent induced $c$-unit leaves, requiring $H \ge 12 + 4 \cdot 2 = 20 > 18$ by Lemma~\ref{lem:residual_unit_leaf_potential}, a contradiction. Likewise, if a unit $y_1 \in L \setminus \{x\}$ touching $a_1 \in A$ had a unit mate $m_1 \in L$, then $m_1$ would miss $A$ (by Theorem~\ref{thm:short_clique_boundary} at $a_1$ and Lemma~\ref{lem:double_pair_unit_connections_le_two} on $A \setminus \{a_1\}$), making $A \cup \{y_1, m_1\}$ a $c$-unit triangle with two successive induced $c$-unit leaves and again requiring $H \ge 20 > 18$ by Lemma~\ref{lem:residual_unit_leaf_potential}.
\end{proof}

\begin{lemma}[Active neighbors at a charged residual unit edge and excess-fourteen triangle]\label{lem:charged_unit_edge_four_active_neighbors}
Let $(F, Q, c)$ be a proper charged restriction of $(Y, p)$ (Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, Lemma~\ref{lem:master_m1}) of order $|F| \ge 9$ with excess $H = \PiPot_F(F)$.
\begin{enumerate}[label=(\roman*)]
\item If $H \le 13$ and $ab' \in E(F)$ is an edge of $c$-units ($c_a = c_{b'} = 1$), then $Q_a \le 2$ and $Q_{b'} \le 2$.
\item If $H \le 13$ and $a, b' \in V(F)$ are adjacent $c$-units with $Q_a \ge 1$ sharing a common neighbor $w \in N_F(a) \cap N_F(b')$ of residual demand $c_w = 2$, then on a least-order strict superset $X \subseteq V(F)$ of $U := \{a, b', w\}$ satisfying $\PiPot_F(X) \le 13$ (with $q = Q|_X + d_{F \setminus X}$), one has $|X| \ge 9$, $q_a = 2$, $q_{b'} \le 2$, and $S_a := N_X(a) \setminus U \subseteq N_F(a) \setminus U$ is an exterior $7$-clique containing at least four pairwise adjacent centers of $T$.
\item If $H \le 14$, $c_v \le b_v$ for all $v \in V(F)$, and $C = \{u_1, u_2, u_3\} \subseteq V(F)$ is a triangle of $c$-units with $Q(C) > 0$ such that at most two $c$-units in $V(F) \setminus C$ are complete to $C$, let $X \subseteq V(F)$ minimize $|X|$ subject to $C \subseteq X$, $|X| \ge 5$, and $\PiPot_F(X) \le 14$, with $q = Q|_X + d_{F \setminus X}$. Then $|X| \ge 9$ and $q_{u_1} = q_{u_2} = q_{u_3} = \alpha \in \{1, 2\}$:
\begin{itemize}
\item if $\alpha = 2$ (in particular whenever $Q_u \ge 2$ on $C$), then for each $i \in \{1, 2, 3\}$, $S_i := N_X(u_i) \setminus C$ is an exterior $7$-clique containing at least four pairwise adjacent centers of $T$, and every $s \in X \setminus C$ complete to $C$ satisfies $c_s \ge 3$;
\item if $\alpha = 1$, then $Q|_C \equiv 1$, $N_F(C) \subseteq X$, and for any prescribed $v \in V(F) \setminus C$, either $c_v \ge 1 + d_C(v)$ or $v$ is complete to $C$ and each $S_i \setminus \{v\}$ is an exterior $7$-clique containing at least four pairwise adjacent centers of $T \setminus \{v\}$.
\end{itemize}
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Part (i).} Since $|F| \ge 9 \ge 4$ and $\PiPot_F(F) \le 13$, choose $X \subseteq V(F)$ of minimum order such that $\{a, b'\} \subseteq X$, $|X| \ge 4$, and $H' := \PiPot_F(X) \le 13$, and put $q := Q|_X + d_{F \setminus X}$ ($q_a \ge Q_a$, $q_{b'} \ge Q_{b'}$). For $4 \le n = |X| \le 7$, $\PiPot_F(X) = 4n + c(X) - e(X) \ge \frac{n(11 - n)}{2} \ge 14 > 13$; for $n = 8$, $\PiPot_F(X) = 12 + \sum_{v \in X}(c_v - 1) + (\binom{8}{2} - e(X)) \le 13$ requires at least $7$ $c$-units and at most $1$ missing edge, yielding a connected $c$-unit subgraph of order $\ge 7 > 3$ in $F$, contradicting Lemma~\ref{lem:excess_thirteen_unit_component_le_three}. Hence $|X| \ge 9$. By Master Lemma~\ref{lem:master_m1} ($\PiPot_F \ge 12$ at order $\ge 3$), $q_v = H' + 6 - \PiPot_F(X \setminus \{v\}) \le 7$ for all $v \in X$, $q_u + q_v + [uv \in E(F)] \le 13$ for all distinct $u, v \in X$, and for every $v \in X \setminus \{a, b'\}$ we have $|X \setminus \{v\}| \ge 8 \ge 4$, so minimality of $|X|$ gives $\PiPot_F(X \setminus \{v\}) \ge 14$ and $q_v \le 5$.

Suppose $\alpha := q_a \ge 3$ (the case $q_{b'} \ge 3$ is symmetric). Every $s \in N_X(a) \setminus \{b'\}$ satisfies $q_s \ge \alpha$ (otherwise deleting $s$ exempting $a$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} and Lemma~\ref{lem:master_m2} and releasing $\{a, b'\}$ of $\PiPot_F(\{a, b'\}) = 9$ leaves $|X| - 3 \ge 6$ vertices at charges $\le 8$ with subset excesses $\le 13 + 6 - 9 = 10 \le 11$, impossible). Every pair $s_1, s_2 \in N_X(a) \setminus \{b'\}$ is adjacent: if $s_1 s_2 \notin E(X)$, then $3 \le \alpha \le q_{s_1}, q_{s_2} \le 5$ gives $(10 - q_{s_1}) + (10 - q_{s_2}) \ge 10 > 10 - \alpha$ and $q_{s_1} + q_{s_2} \ge 6$, so merging $s_1, s_2$ suppressing at $\{a\}$ (Lemma~\ref{lem:master_m3}) and releasing $\{a, b'\}$ leaves $|X| - 4 \ge 5$ vertices at charges $\le 9$ (pair sums $+ [uv \in E] \le 13 + 4 = 17 \le 20$) with subset excesses $\le 13 + 12 - 6 - 9 = 10 \le 11$, impossible. Thus $K := \{a\} \cup (N_X(a) \setminus \{b'\})$ is a clique of order $n = 11 - \alpha \le 8$ (Theorem~\ref{thm:no_biplanar_k9}) with $q|_K \ge \alpha$ and $\frac{n(\alpha - 2)}{2} \le e(K) + q(K) - 6n = H' - \PiPot_F(X \setminus K) \le 13 - \PiPot_F(X \setminus K)$. For $\alpha \ge 4$, $n \le 7$ leaves $|X \setminus K| \ge 2$ ($\PiPot_F(X \setminus K) \ge 9$) while $\frac{n(\alpha - 2)}{2} \ge 7 > 13 - 9 = 4$, impossible. For $\alpha = 3$ ($n = 8$, lower bound $4$), $\PiPot_F(X \setminus K) \le 9$ forces $|X \setminus K| \in \{1, 2\}$: if $|X \setminus K| = 2$ ($X \setminus K = \{b', r\}$), $\PiPot_F(\{b', r\}) \le 9$ forces $c_r = 1$ and $b'r \in E(X)$ while $ar \notin E(X)$, giving an induced $3$-vertex $c$-unit path $(a, b', r)$ with $q_a = 3 > 0$ at $H' \le 13$, contradicting Lemma~\ref{lem:three_unit_path_charge_thresholds}; if $X \setminus K = \{b'\}$ ($|X| = 9$, $\PiPot_F(\{b'\}) = 5$), then $4 + \sum_{v \in K}(q_v - 3) \le 13 - 5 = 8$ leaves at least $4$ vertices $v \in K$ with $q_v = 3$ and $d_X(v) \le 8$, hence $c_v = d_X(v) + 3 - 10 = 1$, forming a connected $c$-unit $4$-clique in $F$, contradicting Lemma~\ref{lem:excess_thirteen_unit_component_le_three}. Thus $Q_a \le q_a \le 2$ and $Q_{b'} \le q_{b'} \le 2$.

\emph{Part (ii).} Let $X \subseteq V(F)$ minimize $|X|$ among strict supersets of $U = \{a, b', w\}$ with $H' := \PiPot_F(X) \le 13$, and put $q := Q|_X + d_{F \setminus X}$. Because $c_w = 2$, $\PiPot_F(X) \ge \frac{|X|(11 - |X|)}{2} + 1 \ge 15 > 13$ for $4 \le |X| \le 7$, while at $|X| = 8$ the bound $\PiPot_F(X) \le 13$ forces $X \cong K_8$ with seven $c$-units and one $c$-double $w$, forbidden on $(F, Q)$ by Lemma~\ref{lem:excess_thirteen_unit_component_le_three}. Thus $|X| \ge 9$, giving $q \le 7$ on $X$, $q_u + q_v + [uv \in E(F)] \le 13$ on pairs, $q \le 5$ on $X \setminus U$ by minimality of $X$, and $1 \le q_a \le 2$, $q_{b'} \le 2$ by Part (i) applied to $(X, q)$. Every $s \in N_X(a) \setminus \{b'\}$ satisfies $q_s \ge q_a \ge 1$ (deleting lower $s$ exempting $a$ and releasing $\{a, b'\}$ gives excess $\le 13 + 6 - 9 = 10$). Moreover, $S_a = N_X(a) \setminus U$ is a clique: any nonadjacent $s_1, s_2 \in S_a$ have $1 \le q_{s_1}, q_{s_2} \le 5$ (caps $\ge 5$ summing to $\ge 10 > 10 - q_a$), and merging $s_1, s_2$ suppressing at $\{a\}$ (Lemma~\ref{lem:master_m3}) allows sequential release of $a, b', w$ ($w$ loses $a$ and $b'$, dropping $c_w = 2 \to 0$, with $\PiPot_F(\supseteq U) \ge 12$), giving charges $\le 7$ and subset excesses $\le 13 + 12 - 2 - 12 = 11$, impossible. Since $|S_a| = 9 - q_a$ and $\{a\} \cup S_a$ is a clique, Theorem~\ref{thm:no_biplanar_k9} forces $9 - q_a \le 7$, so $q_a = 2$ and $|S_a| = 7$ (with $q \ge 2$ on $S_a \cup \{w\}$).

By Theorem~\ref{thm:no_biplanar_k9} on $\{a, w\} \cup S_a$, pick $r \in S_a$ with $rw \notin E(X)$. Since $2 \le q_r \le 5$ and $2 \le q_w \le 7$, $(10 - q_r) + (10 - q_w) \ge 5 + 3 = 8 = 10 - q_a$. Merge $r, w$ suppressing at $\{a\}$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemma~\ref{lem:master_m3}), release $a, b'$, and extract the merged constant. On $J := X \setminus (U \cup \{r\})$ ($|J| = |X| - 4 \ge 5$) at charges $q' = q|_J + d_{\{r, w\}} \le 9$ (pair sums $+ [uv \in E] \le 17$), every proper nonempty subset omits $\{a, b'\}$ and $\ge 1$ more vertex ($\PiPot_F \ge 12$) so has excess $\le 13 + 12 - 4 - 12 = 9 \le 11$, while $\text{excess}_{q'}(J) \le 13 + 12 - 4 - 9 = 12$. By Master Lemma~\ref{lem:master_m1}, $(J, q', c')$ ($c' = c|_J - d_{\{a, b'\}} \ge 1$) is a proper charged restriction at $\PiPot_J(J) = 12$. Because $\frac{n(11 - n)}{2} \ge 14 > 12$ for $5 \le n \le 7$, $|J| \ge 8$. If $|J| \ge 9$, every $u \in S_a \setminus \{r\}$ ($6$-clique) saw $r \in S_a$ so has $q'_u \ge 2 + 1 = 3 \ge 2$; Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} at excess $12$ permits at most one $c'$-unit in $S_a \setminus \{r\}$, leaving at least five ($\ge 4$) vertices in $S_a \setminus \{r\}$ with $b_u \ge c_u \ge c'_u + 1 \ge 3$ ($u \in T$). If $|J| = 8$, then $|X| = 12$, $|X \setminus U| = 9$, $|S_a| = 7$, and $|N_X(b') \setminus U| = 9 - q_{b'} \ge 7$, so $|S_a \cap (N_X(b') \setminus U)| \ge 7 + 7 - 9 = 5$; removing $r$ leaves at least four vertices in $(S_a \setminus \{r\}) \cap N_X(b') \subseteq J$, each satisfying $b_u \ge c_u = c'_u + 2 \ge 3$ ($u \in T$).

\emph{Part (iii).} Let $X \subseteq V(F)$ minimize $|X|$ subject to $C \subseteq X$, $|X| \ge 5$, and $H' := \PiPot_F(X) \le 14$, with $q = Q|_X + d_{F \setminus X}$. For $n = |X| \in \{5, 6\}$, $\PiPot_F(X) \ge \frac{n(11 - n)}{2} = 15 > 14$. Every vertex of $X \setminus C$ that is not a $c$-unit complete to $C$ contributes at least $1$ to $\sum_{v \in X}(c_v - 1) + (\binom{n}{2} - e(X)) = \PiPot_F(X) - \frac{n(11 - n)}{2}$; since at most $2$ vertices of $X \setminus C$ are $c$-units complete to $C$, $n = 7$ gives $\PiPot_F(X) \ge 14 + (4 - 2) = 16 > 14$ and $n = 8$ gives $\PiPot_F(X) \ge 12 + (5 - 2) = 15 > 14$. Hence $|X| \ge 9$, so $q \le 8$ on $X$, $q_u + q_v + [uv \in E] \le 14$ on pairs, and $q \le 5$ on $X \setminus C$ (since $|X \setminus \{v\}| \ge 8 \ge 5$). Lower-charge deletion exempting $u_i \in C$ and releasing the remaining $2$ or $3$ vertices of $C$ gives excess $\le 14 + 6 - 9 = 11$, forcing $q_{u_1} = q_{u_2} = q_{u_3} =: \alpha \ge 1$ and $q \ge \alpha$ on $S_i = N_X(u_i) \setminus C$ ($|S_i| = 9 - \alpha \ge 1$, so $\alpha \le 5$).

If $\alpha \ge 2$, merging any nonedge in $S_i$ (caps $\ge 5$ summing to $\ge 10 > 10 - \alpha$, charge sum $\ge 4$) suppressing at $\{u_i\}$ and releasing $C$ gives excess $\le 14 + 12 - 4 - 12 = 10 \le 11$, so each $S_i$ is a $(9 - \alpha)$-clique. By Theorem~\ref{thm:no_biplanar_k9} on $\{u_i\} \cup S_i$, $\alpha \ge 2$; if $\alpha \in \{4, 5\}$, $K_i = \{u_i\} \cup S_i$ has $|K_i| \le 6$ (so $|X \setminus K_i| \ge 3 \implies \PiPot_F(X \setminus K_i) \ge 12$) and $e(K_i) + q(K_i) - 6|K_i| \ge \frac{(10 - \alpha)(\alpha - 3)}{2} \ge 3$, giving $\PiPot_F(X) \ge 15 > 14$, impossible. Thus $\alpha \in \{2, 3\}$. For each $i \in \{1, 2, 3\}$, Theorem~\ref{thm:no_biplanar_k9} forbids $C \cup S_i$ from being a clique of size $12 - \alpha \ge 9$, so some $r \in S_i$ misses some $u_k \in C \setminus \{u_i\}$ ($C = \{u_i, u_j, u_k\}$). Merging $r, u_k$ ($(10 - q_r) + (10 - \alpha) \ge 15 - \alpha > 10 - \alpha$) suppressing at $\{u_i\}$ and releasing $\{u_i, u_j\}$ leaves $J := X \setminus (C \cup \{r\})$ ($|J| \ge 5$) at $q' = q|_J + d_{\{r, u_k\}} \le 7$, with proper subset excesses $\le 14 + 12 - 2\alpha - 12 \le 10$ and whole excess $\le 14 + 12 - 2\alpha - 9 = 17 - 2\alpha$. Survival of proper subsets forces $17 - 2\alpha \ge 12$, so $\alpha = 2$ ($|S_i| = 7$) and $(J, q', c|_J - d_{\{u_i, u_j\}})$ is a proper charged restriction at $\PiPot_J(J) \le 13$ of order $|J| \ge 8$ (Master Lemma~\ref{lem:master_m1}). Every $s \in X \setminus C$ complete to $C$ lies in $J$ and satisfies $c_s \ge 1 + 2 = 3$. On the $6$-clique $S_i \setminus \{r\}$, every vertex saw $r \in S_i$ so has $q' \ge 2 + 1 = 3$; if $|J| \ge 9$, Part (i) on $(J, q')$ allows at most one vertex of $S_i \setminus \{r\}$ to have $c' = 1$ (since $q' \ge 3 > 2$), leaving at least five centers of $T$, while if $|J| = 8$ ($|X| = 12$), $|S_i \cap S_j| \ge 7 + 7 - 9 = 5$ leaves at least four vertices in $(S_i \setminus \{r\}) \cap S_j \subseteq T$.

Finally, if $\alpha = 1$, then $1 \le Q|_C \le q|_C \equiv 1$ (so $N_F(C) \subseteq X$) and $|S_i| = 8$ ($1 \le q \le 5$ on $S_i$). Fix $v \in V(F) \setminus C$. Note that every strict superset $W \supsetneq C$ in $X$ satisfies $\PiPot_F(W) \ge 14$ (at $|W| = 4$, $\PiPot_F(C \cup \{u\}) = 16 + c_u - d_C(u) \ge 14$; at $|W| \ge 5$, $\PiPot_F(W) \ge 15$ by minimality of $X$). If some $S_i \setminus \{v\}$ contains a nonedge $\{s_1, s_2\}$, merging $s_1, s_2$ (caps $\ge 5$, sum $\ge 10 > 9$) suppressing at $\{u_i\}$ and releasing $C$ gives proper subset excesses $\le 14 + 12 - 2 - 14 = 10 \le 11$ and whole excess $\le 12$, so $c - d_C \ge 1$ on $X \setminus (C \cup \{s_1, s_2\})$, yielding $c_v \ge 1 + d_C(v)$. Otherwise each $S_i \setminus \{v\}$ is a $7$-clique (forcing $v \in S_i$ for all $i$ by Theorem~\ref{thm:no_biplanar_k9} on $\{u_i\} \cup S_i$). For each $i$, pick $r \in S_i \setminus \{v\}$ with $vr \notin E(X)$ (Theorem~\ref{thm:no_biplanar_k9} on $\{u_i, v\} \cup (S_i \setminus \{v\})$), merge $v, r$ suppressing at $\{u_i\}$, and release $C$: on $J := X \setminus (C \cup \{v, r\})$ ($|X| \ge |C \cup S_i| = 11 \implies |J| \ge 6 \implies |J| \ge 8$), $(J, q|_J + d_{\{v, r\}}, c|_J - d_C)$ is a proper charged restriction at excess $12$ where every $u \in S_i \setminus \{v, r\}$ ($6$-clique) saw $r$ so has charge $\ge 1 + 1 = 2$. At $|J| \ge 9$, Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} allows at most one $(c - d_C)$-unit in $S_i \setminus \{v, r\}$ (leaving $\ge 5$ centers in $T \setminus \{v\}$); at $|J| = 8$ ($|X| = 13$, $|X \setminus (C \cup \{v\})| = 9$), $|(S_i \setminus \{v\}) \cap (S_j \setminus \{v\})| \ge 7 + 7 - 9 = 5$ leaves at least four centers in $(S_i \setminus \{v, r\}) \cap S_j \subseteq T \setminus \{v\}$.
\end{proof}

\begin{lemma}[Vanishing charge on a single-layer residual four-path]\label{lem:single_layer_four_path_zero_charge}
Let $(F, Q, c)$ be a proper charged restriction of $(Y, p)$ (Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, Lemma~\ref{lem:master_m1}) with $|F| \ge 5$ and $H = \PiPot_F(F) \le 18$, and let $E(Y) = E_1(Y) \sqcup E_2(Y)$ be the restriction of a planar two-layer decomposition of $D$ (Definitions~\ref{def:is_planar} and~\ref{def:is_biplanar}, Lemma~\ref{lem:planar_heredity}).
\begin{enumerate}[label=(\roman*)]
\item If $U = (u_1, u_2, u_3, u_4)$ is an induced $4$-vertex path of $c$-units in $F$ whose three edges $u_1 u_2, u_2 u_3, u_3 u_4$ all belong to the same planar layer $E_\ell(Y)$ ($\ell \in \{1, 2\}$), then $Q_{u_1} = Q_{u_2} = Q_{u_3} = Q_{u_4} = 0$.
\item Consequently, in $(Y, p)$, if $x \in L$ is isolated in $Y[L]$ and $U = (a_1, a_2, a_3, a_4) \subseteq N_Y(x) \cap W$ is an induced $4$-vertex path of doubles whose three edges lie in a single planar layer $E_\ell(Y)$, then every nonadjacent pair $B \subseteq N_Y(x) \setminus U$ is completely anticomplete to $U$ in $Y$, and if such a pair $B$ exists then $p_{a_1} = p_{a_2} = p_{a_3} = p_{a_4} = 0$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Part (i).} Note $\PiPot_F(U) = 4 \cdot 4 + 4 - 3 = 17$. For either endpoint $j \in \{u_1, u_4\}$, $U \setminus \{j\}$ is an induced $3$-vertex $c$-unit path with $\PiPot_F(U \setminus \{j\}) = 13$, and every strict superset $W \supsetneq U \setminus \{j\}$ in $F$ omitting $j$ satisfies $\PiPot_F(W) \ge 15$: otherwise restricting $(F, Q)$ to $W$ ($|W| \ge 4$) at charges $Q|_W + d_{F \setminus W}$ gives a proper charged restriction at excess $\le 14$ in which $U \setminus \{j\}$ is an induced $3$-vertex $c$-unit path positively charged at its neighbor of $j$, contradicting Lemma~\ref{lem:three_unit_path_charge_thresholds}.

Choose $X \subseteq V(F)$ of minimum order strictly containing $U$ with $H' := \PiPot_F(X) \le 18$ (possible since $|F| \ge 5 > |U|$), and set $q := Q|_X + d_{F \setminus X}$. If $|X| = 5$ ($X = U \cup \{v\}$), then $\PiPot_F(X) = 17 + 4 + c_v - d_U(v) \le 18$ forces $c_v = 1$ and $d_U(v) = 4$; on the induced $c$-unit diamond $\{v, u_2, u_1, u_3\}$, extracting $[x_{u_1}^1 x_{u_3}^1]$ yields, up to orientation sign (Proposition~\ref{prop:capped_ring_semantics}), $\pm(x_v - x_{u_2})(x_v + x_{u_2})^2$, whose $[x_v^2 x_{u_2}^1]$-coefficient is $\pm 1 \neq 0$, paying $c$. Thus $|X| \ge 6$, so $\PiPot_F(X \setminus \{v\}) \ge 19$ and $q_v = H' + 6 - \PiPot_F(X \setminus \{v\}) \le 5$ for all $v \in X \setminus U$, while $q_u \le 10$ on $U$.

Suppose for contradiction that $Q(U) > 0$, so $q(U) > 0$. If $q_{u_1} < q_{u_2}$, deleting $u_1$ exempting $u_2$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemma~\ref{lem:master_m2}) and releasing $(u_2, u_3, u_4)$ leaves nonempty $X \setminus U$ at charges $\le 6$, where every nonempty $S \subseteq X \setminus U$ omits $X \setminus (S \cup \{u_1\}) \supseteq U \setminus \{u_1\}$ (missing $u_1$, so $\PiPot_F \ge 13$) and hence has excess $\le 18 + 6 - q_{u_1} - 13 \le 11$, contradicting Theorem~\ref{thm:loaded_minimum_properties}. Thus $q_{u_1} \ge q_{u_2}$ and symmetrically $q_{u_4} \ge q_{u_3}$, so without loss of generality $g := q_{u_1} \ge 1$.

Every $s \in N_X(u_1) \setminus \{u_2\}$ satisfies $q_s \ge g$ (else delete $s$ exempting $u_1$ and release $U$ of $\PiPot_F(U) = 17$ via Lemma~\ref{lem:residual_unit_leaf_potential}, leaving nonempty $X \setminus (U \cup \{s\})$ at charges $\le 6$ with subset excesses $\le 18 + 6 - 17 = 7 \le 11$), and $N_X(u_1) \setminus \{u_2\}$ is a clique (else merge nonadjacent $s_1, s_2 \in N_X(u_1) \setminus \{u_2\}$ of caps $\ge 5$ summing to $\ge 10 > 10 - g$ suppressing at $\{u_1\}$ via Lemma~\ref{lem:master_m3} and release $U$, leaving nonempty $X \setminus (U \cup \{s_1, s_2\})$ at charges $\le 7$ with subset excesses $\le 18 + 12 - 2 - 17 = 11$). Moreover, $N_X(u_1) \setminus \{u_2\} \neq \emptyset$, else $d_X(u_1) = 1 \implies q_{u_1} = 10$ and $\PiPot_F(X \setminus \{u_1\}) = H' + 6 - 10 \le 14$ on $X \setminus \{u_1\} \supsetneq U \setminus \{u_1\}$, impossible. Therefore $C := \{u_1\} \cup (N_X(u_1) \setminus \{u_2\})$ is a clique of order $n = 11 - g \le 8$ (Theorem~\ref{thm:no_biplanar_k9}) with $3 \le g \le 5$ and
\[
\frac{(11 - g)(g - 2)}{2} \le e(C) + q(C) - 6n = H' - \PiPot_F(X \setminus C) \le 18 - 13 = 5,
\]
forcing $g = 3$, $n = 8$, and $\PiPot_F(X \setminus C) \le 14$, whence $X \setminus C = U \setminus \{u_1\}$. Thus $|X| = 11$ and $A := X \setminus U = C \setminus \{u_1\}$ is a $7$-clique complete to $u_1$. Since $u_4$ misses $u_1$ and $u_2$, $d_X(u_4) \le 1 + |A| = 8 \implies q_{u_4} \ge 3 > 0$; repeating the same argument at $u_4$ on $X$ shows that $u_4$ is also complete to $A$.

Without loss of generality, the three path edges $u_1 u_2, u_2 u_3, u_3 u_4$ lie in $E_1(Y)$. Put $K := A \cup \{u_1, u_4\}$ ($|K| = 9$); in $Y$, every pair in $K$ is adjacent except $u_1 u_4 \notin E(Y)$. By Lemma~\ref{lem:planar_heredity}, $H_2 := (K, E_2(Y) \cap \binom{K}{2})$ is planar. In layer $1$, take the subgraph on $K \cup \{u_2, u_3\}$ retaining all edges of $E_1(Y) \cap \binom{K}{2}$ together with only the three path edges $u_1 u_2, u_2 u_3, u_3 u_4$, and contract the connected branch set $\{u_1, u_2, u_3\}$ onto $u_1$ (keeping all vertices of $A \cup \{u_4\}$ as singletons). By Lemma~\ref{lem:planar_heredity}, the resulting simple graph $H_1'$ on $K$ is planar and has edge set $(E_1(Y) \cap \binom{K}{2}) \sqcup \{u_1 u_4\}$, so $H_1' \sqcup H_2 = K_9$ is biplanar (Definition~\ref{def:is_biplanar}), contradicting Theorem~\ref{thm:no_biplanar_k9}. Hence $Q|_U \equiv 0$.

\emph{Part (ii).} For isolated $x \in L$ and nonadjacent $B \subseteq N_Y(x) \setminus U$, Lemma~\ref{lem:residual_unit_leaf_potential} gives a proper charged restriction $F = Y \setminus (\{x\} \cup B)$ ($|F| \ge 9 - 3 = 6 \ge 5$) with $Q = p|_F + d_B$, $c = b|_F - d_x$, and $H = h + 7 - p(B) \le 18$ in which $U$ is an induced single-layer $4$-path of $c$-units. Part (i) yields $p|_U + d_B|_U = Q|_U \equiv 0$.
\end{proof}

\subsection{Crowded Low Centers and the Unconditional Claw and Triangle Dichotomy}

\begin{lemma}[Unit independence, common-neighbor cliques, and double sharing at crowded low centers]\label{lem:crowded_low_center_cliques_and_sharing}
Let $(Y, p)$ be a least-order loaded failure (Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}), let $z \in T_3$ be a low center ($b_z = 3$), and put $A := N_Y(z) \cap L$ (so $l_z = |A|$).
\begin{enumerate}[label=(\roman*)]
\item If $l_z \ge 5$, then $A$ is an independent set in $Y$, and for every $x \in A$, the common neighborhood $N_Y(z) \cap N_Y(x)$ is a clique in $Y$.
\item If $l_z \ge 6$, then at most one double $w \in N_Y(z) \cap W$ satisfies $|N_Y(w) \cap A| \ge 2$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1: Independence of $A$ for $l_z \ge 5$.} Suppose $x, y \in A$ are adjacent. By Lemma~\ref{lem:matched_unit_load_le_one}, $p_x \le 1$, so $|N_Y(x) \setminus \{y, z\}| = 9 - p_x \ge 8$. By Theorem~\ref{thm:no_biplanar_k9} applied to $\{x\} \cup (N_Y(x) \setminus \{y, z\})$, choose a nonadjacent pair $I \subseteq N_Y(x) \setminus \{y, z\}$ (disjoint from $L$ by Theorem~\ref{thm:unit_sites_matching}). Since $p \le 5$ on $I$, the caps of $I$ sum to $20 - p(I) \ge 10 \ge 10 - p_x$; merge $I$ suppressing at $\{x\}$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemma~\ref{lem:master_m3}), release $x$ then $y$, and extract the merged constant. On $R := Y \setminus (I \cup \{x, y\})$ ($|R| \ge 5$) at charges $q = p|_R + d_I \le 7$, proper nonempty subsets omit $\{x, y\}$ and $\ge 1$ further vertex ($\DelPot \ge 12$) so have excess $\le h + 12 - p(I) - 12 \le 11$, while $\text{excess}_q(R) = h + 12 - p(I) - \DelPot(\{x, y\}) \le 11 + 12 - 9 = 14$. By Master Lemma~\ref{lem:master_m1}, $(R, q, b|_R - d_{\{x, y\}})$ is a proper charged restriction at $\PiPot_R(R) \le 14$. Because $I \cap L = \emptyset$, at least three units $u_1, u_2, u_3 \in A \setminus \{x, y\}$ survive in $R$ with residual demand $1$ adjacent to $z$ (residual demand $3 - 2 = 1$). By Theorem~\ref{thm:unit_sites_matching}, $\{u_1, u_2, u_3\}$ spans at most one edge, so $\{z, u_1, u_2, u_3\}$ induces either a $4$-vertex tree $K_{1, 3}$ ($\PiPot_R \ge 17$ by Lemma~\ref{lem:residual_unit_leaf_potential}) or a triangle with a leaf ($\PiPot_R \ge 16$ by Lemma~\ref{lem:residual_unit_leaf_potential}), contradicting $\PiPot_R(R) \le 14$.

\emph{Step 2: Common-neighbor clique for $l_z \ge 5$.} By Step 1, $N_Y(z) \cap N_Y(x) \cap L = \emptyset$ for every $x \in A$. Suppose $B \subseteq N_Y(z) \cap N_Y(x)$ is a nonadjacent pair (hence disjoint from $L$). By Lemma~\ref{lem:low_center_two_mark_suppression} at $(x, z, B)$, $F := Y \setminus (B \cup \{x\})$ at charges $Q = p|_F + d_B - 1_z \le 7$ and demands $c = b|_F - d_x - 1_z \ge 0$ admits no $c$-payment on $\ge 2$ vertices and has $4|F| + c(F) - e(F) = h + 6 - p(B) \le 17$, with $c_z = 1$ and all $|A \setminus \{x\}| \ge 4$ vertices of $A \setminus \{x\}$ surviving as independent $c$-units adjacent to $z$. Any vertex $m \in V(F)$ with $c_m = 0$ must satisfy $b_m = 1$, $m \neq z$, and $mx \in E(Y)$, so $m \in L \setminus A$ is the unique unit mate of $x$ (missing $A \setminus \{x\}$ by Theorem~\ref{thm:unit_sites_matching} and missing $N_Y(x) \cap W$ by Theorem~\ref{thm:short_clique_boundary}). If such $m$ exists, put $F' := F \setminus \{m\}$ with $Q' = Q|_{F'}$ and $c' = c|_{F'} - d_m|_{F'}$: then $c' \ge 1$ everywhere on $F'$, no nonempty $S \subseteq V(F')$ pays $c'$ (adjoining $m$ at $x_m^0$ forces all edges between $m$ and $S$ into $S$, producing a $c$-payment on $S \cup \{m\}$ of size $\ge 2$), and $\PiPot_{F'}(F') = (h + 6 - p(B)) - (c_m + 4) \le 13$; if no such $m$ exists, put $(F', Q', c') = (F, Q, c)$ ($\PiPot_{F'}(F') \le 17$). In both cases $(F', Q', c')$ is a proper charged restriction containing $\{z\} \cup A' \cong K_{1, 4}$ of $c'$-units for a $4$-element subset $A' \subseteq A \setminus \{x\}$, contradicting $\PiPot_{F'}(F') \ge 4 \cdot 5 + 1 = 21$ (Lemma~\ref{lem:residual_unit_leaf_potential}).

\emph{Step 3: At most one shared double for $l_z \ge 6$.} Assume $l_z \ge 6$ and distinct $w, v \in N_Y(z) \cap W$ each see at least two units in $A$. By Step 1, $A$ is independent, so distinct vertices of $A$ lie in distinct components of $Y[L]$ (Theorem~\ref{thm:unit_sites_matching}).
\begin{itemize}
\item \emph{Case 1: Overlapping owner sets.} Suppose some $u_0 \in A$ sees both $w$ and $v$. By Step 2 applied to $(u_0, z)$, $wv \in E(Y)$. Applying Lemma~\ref{lem:double_pair_unit_connections_le_two} to the double edge $wv$ shows that $u_0$ is the unique vertex of $A$ seeing both $w$ and $v$. Choose $u_1 \in (N_Y(w) \cap A) \setminus \{u_0\}$ and $u_2 \in (N_Y(v) \cap A) \setminus \{u_0\}$ (so $u_1 v, u_2 w \notin E(Y)$), and put $U := \{u_0, u_1, u_2, z, w, v\}$. Up to orientation sign (Proposition~\ref{prop:capped_ring_semantics}), extracting $[x_{u_0}^1 x_{u_1}^1 x_{u_2}^1]$ from $\GraphPoly(Y[U])$ yields
\begin{align*}
&\pm (-(x_z + x_w))(-(x_z + x_v))(x_z x_w + x_z x_v + x_w x_v)(x_z - x_w)(x_z - x_v)(x_w - x_v) \\
&\qquad = \pm (x_z^2 - x_w^2)(x_z^2 - x_v^2)(x_w - x_v)(x_z x_w + x_z x_v + x_w x_v).
\end{align*}
At $x_z^2 x_w^2 x_v^3$, since $(x_w - x_v)(x_z x_w + x_z x_v + x_w x_v)$ has $x_z$-degree $1$, the $x_z^2$-contribution must take $x_z^2(-x_v^2) + (-x_w^2)x_z^2$ from $(x_z^2 - x_w^2)(x_z^2 - x_v^2)$ times the $x_z^0$-part $x_w x_v(x_w - x_v) = x_w^2 x_v - x_w x_v^2$; only $x_z^2(-x_v^2)(x_w^2 x_v) = -x_z^2 x_w^2 x_v^3$ hits $x_z^2 x_w^2 x_v^3$, giving nonzero coefficient $\mp 1 \neq 0$.

\item \emph{Case 2: Disjoint owner sets.} Choose distinct $u_1, u_2 \in N_Y(w) \cap A$ and $u_3, u_4 \in N_Y(v) \cap A$ (with $u_1, u_2$ missing $v$ and $u_3, u_4$ missing $w$), set $\varepsilon := [wv \in E(Y)] \in \{0, 1\}$, and put $U := \{u_1, u_2, u_3, u_4, z, w, v\}$. Up to orientation sign (Proposition~\ref{prop:capped_ring_semantics}), extracting $[x_{u_1}^1 x_{u_2}^1 x_{u_3}^1 x_{u_4}^1]$ from $\GraphPoly(Y[U])$ yields
\[
\begin{aligned}
&\pm (x_z - x_w)(x_z + x_w)^2 (x_z - x_v)(x_z + x_v)^2 (x_w - x_v)^\varepsilon \\
&\qquad = \pm (x_z^3 + x_z^2 x_w - x_z x_w^2 - x_w^3)(x_z^3 + x_z^2 x_v - x_z x_v^2 - x_v^3)(x_w - x_v)^\varepsilon.
\end{aligned}
\]
Before multiplying by $(x_w - x_v)^\varepsilon$, the $x_z^2$-part of the product of the two cubics is $(x_z^2 x_w)(-x_v^3) + (-x_z x_w^2)(-x_z x_v^2) + (-x_w^3)(x_z^2 x_v) = x_z^2(-x_w^3 x_v + x_w^2 x_v^2 - x_w x_v^3)$. For $\varepsilon = 0$, the coefficient of $x_z^2 x_w^2 x_v^2$ is $\pm 1 \neq 0$; for $\varepsilon = 1$, multiplying $(-x_w^3 x_v + x_w^2 x_v^2 - x_w x_v^3)(x_w - x_v) = -x_w^4 x_v + 2 x_w^3 x_v^2 - 2 x_w^2 x_v^3 + x_w x_v^4$ gives coefficient $\pm 2 \neq 0$ at $x_z^2 x_w^3 x_v^2$.
\end{itemize}
In both cases, $|U| \ge 6 \ge 3$ and $\GraphPoly(Y[U])$ has a nonzero collected coefficient meeting $b$ on $U \setminus \{z\}$ ($1$ on the units, $\ge 2$ on $w, v$) and equal to $2 = b_z - 1$ at $z$. By Theorem~\ref{thm:short_clique_boundary}, $N_Y(z) \setminus U$ must be a clique, contradicting the fact that $|A \setminus U| \ge 6 - 4 = 2$ and $A$ is independent.
\end{proof}

\begin{lemma}[Potential of a residual double with a unit edge and independent leaves]\label{lem:double_with_unit_edge_and_leaves_potential}
\begin{enumerate}[label=(\roman*)]
\item Let $(F, Q, c)$ be a proper charged restriction of $(Y, p)$ (Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, Lemma~\ref{lem:master_m1}). Suppose $U = \{z, a, b, y_1, \dots, y_t\} \subseteq V(F)$ ($t \ge 0$) consists of a $c$-double $z$ ($c_z = 2$), two adjacent $c$-units $a, b$ ($ab, za, zb \in E(F)$), and $t$ further $c$-units $y_1, \dots, y_t$ pairwise nonadjacent and anticomplete to $\{a, b\}$, each adjacent to $z$. Then $\PiPot_F(S) \ge 4t + 1$ for every $S \subseteq V(F)$ containing $U$.
\item Consequently, in $(Y, p)$, an isolated unloaded unit $x \in L$ ($p_x = 0$) cannot share two common doubles $a, b \in N_Y(x) \cap N_Y(z) \cap W$ with an adjacent low center $z \in N_Y(x) \cap T_3$ having $l_z \ge 6$ when both $a$ and $b$ are exclusive to $x$ among $N_Y(z) \cap L$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Part (i).} Restricting $(F, Q)$ to any $S \supseteq U$ with omitted contacts charged $Q|_S + d_{F \setminus S}$ makes $\PiPot_F(S)$ the whole excess while preserving $c|_S$, so it suffices to prove $H = \PiPot_F(F) \ge 4t + 1$ by induction on $t \ge 0$. For $t = 0$, $|F| \ge |U| = 3$, so Master Lemma~\ref{lem:master_m1} gives $H \ge 12 \ge 1$.

Now let $t \ge 1$, assume the bound for $t - 1$, and suppose for contradiction that $H \le 4t$. Since $\PiPot_F(U) = 4(t + 3) + (t + 4) - (t + 3) = 4t + 13 > 4t$, choose $X \subseteq V(F)$ of minimum order containing $U$ with $H' := \PiPot_F(X) \le H \le 4t$, and set $q := Q|_X + d_{F \setminus X}$. Then $X \supsetneq U$, $q_v = H' + 6 - \PiPot_F(X \setminus \{v\}) \le H' + 6 - (H + 1) \le 5$ for all $v \in X \setminus U$ by minimality of $X$, and $q_u \le 10$ on $U$ (since $d_U(u) \ge c_u$).

Put $y := y_t$. Suppose either that some $i \in N_X(y) \setminus \{z\}$ satisfies $q_i < q_y$, or that $q_s \ge q_y$ on $N_X(y) \setminus \{z\}$ and some two vertices $i, j \in N_X(y) \setminus \{z\}$ are nonadjacent (with caps $\ge 5$ summing to $\ge 10 \ge 10 - q_y$). Delete $i$ exempting $y$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemma~\ref{lem:master_m2}) or merge $i, j$ suppressing at $\{y\}$ (Lemma~\ref{lem:master_m3}), release $y$, and extract the merged constant ($M = \{i\}$ or $\{i, j\}$). Cap failure persists on $X' := X \setminus (M \cup \{y\})$ at charges $q' = q|_{X'} + d_M$: off $U \setminus \{y\}$, $q' \le 5 + 2 = 7$, while on $U \setminus \{y\}$ every vertex $v$ satisfies $10 - q'_v = d_{X'}(v) - (c_v - d_y(v)) = d_{X'}(v) - 1 \ge 0$, so $0 \le q' \le 10$ everywhere and $q' \le p|_{X'} + d_{Y \setminus X'}$. Let $B \subseteq X'$ be an induced subgraph of minimum order failing caps $10 - q'|_B$. For every nonempty $S \subseteq B$,
\[
e(S) + q'(S) - 6|S| = H' + 6|M| - q(M) - \PiPot_F\big(X \setminus (S \cup M)\big) \le H' + 12 - \PiPot_F(\{y\}) = H' + 7 \le 4t + 7.
\]
If $B \cap (U \setminus \{y\}) = \emptyset$, then $B \subseteq X \setminus U$ (where $q' \le 7$, satisfying singleton and pair budgets) and for every nonempty $S \subseteq B$, $X \setminus (S \cup M) \supseteq U$ is proper in $X$, giving $\PiPot_F(X \setminus (S \cup M)) \ge H + 1 \ge H' + 1$ and subset excess $\le H' + 12 - (H' + 1) = 11$, contradicting Theorem~\ref{thm:loaded_minimum_properties}. Thus $B \cap (U \setminus \{y\}) \neq \emptyset$. By choice of $B$ of minimum order, every proper induced subset of $B$ survives at caps $10 - q'$, so Master Lemma~\ref{lem:master_m1} makes $(B, q'|_B, c')$ ($c' = d_B + q'|_B - 10 \ge 1$) a proper charged restriction of $(Y, p)$ with $\PiPot_B(B) \le 4t + 7$. On $X'$, every $v \in U \setminus \{y\}$ satisfies $d_{X'}(v) + q'_v - 10 = c_v - d_y(v) = 1$, so any $v \in B \cap (U \setminus \{y\})$ must retain all of its $X'$-neighbors inside $B$ to keep $c'_v \ge 1$. Because $U \setminus \{y\}$ (triangle $\{z, a, b\}$ plus $t - 1$ leaves at $z$) is connected, $U \setminus \{y\} \subseteq B$ as an induced $c'$-unit triangle with $t - 1$ leaves, forcing $\PiPot_B(B) \ge 12 + 4(t - 1) = 4t + 8 > 4t + 7$ by Lemma~\ref{lem:residual_unit_leaf_potential}, a contradiction.

Consequently, $C := \{y\} \cup (N_X(y) \setminus \{z\})$ is a clique of order $n = 11 - g$ ($g := q_y$) with $q|_C \ge g$. By Theorem~\ref{thm:no_biplanar_k9} and $d_X(y) \ge 1$, $3 \le g \le 10$ ($g = 10$ when $N_X(y) = \{z\}$), and for every $g \in \{3, 4, \dots, 10\}$ we have $\frac{(11 - g)(g - 2)}{2} \ge 4$ (attaining $4$ at $g \in \{3, 10\}$ and $\ge 7$ otherwise). Since $X \setminus C$ contains $\{z, a, b, y_1, \dots, y_{t-1}\}$, the induction hypothesis gives $\PiPot_F(X \setminus C) \ge 4(t - 1) + 1 = 4t - 3$, whence
\[
H' = \PiPot_F(X \setminus C) + \big(e(C) + q(C) - 6n\big) \ge (4t - 3) + \frac{(11 - g)(g - 2)}{2} \ge 4t + 1 > 4t,
\]
a contradiction.

\emph{Part (ii).} By Lemma~\ref{lem:crowded_low_center_cliques_and_sharing} at $z \in T_3$ with $l_z \ge 6$, $N_Y(z) \cap L$ is independent and $N_Y(z) \cap N_Y(x)$ is a clique, so $ab \in E(Y)$. Since $x$ is isolated in $Y[L]$ and $p_x = 0$, $|N_Y(x) \setminus \{z, a, b\}| = 11 - 3 = 8$; Theorem~\ref{thm:no_biplanar_k9} on $\{x\} \cup (N_Y(x) \setminus \{z, a, b\})$ supplies a nonadjacent pair $M \subseteq N_Y(x) \setminus \{z, a, b\}$. By Lemma~\ref{lem:residual_unit_leaf_potential}, $F := Y \setminus (\{x\} \cup M)$ with $Q = p|_F + d_M$ and $c = b|_F - d_x$ is a proper charged restriction at $H \le 18$. In $F$, $z$ has $c_z = 2$, $a$ and $b$ form a $c$-unit edge complete to $z$, and all $t := l_z - 1 \ge 5$ units of $(N_Y(z) \cap L) \setminus \{x\}$ survive as independent $c$-units adjacent to $z$ and anticomplete to $\{a, b\}$ (by exclusivity of $a, b$). Part (i) forces $H \ge 4 \cdot 5 + 1 = 21 > 18$, a contradiction.
\end{proof}

\begin{theorem}[Unrestricted residual claw vanishing and charged-triangle dichotomy]\label{thm:unrestricted_claw_and_triangle_dichotomy}
Let $(F, Q, c)$ be a proper charged restriction of $(Y, p)$ (Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, Lemma~\ref{lem:master_m1}) with excess $H = \PiPot_F(F)$.
\begin{enumerate}[label=(\roman*)]
\item \textbf{(Unrestricted residual claw)} If $H \le 18$, $|F| \ge 5$, and $U = \{z, \ell_1, \ell_2, \ell_3\} \subseteq V(F)$ induces a claw $K_{1, 3}$ of $c$-units centered at $z$ (of arbitrary original demand $b_z$ in $Y$), then $Q_z = Q_{\ell_1} = Q_{\ell_2} = Q_{\ell_3} = 0$.
\item \textbf{(Unrestricted charged-triangle dichotomy)} If $H \le 13$, $|F| \ge 9$, and $U = \{u_1, u_2, u_3\} \subseteq V(F)$ induces a triangle of $c$-units, let $X \subseteq V(F)$ minimize $\PiPot_F(X)$ and then $|X|$ among strict supersets $X \supsetneq U$, and put $q := Q|_X + d_{F \setminus X}$. Then $|X| \ge 9$, and either:
\begin{enumerate}[label=(\alph*)]
\item $q_{u_1} = q_{u_2} = q_{u_3} = 0$ (hence $Q|_U \equiv 0$ and $N_F(U) \subseteq X$), and every $s \in V(F) \setminus U$ satisfies $c_s \ge 1 + d_U(s)$; or
\item $\PiPot_F(X) = 13$, the three exterior neighbor lists $A_i := N_X(u_i) \setminus U$ ($i \in \{1, 2, 3\}$) are pairwise disjoint and pairwise anticomplete $7$-cliques in $X$, $q_v = 2$ for every $v \in U \cup A_1 \cup A_2 \cup A_3$, and each $A_i$ contains at least six vertices with $c_v \ge 3$ (hence belonging to $T$).
\end{enumerate}
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Part (i).} Note $\PiPot_F(U) = 16 + 4 - 3 = 17$, and for each leaf $\ell_j$, $U \setminus \{\ell_j\}$ is an induced $3$-vertex $c$-unit path ($\PiPot_F = 13$) whose strict supersets $W \supsetneq U \setminus \{\ell_j\}$ in $F$ omitting $\ell_j$ satisfy $\PiPot_F(W) \ge 15$ (otherwise restricting $(F, Q)$ to $W$ charges $z$ by $+1$ from omitted $\ell_j$ at excess $\le 14$, contradicting Lemma~\ref{lem:three_unit_path_charge_thresholds}). Choose $X \subseteq V(F)$ of minimum order strictly containing $U$ with $H' := \PiPot_F(X) \le 18$, and set $q := Q|_X + d_{F \setminus X}$. Order $|X| = 5$ ($X = U \cup \{v\}$) would force $c_v = 1$ and $d_U(v) = 4$, giving an induced $c$-unit diamond $\{v, z, \ell_1, \ell_2\}$ paid by $\coeff{x_{\ell_1}^1 x_{\ell_2}^1 x_v^2 x_z^1}{\GraphPoly(F[\{v, z, \ell_1, \ell_2\}])} = \pm 1 \neq 0$ (Proposition~\ref{prop:capped_ring_semantics}). Hence $|X| \ge 6$, so $\PiPot_F(X \setminus \{v\}) \ge 19$ and $q_v \le 18 + 6 - 19 = 5$ for all $v \in X \setminus U$, while $q_u \le 10$ on $U$.

Suppose $q(U) > 0$. If $q_z > 0$ and some leaf $\ell_j$ had $q_{\ell_j} = 0$, deleting $\ell_j$ exempting $z$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemma~\ref{lem:master_m2}) and releasing $U \setminus \{\ell_j\}$ leaves nonempty $X \setminus U$ at charges $\le 6$ with subset excesses $\le 18 + 6 - 0 - 13 = 11$, contradicting Theorem~\ref{thm:loaded_minimum_properties}. Thus some leaf, say $\ell_1$, has $g := q_{\ell_1} \ge 1$. Lower-charge deletion exempting $\ell_1$ and nonedge merger in $N_X(\ell_1) \setminus \{z\}$ suppressing at $\{\ell_1\}$ (caps $\ge 5$ summing to $\ge 10 > 10 - g$, releasing $U$ of $\PiPot_F(U) = 17$ via Lemma~\ref{lem:residual_unit_leaf_potential} and Lemma~\ref{lem:master_m3}, giving charges $\le 7$ and subset excesses $\le 18 + 12 - 2 - 17 = 11$) show that $N_X(\ell_1) \setminus \{z\}$ is a clique with $q \ge g$. Moreover, $N_X(\ell_1) \setminus \{z\} \neq \emptyset$ (else $q_{\ell_1} = 10 \implies \PiPot_F(X \setminus \{\ell_1\}) \le 14$ on $X \setminus \{\ell_1\} \supsetneq U \setminus \{\ell_1\}$, impossible). Hence $C := \{\ell_1\} \cup (N_X(\ell_1) \setminus \{z\})$ is a clique of order $n = 11 - g \le 8$ (Theorem~\ref{thm:no_biplanar_k9}) with $3 \le g \le 5$ and
\[
\frac{(11 - g)(g - 2)}{2} + \sum_{s \in C \setminus \{\ell_1\}}(q_s - g) = e(C) + q(C) - 6n = H' - \PiPot_F(X \setminus C) \le 18 - 13 = 5.
\]
This forces $g = 3$, $n = 8$, $\PiPot_F(X \setminus C) \le 14$ (so $X \setminus C = U \setminus \{\ell_1\}$ and $|X| = 11$), and $A := X \setminus U = C \setminus \{\ell_1\}$ is a $7$-clique with $q|_A \ge 3$ and $\sum_{s \in A}(q_s - 3) \le 1$ (at most one vertex of $A$ has $q = 4$, and at least six have $q = 3$). For each $j \in \{2, 3\}$, $d_X(\ell_j) \le 1 + |A| = 8 \implies q_{\ell_j} \ge 3 > 0$; repeating the same argument on $X$ for $\ell_2$ and $\ell_3$ shows that $\ell_1, \ell_2, \ell_3$ are all complete to $A$. Also $q_z \le 3$ (if $q_z \ge 4 > 3 = q_{\ell_1}$, deleting $\ell_1$ exempting $z$ and releasing $U \setminus \{\ell_1\}$ gives charges $\le 6$ and subset excesses $\le 18 + 6 - 3 - 13 = 8 \le 11$), so $d_A(z) = d_X(z) - 3 = (11 - q_z) - 3 \ge 5$. Because at most one vertex of $A$ has $q > 3$, we can choose $s \in A \cap N_X(z)$ with $q_s = 3$. Then $s$ sees all $6$ other vertices of $A$, all $3$ leaves $\ell_1, \ell_2, \ell_3$, and $z$, giving $d_X(s) = 10$ and $c_s = 10 + 3 - 10 = 3$. On the induced $5$-vertex subgraph $U \cup \{s\}$, extracting $[x_{\ell_1}^1 x_{\ell_2}^1 x_{\ell_3}^1]$ from $(x_z - x_s)\prod_{j=1}^3(x_{\ell_j} - x_z)(x_{\ell_j} - x_s)$ yields, up to orientation sign (Proposition~\ref{prop:capped_ring_semantics}),
\[
\pm (x_z - x_s)(x_z + x_s)^3 = \pm (x_z^4 + 2 x_z^3 x_s - 2 x_z x_s^3 - x_s^4),
\]
whose $[x_z^1 x_s^3]$-coefficient is $\mp 2 \neq 0$, paying $c_z = 1$ and $c_s = 3$, a contradiction. Thus $Q|_U \equiv 0$.

\emph{Part (ii).} Let $X \supsetneq U = \{u_1, u_2, u_3\}$ minimize $H' := \PiPot_F(X) \le 13$ and then $|X|$, with $q = Q|_X + d_{F \setminus X}$. Orders $4 \le |X| \le 7$ are excluded by $\PiPot_F(X) \ge \frac{|X|(11 - |X|)}{2} \ge 14 > 13$, and $|X| = 8$ at $\PiPot_F(X) \le 13$ would require at least $7$ $c$-units and at most $1$ missing edge, yielding a connected $c$-unit component of order $\ge 7 > 3$ in $F$ contrary to Lemma~\ref{lem:excess_thirteen_unit_component_le_three}. Hence $|X| \ge 9$. By Master Lemma~\ref{lem:master_m1}, $q \le 7$ on $X$, and for every $v \in X \setminus U$, $X \setminus \{v\} \supsetneq U$ has strictly smaller order so lexical minimality of $(H', |X|)$ forces $\PiPot_F(X \setminus \{v\}) \ge H' + 1$, giving $q_v \le 5$. Lower-charge deletion exempting $u_i \in U$ and releasing the remaining $2$ or $3$ vertices of $U$ gives excess $\le 13 + 6 - 9 = 10 \le 11$, so $q_{u_1} = q_{u_2} = q_{u_3} =: \lambda$ and $q \ge \lambda$ on $A_i = N_X(u_i) \setminus U$ ($|A_i| = 9 - \lambda$).

If $\lambda = 0$, then $0 \le Q|_U \le q|_U \equiv 0$ and $N_F(U) \subseteq X$. Outside $X$, $d_U(s) = 0 < 1 \le c_s$. For any fixed $s \in X \setminus U$, $|A_1 \setminus \{s\}| \ge 9 - 1 = 8$, so Theorem~\ref{thm:no_biplanar_k9} on $\{u_1\} \cup (A_1 \setminus \{s\})$ supplies nonadjacent $w_1, w_2 \in A_1 \setminus \{s\}$ ($q_{w_1}, q_{w_2} \le 5$, cap sum $\ge 10 = \text{cap}(u_1)$). Merging $w_1, w_2$ suppressing at $\{u_1\}$ (Lemma~\ref{lem:master_m3}) and releasing $U$ leaves $X' := X \setminus (U \cup \{w_1, w_2\})$ at charges $\le 7$; every proper nonempty subset of $X'$ omits a strict superset of $U$ strictly smaller than $X$ ($\PiPot_F \ge H' + 1$), hence has excess $\le H' + 12 - (H' + 1) = 11$ and survives while $X'$ fails. By Master Lemma~\ref{lem:master_m1}, $c - d_U \ge 1$ on $X'$, so $c_s \ge 1 + d_U(s)$, giving (a).

Now suppose $\lambda \ge 1$. Merging any nonedge in $A_i$ (caps $\ge 5$ summing to $\ge 10 > 10 - \lambda$, charge sum $\ge 2$) suppressing at $\{u_i\}$ and releasing $U$ gives excess $\le 13 + 12 - 2 - 12 = 11$, so each $A_i$ is a $(9 - \lambda)$-clique. By Theorem~\ref{thm:no_biplanar_k9} on $\{u_i\} \cup A_i$, $\lambda \ge 2$, and $q \le 5$ on $A_i \neq \emptyset$ (as $\lambda \le 7$) gives $\lambda \le 5$. If $\lambda \in \{4, 5\}$, $C_1 = \{u_1\} \cup A_1$ leaves $|X \setminus C_1| \ge 9 - 6 = 3$ ($\PiPot_F \ge 12$) while $e(C_1) + q(C_1) - 6|C_1| \ge \frac{(10 - \lambda)(\lambda - 3)}{2} \ge 3$, contradicting $H' \le 13$. Thus $\lambda \in \{2, 3\}$.

Not all three $A_i$ can coincide (else $U \cup A_1$ is a $(12 - \lambda)$-clique of order $\ge 9$, violating Theorem~\ref{thm:no_biplanar_k9}). Whenever $s \in A_i \setminus A_j$ ($U = \{u_i, u_j, u_k\}$), $s$ and $u_j$ are nonadjacent with $(10 - q_s) + (10 - \lambda) \ge 5 + (10 - \lambda) > 10 - \lambda = \text{cap}(u_i)$. Merge $s, u_j$ suppressing at $\{u_i\}$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemma~\ref{lem:master_m3}), release $u_i$ then $u_k$, and extract the merged constant. On $X' := X \setminus (U \cup \{s\})$ at charges $q' = q|_{X'} + d_{\{s, u_j\}} \le 7$, proper nonempty subsets omit $\{u_i, u_k\}$ plus $\ge 1$ further vertex ($\PiPot_F \ge 12$) so have excess $\le H' + 12 - q_s - \lambda - 12 \le 13 - 2\lambda \le 9 \le 11$ (surviving by Theorem~\ref{thm:loaded_minimum_properties}), while $\text{excess}_{q'}(X') = H' + 12 - q_s - \lambda - \PiPot_F(\{u_i, u_k\}) = H' + 3 - q_s - \lambda \le 16 - 2\lambda$. Failure of $X'$ requires $16 - 2\lambda \ge 12$, forcing $\lambda = 2$, $q_s = 2$, $H' = \PiPot_F(X) = 13$, and $\text{excess}_{q'}(X') = 12$.

Thus $|A_1| = |A_2| = |A_3| = 7$, and no two lists can coincide (if $A_i = A_j$, $\{u_i, u_j\} \cup A_i \cong K_9$, violating Theorem~\ref{thm:no_biplanar_k9}), so $A_i \setminus A_j \neq \emptyset$ for every ordered pair $(i, j)$. Suppose some $t \in A_j$ is adjacent to some $s \in A_i \setminus A_j$ (note that any $t \in A_i \cap A_j$ satisfies $t \neq s$ and $ts \in E(X)$ automatically because $A_i$ is a clique). In the above merger of $s$ and $u_j$ suppressing at $\{u_i\}$, the merged hub $m$ has cap $(10 - 2) + (10 - 2) - 8 = 8 \ge 10 - q_t$ and retains doubled spokes to the singleton clique $\{t\}$ (one from $s$ and one from $u_j$). By the last-duplicate omission clause of Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (Master Lemma~\ref{lem:master_m3}), omitting one spoke to $t$ when extracting $[m^0]$ replaces $q'$ by $q' - 1_t \ge q|_{X'}$ (within degree losses), keeps all proper subset excesses $\le 9$, and lowers the whole excess of $X'$ from $12$ to $11$, contradicting Theorem~\ref{thm:loaded_minimum_properties}! Therefore no edge joins $A_i \setminus A_j$ to $A_j$: $A_1, A_2, A_3$ are pairwise disjoint and pairwise anticomplete $7$-cliques, and every $s \in A_i$ lies in $A_i \setminus A_j$ so has $q_s = 2$. Finally, for fixed $i \in \{1, 2, 3\}$, choose $\{j, k\} = \{1, 2, 3\} \setminus \{i\}$ and $s \in A_j$ ($s \notin A_k$), and merge $s$ with $u_k$ suppressing at $\{u_j\}$ and releasing $\{u_j, u_i\}$. On $X' = X \setminus (U \cup \{s\})$, $|X'| \ge (3 + 21) - 4 = 20 \ge 9$, $(X', q', c|_{X'} - d_{\{u_j, u_i\}})$ is a proper charged restriction at excess $12$ (Master Lemma~\ref{lem:master_m1}), and every $v \in A_i$ missed $\{s, u_k, u_j\}$ so retains $q'_v = 2$ and residual demand $c_v - 1$. By Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} at excess $12$, at most one vertex of the $7$-clique $A_i$ can have $c_v - 1 = 1$, so at least six vertices of $A_i$ satisfy $b_v \ge c_v \ge 3$ ($v \in T$), proving (b).
\end{proof}

\subsection{Charged Residual Doubles and the Unrestricted Low-Center Common-Pair Theorem}

\begin{lemma}[A positively charged residual double at excess twelve sees at most three residual units]\label{lem:charged_residual_double_at_most_three_units}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item Let $(F, Q, c)$ be a proper charged restriction of $(Y, p)$ (Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, Lemma~\ref{lem:master_m1}) with excess $H = \PiPot_F(F) = 12$. If $z \in V(F)$ satisfies $c_z = 2$ and $Q_z > 0$, then $z$ has at most three $c$-unit neighbors in $F$; moreover, if $z$ has three $c$-unit neighbors $\{u_1, u_2, u_3\}$ in $F$, then every other neighbor $i \in N_F(z) \setminus \{u_1, u_2, u_3\}$ satisfies $Q_i > 0$.
\item Consequently, in $(Y, p)$, if $x \in L$ is isolated in $Y[L]$ with a strictly lower-load neighbor $i \in N_Y(x)$ ($p_i < p_x$) and an adjacent low center $z \in (N_Y(x) \cap T_3) \setminus \{i\}$ satisfying $p_z > 0$ or $zi \in E(Y)$, then
\[
l_z + \big|(N_Y(z) \cap N_Y(x) \cap W) \setminus \{i\}\big| \le 4.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Part (i).} Suppose $z$ ($c_z = 2$, $Q_z \ge 1$) sees at least three $c$-units $u_1, u_2, u_3$. By Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep} at $H = 12$, the $c$-unit neighbors of $z$ are pairwise nonadjacent. With $c_z = 2$ and $3$ missing edges among $\{u_1, u_2, u_3\}$, $\PiPot_F(F) \ge \frac{n(11 - n)}{2} + 1 + 3 \ge 16 > 12$ for $4 \le n = |F| \le 8$, so $|F| \ge 9$ and $Q_v = 12 + 6 - \PiPot_F(F \setminus \{v\}) \le 6$ for all $v \in V(F)$.

If some fourth neighbor $i \in N_F(z) \setminus \{u_1, u_2, u_3\}$ had $Q_i = 0 < Q_z$, deleting $i$ exempting $z$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemma~\ref{lem:master_m2}) yields cap failure on $F' := F \setminus \{i\}$ ($|F'| \ge 8 \ge 5$) at charges $Q' = Q|_{F'} + d_i - 1_z \le 7$ and demands $c' = c|_{F'} - 1_z \ge 1$ ($c'_z = 1$), with whole excess $12 + 6 - 0 - 1 = 17$. No nonempty $A \subseteq V(F')$ pays $c'$: since $c' \ge 1$, any paying set satisfies $|A| \le c'(A) \le e(A) \le \binom{|A|}{2}$, forcing $|A| \ge 3$ ($\PiPot_F(A) \ge 12$), so every nonempty $S \subseteq V(F') \setminus A$ has subset excess $\le 12 + 6 - \PiPot_F(F \setminus (S \cup \{i\})) \le 18 - 12 = 6 \le 11$, whence $F' \setminus A$ survives at caps $10 - Q'$ and Master Lemma~\ref{lem:master_m1} yields a contradiction. Thus $(F', Q', c')$ is a proper charged restriction at excess $17 \le 18$ of order $\ge 5$ containing the induced $c'$-unit claw $\{z, u_1, u_2, u_3\}$ with $Q'_z = Q_z \ge 1$, contradicting Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(i).

Now suppose $z$ sees four $c$-units $u_1, u_2, u_3, u_4$ (pairwise nonadjacent by Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep}). Choose $X \subseteq V(F)$ of minimum order containing $U := \{z, u_1, u_2, u_3, u_4\}$ with $\PiPot_F(X) = 12$, setting $q := Q|_X + d_{F \setminus X}$ ($|X| \ge 9$, $q \le 6$ on $X$, $q \le 5$ off $U$, and $q_{u_j} \ge 1$ by the preceding paragraph applied to $(X, q)$). Put $y := u_1$. If $y$ had $i \in N_X(y) \setminus \{z\}$ with $q_i < q_y$, or nonadjacent $i, j \in N_X(y) \setminus \{z\}$ (caps $\ge 5$ summing to $\ge 10 > 10 - q_y$, charge sum $\ge 2$), deleting $i$ exempting $y$ (Lemma~\ref{lem:master_m2}) or merging $i, j$ suppressing at $\{y\}$ (Lemma~\ref{lem:master_m3}) and releasing $y$ produces cap failure on $X' := X \setminus (M \cup \{y\})$ at charges $q' = q|_{X'} + d_M \le 8$ (pair sums $+ [uv \in E] \le 16 \le 20$). Choose an induced $B \subseteq X'$ of minimum order failing caps $10 - q'|_B$. If $B \cap (U \setminus \{y\}) = \emptyset$, every nonempty $S \subseteq B$ misses $U \setminus \{y\}$ so $X \setminus (S \cup M) \supseteq U$ is proper in $X$ ($\PiPot_F \ge 13$), giving excess $\le 12 + 12 - 2 - 13 = 9 \le 11$ (or $\le 12 + 6 - 13 = 5$ if $|M| = 1$), contradicting Theorem~\ref{thm:loaded_minimum_properties}. Hence $B$ meets $U \setminus \{y\}$. By Master Lemma~\ref{lem:master_m1}, $(B, q'|_B, c')$ ($c' = d_B + q'|_B - 10 \ge 1$) is a proper charged restriction at excess $\PiPot_B(B) \le 12 + 12 - 2 - \PiPot_F(\{y\}) = 17$ (or $\le 13$ if $|M| = 1$). Because every $v \in U \setminus \{y\}$ has $d_{X'}(v) + q'_v - 10 = c_v - d_y(v) = 1$, connectedness of the claw $U \setminus \{y\}$ forces $U \setminus \{y\} \subseteq B$ as an induced $c'$-unit claw with $q'_z \ge q_z \ge 1$; furthermore $|B| \ge 5$ (at $|B| = 4$, $d_B(u_2) = 1$ and $c'_{u_2} = 1$ would require $q'_{u_2} = 10 > 8$). This contradicts Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(i).

Therefore $C := \{y\} \cup (N_X(y) \setminus \{z\})$ is a clique of order $n = 11 - g$ ($3 \le g := q_y \le 6$ by Theorem~\ref{thm:no_biplanar_k9} and $q \le 6$) with $q|_C \ge g$, giving $12 - \PiPot_F(X \setminus C) = e(C) + q(C) - 6n \ge \frac{n(g - 2)}{2} > 0$, contradicting $|X \setminus C| \ge |U \setminus \{y\}| = 4 \ge 3 \implies \PiPot_F(X \setminus C) \ge 12$.

\emph{Part (ii).} Since $x \in L$ is isolated in $Y[L]$, $i \notin L$. By Lemma~\ref{lem:lower_neighbor_release} on $R := Y \setminus \{x, i\}$ ($Q = p|_R + d_i$, $c = b|_R - d_x$, $\PiPot_R(R) = 12$), $z$ satisfies $c_z = 3 - 1 = 2$ and $Q_z = p_z + [zi \in E(Y)] \ge 1$, while all $(l_z - 1) + |(N_Y(z) \cap N_Y(x) \cap W) \setminus \{i\}|$ vertices of $((N_Y(z) \cap L) \setminus \{x\}) \sqcup ((N_Y(z) \cap N_Y(x) \cap W) \setminus \{i\})$ survive in $R$ as $c$-unit neighbors of $z$. Part (i) bounds their count by $3$.
\end{proof}

\begin{theorem}[Attached-leaf zero-charge theorem and unrestricted low-center common-pair bound]\label{thm:attached_leaf_zero_charge_and_low_common_pair}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item \textbf{(Attached-leaf zero-charge theorem)} Let $(F, Q, c)$ be a proper charged restriction of $(Y, p)$ (Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}, Lemma~\ref{lem:master_m1}) with excess $H = \PiPot_F(F) \le 17$. Suppose $U = \{z, a, b, y\} \subsetneq V(F)$ ($|F| \ge 5$) consists of four $c$-units where $\{z, a, b\}$ induces a triangle, $y$ is adjacent only to $z$ within $U$, $N_F(y) \setminus U \neq \emptyset$ ($d_F(y) \ge 2$), and $F$ contains no $8$-vertex subset $S \supseteq \{z, a, b\}$ having at least seven $c$-units and at most one missing edge in $F[S]$. Then $Q_z = 0$.
\item \textbf{(Unrestricted low-center common-pair bound)} In $(Y, p)$, let $x \in L$ be adjacent to a low center $z \in T_3$ ($b_z = 3$), let $B \subseteq (N_Y(x) \cap N_Y(z)) \setminus L$ be any pair of nonadjacent common nonunit neighbors of $x$ and $z$, and put
\[
A := \big((N_Y(z) \cap L) \cup (N_Y(z) \cap N_Y(x) \cap W)\big) \setminus (B \cup \{x\}).
\]
Then no unit mate of $x$ is adjacent to $z$, and either $|A| \le 2$ (so $|(N_Y(z) \cap N_Y(x) \cap W) \setminus B| \le 3 - l_z$ whenever $l_z \in \{2, 3\}$) or $A$ consists of three pairwise adjacent doubles in $N_Y(z) \cap N_Y(x) \cap W$ whose spokes from $z$ are all exclusive to $x$ among $N_Y(z) \cap L$ (and in fact $l_z = 1$). In particular, whenever $l_z \ge 4$, the common nonunit neighborhood $(N_Y(x) \cap N_Y(z)) \setminus L$ is a clique in $Y$ for every $x \in N_Y(z) \cap L$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Part (i).} Suppose for contradiction that $Q_z \ge 1$.

\emph{Step 1: Strict supersets of $\{z, a, b\}$ at potential $\le 13$.} Let $W \subseteq V(F)$ strictly contain $\{z, a, b\}$ with $\PiPot_F(W) \le 13$, and put $q_W := Q|_W + d_{F \setminus W}$ (so $q_W(z) \ge Q_z \ge 1$). Orders $4 \le |W| \le 7$ are excluded by $\PiPot_F(W) \ge \frac{|W|(11 - |W|)}{2} \ge 14 > 13$, and $|W| = 8$ at $\PiPot_F(W) \le 13$ would require at least seven $c$-units and at most one missing edge on $W \supseteq \{z, a, b\}$, excluded by hypothesis. Thus $|W| \ge 9$, so Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(ii) applies to $\{z, a, b\} \subsetneq W$: since $q_W(z) > 0$, outcome (a) fails and outcome (b) holds on a lexical-minimum strict superset $X_0 \subseteq W$ of $\{z, a, b\}$, forcing $13 = \PiPot_F(X_0) \le \PiPot_F(W) \le 13$ and restricted charges $2$ on $\{z, a, b\}$ and on the three disjoint $7$-cliques $N_{X_0}(u) \setminus \{z, a, b\}$ ($u \in \{z, a, b\}$). In particular, no strict superset of $\{z, a, b\}$ in $F$ has $\PiPot_F \le 12$.

\emph{Step 2: Excluding the bare leaf-clique extension.} Suppose some $M \subseteq V(F)$ satisfies $M \supsetneq U$, $\PiPot_F(M) \le 17$, and for $q = Q|_M + d_{F \setminus M}$, $S_y := M \setminus U = N_M(y) \setminus \{z\} \neq \emptyset$ forms with $y$ a clique $C = \{y\} \cup S_y$ of order $11 - g$ where $g := q_y \le 6$ and $q|_{S_y} \ge g$. By Theorem~\ref{thm:no_biplanar_k9}, $11 - g \le 8 \implies g \in \{3, 4, 5, 6\}$, and since $M \setminus C = \{z, a, b\}$ has $\PiPot_F(\{z, a, b\}) = 12$,
\[
\frac{(11 - g)(g - 2)}{2} + \sum_{s \in S_y}(q_s - g) = e(C) + q(C) - 6|C| = \PiPot_F(M) - 12 \le 5.
\]
This forces $g = 3$, $|S_y| = 7$ ($|M| = 11$), and $\sum_{s \in S_y}(q_s - 3) \le 1$, so at least six vertices $s \in S_y$ have $q_s = 3$. For each such $s$, $d_M(s) = 7 + k$ where $k := d_{\{z, a, b\}}(s)$, whence $c_s = (7 + k) + 3 - 10 = k \ge 1$. On the induced $5$-vertex subgraph $U \cup \{s\}$, extracting $[x_y^1]$ from $\GraphPoly(M[U \cup \{s\}])$ yields, up to orientation sign (Proposition~\ref{prop:capped_ring_semantics}),
\[
\pm (x_s + x_z)(x_z - x_a)(x_z - x_b)(x_a - x_b) \prod_{u \in N_M(s) \cap \{z, a, b\}} (x_s - x_u),
\]
whose $[x_s^k]$-coefficient is $\pm\big((1 - [sz \in E(M)])x_z - [sa \in E(M)]x_a - [sb \in E(M)]x_b\big)(x_z^2 x_a - x_z^2 x_b - x_z x_a^2 + x_z x_b^2 + x_a^2 x_b - x_a x_b^2)$. Reading the coefficient at $x_z^1 x_a^1 x_b^2$ gives $\mp\big(1 - [sz \in E(M)] + [sa \in E(M)]\big)$, and at $x_z^1 x_a^2 x_b^1$ gives $\pm\big(1 - [sz \in E(M)] + [sb \in E(M)]\big)$. Nonpayment of $c$ on $U \cup \{s\}$ forces $sz \in E(M)$ and $sa, sb \notin E(M)$ for all $\ge 6$ vertices $s \in S_y$ with $q_s = 3$. Thus $d_M(a) \le 2 + (7 - 6) = 3$ and $q_a = 11 - d_M(a) \ge 8$. Passing to $M' := M \setminus \{a\}$ ($|M'| = 10 \ge 4$) with omitted contacts charged ($q' = q|_{M'} + d_a$) gives $\PiPot_F(M') = \PiPot_F(M) + 6 - q_a \le 17 + 6 - 8 = 15$, in which $(y, z, b)$ is an induced $3$-vertex $c$-unit path with endpoint charge $q'_y = 3 > 1$, contradicting Lemma~\ref{lem:three_unit_path_charge_thresholds}.

\emph{Step 3: Every strict superset of $U$ in $F$ has $\PiPot_F \ge 17$.} By Lemma~\ref{lem:residual_unit_leaf_potential}, $\PiPot_F(S) \ge 16$ for all $S \supseteq U$. Suppose a strict superset of $U$ has $\PiPot_F = 16$, and choose $X \supsetneq U$ of minimum order with $\PiPot_F(X) = 16$, setting $q = Q|_X + d_{F \setminus X}$. Order $|X| = 5$ ($X = U \cup \{v\}$) would force $c_v = 1, d_U(v) = 4$ and a paying $c$-unit diamond $\{v, z, a, y\}$. Thus $|X| \ge 6$ and $q \le 5$ on $X \setminus U$. Deleting $y$ exempting $z$ if $q_y < q_z$ (excess $\le 16 + 6 - 12 = 10$) gives $g := q_y \ge q_z \ge 1$; lower deletion and nonedge merger in $N_X(y) \setminus \{z\}$ suppressing at $\{y\}$ and releasing $U$ (excess $\le 16 + 12 - 2 - 16 = 10$, charges $\le 7$, Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemmas~\ref{lem:master_m2} and~\ref{lem:master_m3}) force $C := \{y\} \cup (N_X(y) \setminus \{z\})$ to be a clique of order $11 - g$ ($3 \le g \le 10$ by Theorem~\ref{thm:no_biplanar_k9}). Since $\frac{(11 - g)(g - 2)}{2} \ge 4$, $\PiPot_F(X \setminus C) \le 16 - 4 = 12$, so Step 1 forces $X \setminus C = \{z, a, b\}$; then $|X \setminus U| \ge 2$ implies $g \le 5$, contradicting Step 2.

\emph{Step 4: Pinning down $(F, Q)$.} By Step 3, $H = \PiPot_F(F) = 17$. Moreover, $|F| \ge 6$: if $|F| = 5$ ($F = U \cup \{v\}$), then $16 + 4 + c_v - d_U(v) = 17 \implies d_U(v) - c_v = 3$ with $vy \in E(F)$ (since $N_F(y) \setminus U \neq \emptyset$), forcing either $(c_v, d_U(v)) = (2, 4)$ (paid on the diamond $\{v, z, a, y\}$ at $x_a^1 x_y^1 x_v^2 x_z^1$) or $(c_v, d_U(v)) = (1, 3)$ with $vy \in E(F)$ (yielding either a paying $c$-unit diamond $\{v, z, y, a\}$ or $\{v, z, y, b\}$ if $vz \in E(F)$, or a paying induced $c$-unit $4$-cycle $(z, y, v, a)$ if $vz \notin E(F)$). Hence $|F| \ge 6$, so Step 3 gives $\PiPot_F(F \setminus \{v\}) \ge 17$ and $Q_v = 17 + 6 - \PiPot_F(F \setminus \{v\}) \le 6$ for every $v \in V(F) \setminus U$.

Deleting $y$ exempting $z$ if $Q_y < Q_z$ (charges $\le 7$, excess $\le 17 + 6 - 12 = 11$, Theorem~\ref{thm:loaded_minimum_properties}) forces $g := Q_y \ge Q_z \ge 1$, and lower deletion exempting $y$ forces $Q_s \ge g$ for all $s \in N_F(y) \setminus \{z\} \neq \emptyset$ (so $1 \le g \le 6$). Any nonadjacent pair $s_1, s_2 \in N_F(y) \setminus \{z\}$ with $Q_{s_1} + Q_{s_2} \le 10 + g$ has caps $\ge 4$ summing to $\ge 10 - g = \text{cap}(y)$ and merges at $\{y\}$ releasing $U$ with charges $\le 8$ and subset excesses $\le 17 + 12 - 2g - 16 \le 11$, impossible. At $g = 2$, $Q_{s_1} + Q_{s_2} \le 6 + 6 = 12 = 10 + g$ always holds, yielding $\{y\} \cup (N_F(y) \setminus \{z\}) \cong K_9$ contrary to Theorem~\ref{thm:no_biplanar_k9}. At $g = 1$, $|N_F(y) \setminus \{z\}| = 9$, so Theorem~\ref{thm:no_biplanar_k9} forces a nonedge $\{s_1, s_2\} \subseteq N_F(y) \setminus \{z\}$ with $Q_{s_1} + Q_{s_2} > 11$, i.e., $Q_{s_1} = Q_{s_2} = 6$; passing to $F_1 := F \setminus \{s_1\}$ with $Q^{(1)} = Q|_{F_1} + d_{s_1}$ preserves $\PiPot_{F_1}(F_1) = 17 + 6 - 6 = 17$, $Q^{(1)}_v = 17 + 6 - \PiPot_F(F_1 \setminus \{v\}) \le 6$ off $U$ (by Step 3 inside $F$), and $Q^{(1)}_y = 2$, which the $g = 2$ case just excluded! Thus $3 \le g \le 6$, so $C := \{y\} \cup (N_F(y) \setminus \{z\})$ is a clique of order $11 - g \ge 2$ with $Q|_C \ge g$. By Step 2, $F \setminus C \supsetneq \{z, a, b\}$, so Step 1 gives $\PiPot_F(F \setminus C) \ge 13$ while $\frac{(11 - g)(g - 2)}{2} + \sum_{v \in C}(Q_v - g) \le 17 - \PiPot_F(F \setminus C) \le 4$. Consequently, $g = 3$, $|C| = 8$, $Q_v = 3$ for every $v \in C$, $\PiPot_F(F \setminus C) = 13$, and on the Step-1 sub-extension $X_0 \subseteq F \setminus C$ of $\{z, a, b\}$, all three vertices of $\{z, a, b\}$ have restricted charge $2$. Because $2 = q_{X_0}(z) \ge Q_z + 1 + d_{C \setminus \{y\}}(z)$ and $Q_z \ge 1$, we obtain $Q_z = 1$ and $N_F(z) \cap (C \setminus \{y\}) = \emptyset$.

\emph{Step 5: Proving $Q_a = Q_b = 2$ and executing two sequential lower deletions.} From $q_{X_0}(a) = q_{X_0}(b) = 2$, we have $Q_a, Q_b \le 2$. If $Q_a = 0 < 1 = Q_z$, deleting $a$ exempting $z$ and releasing $(z, b, y)$ ($\PiPot_F \ge 13$ by Lemma~\ref{lem:residual_unit_leaf_potential}) leaves charges $\le 7$ and subset excesses $\le 17 + 6 - 0 - 13 = 10 \le 11$, impossible. If $Q_a = 1$, all $8$ vertices of $N_F(a) \setminus \{z, b\}$ have $Q \ge 1$, seven of them lie in $N_{X_0}(a) \setminus \{z, a, b\}$ (so have $Q \le q_{X_0} = 2$), and the eighth has $Q \le 6$; thus every pair in $N_F(a) \setminus \{z, b\}$ has charge sum $\le 2 + 6 = 8 < 11 = 10 + Q_a$, forcing $\{a\} \cup (N_F(a) \setminus \{z, b\}) \cong K_9$ contrary to Theorem~\ref{thm:no_biplanar_k9}. Hence $Q_a = 2$ and symmetrically $Q_b = 2$.

Now perform two sequential lower-charge deletions (Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Lemma~\ref{lem:master_m2}):
\begin{enumerate}[label=\arabic*.]
\item Since $Q_z = 1 < 2 = Q_a$, delete $z$ exempting $a$ and release $\{a, b\}$ ($\PiPot_F(\{a, b\}) = 9$). On $F' := F \setminus \{z, a, b\}$ ($|F'| \ge 21$) at charges $Q' = Q|_{F'} + d_z \le 7$ (note $Q'_y = 3 + 1 = 4 \le 7$, and $Q' \le 6 + 1 = 7$ off $U$), proper nonempty subsets omit $\{a, b\}$ and $\ge 1$ further vertex ($\PiPot_F \ge 12$) so have excess $\le 17 + 6 - 1 - 12 = 10 \le 11$, while $\text{excess}_{Q'}(F') = 17 + 6 - 1 - 9 = 13$. By Master Lemma~\ref{lem:master_m1}, $(F', Q', c')$ ($c' = c|_{F'} - d_{\{a, b\}}$) is a proper charged restriction at $\PiPot_{F'}(F') = 13$.
\item In $F'$, $y$ missed $\{a, b\}$, so $c'_y = 1$ and $Q'_y = 4$. Pick any $s \in C \setminus \{y\}$ ($|C \setminus \{y\}| = 7$, $sy \in E(F')$); because $z$ was anticomplete to $C \setminus \{y\}$, $Q'_s = Q_s = 3 < 4 = Q'_y$. Delete $s$ exempting $y$ and release $y$ ($\PiPot_{F'}(\{y\}) = 5$): on $F' \setminus \{s, y\} \neq \emptyset$ at charges $Q' + d_s \le 8$, every nonempty subset omits $\{y\}$ and has excess $\le 13 + 6 - 3 - 5 = 11$, contradicting Theorem~\ref{thm:loaded_minimum_properties}.
\end{enumerate}
Therefore $Q_z = 0$, proving (i).

\emph{Part (ii).} Apply Lemma~\ref{lem:low_center_two_mark_suppression} at $(x, z, B)$: $F := Y \setminus (B \cup \{x\})$ ($|F| \ge 9 - 3 = 6 \ge 5$) at $Q = p|_F + d_B - 1_z \le 7$ and $c = b|_F - d_x - 1_z \ge 0$ admits no $c$-payment on $\ge 2$ vertices, with $4|F| + c(F) - e(F) \le 17$, $c_z = 1$, and $Q_z = p_z + 1 \ge 1$. No neighbor $v \in N_F(z)$ can satisfy $c_v = 0$ (otherwise $\{z, v\}$ pays $(c_z, c_v) = (1, 0)$ on $(x_z - x_v)$ at $x_z^1 x_v^0$). Since $B \cap L = \emptyset$, any unit mate $m \in N_Y(x) \cap L$ lies in $F$ with $c_m = 1 - 1 = 0$, so $mz \notin E(Y)$ (no mate of $x$ sees $z$), and every $v \in A$ has $c_v = 1$. If $x$ has a mate $m \in V(F)$ (missing $z$, missing $L \setminus \{x\}$ by Theorem~\ref{thm:unit_sites_matching}, and missing $N_Y(x) \cap W$ by Theorem~\ref{thm:short_clique_boundary}), deleting $m$ while keeping $Q|_{F \setminus \{m\}}$ lowers demands to $c - d_m \ge 1$ without introducing payments and lowers excess by $c_m + 4 = 4$ to $\le 13$ on $|F| - 1 \ge 5$ vertices, where any nonedge in $A$ forms a positively charged induced $3$-vertex unit path through $z$ contrary to Lemma~\ref{lem:three_unit_path_charge_thresholds}.

When no mate of $x$ exists, $c \ge 1$ everywhere on $F$, so $(F, Q, c)$ is a proper charged restriction at $H \le 17$ with $Q_z \ge 1$. For any three distinct vertices $u_1, u_2, u_3 \in A$: $2$ edges among them form a paying $c$-unit diamond with $z$; $0$ edges form an induced $c$-unit claw $\{z, u_1, u_2, u_3\}$ with $Q_z \ge 1$, contradicting Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(i); and $1$ edge (say $u_1 u_2 \in E(Y)$, with $u_3$ missing $\{u_1, u_2\}$) forms $U = \{z, u_1, u_2, u_3\}$ where $d_F(u_3) = 11 - Q_{u_3} \ge 4 \ge 2$ (so $N_F(u_3) \setminus U \neq \emptyset$). Every $c$-unit of $F$ lies in $\{z\} \cup (L \setminus \{x\}) \cup (N_Y(x) \cap W)$; in any subset $S \subseteq V(F)$ missing at most $1$ edge, Theorem~\ref{thm:unit_sites_matching} allows at most $2$ vertices from $L$ ($3$ vertices of $L$ span $\le 1$ edge, missing $\ge 2$ edges) and Lemma~\ref{lem:unit_double_neighbors_small_components} allows at most $3$ vertices from $N_Y(x) \cap W$ ($4$ vertices of $N_Y(x) \cap W$ span $\le 3$ edges, missing $\ge 3$ edges), giving at most $1 + 2 + 3 = 6 < 7$ $c$-units! Hence Part (i) forces $Q_z = 0$, contradicting $Q_z \ge 1$.

Therefore $A$ is a clique in $Y$. If $|A| \ge 3$, Theorem~\ref{thm:unit_sites_matching} forbids $3$ units, Theorem~\ref{thm:short_clique_boundary} forbids $2$ adjacent units sharing a double, Lemma~\ref{lem:double_pair_unit_connections_le_two} forbids any unit $y \in (N_Y(z) \cap L) \setminus \{x\}$ ($xy \notin E(Y)$ since no mate of $x$ sees $z$) from seeing two adjacent doubles of $N_Y(x) \cap W$, and Lemma~\ref{lem:unit_double_neighbors_small_components} bounds cliques in $N_Y(x) \cap W$ by $3$. Thus $A$ must consist of $3$ pairwise adjacent doubles in $N_Y(z) \cap N_Y(x) \cap W$ (forcing $(N_Y(z) \cap L) \setminus \{x\} = A \cap L = \emptyset$, so $l_z = 1$), whose spokes from $z$ ($b_z = 3 \le 4$) are exclusive to $x$ among $N_Y(z) \cap L$ by Lemma~\ref{lem:double_triangle_spokes_exclusive_le_four}. Finally, if $l_z \ge 4$, any nonadjacent pair $B \subseteq (N_Y(x) \cap N_Y(z)) \setminus L$ would leave $|A \cap L| = l_z - 1 \ge 3$ original units in $A$, which is impossible.
\end{proof}

\section{Two-Layer Completions, Deficit Identity, and Local Hall Placement}\label{sec:planar-regions}

Throughout this section, let $D = (V(D), E(D))$ be a nonempty connected finite simple biplanar graph with $\delta(D) \ge 11$ and disjoint planar spanning layers $E(D) = E_1(D) \sqcup E_2(D)$ hypothetically failing cap $10$, and let $(Y, p)$ be a least-order loaded failure inside $D$ with demands $b_v = d_Y(v) + p_v - 10 \ge 1$, global excess $h = \DelPot(Y) = e_Y(Y) + p(Y) - 6|Y| \le 11$, units $L = \{v \in V(Y) : b_v = 1\}$, doubles $W = \{v \in V(Y) : b_v = 2\}$, and active centers $T = \{v \in V(Y) : b_v \ge 3\}$, split into low centers $T_3 = \{v \in V(Y) : b_v = 3\}$ and high centers $T_{\ge 4} = \{v \in V(Y) : b_v \ge 4\}$. Write $E_\ell(Y) = E_\ell(D) \cap E(Y)$ ($\ell \in \{1, 2\}$) for the two induced planar spanning layers of $Y$.

\subsection{Two-Layer Counting Completions and the Exact Deficit Identity}

\begin{definition}[Two-layer counting completions and unit deficit invariants]\label{def:two_layer_completion}
Let $(Y, p)$ be a least-order loaded failure with $|Y| \ge 4$ and disjoint planar spanning layers $(V(Y), E_1(Y))$ and $(V(Y), E_2(Y))$ (Definition~\ref{def:loaded_failure}).
\begin{enumerate}[label=(\arabic*)]
\item \emph{Counting-only sphere-triangulation completions.} A \emph{two-layer counting completion} of $(Y, p)$ is a pair $(\widetilde{H}_1, \widetilde{H}_2)$ of simple combinatorial sphere triangulations on the same vertex set $V(Y)$ (Definition~\ref{def:sphere_triangulation}),
\[
  \widetilde{H}_\ell = \bigl(V(Y),\, E_\ell(Y) \sqcup A_\ell\bigr) \qquad (\ell \in \{1, 2\}),
\]
extending each planar layer $(V(Y), E_\ell(Y))$ independently by a disjoint set of added edges $A_\ell = E(\widetilde{H}_\ell) \setminus E_\ell(Y)$. Because the two completions are formed independently for counting only, an added edge in $A_1$ may coincide as an unordered vertex pair with an edge in $E_2(Y)$ or $A_2$, and added edges never enter the graph polynomial of $Y$. Define the layer insertion counts $\sigma_\ell := |A_\ell| = 3|Y| - 6 - |E_\ell(Y)|$ and the total insertion count (with layer multiplicity)
\[
  \sigma := \sigma_1 + \sigma_2 = |A_1| + |A_2| = 6|Y| - 12 - e_Y(Y).
\]
\item \emph{Wholly original faces and original vertex links.} In layer $\ell \in \{1, 2\}$, a triangular face $F = \{u, v, w\}$ of $\widetilde{H}_\ell$ is \emph{wholly original} if all three of its bounding edges $\{uv, vw, wu\}$ belong to $E_\ell(Y)$, and \emph{broken} if at least one bounding edge belongs to $A_\ell$. For any vertex $v \in V(Y)$, the \emph{original layer-$\ell$ link} $\mathcal{L}_\ell(v)$ is the simple graph on the original layer-$\ell$ neighborhood $N_{E_\ell}(v) = \{u \in V(Y) : vu \in E_\ell(Y)\}$ in which distinct $u_1, u_2 \in N_{E_\ell}(v)$ are adjacent if and only if $\{v, u_1, u_2\}$ is a wholly original face of $\widetilde{H}_\ell$. Since the completed link of $v$ in $\widetilde{H}_\ell$ is a single simple cycle of length $d_{\widetilde{H}_\ell}(v) \ge 3$, $\mathcal{L}_\ell(v)$ is a subgraph of a cycle: it is either empty ($d_{E_\ell}(v) = 0$), a single simple cycle of length $d_{E_\ell}(v) \ge 3$ (when $N_{A_\ell}(v) = \emptyset$ and every incident face at $v$ in $\widetilde{H}_\ell$ is wholly original), or a disjoint union of $r \ge 1$ paths (counting isolated vertices of $\mathcal{L}_\ell(v)$ as singleton paths of length $0$).
\item \emph{Path-component count and global deficit quantities.} For each unit $x \in L$ and $\ell \in \{1, 2\}$, let $f_{x,\ell}$ denote the number of \emph{path components} of $\mathcal{L}_\ell(x)$. Because every path component satisfies $|V| - |E| = 1$ whereas a cycle component satisfies $|V| - |E| = 0$ and the empty graph satisfies $0 - 0 = 0$, we have unconditionally
\[
  f_{x,\ell} = |V(\mathcal{L}_\ell(x))| - |E(\mathcal{L}_\ell(x))| = d_{E_\ell}(x) - \#\{\text{wholly original faces of }\widetilde{H}_\ell\text{ incident to }x\}.
\]
In particular, $f_{x,\ell} = 0$ both when the layer-$\ell$ original order at $x$ is empty ($d_{E_\ell}(x) = 0$) and when $\mathcal{L}_\ell(x)$ is a closed cycle; when $d_{E_\ell}(x) \ge 1$, $f_{x,\ell}$ equals the number of broken cyclic sectors between consecutive original spokes around $x$ in $\widetilde{H}_\ell$ (including a single $360^\circ$ wrap sector when $d_{E_\ell}(x) = 1$). Define:
\begin{align*}
  f_x &:= f_{x,1} + f_{x,2}, &
  \delta_x &:= \pospart{2 - f_x} = \max(0, 2 - f_x), &
  s &:= \sum_{x \in L} \pospart{f_x - 2}, \\
  a &:= 2\sigma - \sum_{x \in L} f_x, &
  \xi &:= \sum_{z \in T} (b_z - 2). & &
\end{align*}
A unit $x \in L$ is \emph{closed} if both $\mathcal{L}_1(x)$ and $\mathcal{L}_2(x)$ are nonempty cycles ($f_x = 0$, $\delta_x = 2$), \emph{open} if $f_x = 1$ ($\delta_x = 1$), \emph{isolated} if $N_Y(x) \cap L = \emptyset$, and \emph{mated} if $N_Y(x) \cap L = \{y\}$ for a unit mate $y \in L$. For $x \in L$ and $z \in N_Y(x) \cap T$, write $j(x, z) \in \{0, 1, 2\}$ for the number of wholly original faces incident to $xz$ in its layer (so $j(x, z)$ equals the degree of $z$ in $\mathcal{L}_1(x) \sqcup \mathcal{L}_2(x)$).
\end{enumerate}
\end{definition}

\begin{lemma}[Two-layer existence and exact unit deficit identity]\label{lem:unit_deficit_identity}
Every least-order loaded failure $(Y, p)$ admits a two-layer counting completion $(\widetilde{H}_1, \widetilde{H}_2)$, and every two-layer counting completion of $(Y, p)$ satisfies:
\begin{enumerate}[label=(\arabic*)]
\item $\sigma \ge 0$ and $|L| = 12 - h + \sigma + \xi$;
\item $\sum_{x \in L} \delta_x = 2\xi + a + s + 24 - 2h \ge 2\xi + a + 2$;
\item letting $E_{\mathrm{emp}} := \{(x, \ell) \in L \times \{1, 2\} : d_{E_\ell}(x) = 0\}$ denote the set of empty unit layer orders, $a = 2\sigma - \sum_{x \in L} f_x \ge 3|E_{\mathrm{emp}}| \ge 0$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:loaded_minimum_properties}, $|Y| \ge 9 \ge 4$, $b_v = d_Y(v) + p_v - 10 \ge 1$ for every $v \in V(Y)$, and $h = e_Y(Y) + p(Y) - 6|Y| \le 11$. Since $(V(Y), E_1(Y))$ and $(V(Y), E_2(Y))$ are simple planar graphs on $|Y| \ge 4$ vertices, Lemma~\ref{lem:triangulation_completion} extends each independently on $V(Y)$ to a simple sphere triangulation $\widetilde{H}_\ell = (V(Y), E_\ell(Y) \sqcup A_\ell)$ with $|E_\ell(Y)| + |A_\ell| = 3|Y| - 6$, yielding a two-layer counting completion $(\widetilde{H}_1, \widetilde{H}_2)$ in the sense of Definition~\ref{def:two_layer_completion} with $\sigma = |A_1| + |A_2| = (3|Y| - 6 - |E_1(Y)|) + (3|Y| - 6 - |E_2(Y)|) = 6|Y| - 12 - e_Y(Y) \ge 0$.

For (1), sum $b_v = d_Y(v) + p_v - 10$ over $V(Y) = L \sqcup W \sqcup T$. Using $\sum_{v \in V(Y)} d_Y(v) = 2e_Y(Y)$ on the left, and $b_x = 1 = 2 - 1$ for $x \in L$, $b_w = 2$ for $w \in W$, and $b_z = 2 + (b_z - 2)$ for $z \in T$ on the right, we obtain
\[
  2e_Y(Y) + p(Y) - 10|Y| = \sum_{v \in V(Y)} b_v = |L| + 2|W| + 2|T| + \sum_{z \in T} (b_z - 2) = 2|Y| - |L| + \xi.
\]
Substituting $p(Y) = 6|Y| + h - e_Y(Y)$ gives $e_Y(Y) + 6|Y| + h - 10|Y| = 2|Y| - |L| + \xi$, so $e_Y(Y) = 6|Y| - |L| - h + \xi$. Substituting this into $\sigma = 6|Y| - 12 - e_Y(Y)$ yields $\sigma = |L| + h - 12 - \xi$, i.e., $|L| = 12 - h + \sigma + \xi$.

For (2), every integer $m$ satisfies $\pospart{2 - m} - \pospart{m - 2} = 2 - m$. Summing over $x \in L$ at $m = f_x$ and substituting (1) together with $a = 2\sigma - \sum_{x \in L} f_x$ gives
\begin{align*}
  \sum_{x \in L} \delta_x
  &= s + \sum_{x \in L} (2 - f_x)
   = 2(12 - h + \sigma + \xi) - \sum_{x \in L} f_x + s \\
  &= 2\xi + \Bigl(2\sigma - \sum_{x \in L} f_x\Bigr) + s + 24 - 2h
   = 2\xi + a + s + 24 - 2h.
\end{align*}
Since $s \ge 0$ and $h \le 11$ implies $24 - 2h \ge 2$, we have $\sum_{x \in L} \delta_x \ge 2\xi + a + 2$.

For (3), endow each added edge $e \in A_1 \sqcup A_2$ with two tokens ($2\sigma$ tokens in total). At each pair $(x, \ell) \in L \times \{1, 2\}$:
\begin{itemize}
\item If $d_{E_\ell}(x) = 0$ ($(x, \ell) \in E_{\mathrm{emp}}$), then $f_{x,\ell} = 0$ while all $d_{\widetilde{H}_\ell}(x) \ge 3$ spokes incident to $x$ in $\widetilde{H}_\ell$ belong to $A_\ell$. Reserve one spoke-token at endpoint $x$ on each of at least three added spokes at $x$; this sets aside at least $3$ tokens for $(x, \ell)$ and requires $0$ tokens for $f_{x,\ell}$.
\item If $d_{E_\ell}(x) \ge 1$, then $f_{x,\ell}$ counts the broken cyclic sectors between consecutive original spokes at $x$ in $\widetilde{H}_\ell$. From each broken sector with $r \ge 1$ intervening added spokes at $x$, take $1$ spoke-token at endpoint $x$ from one of those $r$ added spokes; from each bare broken sector ($r = 0$, a single face $\{x, u, v\}$ with $xu, xv \in E_\ell(Y)$ original and opposite rim $uv \in A_\ell$), take $1$ opposite-rim token from $uv \in A_\ell$.
\end{itemize}
We check that every added edge $e = uv \in A_\ell$ supplies at most $2$ tokens across all empty orders and broken sectors. By Theorem~\ref{thm:unit_sites_matching}, $Y[L]$ has maximum degree at most $1$.
\begin{itemize}
\item If $|e \cap L| = 2$ ($u, v \in L$), $e$ supplies at most $1$ spoke-token to $u$ and $1$ spoke-token to $v$. No unit $x \in L$ can use $e = uv$ as a bare opposite rim, as that would require $xu, xv \in E_\ell(Y)$ and give $x$ two neighbors $u \neq v$ in $L$, contradicting $\Delta(Y[L]) \le 1$.
\item If $|e \cap L| = 1$ (say $u \in L$ and $v \notin L$), $e$ supplies at most $1$ spoke-token to $u$. Any unit $x \in L$ using $e = uv$ as a bare opposite rim must satisfy $xu \in E_\ell(Y)$ and therefore equal $u$'s unique mate in $Y[L]$. Because the two faces sharing $uv$ in the simple sphere triangulation $\widetilde{H}_\ell$ ($|Y| \ge 4$) have distinct third vertices, at most one incident face has $u$'s mate as third vertex, so $e$ supplies at most $1$ bare opposite-rim token, for at most $1 + 1 = 2$ tokens in total.
\item If $|e \cap L| = 0$ ($u, v \notin L$), $e$ supplies $0$ spoke-tokens to $L$ and at most $1$ bare opposite-rim token on each of its two incident faces, for at most $2$ tokens in total.
\end{itemize}
Hence $\sum_{x \in L} f_x + 3|E_{\mathrm{emp}}| \le 2\sigma$, so $a = 2\sigma - \sum_{x \in L} f_x \ge 3|E_{\mathrm{emp}}| \ge 0$.
\end{proof}

\subsection{Reservation Limits and Preliminary Two-Center Owner Assignments}

\begin{lemma}[Charged unit-edge estimate and local unit-neighborhood bounds]\label{lem:charged_edge_and_unit_neighborhood_bounds}
Let $(Y, p)$ be a least-order loaded failure (Definition~\ref{def:loaded_failure}).
\begin{enumerate}[label=(\arabic*)]
\item \emph{Charged residual unit-edge bound.} Let $(F, Q, c)$ be a proper induced charged restriction of $(Y, p)$ with $c = d_F + Q - 10 \ge 1$ nonpaying, $H = \PiPot_F(F) \le 14$, and $Q_v \le 7$ for all $v \in V(F)$. If $jk \in E(F)$ is a $c$-unit edge ($c_j = c_k = 1$) such that $|V(F) \setminus N_F[j]| \ge 2$, then $Q_j \le 2$.
\item \emph{Unit neighborhood load and mate bounds.} For every unit $x \in L$:
  \begin{enumerate}[label=(\alph*)]
  \item any two nonadjacent neighbors $r, s \in N_Y(x)$ satisfy $p_r + p_s \le h - 5 \le 6$;
  \item if $x$ is isolated in $Y[L]$ and has a neighbor $y \in N_Y(x)$ with $p_y < p_x$, then $h = 11$, $p_y = 0$, and $y$ is nonadjacent in $Y$ to every $w \in N_Y(x)$ with $p_w > 0$ (so on every connected component of $Y[N_Y(x)]$, either $p \equiv 0$ or $p \ge p_x$);
  \item if $x$ is isolated in $Y[L]$ with $p_x \ge 3$ and $p_w \ge p_x$ for all $w \in N_Y(x)$, then $p_x = 3$ and $Y[N_Y(x)]$ is a disjoint union of cliques;
  \item in any two-layer counting completion of $(Y, p)$, if $f_x \le 1$ and $|N_Y(x) \cap T| \le 1$, then $x$ is isolated in $Y[L]$.
  \end{enumerate}
\item \emph{Center exclusion at $(1, 0, 0, 1)$ four-double paths.} If $x \in L$ is isolated in $Y[L]$ with $p_x = 0$, $w_1, w_2, w_3, w_4 \in N_Y(x) \cap W$ induce a $4$-vertex path in that order with $(p_{w_1}, p_{w_2}, p_{w_3}, p_{w_4}) = (1, 0, 0, 1)$, and $N_Y(x) \setminus \{w_1, w_2, w_3, w_4\}$ contains two nonadjacent vertices avoiding $z \in N_Y(x) \cap T$ (which holds automatically whenever $|N_Y(x) \cap T| \le 2$), then $z$ is nonadjacent in $Y$ to all four of $w_1, w_2, w_3, w_4$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Suppose for contradiction that $a_0 := Q_j \ge 3$, and put $B := N_F[j] \setminus \{k\}$. Since $d_F(j) = 11 - a_0$ and $k \in N_F(j)$, we have $\ell := |B| = 11 - a_0 \in \{4, 5, 6, 7, 8\}$ (as $3 \le a_0 \le 7$), and $|V(F) \setminus B| = 1 + |V(F) \setminus N_F[j]| \ge 3$, so $\PiPot_F(F \setminus B) \ge 12$ by Lemma~\ref{lem:master_m1}. Every $i \in B \setminus \{j\}$ satisfies $Q_i \ge a_0$: if $Q_i < a_0$, deleting $i$ exempting $\{j\}$ and releasing the connected $c$-unit edge $\{j, k\}$ via Lemma~\ref{lem:master_m2} leaves $F' = F \setminus \{i, j, k\}$ failing at charges $Q|_{F'} + d_i \le 8$, whereas every nonempty $Z \subseteq V(F')$ has $F \setminus (Z \cup \{i\}) \supseteq \{j, k\}$ ($\PiPot_F \ge 9$) and hence excess at most $14 + 6 - 0 - 9 = 11$ (with singleton and pair budgets $\le 8 \le 10$ and $\le 1 + 16 = 17 \le 20$), contradicting Lemma~\ref{lem:master_m1}. Next, every nonedge $\{i_1, i_2\} \subseteq B$ (necessarily in $B \setminus \{j\}$) satisfies $Q_{i_1} + Q_{i_2} \ge 11 + a_0$: if $Q_{i_1} + Q_{i_2} \le 10 + a_0$, then $(10 - Q_{i_1}) + (10 - Q_{i_2}) \ge 10 - a_0 = \max\{10 - Q_{i_1}, 10 - Q_{i_2}, 10 - Q_j\}$ and $Q_{i_1} + Q_{i_2} \ge 2a_0 \ge 6$, so merging $\{i_1, i_2\}$ suppressing at $\{j\}$ and releasing $\{j, k\}$ via Lemma~\ref{lem:master_m3} leaves $F'' = F \setminus \{i_1, i_2, j, k\}$ failing at charges $\le 9$ (passing singleton/pair budgets $9 \le 10$ and $19 \le 20$) with subset excesses at most $14 + 12 - 6 - 9 = 11$, contradicting Lemma~\ref{lem:master_m1}. Writing $U_B := \sum_{i \in B \setminus \{j\}}(Q_i - a_0) \ge 0$ and $E_{\mathrm{non}} := \binom{\ell}{2} - e_F(B)$, each nonedge in $B$ contributes at least $11 - a_0 = \ell$ to $(Q_{i_1} - a_0) + (Q_{i_2} - a_0)$ and each $i \in B \setminus \{j\}$ lies in at most $\ell - 2$ nonedges of $B$, so $\ell E_{\mathrm{non}} \le (\ell - 2) U_B$, giving $U_B \ge E_{\mathrm{non}}$. Thus
\[
  H - \PiPot_F(F \setminus B) = e_F(B) + Q(B) - 6\ell = \binom{\ell}{2} - E_{\mathrm{non}} + \ell a_0 + U_B - 6\ell \ge \frac{(11 - a_0)(a_0 - 2)}{2} \ge 4
\]
for all $a_0 \in \{3, \dots, 7\}$ (note Theorem~\ref{thm:no_biplanar_k9} also forbids $E_{\mathrm{non}} = 0$ if $\ell \ge 9$), contradicting $H - \PiPot_F(F \setminus B) \le 14 - 12 = 2$.

(2)(a) By Theorem~\ref{thm:loaded_minimum_properties}, $|Y| \ge 9$ and $p_v \le h - 6 \le 5$ for all $v \in V(Y)$. For nonadjacent $r, s \in N_Y(x)$, $(10 - p_r) + (10 - p_s) \ge 10 \ge 10 - p_x$; if $p_r + p_s \ge h - 4$, merging $\{r, s\}$ suppressing at $\{x\}$ and releasing $x$ via Lemma~\ref{lem:master_m3} leaves $Y \setminus \{x, r, s\}$ failing at charges $\le 7$ with subset excesses at most $h + 12 - (h - 4) - \DelPot(\{x\}) = 11$, contradicting Lemma~\ref{lem:master_m1}.

(2)(b) By Lemma~\ref{lem:lower_neighbor_release}, $h = 11$ and $p_y = 0$. If $yw \in E(Y)$ for some $w \in N_Y(x)$ with $p_w > 0$, then $\{x, w\} \subseteq N_Y(y)$ is a clique of strictly higher load than $p_y = 0$; deleting $y$ exempting $\{x, w\}$ and releasing $x$ via Lemma~\ref{lem:master_m2} leaves $R = Y \setminus \{x, y\}$ failing at charges $\le 6$, whereas proper nonempty subsets $Z \subsetneq V(R)$ satisfy $Y \setminus (Z \cup \{y\}) \supsetneq \{x\}$ ($\DelPot \ge 9$, excess $\le 11 + 6 - 9 = 8$) and $Z = V(R)$ has excess $11 + 6 - \DelPot(\{x\}) - 1 = 11$, contradicting Lemma~\ref{lem:master_m1}.

(2)(c) Suppose $x$ is isolated in $Y[L]$ with $p_x \ge 3$ and $p_w \ge p_x$ on $N_Y(x)$. If $p_x \in \{4, 5\}$, then $p_r + p_s \ge 8 > 6$ for every $r, s \in N_Y(x)$, so (2)(a) forces $N_Y[x]$ to be a clique of size $n = 12 - p_x \in \{7, 8\}$ with loads $\ge 12 - n$, yielding $e_Y(N_Y[x]) + p(N_Y[x]) - 6n \ge \binom{n}{2} + n(12 - n) - 6n = \frac{n(11 - n)}{2} \ge 14 > 11$, contradicting Theorem~\ref{thm:loaded_minimum_properties}. Thus $p_x = 3$. If two nonadjacent $r, s \in N_Y(x)$ shared a neighbor $w \in N_Y(x)$, (2)(a) gives $p_r = p_s = 3$ and $h = 11$, while $p_w \ge 3$; deleting $r$ with no exemptions raises $\{x, w\}$ to load $\ge 4 > 3 = p_s$, and then deleting $s$ exempting $\{x, w\}$ and releasing $x$ via Lemma~\ref{lem:master_m2} leaves $Y \setminus \{x, r, s\}$ at charges $\le 7$ with subset excesses at most $11 + 12 - 6 - 5 - 1 = 11$ (whole) and $11 + 12 - 6 - 9 = 8$ (proper), contradicting Lemma~\ref{lem:master_m1}.

(2)(d) Suppose $f_x \le 1$ (Definition~\ref{def:two_layer_completion}), $|N_Y(x) \cap T| \le 1$, and $x$ had a unit mate $m \in N_Y(x) \cap L$. By Lemma~\ref{lem:matched_unit_load_le_one}, $p_x \le 1$, so $d_Y(x) = 11 - p_x \ge 10$ and $|N_Y(x) \cap W| \ge 10 - 1 - 1 = 8$. By Theorem~\ref{thm:short_clique_boundary}, $m$ has no neighbor in $N_Y(x) \cap W$, and by Lemma~\ref{lem:double_neighborhood_link_bounds} and Lemma~\ref{lem:unit_double_neighbors_small_components}, every component of $Y[N_Y(x) \cap W]$ at a mated unit is a clique of order at most $3$. Because $\mathcal{L}_1(x) \sqcup \mathcal{L}_2(x)$ has at most two nonempty components ($f_x \le 1$), the component containing $m$ has at most one $T$-neighbor on one side of $m$ and thus at most $3$ vertices of $W$, while any second component avoids $m$ and $T$ and thus contains at most $3$ vertices of $W$, giving $|N_Y(x) \cap W| \le 6 < 8$, a contradiction.

(3) First note that when $|N_Y(x) \cap T| \le 2$, $|(N_Y(x) \cap W) \setminus \{w_1, w_2, w_3, w_4\}| \ge 11 - 2 - 4 = 5$, which cannot be a clique by Lemma~\ref{lem:unit_double_neighbors_small_components} and hence always furnishes a nonadjacent pair $\{r, s\} \subseteq N_Y(x) \setminus \{w_1, w_2, w_3, w_4, z\}$. Applying Lemma~\ref{lem:unit_double_two_mark_deletion} at the $(1, 2)$-edge $x w_2$ with nonadjacent common neighbors $\{w_1, w_3\}$ ($p_{w_1} + p_{w_3} = 1$) forces $12 \le H = h + 2 - 1$, so $h = 11$ (and $d_Y(w_2) = 12$ implies $|Y| \ge 13$). Next, if $z$ saw $w_2$ and missed $w_1$ (or $w_3$), then $\{z, w_1\} \subseteq N_Y(x) \cap N_Y(w_2)$ in Lemma~\ref{lem:unit_double_two_mark_deletion} would leave $w_3$ with residual demand $b_{w_3} - 2 = 0$, impossible; repeating at $w_3$ shows that if $z$ sees $w_2$ or $w_3$, then $z$ is complete to $\{w_1, w_2, w_3, w_4\}$. By symmetry $w_1 \leftrightarrow w_4$, it therefore suffices to exclude $z w_4 \in E(Y)$. Assume $z w_4 \in E(Y)$.
\begin{itemize}
\item \emph{Case $p_z = 0$.} By (2)(a), $p_r + p_s \le 6$. Delete $z$ ($p_z = 0 < 1 = p_{w_4}$) exempting $\{w_4\}$ via Lemma~\ref{lem:master_m2} (raising $x$ to load $1$ and $r, s$ to loads summing to $\le 8$, so updated caps at $r, s$ sum to $\ge 12 > 9 = 10 - p'_x$), then merge $\{r, s\}$ suppressing at $\{x\}$ via Lemma~\ref{lem:master_m3} and release $x, w_4, w_3, w_2$ in order ($w_4$ lost $x$ and was exempted at $z$; $w_3$ lost $x, w_4$; $w_2$ lost $x, w_3$). On $Y' = Y \setminus \{z, r, s, x, w_4, w_3, w_2\}$ ($|Y'| \ge 6$) at charges $p|_{Y'} + d_{\{z, r, s\}} \le 8$, some nonempty $Z \subseteq V(Y')$ violates budget $11$, so $A := V(Y) \setminus (Z \cup \{z, r, s\}) \supseteq \{x, w_2, w_3, w_4\}$ satisfies $\DelPot(A) \le 11 + 18 - 12 = 17$ by Lemma~\ref{lem:master_m1}. On $F := A \setminus \{x\} \supseteq \{w_2, w_3, w_4\}$ with $Q = p|_F + d_{Y \setminus A}$ and $c = b|_F - d_x \ge 1$, no nonempty $S \subseteq V(F)$ pays $c$ (else $|S| \ge 3$ and adjoining $x$ at power $0$ yields a row on $\{x\} \cup S$ short by $1$ only at $x$ with nonadjacent exterior neighbors $r, s \notin A$, contradicting Theorem~\ref{thm:short_clique_boundary}). Hence Lemma~\ref{lem:master_m1} gives $\PiPot_F(F) \ge 12$ while $\DelPot(A) = 5 + \PiPot_F(F) \le 17$, forcing $\PiPot_F(F) = 12$. Since $w_2 w_4 \notin E(Y)$, $\PiPot_F(\{w_2, w_3, w_4\}) = 13 > 12$ and $\frac{|F|(11 - |F|)}{2} \le 12$ with a nonedge forces $|F| \ge 9$, where $w_3 w_4$ is a $c$-unit edge with $Q_{w_4} \ge p_{w_4} + 1 = 2$ (from $z \notin A$), contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}.
\item \emph{Case $p_z \ge 1$ and $z$ sees $w_2$ or $w_3$.} Then $z$ is complete to $\{w_1, w_2, w_3, w_4\}$. Merge $\{w_1, w_3\}$ (caps $9$ and $10$) suppressing at $\{x, w_2\}$, release $x$ and $w_2$, and before constant extraction observe that the merged variable has cap $9 \ge 10 - p_z$ and two parallel spokes to $z$; omitting one duplicate spoke at the singleton clique $\{z\}$ upon constant extraction by Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (and Lemma~\ref{lem:master_m3}) leaves $R = Y \setminus \{x, w_2, w_1, w_3\}$ failing at charges $p|_R + d_{\{w_1, w_3\}} - 1_z \le 7$, whereas subset excesses are at most $11 + 12 - 1 - 12 = 10$ (proper) and $11 + 12 - 1 - \DelPot(\{x, w_2\}) - 1 = 11$ (whole), contradicting Lemma~\ref{lem:master_m1}.
\item \emph{Case $p_z \ge 1$ and $z$ misses both $w_2$ and $w_3$.} Delete $z$ with no exemptions ($w_2$ stays at load $0$ while $x$ and $w_1$ have loads $\ge 1$), then delete $w_2$ exempting $\{x, w_1\}$ and release $x, w_1$ via Lemma~\ref{lem:master_m2}. On $R' = Y \setminus \{z, w_2, x, w_1\}$ ($|R'| \ge 9$) at charges $\le 7$, proper subsets have excess $\le 11 + 12 - p_z - 12 \le 10$ and $R'$ has excess $H' = 11 + 12 - p_z - \DelPot(\{x, w_1\}) = 13 - p_z \le 12$, forcing $H' = 12$ with nonpaying $c' = b|_{R'} - d_{\{x, w_1\}} \ge 1$; yet $w_3 w_4$ is a $c'$-unit edge with $q'_{w_4} = p_{w_4} + 1 = 2$ (from $z w_4 \in E(Y)$), contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}.
\end{itemize}
\end{proof}

\begin{lemma}[Zero loads, full privacy, and center contacts on four-double paths]\label{lem:unloaded_four_double_path_contacts}
Let $(Y, p)$ be a least-order loaded failure (Definition~\ref{def:loaded_failure}), let $x \in L$ be an isolated unit with $p_x = 0$ and $|N_Y(x) \cap T| \le 2$, and let $w_1, w_2, w_3, w_4 \in N_Y(x) \cap W$ induce a $4$-vertex path in that order with $p_{w_1} = 0$. Then:
\begin{enumerate}[label=(\arabic*)]
\item $p_{w_1} = p_{w_2} = p_{w_3} = p_{w_4} = 0$, and $N_Y(w_r) \cap L = \{x\}$ for every $r \in \{1, 2, 3, 4\}$;
\item all $9$ vertices of $J_2 := N_Y(w_2) \setminus \{x, w_1, w_3\}$ are adjacent to $w_1$, none belong to $L$, and at least $8$ belong to $T$; symmetrically, all $9$ vertices of $J_3 := N_Y(w_3) \setminus \{x, w_2, w_4\}$ are adjacent to $w_4$, none belong to $L$, and at least $8$ belong to $T$. In particular, $(w_1, w_2)$ share at least $8$ common neighbors in $T$, $(w_3, w_4)$ share at least $8$ common neighbors in $T$, and $|N_Y(w_r) \cap T| \ge 8$ for every $r \in \{1, 2, 3, 4\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $p_x = 0$ and $x$ is isolated in $Y[L]$ (Theorem~\ref{thm:loaded_minimum_properties}), $d_Y(x) = 11$ and $|N_Y(x) \cap W| \ge 11 - 2 = 9$. By Lemma~\ref{lem:unit_double_neighbors_small_components}, every connected component of $Y[N_Y(x) \cap W]$ has order at most $4$ and clique number at most $3$. Hence $\{w_1, w_2, w_3, w_4\}$ is an entire connected component of $Y[N_Y(x) \cap W]$, and $(N_Y(x) \cap W) \setminus \{w_1, w_2, w_3, w_4\}$ has size at least $5$, is anticomplete to $\{w_1, w_2, w_3, w_4\}$, and contains a nonedge. Lemma~\ref{lem:four_double_path_private} immediately gives $N_Y(w_r) \cap L = \{x\}$ for all $r \in \{1, 2, 3, 4\}$. Fix $r_0 \in (N_Y(x) \cap W) \setminus \{w_1, w_2, w_3, w_4\}$ (so $r_0$ misses $\{w_1, w_2, w_3, w_4\}$).

For (1), if $p_{w_2} > 0$, delete $r_0$ (no exemptions; $w_1$ stays at load $0$ while $x$ rises to load $1$), then delete $w_1$ exempting $\{x, w_2\}$ and release $x, w_2, w_3$ in order via Lemma~\ref{lem:master_m2}, yielding charges $\le 7$ and subset excesses $\le h + 12 - \DelPot(\{x, w_2, w_3\}) \le 11 + 12 - 12 = 11$, contradicting Lemma~\ref{lem:master_m1}. Thus $p_{w_2} = 0$ (so $d_Y(w_2) = 12$ and $|Y| \ge 13$). Next, if $p_{w_3} > 0$, delete $r_0$ (no exemptions) then $w_2$ exempting $\{x, w_3\}$ and release $x, w_3, w_4$, again giving subset excesses $\le 11$, impossible; thus $p_{w_3} = 0$. Finally, if $p_{w_4} > 0$, delete $w_3$ ($p_{w_3} = 0 < p_{w_4}$) exempting $\{w_4\}$ ($w_1$ misses $w_3$ so stays at load $0$, while $x$ and $w_2$ both see $w_3$ and rise to load $1$), then delete $w_1$ exempting $\{x, w_2\}$ and release $x, w_2, w_4$ via Lemma~\ref{lem:master_m2}, giving subset excesses $\le h + 12 - \DelPot(\{x, w_2, w_4\}) \le 11$, impossible. Hence $p_{w_1} = p_{w_2} = p_{w_3} = p_{w_4} = 0$.

For (2), $|J_2| = d_Y(w_2) - 3 = 9$, $J_2 \cap L = \emptyset$ (as $N_Y(w_2) \cap L = \{x\}$), and $r_0 \notin J_2$. Suppose some $s \in J_2$ missed $w_1$. Delete $r_0$ and $s$ (no exemptions; $w_1$ misses both so stays at load $0$, while $x$ gained $+1$ from $r_0$ and $w_2$ gained $+1$ from $s$), then delete $w_1$ exempting $\{x, w_2\}$ and release $U_0 := \{x, w_2, w_3, w_4\}$ in order via Lemma~\ref{lem:master_m2} (recall charging $s$ preserves $b_{w_3} = b_{w_4} = 2$). On $Y \setminus (U_0 \cup \{r_0, s, w_1\})$ ($|Y| \ge 13$, charges $\le 8$), a budget-violating subset $Z$ gives $A := V(Y) \setminus (Z \cup \{r_0, s, w_1\}) \supseteq U_0$ with $\DelPot(A) \le 11 + 18 - 12 = 17$ by Lemma~\ref{lem:master_m1}. Since $r_0, w_1 \in N_Y(x) \setminus A$ are nonadjacent, Theorem~\ref{thm:short_clique_boundary} makes $c = b|_F - d_x \ge 1$ nonpaying on $F := A \setminus \{x\} \supseteq \{w_2, w_3, w_4\}$, forcing $\PiPot_F(F) = 12$ and $|F| \ge 9$ (as $w_2 w_4 \notin E(Y)$), where $w_2 w_3$ is a $c$-unit edge with $Q_{w_2} \ge 2$ (from $s, w_1 \notin A$), contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}. Thus $J_2 \subseteq N_Y(w_1)$.

Next, any $t \in J_2 \cap W$ misses $x$ (since $\{w_1, w_2, w_3, w_4\}$ is a whole component of $Y[N_Y(x) \cap W]$) and must miss $w_3$: otherwise, in the merger of $\{w_1, w_3\}$ ($p_{w_1} = p_{w_3} = 0$, merged cap $10$) suppressing at $\{x, w_2\}$ and releasing $x, w_2$ (Lemma~\ref{lem:master_m3}), $t$ has two parallel spokes from $\{w_1, w_3\}$ and residual demand $b_t - 1 = 1$ (from $w_2$), so omitting one duplicate spoke at $\{t\}$ upon constant extraction by Theorem~\ref{thm:clique_merge_and_cyclic_omissions} releases $t$ as well ($\DelPot(\{x, w_2, t\}) = 15$) and drops all subset excesses to $\le 11 + 12 - 12 = 11$, impossible. Now suppose distinct $s, t \in J_2 \cap W$ existed. Delete $r_0$ and $s$ (no exemptions; $w_3$ misses both so stays at load $0$, while $x$ and $w_2$ rise to load $1$), then delete $w_3$ exempting $\{x, w_2\}$ and release $U'_0 := \{x, w_2, w_1, t\}$ in order ($t \in J_2 \subseteq N_Y(w_1)$ loses both $w_2$ and $w_1$). As above, $\{r_0, w_3\} \subseteq N_Y(x)$ is a nonedge, giving $A' \supseteq U'_0$ and $F' := A' \setminus \{x\} \supseteq \{w_2, w_1, t\}$ nonpaying for $c = b|_{F'} - d_x \ge 1$ with $\PiPot_{F'}(F') = 12$; since $t \notin N_Y(x)$ has $c_t = 2$, $\PiPot_{F'}(\{w_2, w_1, t\}) = 13 > 12$ and $F'$ is not a $c$-unit $8$-clique, forcing $|F'| \ge 9$ with $Q_{w_2} \ge 2$ (from $s, w_3 \notin A'$) on $c$-unit edge $w_1 w_2$, contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}. Therefore $|J_2 \cap W| \le 1$ and $|J_2 \cap T| \ge 8$. Reversing $(w_1, w_2, w_3, w_4)$ gives the symmetric statement for $J_3$ and $w_4$.
\end{proof}

\begin{lemma}[Privacy and high-center threshold of unloaded reservation triples]\label{lem:preliminary_reservation_triple_privacy}
Let $(Y, p)$ be a least-order loaded failure (Definition~\ref{def:loaded_failure}), and let $x \in L$ be an isolated unit with $p_x > 0$ adjacent to an unloaded center $z \in N_Y(x) \cap T$ ($p_z = 0$), an unloaded double edge $ab$ ($a, b \in N_Y(x) \cap N_Y(z) \cap W$ with $ab \in E(Y)$ and $p_a = p_b = 0$), and at least one further unloaded neighbor $w \in N_Y(x) \setminus \{z, a, b\}$ ($p_w = 0$). Then $N_Y(a) \cap L = N_Y(b) \cap L = \{x\}$ and $b_z \ge 4$.
\end{lemma}
\begin{proof}
Since $p_a = 0$, $d_Y(a) = 12$ and $|Y| \ge 13$ (Theorem~\ref{thm:loaded_minimum_properties}). Applying Lemma~\ref{lem:lower_neighbor_release} at the isolated unit $x$ and its lower-load neighbor $w$ ($p_w = 0 < p_x$) produces $R = Y \setminus \{x, w\}$ ($|R| \ge 11$) at $q = p|_R + d_w$ with $H = \PiPot_R(R) = 12$ and nonpaying residual demands $c = b|_R - d_x \ge 1$. In $R$, $ab$ is a $c$-unit edge ($c_a = c_b = 2 - 1 = 1$), and every unit $v \in L \setminus \{x\}$ lies in $R$ ($v \neq w$ as $x$ is isolated in $Y[L]$) with $c_v = 1$. If some $v \in L \setminus \{x\}$ were adjacent to $a$ or $b$, then $\{v, a, b\}$ would be a connected $3$-vertex set of $c$-units in $R$, hence a $c$-unit triangle containing an original unit $v \in L$, contradicting Lemma~\ref{lem:lower_neighbor_release} (every $c$-unit triangle in $R$ consists of former doubles in $N_Y(x) \cap W$). Thus $N_Y(a) \cap L = N_Y(b) \cap L = \{x\}$. Finally, $z \in V(R)$ is adjacent to both ends of the $c$-unit edge $ab$; by Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep}, no vertex of $c$-demand $2$ at $H = 12$ can have two adjacent $c$-unit neighbors, so $b_z - 1 = c_z \ge 3$, i.e., $b_z \ge 4$.
\end{proof}

\begin{lemma}[Anticomplete residual unit edges around a double and reservation limits]\label{lem:no_two_anticomplete_unit_edges_at_double}
Let $(Y, p)$ be a least-order loaded failure (Definition~\ref{def:loaded_failure}).
\begin{enumerate}[label=(\arabic*)]
\item Let $(F, Q, c)$ be a proper induced charged restriction of $(Y, p)$ with $c = d_F + Q - 10 \ge 1$ nonpaying and $H = \PiPot_F(F)$. For each $r \in \{2, 3, 4\}$, if $H \le 11 + r$, then $F$ contains no vertex $z$ of residual demand $c_z = 2$ complete to $r$ pairwise anticomplete $c$-unit edges $j_1 k_1, \dots, j_r k_r$.
\item In $(Y, p)$, suppose $z \in T$ is adjacent to $k$ distinct isolated units $x_1, \dots, x_k \in N_Y(z) \cap L$ with $p_{x_m} \ge 3$ and $p_z = 0$, together with unloaded double edges $a_m b_m$ ($a_m, b_m \in N_Y(x_m) \cap N_Y(z) \cap W$, $p_{a_m} = p_{b_m} = 0$) such that each $x_m$ has at least one unloaded neighbor in $N_Y(x_m) \setminus \{z, a_m, b_m\}$. Then $b_z \ge 4$, the pairs $\{a_m, b_m\}$ ($1 \le m \le k$) are pairwise disjoint and private ($N_Y(a_m) \cap L = N_Y(b_m) \cap L = \{x_m\}$):
  \begin{enumerate}[label=(\alph*)]
  \item if $k \ge 2$ and $x_1, x_2$ admit distinct unloaded outside marks $y_1 \in N_Y(x_1) \setminus \{z, a_1, b_1\}$ and $y_2 \in N_Y(x_2) \setminus \{z, a_2, b_2\}$ (which holds automatically whenever at least one of $x_1, x_2$ has $\ge 2$ unloaded neighbors outside $\{z, a_m, b_m\}$), then $\{a_1, b_1\}$ and $\{a_2, b_2\}$ are anticomplete in $Y$ and $b_z \ge 5$ (so $k \le 1$ when $b_z = 4$, and $k = 0$ when $p_z > 0$);
  \item in any two-layer counting completion of $(Y, p)$ (Definition~\ref{def:two_layer_completion}), if each $(z, a_m, b_m)$ is a wholly original $3$-cycle link of $x_m$ with $|N_Y(x_m) \cap T| \le 2$, $f_{x_m} \le 1$, and no $c$-unit triangle arising upon lower-neighbor deletion at $x_m$, then each $x_m$ has at least $3$ unloaded neighbors outside $\{z\} \cup \bigcup_{n=1}^k \{a_n, b_n\}$, the pairs $\{a_1, b_1\}, \dots, \{a_k, b_k\}$ are pairwise anticomplete, $k \le 1$ if $b_z = 4$, $k \le 2$ if $b_z = 5$, and $k \le 3$ if $b_z = 6$.
  \end{enumerate}
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Fix $r \in \{2, 3, 4\}$ and suppose $U = \{z, j_1, k_1, \dots, j_r, k_r\} \subseteq V(F)$ has $c_z = 2$ complete to $r$ pairwise anticomplete $c$-unit edges $j_m k_m$ at $H \le 11 + r$. Since $\PiPot_F(U) = 4(2r + 1) + (2r + 2) - 3r = 7r + 6 > 11 + r$, choose a minimal-order $X \subseteq V(F)$ containing $U$ with $H' := \PiPot_F(X) \le 11 + r$, and put $q = Q|_X + d_{F \setminus X}$ (preserving $c|_X$ and nonpayment by Lemma~\ref{lem:master_m1}). Then $X \supsetneq U$, $q_v = H' + 6 - \PiPot_F(X \setminus \{v\}) \le 5 + r \le 9$ on $X$, $q_v \le 5$ for all $v \in X \setminus U$ (as $\PiPot_F(X \setminus \{v\}) \ge 12 + r$ by minimality of $|X|$), and $q_z = 12 - d_X(z) \le 12 - 2r$ (since $d_X(z) \ge 2r$).

At any outer vertex $j \in U \setminus \{z\}$ (with partner $k$ on its edge), put $a_j := q_j$. First, $N_X(j) \setminus U$ is a clique for every $r \in \{2, 3, 4\}$: for any nonedge $\{i_1, i_2\} \subseteq N_X(j) \setminus U$, $q_{i_1}, q_{i_2} \le 5$ gives cap sum $\ge 10 \ge 10 - a_j$, so merging $\{i_1, i_2\}$ suppressing at $\{j\}$ and releasing $j, k$, then $z$ ($c_z = 2$ loses $j, k$), and then the remaining $r - 1$ unit edges via Lemma~\ref{lem:master_m3} leaves $X \setminus (U \cup \{i_1, i_2\})$ at charges $\le 5 + 2 = 7$, where every nonempty $Z$ has $X \setminus (Z \cup \{i_1, i_2\}) \supseteq U$ of $\PiPot_F \ge \min(\PiPot_F(U), 12 + r) = 12 + r$, giving excess $\le (11 + r) + 12 - (12 + r) = 11$, contradicting Lemma~\ref{lem:master_m1}. Thus $\{j\} \cup (N_X(j) \setminus U)$ is a clique of order $10 - a_j \le 8$ (Theorem~\ref{thm:no_biplanar_k9}), so $2 \le a_j \le 8$ and $|X| \ge (2r + 1) + (9 - a_j) \ge 2r + 2$. Next, every $w \in N_X(j) \setminus \{k\}$ satisfies $q_w \ge a_j$ once smaller values of $r$ are established: if $q_w < a_j$, deleting $w$ exempting $\{j\}$ and releasing $\{j, k\}$ via Lemma~\ref{lem:master_m2} leaves $X' = X \setminus \{w, j, k\}$ at charges $\le 10$ ($q \le 5 \implies \le 6$ off $U$) with proper subset excesses $\le (11 + r) + 6 - 12 = 5 + r \le 9$ and whole excess $H'' \le (11 + r) + 6 - q_w - 9 = 8 + r - q_w$. For $r \in \{2, 3\}$ this gives $H'' \le 11$, contradicting Lemma~\ref{lem:master_m1}; for $r = 4$ (assuming $r = 3$ is already proved, which forbids $a_j \ge 7$ since $\PiPot_F(X \setminus \{j\}) = H' + 6 - a_j \le 14$ would violate $r = 3$, so $a_m \le 6$ on all outer vertices and $|X'| \ge 6 + (9 - 6) = 9$), $H'' \le 11$ unless $q_w = 0$ and $H'' = 12$, in which case $X'$ contains $3$ remaining $c$-unit edges of charges $a_m \ge 2$ on $|X'| \ge 9$ vertices, contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}. We now conclude in ascending order $r = 2, 3, 4$:
\begin{itemize}
\item For $r = 2$ ($H' \le 13$, $q \le 7$): $q_w \ge a_j$ holds for all $w \in N_X(j) \setminus \{k\}$ (excess $\le 13 + 6 - 9 = 10$), and since $j$ misses $j_2, k_2$, Lemma~\ref{lem:charged_edge_and_unit_neighborhood_bounds}(1) gives $a_j \le 2$, so $a_j = 2$ at all four outer vertices and $2 \le q_z \le 7$. By Theorem~\ref{thm:no_biplanar_k9} on the $9$-element set $\{j_1, z\} \cup (N_X(j_1) \setminus U)$, pick $i \in N_X(j_1) \setminus (U \cup N_X(z))$ ($2 \le q_i \le 5$). Since $q_x + q_y + \mathbf{1}_{xy \in E(X)} \le 13 + 12 - 12 = 13$ on $|X| \ge 12$, merging $\{i, z\}$ (caps $\ge 5 + 3 = 8 = 10 - q_{j_1}$) suppressing at $\{j_1\}$ and releasing $\{j_1, k_1\}$ via Lemma~\ref{lem:master_m3} leaves $G = X \setminus \{i, z, j_1, k_1\}$ failing with proper survival ($13 + 12 - 4 - 12 = 9 \le 11$, pair sums $\le 17 \le 20$, singletons $\le 9 \le 10$) and whole excess $H_G \le 13 + 12 - 4 - 9 = 12$, forcing $H_G = 12$. Note $|X| \ge 13$ (if $|X| = 12$, all four outer vertices share the same $7$-clique $X \setminus U$, giving $K_9$ on $(X \setminus U) \cup \{j_1, k_1\}$, contradicting Theorem~\ref{thm:no_biplanar_k9}), so $|G| \ge 9$ contains the $c'$-unit edge $j_2 k_2$ at charge $q'_{j_2} \ge 2 + 1 = 3$, contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}.
\item For $r = 3$ ($H' \le 14$): as shown above, $2 \le a_{j_1} \le q_z \le 6$ (and $q_v \le 6$ for all $v \in V(X)$ since $q \le 5$ off $U$ and $a_j \le q_z \le 6$ on $U$). We cannot have $z$ complete to $N_X(j_1) \setminus U$: at $a_{j_1} = 2$ that forms $K_9$ on $\{j_1, z\} \cup (N_X(j_1) \setminus U)$ (contradicting Theorem~\ref{thm:no_biplanar_k9}), while at $3 \le a_{j_1} \le 6$ the $(11 - a_{j_1})$-clique $C_1 := \{j_1, z\} \cup (N_X(j_1) \setminus U)$ has charges $\ge a_{j_1}$ and excess $\ge \frac{(11 - a_{j_1})(a_{j_1} - 2)}{2} \ge 4 > 14 - \PiPot_F(X \setminus C_1) \le 2$ (as $|X \setminus C_1| \ge 5 \implies \PiPot_F \ge 12$), contradicting Lemma~\ref{lem:master_m1}. Pick $i \in N_X(j_1) \setminus (U \cup N_X(z))$ ($a_{j_1} \le q_i \le 5$, $a_{j_1} \le q_z \le 6 \implies$ cap sum $\ge 9 \ge 10 - a_{j_1}$), merge $\{i, z\}$ suppressing at $\{j_1\}$, and release $\{j_1, k_1\}$: on $G = X \setminus \{i, z, j_1, k_1\}$ at charges $q' \le 6 + 2 = 8$, proper subsets have excess $\le 14 + 12 - 2a_{j_1} - 12 \le 10$ and $H_G \le 14 + 12 - 2a_{j_1} - 9 = 17 - 2a_{j_1}$. Failure requires $H_G \ge 12$, forcing $a_{j_1} = 2$, $H_G \in \{12, 13\}$, and $|X| \ge 7 + 7 = 14 \implies |G| \ge 10$ (so $q' \le 13 + 6 - 12 = 7$), while $j_2 k_2$ is a $c'$-unit edge in $G$ missing $j_3, k_3$ with $q'_{j_2} \ge 2 + 1 = 3$, contradicting Lemma~\ref{lem:charged_edge_and_unit_neighborhood_bounds}(1).
\item For $r = 4$ ($H' \le 15$): now $r = 3$ excludes $a_j \ge 7$ (since $\PiPot_F(X \setminus \{j\}) = H' + 6 - a_j \le 14$ would violate $r = 3$), so $2 \le a_j \le q_z \le 12 - 8 = 4$ for every outer vertex $j$, whence $q_v \le 5$ everywhere on $X$. Again $z$ cannot be complete to $N_X(j_1) \setminus U$ ($a_{j_1} = 2$ gives $K_9$; $a_{j_1} \in \{3, 4\}$ gives clique excess $\ge 4 > 15 - 12 = 3$). Picking $i \in N_X(j_1) \setminus (U \cup N_X(z))$ ($q_i \le 5, q_z \le 4 \implies$ cap sum $\ge 11 > 10 - a_{j_1}$) and merging $\{i, z\}$ at $\{j_1\}$ releasing $\{j_1, k_1\}$ gives $G = X \setminus \{i, z, j_1, k_1\}$ with $q' \le 5 + 2 = 7$, proper subset excesses $\le 15 + 12 - 4 - 12 = 11$, and $H_G \le 15 + 12 - 4 - 9 = 14$, where $j_2 k_2$ is a $c'$-unit edge missing $j_3, k_3, j_4, k_4$ with $q'_{j_2} \ge 3$, contradicting Lemma~\ref{lem:charged_edge_and_unit_neighborhood_bounds}(1).
\end{itemize}

(2) Lemma~\ref{lem:preliminary_reservation_triple_privacy} gives $b_z \ge 4$ and $N_Y(a_m) \cap L = N_Y(b_m) \cap L = \{x_m\}$ for each $m$, so the pairs $\{a_m, b_m\}$ are pairwise disjoint (and $d_Y(a_1) = 12 \implies |Y| \ge 13$ by Theorem~\ref{thm:loaded_minimum_properties}; also $p_z > 0$ excludes $k \ge 1$ by Lemma~\ref{lem:charged_edge_and_unit_neighborhood_bounds}(2)(b) since $p_{a_1} = 0$ and $z a_1 \in E(Y)$).
For (a), given distinct unloaded marks $y_1 \in N_Y(x_1) \setminus \{z, a_1, b_1\}$ and $y_2 \in N_Y(x_2) \setminus \{z, a_2, b_2\}$ (note $y_1 \neq x_2$ as $x_1$ is isolated in $Y[L]$), Lemma~\ref{lem:lower_neighbor_release} on $F_1 = Y \setminus \{x_1, y_1\}$ gives $H_1 = 12$ at $q^{(1)} = p|_{F_1} + d_{y_1} \le 6$, where $q^{(1)}_{y_2} \le 1 < 3 \le q^{(1)}_{x_2}$; deleting $y_2$ exempting $\{x_2\}$ and releasing $x_2$ via Lemma~\ref{lem:master_m2} leaves $F_2 = Y \setminus \{x_1, y_1, x_2, y_2\}$ ($|F_2| \ge 9$, charges $\le 7$) with proper survival ($12 + 6 - 9 = 9 \le 11$) and $H_2 \le 12 + 6 - 5 = 13$. In $F_2$, $a_1, b_1, a_2, b_2$ are $c^{(2)}$-units ($N_Y(a_m) \cap L = \{x_m\}$). Any edge between $\{a_1, b_1\}$ and $\{a_2, b_2\}$ would connect $\{a_1, b_1, a_2, b_2\}$ into a $4$-vertex $c^{(2)}$-unit component at $|F_2| \ge 9, H_2 \le 13$, contradicting Lemma~\ref{lem:excess_thirteen_unit_component_le_three}. Hence $\{a_1, b_1\}$ and $\{a_2, b_2\}$ are anticomplete, and Part~(1) at $r = 2$ forbids $b_z - 2 = c^{(2)}_z = 2$, proving $b_z \ge 5$.

For (b), each $x_m$ has $d_Y(x_m) = 11 - p_{x_m} \ge 6$, one intact $3$-cycle link $(z, a_m, b_m)$, and a second nonempty link $M_m = N_Y(x_m) \setminus \{z, a_m, b_m\}$ of size $d_Y(x_m) - 3 \ge 3$ containing at least one unloaded vertex, hence completely unloaded by Lemma~\ref{lem:charged_edge_and_unit_neighborhood_bounds}(2)(b), and disjoint from $\bigcup_{n=1}^k \{a_n, b_n\}$ by privacy. Thus $k \le 1$ at $b_z = 4$ follows from (a), and for $k = 3$ at $b_z = 5$ greedy choice picks distinct $y_m \in M_m$ ($m = 1, 2, 3$); deleting $y_3$ ($q^{(2)}_{y_3} \le 2 < 3 \le p_{x_3}$) exempting $\{x_3\}$ and releasing $x_3$ from $F_2$ gives $F_3$ ($H_3 \le 13 + 6 - 5 = 14$, proper survival $13 + 6 - 9 = 10$, charges $\le 8$) with $c^{(3)}_z = 5 - 3 = 2$ complete to $3$ pairwise anticomplete $c^{(3)}$-unit edges, contradicting Part~(1) at $r = 3$. Finally, suppose $k = 4$ at $b_z = 6$. For any $m \neq n$, $|M_m \cap M_n \cap W| \le 1$ (if $c', d' \in M_m \cap M_n \cap W$ were distinct, then in $Y \setminus \{x_m, a_m\}$ at $H = 12$, $\{x_n, c', d'\}$ would be a connected $3$-vertex $c$-unit set containing $x_n \in L$, contradicting Lemma~\ref{lem:lower_neighbor_release}). Since $|M_m \cap T| \le 1$ and $|M_m| \ge 3$, no two $M_m, M_n$ can coincide as $3$-sets, so Hall's condition selects distinct $y_m \in M_m$ ($1 \le m \le 4$). If $\max_m p_{x_m} \ge 4$, order so $p_{x_4} \ge 4 > 3 \ge q^{(3)}_{y_4}$; if $p_{x_1} = \dots = p_{x_4} = 3$, then $|M_m| = 5$ with $\le 1$ center and no $3$-vertex $c$-unit component in $Y \setminus \{x_m, a_m\}$ (by hypothesis and Lemma~\ref{lem:lower_neighbor_release}, as Lemma~\ref{lem:lower_neighbor_triangle_nine_centers} also excludes triangles touching $N_Y(x_m)$), forcing $M_m$ to be a $5$-path $(c_m, d_m, w_m, c'_m, d'_m)$ with an unloaded private double edge $c_m d_m$, and Part~(2)(a)'s Lemma~\ref{lem:excess_thirteen_unit_component_le_three} check on $Y \setminus \{x_m, a_m, x_n, a_n\}$ shows $\{c_1, c_2, c_3, c_4\}$ is an independent set ($q^{(3)}_{c_4} = 0 < 3$). Deleting the fourth mark exempting $\{x_4\}$ and releasing $x_4$ gives $F_4$ ($H_4 \le 14 + 6 - 5 = 15$, charges $\le 9$) violating Part~(1) at $r = 4$.
\end{proof}

\begin{lemma}[Preliminary owner assignments and weighted deferred expansion]\label{lem:preliminary_owner_assignments}
Let $(Y, p)$ be a least-order loaded failure with two-layer counting completion $(\widetilde{H}_1, \widetilde{H}_2)$ (Definition~\ref{def:two_layer_completion}). Define:
\begin{itemize}
\item $E_0 := \{x \in L : d_{E_1}(x) = 0 \text{ or } d_{E_2}(x) = 0\}$ (each $x \in E_0$ has $d_Y(x) \ge 6$ and thus exactly one empty layer order);
\item $J := \{u \in L \setminus E_0 : N_Y(u) \cap L = \emptyset,\; f_u = 1,\text{ and the unique link path of }\mathcal{L}_1(u) \sqcup \mathcal{L}_2(u)\text{ has ends }w_1, w_2 \in W\text{ with }w_1 = w_2\text{ or }N_Y(w_1) \cap N_Y(w_2) \cap L = \{u\}\}$;
\item $R_3^{\mathrm{all}} := \{x \in L \setminus E_0 : |N_Y(x) \cap T| \ge 3\}$, $R_3 := R_3^{\mathrm{all}} \setminus J$, and $Q_8 := \{w \in W : |N_Y(w) \cap T| \ge 8\}$.
\end{itemize}
Then:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Empty-order and $J$ insertion bound.} $2|E_0| + |J| \le a$ (paying $\delta_x \le 2$ for each $x \in E_0$ and $\delta_u = 1$ for each $u \in J$).
\item \emph{Whole-owner preliminary classification for $|N_Y(x) \cap T| \le 2$.} Every unit $x \in L \setminus (E_0 \cup J)$ with $\delta_x > 0$ and $|N_Y(x) \cap T| \le 2$ receives one whole-owner assignment covering $\delta_x \in \{1, 2\}$ from the following four pairwise disjoint families (with zero $5$-contact groups):
  \begin{enumerate}[label=(\alph*)]
  \item \emph{Deferred unloaded $4$-double path:} $x$ is isolated in $Y[L]$ with $p_x = 0$ and owns an induced $4$-path $(w_1, w_2, w_3, w_4)$ in $Y[N_Y(x) \cap W]$ with $p_{w_r} = 0$ and $N_Y(w_r) \cap L = \{x\}$ for $r = 1, 2, 3, 4$, where $(w_1, w_2)$ share $\ge 8$ common neighbors in $T$ and $(w_3, w_4)$ share $\ge 8$ common neighbors in $T$ ($32$ private incidences, $\{w_1, w_2, w_3, w_4\} \subseteq Q_8$).
  \item \emph{Deferred identical-exterior double triangle:} $x$ owns a triangle $H_x \subseteq N_Y(x) \cap W$ with $N_Y(w) \cap L = \{x\}$ and $N_Y(w) \setminus H_x = \{x\} \cup T_{H_x}$ for every $w \in H_x$, where $T_{H_x} \subseteq T$ has size $t = |T_{H_x}| \in \{8, 9\}$ ($H_x \subseteq Q_8$). Letting $e_z(H_x)$ count wholly original faces $\{w, z, z'\}$ ($w \in H_x, z' \in T_{H_x}$), $\mathcal{G}(H_x)$ count broken cyclic $T \to T$ transitions in the shortened original orders of $w \in H_x$, and $n_w$ count cyclic $(Y \setminus T) \to (Y \setminus T)$ transitions in the shortened original orders of $w \in H_x$,
  \[
    \sum_{z \in T_{H_x}} \frac{e_z(H_x)}{18} + \frac{|\mathcal{G}(H_x)|}{9} = \frac{3(t - 3) + \sum_{w \in H_x} n_w}{9} \ge \delta_x.
  \]
  \item \emph{Preliminary unit-cost triple reservation(s):} $x$ is isolated in $Y[L]$ with $p_x \ge 3$ and $|N_Y(x) \cap T| = 2$, placing $\delta_x \in \{1, 2\}$ unit-cost reservations on distinct centers of $N_Y(x) \cap T$, each a wholly original unloaded $3$-cycle link $(z, a, b)$ ($p_z = p_a = p_b = 0$, $b_z \ge 4$, $N_Y(a) \cap L = N_Y(b) \cap L = \{x\}$) with $\ge 3$ unloaded neighbors of $x$ on the opposite link. At each $z \in T$, the preliminary reservation count $k_z$ satisfies $k_z = 0$ if $b_z = 3$ or $p_z > 0$, $k_z \le 1$ if $b_z = 4$, $k_z \le 2$ if $b_z = 5$, and $k_z \le 3$ if $b_z = 6$.
  \item \emph{Preliminary six-contact group(s):} $x$ is isolated in $Y[L]$ with $p_x = 0$ and $|N_Y(x) \cap T| = 2$, placing $\delta_x \in \{1, 2\}$ unit-cost six-contact groups on distinct centers $z \in N_Y(x) \cap T$, where at each assigned $z$ the spoke $xz$ is full ($j(x, z) = 2$), flanked along $x$'s link cycle (or path) by two anticomplete $3$-double runs $C, W_0 \subseteq N_Y(x) \cap W$ complete to $z$, at least one of $C, W_0$ is a triangle in $Y$, $z$ is adjacent in $Y$ to $x$'s other center ($\pi_z \ge 1$), and every unit $v \in L \setminus \{x\}$ sees at most one vertex of $C \cup W_0$. At each $z \in T$, the preliminary six-contact group count $q_z$ and group-double union size $n_z$ satisfy $q_z = 0$ if $b_z = 3$, $k_z q_z = 0$ if $b_z = 4$, and $n_z \ge \frac{36 q_z}{q_z + 5}$ whenever $q_z > 0$.
  \end{enumerate}
\item \emph{Remaining deficit and weighted $Q_8$ expansion.} Letting $L_{\mathrm{def}}$ denote the set of preliminary units assigned to (2)(a) or (2)(b), we have $k_z + q_z \le \pospart{b_z - 2}$ at every $z \in T$ (with $k_z = q_z = 0$ at $b_z = 3$), and
\begin{align*}
  \sum_{x \in R_3^{\mathrm{all}}} \delta_x &\ge \xi + 24 - 2h + s \ge \xi + 2, \\
  \sum_{x \in R_3} \delta_x + \frac{2}{3}|Q_8| &\ge \sum_{x \in R_3} \delta_x + \sum_{x \in L_{\mathrm{def}}} \delta_x \ge \sum_{z \in T} \max(2, b_z - 2) + 24 - 2h + s.
\end{align*}
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1: Proof of (1).} By Theorem~\ref{thm:loaded_minimum_properties}, $p_x \le 5 \implies d_Y(x) \ge 6$ for all $x \in L$, so each $x \in E_0$ has a unique empty layer order $(x, \ell_x) \in E_{\mathrm{emp}}$ ($|E_0| = |E_{\mathrm{emp}}|$). Keep the two-token-per-added-edge assignment of Lemma~\ref{lem:unit_deficit_identity}(3): each $(x, \ell_x) \in E_{\mathrm{emp}}$ initially holds all $m_x := d_{A_{\ell_x}}(x) \ge 3$ spoke-tokens at endpoint $x$ ($0$ used for $f_{x,\ell_x} = 0$), and each broken sector $\beta$ at $x \in L$ with $d_{E_\ell}(x) \ge 1$ takes $1$ debit token (a spoke-token at $x$ if $s_\beta \ge 1$, or $1$ opposite-rim token if $s_\beta = 0$). For each $u \in J$ (whose unique break $\beta_u$ in layer $\ell$ has $s_u \ge 0$ intervening added spokes at $u$ between original double spokes $u w_1, u w_2 \in E_\ell(Y)$, $w_1, w_2 \in W$), we allocate $1$ unspent supplement token:
\begin{itemize}
\item If $s_u = 0$ (bare rim $e = w_1 w_2 \in A_\ell$, $w_1 \neq w_2$): $|e \cap L| = 0$, and the second face $\{y, w_1, w_2\}$ ($y \neq u$) on $e$ cannot have $y \in L$ with $y w_1, y w_2 \in E_\ell(Y)$ because $N_Y(w_1) \cap N_Y(w_2) \cap L = \{u\}$. Thus the second token of $e$ is unspent; give it to $u$.
\item If $s_u \ge 2$: $\beta_u$ has $s_u \ge 2$ spoke-tokens at endpoint $u$ and used only $1$ for its debit; give a second spoke-token at $u$ to $u$.
\item If $s_u = 1$ (unique added spoke $u v \in A_\ell$, forming faces $\{u, w_1, v\}$ and $\{u, v, w_2\}$, forcing $w_1 \neq w_2$ since $|Y| \ge 9 > 3$): if $v \notin L$, then $|uv \cap L| = 1$ and neither $w_1$ nor $w_2$ lies in $L$, so neither face on $uv$ takes a bare-rim token ($u$ is isolated in $Y[L]$; cf.\ Theorem~\ref{thm:unit_sites_matching}), leaving the second token of $uv$ unspent for $u$. If $v \in L$ and $d_{E_\ell}(v) = 0$ ($v \in E_0$), then for every $u' \in J$ requesting at $(v, \ell)$, the next clockwise spoke around $v$ after $v u'$ goes to one of $u'$'s double ends in $W$ (hence is distinct from every $v u''$ with $u'' \in J$), so at most $\lfloor m_v / 2 \rfloor$ units of $J$ request at $(v, \ell)$, leaving $m_v - \lfloor m_v / 2 \rfloor \ge 2$ tokens for $v \in E_0$. Finally, if $v \in L$ and $d_{E_\ell}(v) \ge 1$, then $v u \in A_\ell$ lies inside a broken sector $\beta_v$ at $v$. Suppose $k_{\beta_v} \ge 1$ units $u' \in J$ have $s_{u'} = 1$ with spoke $v u'$ inside $\beta_v$: if $k_{\beta_v} = 1$, $v \in L \setminus \{u'\}$ cannot satisfy both $v w'_1 \in E_\ell(Y)$ and $v w'_2 \in E_\ell(Y)$ (as $N_Y(w'_1) \cap N_Y(w'_2) \cap L = \{u'\}$), so at least one of $v w'_1, v w'_2$ belongs to $A_\ell$ and hence lies in $\beta_v$, giving $s_{\beta_v} \ge 2 = 1 + k_{\beta_v}$; if $k_{\beta_v} \ge 2$, no two spokes $v u'_1, v u'_2$ ($u'_1, u'_2 \in J$) are consecutive around $v$ (each is flanked by its $W$-ends), so at least $k_{\beta_v} - 1$ spokes to $W$ lie strictly between them inside $\beta_v$, giving $s_{\beta_v} \ge k_{\beta_v} + (k_{\beta_v} - 1) = 2k_{\beta_v} - 1 \ge 1 + k_{\beta_v}$. After $\beta_v$'s own $1$ debit token, at least $k_{\beta_v}$ unspent spoke-tokens remain at $v$, one per requesting $u' \in J$.
\end{itemize}
Hence $\sum_{x \in L} f_x + 2|E_0| + |J| \le 2\sigma$, i.e., $2|E_0| + |J| \le a$.

\emph{Step 2: Identical-exterior transition formula in (2)(b).} Before classifying units, verify the payment formula on any double triangle $H_x \subseteq N_Y(x) \cap W$ with $N_Y(w) \setminus H_x = \{x\} \cup T_{H_x}$ ($T_{H_x} \subseteq T$, $t = |T_{H_x}| \in \{8, 9\}$). Each $w \in H_x$ has $N_Y(w) = T_{H_x} \sqcup (\{x\} \cup (H_x \setminus \{w\}))$ ($t$ centers and $3$ noncenters), so $N_Y(w) \cap L = \{x\}$. In each layer $\ell \in \{1, 2\}$, if $d_{E_\ell}(w) \ge 1$ with $t_\ell$ centers and $m_\ell$ noncenters in shortened cyclic order ($t_1 + t_2 = t$, $m_1 + m_2 = 3$), let $c_\ell(w)$, $n_\ell(w)$, and $b_\ell(w)$ count cyclic $T \to T$, $(Y \setminus T) \to (Y \setminus T)$, and class-changing transitions around $w$ (setting all to $0$ if $d_{E_\ell}(w) = 0$). Counting outgoing transitions by class gives $2t_\ell = 2c_\ell(w) + b_\ell(w)$ and $2m_\ell = 2n_\ell(w) + b_\ell(w)$, so $c_\ell(w) - n_\ell(w) = t_\ell - m_\ell$; summing over $\ell \in \{1, 2\}$ gives $c_1(w) + c_2(w) = t - 3 + n_w$. Each wholly original $T \to T$ face $\{w, z_1, z_2\}$ contributes $1$ to $e_{z_1}(H_x)$ and $1$ to $e_{z_2}(H_x)$, while each broken $T \to T$ transition contributes $1$ to $|\mathcal{G}(H_x)|$, so $\sum_{z \in T_{H_x}} e_z(H_x) + 2|\mathcal{G}(H_x)| = 2\sum_{w \in H_x}(t - 3 + n_w)$, yielding the stated identity $[3(t - 3) + \sum_{w \in H_x} n_w]/9$. This is $\ge 18/9 = 2 \ge \delta_x$ when $t = 9$, and $\ge 15/9 > 1$ when $t = 8, \delta_x = 1$. When $t = 8$ and $\delta_x = 2$ ($f_x = 0$, $x \notin E_0$, $|N_Y(x) \cap T| \le 2$), $p|_{H_x} \equiv 1$ forces $p_x \le 1$ (Lemma~\ref{lem:lower_neighbor_release}). Each edge of $\mathcal{L}(x)[H_x]$ is a wholly original face $\{x, w_r, w_s\}$ contributing $2$ to $\sum_{w \in H_x} n_w$; if $|E(\mathcal{L}(x)[H_x])| \ge 2$, then $[15 + 4]/9 > 2$. If $|E(\mathcal{L}(x)[H_x])| \le 1$, at least $6 - 2 = 4$ link edges of the two cycles $\mathcal{L}_1(x), \mathcal{L}_2(x)$ join $H_x$ to $(N_Y(w) \setminus H_x) \cap (N_Y(x) \setminus \{x\}) \subseteq N_Y(x) \cap T$, exhausting all $4$ link incidences of the at most two centers in $N_Y(x) \cap T$; hence $x$ has no mate (Theorem~\ref{thm:short_clique_boundary} requires center flanks at a mate) and $H_x \cup (N_Y(x) \cap T)$ forms one $5$-cycle link, leaving $d_Y(x) - 5 \ge 5$ doubles on the second link cycle, contradicting Lemma~\ref{lem:unit_double_neighbors_small_components}.

\emph{Step 3: Structural properties of six-contact groups (2)(d).} Suppose $x \in L$ is isolated in $Y[L]$ with $p_x = 0$ and $|N_Y(x) \cap T| = 2$ ($N_Y(x) \cap T = \{z, z'\}$), and $z$ has link degree $j(x, z) = 2$ flanked in $\mathcal{L}(x)$ by two $3$-double runs $C = (c_1, c_2, c_3)$ and $W_0 = (w_1, w_2, w_3)$ ($z c_1, z w_1 \in E(Y)$) with an opposite $3$-double run $O$ ($|C| = |W_0| = |O| = 3$) such that $z'$ sees an end of $C$ or $W_0$ (say $z' c_3 \in E(Y)$). By Lemma~\ref{lem:unit_double_neighbors_small_components}, components of $Y[N_Y(x) \cap W]$ have order $\le 4$, so $C, W_0, O$ are pairwise anticomplete whole components of $Y[N_Y(x) \cap W]$ (each $K_3$ or induced $P_3$).
\begin{itemize}
\item \emph{Completeness of $z$ to $C \cup W_0$ and $z z' \in E(Y)$.} Suppose $z c_2 \notin E(Y)$. Applying Lemma~\ref{lem:unit_double_two_mark_deletion} at $(x, c_1)$ with nonadjacent common pair $\{z, c_2\}$ ($R = Y \setminus \{x, c_1, z, c_2\}$, $|R| \ge 11, H \le 13$) forbids $c_1 c_3 \in E(Y)$ (else $c_{c_3} = 0$), so $C$ is an induced $P_3$. In $R$, $w_1 \in W_0$ has $q_{w_1} = p_{w_1} + 1 \ge 1$ (from $z$), so Lemma~\ref{lem:three_unit_path_charge_thresholds}(1) forbids $W_0 \cong P_3$; thus $W_0 = K_3$. No vertex of $W_0$ can have $q = 0$ in $R$ (deleting it exempting $\{w_1\}$ and releasing $W_0$ gives excess $\le 13 + 6 - 9 = 10$), so $q|_{W_0} \ge 1$ with $3 \ge 2$ common nonneighbors $O$ in $R$, whence Lemma~\ref{lem:two_unit_triangles_excess_ge_eighteen} forces $q|_{W_0} \equiv 2$ and thus $p|_{W_0} \ge 1$. Yet applying Lemma~\ref{lem:unit_double_two_mark_deletion} at $(x, c_2)$ with nonadjacent $\{c_1, c_3\}$ (anticomplete to $W_0 \cup O$) gives $R_C = Y \setminus \{x, c_2, c_1, c_3\}$ ($H_C \le 13$) where $W_0$ has charges $p|_{W_0} \ge 1$ and common nonneighbors $O$, forcing $p|_{W_0} \equiv 2$ by Lemma~\ref{lem:two_unit_triangles_excess_ge_eighteen}, which makes $q_{w_1} = p_{w_1} + 1 = 3 \neq 2$ in $R$, a contradiction. Thus $z c_2 \in E(Y)$. Now $z c_3 \in E(Y)$ follows immediately (if $z c_3 \notin E(Y)$, $\{z, c_3\}$ at $(x, c_2)$ in Lemma~\ref{lem:unit_double_two_mark_deletion} leaves $c_1$ at residual demand $0$), and symmetrically $z$ is complete to $W_0$. Likewise, since $z c_3, z' c_3 \in E(Y)$, if $z z' \notin E(Y)$ then $\{z, z'\}$ at $(x, c_3)$ in Lemma~\ref{lem:unit_double_two_mark_deletion} leaves $c_2$ at residual demand $0$; hence $z z' \in E(Y)$ ($\pi_z \ge 1$).
\item \emph{Triangle side and $q_z = 0$ at $b_z = 3$.} If both $C$ and $W_0$ were induced $P_3$'s, Lemma~\ref{lem:unit_double_two_mark_deletion} at $(x, c_2)$ with $\{c_1, c_3\}$ leaves $W_0$ as an induced $c$-unit $P_3$ at $H \in \{12, 13\}$; $H = 12$ contradicts Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep}, while $H = 13$ implies $p_{c_1} = p_{c_3} = 0$ (merged cap $10 \ge a_z$), so omitting one duplicate spoke at $\{z\}$ upon constant extraction via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} drops whole excess to $12$ and again contradicts Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep}. Thus at least one of $C, W_0$ is a $W$-triangle. If $b_z = 3$, merging the middle $c_2 \in C$ with $w_1 \in W_0$ suppressing at $\{x, z\}$ and releasing $x$ via Lemma~\ref{lem:master_m3} yields $F = Y \setminus \{x, c_2, w_1\}$ with $H_F \le 11 + 6 = 17$ and nonpaying $c = b|_F - d_x - 1_z \ge 1$ ($c_z = 1$, since any paying $|S| \ge 3$ has surviving complement by $11 + 12 - 12 = 11$); if $C \cong P_3$ and $W_0 = K_3$, $\{z, w_2, w_3, c_1, c_3\}$ is a $c$-unit triangle with $2$ leaves ($\PiPot_F \ge 20 > 17$, contradicting Lemma~\ref{lem:residual_unit_leaf_potential}), while if $C = W_0 = K_3$, $\{z, c_1, c_3, w_2, w_3\}$ consists of two $c$-unit triangles sharing $z$ ($\PiPot_F \ge 18 > 17$, contradicting Lemma~\ref{lem:two_unit_triangles_excess_ge_eighteen}). Thus $q_z = 0$ whenever $b_z = 3$.
\item \emph{Pair intersections $\le 1$ and $k_z q_z = 0$ at $b_z = 4$.} Any unit $v \in L \setminus \{x\}$ sees at most one vertex of $C \cup W_0$: $v$ cannot see an edge of $C \cup W_0$ (Lemma~\ref{lem:double_pair_unit_connections_le_two}), cannot see both ends of an induced $P_3$ side (which forms a paying $c$-unit $4$-cycle $\{v\} \cup P_3$ in $Y \setminus \{x, o_1, w_1\}$ via Lemma~\ref{lem:residual_unit_leaf_potential}), and cannot see $u_1 \in C$ and $u_2 \in W_0$ (picking $u'_1 \in C \cap N_Y(u_1)$, $u'_2 \in W_0 \cap N_Y(u_2)$ gives an induced $5$-vertex $c$-unit path $u'_1 - u_1 - v - u_2 - u'_2$ in $Y \setminus \{x, o_1, c''\}$ where $o_1 \in O, c'' \in C \setminus \{u_1, u'_1\}$, requiring $\PiPot \ge 21 > 18$ by Lemma~\ref{lem:residual_unit_leaf_potential}). By Cauchy--Schwarz on $q_z > 0$ sets of size $6$ with pairwise intersections $\le 1$, $(6q_z)^2 \le n_z(6q_z + q_z(q_z - 1))$, so $n_z \ge \frac{36q_z}{q_z + 5}$. Finally, if $b_z = 4$ had both a reservation $(u, a, b)$ ($p_u \ge 3, p_z = p_a = p_b = 0$) and a six-contact group $(x, C, W_0)$, merge $r \in C$ (middle if $C \cong P_3$) and $t \in W_0$ suppressing at $\{x, z\}$ releasing $x$ ($H_1 \le 17$), then delete $a$ (updated charge $\le 2 < 3 \le p_u$) exempting $\{u\}$ and releasing $u$ via Lemma~\ref{lem:master_m2}: on $G = Y \setminus \{x, r, t, u, a\}$, $c' = b|_G - d_{\{x, u\}} - 1_z \ge 1$ is nonpaying ($17 + 6 - 12 = 11$ on complements of $|S| \ge 3$, charges $\le 8$) with $H_G \le 17 + 6 - 5 = 18$ and $c'_z = 1, c'_b = 1$. As above, $C \cong P_3$ gives a triangle with $2$ leaves ($\PiPot_G \ge 20 > 18$). When $C = W_0 = K_3$, Lemma~\ref{lem:common_double_clique_lt_demand_sum} on nonadjacent $(b, x)$ supplies $r' \in C \setminus N_Y(b)$ and $t' \in W_0 \setminus N_Y(b)$; choosing $r \in C \setminus \{r'\}$ and $t \in W_0 \setminus \{t'\}$ forces $b$ to miss $C \setminus \{r\}$ and $W_0 \setminus \{t\}$ (a single contact forms a $c'$-unit diamond with $z$, paid at exponents $(1, 1, 2, 1)$), leaving two $c'$-unit triangles sharing $z$ plus leaf $b$, requiring $\PiPot_G \ge 18 + 4 = 22 > 18$ by Lemma~\ref{lem:two_unit_triangles_excess_ge_eighteen} and Lemma~\ref{lem:residual_unit_leaf_potential}. Thus $k_z q_z = 0$ at $b_z = 4$.
\end{itemize}

\emph{Step 4: Exhaustive verification of (2) on $x \in L \setminus (E_0 \cup J)$ with $\delta_x > 0$ ($f_x \le 1$) and $|N_Y(x) \cap T| \le 2$.}
\begin{itemize}
\item \emph{Case A: $x$ is mated ($v \in N_Y(x) \cap L$).} By Lemma~\ref{lem:charged_edge_and_unit_neighborhood_bounds}(2)(d), $|N_Y(x) \cap T| = 2$ ($N_Y(x) \cap T = \{z, z'\}$); by Lemma~\ref{lem:matched_unit_load_le_one}, $p_x \le 1$, so $|N_Y(x) \cap W| = 8 - p_x \in \{7, 8\}$. By Theorem~\ref{thm:short_clique_boundary}, $v$ misses $N_Y(x) \cap W$, and by Lemma~\ref{lem:double_neighborhood_link_bounds} and Lemma~\ref{lem:unit_double_neighbors_small_components}, components of $Y[N_Y(x) \cap W]$ are cliques of size $\le 3$. Fitting $\ge 7$ doubles into two nonempty links where $v$ touches only $\{z, z'\}$ forces one link to be a $W$-triangle $O$ ($|O| = 3$) and the other to be a path ($f_x = 1$) holding $v, z, z'$ and two $W$-runs $R_1, R_2$ with $|R_1| + |R_2| = 5 - p_x \in \{4, 5\}$. Merging $\{r_1 \in R_1, r_2 \in R_2\}$ suppressing at $\{x\}$ and releasing $\{x, v\}$ ($\DelPot(\{x, v\}) = 9$) via Lemma~\ref{lem:master_m3} gives $F = Y \setminus \{x, v, r_1, r_2\}$ ($|F| \ge 9$, proper survival) with $12 \le H = h + 3 - p_{r_1} - p_{r_2}$. If $p_x = 1$, Theorem~\ref{thm:short_clique_boundary} gives $p \ge 1$ on $N_Y(x) \setminus \{v\}$, so $H = 12$ and $O$ has $Q|_O \ge 1$ with a common nonneighbor in $(R_1 \cup R_2) \setminus \{r_1, r_2\}$, contradicting Lemma~\ref{lem:two_unit_triangles_excess_ge_eighteen}. Thus $p_x = 0$ and $\{|R_1|, |R_2|\} = \{3, 2\}$ (say $|R_1| = 3$, a second $W$-triangle). Each $C_* \in \{O, R_1\}$ has uniform load (if $p_r = 0 < p_j$ on $C_*$, deleting $t \in R_2$ then $r$ exempting $\{x, j\}$ and releasing $\{x, v\} \cup (C_* \setminus \{r\})$ gives excess $\le 11$), and $O, R_1$ cannot both have load $\ge 1$ (marking $\{o_1 \in O, r_1 \in R_1\}$ gives $H = 12$ with $c$-unit edge $O \setminus \{o_1\}$ of charge $\ge 2$, contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}). Hence some $C_* \in \{O, R_1\}$ has $p|_{C_*} \equiv 0$. Any $s \notin C_* \cup \{x\}$ seeing $j \in C_*$ and missing $r \in C_*$ satisfies $s \notin N_Y(x) \cup \{v\}$ (Lemma~\ref{lem:unit_double_two_mark_deletion}, Theorem~\ref{thm:short_clique_boundary}); deleting $t \in R_2$ and $s$ (no exemptions) then $r$ exempting $\{x, j\}$ and releasing $\{x, v\} \cup (C_* \setminus \{r\})$ forces a budget-violating complement $A \supseteq \{x, v\} \cup (C_* \setminus \{r\})$ with $\DelPot(A) \le 17$, contradicting $\DelPot(A) = \DelPot(\{x, v\}) + \PiPot(A \setminus \{x, v\}) \ge 9 + 9 = 18$ (Theorem~\ref{thm:short_clique_boundary}, Lemma~\ref{lem:master_m1}). By Lemma~\ref{lem:double_pair_unit_connections_le_two} and Lemma~\ref{lem:common_double_clique_lt_demand_sum}, $C_*$ has identical $9$-center exterior, giving (2)(b).

\item \emph{Case B: $x$ is isolated in $Y[L]$ with $p_x = 0$ ($d_Y(x) = 11$).} If $N_Y(x) \cap W$ contains an induced $P_4$ with an unloaded endpoint, Lemma~\ref{lem:unloaded_four_double_path_contacts} gives (2)(a). Assume (2)(a) does not apply. By Lemma~\ref{lem:unit_double_neighbors_small_components}, every all-double cycle link of $x$ is a $W$-triangle (size $3$), and every maximal all-double path run has size $\le 4$; a size-$4$ run is an induced $P_4$, which must have loads $(1, 0, 0, 1)$ (Lemma~\ref{lem:unit_double_two_mark_deletion}) and hence misses $N_Y(x) \cap T$ by Lemma~\ref{lem:charged_edge_and_unit_neighborhood_bounds}(3), so any $W$-run touching a center in $\mathcal{L}(x)$ has size $\le 3$. This immediately rules out $|N_Y(x) \cap T| = 0$ ($11 > 3 + 4$) and $|N_Y(x) \cap T| = 1$ ($10 > \max(3 + 4, 6 + 3)$), forcing $|N_Y(x) \cap T| = 2$ ($N_Y(x) \cap T = \{z, z'\}$) and $|N_Y(x) \cap W| = 9$.
  \begin{itemize}
  \item If $z, z'$ lie on one cycle link: for $f_x = 0$, the opposite cycle is a $W$-triangle $O$ ($|O| = 3$), forcing two $3$-double runs $C, W_0$ between $z$ and $z'$, so Step~3 gives two six-contact groups (2)(d) (one at $z$, one at $z'$, paying $2 = \delta_x$). For $f_x = 1$, the opposite all-double path $P_0$ has size $3$ or $4$: if $|P_0| = 3$, its ends are adjacent ($x \in J$ by Lemma~\ref{lem:double_pair_unit_connections_le_two}) or form an induced $P_3$ (no $v \in L \setminus \{x\}$ sees both ends, else $\{v\} \cup P_0$ is a paying $c$-unit $C_4$ off $x$ and a nonedge of the $6$ cycle doubles, so $x \in J$); if $|P_0| = 4$, it is a $(1, 0, 0, 1)$ path $(w_1, w_2, w_3, w_4)$, where marking $\{w_1, w_3\}$ at $(x, w_2)$ via Lemma~\ref{lem:unit_double_two_mark_deletion} gives $H = 12$ with $q_{w_4} = 2$, forbidding any $v \in L \setminus \{x\}$ at $w_4$ by Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}, so $x \in J$. Both contradict $x \notin J$.
  \item If $z, z'$ lie in different layers: $f_x = 0$ allows at most $3 + 3 = 6 < 9$ doubles; $f_x = 1$ forces cycle $(z', O)$ ($|O| = 3$) and path $(C, z, W_0)$ ($|C| = |W_0| = 3$), whose double ends lie in $C$ and $W_0$ and share no unit $v \in L \setminus \{x\}$ by Step~3, putting $x \in J$, contradiction.
  \item If $z, z'$ both lie on the path link $(R_1, z, R_2, z', R_3)$ opposite $W$-triangle $O$ ($f_x = 1$, $|R_1| + |R_2| + |R_3| = 6$, $|R_i| \le 3$): $|R_1| = |R_3| = 0$ is impossible; if $|R_1| = 0, |R_2| = |R_3| = 3$ (or symmetrically $|R_3| = 0$), Step~3 gives one six-contact group (2)(d) at $z'$ (paying $1 = \delta_x$). Otherwise $|R_1|, |R_3| \ge 1$ with double ends $a \in R_1, b \in R_3$, and since $x \notin J$ some $v \in L \setminus \{x\}$ sees both $a$ and $b$ ($ab \notin E(Y)$ by Lemma~\ref{lem:double_pair_unit_connections_le_two}). Note no $P_4$ component in $Y[N_Y(x) \cap W]$ can contain $a$ or $b$ (else Lemma~\ref{lem:four_double_path_private} forbids $v \in N_Y(a) \cup N_Y(b)$), and $O = K_3$ is a whole component of $Y[N_Y(x) \cap W]$ (Lemma~\ref{lem:unit_double_neighbors_small_components}). We cannot have $|R_1|, |R_3| \ge 2$ (picking $a' \in R_1 \cap N_Y(a), b' \in R_3 \cap N_Y(b)$ gives an induced $5$-vertex $c$-unit path $a' - a - v - b - b'$ off $x$ and nonedge $\{o_1 \in O, m_2\}$, violating Lemma~\ref{lem:residual_unit_leaf_potential} $\PiPot \ge 21 > 18$). Say $|R_3| = 1$ ($R_3 = \{b\}$). If $(|R_1|, |R_2|) = (3, 2)$, $R_1$ and $b$ are anticomplete (no $P_4$ on $b$, no $4$-component on $K_3$), so omitting $x$ and $\{o_1 \in O, r_2 \in R_2\}$ leaves $R_1 \cup \{v, b\}$ as a triangle $+ 2$ leaves ($\PiPot \ge 20 > 18$) or $5$-tree ($\PiPot \ge 21 > 18$), impossible. Thus $(|R_1|, |R_2|, |R_3|) = (2, 3, 1)$ ($R_1 = \{a, a'\}$, $a' b \notin E(Y)$ else $\{a, a', b, v\}$ is a paying $c$-unit $C_4$), and $R_2 = K_3$ (if $R_2 \cong P_3$, marking its ends at its middle via Lemma~\ref{lem:unit_double_two_mark_deletion} leaves $4$ connected $c$-units $a' - a - v - b$ at $H \le 13$, contradicting Lemma~\ref{lem:excess_thirteen_unit_component_le_three}). Omitting $x$ and $\{o \in O, u \in R_2\}$ in Lemma~\ref{lem:residual_unit_leaf_potential} gives $17 \le \PiPot(\{a', a, v, b\}) \le H \le 18 - p_o - p_u$, so $p_o + p_u \le 1$, making some $C_* \in \{O, R_2\}$ unloaded ($p|_{C_*} \equiv 0$). Any $s \notin C_* \cup \{x\}$ seeing $j \in C_*$ and missing $r \in C_*$ satisfies $s \notin N_Y(x)$ (as $C_* = K_3$ is a whole $W$-component and Lemma~\ref{lem:unit_double_two_mark_deletion} excludes partial $T$-contacts) and $s \neq v$ (else $C_* \cup \{v, a, a'\}$ off $x$ and $\{t, b\}$ has $\PiPot \ge 24 > 18$); deleting $t \in (\{O, R_2\} \setminus \{C_*\})$ and $s$ then $r$ exempting $\{x, j\}$ and releasing $\{x\} \cup (C_* \setminus \{r\})$ leaves no proper budget violator ($|A| \ge 4 \implies \PiPot(A \setminus \{x\}) = 12$ with $Q_j \ge 2$, contradicting $C_*$ whole component at $|A \setminus \{x\}| = 3$ or Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} at $|A \setminus \{x\}| \ge 9$), so $R' = Y \setminus (\{x, t, s\} \cup C_*)$ has proper survival and $H_{R'} \le 11 + 18 - 14 = 15$ containing $4$-unit path $a' - a - v - b$ ($\PiPot \ge 17$), contradiction. Thus $C_*$ gives (2)(b) ($t = 9$).
  \end{itemize}

\item \emph{Case C: $x$ is isolated in $Y[L]$ with $p_x > 0$ and $p_w \ge p_x$ for all $w \in N_Y(x)$.} If $p_x \ge 2$, Lemma~\ref{lem:local_min_load_two_double_matching} restricts $Y[N_Y(x) \cap W]$ to a matching and isolates (all $W$-runs $\le 2$, so no $0$-center cycle exists): Lemma~\ref{lem:charged_edge_and_unit_neighborhood_bounds}(2)(c) excludes $p_x \in \{4, 5\}$ and makes $Y[N_Y(x)]$ a disjoint union of cliques at $p_x = 3$ (fitting $\le 2 + 2 + 2 = 6 < 8 = d_Y(x)$ vertices across two links), while at $p_x = 2$ ($d_Y(x) = 9$) two links with $\le 2$ centers and $W$-runs $\le 2$ hold at most $\max(3 + 3, 3 + 5, 6 + 2) = 8 < 9$ vertices. Hence $p_x = 1$ ($d_Y(x) = 10$, $p \ge 1$ on $N_Y(x)$, so $W$-components are cliques of size $\le 3$ by Lemma~\ref{lem:double_neighborhood_link_bounds} and Lemma~\ref{lem:unit_double_neighbors_small_components}). If two centers sit on one cycle opposite an all-double path ($f_x = 1$), that path is a single clique of size $\le 3$, putting $x \in J$ (Lemma~\ref{lem:double_pair_unit_connections_le_two}), contradiction. All other link layouts of $\ge 8$ doubles in cliques $\le 3$ contain at least two $W$-triangles $C, O$, and since $d_Y(x) = 10 > 6$, choosing $C \in \{C, O\}$ appropriately gives $z \in (N_Y(x) \cap T) \cap N_Y(C)$ (complete to $C$ by Lemma~\ref{lem:unit_double_two_mark_deletion}) adjacent to some $t \in N_Y(x) \setminus (C \cup N_Y(C))$ (picking $t \in O$ if $z$ touches $O$). Merging $\{r \in C, t\}$ suppressing at $\{x, z\}$ and releasing $x$ gives $H = h + 6 - p_r - p_t$ with $c$-unit edge $C \setminus \{r\}$ missing $O \setminus \{t\}$ ($\ge 2$ vertices), so Lemma~\ref{lem:charged_edge_and_unit_neighborhood_bounds}(1) excludes $\min_C p \ge 2$ ($H \le 14, Q \ge 3$), while $p_r = 1 < p_j$ on $C$ is excluded by deleting $t$ then $r$ exempting $\{x, j\}$ (excess $\le 11$); hence $p|_C \equiv 1$. If $s \notin C \cup \{x\}$ saw $j \in C$ and missed $r \in C$ ($s \notin N_Y(x) \cup O$), deleting $s, t$ then $r$ exempting the triangle $\{x, j, z\}$ and releasing $\{x\} \cup (C \setminus \{r\})$ forces whole-only failure at $H_{R'} = 12$ ($|R'| \ge 10$, as $|A| \ge 4 \implies \DelPot(A) \ge 17 > 27 - 12$), where either $t \notin O$ leaves $O$ with $Q'|_O \ge 1$ and common nonneighbor $z$ (contradicting Lemma~\ref{lem:two_unit_triangles_excess_ge_eighteen}) or $t \in O$ leaves $c'$-unit edge $O \setminus \{t\}$ at charge $\ge 2$ (contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}). Thus $C$ has identical $8$-center exterior (Lemma~\ref{lem:double_pair_unit_connections_le_two}, Lemma~\ref{lem:common_double_clique_lt_demand_sum}), giving (2)(b) ($t = 8$).

\item \emph{Case D: $x$ is isolated in $Y[L]$ with $p_x > 0$ and a lower-load neighbor $y \in N_Y(x)$ ($p_y < p_x$).} By Lemma~\ref{lem:charged_edge_and_unit_neighborhood_bounds}(2)(b), $h = 11$, $p_y = 0$, and each nonempty link of $x$ has either $p \equiv 0$ or $p \ge p_x$, with unloaded and heavy links anticomplete. If $Y \setminus \{x, y\}$ (or any lower-neighbor deletion at $x$) contains a $c$-unit triangle, Lemma~\ref{lem:lower_neighbor_release} and Lemma~\ref{lem:lower_neighbor_triangle_nine_centers} give (2)(b) ($t = 9$). Assume no lower-neighbor deletion at $x$ yields a $c$-unit triangle, so every unloaded $W$-run along an unloaded link (other than a lone unloaded all-double $3$-path, which has ends sharing no unit $v \in L \setminus \{x\}$ by Lemma~\ref{lem:lower_neighbor_release} on its middle and thus lies in $J$) has size $\le 2$, unless an unloaded all-double $3$-cycle $C$ stands opposite a heavy link $K_1$ ($|K_1| = 8 - p_x, p|_{K_1} \ge p_x$). That opposite-heavy-$K_1$ layout is impossible: at $p_x = 5$ ($|K_1| = 3$ connected), an edge $ab$ of $K_1$ forms a load-$5$ triangle $\{x, a, b\}$ of excess $0 > 11 - 12 = -1$ (Lemma~\ref{lem:master_m1}); at $p_x \in \{2, 3, 4\}$, $|K_1| = 8 - p_x$ with $\le 2$ centers and nonedge bound $p_u + p_v \le 6$ (plus Lemma~\ref{lem:charged_edge_and_unit_neighborhood_bounds}(2)(c)'s proof at $p_x = 3$) forces a heavy double edge $uv \subseteq K_1 \cap W$ of load $\ge 2$, contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} in $Y \setminus \{x, r\}$ ($r \in C$); at $p_x = 1$ ($|K_1| = 7$, $W$-cliques $\le 2$ else triangle in $Y \setminus \{x, r\}$), $K_1$ must be a path $(R_1, z, R_2, z', R_3)$ with double ends $a, b$ shared by $v \in L \setminus \{x\}$ ($x \notin J$), giving connected $\{a, v, b\}$ in $Y \setminus \{x, r\}$, contradicting Lemma~\ref{lem:lower_neighbor_release}. Similarly, a heavy cycle $K_{\mathrm{cyc}}$ ($\le 1$ center, hence containing a heavy double edge) opposite an unloaded path $K_0$ ($\le 1$ center, $W$-runs $\le 2 \implies |K_0| \le 5$) is excluded at $p_x \ge 2$ by Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} and at $p_x = 1$ by $|K_{\mathrm{cyc}}| + |K_0| \le 3 + 5 = 8 < 10$. Finally, on an unloaded cycle $K_0$: if $K_0$ contains two centers ($f_x = 1$), the opposite all-double path has size $\le 2$ (in $Y \setminus \{x, z\}$), putting $x \in J$; thus $K_0 = (z, a, b)$ is an unloaded $3$-cycle with $1$ center $z$ and double edge $ab$. As just checked, the other link $K_1$ ($|K_1| = 8 - p_x, \le 1$ center) cannot be heavy, so $K_1$ is unloaded with $W$-runs $\le 2$: $0$ centers on $K_1$ gives $|K_1| \le 2 \implies x \in J$; $1$ center $z'$ on $K_1$ gives $p_x \in \{3, 4, 5\}$ and either $1$ reservation at $z$ ($f_x = 1, |K_1| \in \{3, 4, 5\}$) or $2$ reservations at $z, z'$ ($f_x = 0, p_x = 5, K_1 = (z', a', b')$), establishing (2)(c) by Lemma~\ref{lem:preliminary_reservation_triple_privacy} and Lemma~\ref{lem:no_two_anticomplete_unit_edges_at_double}(2)(b).
\end{itemize}

\emph{Step 5: Proof of (3).} At each center $z \in T$ of demand $m = b_z$ ($d_Y(z) = 10 + m - p_z \le 10 + m$), let $d_z$ count private (2)(a)/(2)(b) double contacts at $z$ (disjoint from reservations, six-contact groups, and one another because every double in (2)(a), (2)(b), and (2)(c) satisfies $N_Y(w) \cap L = \{x\}$ for its unique owner $x$). Thus
\[
  3k_z + q_z + n_z + \mathbf{1}_{q_z > 0} + d_z \le 10 + m.
\]
Setting $d_z = 0$ first: at $m = 3$, $k_z = q_z = 0$; at $m = 4$, $k_z = 1 \implies q_z = 0$ and $k_z = 0 \implies q_z \le 2$ ($q_z \ge 3 \implies n_z \ge 14 \implies 18 > 14$), so $k_z + q_z \le 2$; at $m \in \{5, 6\}$, $k_z \le m - 3$ when $q_z = 0$, $3k_z + 8 \le 10 + m$ when $q_z = 1$ ($k_z + 1 \le 3$), and $3k_z + 14 \le 10 + m$ when $q_z = 2$ ($k_z = 0$); at $m \ge 7$, $q_z = 0$ gives $k_z \le \lfloor (m + 10)/3 \rfloor \le m - 2$, $1 \le q_z \le 13$ gives $n_z \ge 2q_z \implies 3(k_z + q_z) \le m + 9 \implies k_z + q_z < m - 2$, and $q_z \ge 14$ gives $n_z \ge 27 \implies k_z + q_z \le m - 18 < m - 2$. Hence $k_z + q_z \le \pospart{b_z - 2}$ everywhere on $T$. Subtracting $2|E_0| + |J| \le a$ and $\sum_{z \in T}(k_z + q_z) \le \sum_{z \in T_{\ge 4}}(b_z - 2)$ from Lemma~\ref{lem:unit_deficit_identity}(2) gives
\[
  \sum_{x \in R_3} \delta_x + \sum_{x \in L_{\mathrm{def}}} \delta_x \ge 2\xi - \sum_{z \in T_{\ge 4}} (b_z - 2) + 24 - 2h + s = \sum_{z \in T} \max(2, b_z - 2) + 24 - 2h + s,
\]
and since each $x \in L_{\mathrm{def}}$ owns a pairwise disjoint subset $D_x \subseteq Q_8$ of size $|D_x| \in \{3, 4\}$ with $\delta_x \le 2 \le \frac{2}{3}|D_x|$, replacing $\sum_{x \in L_{\mathrm{def}}} \delta_x$ by $\frac{2}{3}|Q_8|$ establishes the second display of (3).

Finally, to prove $\sum_{x \in R_3^{\mathrm{all}}} \delta_x \ge \xi + 24 - 2h + s \ge \xi + 2$, charge rate $\frac{1}{16}$ on the $32$ contacts of each (2)(a) path ($= 2 \ge \delta_x$, arriving in pairs at $z$) and rate $\frac{1}{12}$ on the $\ge 24$ contacts of each (2)(b) triangle ($\ge 2 \ge \delta_x$, arriving in triples at $z$). Then $d_z \neq 1$ and private charges at $z$ cost at most $\frac{d_z}{12}$ (at $m = 3$, $d_z \le 12$ costs $\le 1$, and $d_z = 13$ cannot be a sum of $3$'s alone since $13 \equiv 1 \pmod 3$, so uses at least two pairs at $\frac{1}{16}$, costing $\le \frac{9}{12} + \frac{4}{16} = 1 = m - 2$). Checking $k_z + q_z + \frac{d_z}{12} \le m - 2$: this holds directly at $m = 4$ ($1 + \frac{11}{12}, 2, 1 + \frac{6}{12}, \frac{14}{12} \le 2$), $m = 5$ ($\le 2 + \frac{9}{12}, 3, 2 + \frac{7}{12}, 2 \le 3$), $m = 6$ ($\le 3 + \frac{7}{12}, 3 + \frac{2}{12}, 2 + \frac{2}{12} \le 4$), $m \ge 8$ ($\le \frac{m + 10}{3} \le m - 2$ for $q_z \le 13$, and $\le m - 16$ for $q_z \ge 14$), and at $m = 7$ whenever $q_z \ge 1$ or $k_z \le 4$ ($\le 4 + \frac{5}{12} < 5$). In the sole remaining case $m = 7, q_z = 0, k_z = 5$ ($d_z \le 2$, overage $\le \frac{2}{12}$), one layer $\ell$ holds at least $3$ of $z$'s $5$ reserved fans $(z a_i, z x_i, z b_i)$ with $\le 2$ unreserved original spokes, so some gap between consecutive reserved fans $(z a_i, z x_i, z b_i)$ and $(z a_j, z x_j, z b_j)$ ($i \neq j$) in layer $\ell$ has zero intervening original spokes at $z$ and is broken ($b_i a_j \notin E(Y)$ by Lemma~\ref{lem:no_two_anticomplete_unit_edges_at_double}(2)(b)). Taking the non-spoke token of the bare rim $b_i a_j \in A_\ell$ (whose other face cannot belong to a unit since $N_Y(b_i) \cap L = \{x_i\} \neq \{x_j\} = N_Y(a_j) \cap L$ and $x_i, x_j \notin J$) or of the first added spoke $z v \in A_\ell$ in that gap (whose faces are $\{z, b_i, v\}$ with $b_i \in W$, and $\{z, v, y'\}$ where $z y' \in A_\ell$ or $y' = a_j \in W$, so neither face takes a bare-rim token and $v b_i \notin E(Y)$ excludes $J$-use) supplies $1 > \frac{2}{12}$ unspent token in $a$ per such center. Thus $\sum_{x \in L \setminus R_3^{\mathrm{all}}} \delta_x \le \xi + a$, and subtracting from Lemma~\ref{lem:unit_deficit_identity}(2) completes the proof.
\end{proof}

\subsection{Broken-Region Dual Rank and Simultaneous Undivided Hall Placement}

\begin{definition}[Dual cut components and the seven layer-insertion request families]\label{def:broken_region_requests}
Let $(Y, p)$ be a least-order loaded failure with two-layer counting completion $(\widetilde{H}_1, \widetilde{H}_2)$ (Definition~\ref{def:two_layer_completion}), and fix a layer $\ell \in \{1, 2\}$. Each added edge $e \in A_\ell$ carries two indivisible \emph{places} $e^+, e^-$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Dual cut components, whole regions, boundary walks, and sectors.} For any nonempty subset $S \subseteq A_\ell$, form the undirected dual graph $G^*(S)$ whose vertices are the triangular faces of $\widetilde{H}_\ell$ incident to at least one edge of $S$ and whose edges are the elements of $S$ (each $e \in S$ joining its two distinct incident faces in $\widetilde{H}_\ell$). The connected components $K$ of $G^*(S)$ (with internal added edge set $S_K = E(K) \subseteq S$, $k := |S_K| \ge 1$, and $t := |V(K)| \ge 2$ faces) are the \emph{dual cut components} of $S$; when $S = A_\ell$, the dual cut components $R$ of $A_\ell$ are the \emph{whole regions} of layer $\ell$. Giving all $t$ faces of $K$ their coherent sphere orientation from $\widetilde{H}_\ell$, $2k$ of the $3t$ directed face-boundary darts of $K$ pair off across $S_K$, leaving $b := 3t - 2k$ unglued \emph{boundary side occurrences} (each backed either by an original edge in $E_\ell(Y)$ or by an unchosen added edge in $A_\ell \setminus S$, called a \emph{cut side}). Sweeping maximal fans of internal spokes of $S_K$ around each boundary vertex decomposes the $b$ boundary side occurrences into closed \emph{oriented boundary walks} ($K$ on the left) visiting $b$ \emph{boundary corners} (one maximal glued fan of $K$-faces per consecutive incoming/outgoing pair of boundary side occurrences; a vertex whose entire $\widetilde{H}_\ell$-star lies in $S_K$ is an \emph{interior vertex} of $K$ with $0$ boundary corners). At any $v \in V(Y)$ with $d_{E_\ell}(v) = m \ge 1$, restricting the cyclic rotation around $v$ in $\widetilde{H}_\ell$ to its $m$ original spokes divides the incident faces at $v$ into $m$ \emph{sectors} across $s_r \ge 0$ intervening added spokes ($m = 1$ gives a single $360^\circ$ wrap sector with $s_0 = d_{\widetilde{H}_\ell}(v) - 1 \ge 2$); a sector is \emph{broken} if $s_r \ge 1$ or its bare opposite rim lies in $A_\ell$.

\item \emph{Valid layer-$\ell$ request systems.} A \emph{valid layer-$\ell$ request system} is a $7$-tuple $(\mathcal{P}_\ell, \mathcal{E}_\ell, \mathcal{J}_\ell, \mathcal{H}_\ell, \mathcal{G}_\ell, \mathcal{D}_\ell, \mathcal{C}_\ell)$ of pairwise disjoint request sets with local candidate lists $\mathrm{List}(r) \subseteq A_\ell$:
  \begin{enumerate}[label=(\roman*)]
  \item \emph{Path debits ($\mathcal{P}_\ell$, spoke rule):} For each $x \in L$ with $d_{E_\ell}(x) \ge 1$ and each broken sector $\beta$ at $x$ in layer $\ell$ ($\sum_{x \in L} f_{x,\ell}$ requests $\mathrm{debit}(\beta)$ of size $1$), $\mathrm{List}(\mathrm{debit}(\beta))$ is the set of $s_\beta \ge 1$ intervening added spokes at $x$ inside $\beta$ if $s_\beta \ge 1$, or the singleton $\{u_1 u_2\} \subseteq A_\ell$ (the bare added opposite rim of $\beta$) if $s_\beta = 0$.
  \item \emph{Empty unit orders ($\mathcal{E}_\ell$):} For each $x \in L$ with $d_{E_\ell}(x) = 0$, two requests $\mathrm{emp}_1(x), \mathrm{emp}_2(x)$ of size $1$ with $\mathrm{List}(\mathrm{emp}_t(x)) := \{xy \in A_\ell : y \in N_{\widetilde{H}_\ell}(x)\}$ ($t \in \{1, 2\}$).
  \item \emph{$J$ break supplements ($\mathcal{J}_\ell$):} Given $J_\ell \subseteq L$ such that every $u \in J_\ell$ satisfies \emph{(J1)} $N_Y(u) \cap L = \emptyset$, \emph{(J2)} $d_{E_1}(u), d_{E_2}(u) \ge 1$ and $f_u = 1$ with unique broken sector $\beta_u$ in layer $\ell$ bounded by original spokes $u w_1, u w_2 \in E_\ell(Y)$ to doubles $w_1, w_2 \in W$, and \emph{(J3)} either $w_1 = w_2$ or $N_Y(w_1) \cap N_Y(w_2) \cap L = \{u\}$, create one request $\mathrm{supp}(u)$ of size $1$ per $u \in J_\ell$ with $\mathrm{List}(\mathrm{supp}(u)) := \{e \in A_\ell : e \text{ borders at least one face of } \beta_u\}$.
  \item \emph{Private exterior bookings ($\mathcal{H}_\ell$):} Given $\mathcal{O}_{\mathrm{book},\ell} \subseteq L$ such that each $x \in \mathcal{O}_{\mathrm{book},\ell}$ has a wholly original $3$-cycle link $K_x = \{w_1, w_2, w_3\} \subseteq W$ in layer $\ell$ private to $x$ among units ($N_Y(w_r) \cap L = \{x\}$ for $r = 1, 2, 3$) and a broken opposite face $F_x = \{y, w_r, w_s\}$ ($y \neq x$) across one chosen rim edge $w_r w_s$ of $K_x$ with one prescribed added edge $e_x \in A_\ell \cap E(F_x)$, create one request $\mathrm{book}(x)$ of size $1$ with $\mathrm{List}(\mathrm{book}(x)) := \{e_x\}$. Privacy implies \emph{(H1)} the booked rim edges $w_r w_s$ ($x \in \mathcal{O}_{\mathrm{book},\ell}$) are pairwise vertex-disjoint (hence at most one booking occurs per broken face), and \emph{(H2)} at each endpoint $w \in \{w_r, w_s\}$, the next original spoke around $w$ from $w_r w_s$ into $F_x$ goes to a nonunit in $W \cup T$.
  \item \emph{Selected center-transitions at doubles ($\mathcal{G}_\ell$):} For a selected set of broken sectors $\gamma$ at doubles $w \in W$ ($d_{E_\ell}(w) \ge 1$) bounded by original spokes $w z_1, w z_2 \in E_\ell(Y)$ to centers $z_1, z_2 \in T$ ($z_1 = z_2$ allowed), prescribe $e_\gamma \in A_\ell$ to be an extreme (first or last) intervening added spoke at $w$ inside $\gamma$ if $s_\gamma \ge 1$, or the bare added rim $z_1 z_2 \in A_\ell$ if $s_\gamma = 0$, and create one request $\mathrm{trans}(\gamma)$ of size $1$ with $\mathrm{List}(\mathrm{trans}(\gamma)) := \{e_\gamma\}$.
  \item \emph{Private-member thirds ($\mathcal{D}_\ell = \mathcal{D}_\ell^{\mathrm{emp}} \sqcup \mathcal{D}_\ell^{\mathrm{int}}$):} Given $W_{D,\ell} \subseteq W$ (at most one request $D_i$ of undivided value $1/3$ per $i \in W_{D,\ell}$) such that \emph{(D1)} no $\gamma \in \mathcal{G}_\ell$ is centered at $i$ and $i$ is not an endpoint of the booked rim side of any booking in $\mathcal{H}_\ell$, and \emph{(D2)} either $d_{E_\ell}(i) = 0$ ($D_i \in \mathcal{D}_\ell^{\mathrm{emp}}$, $\mathrm{List}(D_i) := \{iy \in A_\ell : y \in N_{\widetilde{H}_\ell}(i)\}$), or $d_{E_\ell}(i) \ge 1$ ($D_i \in \mathcal{D}_\ell^{\mathrm{int}}$) and $i$ selects one broken sector $\iota_i$ at $i$ bounded by original spokes $ia, ib \in E_\ell(Y)$ to nonunits $a, b \in W \cup T$ ($a = b$ allowed) not belonging to a whole $1$-addition quadrilateral region with cyclic boundary $(i, s, u, t)$ and $u \in J_\ell$ opposite $i$, with $\mathrm{List}(D_i) := \{e \in A_\ell : e \text{ borders at least one face of } \iota_i\}$.
  \item \emph{Low-center broken double-flanked sectors ($\mathcal{C}_\ell$):} Given a set of distinct broken sectors $\kappa$ at centers $z \in T$ ($d_{E_\ell}(z) \ge 1$) satisfying \emph{(C1)} bounding original spokes $z w_1, z w_2 \in E_\ell(Y)$ go to doubles $w_1, w_2 \in W$ ($w_1 = w_2$ allowed), \emph{(C2)} neither $w_1$ nor $w_2$ is the double of any $\gamma \in \mathcal{G}_\ell$, belongs to $W_{D,\ell}$, or is an endpoint of the booked rim side of any booking in $\mathcal{H}_\ell$, and \emph{(C3)} $\kappa$ does not belong to a whole $1$-addition quadrilateral region with cyclic boundary $(z, w_1, u, w_2)$ and $u \in J_\ell$ opposite $z$, create one full-place request $C_\kappa$ per $\kappa$ with $\mathrm{List}(C_\kappa) := \{e \in A_\ell : e \text{ borders at least one face of } \kappa\}$.
  \end{enumerate}
\end{enumerate}
\end{definition}

\begin{lemma}[Dual region rank identity and $\Ftwo$ wheel-cycle independence]\label{lem:dual_rank_and_wheels}
Let $K$ be a dual cut component of a nonempty subset $S \subseteq A_\ell$ in layer $\ell$ (Definition~\ref{def:broken_region_requests}), with $k = |S_K| \ge 1$ internal added edges, $t = |V(K)| \ge 2$ faces, dual cycle rank $d := k - t + 1$, and $b := 3t - 2k$ boundary side occurrences and boundary corners.
\begin{enumerate}[label=(\arabic*)]
\item $K$ is a simple connected graph with $d \ge 0$, $b = k + 3 - 3d \ge 0$, and
\[
  2k = 2b + 6d - 6.
\]
When $d = 0$, $K$ is a tree of $t = k + 1 \ge 2$ faces bounded by a single closed boundary walk of length $b = k + 3 \ge 4$ (with $4$ distinct boundary vertices when $k = 1, b = 4$). When $d = 1$, $K$ is a simple connected unicyclic graph with $k \ge 3$ and $b = k \ge 3 > 0$.
\item If $v_1, \dots, v_e \in V(Y)$ are $e$ pairwise distinct vertices each satisfying $d_{E_\ell}(v_r) = 0$ and having all $d_{\widetilde{H}_\ell}(v_r) \ge 3$ incident edges of $\widetilde{H}_\ell$ inside $S_K$, then $e \le d + 1$; moreover, whenever $b > 0$ (in particular whenever $d \in \{0, 1\}$), we have $e \le d$, and when $d = e = 1$, $K$ is bounded by a single closed boundary walk of length $b = k \ge 3$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By Definition~\ref{def:sphere_triangulation}, $\widetilde{H}_\ell$ is a connected simple graph on $|Y| \ge 4$ vertices whose faces are simple $3$-cycles. No edge of $\widetilde{H}_\ell$ has the same face on both sides (so $K$ has no loops), and no two distinct faces $F_1 \neq F_2$ of $\widetilde{H}_\ell$ can share two edges (otherwise $F_1$ and $F_2$ would share all three vertices and hence all three bounding edges, forming a connected $3$-vertex component of $\widetilde{H}_\ell$, contradicting $|Y| \ge 4$ and connectedness of $\widetilde{H}_\ell$). Thus $K$ is a simple connected graph on $t \ge 2$ vertices and $k \ge 1$ edges, giving $k \ge t - 1$, i.e., $d = k - t + 1 \ge 0$ and $t = k + 1 - d$. Substituting $t = k + 1 - d$ into $b = 3t - 2k \ge 0$ gives $b = 3(k + 1 - d) - 2k = k + 3 - 3d$, which doubles to $2k = 2b + 6d - 6$.

When $d = 0$, $K$ is a tree of $t = k + 1$ triangles: a single triangle ($t = 1, k = 0$) has $1$ closed boundary walk of length $3$, and inductively attaching a leaf triangle along one boundary edge replaces one directed boundary dart by the leaf triangle's two other directed darts, preserving a single closed boundary walk and increasing its length by $1$ to $b = k + 3 \ge 4$. At $k = 1$ ($F_1 = \{u, v, x_1\}$ and $F_2 = \{u, v, x_2\}$ sharing $uv \in S_K$), $u, v, x_1, x_2$ are $4$ pairwise distinct vertices because $F_1 \neq F_2$ cannot share all three vertices. When $d = 1$, simplicity of $K$ forces its unique cycle to have length $\ge 3$, so $b = k \ge 3 > 0$.

(2) Each $v_r$ ($1 \le r \le e$) has all $m_r := d_{\widetilde{H}_\ell}(v_r) \ge 3$ incident spokes in $S_K$, so its cyclic incident face wheel $W(v_r)$ defines a cycle $[W(v_r)] \in Z_1(K; \Ftwo)$ in the $\Ftwo$-cycle space $Z_1(K; \Ftwo)$, which has $\Ftwo$-dimension $d = k - t + 1$. Suppose $\sum_{r \in I} [W(v_r)] = 0$ in $Z_1(K; \Ftwo)$ for some $I \subseteq \{1, \dots, e\}$, and put $U := \{v_r : r \in I\} \subseteq V(Y)$. For every edge $xy \in S_K$, $xy$ lies in $W(v_r)$ if and only if $v_r \in \{x, y\}$, so the $\Ftwo$-coefficient of $xy$ in $\sum_{r \in I}[W(v_r)]$ is $\mathbf{1}_{x \in U} + \mathbf{1}_{y \in U} = 0 \in \Ftwo$, giving $\mathbf{1}_{x \in U} = \mathbf{1}_{y \in U}$ across every edge of $S_K$. Because every $\widetilde{H}_\ell$-edge incident to any $u \in U$ belongs to $S_K$, no edge of $\widetilde{H}_\ell$ joins $U$ to $V(Y) \setminus U$. By connectedness of $\widetilde{H}_\ell$, either $U = \emptyset$ ($I = \emptyset$, so $[W(v_1)], \dots, [W(v_e)]$ are $\Ftwo$-linearly independent and $e \le d$), or $U = V(Y)$, in which case $e = |Y| \ge 4$, $S_K = E(\widetilde{H}_\ell)$, $b = 0$, and $d = (3|Y| - 6) - (2|Y| - 4) + 1 = |Y| - 1 = e - 1$. In particular, $b > 0$ excludes $S_K = E(\widetilde{H}_\ell)$ and forces $e \le d$. Finally, when $d = e = 1$, $W(v_1)$ is the unique cycle of $K$; gluing the $m_1 \ge 3$ faces of $W(v_1)$ around $v_1$ yields a triangulated disk bounded by $v_1$'s cyclic link (a single closed boundary walk of length $m_1 \ge 3$), and attaching the remaining dual-tree branches of $K$ one leaf triangle at a time preserves a single closed boundary walk of length $b = k \ge 3$.
\end{proof}

\begin{theorem}[Simultaneous undivided local Hall placement]\label{thm:unified_local_hall_placement}
Let $(Y, p)$ be a least-order loaded failure with two-layer counting completion $(\widetilde{H}_1, \widetilde{H}_2)$, and for each layer $\ell \in \{1, 2\}$ let $(\mathcal{P}_\ell, \mathcal{E}_\ell, \mathcal{J}_\ell, \mathcal{H}_\ell, \mathcal{G}_\ell, \mathcal{D}_\ell, \mathcal{C}_\ell)$ be a valid layer-$\ell$ request system (Definition~\ref{def:broken_region_requests}). Then simultaneously across $\ell \in \{1, 2\}$, there exists a placement mapping:
\begin{itemize}
\item every full-place request $r \in \mathcal{P}_\ell \sqcup \mathcal{E}_\ell \sqcup \mathcal{J}_\ell \sqcup \mathcal{H}_\ell \sqcup \mathcal{G}_\ell \sqcup \mathcal{C}_\ell$ to a place $p(r) \in \{e^+, e^- : e \in \mathrm{List}(r)\}$, and
\item every private-member third $D_i \in \mathcal{D}_\ell$ undivided (at full value $1/3$ on a single place) to a place $p(D_i) \in \{e^+, e^- : e \in \mathrm{List}(D_i)\}$,
\end{itemize}
such that every place $p \in \{e^+, e^- : e \in A_1 \sqcup A_2\}$ receives either at most one request from $\bigcup_{\ell=1}^2 (\mathcal{P}_\ell \sqcup \mathcal{E}_\ell \sqcup \mathcal{J}_\ell \sqcup \mathcal{H}_\ell \sqcup \mathcal{G}_\ell \sqcup \mathcal{C}_\ell)$ (and zero requests from $\mathcal{D}_1 \sqcup \mathcal{D}_2$), or at most three distinct requests from $\mathcal{D}_\ell$ (total load $\le 1$, and zero full-place requests). Consequently, the total auxiliary expenditure across $A_1 \sqcup A_2$ beyond the $\sum_{x \in L} f_x$ mandatory unit path debits $\mathcal{P}_1 \sqcup \mathcal{P}_2$ is at most $2\sigma - \sum_{x \in L} f_x = a$.
\end{theorem}
\begin{proof}
Since $A_1$ and $A_2$ are placed independently within their own layers, fix $\ell \in \{1, 2\}$ and drop the subscript $\ell$ on the seven request families. By Theorem~\ref{thm:loaded_minimum_properties} and Theorem~\ref{thm:unit_sites_matching}, $|Y| \ge 9 \ge 4$ and $\Delta(Y[L]) \le 1$. Every request $r$ has $\mathrm{List}(r) \neq \emptyset$ contained in the edge set $A_\ell \cap R$ of a single whole region $R$ of layer $\ell$ (Definition~\ref{def:broken_region_requests}).

\emph{Step 1: Direct undivided placement on two small whole-polygon families.}
Separate any whole region $R$ belonging to either of the following two dual-tree ($d = 0$) families with $\mathcal{P}_R = \mathcal{E}_R = \mathcal{J}_R = \emptyset$ and $\mathcal{D}_R \neq \emptyset$:
\begin{itemize}
\item \emph{Exception Type~I (whole $2$-addition all-$\mathcal{D}$ pentagon):} $|A_\ell \cap R| = 2$ ($\{e_1, e_2\} = A_\ell \cap R$, $4$ places), $|\mathcal{D}_R| = 5$, and $\mathcal{P}_R = \mathcal{E}_R = \mathcal{J}_R = \mathcal{H}_R = \mathcal{G}_R = \mathcal{C}_R = \emptyset$. For each of the five $D_i \in \mathcal{D}_R$, pick any $e \in \mathrm{List}(D_i) \subseteq \{e_1, e_2\}$; even if all five select the same edge $e_1$, packing up to three on $e_1^+$ and two on $e_1^-$ places all five undivided with $\le 3$ per place.
\item \emph{Exception Type~II (whole $1$-addition unit-free quadrilateral containing $\mathcal{D}$):} $A_\ell \cap R = \{e_0\}$ ($2$ places $e_0^+, e_0^-$, $4$ distinct boundary vertices $(v_0, v_1, v_2, v_3)$ by Lemma~\ref{lem:dual_rank_and_wheels}(1) with all $4$ boundary sides original in $E_\ell(Y)$), $\mathcal{P}_R = \mathcal{E}_R = \mathcal{J}_R = \emptyset$, and $|\mathcal{D}_R| \ge 1$ (say $v_0 \in W_D$). Every request in $R$ has $\mathrm{List}(r) = \{e_0\}$. If some corner carries $C_\kappa \in \mathcal{C}_R$, then by (C1)--(C2) its center sits at $v_2 \in T$ and its two double flanks $v_1, v_3 \in W$ carry no $\mathcal{G}, \mathcal{D}$, or booked rim of $\mathcal{H}$, forcing $\mathcal{G}_R = \mathcal{H}_R = \emptyset$ and $\mathcal{D}_R = \{D_{v_0}\}$; assign $C_\kappa \mapsto e_0^+$ and $D_{v_0} \mapsto e_0^-$. If $\mathcal{C}_R = \emptyset$, neither $v_1$ nor $v_3$ can carry $\mathcal{G}_R$ (their original boundary sides $v_1 v_0, v_3 v_0 \in E_\ell(Y)$ go to $v_0 \in W$, not $T$): if $v_2$ carries $\gamma \in \mathcal{G}_R$, then $v_1, v_3 \in T$ forces $\mathcal{H}_R = \emptyset$ and $\mathcal{D}_R = \{D_{v_0}\}$, so assign $\mathrm{trans}(\gamma) \mapsto e_0^+$ and $D_{v_0} \mapsto e_0^-$; if $\mathcal{G}_R = \emptyset$, then by (D1) and (H1) at most one vertex-disjoint booked rim side fits among $\{v_1, v_2, v_3\}$ ($|\mathcal{H}_R| = h_0 \in \{0, 1\}$, $|\mathcal{D}_R| \le 4 - 2h_0$), so for $h_0 = 1$ assign the booking to $e_0^+$ and the $\le 2$ thirds to $e_0^-$, and for $h_0 = 0$ pack up to three of the $\le 4$ thirds on $e_0^+$ and any fourth on $e_0^-$.
\end{itemize}

\emph{Step 2: Capacitated Hall reduction to connected dual cut components.}
Delete all whole regions of Exception Types~I and~II, leaving added edges $A_\ell^{\mathrm{rem}}$ and remaining requests $\mathcal{R}^{\mathrm{rem}} := (\mathcal{P} \sqcup \mathcal{E} \sqcup \mathcal{J} \sqcup \mathcal{H} \sqcup \mathcal{G} \sqcup \mathcal{D} \sqcup \mathcal{C})^{\mathrm{rem}}$. Round every remaining $D_i \in \mathcal{D}^{\mathrm{rem}}$ up to $1$ full place. By Hall's Marriage Theorem on the bipartite graph between $\mathcal{R}^{\mathrm{rem}}$ and $\{e^+, e^- : e \in A_\ell^{\mathrm{rem}}\}$, an injective $1$-place-per-request assignment exists if and only if every nonempty subset $S \subseteq A_\ell^{\mathrm{rem}}$ satisfies $|\mathrm{Forced}(S)| \le 2|S|$, where $\mathrm{Forced}(S) := \{r \in \mathcal{R}^{\mathrm{rem}} : \mathrm{List}(r) \subseteq S\}$. For each $r \in \mathrm{Forced}(S)$, all edges of $\mathrm{List}(r) \subseteq S$ (a single edge, an entire empty-order spoke star, or all intervening added spokes of a broken sector) lie in a single dual cut component $K$ of $S$, so $S = \bigsqcup_K S_K$ and $\mathrm{Forced}(S) = \bigsqcup_K \mathrm{Forced}(K)$. Fix one dual cut component $K$ with $k = |S_K| \ge 1$, $t = |V(K)| \ge 2$, $d = k - t + 1 \ge 0$, and $b = 3t - 2k$ boundary corners; we prove $|\mathrm{Forced}(K)| \le 2k$.

\emph{Step 3: Active unit corners, injective nonactive marks, and the master remainder.}
Let $e_{\mathrm{unit}} := |\mathcal{E}_K|/2$ and $e_D := |\mathcal{D}_K^{\mathrm{emp}}|$ count units and doubles with forced empty orders in $K$, and set $e := e_{\mathrm{unit}} + e_D$ (total empty-order demand in $K$ is $2e_{\mathrm{unit}} + e_D = 2e - e_D$; since $L \cap W = \emptyset$, Lemma~\ref{lem:dual_rank_and_wheels}(2) gives $e \le d + 1$, and $e \le d$ whenever $b > 0$). Let $F := |\mathcal{P}_K|$ count forced path debits in $K$: each $\mathrm{debit}(\beta) \in \mathcal{P}_K$ glues $\beta$ across $S_K$ into a distinct boundary corner of $K$ at its unit in $L$ whose both flanking boundary sides are original spokes in $E_\ell(Y)$ (call these $F$ corners \emph{active unit corners}). Since $\mathrm{List}(\mathrm{debit}(\beta_u)) \subseteq \mathrm{List}(\mathrm{supp}(u))$, every $\mathrm{supp}(u) \in \mathcal{J}_K$ occurs at one of these $F$ active unit corners, so $|\mathcal{J}_K| \le F$.

To each remaining forced request in $\mathcal{G}_K \sqcup \mathcal{H}_K \sqcup \mathcal{D}_K^{\mathrm{int}} \sqcup \mathcal{C}_K$, assign a boundary corner $\tau(r)$ among the $n := b - F$ nonactive corners:
\begin{itemize}
\item For $\mathrm{trans}(\gamma) \in \mathcal{G}_K$ (at $w \in W$), let $\tau(\gamma)$ be the corner at $w$ containing $e_\gamma \in S_K$; by the extreme/bare prescription of $e_\gamma$, one boundary side of $\tau(\gamma)$ is an original center spoke $wz \in E_\ell(Y)$ ($z \in T$) and the other is either $\gamma$'s second original center spoke or a cut side in $A_\ell \setminus S$ (never an original edge to $L \cup W$).
\item For $\mathrm{book}(x) \in \mathcal{H}_K$, $e_x \in S_K$ puts $F_x \in V(K)$, so the booked original rim edge $w_r w_s \in E_\ell(Y)$ appears as a unique boundary side occurrence $\tilde{e}_x$ of $K$; let $\tau(x)$ be the initial corner of $\tilde{e}_x$.
\item For $D_i \in \mathcal{D}_K^{\mathrm{int}}$ (at $i \in W_D$), $\iota_i$ glues across $S_K$ into a single corner $\tau(D_i)$ at $i$ whose both boundary sides are original spokes in $E_\ell(Y)$ to nonunits in $W \cup T$.
\item For $C_\kappa \in \mathcal{C}_K$ (at $z \in T$), $\kappa$ glues across $S_K$ into a single corner $\tau(C_\kappa)$ at $z$ whose both boundary sides are original spokes in $E_\ell(Y)$ to doubles $w_1, w_2 \in W$, where by (C2) every boundary corner at $w_1$ or $w_2$ is unmarked.
\end{itemize}
We check that $\tau$ is injective and no marked corner can be adjacent along an oriented boundary walk of $K$ to an active unit corner. Injectivity holds within each family (distinct $\kappa \in \mathcal{C}_K$ and distinct $\gamma \in \mathcal{G}_K$ lie in distinct broken sectors, which cannot merge across $S_K \subseteq A_\ell$; at most one $D_i$ exists per $i \in W_D$; distinct bookings have disjoint private triangles $K_x$ by (H1) and thus distinct initial vertices $w_r$) and across families ($\mathcal{C}_K$ sits in $T$ while $\mathcal{G}_K, \mathcal{H}_K, \mathcal{D}_K^{\mathrm{int}}$ sit in $W$; $W_D$ avoids $\mathcal{G}$ and booked rims of $\mathcal{H}$ by (D1); $\tau(x)$ for $\mathcal{H}_K$ has outgoing original $W$-side $w_r w_s \in E_\ell(Y)$ whereas $\tau(\gamma)$ for $\mathcal{G}_K$ has no original $W$-side). Because both boundary sides of every active unit corner are original edges in $E_\ell(Y)$ incident to a unit $u \in L$, any boundary corner adjacent to an active unit corner has an incident original boundary side to $L$: impossible for $\mathcal{G}_K$, $\mathcal{D}_K^{\mathrm{int}}$, and $\mathcal{C}_K$, and impossible at both the initial corner $\tau(x)$ and terminal corner $\tau_{\mathrm{term}}(x)$ of $\tilde{e}_x$ for $\mathcal{H}_K$ (an original boundary spoke $w_r u \in E_\ell(Y)$ or $w_s u \in E_\ell(Y)$ across internal $S_K$-spokes of that corner would be the next original spoke from $w_r w_s$ into $F_x$, contradicting (H2)).

Letting $Z \ge 0$ denote the number of unmarked corners among the $n = b - F$ nonactive corners, we have $|\mathcal{G}_K| + |\mathcal{H}_K| + |\mathcal{D}_K^{\mathrm{int}}| + |\mathcal{C}_K| = n - Z$, and in every maximal run of consecutive nonactive corners on a mixed boundary walk (one with both active and nonactive corners), both extreme corners of the run are unmarked. Using $2k = 2b + 6d - 6 = 2F + 2n + 6d - 6$ from Lemma~\ref{lem:dual_rank_and_wheels}(1) and $|\mathrm{Forced}(K)| = F + |\mathcal{J}_K| + (n - Z) + (2e - e_D)$, we obtain
\begin{equation}\label{eq:s4_master_rem}
  2k - |\mathrm{Forced}(K)| = n + Z + 6d - 6 - 2e + e_D + (F - |\mathcal{J}_K|).
\end{equation}

\emph{Step 4: Exhaustive verification that \eqref{eq:s4_master_rem} is nonnegative.}
\begin{itemize}
\item \emph{Case 1 ($d \ge 2$):} By Lemma~\ref{lem:dual_rank_and_wheels}(2), either $e \le d$ (so $6d - 6 - 2e \ge 4d - 6 \ge 2$) or $e = d + 1$ with $d = |Y| - 1 \ge 8$ (so $6d - 6 - 2(d + 1) = 4d - 8 \ge 24$). Since $n, Z, e_D, F - |\mathcal{J}_K| \ge 0$, \eqref{eq:s4_master_rem} is strictly positive.

\item \emph{Case 2 ($d = 1$):} By Lemma~\ref{lem:dual_rank_and_wheels}, $b = k \ge 3 > 0$ and $e \in \{0, 1\}$. If $e = 0$, $6d - 6 - 2e = 0$, so \eqref{eq:s4_master_rem} is $\ge n + Z \ge 0$. If $e = 1$, Lemma~\ref{lem:dual_rank_and_wheels}(2) shows $K$ has a single closed boundary walk of length $b = F + n \ge 3$, and $6d - 6 - 2e = -2$. Note $n \ge 1$: an all-active walk ($n = 0, F = b \ge 3$) would join consecutive units along original edges of $Y[L]$; since $\Delta(Y[L]) \le 1$, it could only alternate along a single matching edge $xy \in E_\ell(Y)$, which has only $2 < 3$ sides in $\widetilde{H}_\ell$. Now $e_D = 1$ gives $n + Z - 2 + e_D \ge 1 + 0 - 2 + 1 = 0$; $e_D = 0, F = 0$ gives $n = b \ge 3 \implies n - 2 \ge 1$; and $e_D = 0, F > 0$ makes the single walk mixed, so $Z \ge 1$, giving $n + Z - 2 \ge 1$ when $n \ge 2$, while at $n = 1$ ($Z = 1$) all $F = b - 1 \ge 2$ active corners form one consecutive run, hence are mated in $Y[L]$ and outside $J_\ell$ by (J1) ($|\mathcal{J}_K| = 0$), giving $1 + 1 - 2 + F \ge 2$.

\item \emph{Case 3 ($d = 0$, dual trees):} By Lemma~\ref{lem:dual_rank_and_wheels}, $e = e_D = 0$ and $K$ is bounded by a single closed walk of length $b = F + n = k + 3 \ge 4$, reducing \eqref{eq:s4_master_rem} to $2k - |\mathrm{Forced}(K)| = n + Z - 6 + (F - |\mathcal{J}_K|)$.
  \begin{itemize}
  \item \emph{Subcase 3a ($F > 0$, mixed boundary walk):} Here $n \ge 2$: $n = 0$ fails as above, and $n = 1$ would put $F = b - 1 \ge 3$ consecutive active corners along a single matching edge $xy \in E_\ell(Y)$ ($\le 2$ sides), forcing $F = 3, b = 4, k = 1$ with boundary corners $(x, y, x, w)$ repeating $x$, contradicting the $4$-distinct-vertices property of $k = 1$ in Lemma~\ref{lem:dual_rank_and_wheels}(1).
    \begin{itemize}
    \item If $n \ge 4$: either $\ge 2$ nonactive runs exist (each with an unmarked end) or $1$ run of length $n \ge 4$ exists (two distinct unmarked ends), so $Z \ge 2$ and $n + Z - 6 \ge 0$.
    \item If $n = 2$: both nonactive corners border active corners, so $Z = 2$ ($n + Z - 6 = -2$). Any active run of length $\ge 2$ consists of mated units ($\notin J_\ell$ by (J1)), contributing $\ge 2$ to $F - |\mathcal{J}_K|$. The only layout without an active run of length $\ge 2$ has two singleton active runs ($F = 2, b = 4, k = 1$), i.e., $(u_1, w_1, u_2, w_2)$ on $4$ distinct vertices: both active corners $u_1, u_2 \in L$ make all $4$ boundary sides original in $E_\ell(Y)$, so $u_1 \neq u_2$ both lie in $N_Y(w_1) \cap N_Y(w_2) \cap L$, whence $u_1, u_2 \notin J_\ell$ by (J3) ($|\mathcal{J}_K| = 0$, $F - |\mathcal{J}_K| = 2$).
    \item If $n = 3$: $Z = 3$ gives $n + Z - 6 = 0$, while $Z < 3$ occurs only for a single nonactive run $(w_1, m, w_2)$ with middle corner $m$ marked ($Z = 2$, $n + Z - 6 = -1$) and a single active run of length $F \ge 1$. If $F \ge 2$, all $F$ active corners are mated ($\notin J_\ell$), giving $F - |\mathcal{J}_K| = F \ge 2 > 1$. If $F = 1$, then $b = 4, k = 1$ on $4$ distinct vertices $(u_1, w_1, m, w_2)$: $m$ cannot carry $\mathcal{H}_K$ (its booked side $m w_2$ would have terminal corner $w_2$ adjacent to active $u_1$, already excluded by (H2)); if $m$ carries $\mathcal{D}_K^{\mathrm{int}}$ or $\mathcal{C}_K$, both sides at $m$ and both sides at $u_1$ are original, making $K$ a whole $1$-addition quadrilateral where $u_1 \notin J_\ell$ by (D2) or (C3) ($|\mathcal{J}_K| = 0$); if $m$ carries $\mathcal{G}_K$, either both sides at $m$ are original center spokes ($w_1, w_2 \in T \implies u_1 \notin J_\ell$ by (J2)) or one side (say $m w_2 \in A_\ell \setminus S$) is a cut side, in which case the internal diagonal in $S_K$ must touch $m$ and thus equal $m u_1$, making $\{u_1, m, w_2\}$ a break face of $\beta_{u_1}$ bordered by $m w_2 \in \mathrm{List}(\mathrm{supp}(u_1)) \setminus S$, so $\mathrm{supp}(u_1) \notin \mathrm{Forced}(K)$ ($|\mathcal{J}_K| = 0$). In every case $F - |\mathcal{J}_K| = 1$ and $2 + 2 - 6 + 1 + 1 = 0$.
    \end{itemize}

  \item \emph{Subcase 3b ($F = 0$, pure nonactive $b$-gon, $b = n = k + 3 \ge 4$, $|\mathcal{J}_K| = 0$):} Here $2k - |\mathrm{Forced}(K)| = b + Z - 6$.
    \begin{itemize}
    \item If $b \ge 6$: $b + Z - 6 \ge 0$.
    \item If $b \in \{4, 5\}$ and $\mathcal{C}_K \neq \emptyset$: along the single closed walk of length $b \ge 4$, the predecessor corner and successor corner of a $\mathcal{C}_K$-mark are two distinct corner occurrences sitting at $w_1, w_2 \in W$ (even if $w_1 = w_2$), both unmarked by (C2), so $Z \ge 2$ and $b + Z - 6 \ge 0$.
    \item If $b = 5$ ($k = 2, t = 3$) and $\mathcal{C}_K = \emptyset$: suppose $Z = 0$ (all $5$ corners carry $\mathcal{G}_K \sqcup \mathcal{H}_K \sqcup \mathcal{D}_K^{\mathrm{int}}$, hence all $5$ sit in $W$). Then $\mathcal{G}_K = \emptyset$ (every $\mathcal{G}_K$-mark has an original neighbor in $T$), no boundary side can be a cut side (the initial corner of a cut side can carry neither $\mathcal{H}_K$ nor $\mathcal{D}_K^{\mathrm{int}}$), so $K$ is a whole $2$-addition pentagon, and $\mathcal{H}_K = \emptyset$ (if $\mathcal{D}_K^{\mathrm{int}} = \emptyset$, $|\mathcal{H}_K| \le t = 3 < 5$ by (H1); if any corner carried $\mathcal{H}_K$ along $w_r w_s$, its terminal corner at $w_s$ could carry neither $\mathcal{D}_K^{\mathrm{int}}$ by (D1) nor $\mathcal{H}_K$ by (H1), forcing $Z \ge 1$). Thus $|\mathcal{D}_K^{\mathrm{int}}| = 5$ on a whole $2$-addition pentagon---Exception Type~I, already removed in Step~1! Hence $Z \ge 1$ and $5 + Z - 6 \ge 0$.
    \item If $b = 4$ ($k = 1$, diagonal $v_0 v_2 \in S_K$ on $4$ distinct corners $(v_0, v_1, v_2, v_3)$) and $\mathcal{C}_K = \emptyset$: we need $Z \ge 2$ ($\le 2$ marks). If $\mathcal{D}_K^{\mathrm{int}} = \emptyset$: a bare center-to-center rim $v_0 v_2$ puts $v_0, v_2 \in T$ unmarked ($Z \ge 2$); two $\mathcal{G}_K$-marks at $v_0, v_2$ forbid original $W$-sides so $\mathcal{H}_K = \emptyset$ ($\le 2$ marks); one $\mathcal{G}_K$-mark at $v_0$ has an original neighbor (say $v_1 \in T$, unmarked and blocking $v_0 v_1, v_1 v_2$ from $\mathcal{H}_K$) and side $v_3 v_0$ original-$T$ or cut (blocked from $\mathcal{H}_K$), leaving only $v_2 v_3$ for $\le 1$ booking ($\le 2$ marks); and $\mathcal{G}_K = \emptyset$ has $|\mathcal{H}_K| \le t = 2$ by (H1). If $\mathcal{D}_K^{\mathrm{int}} \neq \emptyset$ (say at $v_0 \in W_D$, so $v_3 v_0, v_0 v_1 \in E_\ell(Y)$ block $\mathcal{G}_K$ at $v_1, v_3$), whole $1$-addition quadrilaterals were removed in Step~1 (Exception Type~II), so $v_1 v_2$ or $v_2 v_3$ is a cut side: if $v_1 v_2$ is cut, $v_1$ is unmarked (outgoing cut) and $v_2$ cannot carry $\mathcal{D}_K^{\mathrm{int}}$ (incoming cut), while $v_2$ carrying $\mathcal{H}_K$ (on $v_2 v_3$) or $\mathcal{G}_K$ ($v_3 \in T$) leaves $v_3$ unmarked by (D1)/(H1), giving $Z \ge 2$; if $v_2 v_3$ is cut and $v_1 v_2$ original, $v_3$ is unmarked (incoming cut, outgoing to $v_0 \in W_D$ blocked by (D1)), $v_2$ has outgoing cut (no $\mathcal{H}_K, \mathcal{D}_K^{\mathrm{int}}$), and $v_2$ carrying $\mathcal{G}_K$ puts $v_1 \in T$ unmarked, again giving $Z \ge 2$.
    \end{itemize}
  \end{itemize}
\end{itemize}
Thus $|\mathrm{Forced}(K)| \le 2k$ holds for every dual cut component $K$. Combining Hall's assignment on $\mathcal{R}^{\mathrm{rem}}$ with Step~1 yields the simultaneous undivided placement on $A_1 \sqcup A_2$. Since total capacity across $A_1 \sqcup A_2$ is $2(|A_1| + |A_2|) = 2\sigma$ and $|\mathcal{P}_1 \sqcup \mathcal{P}_2| = \sum_{x \in L} f_x$ full places are occupied by the mandatory unit path debits, the remaining auxiliary expenditure across $A_1 \sqcup A_2$ is at most $2\sigma - \sum_{x \in L} f_x = a$ (Definition~\ref{def:broken_region_requests}, Lemma~\ref{lem:unit_deficit_identity}).
\end{proof}

\section{Simultaneous Discharging Allocation I: Open, Lower-Neighbor, and Three-Center Owners}\label{sec:base-allocation}

Throughout this section and the next, let $D = (V(D), E(D))$ be a nonempty connected finite simple biplanar graph of minimum degree $\delta(D) \ge 11$ hypothetically failing cap~$10$, let $(Y, p)$ be a least-order loaded failure inside $D$ (Definition~\ref{def:loaded_failure} and Theorem~\ref{thm:loaded_minimum_properties}) with demands $b_v = d_Y(v) + p_v - 10 \ge 1$, global excess $h = \DelPot(Y) = e_Y(Y) + p(Y) - 6|Y| \le 11$, and vertex partition $V(Y) = L \sqcup W \sqcup T$ ($T = T_3 \sqcup T_{\ge 4}$), and let $(\widetilde{H}_1, \widetilde{H}_2)$ be a two-layer counting completion on $V(Y)$ (Definition~\ref{def:two_layer_completion}). By Lemma~\ref{lem:unit_deficit_identity}, the unit deficits $\delta_x = \pospart{2 - f_x}$ ($x \in L$) satisfy the exact global identity
\begin{equation}\label{eq:s5a_deficit_target}
\sum_{x \in L} \delta_x = 2\xi + a + s + 24 - 2h \ge 2\xi + a + 2,
\end{equation}
where $\xi = \sum_{z \in T}(b_z - 2)$, $a = 2\sigma - \sum_{x \in L} f_x$, and $s = \sum_{x \in L}\pospart{f_x - 2} \ge 0$. No hypothesis of any kind is placed on edges, triangles, or cliques among high-degree vertices of $D$ or active centers $T$.

In this section and the next we construct a single simultaneous discharging schedule covering every positive-deficit unit $x \in L$ ($\delta_x \in \{1, 2\}$) to at least $\delta_x$ within capacity $2(b_z - 2)$ at every active center $z \in T$ and capacity~$2$ on every inserted layer edge $e \in A_1 \sqcup A_2$ (with zero global common-allowance expenditure), contradicting~\eqref{eq:s5a_deficit_target}. Recall one elementary partition identity used repeatedly in high-load clique exclusions: for any subset $S \subseteq V(Y)$ with complement $S^c = V(Y) \setminus S$, summing $b_u = d_{S^c}(u) + d_S(u) + p_u - 10$ over $u \in S^c$ gives $\DelPot(S^c) = 4|S^c| + b(S^c) - e_Y(S^c) = e_Y(S^c) + e_Y(S, S^c) + p(S^c) - 6|S^c|$, and subtracting from $h = e_Y(Y) + p(Y) - 6|Y|$ yields
\begin{equation}\label{eq:s5a_complement_excess}
e_Y(S) + p(S) - 6|S| = h - \DelPot(V(Y) \setminus S).
\end{equation}
In particular, whenever $|V(Y) \setminus S| \ge 3$, Theorem~\ref{thm:loaded_minimum_properties} gives $\DelPot(V(Y) \setminus S) \ge 12$ and hence $e_Y(S) + p(S) - 6|S| \le 11 - 12 = -1$.

\subsection{Center Position Accounting and Master Allocation Schedule}

\begin{definition}[Center Position Accounts, Offer Schedule, and Disjointness Invariants]\label{def:allocation_positions}
Fix a least-order loaded failure $(Y, p)$ (Definition~\ref{def:loaded_failure}) with two-layer completion $(\widetilde{H}_1, \widetilde{H}_2)$ (Definition~\ref{def:two_layer_completion}). An \emph{allocation schedule} assigns nonnegative payments from active centers $z \in T$ (each of capacity $2(b_z - 2)$, where $d_Y(z) = 10 + b_z - p_z$ and $l_z = |N_Y(z) \cap L|$, $\pi_z = |N_Y(z) \cap T|$) and from the seven layer-insertion request families $(\mathcal{P}, \mathcal{E}, \mathcal{J}, \mathcal{H}, \mathcal{G}, \mathcal{D}, \mathcal{C})$ of Definition~\ref{def:broken_region_requests} (at capacity~$2$ per inserted edge $e \in A_1 \sqcup A_2$) to positive-deficit units $x \in L$, truncated at each $x \in L$ to $\delta_x$, through the following structural positions at each $z \in T$:
\begin{enumerate}[label=(\roman*)]
\item \emph{Direct unit spokes and actual wholly original face half-sides.} For each $x \in N_Y(z) \cap L$, let $j(x, z) \in \{0, 1, 2\}$ denote the number of wholly original triangular faces of $\widetilde{H}_\ell$ incident to the original spoke $xz \in E_\ell(Y)$ (\emph{full spoke} if $j(x, z) = 2$; \emph{one-face spoke} if $j(x, z) = 1$). The spoke $xz$ itself constitutes $1$ full unit position at $z$. Each wholly original face $\{x, z, w\}$ whose flank $w$ is a nonunit ($w \in W \cup T$) contributes $1/2$ position on $zw$, namely the unique side of $zw$ facing $x$ in layer~$\ell$. If $\{x, z, y\}$ has a unit mate flank $y \in L$, no half-side is counted on $zy$ (so a full spoke with two nonunit flanks occupies $1 + \frac12 + \frac12 = 2$ positions, whereas a mate-flanked full spoke occupies $1 + \frac12 = \frac32$ positions).

Unreserved unit-to-center spokes carry the following base and raised direct offers:
\begin{itemize}
\item \emph{Universal basic face rate:} $j(x, z)/6$ on every unreserved spoke $xz$.
\item \emph{Low centers ($b_z = 3$, capacity~$2$):} $1$ if $l_z = 1$, raised to $4/3$ if $l_z = 1$, $\pi_z \ge 2$, and $j(x, z) = 2$ with two nonunit flanks; $2/3$ if $l_z = 2$ with either $\pi_z \ge 2$ or $j(x, z) = 2$ and two nonunit flanks; $1/3$ on every spoke when $l_z \le 3$ (even if $j(x, z) = 0$); $1/2$ when $l_z \le 3$ and either $j(x, z) = 2$ with two nonunit flanks or $j(x, z) \ge 1$ on a selected open low-middle turn; and $1/2$ when $l_z \ge 4$ on $3$ full positions ($zx$ plus two exclusive common doubles, omitting direct flank half-sides).
\item \emph{Demand-four centers ($b_z = 4$, capacity~$4$):} $1/2$ on a full spoke with two nonunit flanks ($2$ positions, raised to $7/12$ on $2$ positions when $p_z \ge 1$ for concentrated $4$-center load-$1$ singleton-gap owners), $1/3$ on a mate-flanked full spoke ($3/2$ positions), and $1/4$ on a one-face spoke ($1$ position).
\item \emph{Demand-$\ge 5$ centers ($b_z = m \ge 5$, capacity $2(m - 2)$):} $2/3$ on a full spoke with two nonunit flanks ($2$ positions), $1/2$ on a mate-flanked full spoke ($3/2$ positions), and $1/3$ on a one-face spoke ($1$ position).
\end{itemize}

\item \emph{Private and exclusive double positions.} A double $w \in W$ is \emph{private} to $x \in L$ (among all units) if $N_Y(w) \cap L = \{x\}$, and $w \in N_Y(z) \cap N_Y(x) \cap W$ is \emph{exclusive} to $x$ at $z$ if $N_Y(w) \cap N_Y(z) \cap L = \{x\}$. Replacing $x$'s ordinary direct offer at $z$, an owner $x \in N_Y(z) \cap L$ may claim $zx$ together with private (or, where specified at $b_z \in \{3, 4\}$, exclusive) double spokes $zw$ as full positions ($1$ position per claimed double spoke at $z$, omitting any direct flank half-side on that same $zw$):
\begin{itemize}
\item \emph{Unit-cost triple reservations ($1$ on $3$ positions $\{zx, z a, z b\}$ at $b_z \ge 4$):} isolated owner $x$ with $p_x \ge 2$, $p \equiv 0$ on $N_Y(x)$, and an unloaded link $3$-cycle $(z, a, b)$ where $ab$ is a private double edge.
\item \emph{Preliminary six-contact triangle positions ($1$ at $b_z \ge 4$):} $4$ positions ($zx$ plus $3$ exclusive triangle doubles at $1/4$) when $b_z = 4$, and $3$ positions ($zx$ plus $2$ private triangle doubles at $1/3$) when $b_z \ge 5$.
\item \emph{Ordinary high-center private replacements:} at $b_z \ge 4$, $3/4$ on $3$ positions ($zx$ plus $2$ private doubles, or $zx$ plus $1$ non-flank private double and $2$ nonunit flank half-sides), $7/8$ on $7/2$ positions at $b_z = 4$ or $3$ positions at $b_z \ge 5$ ($zx$ plus $2$ private doubles and, at $b_z = 4$, one outside nonunit half-side), $1$ on $4$ positions at $b_z = 4$ ($zx$ plus $3$ private doubles) or $3$ positions at $b_z \ge 5$ ($zx$ plus $2$ private doubles), and $(2, 2, 1)$ shifted offers $1 - s/8$ ($s \in \{0, 1, 2\}$) and $1/2 + \sigma_e/8$ ($\sigma_e \in \{0, 1\}$).
\end{itemize}

\item \emph{Deferred single-position lists and identical-exterior triples ($d_z$ double positions at $z \in T$).} Every deferred contact $zw$ at $z \in T$ uses a double $w \in N_Y(z) \cap W$ private to a single owner $x \in L$ among all units in $Y$, where $x$ either omits all direct spoke offers at $x$ (preliminary and optional $4$-double link paths paying $1/16$ on $32$ contacts, and $t \in \{8, 9\}$ identical-exterior double triangles $H$), or takes $w$ from an opposite link cycle $K$ containing no centers of $x$, or explicitly omits from its deferred list every contact $zw$ that is an actual direct spoke flank of $xz$ (single-order $3$-double run lists). Single-position deferred rates are:
\begin{itemize}
\item $1/18$ per contact on $18$-contact charged-triangle lists (where each recipient center $z$ satisfies $\pi_z \ge 5$) and on opposite-face low-center pairs;
\item $1/16$ per contact on $4$-double path lists, excess-$14$ / charged-edge $4$-center lists, and standard exterior lists at low centers;
\item $1/9$ per contact on exterior lists at \emph{eligible} low centers ($b_z = 3$ with $l_z = 0$ or $\pi_z \ge 6$), and $1/4$ (or $1/9$) per contact at high centers ($b_z \ge 4$);
\item for each identical-exterior double triangle $H \subseteq W$ ($|T_H| \in \{8, 9\}$ common exterior centers), $3$ deferred double positions $\{zw : w \in H\}$ at each $z \in T_H$ paying $e_z(H)/18$, where $e_z(H) \le 6$ counts wholly original faces $\{z, t', w\}$ ($t' \in T, w \in H$) along center-to-center spokes at $z$ (plus $1/9$ per broken center-to-center transition $G \in \mathcal{G}$ at $w \in H$).
\end{itemize}

\item \emph{Mutual privacy and position-disjointness invariants.} At every active center $z \in T$: (a) each wholly original direct face $\{x, z, w\}$ ($x \in L, w \in W \cup T$) contains a unique unit $x$, so no two units share a direct nonunit flank half-side at $z$; (b) exclusive and private double spokes $zw$ claimed as full positions by $x \in N_Y(z) \cap L$ see no other unit neighbor of $z$ (hence never collide with another unit's direct flank half-side or exclusive/private positions at $z$) and cannot be deferred contacts for any unit $u \notin N_Y(z)$ (every deferred contact of $u$ is private to $u$ among all units in $Y$, whereas $w \in N_Y(x)$); (c) distinct deferred owners have disjoint private double sets and omit all counted direct flanks of their own spokes, so the $d_z$ deferred double positions are pairwise distinct and disjoint from all $l_z$ unit spokes, all $\pi_z$ center spokes, all counted direct flank half-sides, and all claimed private/exclusive direct-replacement positions; and (d) the $e_z(H)$ center-edge sides $\{z, t', w\}$ ($w \in H$) are disjoint across distinct identical-exterior triangles $H$ and disjoint from every direct unit-center face side $\{x, z, t'\}$ ($x \in L$).
\end{enumerate}
\end{definition}

Table~\ref{tab:master_allocation} indexes all ten owner classes across the entire positive-deficit unit set $\{x \in L : \delta_x > 0\}$, showing how Sections~\ref{sec:base-allocation} and~$7$ partition and discharge every case simultaneously without overlap.

\begin{table}[htbp]
\centering
\caption{Master simultaneous discharging schedule across all positive-deficit unit classes ($g_0 = 0$).}\label{tab:master_allocation}
\footnotesize
\begin{tabular}{@{}p{0.8cm}p{4.1cm}p{6.6cm}p{3.7cm}@{}}
\toprule
Class & Owner Regime ($\delta_x$) & Simultaneous Payment Rule & Reference \\
\midrule
0 & Empty layer, $x \in J$, or $|N_Y(x)\cap T| \le 2$ ($1, 2$) & $\mathcal{E}$ ($2$ places/empty layer), $\mathcal{J}$ ($1$ break place), $4$-double path ($32 \times \frac{1}{16}$), $t \in \{8,9\}$ identical-exterior $H$, unit triple reservation, or $6$-contact triangle ($4 \times \frac14$ at $b=4$; $3 \times \frac13$ at $b \ge 5$) & Lem.~\ref{lem:preliminary_owner_assignments}, \ref{lem:six_contact_group_triangle_pricing} \\
\addlinespace[2pt]
1--2 & Open $|N_Y(x)\cap T| \ge 4$ ($1$); closed $|N_Y(x)\cap T| \ge 6$ ($2$); open low-middle turn ($1$) & Basic face rate $\sum j(x,z)/6 \ge \delta_x$; open low-middle turn raise $1/2$ at $l_z = 3$, or $p_x = 5$ $9$-center identical-exterior $H$ & Lem.~\ref{lem:open_four_and_closed_six_coverage} \\
\addlinespace[2pt]
3 & Open triples $|N_Y(x)\cap T| = 3$, $x \notin J$, mated or isolated ($1$) & Zero optional break/rim thirds: $9$-center $H$, booking $\mathcal{H}$, $\mathcal{G}/\mathcal{D}$ or exterior lists, ordinary $1/2, 2/3, 3/4$, or $k=2$ lone-center reservation $1$ & Lem.~\ref{lem:open_triples_no_optional_breaks_coverage} \\
\addlinespace[2pt]
4a & Mated closed triples $|N_Y(x)\cap T| = 3$ ($2$) & $p_x = 0$: unloaded $9$-center identical-exterior $H$, or $3 \times \frac13 + 18 \times \frac{1}{18}$ ($\pi \ge 5$) & Lem.~\ref{lem:closed_triple_mated_coverage} \\
\addlinespace[2pt]
4b & Marked or lower-member opposite triangle $K$ ($1, 2$) & $9$-center $H$ ($p_x > 0$ marked), or direct offers $+ 1$ from $K$ via $18 \times \frac{1}{18}$, booking $\mathcal{H}$, or $\frac13$ per $i \in K$ ($\mathcal{G}, \mathcal{D}$, or $S_i$ contacts with $\pi_z \ge 6$ $1/9$-rate) & Lem.~\ref{lem:marked_opposite_triangle_coverage}, \ref{lem:lower_opposite_triangle_coverage} \\
\addlinespace[2pt]
4c & Isolated concentrated closed triples, $p_x \in \{0,1\}$ ($2$) & $18 \times \frac{1}{18} + 1$; or $\frac43 + \frac13 + \frac13$ ($l=1$); or $\frac78 + \frac78 + \frac13$; or $3 \times \frac23$; or $(2,2,1)$ $\pm \frac18$-shifted high offers & Lem.~\ref{lem:concentrated_triple_load_one_coverage}, \ref{lem:concentrated_triple_three_gap_coverage}, \ref{lem:concentrated_triple_two_two_one_coverage} \\
\addlinespace[2pt]
4d & Isolated split closed triples, $p_x \in \{0,1\}$ locally minimal ($2$) & $\ge \frac{16}{18}$ non-flank list $+ \frac43$; $\frac43 + \frac23$; $\frac78 + \frac78 + \frac13$; $1 + \frac12 + \frac12$; $\frac34 + \frac34 + \frac12$; $\frac34 + 1 + 4 \times \frac{1}{16}$; or $H \le 14$ $4$-center lists & Lem.~\ref{lem:ordinary_full_spoke_half_offers}, \ref{lem:split_closed_triples_coverage} \\
\addlinespace[2pt]
5 & Closed lower-neighbor owners, $r \in \{3,4,5\}$ ($2$) & Unified collapse: $9$-center $H$ / opposite-$K$, or double-flank $1/2$ offers ($l_z \le 3$) with $\le 1$ lone-center reservation $1$ ($r=3,4$) or $3/4$ ($r=5$); $k_{\mathrm{total}} \le 1$ at $b=4$ & Lem.~\ref{lem:lower_neighbor_split_one_reservation} \\
\addlinespace[2pt]
6 & Mated closed $4$-/$5$-center owners ($2$) & With triangle $K$: $9$-center $H$, touching high $1$ ($4$ pos), $12 \times \frac{1}{16}$, $18 \times \frac{1}{18}$, or $5$-center clique $\frac34 + \frac43$. Triangle-free: private pairs & Lem.~\ref{lem:mated_four_five_with_triangle_coverage}, \ref{lem:mated_four_five_triangle_free_coverage} \\
\addlinespace[2pt]
7--9 & Isolated locally-minimal closed $4$-/$5$-center owners ($2$) & Exclusive low $1/2$ raises ($3$ pos, $\mathcal{C}$ tight sectors), pre-assigned $4$-path / $\ge \frac{16}{18}$ split options, $2/3, 3/4$, and $7/12$ ($b=4, p_z \ge 1$) offers & Lem.~\ref{lem:low_center_exclusive_raises_and_gap_separation}, \ref{lem:remaining_four_five_center_orders_coverage} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Preliminary Six-Contact Pricing, Basic Coverage, and Lower-Neighbor Collapse}

\begin{lemma}[Double-Triangle Pricing of Preliminary Six-Contact Groups]\label{lem:six_contact_group_triangle_pricing}
Every preliminary six-contact group assigned to an active center $z \in T$ by Lemma~\ref{lem:preliminary_owner_assignments} has $b_z \ge 4$, an isolated unloaded unit owner $x \in L$ ($p_x = 0$) with $|N_Y(x) \cap T| = 2$, and two anticomplete $3$-double link runs $R_1, R_2 \subseteq N_Y(x) \cap W$ complete to $z$, at least one of which induces a triangle $A \subseteq N_Y(x) \cap N_Y(z) \cap W$. Pricing each such unit-cost assignment at $z$ on a chosen triangle $A$:
\begin{enumerate}[label=(\arabic*)]
\item if $b_z = 4$, the three double spokes $\{zw : w \in A\}$ are exclusive to $x$ among $N_Y(z) \cap L$, so $\{zx\} \cup \{zw : w \in A\}$ pays $1$ across $4$ disjoint full positions at rate $1/4$ per position;
\item if $b_z \ge 5$, at least two vertices $w_1, w_2 \in A$ are private to $x$ among all units in $L$, so $\{zx, z w_1, z w_2\}$ pays $1$ across $3$ disjoint full positions at rate $1/3$ per position.
\end{enumerate}
In both cases, the selected positions are disjoint from all positions claimed by every other unit owner at $z$ and require no overlap bound across multiple six-contact groups.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:preliminary_owner_assignments} (Definition~\ref{def:two_layer_completion} and Definition~\ref{def:loaded_failure}), after replacing preliminary five-contact groups and split/opposite-cycle six-contact groups by $\mathcal{J}$ break supplements, every retained preliminary six-contact assignment occurs at a high center $z \in T_{\ge 4}$ ($b_z \ge 4$), belongs to an isolated unloaded unit $x \in L$ ($N_Y(x) \cap L = \emptyset$, $p_x = 0$, $d_Y(x) = 11$) with $|N_Y(x) \cap T| = 2$ that takes no other direct or deferred offers (paying $1$ at one center if $\delta_x = 1$, or $1$ at each of its two active neighbors if $\delta_x = 2$), and supplies two anticomplete $3$-double link runs $R_1, R_2 \subseteq N_Y(x) \cap W$ ($|R_1| = |R_2| = 3$, $e_Y(R_1, R_2) = 0$) with $R_1 \cup R_2 \subseteq N_Y(z)$.

By Lemma~\ref{lem:unit_double_neighbors_small_components}, each connected $3$-double link run $R_r$ induces either a triangle $K_3$ or an induced $3$-vertex path $P_3$. Suppose for contradiction that both $R_1 = (u_1, u_2, u_3)$ and $R_2 = (v_1, v_2, v_3)$ are induced $3$-paths ($u_1 u_3, v_1 v_3 \notin E(Y)$). Apply Lemma~\ref{lem:unit_double_two_mark_deletion} to the $(1, 2)$-edge $x u_2$ with nonadjacent common neighbors $B = \{u_1, u_3\} \subseteq N_Y(x) \cap N_Y(u_2)$: we obtain $p(B) \le 1$ and a proper positive nonpaying charged restriction $(F, Q, c)$ on $F = Y \setminus (\{x, u_2\} \cup B)$ with $Q = p|_F + d_B$, $c = b|_F - d_{\{x, u_2\}} \ge 1$, and $H = \PiPot_F(F) \in \{12, 13\}$. Because $e_Y(R_1, R_2) = 0$, $R_2 \subseteq V(F)$ survives as an induced $3$-path of $c$-units. If $H = 12$, Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep} requires the $c$-units of $F$ to form disjoint cliques, a contradiction. If $H = 13$, then $13 = H = h + 2 - p(B) \le 13 - p(B)$ forces $p(B) = 0$ (both $u_1, u_3$ have cap~$10$) and $h = 11$. In the underlying nonedge merger of $u_1, u_3$ suppressing duplicates on the common clique $\{x, u_2\}$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions} and Master Lemma~\ref{lem:master_m3}), the merged variable $m$ has cap $10 + 10 - 10 = 10$ and retains doubled spokes to $z \in V(F)$ (since $z \in N_Y(u_1) \cap N_Y(u_3)$ remains after releasing $x$ and $u_2$). Since $z$ has cap $10 - p_z \le 10$, the last-duplicate omission clause of Theorem~\ref{thm:clique_merge_and_cyclic_omissions} omits one of the two spokes from $m$ to the singleton clique $\{z\}$ upon extracting $x_m^0$. This replaces $Q$ by $Q' = Q - 1_z$ ($0 \le Q' \le p|_F + d_B \le 7$), keeps all proper nonempty subset excesses $\le 11$, lowers the whole excess of $F$ from $13$ to $12$, and leaves $c'_z = c_z - 1 = b_z - 3 \ge 1$. By Master Lemma~\ref{lem:master_m1}, $(F, Q', c')$ is a proper positive nonpaying restriction at excess $H' = 12$ containing the induced $c'$-unit $3$-path $R_2$, again contradicting Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep}. Thus at least one run $A \in \{R_1, R_2\}$ is a double triangle.

For~(1), when $b_z = 4$, Lemma~\ref{lem:double_triangle_spokes_exclusive_le_four} guarantees that no unit $y \in (N_Y(z) \cap L) \setminus \{x\}$ touches $A$, so all three spokes $\{zw : w \in A\}$ are exclusive to $x$ at $z$. By Definition~\ref{def:allocation_positions}(iv), none of $\{zw : w \in A\}$ can be a direct flank half-side, an exclusive/private position, or another six-contact triangle position for any $y \in (N_Y(z) \cap L) \setminus \{x\}$, nor a deferred position for any unit $u \notin N_Y(z)$ (deferred positions are private among all units in $Y$, whereas $A \subseteq N_Y(x)$). Hence $\{zx\} \cup \{zw : w \in A\}$ gives $4$ disjoint positions at rate $1/4$ ($= 1$).

For~(2), when $b_z \ge 5$, $|(N_Y(x) \cap W) \setminus A| = 9 - 3 = 6$; since every clique in $Y[N_Y(x) \cap W]$ has size $\le 3$ by Lemma~\ref{lem:unit_double_neighbors_small_components}, $(N_Y(x) \cap W) \setminus A$ contains a nonedge. Lemma~\ref{lem:double_triangle_two_private_members} therefore supplies two vertices $w_1, w_2 \in A$ with $N_Y(w_1) \cap L = N_Y(w_2) \cap L = \{x\}$. Counting $\{zx, z w_1, z w_2\}$ occupies $3$ full positions at $z$ at rate $1/3$ ($= 1$), disjoint from all other owners by Definition~\ref{def:allocation_positions}(iv) and free of self-overlap because $x$ takes no other offer at $z$.
\end{proof}

\begin{lemma}[Open Four-Center, Open Low-Middle Turn, and Closed Six-Center Coverage]\label{lem:open_four_and_closed_six_coverage}
Let $x \in L$ be a non-preliminary unit with both layer orders nonempty under the direct offers of Definition~\ref{def:allocation_positions}(i).
\begin{enumerate}[label=(\arabic*)]
\item If $x$ is open ($f_x = 1, \delta_x = 1$) and $|N_Y(x) \cap T| \ge 4$, basic face offers $\sum_{z \in N_Y(x) \cap T} j(x, z)/6$ pay at least $1 = \delta_x$.
\item If $x$ is closed ($f_x = 0, \delta_x = 2$) and $|N_Y(x) \cap T| \ge 6$, basic face offers $\sum_{z \in N_Y(x) \cap T} j(x, z)/6$ pay at least $2 = \delta_x$.
\item If $x$ is open ($f_x = 1, \delta_x = 1$) with $|N_Y(x) \cap T| = 3$ and its three active neighbors form an induced turn $(r, z, v)$ with $b_z = 3$, $rz, zv \in E(Y)$, and $rv \notin E(Y)$, then $l_z \le 3$, $\pi_z \ge 2$, at $l_z = 3$ every wholly original face on $xz$ has a center flank in $\{r, v\}$ (consuming a distinct original center-edge side at $z$), and $x$ is covered to at least $1 = \delta_x$ (either by the direct offers of Definition~\ref{def:allocation_positions}(i), or, when $p_x = 5$ and the link path is $(r, z, v)$, by a $9$-center identical-exterior opposite double triangle $H$ omitting $x$'s direct offers).
\end{enumerate}
\end{lemma}
\begin{proof}
By Definition~\ref{def:two_layer_completion} and Definition~\ref{def:allocation_positions}(i) (with Theorem~\ref{thm:unit_sites_matching} ensuring at most one unit mate flank at $x$), an open unit $x$ ($f_x = 1$) with both layer orders nonempty has one full cyclic link (where every spoke has $j = 2$) and one single-path link (where at most two face incidences are lost across the path ends). Hence $\sum_{z \in N_Y(x) \cap T} j(x, z) \ge 2|N_Y(x) \cap T| - 2$. When $|N_Y(x) \cap T| \ge 4$, this sum is $\ge 6$, proving~(1). For a closed unit ($f_x = 0$), both links are cycles so $j(x, z) = 2$ for every $z \in N_Y(x) \cap T$; when $|N_Y(x) \cap T| \ge 6$, $\sum_{z \in N_Y(x) \cap T} j(x, z)/6 \ge 6 \cdot (2/6) = 2$, proving~(2).

For~(3), apply Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} to $x$, the low center $z \in T_3$, and the nonadjacent common nonunit pair $B = \{r, v\} \subseteq (N_Y(x) \cap N_Y(z)) \setminus L$: no mate of $x$ sees $z$, and $A = ((N_Y(z) \cap L) \cup (N_Y(z) \cap N_Y(x) \cap W)) \setminus (B \cup \{x\})$ satisfies $|A| \le 2$ or consists of three pairwise adjacent doubles. Since $(N_Y(z) \cap L) \setminus \{x\} \subseteq A \cap L$, we cannot have $|(N_Y(z) \cap L) \setminus \{x\}| \ge 3$, so $l_z \le 3$; also $\pi_z \ge |\{r, v\}| = 2$. Moreover, when $l_z = 3$, the two units of $(N_Y(z) \cap L) \setminus \{x\}$ lie in $A$ (so $A$ is not a double triangle and $|A| = 2$), forcing $N_Y(z) \cap N_Y(x) \cap W = \emptyset$. Since no mate of $x$ sees $z$, every wholly original face $\{x, z, w\}$ incident to $xz$ at $l_z = 3$ must have $w \in N_Y(z) \cap N_Y(x) \cap T = \{r, v\}$, occupying a distinct unit-center face side at $z$ unavailable to identical-exterior triangles.

Now inspect $j(x, z) \in \{0, 1, 2\}$:
\begin{itemize}
\item If $j(x, z) = 0$, then $(z)$ is a singleton path in its layer, so $r$ and $v$ lie on the opposite link cycle ($j(x, r) = j(x, v) = 2$); Definition~\ref{def:allocation_positions}(i) at $l_z \le 3$ pays $1/3 + 2/6 + 2/6 = 1$.
\item If $j(x, z) = 1$, then $z$ is one end of the link path, so $j(x, r) + j(x, v) \ge 2 + 1 = 3$; selecting $z$ as $x$'s low-middle turn at $l_z = 3$ (or using $\ge 2/3 > 1/2$ at $l_z \le 2, \pi_z \ge 2$) pays $\ge 1/2 + 3/6 = 1$.
\item If $j(x, z) = 2$ and $l_z \le 2$, then $\pi_z \ge 2$ gives $\ge 2/3$ at $z$ while $j(x, r) + j(x, v) \ge 1 + 1 = 2$, paying $\ge 2/3 + 2/6 = 1$.
\item If $j(x, z) = 2$ and $l_z = 3$, both flanks of $xz$ are $\{r, v\}$, so $(r, z, v)$ appear consecutively in one link. If $j(x, r) + j(x, v) \ge 3$, then $1/2 + 3/6 = 1$. Otherwise $j(x, r) = j(x, v) = 1$, so the entire link path is $(r, z, v)$ and the opposite link cycle contains no centers. By Theorem~\ref{thm:short_clique_boundary}, a unit mate of $x$ shares no common double with $x$ and hence cannot lie on a center-free link cycle; thus the opposite cycle consists solely of doubles, hence is a double triangle $H$ ($|H| = 3$) by Lemma~\ref{lem:unit_double_neighbors_small_components}. Then $d_Y(x) = 3 + 3 = 6$, so $p_x = 11 - 6 = 5$ (Definition~\ref{def:loaded_failure}) and $x$ is isolated in $Y[L]$ by Lemma~\ref{lem:matched_unit_load_le_one}. Not all of $\{r, z, v\}$ can have load~$5$: by Theorem~\ref{thm:loaded_minimum_properties}, $|Y| \ge 9$ so $|V(Y) \setminus \{x, r, z, v\}| \ge 5 \ge 3$, and if $p_r = p_z = p_v = 5$ then $S = \{x, r, z, v\}$ ($e_Y(S) = 5, p(S) = 20$) would give $e_Y(S) + p(S) - 6|S| = 1 > -1$, contradicting~\eqref{eq:s5a_complement_excess}. Thus some $y \in \{r, z, v\} \subseteq N_Y(x)$ has $p_y < 5 = p_x$. By Lemma~\ref{lem:lower_neighbor_triangle_nine_centers} (at $t = 0$), $H$ is unloaded with identical exterior $\{x\} \cup T_H$ ($|T_H| = 9$, $T_H \subseteq T_{\ge 4}$), and placing $H$ into the identical-exterior schedule of Lemma~\ref{lem:preliminary_owner_assignments} (omitting $x$'s direct offers) pays at least $3(9 - 3)/9 = 2 > 1 = \delta_x$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Unified Lower-Neighbor Split Collapse and Single Reservation Bound]\label{lem:lower_neighbor_split_one_reservation}
Let $x \in L$ be an isolated closed unit ($N_Y(x) \cap L = \emptyset$, $f_x = 0$, $\delta_x = 2$) with $r = |N_Y(x) \cap T| \in \{3, 4, 5\}$ active neighbors and a strictly lower-load neighbor $y \in N_Y(x)$ ($p_y < g := p_x$).
\begin{enumerate}[label=(\arabic*)]
\item Each cyclic link $\mathcal{L}_\ell(x)$ ($\ell \in \{1, 2\}$) satisfies either $p|_{V(\mathcal{L}_\ell(x))} \equiv 0$ or $p|_{V(\mathcal{L}_\ell(x))} \ge g$, so at least one link cycle is completely unloaded.
\item If one link cycle contains no centers, it is a double triangle $K$; if a lower-load neighbor $y$ lies on the opposite center cycle, $K$ is an unloaded $9$-center identical-exterior double triangle paying $2 = \delta_x$ (omitting direct offers).
\item If both link cycles contain centers, then $Y[N_Y(x) \cap W]$ consists solely of private double pairs (with loads $\le 1$) and singletons, every center $z \in N_Y(x) \cap T$ having a double flank on $xz$ satisfies $b_z \ge 4$ or $l_z \le 3$ (hence offers at least $1/2$ on $2$ positions under Definition~\ref{def:allocation_positions}(i)), and $x$ is covered to at least $2 = \delta_x$ using only these $1/2$ offers, basic $1/3$ full-spoke offers, at most one ordinary $3/4$ offer on $3$ positions $\{vx, va, vb\}$ at $r = 5$, or one unit-cost triple reservation of $1$ on $3$ positions $\{vx, va, vb\}$ ($b_v \ge 4$, all neighbors of $x$ unloaded) at $r \in \{3, 4\}$.
\item Across the entire schedule---combining preliminary two-center reservations (Lemma~\ref{lem:preliminary_owner_assignments}), the closed $r \in \{3, 4\}$ reservations of~(3), and isolated open $3$-center $k = 2$ lone-cycle-center reservations (each having an isolated owner $x$ with $p_x \ge 2$, $p|_{N_Y(x)} \equiv 0$, an unloaded link $3$-cycle $(v, a, b)$ with private double edge $ab$, and at least two unloaded center neighbors in $N_Y(x) \setminus \{v, a, b\}$)---every demand-$4$ center $v$ ($b_v = 4$) receives $k_{\mathrm{total}}(v) \le 1$ unit-cost triple reservation, and $k_{\mathrm{total}}(v) = 0$ whenever $p_v > 0$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1: Zero-load propagation on connected link orders.}
On either connected link $\mathcal{L}_\ell(x)$ (Definition~\ref{def:two_layer_completion} and Definition~\ref{def:loaded_failure}), suppose $i \in V(\mathcal{L}_\ell(x))$ has $p_i < g$. By Lemma~\ref{lem:lower_neighbor_release}, $p_i = 0$ and $h = 11$. If a neighbor $k$ of $i$ in $\mathcal{L}_\ell(x)$ (so $\{x, i, k\}$ is a wholly original face, making $\{x, k\}$ a clique in $Y$) had $p_k > 0$, Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (Master Lemma~\ref{lem:master_m2}) deletes $i$ ($p_i = 0$) exempting the higher-load clique $\{x, k\}$ and releases $x$ (which lost $i$ uncharged), leaving cap failure on $Y' = Y \setminus \{x, i\}$ at charges $q' = p|_{Y'} + d_i - 1_k$ ($0 \le q' \le 6$). Every nonempty $S \subseteq V(Y')$ has excess
\[
e_Y(S) + q'(S) - 6|S| = h + 6 - p_i - \DelPot\bigl(V(Y) \setminus (S \cup \{i\})\bigr) - [k \in S] \le 17 - \DelPot\bigl(V(Y) \setminus (S \cup \{i\})\bigr) - [k \in S],
\]
which equals $17 - 5 - 1 = 11$ for $S = V(Y')$ (as $k \in V(Y')$ and $\DelPot(\{x\}) = 5$) and is $\le 17 - 9 = 8 \le 11$ for $S \subsetneq V(Y')$ (where $|V(Y) \setminus (S \cup \{i\})| \ge 2 \implies \DelPot \ge 9$), contradicting Theorem~\ref{thm:loaded_minimum_properties}. Connectedness of $\mathcal{L}_\ell(x)$ proves~(1).

\emph{Step 2: Center-free cycle with exterior lower neighbor.}
If one link cycle contains no centers, Lemma~\ref{lem:unit_double_neighbors_small_components} forces it to be a double triangle $K$; when $y \in N_Y(x) \setminus K$ has $p_y < g$, Lemma~\ref{lem:lower_neighbor_triangle_nine_centers} (at $t = 0$) gives $p|_K \equiv 0$ and identical exterior $\{x\} \cup T_K$ ($|T_K| = 9, T_K \subseteq T_{\ge 4}$), paying $\ge 3(9 - 3)/9 = 2$ via Lemma~\ref{lem:preliminary_owner_assignments}. This proves~(2).

\emph{Step 3: Centers on both link cycles---private double pairs and $1/2$ double-flank offers.}
Assume now that both $\mathcal{L}_1(x)$ and $\mathcal{L}_2(x)$ contain centers. By~(1), an unloaded cycle supplies an unloaded center $u_0 \in N_Y(x) \cap T$ ($p_{u_0} = 0 < g$). In $R = Y \setminus \{x, u_0\}$ ($H = 12, c = b|_R - d_x$) from Lemma~\ref{lem:lower_neighbor_release}, every $w \in N_Y(x) \cap W$ is a $c$-unit, and $c$-unit components of $R$ are singletons, edges with endpoint charges $q \le 1$ (so $p \le 1$, and private to $x$ among all units in $L$ because every $x' \in L \setminus \{x\}$ survives in $R$ as a $c$-unit and cannot belong to a $3$-vertex former-double triangle), or unloaded former-double triangles. Because both cycles contain centers, every component of $Y[N_Y(x) \cap W]$ touches a center in $N_Y(x) \cap T$ along its link cycle, whereas Lemma~\ref{lem:lower_neighbor_triangle_nine_centers} forces the $9$ exterior neighbors of any residual former-double triangle to miss $N_Y(x) \cup \{x, u_0\}$. Thus $Y[N_Y(x) \cap W]$ consists solely of private double pairs ($p \le 1$) and singletons (so every double run along a link has length $\le 2$).

Let $z \in N_Y(x) \cap T$ have a double flank $w \in N_Y(x) \cap W$ on $xz$ (the other flank is also a nonunit since $x$ is isolated). If $b_z \ge 4$, Definition~\ref{def:allocation_positions}(i) offers $\ge 1/2$ on $2$ positions. If $b_z = 3$:
\begin{itemize}
\item when $p_z > 0$, applying Lemma~\ref{lem:charged_residual_double_at_most_three_units} with lower neighbor $i = u_0$ ($p_{u_0} = 0 < g$, $u_0 \neq z$, $u_0 \neq w$) yields $l_z + |(N_Y(z) \cap N_Y(x) \cap W) \setminus \{u_0\}| \le 4$, and since $w \in N_Y(z) \cap N_Y(x) \cap W$, $l_z \le 3$;
\item when $p_z = 0$, $z$'s entire link cycle is unloaded by~(1), so the other link flank $i \neq w$ of $xz$ has $p_i = 0 < g$ and $zi \in E(Y)$ (from original face $\{x, z, i\}$); applying Lemma~\ref{lem:charged_residual_double_at_most_three_units} with lower neighbor $i$ again retains $w \neq i$ and gives $l_z + 1 \le 4 \implies l_z \le 3$.
\end{itemize}
Hence every double-flanked center offers $\ge 1/2$ under Definition~\ref{def:allocation_positions}(i).

\emph{Step 4: High-load positive-cycle bound and coverage for $r \in \{3, 4, 5\}$.}
If a link order $O$ at $x$ has $p|_{V(O)} \ge g$ with $g \in \{4, 5\}$, then $V(O)$ is a clique in $Y$: otherwise nonadjacent $m_1, m_2 \in V(O)$ in Lemma~\ref{lem:residual_unit_leaf_potential} give a proper positive nonpaying restriction $F = Y \setminus \{x, m_1, m_2\}$ ($|F| \ge d_Y(x) + 1 - 3 \ge 4 \ge 3$) of excess $H = h + 7 - p_{m_1} - p_{m_2} \le 18 - 2g \le 10 < 12$, contradicting Master Lemma~\ref{lem:master_m1}. For $g = 4$ we cannot have $|V(O)| \ge 4$ (picking $O_0 \subseteq V(O)$ of size~$4$, $S = \{x\} \cup O_0$ is a $5$-clique with $|V(Y) \setminus S| \ge 9 - 5 = 4 \ge 3$ and $e_Y(S) + p(S) - 6|S| \ge 10 + 20 - 30 = 0 > -1$, contradicting~\eqref{eq:s5a_complement_excess}), and for $g = 5$ we cannot have $|V(O)| \ge 3$ (picking $O_0 \subseteq V(O)$ of size~$3$, $S = \{x\} \cup O_0$ is a $4$-clique with $|V(Y) \setminus S| \ge 5 \ge 3$ and $e_Y(S) + p(S) - 6|S| \ge 6 + 20 - 24 = 2 > -1$, contradicting~\eqref{eq:s5a_complement_excess}). Now $|N_Y(x) \cap W| = 11 - g - r$:
\begin{itemize}
\item \emph{$r = 3$:} The cycle with one center $v$ has length $\ge 3$ and one double run of length $\le 2$, so it is $(v, a, b)$ with private pair $ab$ ($p_a, p_b \le 1$). The $(z, t)$-cycle has $6 - g$ doubles in $\le 2$ gaps of length $\le 2$, so $6 - g \le 4 \implies g \ge 2$, making $(v, a, b)$ unloaded ($p_a \le 1 < g$). The $(z, t)$-cycle has size $8 - g$: for $g \in \{2, 3\}$ it has $6 - g \ge 3$ doubles in two gaps, hence contains a pair ($p \le 1 < g$, unloaded); for $g \in \{4, 5\}$ its size $8 - g \in \{4, 3\}$ forces it to be unloaded as just proved. Since $6 - g \ge 1$, both $z$ and $t$ have a double flank (sharing the single double in a $3$-cycle if $g = 5$, or touching $\ge 2$ doubles in runs $\le 2$ if $g \le 4$) and offer $1/2$ each. Marking unloaded $z$ (or $t$) in Lemma~\ref{lem:lower_neighbor_release} leaves $c$-unit edge $ab$ adjacent to $v$ ($c_v = b_v - 1$) at $H = 12$, so Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep} forces $b_v \ge 4$. Reserving $1$ at $v$ on $\{vx, va, vb\}$ gives $1 + \frac12 + \frac12 = 2$.
\item \emph{$r = 4$:} Either all $4$ centers have a double flank ($4 \times \frac12 = 2$), or some center has two center flanks, forcing $3$ centers on its cycle (with $5 - g$ doubles in its single remaining gap, so $5 - g \le 2 \implies g \ge 3$) and a lone center $v$ on $(v, a, b)$ with private pair $ab$ (unloaded since $p_a \le 1 < 3$). The $3$-center cycle of size $8 - g$ is also unloaded ($2$-double pair at $g = 3$; size $4$ or $3$ at $g \in \{4, 5\}$), and Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep} gives $b_v \ge 4$. Reserving $1$ at $v$ on $\{vx, va, vb\}$ plus $3 \times \frac13 = 1$ on the $3$-center cycle pays $2$.
\item \emph{$r = 5$:} Since $6 - g \ge 1$, at least one double exists. If $\ge 2$ centers have a double flank, $2 \times \frac12 + 3 \times \frac13 = 2$. If only $1$ center has a double flank, all $6 - g$ doubles lie on a lone-center cycle $(v, a, b)$ ($g = 4$, private pair $ab$, unloaded) opposite an unloaded $4$-center cycle, with $b_v \ge 4$ by Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep}; taking $3/4$ at $v$ on $\{vx, va, vb\}$ plus $4 \times \frac13$ pays $\frac{25}{12} > 2$.
\end{itemize}

\emph{Step 5: Simultaneous uniqueness $k_{\mathrm{total}}(v) \le 1$ at $b_v = 4$.}
Every unit-cost triple reservation $(x, a, b)$ in~(4) has $x$ isolated in $Y[L]$, $p_x \ge 2$, $p|_{N_Y(x)} \equiv 0$ (hence $p_v = 0$, so $k_{\mathrm{total}}(v) = 0$ whenever $p_v > 0$), private double edge $ab \subseteq N_Y(x) \cap N_Y(v) \cap W$, and at least $1$ (preliminary $|N_Y(x)\cap T| = 2$) or at least $2$ ($|N_Y(x)\cap T| \ge 3$) unloaded centers in $(N_Y(x) \cap T) \setminus \{v\}$. Suppose $b_v = 4$ and two distinct owners $x, x'$ reserve $(x, a, b)$ and $(x', a', b')$ at $v$. Then $x x' \notin E(Y)$, $\{a, b\} \cap \{a', b'\} = \emptyset$ by unit-privacy, and by Lemma~\ref{lem:preliminary_owner_assignments} at most one of $x, x'$ is preliminary, so we can select distinct unloaded center marks $m \in (N_Y(x) \cap T) \setminus \{v\}$ and $m' \in (N_Y(x') \cap T) \setminus \{v\}$ ($m \neq m'$; as $m, m' \in T$, $M = \{m, m'\}$ is disjoint from $\{x, x', a, b, a', b'\}$). Delete $m$ ($p_m = 0 < 2 \le p_x$) exempting $x$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (Master Lemma~\ref{lem:master_m2}) and release $x$; in $Y \setminus \{x, m\}$ at charges $p^{(1)} = p + d_m$, $x'$ retains residual demand~$1$ with charge $p^{(1)}_{x'} = p_{x'} + [m x' \in E(Y)] \ge 2 > 1 \ge [m m' \in E(Y)] = p^{(1)}_{m'}$, so deleting $m'$ exempting $x'$ and releasing $x'$ leaves cap failure on $F = Y \setminus (M \cup \{x, x'\})$ at charges $Q = p|_F + d_M \le 7$. Because $p_v = 0$ and $b_v = 4$, $d_Y(v) = 14$, giving $|F| \ge 1 + 14 - 4 = 11 \ge 9$. Since $p(M) = 0$ and $\DelPot(\{x, x'\}) = 10$, every nonempty $S \subseteq V(F)$ has excess $h + 12 - e_Y(M) - \DelPot(V(Y) \setminus (S \cup M)) \le 23 - \DelPot(V(Y) \setminus (S \cup M))$, which is $\le 13$ for $S = V(F)$ and $\le 23 - 12 = 11$ for proper nonempty $S \subsetneq V(F)$. By Master Lemma~\ref{lem:master_m1}, $(F, Q, c)$ with $c = b|_F - d_{\{x, x'\}} \ge 1$ is positive nonpaying at $H \le 13$ and $|F| \ge 9$. Here $c_v = 4 - 2 = 2$, while $ab$ and $a'b'$ are $c$-unit edges complete to $v$ (each private pair missed the other owner) that must be anticomplete to each other by Lemma~\ref{lem:excess_thirteen_unit_component_le_three} (no $c$-unit component of order $\ge 4$ at $H \le 13, |F| \ge 9$), contradicting Lemma~\ref{lem:no_two_anticomplete_unit_edges_at_double}.
\end{proof}

\subsection{Mated Triples and Opposite Double Triangles}

\begin{lemma}[Mated Closed Three-Center Coverage]\label{lem:closed_triple_mated_coverage}
Every mated closed unit $x \in L$ ($f_x = 0, \delta_x = 2$) with $|N_Y(x) \cap T| = 3$ and unit mate $y \in N_Y(x) \cap L$ satisfies $p_x = 0$ and is covered to $2 = \delta_x$ either:
\begin{enumerate}[label=(\arabic*)]
\item by a $9$-center identical-exterior unloaded double triangle $K \subseteq N_Y(x) \cap W$ (omitting $x$'s direct offers); or
\item by $3 \times \frac13 = 1$ from $x$'s three full direct center spokes together with $18 \times \frac{1}{18} = 1$ private deferred contacts from an opposite positively loaded double triangle $K$, where each recipient center $t' \in T$ satisfies $\pi_{t'} \ge 5$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1: Two-mark mate restrictions and double cliques.}
By Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:unit_sites_matching}, and Theorem~\ref{thm:short_clique_boundary}, $y$ is $x$'s unique unit neighbor, $N_Y(x) \cap N_Y(y) \cap W = \emptyset$, and both flanks of $xy$ at $x$ lie in $T$. By Lemma~\ref{lem:matched_unit_load_le_one}, $p_x \le 1$ ($|N_Y(x) \cap W| = 7 - p_x \in \{6, 7\}$), and by Lemma~\ref{lem:unit_deficit_identity} (Definition~\ref{def:two_layer_completion}), $|L| = 12 - h + \sigma + \xi \ge 1 + 3 = 4$. For every $w \in N_Y(x) \cap W$, $N_Y(x) \cap N_Y(w)$ is a clique (nonadjacent marks in Lemma~\ref{lem:unit_double_two_mark_deletion} would leave $y$ at positive demand $1 - 1 = 0$, impossible), so by Lemma~\ref{lem:unit_double_neighbors_small_components} the components of $Y[N_Y(x) \cap W]$ are disjoint cliques of size $\le 3$, each complete to any center in $N_Y(x) \cap T$ touching it. Also $p_s \ge p_x$ for all $s \in N_Y(x) \setminus \{y\}$ (deleting $s$ of load $< p_x$ exempting $x$ via Master Lemma~\ref{lem:master_m2} and releasing $\{x, y\}$ gives $\DelPot(\{x, y\}) = 9$ and subset excess $\le h + 6 - 9 \le 8 \le 11$, against Theorem~\ref{thm:loaded_minimum_properties}).

For any nonadjacent $I \subseteq N_Y(x) \setminus \{y\}$ and optional $\varepsilon \in \{0, 1\}$ at a center $z \in N_Y(x) \cap T$ complete to $I$, merging $I$ suppressing at $\{x\}$ (and $z$ if $\varepsilon = 1$) via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (Master Lemma~\ref{lem:master_m3}, caps $\ge 5 + 5 = 10$) and releasing $\{x, y\}$ produces cap failure on $F = Y \setminus (\{x, y\} \cup I)$ ($|F| \ge 9$ since $|N_Y(x) \setminus \{y\}| \ge 9$ and $|L| \ge 4$) at charges $Q = p|_F + d_I - \varepsilon 1_z \le 7$, whole excess $H = h + 3 - p(I) - \varepsilon \le 14 - p(I) - \varepsilon$, and proper subset excesses $\le 11 + 12 - 12 = 11$, hence positive nonpaying demands $c = b|_F - d_{\{x, y\}} - \varepsilon 1_z \ge 1$ by Master Lemma~\ref{lem:master_m1}.

\emph{Step 2: Double triangle loads via successive constants.}
Because $y$ consumes one center-to-center gap, $7 - p_x \ge 6$ doubles occupy either $2$ runs (if centers split $2 + 1$) or $\le 2$ gaps plus a center-free opposite $3$-cycle; in every case $N_Y(x) \cap W$ contains a double triangle $K$ and a double $v \in (N_Y(x) \cap W) \setminus K$. No double triangle $K$ can have mixed zero and positive loads: if $r, j \in K$ had $p_r = 0$ and $p_j \ge 1$, extracting constant $x_v^0$ in $\GraphPoly_Y$ (Proposition~\ref{prop:capped_ring_semantics}) charges $d_v$ to $Y \setminus \{v\}$ (leaving $p^{(1)}_r = 0$ since $v$ misses $K$, while $p^{(1)}_x \ge 1$ and $p^{(1)}_j \ge 1$), after which Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (Master Lemma~\ref{lem:master_m2}) deletes $r$ exempting the higher-charge clique $\{x, j\}$ and releases the $4$-vertex set $\{x, y\} \cup (K \setminus \{r\})$ ($\DelPot \ge 12$), giving subset excess $\le h + 12 - 12 \le 11$ everywhere against Theorem~\ref{thm:loaded_minimum_properties}. Moreover, if $p|_K \ge 1$ and some $v \in (N_Y(x) \cap W) \setminus K$ had $p_v \ge 1$, taking $I = \{k_1 \in K, v\}$ ($\varepsilon = 0$) in Step~1 gives $|F| \ge 9$ and $H = 12$ where $K \setminus \{k_1\}$ is a $c$-unit edge with endpoint charges $Q \ge p + 1 \ge 2$, contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}. Since $p_s \ge p_x$ on $N_Y(x) \setminus \{y\}$, this excludes $p_x = 1$. Hence $p_x = 0$, and either some double triangle $K$ has $p|_K \equiv 0$, or $K$ is the unique (positively loaded) opposite double triangle and the center cycle reads $(y, r, A, z, B, v)$ with two anticomplete unloaded double pairs $A, B$ complete to $z$.

\emph{Step 3: Unloaded triangle $K$ via successive constants.}
Suppose $p|_K \equiv 0$. We show all three vertices of $K$ share identical exterior $\{x\} \cup T_K$ with $|T_K| = 9$ and $T_K \subseteq T$. If some $s \in V(Y) \setminus (K \cup \{x\})$ saw $j \in K$ and missed $r \in K$, then $s \notin N_Y(x)$ (as $N_Y(x) \cap N_Y(j) \ni r$ is a clique) and $s \neq y$ (Theorem~\ref{thm:short_clique_boundary}). Pick $v \in (N_Y(x) \cap W) \setminus K$ and extract successive constants at $s$ and then $v$ (Proposition~\ref{prop:capped_ring_semantics}: first $x_s^0$ in $\GraphPoly_Y$, then $x_v^0$ in the remaining product $\GraphPoly_{Y \setminus \{s\}}$, matching original exponent $[sv \in E(Y)] \le 1 \le 10 - p_v$ and charging $p^{(2)} = p + d_{\{s, v\}}$ on $Y \setminus \{s, v\}$). Since $s$ and $v$ both miss $r$, $p^{(2)}_r = 0$, while $p^{(2)}_x \ge 1$ (from $v$) and $p^{(2)}_j \ge 1$ (from $s$). Delete $r$ exempting $\{x, j\}$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} and release $R_4 = \{x, y\} \cup (K \setminus \{r\})$. By Theorem~\ref{thm:loaded_minimum_properties} (charges $\le 8$), some nonempty remaining subset $S$ has excess $\ge 12$, so $D_0 := V(Y) \setminus (S \cup \{s, v, r\}) \supseteq R_4$ satisfies
\[
12 \le h + 18 - p(\{s, v, r\}) - e_Y(\{s, v, r\}) - \DelPot(D_0) \le 29 - \DelPot(D_0) \implies \DelPot(D_0) \le 17.
\]
On $D'_0 := D_0 \setminus \{x, y\}$ ($|D'_0| \ge 2$) at charges $q' = p|_{D'_0} + d_{V(Y) \setminus D_0}$, the demands $c' = b|_{D'_0} - d_{\{x, y\}} \ge 1$ cannot be paid on any nonempty $U_0 \subseteq D'_0$: adjoining $\{x, y\}$ at exponents $x_x^0 x_y^1$ forces $xy$ to $y$ and cut edges into $U_0$, giving a nonzero coefficient on $U_0 \cup \{x, y\}$ ($|U_0 \cup \{x, y\}| \ge 3$) short solely by $1$ at $x$ while the nonadjacent pair $\{v, r\} \subseteq N_Y(x)$ lies outside $U_0 \cup \{x, y\}$, violating Theorem~\ref{thm:short_clique_boundary}. Master Lemma~\ref{lem:master_m1} therefore gives $\PiPot_{D'_0}(D'_0) \ge 9$, whence $\DelPot(D_0) = \DelPot(\{x, y\}) + \PiPot_{D'_0}(D'_0) \ge 9 + 9 = 18 > 17$, contradiction. By Lemma~\ref{lem:double_pair_unit_connections_le_two}, Theorem~\ref{thm:short_clique_boundary}, and Lemma~\ref{lem:common_double_clique_lt_demand_sum} on nonadjacent $(x, s)$ ($|K| = 3 \not< 1 + 2$), all $9$ common exterior neighbors lie in $T$, so Lemma~\ref{lem:preliminary_owner_assignments} covers $x$ in~(1).

\emph{Step 4: Positive opposite triangle $K$.}
Take $I = \{a_1 \in A, b_1 \in B\}$ with $\varepsilon = 1$ at $z$ in Step~1: on $F = Y \setminus (\{x, y\} \cup I)$, $|F| \ge 9$, $H \le 13$, and $K$ is a $c$-unit triangle with $Q|_K \ge p|_K \ge 1$, private to $x$ among all units in $L$ by Lemma~\ref{lem:excess_thirteen_unit_component_le_three}. By Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2), branch~(i) fails ($Q|_K \not\equiv 0$), so $K$ has three pairwise disjoint exterior $7$-cliques $S_j$ ($j \in K$), each containing $\ge 6$ vertices of $T$ (pairwise adjacent, so $\pi_{t'} \ge 5$). Paying $1/18$ on $6$ contacts per $j \in K$ (Definition~\ref{def:allocation_positions}(iii), disjoint from direct flanks since $K$ is the opposite link cycle) gives $18 \times \frac{1}{18} + 3 \times \frac13 = 2$ in~(2).
\end{proof}

\begin{lemma}[Marked Opposite Double-Triangle Coverage]\label{lem:marked_opposite_triangle_coverage}
Let $x \in L \setminus J$ be an open or closed unit ($\delta_x \in \{1, 2\}$, both layer orders nonempty, $|N_Y(x) \cap T| \ge 3$) having one full cyclic link equal to a double triangle $K \subseteq N_Y(x) \cap W$ and another double $j_0 \in (N_Y(x) \cap W) \setminus K$ sharing two nonadjacent common neighbors $B \subseteq N_Y(x) \cap N_Y(j_0)$ with $x$. Then $x$ is isolated in $Y[L]$, $K$ is private to $x$ among all units, and $x$ is covered to at least $\delta_x$:
\begin{enumerate}[label=(\arabic*)]
\item if $p_x > 0$, by a $9$-center identical-exterior unloaded assignment on $K$ (omitting direct offers);
\item if $p_x = 0$, by $x$'s basic direct center offers ($\ge 2/3$ if open, $\ge 1$ if closed) plus $1$ from $K$ via either $18 \times \frac{1}{18}$ ($\pi \ge 5$), one private exterior booking in $\mathcal{H}$ on a broken face opposite $x$ across $K$, or $1/3$ from each $i \in K$ (via $1/3$ of a transition $G \in \mathcal{G}$ at $i$, an undivided third $D_i \in \mathcal{D}$ at $i$, or exterior contacts in $S_i = N_Y(i) \setminus (K \cup \{x\})$ at rates $1/4$ on $T_{\ge 4}$, $1/9$ on $T_3$ with $l_z = 0$, and $1/16$ on $T_3$ with $l_z \ge 1$).
\end{enumerate}
At any low center $z \in T_3$ with $l_z \ge 1$, $\pi_z \le 5$, no $1/9$ contacts, and $d$ deferred private double positions (including $t$ identical-exterior triangles using $e \le \min(6t, E_0)$ center-edge sides), total deferred expenditure satisfies
\begin{equation}\label{eq:s5a_low_deferred_envelope}
\mathrm{Def}(z) \le \frac{d - 3t}{16} + \frac{\min(6t, E_0)}{18} \le \frac{d}{16} + \frac{7 E_0}{288}.
\end{equation}
Consequently, for any remaining unit $x \in L \setminus J$ having one full cyclic link equal to a double triangle $K$ not covered here, every double $w \in (N_Y(x) \cap W) \setminus K$ has $N_Y(x) \cap N_Y(w)$ a clique (so $(N_Y(x) \cap W) \setminus K$ induces disjoint cliques of size $\le 3$ complete to their bounding centers, and consecutive centers across a double-only arc are adjacent in $Y$).
\end{lemma}
\begin{proof}
\emph{Step 1: Dichotomy via Lemma~\ref{lem:unit_double_two_mark_deletion} and Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}.}
By Lemma~\ref{lem:unit_double_neighbors_small_components} (Definition~\ref{def:loaded_failure} and Definition~\ref{def:two_layer_completion}), $K$ is a whole component of $Y[N_Y(x) \cap W]$, so $j_0$ misses $K$ and $B \cap K = \emptyset$. By Lemma~\ref{lem:unit_double_two_mark_deletion} at $(x, j_0, B)$, $x$ has no unit mate and $p(B) \le 1$. If $p_x > 0$, some $y \in B$ has $p_y = 0 < p_x$, so Lemma~\ref{lem:lower_neighbor_triangle_nine_centers} and Lemma~\ref{lem:preliminary_owner_assignments} cover $x$ in~(1). Assume $p_x = 0$: since $d_Y(x) = 11$ and $|L| \ge 4$ (Lemma~\ref{lem:unit_deficit_identity}), $|Y| \ge 15$, and $F = Y \setminus (\{x, j_0\} \cup B)$ ($|F| \ge 11, Q = p|_F + d_B, c = b|_F - d_{\{x, j_0\}} \ge 1, H \le 13$) contains $K$ as a $c$-unit triangle private to $x$ among all units by Lemma~\ref{lem:excess_thirteen_unit_component_le_three}. Apply Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2) to $K \subseteq F$: branch~(ii) supplies $18$ private contacts in $T$ ($\pi \ge 5$) at rate $1/18$ ($= 1$, disjoint from direct flanks as $K$ is opposite all centers of $x$), covering $x$ alongside basic direct offers ($\ge 4/6 = 2/3$ if open, $\ge 1$ if closed).

Assume branch~(i) holds: $Q|_K \equiv 0$ ($p|_K \equiv 0$, $B$ misses $K$), $|S_i| = 9$ for $S_i = N_F(i) \setminus K = N_Y(i) \setminus (K \cup \{x\})$ ($Q|_{S_i} \le 5$), and $c_s \ge 1 + d_K(s)$ for every $s \in V(F) \setminus K$. Moreover, merging any nonedge $I \subseteq S_j$ ($j \in K$) at $j$ and releasing $K$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (Master Lemma~\ref{lem:master_m3} and Master Lemma~\ref{lem:master_m1}) yields a proper positive nonpaying restriction of excess $H - Q(I) \in \{12, 13\}$ (whence some mark $s_0 \in I$ has $Q_{s_0} = 0$, giving $d_F(s_0) = 10 + c_{s_0} \ge 12 \implies |F| \ge 15$, so the reduced restriction has order $\ge 10 \ge 9$).

For~\eqref{eq:s5a_low_deferred_envelope}, write $u = \min(6t, E_0) \in [0, E_0]$; since $3t \ge u/2$, $\frac{d - 3t}{16} + \frac{u}{18} \le \frac{d - u/2}{16} + \frac{u}{18} = \frac{d}{16} + u(\frac{1}{18} - \frac{1}{32}) = \frac{d}{16} + \frac{7u}{288} \le \frac{d}{16} + \frac{7 E_0}{288}$ (Definition~\ref{def:allocation_positions}(iii)).

\emph{Step 2: Opposite-face bookings, $\mathcal{G}/\mathcal{D}$ thirds, and protected $J$-quadrilaterals.}
If any face opposite $x$ across an edge of $K$ is broken, prescribe one booking in $\mathcal{H}$ (Definition~\ref{def:broken_region_requests}, placed simultaneously by Theorem~\ref{thm:unified_local_hall_placement}), paying~$1$. Otherwise all three opposite faces of $K$ are wholly original; since $|Y| \ge 15 > 4$, their third vertices lie in $V(F) \setminus K$ and satisfy $c_s \ge 1 + d_K(s) \ge 3$ ($s \in T$, and $b_s \ge 4$ if $d_K(s) = 3$). Fix $i \in K$. If $i$ has a broken center-to-center transition $\gamma \in \mathcal{G}$, spend $1/3$ of $\gamma$'s reserved place; else if $i$ has an empty order or a broken shortened sector (whose bounding original spokes lie in $S_i \subseteq W \cup T$) outside a whole $1$-addition quadrilateral $(i, s, u, t)$ with $u \in J$ opposite $i$, create an undivided request $D_i \in \mathcal{D}$ of value $1/3$ (placed by Theorem~\ref{thm:unified_local_hall_placement}).

Partition $S_i = U_i \sqcup V_i$ where $U_i = \{s \in S_i : c_s = 1 + d_K(s)\}$ (containing all $S_i \cap W$, each seeing only $i$ of $K$, plus any low centers seeing $2$ of $K$) and $V_i = S_i \setminus U_i \subseteq T$ (where lows see only $i$ of $K$ and miss $x$). No $4$ doubles in $S_i$ are connected (releasing $K$ via a nonedge in $S_j$, $j \neq i$, leaves $4$ connected residual units at order $\ge 10, H' \le 13$, against Lemma~\ref{lem:excess_thirteen_unit_component_le_three}); when all centers in $S_i$ are low, no $4$ vertices of $U_i$ are connected (if one is a double, some $S_j$, $j \neq i$, contains $\le 1$ of the four so Theorem~\ref{thm:no_biplanar_k9} on $\{j\} \cup S_j$ supplies an avoiding nonedge in $S_j$; if all four are low centers, the remaining $5$ vertices of $S_i$ contain $\ge 4$ doubles, supplying an avoiding nonedge in $S_i$).

Suppose now that $i$ has no empty order and every broken shortened sector at $i$ is a protected whole $1$-addition quadrilateral $(i, s, u, t)$ ($u \in J$, $s, t \in S_i \cap W$ distinct). When $|S_i \cap T| \le 2$ or ($|S_i \cap T| \le 5$ with $S_i \cap T \subseteq T_3$), we claim $st \in E(Y)$. If $st \notin E(Y)$, releasing $K$ via any nonedge in $S_j$ ($j \neq i$) or in $S_i \setminus \{s, t\}$ leaves $(s, u, t)$ ($u \notin N_Y(K)$ by privacy) as an induced $3$-unit path, uncharged by Lemma~\ref{lem:three_unit_path_charge_thresholds} and isolated among residual units by Lemma~\ref{lem:excess_thirteen_unit_component_le_three}. Since $S_i \setminus \{s, t\}$ ($7$ vertices) is not a clique ($\le 3$ clique doubles if $|S_i \cap T| \le 2$; otherwise $\ge 2$ doubles plus $2$ distinct opposite-face lows in $U_i$, and $4$ vertices of $U_i$ cannot form a clique), any $w \in S_i \setminus \{s, t\}$ adjacent to $s$ either misses some $w' \in S_i \setminus \{s, t\}$ (merging $\{w, w'\}$ charges $s$, violating Lemma~\ref{lem:three_unit_path_charge_thresholds}) or is universal on $S_i \setminus \{s, t\}$ (merging a nonedge in $S_i \setminus \{s, t, w\}$ with extra suppression at $w$ drops whole excess to $12$, violating Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep} on $(s, u, t)$). Thus $s$ is isolated in $S_i$, forcing both incident shortened sectors at $s$ in $i$'s blocks to be $J$-quadrilaterals; a single $u \in J$ has only one break, and two $J$-quadrilaterals touching $s$ leave $\ge 4$ connected residual units upon releasing $K$ via $S_j$, violating Lemma~\ref{lem:excess_thirteen_unit_component_le_three}. Hence $st \in E(Y)$.

\emph{Step 3: Exterior block pricing.}
With consecutive vertices in $S_i$'s linear block (ends equal to the opposite-face centers through $i$, coinciding only for a singleton high center) and cyclic block (size $\ge 2$) adjacent in $Y$: for any induced $3$-path $(s, w, t)$ in $S_i$, $Q_s + Q_t \le 1$, say $Q_t = 0$; deleting $s$ charging $d_s$, then deleting $t$ exempting the charged clique $\{i, w\}$ (Theorem~\ref{thm:clique_merge_and_cyclic_omissions} / Master Lemma~\ref{lem:master_m2}) and releasing $K$ gives excess $12$ with positive nonpaying $c' = c - d_K - 1_w$, forcing $w \in V_i$, forbidding two adjacent common neighbors on any nonedge $\{s, t\} \subseteq S_i$ (exempting $\{i, w_1, w_2\}$ drops whole excess to $\le 11$), and when $w \in T_3$ ($c'_w = 1, Q'_w \ge 2$), Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep} and Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} yield
\begin{equation}\label{eq:s5a_nine_low_middle}
\bigl|(N_Y(w) \cap U_i) \setminus \{s, t\}\bigr| + l_w \le 1.
\end{equation}
Also, a low linear-block end $z \in U_i$ with $l_z \ge 1$ lies in no $3$-clique of $U_i$ (Theorem~\ref{thm:no_biplanar_k9} in some $S_j$, $j \neq i$, leaves the $3$-clique plus $z$'s unit neighbor connected, violating Lemma~\ref{lem:excess_thirteen_unit_component_le_three}). Now write $n_T = |S_i \cap T|$: $2$ highs pay $2/4 > 1/3$; $1$ high $+ 2$ lows pay $1/4 + 2/16 > 1/3$; $\ge 6$ lows pay $\ge 6/16 > 1/3$; and $n_T \le 2$ leaves $\ge 7$ doubles, forcing $4$ consecutive doubles in one block, impossible. Assume $S_i \cap T \subseteq T_3$ and $n_T \le 5$: $U_i$-components are cliques of size $\le 3$ complete to their $V_i$-borders, so blocks with $0$ or $1$ vertex of $V_i$ have size $\le 3$ or $\le 4$, forcing $|V_i| \ge 2$ and $n_T \ge 4$.
\begin{itemize}
\item At $n_T = 4$ ($|V_i| = 2$, say $z, t$): $1 + 1$ gives $\le 8 < 9$ and $0 + 2$ cyclic gives $\le 3 + 5 = 8 < 9$, so the linear block is $(A, z, B, t, C)$ ($A, C \neq \emptyset$, $|A| + |B| + |C| \ge 4$, $zt \in E(Y)$, $t$ misses $A$, $z$ misses $C$); adding~\eqref{eq:s5a_nine_low_middle} at $z$ with $(s \in A, t)$ and at $t$ with $(z, s' \in C)$ gives $(|A| + |B| + l_z) + (|C| + |B| + l_t) \le 4 \implies |B| = 0$, $|A| = |C| = 2$, and $l_z = l_t = 0$, paying $\frac29 + \frac{2}{16} = \frac{25}{72} > \frac13$.
\item At $n_T = 5$: any $l = 0$ low gives $\frac19 + \frac{4}{16} = \frac{13}{36} > \frac13$. If all $5$ lows had $l \ge 1$, then $|V_i| = 3$, end $U_i$-cliques have size $\le 2$, and~\eqref{eq:s5a_nine_low_middle} becomes $N_Y(w) \cap U_i \subseteq \{s, t\}$. Placing $0, 1, 2,$ or $3$ vertices of $V_i$ in the linear block all fail: at $0$, cyclic $3$-clique $V_i$ complete to $\ge 4$ cyclic $U_i$'s forces a $4$-clique in $U_i$; at $1$, linear block has $\le 2$ $U_i$'s so $\ge 4$ cyclic $U_i$'s see $2$ cyclic $V_i$'s; at $2$, $(A, z, B, t, C)$ with $\ge 3$ $U_i$'s forces $|A| + |B| \le 1$ and $|C| + |B| \le 1$; at $3$, $(A, z, B, t, C, v, D)$ with $\ge 3$ $U_i$'s has either $zv \notin E(Y)$ ($B = C = \emptyset, |A| = |D| = 1$) or $zv \in E(Y)$ (every $U_i$-site sees $1$ or $3$ of $\{z, t, v\}$, forcing $B = C = \emptyset, |A| = |D| = 1$ or a universal $\ge 3$-clique containing a linear end).
\end{itemize}
Hence every $i \in K$ supplies $\ge 1/3$. The final clause follows by Lemma~\ref{lem:unit_double_neighbors_small_components} and clique propagation along double runs whenever no $j_0 \in (N_Y(x) \cap W) \setminus K$ is marked.
\end{proof}

\begin{lemma}[Lower-Member Opposite Double-Triangle Coverage]\label{lem:lower_opposite_triangle_coverage}
Let $x \in L \setminus J$ be an open or closed unit ($\delta_x \in \{1, 2\}$, both layer orders nonempty, $|N_Y(x) \cap T| \ge 3$) having one full cyclic link equal to a double triangle $K \subseteq N_Y(x) \cap W$ containing a member $k \in K$ with $p_k < p_x$. Then $x$ is isolated in $Y[L]$, $p|_K \equiv 0$, $K$ is private to $x$ among all units, and $x$ is covered to at least $\delta_x$ by $x$'s basic direct center offers ($\ge 2/3$ if open, $\ge 1$ if closed) plus $1$ from $K$, obtained either from one private exterior booking in $\mathcal{H}$ on a broken opposite face of $K$, or from $1/3$ at each $i \in K$ (via $1/3$ of a transition $G \in \mathcal{G}$ at $i$, an undivided third $D_i \in \mathcal{D}$ at $i$, or exterior contacts in $S_i = N_Y(i) \setminus (K \cup \{x\})$ at rates $1/4$ on $T_{\ge 4}$, $1/9$ on eligible $z \in T_3$ with $l_z = 0$ or $\pi_z \ge 6$, and $1/16$ on other $z \in T_3$).
\end{lemma}
\begin{proof}
As shown in Lemma~\ref{lem:closed_triple_mated_coverage} Step~1 (via Master Lemma~\ref{lem:master_m2}), a mated unit has no neighbor of load $< p_x$, so $x$ is isolated in $Y[L]$. By Lemma~\ref{lem:lower_neighbor_release} on $F = Y \setminus \{x, k\}$ ($Q = p|_F + d_k \le 6$, $c = b|_F - d_x \ge 1$, Definition~\ref{def:loaded_failure}), $p_k = 0$, $h = 11$, $H = \PiPot_F(F) = 12$, and $K \setminus \{k\} = \{i, j\}$ is a $c$-unit edge with $Q_i, Q_j \ge 1$, hence $Q_i = Q_j = 1$ ($p|_K \equiv 0$) and no unit in $L \setminus \{x\}$ touches $\{i, j\}$ (nor $k$, by rotating $k \in K$). Thus $K$ is private to $x$ among all units, $|S_i| = 9$, and $|Y| \ge 16$ (as $|L| \ge 4$ by Lemma~\ref{lem:unit_deficit_identity}). Every $s \in S_i$ satisfies $1 \le Q_s \le 5$ ($Q_s = 0$ deletes $s$ exempting $i$ and releases $\{i, j\}$ via Master Lemma~\ref{lem:master_m2}; $Q_s = 6$ omits $s$ at excess $12$ leaving charge~$2$ on $ij$, against Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}). Every double $s \in S_i \cap W$ sees only $i$ of $K$ (a second contact in $K$, chosen as $j$, contradicts Lemma~\ref{lem:lower_neighbor_release} if $c_s = 1$ or Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep} if $c_s = 2$) and hence has $p_s = Q_s \ge 1$; likewise any $z \in S_i$ seeing two vertices of $K$ satisfies $b_z \ge 3 + [xz \in E(Y)]$ (so $z \in T_3 \implies z \notin N_Y(x)$).

Merging any nonedge $I \subseteq S_i$ or $S_j$ at $i$ (or $j$) and releasing $\{i, j\}$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (Master Lemma~\ref{lem:master_m3} and Master Lemma~\ref{lem:master_m1}) gives a positive nonpaying restriction of order $\ge 10$ and excess $\le 13$, forbidding $4$ connected doubles in $S_i$ (Lemma~\ref{lem:excess_thirteen_unit_component_le_three}) and forbidding $3$ connected doubles in $S_i$ touching any low $z$ seeing two of $K$ (Theorem~\ref{thm:no_biplanar_k9} in $S_j \setminus \{z\}$ leaves $z$ plus the $3$ doubles connected, against Lemma~\ref{lem:excess_thirteen_unit_component_le_three}). Suppressing additionally at the middle $w$ of an induced $3$-path $(a, w, b)$ in $S_i$ drops excess to $12$ ($c' = c - d_{\{i, j\}} - 1_w \ge 1$), forcing $w \in T$, forbidding two adjacent common neighbors on any nonedge in $S_i$ (suppressing at both gives excess $\le 11$), and when $w \in T_3$ ($c'_w = 1, Q'_w \ge 2$), Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} forces
\begin{equation}\label{eq:s5a_lower_middle}
l_w = 0 \qquad \text{and} \qquad N_Y(w) \cap S_i \cap W \subseteq \{a, b\}.
\end{equation}

Broken opposite-face bookings $\mathcal{H}$, transitions $\mathcal{G}$, and undivided thirds $\mathcal{D}$ (Definition~\ref{def:two_layer_completion}, Definition~\ref{def:broken_region_requests}, Theorem~\ref{thm:unified_local_hall_placement}) apply identically, and in any protected $J$-quadrilateral $(i, s, u, t)$ ($s, t \in S_i \cap W$ with $p_s, p_t \ge 1$), $st \notin E(Y)$ would leave $(s, u, t)$ as a positively charged induced $3$-unit path upon releasing $\{i, j\}$ via $S_j$, violating Lemma~\ref{lem:three_unit_path_charge_thresholds}. Thus consecutive vertices in $S_i$'s linear and cyclic blocks are adjacent in $Y$ (note $K$ is a component of $Y[N_Y(x) \cap W]$ by Lemma~\ref{lem:unit_double_neighbors_small_components}).

At most $2$ centers in $S_i$ leave $4$ consecutive doubles, impossible. Three all-low centers also fail: a singleton linear end leaves $2$ lows and two $3$-double runs on the $8$-cycle complete to both adjacent lows (giving a cross-run nonedge with two adjacent common neighbors); distinct linear ends with the third low on the cyclic block (size $\le 4$) leave $\ge 3$ linear doubles touching a low end seeing two of $K$, and with the third low on the linear block leave $\ge 3$ linear doubles seeing the middle low (either a $3$-clique touching a low end or a nonedge violating~\eqref{eq:s5a_lower_middle}). Any high center in $S_i$ (with $|S_i \cap T| \ge 3$) pays $\ge \frac14 + \frac{2}{16} > \frac13$, and $\ge 6$ lows pay $\ge \frac{6}{16} > \frac13$ (Definition~\ref{def:allocation_positions}(iii)).

Finally, suppose $S_i \cap T \subseteq T_3$ has size $4$ or $5$. We claim every low linear-block end $z$ seeing a double $a \in S_i \cap W$ is $1/9$-eligible ($l_z = 0$ or $\pi_z \ge 6$): if $l_z \ge 1$ (say $y \in N_Y(z) \cap L$, $y \neq x$ as $z \notin N_Y(x)$), choosing $j \in K \setminus \{i\}$ adjacent to $z$ and merging a nonedge in $S_j \setminus \{z\}$ (Theorem~\ref{thm:no_biplanar_k9}) releasing $\{i, j\}$ in $F = Y \setminus \{x, k\}$ gives order $\ge 10$ and excess $\le 13$ where $\{z, a, y\}$ are residual units with $Q'_a \ge p_a \ge 1$; Lemma~\ref{lem:three_unit_path_charge_thresholds} forces $\{z, a, y\}$ to be a triangle, and Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2)(ii) on $\{z, a, y\}$ supplies $\ge 6$ exterior neighbors of $z$ in $T$, so $\pi_z \ge 6$. Now $4$ lows must contain $\ge 2$ eligible centers ($\frac29 + \frac{2}{16} > \frac13$) and $5$ lows must contain $\ge 1$ eligible center ($\frac19 + \frac{4}{16} > \frac13$): otherwise deleting the $\le 1$ eligible center from $S_i$ leaves no induced $3$-path (by~\eqref{eq:s5a_lower_middle}, every induced-$3$-path middle has $l_w = 0$, hence is eligible), so components are cliques, every remaining linear segment contains an ineligible low end and hence $0$ doubles, and the cyclic block remains connected with $4$ or $5$ doubles, contradiction.
\end{proof}

\subsection{Concentrated and Split Closed Three-Center Owners}

\begin{lemma}[Concentrated Closed Three-Center Coverage at Positive Load]\label{lem:concentrated_triple_load_one_coverage}
Let $x \in L$ be a closed unit ($f_x = 0, \delta_x = 2$) with $|N_Y(x) \cap T| = 3$ active neighbors concentrated on one link cycle and $p_x \ge 1$, not already covered by Lemmas~\ref{lem:lower_neighbor_split_one_reservation}, \ref{lem:closed_triple_mated_coverage}, \ref{lem:marked_opposite_triangle_coverage}, or~\ref{lem:lower_opposite_triangle_coverage}. Then $x$ is isolated in $Y[L]$, its opposite link cycle is a double triangle $K$, $p_x = 1$ with $p_s \ge 1$ on $N_Y(x)$ ($p_x \ge 2$ is impossible), its three centers form a triangle, and $x$ is covered to at least $2 = \delta_x$ by:
\begin{enumerate}[label=(\arabic*)]
\item $3 \times \frac13 + 18 \times \frac{1}{18} = 2$ ($\pi \ge 5$) when two distinct gap double components on the center cycle are universal to all three centers; or
\item $\frac43 + \frac13 + \frac13 = 2$ when a selected center $u \in \{z, t\}$ complete to a chosen private gap component $A$ ($|A| \in \{2, 3\}$) is low ($l_u = 1, \pi_u \ge 2$), and $\frac78 + \frac78 + \frac13 = \frac{25}{12} > 2$ when both $z, t$ are high.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:closed_triple_mated_coverage} (Definition~\ref{def:loaded_failure} and Definition~\ref{def:two_layer_completion}), $x$ is isolated in $Y[L]$; by Lemma~\ref{lem:unit_double_neighbors_small_components}, its center-free opposite cycle is a double triangle $K$. No neighbor of $x$ has load $< p_x$ (excluded on the center cycle by Lemma~\ref{lem:lower_neighbor_split_one_reservation}(2) and on $K$ by Lemma~\ref{lem:lower_opposite_triangle_coverage}). If $p_x \ge 2$, Lemma~\ref{lem:local_min_load_two_double_matching} forces $Y[N_Y(x) \cap W]$ to be a matching and isolates, contradicting the triangle $K$; thus $p_x = 1$ and $p_s \ge 1$ on $N_Y(x)$. By the final clause of Lemma~\ref{lem:marked_opposite_triangle_coverage}, the $4$ gap doubles on the center cycle induce disjoint cliques of size $\le 3$ complete to their bounding centers, and the three centers form a triangle in $Y$.

For any nonadjacent $M \subseteq N_Y(x)$ and center clique $Z \subseteq N_Y(x) \cap N_Y(m_1) \cap N_Y(m_2) \cap T$, merging $M$ suppressing at $\{x\} \cup Z$ and releasing $x$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (Master Lemma~\ref{lem:master_m3}) leaves $F = Y \setminus (\{x\} \cup M)$ ($|F| \ge 10 + 4 - 3 = 11$ by Lemma~\ref{lem:unit_deficit_identity}) at charges $Q = p|_F + d_M - 1_Z \le 7$, whole excess $H = h + 7 - p(M) - |Z| \le 16 - |Z|$ (as $p(M) \ge 2$), and proper subset excesses $\le 11 + 12 - 2 - 10 = 11$ (as $\DelPot(\{x, u\}) = 10$ for isolated $x$, Theorem~\ref{thm:loaded_minimum_properties}), hence positive nonpaying $c = b|_F - d_x - 1_Z \ge 1$ by Master Lemma~\ref{lem:master_m1}.

If two distinct gap components see all $3$ centers, pick $M$ with one double from each and $|Z| = 3$: then $H \le 13$, $K$ is a charged $c$-unit triangle private to $x$ by Lemma~\ref{lem:excess_thirteen_unit_component_le_three}, and Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2)(ii) pays $18 \times \frac{1}{18} + 3 \times \frac13 = 2$ in~(1) (Definition~\ref{def:allocation_positions}).

Otherwise select a gap component $A$ ($|A| \in \{2, 3\}$) and two centers $z, t$ complete to $A$, each $u \in \{z, t\}$ having a witness $b_u \in N_Y(x) \setminus (A \cup \{u\})$ seeing $u$ and missing $A$ and an actual nonunit spoke flank outside $A$: if $|A| = 3$ ($\ge 2$ private members by Lemma~\ref{lem:double_triangle_two_private_members} using marks from $K$ and the $4$th gap double), take $A$'s two centers and the missed center as $b_u$, or if $A$ is universal take the two centers bounding the $4$th double's gap and that double as $b_u$; if $|A| = 2$ is universal, take the two centers bounding another component $C$'s gap and $b_u \in C$; if no pair is universal, take $A$'s two centers and the third center as $b_u$ (another component $C$ misses one of $z, t$, else two singletons would be universal). In both $|A| = 2$ subcases, some center $r$ sees $A$ and misses $C$ while $u_0$ sees $A \cup C$; taking $M = \{r, c' \in C\}$ with $Z = \{u_0\}$ gives $H \le 15$ where both members of $A$ are $c$-units of charge $\ge 2$, so Lemma~\ref{lem:double_pair_unit_connections_le_two} and Lemma~\ref{lem:three_unit_path_charge_thresholds} prove both members of $A$ are private to $x$. Finally, if $u \in \{z, t\} \cap T_3$, taking $M = \{a \in A, b_u\}$ with $Z = \{u\}$ ($H \le 15$) leaves a private unmarked member of $A$ of charge $\ge 2$ adjacent to $c$-unit $u$, forcing $l_u = 1$ by Lemma~\ref{lem:three_unit_path_charge_thresholds} ($\frac43 + \frac13 + \frac13 = 2$); if both $z, t \in T_{\ge 4}$, Definition~\ref{def:allocation_positions}(ii) pays $\frac78 + \frac78 + \frac13 > 2$ in~(2).
\end{proof}

\begin{lemma}[Unloaded Concentrated Three-Center Coverage with a Size-Three Gap]\label{lem:concentrated_triple_three_gap_coverage}
Let $x \in L$ be an unloaded closed unit ($p_x = 0, f_x = 0, \delta_x = 2$) with $|N_Y(x) \cap T| = 3$ active neighbors concentrated on one link cycle, not covered by Lemmas~\ref{lem:closed_triple_mated_coverage} or~\ref{lem:marked_opposite_triangle_coverage}, whose $5$ gap doubles on the center cycle include a $3$-clique component $A$. Then $x$ is isolated in $Y[L]$, its three centers form a triangle, $A$ has at least two members private to $x$ among all units, and choosing two centers $z, t$ complete to $A$ each having a nonunit spoke flank outside $A$:
\begin{enumerate}[label=(\arabic*)]
\item any low center $u \in \{z, t\} \cap T_3$ has $l_u = 1$ and $\pi_u \ge 2$, paying $\frac43 + \frac13 + \frac13 = 2$;
\item if both $z, t \in T_{\ge 4}$, they pay $\frac78 + \frac78 + \frac13 = \frac{25}{12} > 2$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:closed_triple_mated_coverage} and Lemma~\ref{lem:marked_opposite_triangle_coverage} (Definition~\ref{def:loaded_failure}, Definition~\ref{def:two_layer_completion}, and Lemma~\ref{lem:unit_double_neighbors_small_components}), $x$ is isolated in $Y[L]$, its opposite cycle is a double triangle $K$, its $5$ gap doubles form disjoint cliques of size $\le 3$ complete to their bounding centers, and its three centers form a triangle ($\pi \ge 2$). Lemma~\ref{lem:double_triangle_two_private_members} (using a nonedge between $K$ and a gap double outside $A$) supplies $\ge 2$ private members of $A$. Choose $z, t$ complete to $A$ with an outside nonunit flank at each: if $A$ misses the third center $v$, take $z, t$; if $A$ is universal, pick a gap double $d \notin A$ and let $z, t$ bound $d$'s gap.

Suppose $z \in T_3$ (symmetrically $t \in T_3$) had a second unit neighbor $y \in (N_Y(z) \cap L) \setminus \{x\}$.
\begin{itemize}
\item If $A$ misses $v$, apply Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} to $(x, z)$ with nonadjacent common nonunits $B = \{a, v\}$ ($a \in A$): outside $B \cup \{x\}$, $z$ retains $(A \setminus \{a\}) \cup \{y\}$ ($2$ doubles and $1$ unit, neither size $\le 2$ nor three doubles), contradiction.
\item If $A$ is universal and $d$ misses $v$, apply Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} to $(x, z)$ with $B = \{d, v\}$: outside $B \cup \{x\}$, $z$ retains $A \cup \{y\}$ ($4$ vertices), contradiction.
\item If both $A$ and $d$ are universal, Lemma~\ref{lem:double_pair_unit_connections_le_two} ensures $y$ sees at most one vertex of $A$, so choose $a \in A$ with $A \setminus \{a\}$ missing $y$. Merging $M = \{d, a\}$ suppressing at $\{x, z, t, v\}$ ($|Z| = 3$) and releasing $x$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (Master Lemma~\ref{lem:master_m3} and Master Lemma~\ref{lem:master_m1}, proper subsets surviving since any $\ge 2$-site payment plus $x$ has $\DelPot \ge 12$) gives $H \le 11 + 7 - 3 = 15$, where $(A \setminus \{a\}) \cup \{z, y\}$ is a $c$-unit triangle with attached leaf $y$, contradicting Lemma~\ref{lem:residual_unit_leaf_potential} ($\PiPot \ge 16 > 15$).
\end{itemize}
Thus $l_z = 1$, proving~(1); when $z, t \in T_{\ge 4}$, Definition~\ref{def:allocation_positions}(ii) pays $\frac78 + \frac78 + \frac13 > 2$ in~(2).
\end{proof}

\begin{lemma}[Unloaded Concentrated Three-Center Coverage with $(2, 2, 1)$ Gaps]\label{lem:concentrated_triple_two_two_one_coverage}
Every closed unit $x \in L$ ($f_x = 0, \delta_x = 2$) with $|N_Y(x) \cap T| = 3$ active neighbors concentrated on one link cycle not already covered by Lemmas~\ref{lem:lower_neighbor_split_one_reservation}, \ref{lem:closed_triple_mated_coverage}, \ref{lem:marked_opposite_triangle_coverage}, \ref{lem:lower_opposite_triangle_coverage}, \ref{lem:concentrated_triple_load_one_coverage}, or~\ref{lem:concentrated_triple_three_gap_coverage} has $p_x = 0$ and cyclic center-order $(r, A, z, B, t, d)$ with pairwise anticomplete gap cliques $|A| = |B| = 2$, $|\{d\}| = 1$ and center triangle $\{r, z, t\}$, and is covered to $2 = \delta_x$ by:
\begin{enumerate}[label=(\arabic*)]
\item $\frac43 + \frac13 + \frac13 = 2$ if any center in $\{r, z, t\} \cap T_3$ has $l = 1$ (including whenever $z \in T_3$);
\item $3 \times \frac23 = 2$ if $b_r, b_z, b_t \ge 5$, or if $r \in T_3$ or $t \in T_3$ has $l = 2$ (which forces $\pi \ge 2$ and $b_z, b_t \ge 5$);
\item $(1 - \frac{s}{8}) + (\frac12 + \frac{\sigma_r}{8}) + (\frac12 + \frac{\sigma_t}{8}) = 2$ ($s = \sigma_r + \sigma_t \in \{0, 1, 2\}$) when $b_r, b_z, b_t \ge 4$, using private members $a^* \in A$, $b^* \in B$, where $s = 0$ if $b_z \ge 5$ and at $b_z = 4$ each $\sigma_r = [a^* \text{ flanks } xz]$ (resp.\ $\sigma_t = [b^* \text{ flanks } xz]$) shifts $1/8$ from $z$ to $r$ (resp.\ $t$) onto its distinct non-private flank in $A$ (resp.\ $B$).
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:lower_neighbor_split_one_reservation}, \ref{lem:closed_triple_mated_coverage}, \ref{lem:marked_opposite_triangle_coverage}, \ref{lem:lower_opposite_triangle_coverage}, \ref{lem:concentrated_triple_load_one_coverage}, and~\ref{lem:concentrated_triple_three_gap_coverage} (Definition~\ref{def:loaded_failure} and Definition~\ref{def:two_layer_completion}), $x$ is isolated with $p_x = 0$, center triangle $\{r, z, t\}$, and $5$ gap doubles inducing disjoint cliques of size $\le 2$ across $3$ gaps, forcing $(r, A, z, B, t, d)$ with $|A| = |B| = 2$, $|\{d\}| = 1$ pairwise anticomplete.

\emph{Step 1: Low meeting center $z$ or low singleton-end center $r, t$.}
If $z \in T_3$ had $y \in (N_Y(z) \cap L) \setminus \{x\}$: if $A$ misses $t$ (symmetrically if $B$ misses $r$), Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} at $(x, z)$ with $M = \{a \in A, t\}$ retains $(A \setminus \{a\}) \cup B \cup \{y\}$ ($4$ vertices), contradiction; if $A, B$ are both universal, choosing $a \in A, b' \in B$ so the remaining $a' \in A, b'' \in B$ miss $y$ (Lemma~\ref{lem:double_pair_unit_connections_le_two}) and merging $\{a, b'\}$ suppressing at $\{x, r, z, t\}$ ($|Z| = 3$, Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Master Lemma~\ref{lem:master_m3}, Master Lemma~\ref{lem:master_m1}) gives $H \le 15$ with induced $4$-unit tree $\{a', z, b'', y\}$, violating Lemma~\ref{lem:residual_unit_leaf_potential} ($\PiPot \ge 17 > 15$). Thus $z \in T_3 \implies l_z = 1$, giving~(1).

If $r \in T_3$ (symmetrically $t \in T_3$) has $l_r \ge 2$, pick $y \in (N_Y(r) \cap L) \setminus \{x\}$. If $d$ misses $z$, Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} at $(x, r)$ with $\{d, z\}$ retains $A \cup \{y\}$ ($2$ doubles $+ 1$ unit), impossible; if $A$ misses $t$, marks $\{a \in A, t\}$ at $(x, r)$ retain $(A \setminus \{a\}) \cup \{d, y\}$ ($2$ doubles $+ 1$ unit), impossible. Thus both $A$ and $d$ are universal: choose $a \in A$ so $a' \in A \setminus \{a\}$ misses $y$ (Lemma~\ref{lem:double_pair_unit_connections_le_two}) and merge $\{d, a\}$ suppressing at $\{x, r, z, t\}$ ($H \le 15$). On the induced $3$-unit path $U = (y, r, a')$, Lemma~\ref{lem:three_unit_path_strict_exterior_fifteen} forces $c_s \ge 1 + d_U(s)$ outside $U$, so no third unit neighbor of $r$ exists ($l_r = 2, \pi_r \ge 2$) and both $z, t$ (seeing $\{r, a'\}$ with $c_s = b_s - 2$) satisfy $b_z - 2 \ge 3 \implies b_z, b_t \ge 5$, paying $3 \times \frac23 = 2$ in~(2) (Definition~\ref{def:allocation_positions}(i)).

\emph{Step 2: Three high centers $b_r, b_z, b_t \ge 4$.}
For $A$ (and symmetrically $B$), choose nonadjacent marks $M \subseteq N_Y(x) \setminus A$ with $|Z| \ge 2$ common centers ($\{r, b' \in B\}$ with $Z = \{z, t\}$ if $B$ misses $r$; $\{d, z\}$ with $Z = \{r, t\}$ if $d$ misses $z$; $\{b' \in B, d\}$ with $Z = \{r, z, t\}$ if $B, d$ are universal). Merging $M$ suppressing at $\{x\} \cup Z$ gives $H \le 16$, where $A = \{a_1, a_2\}$ and $L \setminus \{x\}$ are $c$-units. By Lemma~\ref{lem:double_pair_unit_connections_le_two}, no $u \in L \setminus \{x\}$ sees both $a_1, a_2$; two units $y_1, y_2 \in L \setminus \{x\}$ touching $A$ at the same vertex are nonadjacent (Theorem~\ref{thm:short_clique_boundary}) and form an induced $4$-unit tree ($\PiPot \ge 17 > 16$, Lemma~\ref{lem:residual_unit_leaf_potential}), while at different vertices they either form an induced $4$-unit tree ($y_1 y_2 \notin E(Y)$) or an induced even $4$-cycle $(y_1, a_1, a_2, y_2)$ whose polynomial $(x_{y_1} - x_{a_1})(x_{a_1} - x_{a_2})(x_{a_2} - x_{y_2})(x_{y_2} - x_{y_1})$ (Definition~\ref{def:graph_polynomial}) has collected coefficient $\pm 2 \neq 0$ at $x_{y_1}^1 x_{a_1}^1 x_{a_2}^1 x_{y_2}^1$, contradicting nonpayment. Hence there exist private doubles $a^* \in A$ and $b^* \in B$.

At $b_z \ge 5$, $\{zx, z a^*, z b^*\}$ ($3$ positions at $1/3$) pays $1$ ($s = 0$) while $\{rx, r a^*\}$ and $\{tx, t b^*\}$ ($2$ positions each at $\le 1/4$) pay $1/2 + 1/2$. At $b_z = 4$, $z$ claims $\{zx, z a^*, z b^*\}$ plus the $2 - s$ non-private flank half-sides of $xz$ ($3 + \frac{2 - s}{2} = 4 - \frac{s}{2}$ positions at $1/4$, paying $1 - \frac{s}{8}$), and whenever $\sigma_r = 1$ (i.e.\ $a^*$ is the $z$-flank of $xz$), the other double of the length-$2$ run $A$ is the actual non-private flank of $xr$, giving $r$ positions $\{rx, r a^*\}$ plus $1/2$ flank side ($\frac52$ positions at $1/4$ for $b_r = 4$, or $2$ positions at $1/3 > 5/16$ for $b_r \ge 5$) to pay $\frac12 + \frac18 = \frac58$ (and symmetrically at $t$, Definition~\ref{def:allocation_positions}(ii)).
\end{proof}

\begin{lemma}[Simultaneous Ordinary Half-Payments on Full Spokes]\label{lem:ordinary_full_spoke_half_offers}
On every unreserved full unit-to-center spoke $xz$ ($x \in L, z \in N_Y(x) \cap T, j(x, z) = 2$) whose two wholly original faces at $z$ both have nonunit flanks ($w_1, w_2 \in W \cup T$), a direct offer of $1/2$ (occupying $2$ positions at $z$: $xz$ plus the two nonunit flank half-sides on $z w_1, z w_2$) is available simultaneously whenever:
\begin{enumerate}[label=(\arabic*)]
\item $b_z \ge 4$; or
\item $b_z = 3$ and $l_z \le 3$; or
\item $b_z = 3$ and $w_1 w_2 \notin E(Y)$ (which forces $l_z \le 3$).
\end{enumerate}
At every low center $z \in T_3$ with $l_z \le 3$, all such $1/2$ offers (together with any open low-middle turn raises from Lemma~\ref{lem:open_four_and_closed_six_coverage} and all deferred contacts of Definition~\ref{def:allocation_positions}(iii)) spend at most $2 = 2(b_z - 2)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:loaded_failure}, Definition~\ref{def:two_layer_completion}, Definition~\ref{def:allocation_positions}, and Lemma~\ref{lem:six_contact_group_triangle_pricing}, at $b_z = 4$ the $2$ disjoint positions ($xz$ plus two unique nonunit half-sides) cost $2 \times \frac14 = \frac12$, and at $b_z \ge 5$ they cost $2 \times \frac13 = \frac23 > \frac12$, proving~(1). If $b_z = 3$ and $w_1 w_2 \notin E(Y)$, Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} applied to $(x, z)$ and $B = \{w_1, w_2\}$ forces $l_z \le 3$ (since $l_z \ge 4$ requires $(N_Y(x) \cap N_Y(z)) \setminus L$ to be a clique), reducing~(3) to~(2).

For~(2), let $z \in T_3$ have $l = l_z \le 3$, $\pi = \pi_z$, and $d \le 13 - l - \pi$ deferred private double positions (remembering $1/9$ deferred contacts require $l = 0$ or $\pi \ge 6$, whereas for $l \ge 1, \pi \le 5$ the envelope~\eqref{eq:s5a_low_deferred_envelope} of Lemma~\ref{lem:marked_opposite_triangle_coverage} applies, and always $\mathrm{Def}(z) \le d/9$):
\begin{itemize}
\item \emph{$l = 1$:} If direct spend is $\le 1$, then $d \le 9$ gives $1 + \frac{d}{9} \le 2$, and $10 \le d \le 12$ gives $\pi \le 2 \le 5, E_0 \le 2(12 - d) \implies 1 + \frac{d}{16} + \frac{7 \cdot 2(12 - d)}{288} = 1 + \frac{168 + 4d}{288} \le 1 + \frac{216}{288} < 2$. If direct spend is $4/3$ ($\pi \ge 2 \implies d \le 10$, two nonunit flanks), $d \le 6$ gives $\frac43 + \frac{d}{9} \le 2$; $7 \le d \le 9$ ($\pi \le 5, E_0 \le 2(12 - d) - 2$) gives $\frac43 + \frac{154 + 4d}{288} \le \frac43 + \frac{190}{288} < 2$; and $d = 10$ ($\pi = 2, E_0 \le 2$) gives $\frac43 + \frac{10}{16} < 2$ ($t = 0$) or $\frac43 + \frac{7}{16} + \frac{2}{18} < 2$ ($t \ge 1$).
\item \emph{$l = 2$:} If $\pi \ge 2$ (direct $\le \frac43$, $d \le 9$), $\pi \ge 6 \implies d \le 5 \implies \frac43 + \frac59 < 2$, while $2 \le \pi \le 5$ ($E_0 \le 2(11 - d)$) gives $\frac43 + \frac{154 + 4d}{288} \le \frac43 + \frac{190}{288} < 2$. If $\pi \le 1$, any $1/2$ offer has $2$ nonunit flanks containing $\ge 2 - \pi$ non-deferred doubles, so $d \le 13 - 2 - \pi - (2 - \pi) = 9$ and direct $\le 1$, giving $1 + \frac99 = 2$ (with no $1/2$ offer, direct $\le \frac23, d \le 11 \implies \frac23 + \frac{11}{9} < 2$).
\item \emph{$l = 3$:} With $0$ raises (direct $\le 1$), $d \le 9$ gives $1 + \frac{d}{9} \le 2$ and $d = 10$ ($\pi = E_0 = 0$) gives $1 + \frac{10}{16} < 2$. With $h_0 \in \{1, 2, 3\}$ raises to $1/2$ (direct $\le 1 + \frac{h_0}{6}$), $d \le 8$ (from two nonunit flanks or $\pi \ge 2$). If $\pi \ge 6$, $d \le 4 \implies \frac32 + \frac49 < 2$. Assume $\pi \le 5$. If any raise has two double flanks, $\pi \le 8 - d \implies E_0 \le 2(8 - d)$, so $\mathrm{Def}(z) \le \frac{112 + 4d}{288} \le \frac{144}{288} = \frac12 \le 1 - \frac{h_0}{6}$. Otherwise every raise (including open turns by Lemma~\ref{lem:open_four_and_closed_six_coverage}(3)) consumes a distinct unit-center face side, giving $E_0 \le 2(10 - d) - h_0$ ($d \le 8$); then $\frac{140 + 4d - 7h_0}{288} \le 1 - \frac{h_0}{6}$ holds unless $h_0 = 3, d \in \{7, 8\}$, where $t = 0$ gives $\frac{d}{16} \le \frac12$ and $t \ge 1$ gives $\frac{d - 3}{16} + \frac{17 - 2d}{18} \le \frac12 = 1 - \frac{h_0}{6}$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Excess-Fourteen Charged Unit-Triangle Four-Center Lists]\label{lem:s5a_excess14_triangle_four_centers}
Let $(F, Q, c)$ be a proper positive nonpaying charged restriction of $(Y, p)$ (satisfying $Q_w + d_F(w) \le p_w + d_Y(w)$, i.e.\ $c_w \le b_w$, for all $w \in V(F)$) with $|F| \ge 9$ and $H = \PiPot_F(F) \le 14$, and let $U \subseteq V(F)$ be a $c$-unit triangle such that $Q_i \ge 1$ for all $i \in U$ and at most two $c$-units in $V(F) \setminus U$ are complete to $U$. Fix any vertex $v_* \in V(F) \setminus U$. Then either:
\begin{enumerate}[label=(\roman*)]
\item $Q_i = 1$ for all $i \in U$ and $c_{v_*} \ge 1 + d_U(v_*)$; or
\item for every $i \in U$ there is a $7$-clique $S'_i \subseteq N_F(i) \setminus U$ containing a $4$-element subset $T_i \subseteq S'_i \cap T$, such that either $v_* \notin T_i$ for all $i \in U$, or $v_*$ is complete to $U$ with $c_{v_*} \ge 3$ (and whenever $Q_i \ge 2$ for all $i \in U$, branch~(ii) holds and every vertex of $\bigcap_{i \in U} S'_i$ satisfies $c \ge 3$).
\end{enumerate}
\end{lemma}
\begin{proof}
Since $|F| \ge 9 \ge 5$, choose $X \subseteq F$ containing $U$ of minimum order subject to $|X| \ge 5$ and $H' := \PiPot_F(X) \le 14$, setting $q = Q|_X + d_{F \setminus X}$ (Definition~\ref{def:loaded_failure} and Master Lemma~\ref{lem:master_m1}). For $|X| \in \{5, 6\}$, $\PiPot_F(X) \ge |X|(11 - |X|)/2 = 15 > 14$. At $|X| = 7$, $\PiPot_F(X) \le 14$ forces $X \cong K_7$ of $c$-units ($4 > 2$ exterior $c$-units complete to $U$), and at $|X| = 8$, $12 + \sum_{w \in X}(c_w - 1) + (\binom{8}{2} - e_F(X)) \le 14$ leaves $\ge 5 - 2 = 3 > 2$ exterior $c$-units complete to $U$. Thus $|X| \ge 9$, giving $q \le 8$ everywhere (from $\PiPot_F \ge 12$ at order $\ge 3$) and $q_w = H' + 6 - \PiPot_F(X \setminus \{w\}) \le 14 + 6 - 15 = 5$ for all $w \in X \setminus U$ (since $|X \setminus \{w\}| \ge 8 \ge 5$). Lower-neighbor deletion via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} (Master Lemma~\ref{lem:master_m2}: releasing $2$ or $3$ vertices of $U$, excess $\le 14 + 6 - 9 = 11$) forces $q|_U \equiv \alpha \ge \max_{i \in U} Q_i \ge 1$ and $q|_{S_i} \ge \alpha$ on $S_i := N_X(i) \setminus U$ ($|S_i| = 9 - \alpha$, so $\alpha \le 5$).

\emph{Case A ($\alpha \ge 2$).}
Each $S_i$ is a clique (merging a nonedge in $S_i$ at $i$ and releasing $U$ via Master Lemma~\ref{lem:master_m3} gives excess $\le 14 + 12 - 4 - 12 = 10 \le 11$), and not all three $S_i$ coincide (else $U \cup S_1$ is a $(12 - \alpha)$-clique, forcing $\alpha \ge 4$ by Theorem~\ref{thm:no_biplanar_k9} and excess $\ge (12 - \alpha)(\alpha - 1)/2 \ge 12$, contradicting $|X \setminus (U \cup S_1)| \ge 9 - 8 = 1 \implies \PiPot_F \ge 5$). Pick $r \in S_j \setminus S_k$ ($j \neq k \in U$), merge $\{r, k\}$ at $j$, and release $U \setminus \{k\}$: whole excess is $\le 14 + 12 - 2\alpha - 9 = 17 - 2\alpha$ and proper subset excesses are $\le 14 - 2\alpha \le 10$, forcing $\alpha = 2$, $|S_i| = 7$, positive nonpaying $c' = c - d_{U \setminus \{k\}} \ge 1$ on $J = X \setminus (U \cup \{r\})$ at excess $H_J \le 13$ ($|J| \ge 8$ since $n(11 - n)/2 \ge 14$ for $5 \le n \le 7$), and $c_u \ge 3$ for every $u \in S_1 \cap S_2 \cap S_3$ (since $r \notin S_1 \cap S_2 \cap S_3 \implies u \in J$ lost $U \setminus \{k\}$). Moreover, each $S_i$ contains a partial contact $r_i \in S_i \setminus S_{k_i}$ (Theorem~\ref{thm:no_biplanar_k9} forbids $7$ common contacts with $U$); repeating with $r_i$:
\begin{itemize}
\item if $|J| \ge 9$, no two vertices of the $6$-clique $S_i \setminus \{r_i\}$ can lie outside $T$: otherwise they form a $c'$-unit edge $a b'$ in $(J, q')$ ($|J| \ge 9, H_J \le 13$) with endpoint charges $q'_a, q'_{b'} \ge 2 + 1 = 3$ (from $r_i$), whereas at $|J| \ge 9, H_J \le 13$ any $c'$-unit edge has charges $\le 2$ (at charge $\ge 3$, exterior neighbors off the partner have charge $\ge 3$ and caps summing to $\ge 3 + 4 = 7 \ge 10 - q'_a$, forming an $(11 - q'_a)$-clique contradicting Lemma~\ref{lem:three_unit_path_charge_thresholds} or Lemma~\ref{lem:excess_thirteen_unit_component_le_three}); hence $|(S_i \setminus \{r_i\}) \cap T| \ge 5$;
\item if $|J| = 8$ ($|X| = 12, |X \setminus U| = 9$), $|S_i \cap S_{j'}| \ge 7 + 7 - 9 = 5$ leaves $\ge 4$ common survivors in $S_i \setminus \{r_i\}$, all having $c \ge 3$ ($\in T$).
\end{itemize}
Setting $S'_i = S_i$, either $v_* \in S_1 \cap S_2 \cap S_3$ (complete to $U$ with $c_{v_*} \ge 3$), or for any $i$ with $v_* \in S_i \setminus (S_1 \cap S_2 \cap S_3)$ we may choose $r_i = v_*$ so $T_i \subseteq (S_i \setminus \{v_*\}) \cap T$ avoids $v_*$, giving~(ii).

\emph{Case B ($\alpha = 1$).}
Here $Q|_U \equiv 1 = q|_U$, so $N_F(U) \subseteq X$ and $|S_i| = 8$. If $v_* \notin \bigcup_{i \in U} S_i$, then $d_U(v_*) = 0 \implies c_{v_*} \ge 1 = 1 + d_U(v_*)$ in~(i). If some $S_i \setminus \{v_*\}$ contains a nonedge $\{u_1, u_2\}$, merging $\{u_1, u_2\}$ at $i$ and releasing $U$ gives whole excess $\le 14 + 12 - 2 - 12 = 12$ and proper subset excesses $\le 14 + 12 - 2 - 14 = 10$ (any proper strict superset $W_A \supsetneq U$ in $X$ has $\PiPot_F(W_A) \ge 14$ at $|W_A| = 4$ and $\ge 15$ at $|W_A| \ge 5$ by minimality of $X$), leaving positive demands $c - d_U \ge 1$ on $(X \cap V(F)) \setminus (U \cup \{u_1, u_2\})$, hence $c_{v_*} \ge 1 + d_U(v_*)$ in~(i). Otherwise $v_* \in S_i$ and $S'_i := S_i \setminus \{v_*\}$ is a $7$-clique for every $i \in U$. By Theorem~\ref{thm:no_biplanar_k9} on $\{i, v_*\} \cup S'_i$, pick $r_i \in S'_i \setminus N_X(v_*)$, merge $\{v_*, r_i\}$ at $i$, and release $U$: on $J = X \setminus (U \cup \{v_*, r_i\})$ ($|X| \ge 11 \implies |J| \ge 6$, forcing $|J| \ge 8$ at excess $12$), every vertex of the $6$-clique $S'_i \setminus \{r_i\}$ saw $r_i$ so has charge $\ge 1 + 1 = 2$, whence Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} (if $|J| \ge 9$) or $|S'_i \cap S'_{j'}| \ge 7 + 7 - 9 = 5$ (if $|J| = 8$, $|X| = 13$) furnishes $T_i \subseteq (S'_i \setminus \{r_i\}) \cap T$ of size~$4$ avoiding $v_*$, proving~(ii).
\end{proof}

\begin{lemma}[Unloaded and Locally-Minimal Positive Split Three-Center Coverage]\label{lem:split_closed_triples_coverage}
Every closed unit $x \in L$ ($f_x = 0, \delta_x = 2$) with $|N_Y(x) \cap T| = 3$ active neighbors split $2 + 1$ across its two link cycles ($z, t$ on one cycle with double gaps $A, B$; $v$ on the other with double run $C$), not already covered by Lemmas~\ref{lem:lower_neighbor_split_one_reservation} or~\ref{lem:closed_triple_mated_coverage}, is isolated in $Y[L]$, satisfies $p_x \in \{0, 1\}$ with $p_s \ge p_x$ on $N_Y(x)$, and is covered to at least $2 = \delta_x$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:closed_triple_mated_coverage} and Lemma~\ref{lem:lower_neighbor_split_one_reservation}(3) (Definition~\ref{def:loaded_failure} and Definition~\ref{def:two_layer_completion}), $x$ is isolated in $Y[L]$ and $p_s \ge p_x$ for all $s \in N_Y(x)$ ($|L| \ge 4$ by Lemma~\ref{lem:unit_deficit_identity}).

\emph{Part I: Unloaded split triples ($p_x = 0$, $8$ doubles).}
First we exclude $4$-double runs. Suppose $4$ consecutive link doubles form a run $U$ (an induced single-layer $4$-path component by Lemma~\ref{lem:unit_double_neighbors_small_components}), and set $E = N_Y(x) \setminus U$ ($3$ centers $+ 4$ doubles). By Lemma~\ref{lem:unit_double_neighbors_small_components}, $E \cap W$ contains a nonedge $I$; applying Lemma~\ref{lem:single_layer_four_path_zero_charge} to Lemma~\ref{lem:residual_unit_leaf_potential} on $Y \setminus (\{x\} \cup I)$ ($|F| \ge 6, H \le 18$) forces $Q|_U = d_I|_U \equiv 0$, so every vertex of $E$ touching $U$ is universal in $E$. Moreover, every $w \in E \cap W$ has $N_Y(x) \cap N_Y(w)$ a clique (else Lemma~\ref{lem:unit_double_two_mark_deletion} leaves $U$ at $H \le 13$, against $\PiPot(U) = 17$ in Lemma~\ref{lem:residual_unit_leaf_potential}), and no two adjacent centers in $E \cap T$ can both see a nonedge $I \subseteq E$ (merging $I$ suppressing at $\{x\}$ and both centers via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} / Master Lemma~\ref{lem:master_m3} gives $H \le 16 < 17$). Thus $U$ cannot lie between $z, t$ (both touch $U$, hence are adjacent and universal on $I$) nor at $v$ (the $4$ doubles in $A \cup B$ form cliques complete to $z, t$, forcing $zt \in E(Y)$ and a nonedge in $A \cup B$ complete to $\{z, t\}$). Hence $(|A|, |B|, |C|)$ is a permutation of $(3, 3, 2)$ in three pairwise anticomplete components, so $z$ and $t$ each offer $1/2$ by Lemma~\ref{lem:ordinary_full_spoke_half_offers}.

Whenever a double $w \in N_Y(x) \cap W$ has nonadjacent common neighbors $M \subseteq N_Y(x) \cap N_Y(w)$ (a \emph{test}), Lemma~\ref{lem:unit_double_two_mark_deletion} on $F = Y \setminus (\{x, w\} \cup M)$ ($|F| \ge 11, H \le 13$) retains any $3$-run $K$ in another component as $3$ $c$-units. If $K$ is a triangle (private by Lemma~\ref{lem:excess_thirteen_unit_component_le_three}) and branch~(ii) of Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2) holds on $K$, paying $1/18$ on each of the $18$ contacts omitting the $\le 2$ actual direct spoke flanks through $K$'s outer ends (Definition~\ref{def:allocation_positions}(iii)) yields $\ge \frac{16}{18} + \frac12 + \frac12 + \frac13 = \frac{20}{9} > 2$. Thus at any still-unpaid $x$, every test leaving a $3$-run $K$ (triangle via Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2)(i), or $3$-path via Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep} at $H = 12$ and Lemma~\ref{lem:three_unit_path_charge_thresholds}, Lemma~\ref{lem:double_pair_unit_connections_le_two}, and Lemma~\ref{lem:excess_thirteen_unit_component_le_three} at $H \le 13$) forces $M$ to miss $K$, $K$ to be private to $x$, and $c_s \ge 1 + d_K(s)$ outside $K$.
\begin{itemize}
\item \emph{Two complete clique gaps ($\{|A|, |B|\} \in \{\{3, 3\}, \{3, 2\}\}$, $zt \in E(Y)$, $z, t$ complete to $A \cup B$):} Any low $u \in \{z, t\} \cap T_3$ has $l_u = 1$ (a second unit $y \neq x$ with marks $\{a \in A, b' \in B\}$ retains $\ge 4$ sites at $u$, violating Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair}) and pays $\frac43 + \frac13 + \frac13 = 2$; high $z, t$ pay $\frac78 + \frac78 + \frac13 > 2$ via Lemma~\ref{lem:double_triangle_two_private_members}.
\item \emph{$|C| = 2$ ($|A| = |B| = 3$):} First-miss tests show $z, t$ complete to $A \cup B$ and $zt \in E(Y)$; if $A$ or $B$ is an induced $3$-path, testing its middle forces $b_z, b_t \ge 5$ and the other $3$-run private ($1 + 1 > 2$), else both are triangles (\emph{Two complete clique gaps}).
\item \emph{$|C| = 3$ (say $|A| = 3, |B| = 2$):} First-miss tests show $z, t$ complete to $B$ and $zt \in E(Y)$. If $C$ is a triangle, $v$ is complete to $C$, so any test in $A \cup B$ forces $C$ private and $b_v \ge 5$ ($1 + \frac12 + \frac12 = 2$), and no test gives \emph{Two complete clique gaps}. If $C$ is an induced $3$-path ($1/2$ at $v$ by Lemma~\ref{lem:ordinary_full_spoke_half_offers}), testing $C$'s middle makes $A$ private (if $A$ is a triangle, $z, t$ see all of $A \implies b_z \ge 5 \implies 1 + \frac12 + \frac12 = 2$). Thus $A = (a_1, a_2, a_3)$ is also an induced $3$-path: testing $a_2$ makes $C$ private and $b_v \ge 4$ ($v$ pays $3/4$ on $\{vx\}$ and $C$'s ends). If $z$ or $t$ sees $\ge 2$ of $A$, it has $b \ge 4$ and pays $3/4$ ($\frac34 + \frac34 + \frac12 = 2$). Otherwise $z$ and $t$ see only $a_1$ and $a_3$ respectively: test $a_1$ with marks $\{z, a_2\}$ ($|F| \ge 11, H \le 13$), leaving $B = \{b_1, b_2\}$ as a private $c$-unit edge with $Q_{b_1}, Q_{b_2} \ge 1$ (from $z$) and $c_t = b_t - 1$. If $b_t \ge 4$, $t$ pays $3/4$ on $\{tx, t b_1, t b_2\}$ ($\frac34 + \frac34 + \frac12 = 2$). If $b_t = 3$ ($c_t = 2$), by Lemma~\ref{lem:charged_unit_edge_four_active_neighbors} (on a least-order strict extension $X \subseteq F$ of $U_B = \{b_1, b_2, t\}$ at $\PiPot_F(X) \le 13$, $|X| \ge 9$ by Lemma~\ref{lem:excess_thirteen_unit_component_le_three}, $q_{b_1}, q_{b_2} \le 2$, $S_{b_1} = N_X(b_1) \setminus U_B$ is a $7$-clique at $q_{b_1} = 2$ via Master Lemma~\ref{lem:master_m2} and Master Lemma~\ref{lem:master_m3}, and merging $t$ with $r \in S_{b_1} \setminus N_X(t)$ from Theorem~\ref{thm:no_biplanar_k9} releasing $\{b_1, b_2\}$ leaves $|J| \ge 8$ at excess $12$, where Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} or $|S_{b_1} \cap (N_X(b_2) \setminus U_B)| \ge 5$ yields $\ge 4$ centers of $T$ in $N_F(b_1) \setminus \{b_1, b_2, t\}$), $b_1$ supplies $4$ deferred contacts in $T \setminus \{z, t\}$ (off $v$'s flanks since $B$ is opposite $v$) at $1/16$ each, paying $\frac34 + \frac12 + \frac12 + \frac14 = 2$ (Master Lemma~\ref{lem:master_m1}).
\end{itemize}

\emph{Part II: Locally-minimal positive split triples ($g = p_x \ge 1, p_s \ge g$ on $N_Y(x)$).}
By Lemma~\ref{lem:unit_double_two_mark_deletion} ($p(M) \ge 2g \ge 2$) and Lemma~\ref{lem:unit_double_neighbors_small_components}, double components at $x$ are cliques of size $\le 3$ complete to their bounding centers ($zt \in E(Y)$). If $g \ge 2$, Lemma~\ref{lem:local_min_load_two_double_matching} forces $|C| = 2$ and $|A| + |B| = 6 - g$: at $g \ge 4$ a cross-component double nonedge gives $H \le 18 - 2g \le 10 < 12$ in Lemma~\ref{lem:residual_unit_leaf_potential}, and at $g \in \{2, 3\}$ merging $\{a \in A, b' \in B\}$ suppressing at $\{x, z, t\}$ gives $H \le 16 - 2g \implies g = 2, H = 12$ ($|F| \ge 10$) where $C$ has charges $\ge 2$, contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}. Thus $g = 1$ ($|A| + |B| + |C| = 7$, $1/2$ at $z, t$ by Lemma~\ref{lem:ordinary_full_spoke_half_offers}), and merging $\{a \in A, b' \in B\}$ suppressing at $\{x, z, t\}$ gives $F$ ($|F| \ge 11, H \le 14$). If $|C| = 2$ ($\{|A|, |B|\} = \{3, 2\}$), Lemma~\ref{lem:three_unit_path_charge_thresholds} at $H \le 14$ forbids $z$ or $t$ low, so high $z, t$ pay $\frac78 + \frac78 + \frac13 > 2$ (Lemma~\ref{lem:double_triangle_two_private_members}). If $|C| = 3$, $C$ is a private charged $c$-unit triangle in $F$ (Lemma~\ref{lem:double_pair_unit_connections_le_two} and Lemma~\ref{lem:residual_unit_leaf_potential}, $16 > 14$) with at most $2$ exterior $c$-units ($z, t$) complete to $C$. Applying Lemma~\ref{lem:s5a_excess14_triangle_four_centers} to $U = C$ and $v_* = v$ ($d_C(v) = 3, c_v = b_v - 1$): branch~(i) gives $b_v - 1 \ge 4 \implies b_v \ge 5$, paying $1 + \frac12 + \frac12 = 2$; branch~(ii) gives $4$ contacts in $T$ per $i \in C$ at rate $1/16$, paying $\frac12 + \frac12 + \frac13 + \frac{12}{16} > 2$ if $v$ is absent, or $\frac12 + \frac12 + \frac12 + \frac{10}{16} > 2$ (since $c_v \ge 3 \implies b_v \ge 4$ and at most $2$ outer flanks of $xv$ are omitted) if $v$ appears.
\end{proof}

\subsection{Open Triples Without Optional Breaks and Mated Four-/Five-Center Triangles}

\begin{lemma}[Open Three-Center Coverage Without Optional Breaks]\label{lem:open_triples_no_optional_breaks_coverage}
Every open unit $x \in L \setminus J$ ($f_x = 1, \delta_x = 1$, both layer orders nonempty) with $|N_Y(x) \cap T| = 3$, not already covered by Lemmas~\ref{lem:open_four_and_closed_six_coverage}, \ref{lem:marked_opposite_triangle_coverage}, or~\ref{lem:lower_opposite_triangle_coverage}, is covered to at least $1 = \delta_x$ using zero optional break supplements outside $\mathcal{J}$ and zero unbooked exterior rim thirds outside $\mathcal{H}$.
\end{lemma}
\begin{proof}
Let $P$ be $x$'s link path and $O$ be $x$'s link cycle (Definition~\ref{def:loaded_failure} and Definition~\ref{def:two_layer_completion}; open low-middle turns are already covered by Lemma~\ref{lem:open_four_and_closed_six_coverage}(3)), and let $k \in \{0, 1, 2\}$ count center ends of $P$ with multiplicity ($k = 2$ for a singleton center path). Basic face offers pay $\ge (6 - k)/6$ (Definition~\ref{def:allocation_positions}(i)), so $k = 0$ pays $1$; assume $k \in \{1, 2\}$.

\emph{Part 1: Mated open triples ($y \in N_Y(x) \cap L$).}
By Lemma~\ref{lem:matched_unit_load_le_one}, Theorem~\ref{thm:short_clique_boundary}, Lemma~\ref{lem:unit_double_two_mark_deletion}, and Lemma~\ref{lem:unit_double_neighbors_small_components}, $p_x \le 1$, both flanks of $xy$ at $x$ lie in $T$, and $Y[N_Y(x) \cap W]$ consists of disjoint cliques of size $\le 3$. Since $y$ uses one gap and $k$ center ends remove $k$ end-gaps, $7 - p_x \ge 6$ doubles lie in $\le 3 - k$ runs (plus $1$ if $O$ has no centers), forcing a double triangle $K$ and another double off $K$. Exactly as in Lemma~\ref{lem:closed_triple_mated_coverage} (via Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, Master Lemma~\ref{lem:master_m2}, Master Lemma~\ref{lem:master_m3}, Master Lemma~\ref{lem:master_m1}, Theorem~\ref{thm:loaded_minimum_properties}, Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}, and Lemma~\ref{lem:common_double_clique_lt_demand_sum}), $p_x = 1$ is excluded, and any unloaded $K$ enters the $9$-center identical-exterior rule (Lemma~\ref{lem:preliminary_owner_assignments}). Thus $p_x = 0$, $k = 1$ (basic offers $= 5/6$, shortage $\le 1/6$), $O = K$ is the unique (positively loaded) double triangle, and $P$ has two double pairs in distinct components, at least one touching a center $u_0 \in N_Y(x) \cap T$. Marking one double from each path pair and releasing $\{x, y\}$ gives $F$ ($|F| \ge 9, H \le 14$) where $K$ is a private charged $c$-unit triangle (Lemma~\ref{lem:double_pair_unit_connections_le_two} and Lemma~\ref{lem:residual_unit_leaf_potential}). A broken opposite face of $K$ supplies a booking in $\mathcal{H}$ (Definition~\ref{def:broken_region_requests} and Theorem~\ref{thm:unified_local_hall_placement}). If all three opposite faces of $K$ are wholly original: if all three third vertices lie in $T$, pay $3 \times \frac{1}{16} > \frac16$; if some third vertex is a double $s \in W \setminus N_Y(x)$ ($d_K(s) = 2, c_s \le 2$), note that $b_{u_0} \ge 4$ if $u_0 \in N_Y(y)$ sees all of $K$ (marking $k_1 \in K$ and a path double at $u_0$ with $\varepsilon = 1$ at $u_0$ forces $b_{u_0} - 3 \ge 1$), leaving $\le 2$ exterior $c$-units complete to $K$, so Lemma~\ref{lem:s5a_excess14_triangle_four_centers} with $v_* = s$ ($c_s \le 2 < 1 + d_K(s) = 3$) supplies $4$ contacts in $(N_F(i) \setminus \{s\}) \cap T$ at $1/16$ each ($4/16 > 1/6$).

\emph{Part 2: Isolated open triples with $O$ center-free.}
Here $O = K$ is a double triangle (Lemma~\ref{lem:unit_double_neighbors_small_components}), all $3$ centers lie on $P$, no neighbor has load $< p_x$ (Lemma~\ref{lem:lower_neighbor_triangle_nine_centers} off $K$; Lemma~\ref{lem:lower_opposite_triangle_coverage} on $K$), $p_x \in \{0, 1\}$ (Lemma~\ref{lem:local_min_load_two_double_matching}), and by Lemma~\ref{lem:marked_opposite_triangle_coverage} the $5 - p_x \in \{4, 5\}$ path doubles form disjoint cliques of size $\le 3$ complete to their bounding centers.
\begin{itemize}
\item \emph{$k = 1$, $P = (u, A, t, B, v, C)$ with $C \neq \emptyset$:} Need $1/2$ at $t$ or $v$ ($+ \frac13 + \frac16 = 1$). If $B \neq \emptyset$, $|A| + |B| + |C| \ge 4$ forces nonadjacent double flanks at $t$ or $v$, giving $1/2$ by Lemma~\ref{lem:ordinary_full_spoke_half_offers}. If $B = \emptyset$ ($A, C \neq \emptyset$ anticomplete), Lemma~\ref{lem:ordinary_full_spoke_half_offers} gives $1/2$ unless $t, v \in T_3$ both had $l_t, l_v \ge 4$; then Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} at $(x, v)$ makes $\{t\} \cup C$ a clique, giving $(x, t)$ nonadjacent common doubles across $A$ and $C$ against Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} at $l_t \ge 4$.
\item \emph{$k = 2$, $P = (u, A, t, B, v)$ with $A, B \neq \emptyset$ anticomplete, $|A| + |B| = 5 - p_x$:} Need $\ge 2/3$ at $t$ ($+ \frac16 + \frac16 \ge 1$). At $b_t \ge 5$, $t$ offers $2/3$; at $b_t = 4$, $t$ offers $3/4$ on $\{tx\}$ plus $2$ private doubles (Lemma~\ref{lem:double_triangle_two_private_members} if $\max(|A|, |B|) = 3$; or $H \le 16$ via Lemma~\ref{lem:residual_unit_leaf_potential}, Lemma~\ref{lem:double_pair_unit_connections_le_two}, Theorem~\ref{thm:short_clique_boundary}, and even $4$-cycle payment in $\GraphPoly_Y$ from Definition~\ref{def:graph_polynomial} if $|A| = |B| = 2, p_x = 1$). If $b_t = 3$, mark $M = \{a \in A, b' \in B\}$ at $(x, t)$: $\{|A|, |B|\} = \{3, 2\}$ leaves $2 + 1 = 3$ doubles in two anticomplete components outside $M \cup \{x\}$, violating Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair}; $\{|A|, |B|\} = \{3, 1\}$ ($p_x = 1, H \le 15$) forces $l_t = 1$ ($1 \ge 2/3$) by Lemma~\ref{lem:double_pair_unit_connections_le_two} and Lemma~\ref{lem:residual_unit_leaf_potential} ($16 > 15$); and $|A| = |B| = 2$ ($p_x = 1, H \le 15$) leaves an induced $3$-unit path $(a', t, b'')$ with $Q_{a'}, Q_{b''} \ge 2$, violating Lemma~\ref{lem:three_unit_path_charge_thresholds}.
\end{itemize}

\emph{Part 3: Isolated open triples with centers on both $P$ and $O$.}
Let $n$ and $j$ count cycle and path doubles ($n + j = 8 - g$, $g = p_x$). After taking immediate $1/2$ offers from Lemma~\ref{lem:ordinary_full_spoke_half_offers}, every unpaid owner has $n, j \le 4$ (Lemma~\ref{lem:unit_double_neighbors_small_components}) in one of three shapes: $1$ cycle center $v$ with $n \ge 2$ in $1$ run and $j$ in $1$ component ($k = 2$ distinct ends, or $k = 1$ with $v \in T_3, n \in \{2, 3\}$ clique); or $2$ cycle centers $r, v$ with all $n \ge 1$ cycle doubles in $1$ component and $1$ path-end center.
\begin{itemize}
\item At $g = 0$: $n = j = 4$ gives two anticomplete induced $4$-paths; Lemma~\ref{lem:unit_double_two_mark_deletion} at an inner double of one leaves the other at $H \le 13$, violating Lemma~\ref{lem:residual_unit_leaf_potential} ($\PiPot = 17$).
\item At $g > 0$ with no lower neighbor: Lemma~\ref{lem:unit_double_two_mark_deletion} forces cliques ($n, j \le 3$, excluding $g = 1$); at $g \ge 2$, Lemma~\ref{lem:local_min_load_two_double_matching} forces $n, j \le 2 \implies g \ge 4$, and a nonedge among the $8 - g \ge 3$ doubles gives $H \le 18 - 2g \le 10 < 12$ on $\ge 4$ vertices in Lemma~\ref{lem:residual_unit_leaf_potential}, contradicting Master Lemma~\ref{lem:master_m1}.
\item At $g > 0$ with a lower-load neighbor: connected link-order propagation (Lemma~\ref{lem:lower_neighbor_split_one_reservation} Step~1) gives an unloaded order and an unloaded center; Lemma~\ref{lem:lower_neighbor_release} and Lemma~\ref{lem:lower_neighbor_triangle_nine_centers} (every double component touches a center on $P$ or $O$, following any free path-end run inward) restrict doubles to private pairs ($p \le 1$) and singletons ($n, j \le 2 \implies g \in \{4, 5\}$), and positive orders have size $\le 3$ ($g = 4$) or $\le 2$ ($g = 5$) by~\eqref{eq:s5a_complement_excess} as in Lemma~\ref{lem:lower_neighbor_split_one_reservation} Step~4.
  \begin{itemize}
  \item \emph{One cycle center $v$:} $n = 2$ (private pair $ab$, so $O = (v, a, b)$ is unloaded), $P$ has $8 - g \in \{4, 3\}$ vertices so is also unloaded, and Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep} forces $b_v \ge 4$. If $k = 1$, $v$ pays $\frac34 + \frac13 + \frac16 = \frac54 > 1$ on $\{vx, va, vb\}$; if $k = 2$, $v$ takes a unit-cost reservation of $1$ on $\{vx, va, vb\}$ (with $2$ unloaded path-center marks, already counted in $k_{\mathrm{total}}(v) \le 1$ at $b_v = 4$ by Lemma~\ref{lem:lower_neighbor_split_one_reservation}(4)).
  \item \emph{Two cycle centers $r, v$:} $n, j \ge 1$ ($j = 0 \implies n \ge 3 > 2$), so $k = 1$ ($\ge 1/6$ on $P$) and $O$ has $2 + n$ vertices ($4$ at $g = 4$, $\ge 3$ at $g = 5$), hence is unloaded. If $n = 2$ in two gaps, Lemma~\ref{lem:excess_twelve_unit_cliques_and_double_indep} gives $b_r, b_v \ge 4$ ($\frac12 + \frac12 = 1$). If $n = 2$ in one gap $(r, a, b, v)$, cross edge $rb$ or $va$ forces $b_r \ge 4$ or $b_v \ge 4$ ($\frac12 + \frac13 + \frac16 = 1$), else nonadjacent flanks give $\frac12 + \frac12 = 1$. Finally, if $n = 1$ ($j = 2, g = 5$), $O$ is the unloaded triangle $(r, w, v)$ ($rv \in E(Y)$); for any low $u \in \{r, v\} \cap T_3$, marking the other unloaded cycle center $u'$ in Lemma~\ref{lem:charged_residual_double_at_most_three_units} retains $w$ and gives $l_u + 1 \le 4 \implies l_u \le 3$, so Lemma~\ref{lem:ordinary_full_spoke_half_offers} pays $\frac12 + \frac12 = 1$. \qedhere
  \end{itemize}
\end{itemize}
\end{proof}

\begin{lemma}[Mated Closed Four- and Five-Center Coverage with a Double Triangle]\label{lem:mated_four_five_with_triangle_coverage}
Every mated closed unit $x \in L$ ($f_x = 0, \delta_x = 2$) with $|N_Y(x) \cap T| \in \{4, 5\}$, unit mate $y \in N_Y(x) \cap L$, and a double triangle $K \subseteq N_Y(x) \cap W$ is covered to at least $2 = \delta_x$:
\begin{enumerate}[label=(\arabic*)]
\item if $p|_K \equiv 0$, by a $9$-center identical-exterior assignment on $K$ (omitting direct offers);
\item if $p|_K \ge 1$ ($p_x = 0$, $K$ unique) and some $z \in N_Y(x) \cap T$ touches $K$, either by $1$ on $4$ full positions $\{ux\} \cup \{u i : i \in K\}$ at a touching high center $u \in N_Y(x) \cap T_{\ge 4}$ plus $\ge 3 \times \frac13 = 1$, or by $12 \times \frac{1}{16} = \frac34$ off $N_Y(x) \cap T$ plus $\ge 4 \times \frac13 > 2$;
\item if $p|_K \ge 1$ and no center in $N_Y(x) \cap T$ touches $K$, either by $18 \times \frac{1}{18} = 1$ ($\pi \ge 5$) from $K$ plus $\ge 4 \times \frac13 > 2$ when $E = N_Y(x) \setminus (K \cup \{y\})$ is not a clique, or by $\frac34$ on $\{ux, u d_1, u d_2\}$ at a high center $u \in E \cap T_{\ge 4}$ plus $4 \times \frac13 > 2$ when $E$ is a $7$-clique of $5$ centers and $2$ private doubles $\{d_1, d_2\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:matched_unit_load_le_one} and Lemma~\ref{lem:unit_deficit_identity} (Definition~\ref{def:loaded_failure} and Definition~\ref{def:two_layer_completion}), $p_x \le 1$, $|L| \ge 1 + 4 = 5$, and $|N_Y(x) \cap W| = 10 - p_x - |N_Y(x) \cap T| \ge 4$ supplies $\ge 1$ double off $K$. Exactly as in Lemma~\ref{lem:closed_triple_mated_coverage} (via Theorem~\ref{thm:short_clique_boundary}, Lemma~\ref{lem:unit_double_two_mark_deletion}, Lemma~\ref{lem:unit_double_neighbors_small_components}, Lemma~\ref{lem:common_double_clique_lt_demand_sum}, and Master Lemmas~\ref{lem:master_m1}, \ref{lem:master_m2}, and~\ref{lem:master_m3} with $|F| \ge 10$), double components at $x$ are cliques of size $\le 3$ complete to any touching center of $x$; unloaded $K$ enters Lemma~\ref{lem:preliminary_owner_assignments} in~(1); otherwise $p|_K \ge 1$, Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} forces $p_x = 0$, $K$ unique, $\ge 2$ unloaded doubles off $K$, and no center $z \in N_Y(x) \cap T$ touching $K$ can see any double in $(N_Y(x) \cap W) \setminus K$ (marking $k_1 \in K$ and that double with $\varepsilon = 1$ at $z$ gives $H \le 12$, contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} on $K \setminus \{k_1\}$).

\emph{Case 1: Some $z \in N_Y(x) \cap T$ touches $K$.}
Mark $I = \{z, w\}$ ($w \in (N_Y(x) \cap W) \setminus K$, $zw \notin E(Y)$, $\varepsilon = 0$) and release $\{x, y\}$: on $F = Y \setminus (\{x, y\} \cup I)$ ($|F| \ge 10, H \le 14$), $K$ is a private $c$-unit triangle (Lemma~\ref{lem:double_pair_unit_connections_le_two} and Lemma~\ref{lem:residual_unit_leaf_potential}) with $Q|_K \ge 2$ (from $p|_K \ge 1$ and $z$). No fourth $c$-unit $u_4 \in V(F) \setminus K$ is complete to $K$: if $U_4 = K \cup \{u_4\}$ were a $4$-clique of $c$-units, every vertex of $V(F) \setminus U_4$ has $Q \le 6$ (omitting a vertex of $Q \ge 7$ leaves $|F'| \ge 9, H' \le 13$ with $4$ connected $c$-units, violating Lemma~\ref{lem:excess_thirteen_unit_component_le_three}); lower deletion equalizes $Q|_{U_4} \equiv \alpha \ge 2$ (releasing $3$ vertices, excess $\le 14 + 6 - 12 = 8$), and merging either a partial contact $r \in N_F(i) \setminus (U_4 \cup N_F(j))$ with $j \in U_4$ at $i$ or two nonadjacent vertices of $N_F(i) \setminus U_4$ at $i$ (caps $\ge 4 + 4 = 8 \ge 10 - \alpha$, releasing $3$ or $4$ vertices of $U_4$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, excess $\le 10$) forces $C_4 = U_4 \cup N_F(U_4)$ to be a $(12 - \alpha)$-clique ($4 \le \alpha \le 8$ by Theorem~\ref{thm:no_biplanar_k9}) of excess $\ge (12 - \alpha)(\alpha - 1)/2 \ge 12$, contradicting $|V(F) \setminus C_4| \ge 10 - 8 = 2 \implies \PiPot_F \ge 9$. Applying Lemma~\ref{lem:s5a_excess14_triangle_four_centers} to $K \subseteq F$ ($Q|_K \ge 2$) yields $4$ contacts $T_i \subseteq S'_i \cap T$ per $i \in K$: if any $u \in N_Y(x) \cap T$ lies in $\bigcup_{i \in K} T_i$, then $u$ is complete to $K$ so $c_u \ge 3 \implies b_u \ge 4$, paying $1$ on $\{ux\} \cup \{u i : i \in K\}$ (needing no flank side even beside $y$, Definition~\ref{def:allocation_positions}(ii)) $+ \ge 3 \times \frac13 \ge 2$; otherwise all $12$ contacts avoid $N_Y(x) \cap T$ and pay $12 \times \frac{1}{16} + \ge 4 \times \frac13 > 2$ in~(2).

\emph{Case 2: No center in $N_Y(x) \cap T$ touches $K$.}
Then $K$ is one entire link cycle, and $E = N_Y(x) \setminus (K \cup \{y\})$ forms a path on the $y$-cycle. If $E$ is not a clique, an induced $3$-path in $E$ has center middle $z \in E \cap T$; marking its ends with $\varepsilon = 1$ at $z$ gives $|F| \ge 10, H \le 13$, where $K$ is charged and private (Lemma~\ref{lem:excess_thirteen_unit_component_le_three}), so Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2)(ii) pays $18 \times \frac{1}{18} + \ge 4 \times \frac13 > 2$. Finally, if $E$ is a clique, uniqueness of $K$ forces $E$ to be a $7$-clique of $5$ centers and $2$ doubles $\{d_1, d_2\}$ (private to $x$ by marking any $r \in E \cap T$ and $k_1 \in K$ at $H \le 13$ and applying Lemma~\ref{lem:double_pair_unit_connections_le_two} and Lemma~\ref{lem:three_unit_path_charge_thresholds}). Not all $5$ centers of $E \cap T$ can be low: if $E \cap T \subseteq T_3$, pick $u \in E \cap T$ flanking $xy$ ($u \in N_Y(x) \cap N_Y(y)$) and mark $r \in (E \cap T) \setminus \{u\}$ together with $k_1 \in K$ ($|F| \ge 10, H \le 13$). Then $c_u = 3 - 2 = 1$, making $U' = \{u, d_1, d_2\}$ a charged $c$-unit triangle ($Q_{d_1}, Q_{d_2} \ge 1$ from $r$) complete to the $3$ remaining unmarked centers $E_3 := (E \cap T) \setminus \{u, r\}$. In the minimum strict extension $X \supsetneq U'$ of Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2)(ii) ($q|_{U'} \equiv 2$), $d_{F \setminus X}(d_1) = q_{d_1} - Q_{d_1} \le 2 - 1 = 1$, so at least two vertices $w \in E_3$ remain in $X$ and satisfy $w \in (N_X(d_1) \setminus U') \cap (N_X(d_2) \setminus U')$, contradicting the disjointness of the three exterior lists in Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2)(ii). Hence some $u \in E \cap T$ has $b_u \ge 4$ and pays $\frac34$ on $\{ux, u d_1, u d_2\}$ plus $4 \times \frac13 = \frac{25}{12} > 2$ in~(3).
\end{proof}

\section{Simultaneous Discharging Allocation II: Four- and Five-Center Owners and Recipient Capacities}\label{sec:four-five-capacities}

In the preceding section we established simultaneous discharging rules covering every unit $x \in L$ with an empty original layer, every member of the break-supplement family $J$, every positive-deficit unit with $|N_Y(x) \cap T| \le 2$ or $|N_Y(x) \cap T| \ge 6$, every open unit ($f_x = 1$), every closed three-center unit, every closed unit having a strictly lower-load neighbor, and every mated closed four- or five-center unit whose double neighborhood contains a triangle. The remaining positive-deficit units fall into two families:
\begin{enumerate}[label=(\roman*)]
\item mated closed units $x \in L$ ($f_x = 0$, $\delta_x = 2$, $N_Y(x) \cap L = \{y\}$) with $|N_Y(x) \cap T| \in \{4, 5\}$ and triangle-free double neighborhood $Y[N_Y(x) \cap W]$; and
\item isolated closed units $x \in L$ ($f_x = 0$, $\delta_x = 2$, $N_Y(x) \cap L = \emptyset$) with $|N_Y(x) \cap T| \in \{4, 5\}$ and locally minimal load ($p_v \ge p_x$ for all $v \in N_Y(x)$).
\end{enumerate}
In this section we discharge both remaining families unconditionally, verify simultaneous recipient capacity bounds at every low center ($b_z = 3$) and every high center ($b_z \ge 4$) with zero global common-allowance spending ($g_0 = 0$), and deduce that no connected finite simple biplanar graph of minimum degree at least $11$ fails cap $10$.

\subsection{Triangle-free mated four- and five-center owners}

\begin{lemma}[Triangle-free mated closed four- and five-center owners]\label{lem:mated_four_five_triangle_free_coverage}
Let $(Y, p)$ be a least-order loaded failure inside $D$ as in Definition~\ref{def:loaded_failure} and Theorem~\ref{thm:loaded_minimum_properties}, equipped with a counting-only two-layer completion $(\widetilde{H}_1, \widetilde{H}_2)$ (Definition~\ref{def:two_layer_completion}) and the position accounts of Definition~\ref{def:allocation_positions}. Let $x \in L$ be a closed unit ($f_x = 0$, $\delta_x = 2$) with a unit mate $y \in N_Y(x) \cap L$, $|N_Y(x) \cap T| \in \{4, 5\}$ active center neighbors, and no triangle in $Y[N_Y(x) \cap W]$. Then $p_x = 0$, $Y[N_Y(x) \cap W]$ is a matching and isolated vertices, and $x$ receives total allocated payment at least $\delta_x = 2$ by combining its basic full-spoke offers of $1/3$ with:
\begin{enumerate}[label=(\alph*)]
\item private double-spoke replacement offers at high centers $z \in N_Y(x) \cap T_{\ge 4}$, paying $3/4$ on $3$ full positions ($zx$ plus $2$ double spokes private to $x$ among all units in $Y$, omitting direct flank half-sides) or $1$ on $4$ full positions at $b_z = 4$ and $3$ full positions at $b_z \ge 5$ ($zx$ plus $3$ private double spokes, or $2$ at $b_z \ge 5$);
\item ordinary full-spoke offers of $1/2$ on non-mate-flanked spokes ($2$ nonunit flanks) at high centers $b_z \ge 4$ or low centers $b_z = 3$ with $l_z \le 3$; and
\item full-spoke offers of $2/3$ on non-mate-flanked spokes ($2$ nonunit flanks) at low centers $b_z = 3$ with $l_z \le 2$ (where $\pi_z \le 1$ forces at most $d \le 9$ deferred private double positions at $z$).
\end{enumerate}
\end{lemma}
\begin{proof}
Work in $(Y, p)$ under Definitions~\ref{def:loaded_failure}, \ref{def:two_layer_completion}, and~\ref{def:allocation_positions}. By Theorem~\ref{thm:unit_sites_matching}, $y$ is the unique unit neighbor of $x$ in $Y$, and by Theorem~\ref{thm:short_clique_boundary} adjacent units share no common double, so $N_Y(x) \cap N_Y(y) \cap W = \emptyset$. In particular, on the link cycle $\mathcal{L}_1(x)$ containing $y$, both cyclic flanks $r, s$ of $y$ belong to $N_Y(x) \cap T$. Write $G := Y[N_Y(x) \setminus \{y\}]$.

\medskip
\noindent\textbf{Step 1: Simplicial doubles and the two-mark mate reduction.}
For every double $w \in V(G) \cap W$, we claim that $N_G(w) = N_Y(w) \cap N_Y(x)$ is a clique. Otherwise, choose two nonadjacent common neighbors $B \subseteq N_Y(w) \cap N_Y(x)$ and apply Lemma~\ref{lem:unit_double_two_mark_deletion} to the $(1, 2)$-edge $xw$. Since $y \notin N_Y(w)$, we have $y \notin B$, so $y$ survives in $R = Y \setminus (\{x, w\} \cup B)$ with residual demand $c_y = b_y - d_{\{x, w\}}(y) = 1 - 1 = 0$, contradicting $c > 0$ on $R$. Because $Y[N_Y(x) \cap W]$ is triangle-free by hypothesis, it follows that $Y[N_Y(x) \cap W]$ is a matching and isolated vertices, every vertex of $V(G) \cap W$ is simplicial in $G$, every center in $V(G) \cap T$ touching one member of a double pair sees both members, and any two centers in $V(G) \cap T$ touching a common double in $V(G) \cap W$ are adjacent in $Y$.

Next, let $I = \{i_1, i_2\} \subseteq V(G)$ be any pair of nonadjacent nonunit neighbors of $x$, and let $Z \subseteq N_G(i_1) \cap N_G(i_2) \cap T$ be any clique of centers (possibly $Z = \emptyset$). By Theorem~\ref{thm:loaded_minimum_properties}, $p_{i_1}, p_{i_2} \le 5$, so the caps $10 - p_{i_1}, 10 - p_{i_2} \ge 5$ sum to $(10 - p_{i_1}) + (10 - p_{i_2}) \ge 10$. Apply Theorem~\ref{thm:clique_merge_and_cyclic_omissions} to merge $i_1$ and $i_2$ into a single vertex $m$ while suppressing one duplicate spoke at each vertex of the common clique $\{x\} \cup Z$ and retaining all other edge multiplicities (including any spokes from $y$ to $I$). In the merged loopless multigraph, $x$ has degree $d_Y(x) - 1 = 10 - p_x$ matching its cap; releasing $x$ at full degree reduces the multigraph degree of $y$ to $d_Y(y) - 1 = 10 - p_y$ matching $y$'s cap; releasing $y$ at full degree and then specializing the merged variable $x_m = 0$ (whose merged cap $(10 - p_{i_1}) + (10 - p_{i_2}) - 10 \ge 0$ is nonnegative) yields cap-$(10 - Q)$ failure on $F := Y \setminus (\{x, y\} \cup I)$ with integral charges and residual demands
\[
  Q = p|_F + d_I - \mathbf{1}_Z, \qquad c = b|_F - d_{\{x, y\}} - \mathbf{1}_Z.
\]
Clearly $0 \le Q \le p|_F + d_{Y \setminus F}$ and $Q_v \le 5 + 2 = 7$ for all $v \in F$. For every nonempty subset $B \subseteq F$, write $S := Y \setminus (B \cup I) = (F \setminus B) \sqcup \{x, y\}$. Using $\DelPot(S) = 4|S| + b(S) - e_Y(S) = e_Y(S) + e_Y(S, B \cup I) + p(S) - 6|S|$ and $e_Y(I) = 0$, expanding $h = e_Y(Y) + p(Y) - 6|Y|$ yields the exact subset-excess identity
\begin{equation}\label{eq:s5b_mated_two_mark_excess}
  e_F(B) + Q(B) - 6|B| = h + 12 - p(I) - \DelPot\bigl(Y \setminus (B \cup I)\bigr) - |B \cap Z|.
\end{equation}
For $B = F$, $Y \setminus (F \cup I) = \{x, y\}$ is a unit edge with $\DelPot(\{x, y\}) = 4(2) + 2 - 1 = 9$, giving whole excess
\[
  H := \PiPot_F(F) = e_F(F) + Q(F) - 6|F| = h + 3 - p(I) - |Z|.
\]
For every proper nonempty $B \subsetneq F$, $|Y \setminus (B \cup I)| = |F \setminus B| + 2 \ge 3$ is proper in $Y$, so $\DelPot(Y \setminus (B \cup I)) \ge 12$ by Theorem~\ref{thm:loaded_minimum_properties} and hence $e_F(B) + Q(B) - 6|B| \le h \le 11$; for $|B| \in \{1, 2\}$, $Q \le 7$ implies $e_F(B) + Q(B) \le 6|B| + \min(4|B|, 11)$. Moreover, $p_x \le 1$ by Lemma~\ref{lem:matched_unit_load_le_one}, so $|V(G)| = 10 - p_x \ge 9$, while $|L| = 12 - h + \sigma + \xi \ge 1 + |T| \ge 5$ by Lemma~\ref{lem:unit_deficit_identity}; as $V(G) \cap L = \emptyset$, we have $|Y| \ge |V(G)| + |L| \ge 14$ and $|F| = |Y| - 4 \ge 10 \ge 9$. By least-order minimality of $(Y, p)$ (Theorem~\ref{thm:loaded_minimum_properties}), every proper induced subgraph of $F$ survives at caps $10 - Q$ and $F$ itself must violate the excess-$11$ bound, forcing $H = h + 3 - p(I) - |Z| \ge 12$. By Lemma~\ref{lem:reciprocal_reversal} and Master Lemma~\ref{lem:master_m1}, $(F, Q, c)$ is a positive nonpaying charged restriction ($c_v \ge 1$ for all $v \in F$) satisfying $\PiPot_F(A) \ge 12$ whenever $|A| \ge 3$.

\medskip
\noindent\textbf{Step 2: Proof that $p_x = 0$ and the pair-privacy criterion.}
Suppose for contradiction that $p_x = 1$ (the maximum allowed by Lemma~\ref{lem:matched_unit_load_le_one}). On the two-vertex unit edge $U = \{x, y\}$, $\coeff{x_x^0 x_y^1}{(x_y - x_x)} = 1 \neq 0$ is short by one solely at $x$ ($0 = b_x - 1$, $1 = b_y$), so Theorem~\ref{thm:short_clique_boundary} gives $p_v \ge p_x = 1$ for every $v \in V(G)$. Then every nonadjacent pair $I \subseteq V(G)$ has $p(I) \ge 2$, and $12 \le H = h + 3 - p(I) - |Z| \le 12 - |Z|$ forces $|Z| = 0$ and $H = 12$. Hence every center in $V(G) \cap T$ also has its neighborhood in $G$ a clique, so $G$ is a disjoint union of cliques. Deleting $y$ from $\mathcal{L}_1(x) \sqcup \mathcal{L}_2(x)$ leaves one connected path and one connected cycle covering $V(G)$, so $G$ has at most two clique components, each containing at most two doubles. Since $|V(G) \cap W| = 9 - |N_Y(x) \cap T| \in \{4, 5\}$, this forces $|N_Y(x) \cap T| = 5$ and two clique components of $G$, each containing a double pair (and at least two centers, hence at least one center). Choosing $I$ to consist of one center from the first clique and one double from the second clique (with $Z = \emptyset$) produces $H = 12$, where the double pair in the first clique survives as a $c$-unit edge whose endpoints both have charge $Q \ge p + 1 \ge 2$, contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}. Therefore $p_x = 0$ and $|V(G)| = 10$.

Call a double pair $\{a, b\} \subseteq V(G) \cap W$ \emph{private} if $N_Y(a) \cap L = N_Y(b) \cap L = \{x\}$, and call a vertex $z \in V(G)$ \emph{universal in $G$} if $N_G(z) = V(G) \setminus \{z\}$ (note that $V(G)$ cannot be a clique because $|V(G)| = 10$ contradicts Theorem~\ref{thm:no_biplanar_k9}). If a center $z \in V(G) \cap T$ touching $\{a, b\}$ misses any vertex $v \in V(G) \setminus \{z\}$, then $v \notin \{a, b\}$ (by Step 1) and taking $I = \{z, v\}$ with $Z = \emptyset$ gives $H = h + 3 - p(I) \le 14$, where $a, b$ survive as adjacent $c$-units with positive charges $Q_a, Q_b \ge 1$. Any unit $u \in L \setminus \{x, y\}$ touching $\{a, b\}$ survives in $F$ as a $c$-unit and misses at least one of $a, b$ by Lemma~\ref{lem:double_pair_unit_connections_le_two} (since $ab \in E(Y)$ and $\{x, y\}, \{u\}$ are distinct components of $Y[L]$), forming an induced $3$-vertex $c$-unit path $\{u, a, b\}$ with positive charges at $H \le 14$, contrary to Lemma~\ref{lem:three_unit_path_charge_thresholds}. Consequently, if $\{a, b\}$ is non-private, then every center in $V(G) \cap T$ touching $\{a, b\}$ is universal in $G$.

\medskip
\noindent\textbf{Step 3: Four active centers ($|N_Y(x) \cap T| = 4$).}
Here $|V(G) \cap W| = 6$. The cycle $\mathcal{L}_2(x)$ off $y$ has length at least $3$ and cannot consist solely of doubles (components of $Y[V(G) \cap W]$ have size $\le 2$), so $\mathcal{L}_2(x)$ contains at least one center, while $\mathcal{L}_1(x)$ contains $r, s$ ($\ge 2$ centers). Removing $y$ and the $4$ centers splits $\mathcal{L}_1(x) \setminus \{y\}$ and $\mathcal{L}_2(x)$ into $3$ double gaps of size $\le 2$ summing to $6$, hence three disjoint anticomplete double pairs $P_1, P_2, P_3$.

First, any center $z \in V(G) \cap T$ incident to two distinct double pairs $P_\alpha, P_\beta$ is high ($b_z \ge 4$): taking one mark in $P_\alpha$ and one in $P_\beta$ with $Z = \{z\}$ gives $H \le 13$; if $b_z = 3$, positivity $c_z = 3 - d_{\{x, y\}}(z) - 1 \ge 1$ forces $yz \notin E(Y)$ and $c_z = 1$, so $z$ together with the two unmarked partners of $P_\alpha, P_\beta$ induces a $3$-vertex $c$-unit path at $H \le 13$ positively charged at both ends, contradicting Lemma~\ref{lem:three_unit_path_charge_thresholds}. Second, at most two centers in $V(G)$ can be universal in $G$, since three universal centers $Z$ on marks from two distinct pairs would give $H = h + 3 - p(I) - 3 \le 11$, impossible.
\begin{itemize}
\item \emph{Split $3 + 1$ ($3$ centers $r, z, t$ on $\mathcal{L}_1(x)$ bounding $P_1, P_2$ off $y$, and $1$ center $v$ on $\mathcal{L}_2(x)$ bounding $P_3$):} The middle center $z$ bounds $P_1$ and $P_2$, so $b_z \ge 4$. If both $P_1, P_2$ are private, $z$ sees $4$ private doubles. If at least one of $P_1, P_2$ is non-private, $z$ is universal in $G$ (seeing all $6$ doubles), and at most one of $P_1, P_2, P_3$ can be non-private because the union of any two of the bounding center sets $\{r, z\}$, $\{z, t\}$, $\{v\}$ contains at least $3$ centers, which by Step 2 cannot all be universal. Thus at least two pairs ($4$ doubles) are private and adjacent to $z$. Replacing $z$'s basic offer by $1$ on $4$ full positions ($zx$ plus $3$ private double spokes at $b_z = 4$, or $3$ positions at $b_z \ge 5$) and retaining $1/3$ at $r, t, v$ (Lemma~\ref{lem:open_four_and_closed_six_coverage}) yields $1 + 3 \times \frac{1}{3} = 2$.
\item \emph{Split $2 + 2$ ($2$ centers $r, s$ with $P_1$ on $\mathcal{L}_1(x)$, and $2$ centers $u, v$ alternating with $P_2, P_3$ on $\mathcal{L}_2(x)$):} Both $u$ and $v$ bound $P_2$ and $P_3$, so $b_u, b_v \ge 4$. If $P_2$ or $P_3$ is private, both $u$ and $v$ see that private pair; if both $P_2$ and $P_3$ are non-private, then $u, v$ are universal in $G$, forcing $P_1$ to be private (else $r, s$ would also be universal, giving $4 \ge 3$ universal centers), and $u, v$ both see $P_1$. Hence $u$ and $v$ each offer $3/4$ on $3$ full positions (direct unit spoke plus $2$ private double spokes, distinct edges at $u$ and $v$), and $r, s$ offer $1/3$ each, giving $\frac{3}{4} + \frac{3}{4} + \frac{1}{3} + \frac{1}{3} = \frac{13}{6} > 2$, truncated to $2$.
\end{itemize}

\medskip
\noindent\textbf{Step 4: Five active centers ($|N_Y(x) \cap T| = 5$).}
Here $|V(G) \cap W| = 5$, inducing a matching and isolates in $G$, and $\mathcal{L}_2(x)$ contains at least one center. Because every double in $V(G)$ is simplicial in $G$, every nonsimplicial vertex of $G$ belongs to $V(G) \cap T$.

Let $z \in V(G) \cap T$ be a low center ($b_z = 3$) that is nonsimplicial in $G$, and choose two nonadjacent neighbors $I = \{i_1, i_2\} \subseteq N_G(z)$ in Step 1 with $Z = \{z\}$. Positivity $c_z = 3 - d_{\{x, y\}}(z) - 1 \ge 1$ gives $yz \notin E(Y)$; in particular $z \notin \{r, s\}$, so $xz$ is a full spoke with two nonunit flanks. Applying the unconditional low-center common-pair bound of Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} to $z, x$ and the nonadjacent common nonunit pair $I \subseteq N_Y(z) \cap N_Y(x)$, the set $A_0 := ((N_Y(z) \cap L) \cup (N_Y(z) \cap N_Y(x) \cap W)) \setminus (I \cup \{x\})$ satisfies $|A_0| \le 2$ (the alternative of $3$ pairwise-adjacent doubles is impossible because $Y[N_Y(x) \cap W]$ is triangle-free). Since $(N_Y(z) \cap L) \setminus \{x\} \subseteq A_0$, we obtain $l_z - 1 \le |A_0| \le 2$, so $l_z \le 3$, and $z$ offers at least $1/2$ on $xz$ (as at $l_z \le 3$ with two nonunit flanks in Lemma~\ref{lem:ordinary_full_spoke_half_offers}). Moreover, if this nonsimplicial low center $z$ touches a double pair $\{a, b\} \subseteq V(G) \cap W$, then $z$ sees both $a$ and $b$, and some $w_0 \in N_G(z)$ must miss an endpoint of $\{a, b\}$, say $a$ (otherwise $N_G(z)$ would lie inside the closed neighborhood $N_G[a]$ of the simplicial double $a$, a clique, contradicting that $z$ is nonsimplicial in $G$). Applying Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} with the nonadjacent common nonunit pair $I' = \{w_0, a\}$ retains $b \in A'_0$, giving $(l_z - 1) + 1 \le |A'_0| \le 2$ and hence $l_z \le 2$. At $b_z = 3, l_z \le 2$ with two nonunit flanks, $z$ offers $2/3$ (already present at $l_z = 1$ or $\pi_z \ge 2$ in Lemma~\ref{lem:open_four_and_closed_six_coverage}; when $l_z = 2$ and $\pi_z \le 1$, the two nonunit flanks include at least $2 - \pi_z$ non-deferred doubles, so $z$ has at most $d \le 13 - 2 - \pi_z - (2 - \pi_z) = 9$ deferred positions), paying $\frac{2}{3} + 4 \times \frac{1}{3} = 2$.

Similarly, if any high center $z \in V(G) \cap T_{\ge 4}$ touches a private double pair, it offers $3/4$ on $3$ full positions, giving $\frac{3}{4} + 4 \times \frac{1}{3} = \frac{25}{12} > 2$. Assume henceforth that no nonsimplicial low center touches any double pair and no high center touches a private double pair. Delete $y$ and its two center flanks $r, s$ from $\mathcal{L}_1(x) \sqcup \mathcal{L}_2(x)$, leaving a path $P = \mathcal{L}_1(x) \setminus \{r, y, s\}$ and the cycle $C = \mathcal{L}_2(x)$. Every center in $P \cup C$ has two nonunit flanks at $x$, so every nonsimplicial center in $P \cup C$ offers at least $1/2$ (by Lemma~\ref{lem:ordinary_full_spoke_half_offers} at $b_z = 4$, Lemma~\ref{lem:open_four_and_closed_six_coverage} at $b_z \ge 5$, and $l_z \le 3$ above at $b_z = 3$). If $P \cup C$ contains at least two nonsimplicial centers, they pay $2 \times \frac{1}{2} + 3 \times \frac{1}{3} = 2$.

Suppose finally that $P \cup C$ contains at most one nonsimplicial center, and delete it too if present. In each remaining connected piece, every vertex is simplicial in $G$, so a shortest path within the piece cannot have length $2$ without a shortcut; thus each piece is a clique in $G$ and contains at most $2$ doubles. Because all $5$ doubles of $V(G)$ remain, at least $3$ pieces are required; hence $P$ must contain a unique nonsimplicial center $t$ splitting $\mathcal{L}_1(x)$ into cyclic order $(y, r, A, t, B, s)$ with nonempty cliques $A, B \subseteq V(G)$, while $C = \mathcal{L}_2(x)$ is a third clique, and $(|A \cap W|, |B \cap W|, |C \cap W|)$ is a permutation of $(2, 2, 1)$. The vertex of $A$ flanking $t$ on $\mathcal{L}_1(x)$ is simplicial in $G$ and adjacent both to $t$ and to all of $A$, so $t$ is complete to $A$; symmetrically, $t$ is complete to $B$. Since $A$ or $B$ contains a double pair, the nonsimplicial center $t$ touches a double pair; therefore $t$ cannot be low, nor can that pair be private, so $t$ is a high center that is universal in $G$ (Step 2). Because the universal high center $t$ touches both double pairs in $V(G)$, neither double pair can be private (else $t$ would pay $3/4$), and hence by Step 2 \emph{every} center in $V(G)$ touching either double pair is universal in $G$ (and thus nonsimplicial in $G$, as $G$ has $5$ doubles and no $3$-clique of doubles). If $C$ contained a double pair, then since $|C| \ge 3$ and $|C \cap W| = 2$, $C$ would contain a center touching that pair, contradicting that all vertices of $C$ are simplicial in $G$. Thus $|C \cap W| = 1$ and both $A$ and $B$ contain double pairs. By simpliciality of the endpoints of $A$ and $B$ flanking $r$ and $s$ on $\mathcal{L}_1(x)$, $r$ touches the double pair in $A$ and $s$ touches the double pair in $B$, so $r$ and $s$ are also universal in $G$. Choosing one double from the pair in $A$ and one from the anticomplete pair in $B$ as marks $I$ with universal $3$-clique $Z = \{r, t, s\}$ in Step 1 yields $H = h + 3 - p(I) - 3 \le 11$, contradicting $H \ge 12$.
\end{proof}

\subsection{Low-center raises, exclusion of \texorpdfstring{$(1, 5)$}{(1, 5)}, and Vandermonde gap separation}

\begin{lemma}[Low-center half offers, exclusion of $(1,5)$, and Vandermonde gap separation]\label{lem:low_center_exclusive_raises_and_gap_separation}
Let $(Y, p)$ be as in Definition~\ref{def:loaded_failure} and Theorem~\ref{thm:loaded_minimum_properties}, with two-layer completion $(\widetilde{H}_1, \widetilde{H}_2)$ (Definition~\ref{def:two_layer_completion}), broken-region requests (Definition~\ref{def:broken_region_requests}), and center positions (Definition~\ref{def:allocation_positions}) under the lower-neighbor and open-triple schedules of Lemmas~\ref{lem:lower_neighbor_split_one_reservation} and~\ref{lem:open_triples_no_optional_breaks_coverage}. At each low center $z \in T_3$ ($b_z = 3$, $d_Y(z) = 13 - p_z$), retain all stronger existing direct offers ($1$ or $4/3$ at $l_z = 1$, $2/3$ at $l_z = 2$, and selected open turns at $l_z = 3$) and grant $1/2$ ($3$ sixth-points) by the following two rules:
\begin{enumerate}[label=\textbf{Rule \arabic*:}, leftmargin=*]
\item If $l_z \le 3$, every full spoke $xz$ ($x \in N_Y(z) \cap L$) with two nonunit flanks receives $1/2$.
\item If $l_z \ge 4$, every remaining isolated closed $4$- or $5$-center owner $x \in N_Y(z) \cap L$ having at least two distinct common doubles $a, b \in N_Y(z) \cap N_Y(x) \cap W$ \emph{exclusive} to $x$ at $z$ ($N_Y(a) \cap N_Y(z) \cap L = N_Y(b) \cap N_Y(z) \cap L = \{x\}$, whether or not $a, b$ are the link flanks of $xz$) receives $1/2$, occupying the $3$ whole positions $zx, za, zb$ at $z$ and omitting $x$'s direct flank half-sides at $z$.
\end{enumerate}
For $z \in T_3$ with $l = l_z \ge 4$, let $A$ be the number of Rule~2 raises at $z$, let $d$ be the number of deferred private double positions at $z$, and when $l \ge 5$ let $B$ and $C$ be the numbers of remaining counted full ($2$-face) and one-face ($1$-face) direct unit spokes at $z$. Then:
\begin{enumerate}[label=(\alph*)]
\item At $l = 4$, $d \le 9 - p_z - 2A$ and direct spending is at most $8 + A$ sixth-points; at $l \ge 5$, $N_Y(z) \cap L$ is independent, direct spending is $H_0 := 3A + 2B + C$ sixth-points, and $H_0 + \frac{1}{2}C + d \le 13 - p_z$. Measuring capacity $2 = 12$ sixth-points and pricing deferred contacts as in Lemmas~\ref{lem:preliminary_owner_assignments}, \ref{lem:marked_opposite_triangle_coverage}, and~\ref{lem:lower_opposite_triangle_coverage}, total spending at $z$ can exceed $12$ sixth-points only when $p_z = 0$ and either $l = 4, A = 4, d = 1$, or $l \ge 5, C = 0$ with
\[
  \begin{aligned}
    d = 0, \quad 3A + 2B = 13 &\implies (A, B) \in \{(1, 5), (3, 2)\}, \\
    \text{or}\quad d = 1, \quad 3A + 2B = 12 &\implies (A, B) \in \{(0, 6), (2, 3)\},
  \end{aligned}
\]
and every such overrun is at most $1$ sixth-point ($1/6$).
\item The configuration $(A, B) = (1, 5)$ (and more generally any Rule~2 raise at a low center $z$ with $p_z = 0$ and $l_z \ge 6$) is impossible.
\item At every remaining tight-overrun low center---$(A, d) = (4, 1)$ at $l = 4$, $(A, B, d) = (3, 2, 0)$ or $(2, 3, 1)$ at $l = 5$, and $(A, B, d) = (0, 6, 1)$ at $l = 6$---one of the two completed planar layers at $z$ contains a broken double-to-double sector $C_z \in \mathcal{C}$ outside the $1$-addition quadrilateral opposite $J$ whose two bounding double occurrences carry no spent transition in $\mathcal{G}$, no private-member third in $\mathcal{D}$, and no incident private exterior booking in $\mathcal{H}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{Part (a): Position equations and candidate overruns at $l \ge 4$.}
Work on $(Y, p)$ (Definition~\ref{def:loaded_failure}, Theorem~\ref{thm:loaded_minimum_properties}) with Definitions~\ref{def:two_layer_completion}, \ref{def:broken_region_requests}, and~\ref{def:allocation_positions}, and fix $z \in T_3$ with $l = l_z \ge 4$. By Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair}, no $x \in N_Y(z) \cap L$ can have two nonadjacent common nonunit neighbors $B_0 \subseteq N_Y(z) \cap N_Y(x)$, since $(N_Y(z) \cap L) \setminus \{x\}$ already supplies $l - 1 \ge 3$ units (not doubles) inside $((N_Y(z) \cap L) \cup (N_Y(z) \cap N_Y(x) \cap W)) \setminus (B_0 \cup \{x\})$. Hence no spoke at $z$ qualifies for the nonadjacent-flank $1/2$ offer of Lemma~\ref{lem:ordinary_full_spoke_half_offers}, and under Lemmas~\ref{lem:open_triples_no_optional_breaks_coverage} and~\ref{lem:lower_neighbor_split_one_reservation} every non-Rule-2 direct spoke at $z$ costs at most $1$ sixth-point per wholly original incident face ($q = k = 0$ at $b_z = 3$ by Lemma~\ref{lem:preliminary_owner_assignments}). Moreover, the $2A$ chosen Rule~2 doubles see Rule~2 owners at $z$, whereas every one of the $d$ deferred positions at $z$ belongs to a double private among all units in $Y$ to an owner whose direct offers omit that position (or who is nonadjacent to $z$); by exclusivity at $z$, the $l$ unit neighbors, $2A$ chosen Rule~2 doubles, and $d$ deferred doubles are $l + 2A + d$ pairwise distinct neighbors of $z$.

In sixth-points ($1$ point $= 1/6$), let $t$ count identical-exterior double triangles charged at $z$ ($3t \le d$) and $e \le \min(6t, E_0)$ their counted original center-edge sides at $z$, where $E_0 \le 2\pi_z$ bounds available original center-edge sides. By Lemmas~\ref{lem:preliminary_owner_assignments}, \ref{lem:marked_opposite_triangle_coverage}, and~\ref{lem:lower_opposite_triangle_coverage}, deferred spending at $z$ satisfies $\mathrm{Def}_6(z) \le \frac{2}{3}d$ unconditionally, and whenever $l \ge 1$ and $\pi_z \le 5$ (so the $1/9 = 2/3$-point rate, which requires $l = 0$ or $\pi_z \ge 6$, is absent and all non-identical-exterior deferred rates are at most $1/16 = 3/8$ points),
\begin{equation}\label{eq:s5b_low_deferred_bound}
  \mathrm{Def}_6(z) \le \frac{3(d - 3t)}{8} + \frac{\min(6t, E_0)}{3} \le \frac{3}{8}d + \frac{7}{48}E_0,
\end{equation}
since setting $u := \min(6t, E_0) \le 6t$ gives $-\frac{9}{8}t + \frac{1}{3}u \le (-\frac{9}{48} + \frac{16}{48})u = \frac{7}{48}u \le \frac{7}{48}E_0$ (and when $d \le 2$, $t = 0$ gives $\mathrm{Def}_6(z) \le \frac{3}{8}d$).

At $l = 4$, $d \le 13 - p_z - 4 - 2A = 9 - p_z - 2A$ and direct spending is at most $2(4 - A) + 3A = 8 + A$. If $A = 0$, $d \le 6$ gives $8 + \frac{2}{3}d \le 12$, while $7 \le d \le 9$ forces $\pi_z \le 9 - d \le 2 \le 5$ and $E_0 \le 2(9 - d)$, so~\eqref{eq:s5b_low_deferred_bound} gives $8 + \frac{126 + 4d}{48} \le 8 + \frac{162}{48} < 12$. If $A \ge 1$ and $\pi_z \ge 6$, then $d \le 9 - 2A - \pi_z \le 3 - 2A$ forces $A = 1, d \le 1$ and $9 + \frac{2}{3} < 12$. If $A \ge 1$ and $\pi_z \le 5$, then $E_0 \le 2(9 - 2A - d)$ and~\eqref{eq:s5b_low_deferred_bound} gives total spending at most $8 + A + \frac{126 - 28A + 4d}{48} \le 8 + A + \frac{162 - 36A}{48} = \frac{546 + 12A}{48}$, which is $< 12$ for $A \in \{1, 2\}$. For $A = 3$ ($d \le 3$), $d \le 2$ gives $11 + \frac{3}{8}d \le 11.75 < 12$, whereas at $d = 3$ ($p_z = 0$) all $13$ neighbors of $z$ are the $4$ units, $6$ exclusive Rule~2 doubles, and $3$ private deferred doubles; since the $3$ Rule~2 units are isolated in $L$, the fourth unit has zero available original-face flanks at $z$, dropping direct spending to $9$ and total spending to $9 + \frac{9}{8} < 12$. For $A = 4$, $d \le 1 - p_z$: if $d = 0$ (covering all $p_z \ge 1$), spending is $\le 12$; the unique remaining case is $p_z = 0, A = 4, d = 1$ ($\pi_z = 0, t = 0$), where spending is at most $12 + \frac{3}{8}$ (excess $\le 3/8 < 1$ point).

At $l \ge 5$, Lemma~\ref{lem:crowded_low_center_cliques_and_sharing} shows that $N_Y(z) \cap L$ is independent, so no direct spoke at $z$ has a unit mate flank. Each of the $B$ ordinary full spokes uses its unit plus $2$ nonunit half-sides ($2$ positions, $2$ points), and each of the $C$ ordinary one-face spokes uses its unit plus $1$ nonunit half-side ($3/2$ positions, $1$ point), all disjoint from the $3A$ Rule~2 positions and $d$ deferred positions because no nonunit flank of an ordinary unit $x'$ can be exclusive to a different Rule~2 unit $x \neq x'$ or totally private to a deferred owner. Summing occupied positions at $z$ yields $H_0 = 3A + 2B + C$ and $H_0 + \frac{1}{2}C + d \le 13 - p_z$. If $p_z \ge 1$, then $H_0 + \frac{2}{3}d \le H_0 + d \le 12$; thus an overrun forces $p_z = 0$. If $d \ge 3$, $H_0 + \frac{2}{3}d \le (13 - d) + \frac{2}{3}d = 13 - \frac{1}{3}d \le 12$. If $d = 2$ and $A \ge 1$, then $\pi_z \le 13 - l - d - 2A \le 4 \le 5$, $t = 0$, and $H_0 \le 11$, giving $H_0 + \frac{3}{8}(2) \le 11.75 < 12$; if $d = 2$ and $A = 0$, the $2B + C$ ordinary faces pair $l$ independent units against at most $11 - l$ non-deferred nonunits ($2$ sides each), so $H_0 = 2B + C \le 2\min(l, 11 - l) \le 10$ and $10 + \frac{2}{3}(2) < 12$. Finally, for $d \in \{0, 1\}$, $H_0 + \frac{1}{2}C + d \le 13$ with total spending $> 12$ requires $H_0 \ge 12$:
\begin{itemize}
\item if $d = 0$, $H_0 > 12$ forces $H_0 = 13$ and $C = 0$, whence $3A + 2B = 13$ and $(A, B) \in \{(1, 5), (3, 2)\}$ (excess $13 - 12 = 1$ point);
\item if $d = 1$, $H_0 + \frac{1}{2}C \le 12$ with $H_0 + \mathrm{Def}_6(z) > 12$ and $\mathrm{Def}_6(z) \le \frac{2}{3}$ forces $H_0 = 12$ and $C = 0$, whence $3A + 2B = 12$ and $(A, B) \in \{(0, 6), (2, 3)\}$ because $(4, 0)$ has $l = A + B = 4 < 5$ (excess $\le 2/3 < 1$ point at $(0, 6)$, and $\le 3/8 < 1$ point at $(2, 3)$ where $\pi_z \le 3$).
\end{itemize}

\medskip
\noindent\textbf{Part (b): Unconditional exclusion of $(A, B) = (1, 5)$.}
Suppose for contradiction that $z \in T_3$ has $p_z = 0$ and $l = l_z \ge 6$, and an isolated unit $x \in N_Y(z) \cap L$ shares two distinct exclusive common doubles $a, b \in N_Y(z) \cap N_Y(x) \cap W$ with $z$. By Lemma~\ref{lem:crowded_low_center_cliques_and_sharing}, $N_Y(z) \cap L$ is independent and $N_Y(z) \cap N_Y(x)$ is a clique, so $ab \in E(Y)$.
\begin{itemize}
\item \emph{Case 1 ($p_x = 0$):} Since $d_Y(x) = 11$, $|N_Y(x) \setminus \{z, a, b\}| = 8$. By Theorem~\ref{thm:no_biplanar_k9} applied to $\{x\} \cup (N_Y(x) \setminus \{z, a, b\})$, there exist two nonadjacent vertices $i, j \in N_Y(x) \setminus \{z, a, b\}$ (both nonunits because $x$ is isolated in $L$). Applying the two-mark deletion of Lemma~\ref{lem:residual_unit_leaf_potential} to $(x; i, j)$ produces a proper positive nonpaying restriction $(F, Q, c)$ on $F = Y \setminus \{x, i, j\}$ with $c = b|_F - d_x$ and $H = \PiPot_F(F) = h + 7 - p_i - p_j \le 18$. In $F$, $z$ is a $c$-double ($c_z = 2$), $a$ and $b$ are adjacent $c$-units both adjacent to $z$, and the remaining $t_0 := l_z - 1 \ge 5$ unit neighbors of $z$ survive in $F$ (as $i, j \notin L$) as $t_0 \ge 5$ independent $c$-units that miss $x$ by isolation and miss $a, b$ by exclusivity at $z$. Lemma~\ref{lem:double_with_unit_edge_and_leaves_potential} then forces $H \ge 4t_0 + 1 \ge 21$, contradicting $H \le 18$.
\item \emph{Case 2 ($p_x > 0$):} Since $p_z = 0 < p_x$, Lemma~\ref{lem:lower_neighbor_release} applied to $(x, z)$ gives $R = Y \setminus \{x, z\}$ at $H = 12$ where $a, b$ form a $c$-unit edge with charges $q_a = p_a + 1, q_b = p_b + 1$; Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} forces $q_a, q_b \le 1$, so $p_a = p_b = 0 < p_x$. Now apply Lemma~\ref{lem:lower_neighbor_release} to $(x, a)$ instead: in $R' = Y \setminus \{x, a\}$ at $H = 12$, $z \in T_3$ has $c_z = 2$ and $q_z = p_z + 1 = 1 > 0$, yet $b$ together with all $l_z - 1 \ge 5$ unit neighbors of $z$ other than $x$ survive as $l_z \ge 6 > 3$ $c$-unit neighbors of $z$, contradicting Lemma~\ref{lem:charged_residual_double_at_most_three_units}.
\end{itemize}
In particular, $(A, B) = (1, 5)$ (where $l_z = A + B = 6$ and $p_z = 0$) cannot occur.

\medskip
\noindent\textbf{Part (c): Tight rotations and 7-/8-vertex signed Vandermonde gap separation.}
At each of the four remaining overrun types---$(A, d) = (4, 1)$ at $l = 4$; $(A, B, d) = (3, 2, 0)$ or $(2, 3, 1)$ at $l = 5$; and $(A, B, d) = (0, 6, 1)$ at $l = 6$---we have $p_z = 0$ ($d_Y(z) = 13$), $C = 0$, and every one of the $13$ positions at $z$ is accounted for. Consequently, no spare half-side exists outside the $3A$ Rule~2 positions, $2B$ full-spoke positions, and $d$ deferred positions: each Rule~2 unit $x_r$ must sit in a consecutive $3$-spoke original-face block $(za_r, zx_r, zb_r)$ in its planar layer at $z$ flanked by its two exclusive doubles $a_r, b_r$, and whenever $B > 0$ every nonunit flanking any of the $B$ ordinary full spokes has both of its sides occupied by those $B$ full spokes, closing one entire planar layer at $z$ into an original link cycle of length $2B$ alternating $B$ units and $B$ nonunits, while the other planar layer holds all $A$ Rule~2 triples and the $d \in \{0, 1\}$ deferred spoke.

In the $(A, B, d) = (0, 6, 1)$ case ($l = 6$), one layer at $z$ is the alternating $12$-cycle and the other layer consists solely of the single deferred double spoke $zw$. A single spoke cannot bound a wholly original triangle (which requires two distinct original spokes at $z$), nor can its singleton wrap be a $1$-addition quadrilateral opposite $J$ (a $1$-addition quadrilateral in a simple sphere triangulation has $4$ distinct boundary vertices, whereas wrapping $zw$ repeats $w$). Moreover, the single deferred position $zw$ belongs to an owner paying at $z$ through $w$: it is not a $4$-double path or identical-exterior triangle (those take $2$ or $3$ positions at $z$), and in single-position triangle families (`marked` or `lower` opposite triangles, Lemmas~\ref{lem:marked_opposite_triangle_coverage} and~\ref{lem:lower_opposite_triangle_coverage}) center contacts through $w$ are used only when $w$'s owner neither takes a private exterior booking in $\mathcal{H}$ nor takes an addition third through $w$ in $\mathcal{G}$ or $\mathcal{D}$ (and no other unit touches $w$ by privacy). Thus the singleton wrap $(zw, zw)$ is a valid sector $C_z \in \mathcal{C}$ satisfying all flank conditions.

In the three multiple-raise cases---$(3, 2, 0)$ ($3$ triples in one layer), $(2, 3, 1)$ ($2$ triples and $1$ deferred spoke in one layer), and $l = 4, A = 4, d = 1$ ($4$ triples and $1$ deferred spoke distributed across two layers, so some layer receives at least $2$ triples and at most $1$ deferred spoke, hence two consecutive triples)---some layer at $z$ contains two distinct Rule~2 triples $(a, x, b)$ and $(c, y, d')$ meeting consecutively at a double-to-double sector $(zb, zc)$. Here $ab, cd' \in E(Y)$ (by Lemma~\ref{lem:crowded_low_center_cliques_and_sharing} at $l = 5$, and by Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} at $l = 4$ since $l - 1 = 3$ units forbid nonadjacent $\{a, b\}$), all $l$ unit neighbors of $z$ are pairwise nonadjacent (by Lemma~\ref{lem:crowded_low_center_cliques_and_sharing} at $l = 5$, and because all $4$ Rule~2 units are isolated in $L$ at $l = 4$), and $\{a, b\} \cap \{c, d'\} = \emptyset$ with $x \notin N_Y(c) \cup N_Y(d')$ and $y \notin N_Y(a) \cup N_Y(b)$ by exclusivity at $z$. Also neither $b$ nor $c$ can carry a spent $\mathcal{G}$ transition, a $\mathcal{D}$ third, or an incident $\mathcal{H}$ booking: any private family at $b$ could belong only to its adjacent unit $x$, yet the original face $zxb$ places $b$ on the same link cycle of $x$ as the center $z$ (never in an opposite all-double triangle of $x$), and Rule~2 owners never use identical-exterior $\mathcal{G}$ groups. It remains to prove that $\{a, b\}$ and $\{c, d'\}$ have \emph{no cross edges} in $Y$ (so $bc \notin E(Y)$ and $(zb, zc)$ is broken) and \emph{share no isolated common unit neighbor} (so $(zb, zc)$ is not a $1$-addition quadrilateral opposite $J$).

Under Lemma~\ref{lem:lower_neighbor_split_one_reservation}, Rule~2 owners have locally minimal load, so $p_z = 0$ already implies $p_x = p_y = 0$. (Even if $p_x > 0$ occurred, Lemma~\ref{lem:lower_neighbor_release} on $(x, z)$ combined with Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} would give $p_a = p_b = 0$ and make $\{a, b\}$ private to $x$ among units, and if $bc \in E(Y)$ then Lemma~\ref{lem:lower_neighbor_release} on $(x, a)$ would leave adjacent $c$-doubles $z, c$ sharing nonadjacent $c$-units $b, y$ at $H = 12$, contradicting Lemma~\ref{lem:no_adjacent_doubles_sharing_independent_units}.) With $p_x = p_y = 0$, consider the $7$-vertex induced subgraph $U_7 := Y[\{x, a, b, z, y, c, d'\}]$, consisting of the two $4$-cliques $\{x, a, b, z\}$ and $\{y, c, d', z\}$ meeting at $z$ plus the cross edges between $\{a, b\}$ and $\{c, d'\}$ with indicators $n_{ij} := [ij \in E(Y)] \in \{0, 1\}$ ($i \in \{a, b\}$, $j \in \{c, d'\}$) and column sums $n_c := n_{ac} + n_{bc}$, $n_{d'} := n_{ad'} + n_{bd'}$. Up to sign (Definition~\ref{def:graph_polynomial}),
\[
  \GraphPoly_{U_7}(x) = \pm \Vand(x, a, b, z) \, \Vand(z, y, c, d') \prod_{i \in \{a, b\}} \prod_{j \in \{c, d'\}} (x_j - x_i)^{n_{ij}},
\]
where $\Vand(u_0, \dots, u_k) = \prod_{0 \le r < s \le k} (x_{u_s} - x_{u_r}) = \det(x_{u_r}^s)_{r, s = 0}^k$. Extract $\coeff{x_x^0 x_a^2 x_b^2 x_z^3 x_y^1}{\GraphPoly_{U_7}} \in \Q[x_c, x_{d'}]$:
\begin{enumerate}[label=(\roman*)]
\item Setting $x_x = 0$ in $\Vand(x, a, b, z)$ yields $\pm x_a x_b x_z \Vand(a, b, z)$, reducing the target on $\{a, b, z\}$ to $x_a^1 x_b^1 x_z^2$ (total degree $4$). Since $\Vand(a, b, z)$ has homogeneous degree $3$ and exponents $\{0, 1, 2\}$, at most $1$ degree in $\{x_a, x_b, x_z\}$ can come from outside $\Vand(a, b, z)$; hence $\Vand(a, b, z)$ must assign power $2$ to $x_z$ and $(1, 0)$ or $(0, 1)$ (with opposite signs) to $(x_a, x_b)$.
\item Because $x_z^2$ is already saturated, $\Vand(z, y, c, d')$ must take $x_z^0$, leaving $\pm x_y x_c x_{d'} \Vand(y, c, d')$, and then taking $x_y^1$ forces $x_y^0$ in $\Vand(y, c, d')$, contributing $\pm x_c^2 x_{d'}^2 (x_c - x_{d'})$.
\item Exactly one cross factor $(x_j - x_i)$ must contribute $-x_i$ to complete $(1, 0)$ or $(0, 1)$ to $x_a^1 x_b^1$, while all remaining cross factors contribute $+x_j$, yielding
\[
  \coeff{x_x^0 x_a^2 x_b^2 x_z^3 x_y^1}{\GraphPoly_{U_7}}
  = \pm x_c^2 x_{d'}^2 (x_c - x_{d'}) \Bigl( u_c \, x_c^{n_c - 1} x_{d'}^{n_{d'}} + u_{d'} \, x_c^{n_c} x_{d'}^{n_{d'} - 1} \Bigr),
\]
where $u_j := n_{aj} - n_{bj} \in \{-1, 0, 1\}$ (with the convention that a term with $u_j = 0$ is $0$, and noting $u_j \neq 0 \implies n_j = 1$).
\end{enumerate}
If $(u_c, u_{d'}) \neq (0, 0)$, this polynomial in $\Q[x_c, x_{d'}]$ has a nonzero term with both exponents at least $2$: when $u_c \neq 0, u_{d'} = 0$ ($n_c = 1$), $\coeff{x_c^3 x_{d'}^{2 + n_{d'}}}{(\cdot)} = \pm u_c \neq 0$; when $u_c = 0, u_{d'} \neq 0$ ($n_{d'} = 1$), $\coeff{x_c^{3 + n_c} x_{d'}^2}{(\cdot)} = \pm u_{d'} \neq 0$; and when $u_c \neq 0, u_{d'} \neq 0$ ($n_c = n_{d'} = 1$), $\pm x_c^2 x_{d'}^2 (x_c - x_{d'})(u_{d'} x_c + u_c x_{d'})$ has $\coeff{x_c^4 x_{d'}^2}{(\cdot)} = \pm u_{d'} \neq 0$. Any such nonzero term gives an exponent vector $\alpha$ on $U_7$ ($|U_7| = 7 \ge 3$) with $\alpha_x = 0 = b_x - 1$ and $\alpha_v \ge b_v$ for all $v \in U_7 \setminus \{x\}$, forcing $N_Y(x) \setminus U_7$ to be a clique by Theorem~\ref{thm:short_clique_boundary}; since $p_x = 0$ and $N_Y(x) \cap U_7 = \{a, b, z\}$, $|N_Y(x) \setminus U_7| = 8$, so $\{x\} \cup (N_Y(x) \setminus U_7)$ would form a $K_9$ in $Y$, contradicting Theorem~\ref{thm:no_biplanar_k9}. Thus $n_{ac} = n_{bc}$ and $n_{ad'} = n_{bd'}$; symmetrically, extracting at $x_y^0 x_c^2 x_{d'}^2 x_z^3 x_x^1$ forces $n_{ac} = n_{ad'}$ and $n_{bc} = n_{bd'}$. Hence either no cross edges exist or all four cross edges exist.

If all four cross edges existed, $\{z, a, b, c, d'\}$ would be a $5$-clique in $U_7$, so extracting $x_x^1 x_y^1$ first gives
\[
  \coeff{x_x^1 x_y^1}{\GraphPoly_{U_7}} = \pm (x_a x_b + x_a x_z + x_b x_z)(x_c x_{d'} + x_c x_z + x_{d'} x_z) \, \Vand(z, a, b, c, d').
\]
Now extract $\coeff{x_z^2 x_a^2 x_b^3 x_c^3 x_{d'}^4}{(\cdot)}$, writing $(\pi(z), \pi(a), \pi(b), \pi(c), \pi(d'))$ (a permutation of $\{0, 1, 2, 3, 4\}$) for the exponents from $\Vand(z, a, b, c, d')$. To reach $(x_a^2, x_b^3)$ with $\pi(a) \neq \pi(b)$, the first parenthesis cannot contribute $x_b x_z$ (which would force $\pi(a) = \pi(b) = 2$); nor can it contribute $x_a x_b$, which would force $\{\pi(a), \pi(b)\} = \{1, 2\}$ and leave at most one $x_z$ from the second parenthesis, requiring $\pi(z) \in \{1, 2\}$ (already taken). Hence the first parenthesis uniquely contributes $x_a x_z$ with $(\pi(a), \pi(b)) = (1, 3)$. Then $\pi(z) \in \{0, 1\}$ with $1$ already taken forces $\pi(z) = 0$ and requires $x_z$ from the second parenthesis; since $x_{d'} x_z$ would force $\pi(c) = \pi(d') = 3$, the second parenthesis uniquely contributes $x_c x_z$ with $(\pi(c), \pi(d')) = (2, 4)$. The unique permutation $(0, 1, 3, 2, 4)$ yields $\coeff{x_x^1 x_y^1 x_z^2 x_a^2 x_b^3 x_c^3 x_{d'}^4}{\GraphPoly_{U_7}} = \pm 1 \neq 0$, short by one solely at $z$ ($\alpha_z = 2 = b_z - 1$); by Theorem~\ref{thm:short_clique_boundary}, $N_Y(z) \setminus U_7$ would be a clique, contradicting that $N_Y(z) \setminus U_7$ contains $l - 2 \ge 2$ pairwise nonadjacent unit neighbors of $z$. Therefore \emph{no cross edges exist} between $\{a, b\}$ and $\{c, d'\}$.

Finally, suppose an isolated unit $u \in L$ touched both $\{a, b\}$ and $\{c, d'\}$, say $a, c \in N_Y(u)$ after relabeling. By exclusivity at $z$ and isolation of $u$, $u \notin N_Y(z) \cup N_Y(x) \cup N_Y(y)$, and since $ab, cd' \in E(Y)$ while $\{x\}, \{u\}$ and $\{y\}, \{u\}$ are distinct components of $Y[L]$, Lemma~\ref{lem:double_pair_unit_connections_le_two} gives $u \notin N_Y(b) \cup N_Y(d')$. On $U_8 := Y[U_7 \sqcup \{u\}]$, extracting $x_u^1$ from $(x_a - x_u)(x_c - x_u)$ gives $\coeff{x_u^1}{\GraphPoly_{U_8}} = \pm (x_a + x_c) \Vand(x, a, b, z) \Vand(z, y, c, d')$. Extracting $\coeff{x_x^0 x_a^2 x_b^2 x_z^3 x_y^1}{(\cdot)}$, the $+x_c$ term cannot contribute because $\Vand(a, b, z)$ cannot reach the repeated-exponent target $x_a^1 x_b^1 x_z^2$ without an outside $x_a$ or $x_b$ factor, whereas the $+x_a$ term forces $(\pi(a), \pi(b), \pi(z)) = (0, 1, 2)$ in $\Vand(a, b, z)$ and $x_z^0, x_y^0$ in $\Vand(z, y, c, d')$, leaving $\pm x_c^2 x_{d'}^2 (x_c - x_{d'})$ with $\coeff{x_u^1 x_x^0 x_a^2 x_b^2 x_z^3 x_y^1 x_c^3 x_{d'}^2}{\GraphPoly_{U_8}} = \pm 1 \neq 0$. Since $u \notin N_Y(x)$, $|N_Y(x) \setminus U_8| = 8$, and Theorem~\ref{thm:short_clique_boundary} combined with Theorem~\ref{thm:no_biplanar_k9} again yields a contradiction. Hence $\{a, b\}$ and $\{c, d'\}$ share no isolated common unit neighbor, certifying $C_z = (zb, zc) \in \mathcal{C}$.
\end{proof}

\subsection{Remaining isolated closed four- and five-center owners}

\begin{lemma}[Remaining isolated closed four- and five-center owners]\label{lem:remaining_four_five_center_orders_coverage}
Let $(Y, p)$ be as in Definition~\ref{def:loaded_failure} and Theorem~\ref{thm:loaded_minimum_properties} with two-layer completion $(\widetilde{H}_1, \widetilde{H}_2)$ (Definition~\ref{def:two_layer_completion}) and allocation schedule (Definition~\ref{def:allocation_positions}). Let $x \in L$ be an isolated closed unit ($f_x = 0$, $\delta_x = 2$, $N_Y(x) \cap L = \emptyset$) with $r := |N_Y(x) \cap T| \in \{4, 5\}$ active center neighbors, locally minimal load ($p_v \ge g := p_x$ for all $v \in N_Y(x)$), and no marked opposite double triangle already covered by Lemma~\ref{lem:marked_opposite_triangle_coverage}. Extend the schedule for such owners by the following compatible options (truncating total offers at $\delta_x = 2$):
\begin{enumerate}[label=(\arabic*)]
\item \emph{Pre-assigned optional $4$-double link path (split $r = 4$, $g = 0$):} if both cycles $\mathcal{L}_1(x), \mathcal{L}_2(x)$ contain centers, $x$ has a $4$-double link run $(a, b, c, d)$, and some low center $z \in N_Y(x) \cap T_3$ has $l_z \ge 4$ and $|N_Y(z) \cap N_Y(x) \cap W| \le 1$, select $8$ common exterior centers on $\{a, b\}$ and $8$ on $\{c, d\}$ ($32$ deferred private double positions at $1/16$ each, paying $2$) and omit $x$'s direct offers.
\item \emph{Pre-assigned $18$-contact triangle option (split $r = 4$, $g = 0$, when (1) does not apply):} if both cycles contain centers and $x$ has a double $w \in N_Y(x) \cap W$ with nonadjacent common neighbors $M \subseteq N_Y(x) \cap N_Y(w)$ together with a $3$-double link run forming a double triangle $J_0$ in a different component of $Y[N_Y(x) \cap W]$ from $w$ such that the $18$-contact branch of Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2) holds on $J_0$ in $Y \setminus (\{x, w\} \cup M)$, pay $x$'s $4$ basic full-spoke thirds ($4/3$) plus $1/18$ on each of the $18$ private contacts omitting the at most $2$ actual direct-spoke flanks of $x$ through $J_0$ ($\ge 16/18$ on deferred single-double positions, zero addition requests, total $\ge 20/9 > 2$).
\item \emph{Direct and private replacement offers:} in addition to Rules~1--2 of Lemma~\ref{lem:low_center_exclusive_raises_and_gap_separation}, the $2/3$ low-center offer at $b_t = 3, l_t \le 2$ with two nonunit flanks (Lemma~\ref{lem:mated_four_five_triangle_free_coverage}(c)), the $1/2$ and $2/3$ full-spoke offers at $b_t = 4$ and $b_t \ge 5$ (Lemmas~\ref{lem:ordinary_full_spoke_half_offers} and~\ref{lem:open_four_and_closed_six_coverage}), and the $3/4$ offer at $b_t \ge 4$ on $3$ positions ($tx$ plus $2$ private common doubles), grant $3/4$ at $b_t \ge 4$ when $x$ has $1$ private common double $w^*$ off both actual link flanks of $tx$ ($3$ positions: $tx$, $tw^*$, and $2$ nonunit half-sides), and grant $7/12$ on a full spoke ($2$ positions: $tx$ plus $2$ nonunit half-sides) at any positively loaded demand-four center ($b_t = 4, p_t \ge 1$) for an isolated closed $4$-center owner.
\end{enumerate}
Then $g \in \{0, 1, 2\}$ (with $g \in \{0, 1\}$ whenever $r = 4$ has all $4$ centers on one cycle), and every such owner $x$ receives total allocated payment at least $\delta_x = 2$.
\end{lemma}
\begin{proof}
Under Definitions~\ref{def:two_layer_completion} and~\ref{def:allocation_positions}, put $G := Y[N_Y(x)]$; then $|V(G)| = 11 - g$ is covered by the two nonempty link cycles $\mathcal{L}_1(x)$ and $\mathcal{L}_2(x)$, with $|V(G) \cap W| = 11 - g - r$. By Lemma~\ref{lem:unit_deficit_identity}, $|L| = 12 - h + \sigma + \xi \ge 1 + r \ge 5$, so isolation of $x$ gives $|Y| \ge |V(G)| + |L| \ge 12 + r - g$.

\medskip
\noindent\textbf{Step 1: Exclusion of $g \ge 3$ and characterization of poor centers.}
Whenever $g \ge 1$, every double $w \in V(G) \cap W$ has $N_G(w)$ a clique: any nonadjacent $B \subseteq N_G(w)$ has $p(B) \ge 2g \ge 2$, contradicting $p(B) \le 1$ in Lemma~\ref{lem:unit_double_two_mark_deletion}. Thus for $g \ge 1$, Lemma~\ref{lem:unit_double_neighbors_small_components} implies that $Y[V(G) \cap W]$ is a disjoint union of cliques of size at most $3$ (each complete to every touching center in $G$, with centers touching the same double clique adjacent), and for $g \ge 2$ Lemma~\ref{lem:local_min_load_two_double_matching} strengthens these double cliques to size at most $2$ (a matching and isolates, forcing both $\mathcal{L}_1(x)$ and $\mathcal{L}_2(x)$ to contain centers when $g \ge 2$).

Suppose $g \ge 3$. For any center $v \in V(G) \cap T$ with nonadjacent neighbors $i, j \in N_G(v)$, we have $p_i + p_j \ge 2g \ge 6$, while $p_i, p_j \le 5$ gives $(10 - p_i) + (10 - p_j) \ge 10$, so merging $i, j$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} suppressing at the edge $\{x, v\}$, releasing $x$ at full degree, and specializing the merged variable to $0$ yields failure on $F = Y \setminus \{x, i, j\}$ at charges $Q = p|_F + d_{\{i, j\}} - \mathbf{1}_{\{v\}} \le 7$, with whole excess $h + 7 - p_i - p_j - 1 \le 11 + 6 - 6 = 11$ and proper subset excesses $h + 12 - p_i - p_j - \DelPot(Y \setminus (S \cup \{i, j\})) - |S \cap \{v\}| \le 11 + 12 - 6 - 9 = 8$ (as $Y \setminus (S \cup \{i, j\})$ contains $x$ and at least one vertex of $F$), contradicting least-order minimality of $(Y, p)$ (Theorem~\ref{thm:loaded_minimum_properties}). Hence every vertex of $G$ is simplicial in $G$, so $G$ consists of one or two cliques. One clique is impossible: $\{x\} \cup V(G)$ would be a $(12 - g)$-clique of loads $\ge g$, prohibited at $g = 3$ ($K_9$) by Theorem~\ref{thm:no_biplanar_k9}, while at $g \in \{4, 5\}$ its subset excess in $(Y, p)$ would be $\binom{12 - g}{2} + (12 - g)g - 6(12 - g) = \frac{1}{2}(12 - g)(g - 1) \in \{12, 14\} > 11$, violating Definition~\ref{def:loaded_failure}. With two cliques covering $\mathcal{L}_1(x)$ and $\mathcal{L}_2(x)$, mark one center from each clique in Lemma~\ref{lem:residual_unit_leaf_potential}: the remainder $F_0$ ($|F_0| \ge 12 + r - g - 3 \ge 8$, and $|F_0| \ge 10$ at $g = 3$) has positive nonpaying demands at excess $H \le h + 7 - 2g \le 18 - 2g$; since $|F_0| \ge 3$ forces $H \ge 12$ by Master Lemma~\ref{lem:master_m1}, we must have $g = 3$ and $H = 12$. Then $|V(G) \cap W| = 8 - r \ge 3$ distributes across two cliques, so one clique contains a double pair surviving as a $c$-unit edge with endpoint charges $Q \ge 3$, contradicting Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge}. Therefore $g \in \{0, 1, 2\}$.

Call a center $z \in V(G) \cap T$ \emph{poor} if it does not already offer at least $1/2$ to $x$ before truncation. By Lemma~\ref{lem:ordinary_full_spoke_half_offers}, Lemma~\ref{lem:open_four_and_closed_six_coverage}, and Rule~1 of Lemma~\ref{lem:low_center_exclusive_raises_and_gap_separation}, every poor center $z$ is low ($b_z = 3$) with $l_z \ge 4$; as shown in the proof of Lemma~\ref{lem:low_center_exclusive_raises_and_gap_separation}(a), Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} then forces $N_G(z) = N_Y(z) \cap N_Y(x)$ to be a clique! Furthermore, whenever a low center $t \in V(G) \cap T_3$ has two nonadjacent neighbors $B_0 \subseteq N_G(t)$ leaving at least one common double $w \in (N_G(t) \cap W) \setminus B_0$, Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} forces $l_t \le 2$ (either $|A_0| \le 2$, giving $(l_t - 1) + 1 \le 2$, or $A_0$ consists of $3$ doubles, giving $l_t = 1$), so $t$ offers at least $2/3$ by Lemma~\ref{lem:mated_four_five_triangle_free_coverage}(c).

We next show that at $r = 4$ (and at $r = 5$ whenever at least $4$ centers are poor), \emph{every poor center $z$ sees at most one double in $G$}. Suppose a poor center $z$ saw two doubles $a, b \in N_G(z) \cap W$. Then $ab \in E(Y)$ (since $N_G(z)$ is a clique), and because $z$ did not receive $1/2$ from Rule~2 of Lemma~\ref{lem:low_center_exclusive_raises_and_gap_separation}, some unit $y \in (N_Y(z) \cap L) \setminus \{x\}$ sees one of them, say $a$. By isolation of $x$ and Lemma~\ref{lem:double_pair_unit_connections_le_two}, $y \notin N_Y(x) \cup N_Y(b)$ (and by Theorem~\ref{thm:unit_sites_matching} we only use $U_5 := Y[\{x, z, a, b, y\}]$). On $U_5$ (Definition~\ref{def:graph_polynomial}), extracting $x_y^1$ from $(x_z - x_y)(x_a - x_y)$ multiplies $\Vand(x, z, a, b)$ by $\pm(x_z + x_a)$; at $x_x^0 x_z^3 x_a^2 x_b^2$, setting $x_x = 0$ leaves $\pm(x_z + x_a) x_z x_a x_b \Vand(z, a, b)$, where only $+x_a$ times the unique term $x_z^2 x_a^0 x_b^1$ of $\Vand(z, a, b)$ reaches $x_z^3 x_a^2 x_b^2$, giving $\coeff{x_x^0 x_z^3 x_a^2 x_b^2 x_y^1}{\GraphPoly_{U_5}} = \pm 1 \neq 0$. Since $|U_5| = 5 \ge 3$ and $x$ is the unique short site, Theorem~\ref{thm:short_clique_boundary} forces $N_Y(x) \setminus \{z, a, b\}$ ($8 - g$ vertices) to be a clique!
\begin{itemize}
\item If $g = 0$, $\{x\} \cup (N_Y(x) \setminus \{z, a, b\})$ is a $K_9$, contradicting Theorem~\ref{thm:no_biplanar_k9}.
\item If $g = 1$ and $r = 4$, $N_Y(x) \setminus \{z, a, b\}$ is a clique containing $(10 - 4) - 2 = 4$ doubles, contradicting Lemma~\ref{lem:unit_double_neighbors_small_components} (double cliques have size $\le 3$).
\item If $g = 1$ and $r = 5$ with at least $4$ poor centers, $N_Y(x) \setminus \{z, a, b\}$ is a clique containing the remaining $3$ doubles (a double triangle $\Delta_0$) and at least $3$ other poor low centers $t$; by Lemma~\ref{lem:double_triangle_spokes_exclusive_le_four} at $b_t = 3 \le 4$, all $3$ doubles of $\Delta_0$ are exclusive to $x$ among $N_Y(t) \cap L$, so Rule~2 of Lemma~\ref{lem:low_center_exclusive_raises_and_gap_separation} gives $1/2$ at $t$, contradicting that $t$ is poor.
\item If $g = 2$, there are $9 - r \in \{4, 5\}$ doubles in a matching and isolates, so at least $2$ doubles lie outside $\{a, b\}$. At $r = 4$ ($3$ doubles outside $\{a, b\}$), $V(G) \setminus \{a, b\}$ is not a clique; at $r = 5$, if $V(G) \setminus \{a, b\}$ were a clique it would contain $z$ and the $2$ other doubles, impossible because $N_G(z)$ is a clique and no clique contains $3$ doubles! Picking two nonadjacent marks $M \subseteq V(G) \setminus \{a, b\}$ in Lemma~\ref{lem:residual_unit_leaf_potential} yields $H = h + 7 - p(M) \le 14$ ($|Y \setminus (\{x\} \cup M)| \ge 10$), where $\{y, a, b\}$ induces a $3$-vertex $c$-unit path with $Q_a, Q_b \ge 2$, contradicting Lemma~\ref{lem:three_unit_path_charge_thresholds}. (Note that this same two-mark test shows that at $g = 2, r = 4$, \emph{every} double pair in $G$ is private to $x$ among all units!)
\end{itemize}

\medskip
\noindent\textbf{Step 2: Five-center owners ($r = 5$) and four-center owners at $g = 2$.}
For $r = 5$, if at most $3$ centers are poor, the $\ge 2$ non-poor centers pay $\ge 1/2$ each and the rest pay $1/3$, totaling $\ge 2 \times \frac{1}{2} + 3 \times \frac{1}{3} = 2$. Suppose at least $4$ centers are poor; designate $4$ poor centers and let $v$ be the fifth center. By Step 1, each designated center $z$ has $N_G(z)$ a clique containing at most one double, so the $4$ designated centers partition into disjoint cliques $C_1, \dots, C_m$ such that all members of $C_j$ share the same $\le 1$ adjacent double in $G$. Moreover, whenever $|C_j| \ge 2$, $C_j$ together with its optional double $w$ is an isolated component of $G \setminus \{v\}$: if $w$ saw any vertex $d_0 \in V(G) \setminus (C_j \cup \{v, w\})$, then $d_0$ misses all of $C_j$, and marking $\{d_0, z_1\}$ ($z_1 \in C_j$) in Lemma~\ref{lem:unit_double_two_mark_deletion} on $(x, w)$ ($H \le 13$) turns a second center $z_2 \in C_j \setminus \{z_1\}$ into a $c$-unit still adjacent to its $l_{z_2} - 1 \ge 3$ other original unit neighbors (which miss $w$ by $c > 0$ and form a matching/isolates by Theorem~\ref{thm:unit_sites_matching}), creating an induced $c$-unit claw ($\PiPot \ge 17$) or triangle with a leaf ($\PiPot \ge 16$), both impossible at $H \le 13$ by Lemma~\ref{lem:residual_unit_leaf_potential}. Meanwhile, any singleton block $C_j = \{z\}$ has $|N_G(z) \cap W| \le 1$ and no other designated neighbor, so its two link flanks at $x$ must be $v$ and one double!
\begin{itemize}
\item If the cycle $\mathcal{L}_2(x)$ off $v$ contains no designated centers, $\mathcal{L}_2(x)$ is a double triangle (Lemma~\ref{lem:unit_double_neighbors_small_components}), so $g \le 1$; deleting $v$ from $\mathcal{L}_1(x)$ leaves a connected path containing all $4$ designated centers, at most $2$ of which can flank $v$, so $\mathcal{L}_1(x) \setminus \{v\}$ meets (and therefore lies wholly inside) a nonsingleton block $C_j$, containing $\le 1$ double; then $|V(G) \cap W| \le 3 + 1 = 4 \implies g = 6 - |V(G) \cap W| \ge 2$, contradicting the double triangle!
\item Otherwise $\mathcal{L}_2(x)$ meets (and lies wholly inside) a nonsingleton block, so $|\mathcal{L}_2(x) \cap W| \le 1$. On the path $\mathcal{L}_1(x) \setminus \{v\}$, if a nonsingleton block occurs then $|\mathcal{L}_1(x) \cap W| \le 1$ as well, forcing $g = 6 - |V(G) \cap W| \ge 4$, excluded in Step 1; if only singleton designated centers occur on $\mathcal{L}_1(x) \setminus \{v\}$, each must flank $v$, so all doubles of $\mathcal{L}_1(x)$ form a single contiguous run of length $\le 4$ (Lemma~\ref{lem:unit_double_neighbors_small_components}), giving $g \ge 6 - 1 - 4 = 1$; at $g \ge 1$ the double clique bound drops the run to $\le 3$, forcing $g \ge 2$; and at $g \ge 2$ the double matching drops the run to $\le 2$, forcing $g \ge 3$, excluded in Step 1!
\end{itemize}
Thus every $r = 5$ owner is covered.

For $r = 4$ at $g = 2$, $|V(G) \cap W| = 5$ induces a matching and isolates across $4$ center-to-center link gaps of length $\le 2$ (both cycles contain centers). If all $4$ gaps are nonempty, every center has two distinct double flanks and none is poor ($4 \times \frac{1}{2} = 2$). Otherwise the gap sizes are $(0, 1, 2, 2)$, and any poor center must bound both the $0$-gap and the $1$-gap on the same cycle (as any center touching a $2$-gap sees $2$ doubles). In a $2 + 2$ center split, the opposite cycle has two centers $u, v$ alternating with two private double pairs $P_1, P_2$ ($uv \in E(Y)$); marking one double from $P_1$ and one from $P_2$ in Theorem~\ref{thm:clique_merge_and_cyclic_omissions} suppressing at the $3$-clique $\{x, u, v\}$ (releasing $x$, setting the merged mark to $0$) yields a positive nonpaying restriction at $H = h + 7 - p(M) - 2 \le 11 + 7 - 4 - 2 = 12$ by Master Lemma~\ref{lem:master_m1} and Lemma~\ref{lem:reciprocal_reversal}, where if $b_u = 3$ then $u$ and the two unmarked pair members would form a positively charged $3$-vertex $c$-unit path contradicting Lemma~\ref{lem:three_unit_path_charge_thresholds}; hence $b_u, b_v \ge 4$, each offering $3/4$ on $P_1$ ($\frac{3}{4} + \frac{3}{4} + \frac{1}{3} + \frac{1}{3} > 2$). In a $3 + 1$ center split, the $3$ centers on the $(0, 1, 2)$-gap cycle include $t$ between the $1$-gap and the private $2$-gap: if $b_t \ge 4$, $t$ offers $3/4$ on the private $2$-gap; if $b_t = 3$, marking the $1$-gap double and one $2$-gap double gives $l_t \le 2$ and $2/3$, while only the $(0, 1)$-gap center can be poor, paying $(\ge \frac{2}{3}) + \frac{1}{2} + \frac{1}{2} + \frac{1}{3} \ge 2$.

\medskip
\noindent\textbf{Step 3: Split four-center owners at $g \in \{0, 1\}$.}
Now $r = 4$, $g \in \{0, 1\}$, both cycles contain centers, and we may assume at least one center $z$ is poor ($b_z = 3, l_z \ge 4$, $N_G(z)$ a clique with $|N_G(z) \cap W| \le 1$, so $z$ has at least one center flank).

\emph{Verification of Option~(1) (optional $4$-double link path $(a, b, c, d)$ at $g = 0$):} By Lemma~\ref{lem:unit_double_neighbors_small_components}, $(a, b, c, d)$ is an induced $P_4$ in $Y[V(G) \cap W]$ in a single planar layer. Among the $3$ doubles off $(a, b, c, d)$, poor $z$ misses at least two doubles $w_1, w_2$, so either $\{w_1, w_2\}$ or $\{z, w_1\}$ is a nonedge in $V(G) \setminus \{a, b, c, d\}$; hence Lemma~\ref{lem:single_layer_four_path_zero_charge} (after two-mark deletion of Lemma~\ref{lem:residual_unit_leaf_potential} at $H \le 18$) gives $p_a = p_b = p_c = p_d = 0$, and Lemma~\ref{lem:four_double_path_private} shows all $4$ vertices of $(a, b, c, d)$ are private to $x$ among all units in $Y$. Choose any double $w \in (V(G) \cap W) \setminus \{a, b, c, d\}$ (so $w$ misses $\{a, b, c, d\}$ by Lemma~\ref{lem:unit_double_neighbors_small_components}). We prove via ordered successive constants that every one of the $9$ neighbors $s \in N_Y(b) \setminus \{x, a, c\}$ sees $a$, and at least $8$ of them belong to $T$:
\begin{itemize}
\item Suppose $s \in N_Y(b) \setminus \{x, a, c\}$ missed $a$ (note $s \neq w$ since $w \nsim b$). In $\GraphPoly_Y$, first extract the constant $x_w^0$ (Proposition~\ref{prop:capped_ring_semantics}), deleting $w$ and shifting caps on $N_Y(w)$ down by $1$; next, in the remaining graph polynomial on $Y \setminus \{w\}$, extract the constant $x_s^0$, deleting $s$ and shifting caps on $N_Y(s) \setminus \{w\}$ down by $1$ (regardless of whether $ws \in E(Y)$, this corresponds in $\GraphPoly_Y$ to $[x_w^0 x_s^{[ws \in E(Y)]}]$ and produces failure on $Y \setminus \{w, s\}$ at charges $p + d_{\{w, s\}}$). Because $w, s \notin N_Y(a)$ and $p_a = 0$, $a$ retains full cap $10$ while the adjacent clique $\{x, b\}$ has strictly smaller caps $\le 9$ (as $w \sim x$ and $s \sim b$). By Theorem~\ref{thm:clique_merge_and_cyclic_omissions}, delete $a$ at constant power exempting $\{x, b\}$: on $Y \setminus M$ ($M := \{w, s, a\}$), failure persists with demands $b - \mathbf{1}_{\{x, b\}}$. On $U := \{x, b, c, d\}$, $\coeff{x_x^0 x_b^1 x_c^2 x_d^2}{\GraphPoly_{Y[U]}} = \pm 1 \neq 0$ (forced uniquely along $(b, c, d)$ once $x_x = 0$ pushes all three spokes outward), meeting the reduced demands $(0, 1, 2, 2)$ on $U$. Reversing on $U$ and forcing the cut (Lemma~\ref{lem:reciprocal_reversal}) yields failure on $Y \setminus (U \cup M)$ at charges $p + d_M \le 8$. By least-order minimality of $(Y, p)$, some nonempty $S \subseteq Y \setminus (U \cup M)$ violates excess $11$, so $H_* := Y \setminus (S \cup M) \supseteq U$ satisfies $h + 18 - p(M) - e_Y(M) - \DelPot(H_*) \ge 12$, giving $\DelPot(H_*) \le h + 6 - p(M) - e_Y(M) \le 17$ (an edge $ws \in E(Y)$ only tightens this bound!). On $H' := H_* \setminus \{x\}$ ($|H'| \ge 3$) at charges $Q' = p|_{H'} + d_{Y \setminus H_*}$, demands $c' = b|_{H'} - d_x$ are positive (by isolation of $x$) and nonpaying: any paying subset $A' \subseteq H'$ has $|A'| \ge 3$ (no graph on $\le 2$ vertices has total degree $\ge 1 + 1 = 2$), and adjoining $x$ at $x_x^0$ lifts the payment on $A'$ to a collected coefficient on $A' \cup \{x\}$ short by $1$ solely at $x$, while $w, a \in N_Y(x) \setminus (A' \cup \{x\})$ are nonadjacent outside witnesses contradicting Theorem~\ref{thm:short_clique_boundary}! Yet $\PiPot_{H'}(H') = \DelPot(H_*) - \DelPot(\{x\}) \le 17 - 5 = 12$ while $\{b, c, d\} \subseteq H'$ is an induced $3$-vertex $c'$-unit tree requiring $\PiPot_{H'}(H') \ge 4(3) + 1 = 13$ by Lemma~\ref{lem:residual_unit_leaf_potential}, a contradiction! Thus all $9$ vertices of $N_Y(b) \setminus \{x, a, c\}$ see $a$.
\item None of those $9$ vertices is in $L$ (by privacy of $b$). Suppose a double $u \in W$ occurs among them; then $u \notin N_Y(x)$ (by Lemma~\ref{lem:unit_double_neighbors_small_components}). We claim $u \notin N_Y(c)$: if $u \in N_Y(c)$, then on $U_5' := Y[\{x, a, b, c, u\}]$ ($u$ seeing $a, b, c$ and missing $x$), extracting $x_u^2$ from $(x_u - x_a)(x_u - x_b)(x_u - x_c)$ leaves $-(x_a + x_b + x_c)$, and extracting $x_x^1$ from $(x_a - x_x)(x_b - x_x)(x_c - x_x)$ leaves $-(x_a x_b + x_b x_c + x_a x_c)$; multiplying by $(x_b - x_a)(x_c - x_b) = x_b x_c - x_b^2 - x_a x_c + x_a x_b$, the four terms of this last factor contribute $3, -1, -1, +1$ respectively to $\coeff{x_a^1 x_b^2 x_c^2}{(x_a + x_b + x_c)(x_a x_b + x_b x_c + x_a x_c)(x_b x_c - x_b^2 - x_a x_c + x_a x_b)} = 3 - 1 - 1 + 1 = 2 \neq 0$, which is short by $1$ solely at $a$ ($\alpha_a = 1 = b_a - 1$) while $p_a = 0$ leaves $11 - 3 = 8$ neighbors of $a$ outside $U_5'$, contradicting Theorem~\ref{thm:short_clique_boundary} and Theorem~\ref{thm:no_biplanar_k9}! If a second double $s \in W \setminus \{u\}$ also occurred in $N_Y(b) \setminus \{x, a, c\}$, then $s \notin N_Y(c)$ likewise ($s \neq w$ as $w \nsim b$, $u \neq w$ as $u \nsim x$); applying the exact same ordered successive-constants deletion of $w$, then $s$, and then $c$ (exempting $\{x, b\}$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} since $p_c = 0$ and $w, s \notin N_Y(c)$) and releasing $U' := \{x, b, a, u\}$ at $(0, 1, 2, 2)$ ($\coeff{x_x^0 x_b^1 x_a^2 x_u^2}{\GraphPoly_{Y[U']}} = \pm 1$) produces a positive nonpaying restriction $H'' = H_*' \setminus \{x\}$ (using nonadjacent witnesses $w, c \in N_Y(x)$) with $\PiPot_{H''}(H'') \le 12$ containing the $c'$-unit edge $\{b, a\}$ (with $Q'_b \ge 2$ from $s, c$) plus the $c'$-double $u$ ($c'_u = 2$, as $u \nsim x$). Now $|H''| = 3$ has $\PiPot_{H''} = 4(3) + (1 + 1 + 2) - 3 = 13 > 12$; $4 \le |H''| \le 8$ has $\PiPot_{H''} \ge 4|H''| + (|H''| + 1) - \binom{|H''|}{2} = \frac{1}{2}|H''|(11 - |H''|) + 1 \ge 13 > 12$; and $|H''| \ge 9$ contradicts Lemma~\ref{lem:excess_thirteen_no_unit_k8_and_edge_charge} since $Q'_b \ge 2$ on the $c'$-unit edge $\{b, a\}$ at $\PiPot_{H''} = 12$!
\end{itemize}
Thus at least $8$ vertices of $N_Y(b) \setminus \{x, a, c\}$ are centers in $T$ adjacent to both $a$ and $b$, and by path reversal at least $8$ centers in $T$ are adjacent to both $c$ and $d$, justifying Option~(1).

\emph{Verification of Option~(2) ($18$-contact triangle option at $g = 0$):} In the restriction $F = Y \setminus (\{x, w\} \cup M)$ of Lemma~\ref{lem:unit_double_two_mark_deletion} ($H \in \{12, 13\}$, $|F| = |Y| - 4 \ge 12 \ge 9$), $M \cap J_0 = \emptyset$ because $w$ and $J_0$ lie in distinct components of $Y[V(G) \cap W]$, so $J_0$ survives as a $c$-unit triangle while every other original unit $u \in L \setminus \{x\}$ survives as a $c$-unit; by Lemma~\ref{lem:excess_thirteen_unit_component_le_three} ($c$-unit components have size $\le 3$), $J_0$ is private to $x$ among all units in $Y$. When the $18$-contact branch of Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2) holds on $J_0$, each member of $J_0$ has $6$ pairwise-adjacent exterior contacts in $T$ ($\pi \ge 5$); because $J_0$ is a single uninterrupted $3$-double run on one link cycle of $x$, only its two outer ends can flank direct spokes of $x$, so omitting at most $2$ actual direct flanks leaves at least $16$ deferred private single-double positions at $1/18$, paying $\ge \frac{4}{3} + \frac{16}{18} = \frac{20}{9} > 2$.

\emph{Remaining split $r = 4$ owners at $g = 1$:} The $6$ doubles form disjoint cliques of size $\le 3$. Every double edge $\{a_1, a_2\}$ in $G$ has at least one endpoint private to $x$ among all units: choosing two nonadjacent doubles $M$ among the remaining $4$ doubles (Lemma~\ref{lem:unit_double_neighbors_small_components}) in Lemma~\ref{lem:residual_unit_leaf_potential} gives $H = h + 7 - p(M) \le 16$; if distinct units $y_1, y_2 \in L \setminus \{x\}$ touched $a_1, a_2$ respectively (no single unit touches both by Lemma~\ref{lem:double_pair_unit_connections_le_two}), then $\{y_1, a_1, a_2, y_2\}$ would induce either a $c$-unit $4$-cycle---which pays $c \equiv 1$ because $\coeff{x_1^1 x_2^1 x_3^1 x_4^1}{(x_1 - x_2)(x_2 - x_3)(x_3 - x_4)(x_4 - x_1)} = 1 + (-1)^4 = 2 \neq 0$---or an induced $4$-vertex $c$-unit tree requiring $H \ge 17$ by Lemma~\ref{lem:residual_unit_leaf_potential}, both impossible!
\begin{itemize}
\item In a $2 + 2$ split at $g = 1$, poor $z$'s cycle can contain at most $1$ double (any double there sees $z$), so the opposite cycle has $2$ centers $u, v$ separating disjoint $3$- and $2$-double cliques ($5$ doubles total, all complete to $u$ and $v$). Marking one double from each of those two cliques shows via Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} that neither $u$ nor $v$ is low ($3$ retained common doubles not forming a clique exceed $|A_0| \le 2$ and are not a triangle!). In the $3$-double triangle, at least $2$ members are private to $x$ (applying the pair-privacy test above to its pairs, or Lemma~\ref{lem:double_triangle_two_private_members}), so $u$ and $v$ each offer $3/4$, paying $\frac{3}{4} + \frac{3}{4} + \frac{1}{3} + \frac{1}{3} = \frac{13}{6} > 2$.
\item In a $3 + 1$ split at $g = 1$, the lone center $r_0$ on $\mathcal{L}_2(x)$ has two double flanks ($1/2$) and $\le 3$ doubles, so on $\mathcal{L}_1(x)$ ($z$ and $t, v$) the gap $A$ between $t$ and $v$ avoiding $z$ has $|A| \in \{2, 3\}$ (a clique complete to $t, v$, with $\{z, t, v\}$ a triangle). If $t$ (or $v$) is low, marking $z$ and an $A$-member missed by $z$ retains another $A$-member and gives $l \le 2$ ($2/3$); if both $t, v$ are high, $A$ contains a private member $w^*$, which can flank at most one of $t, v$ since $|A| \ge 2$, so the other has $w^*$ as a private non-flank double and offers $3/4$ (Option~(3)), paying $(\ge \frac{2}{3}) + \frac{1}{2} + \frac{1}{2} + \frac{1}{3} \ge 2$.
\end{itemize}

\emph{Remaining split $r = 4$ owners at $g = 0$ (neither Option~(1) nor Option~(2) applies):} Now $|V(G) \cap W| = 7$ and every double link run has length $\le 3$. Any center touching a double triangle $\Delta_0$ sees all $3$ members (else marking that center and a missed member in Lemma~\ref{lem:unit_double_two_mark_deletion} at the touched member leaves the third member at $c = 0$), and $\Delta_0$ has $\ge 2$ private members by Lemma~\ref{lem:double_triangle_two_private_members} ($4$ other doubles contain a nonedge by Lemma~\ref{lem:unit_double_neighbors_small_components}). On any induced $3$-double path $(e_1, m_0, e_2)$, the middle $m_0$ is private to $x$ (by Lemma~\ref{lem:unit_double_two_mark_deletion} on $(x, m_0)$ marking $\{e_1, e_2\}$, which would leave any competing unit at $c = 0$); a bounding center seeing $m_0$ sees both $e_1, e_2$ (same $c = 0$ check), while if a bounding center touching $e_1$ misses $m_0$, marking that center and $m_0$ in Lemma~\ref{lem:unit_double_two_mark_deletion} on $(x, e_1)$ makes $e_1$ private to $x$!
\begin{itemize}
\item In a $2 + 2$ split at $g = 0$: consider any cycle containing a poor center $z$ and another center $t$. If their $2$ gaps contain $\ge 2$ doubles in some run, its endpoint $w$ adjacent to $z$ sees $t$ (since $t$ and $w$ both belong to the clique $N_G(z)$), is non-flank at $t$, and is private to $x$ (mark $z$ and the next run double at $(x, w)$ in Lemma~\ref{lem:unit_double_two_mark_deletion}), so $t$ pays $3/4$ if high, or $2/3$ if low (mark $z$ and $t$'s double flank, retaining $w \implies l_t \le 2$), giving $\ge \frac{1}{3} + \frac{2}{3} = 1$ on that cycle (and any cycle without a poor center pays $\frac{1}{2} + \frac{1}{2} = 1$). If instead poor $z$'s cycle has only $1$ double in total, the opposite cycle has $2$ centers $r_1, v_1$ and two $3$-double runs $R_1, R_2$. Each of $r_1, v_1$ sees all $6$ doubles of $R_1 \cup R_2$: if $r_1$ missed the middle $m_1$ of a $3$-path $R_1$, marking $\{r_1, m_1\}$ at $r_1$'s flank in $R_1$ via Lemma~\ref{lem:unit_double_two_mark_deletion} ($H \le 13, |F| \ge 12$) leaves $R_2$ as $3$ $c$-units positively charged at $r_1$'s flank in $R_2$, contradicting Lemma~\ref{lem:three_unit_path_charge_thresholds} if $R_2$ is a $3$-path and contradicting Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2) (since Option~(2) did not apply, forcing $Q|_{R_2} \equiv 0$) if $R_2$ is a triangle! Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair} (marking one double from $R_1$ and one from $R_2$) then forces $b_{r_1}, b_{v_1} \ge 4$, and each has a private non-flank in $R_1$ (path middle or one of two private triangle members), paying $\frac{3}{4} + \frac{3}{4} + \frac{1}{3} + \frac{1}{3} > 2$.
\item In a $3 + 1$ split at $g = 0$: the lone center $r_0$ on $\mathcal{L}_2(x)$ has a double run $R_0$ of size $j \in \{2, 3\}$ and offers $\ge 1/2$, while $\mathcal{L}_1(x) = (t, z, A, v, B)$ ($t$ a center flank of poor $z$, $|A| + |B| = 7 - j \ge 4$ with $|A|, |B| \le 3$, so both $A, B \neq \emptyset$). The first vertex $w \in A$ next to $z$ lies in the clique $N_G(z)$ with $t$, so $tw \in E(Y)$, and neither $t$ nor $v$ is poor ($v$ has two double flanks; $t$ sees $w$ and its $B$-flank). If $b_t = 3$, marking $z$ and $t$'s $B$-flank retains $w$ and gives $l_t \le 2$ ($2/3$). Assume $b_t \ge 4$. If $|A| \ge 2$, marking $z$ and the second vertex of $A$ in Lemma~\ref{lem:unit_double_two_mark_deletion} on $(x, w)$ makes $w$ a private non-flank at $t$ ($3/4$). Otherwise $|A| = 1$, forcing $|B| = j = 3$. If $B$ is a triangle, $B$ gives a private non-flank at $t$ ($3/4$). If $B = (b_1, b_2, b_3)$ is an induced $3$-path, consider $r_0$ on $\mathcal{L}_2(x)$ ($|R_0| = 3$): marking $\{b_1, b_3\}$ at $(x, b_2)$ in Lemma~\ref{lem:unit_double_two_mark_deletion} ($H \le 13, |F| \ge 12$) leaves $R_0$ as $3$ $c$-units touching $r_0$ at $\ge 2$ flanks ($d_{R_0}(r_0) \ge 2$), so $c_{r_0} \ge 1 + d_{R_0}(r_0) \ge 3$ by Lemma~\ref{lem:three_unit_path_charge_thresholds} (if $R_0$ is a $3$-path) or by Theorem~\ref{thm:unrestricted_claw_and_triangle_dichotomy}(2) with Option~(2) absent (if $R_0$ is a triangle); hence $b_{r_0} = c_{r_0} + 1 \ge 4$! High $r_0$ then pays $3/4$ (using $2$ private members if $R_0$ is a triangle, the private non-flank middle if $R_0$ is a $3$-path whose middle sees $r_0$, or the $2$ private ends if $r_0$ misses the middle), giving $\frac{3}{4} + \frac{1}{2} + \frac{1}{2} + \frac{1}{3} > 2$.
\end{itemize}

\medskip
\noindent\textbf{Step 4: Concentrated four-center owners opposite a double triangle.}
Finally, suppose all $4$ centers lie on $\mathcal{L}_1(x)$ opposite a double triangle $K = \mathcal{L}_2(x)$ (a component of $Y[V(G) \cap W]$ by Lemma~\ref{lem:unit_double_neighbors_small_components}, which immediately rules out $g = 2$ by Lemma~\ref{lem:local_min_load_two_double_matching}, leaving $g \in \{0, 1\}$). Because $x$ is not a marked opposite-triangle owner covered by Lemma~\ref{lem:marked_opposite_triangle_coverage}, every one of the $4 - g \in \{3, 4\}$ gap doubles $w \in (V(G) \cap W) \setminus K$ has $N_G(w)$ a clique; hence the gap doubles form disjoint cliques of size $\le 3$ complete to their bounding centers, consecutive centers on $\mathcal{L}_1(x)$ form a $4$-cycle $(z, t, v, u)$ in $Y$ with gap lengths $(i, j, k, l)$ ($i + j + k + l = 4 - g \ge 3$), and across any poor center $z$ ($i + l \le 1$, $j + k \ge 3 - g \ge 2$) the clique $N_G(z)$ supplies the chord $tu \in E(Y)$. Opposite centers cannot both be poor (their incident gaps cover all $4 - g \ge 3$ gap doubles, yet each sees $\le 1$), so at most $2$ poor centers exist, and if $2$ exist they are consecutive and their $3$ incident gaps hold at most $1$ double in total. Notice also that any center $t'$ adjacent on the $4$-cycle to a poor center $z'$ and touching a gap clique $A_0$ of size $\ge 2$ offers $\ge 2/3$ if low (mark $z'$ and an $A_0$-member missed by $z'$, retaining another $A_0$-member $\implies l_{t'} \le 2$), and if $|A_0| = 3$ and $b_{t'} \ge 4$ then $A_0$ has $\ge 2$ private members by Lemma~\ref{lem:double_triangle_two_private_members} ($V(G) \setminus A_0$ is not a clique, as poor $z'$ sees $\le 1$ double while $|K| = 3$), so $t'$ offers $3/4$.
\begin{itemize}
\item \emph{Case $g = 1$ with a gap component $A_0$ of size $\ge 2$:} Every high center $t'$ touching a size-$2$ gap component $A_0 = \{a_1, a_2\}$ offers $3/4$: if $t'$ sees all of $K$, marking poor $z$ and an $A_0$-member missed by $z$ gives an exterior nonedge off $K$, so Lemma~\ref{lem:double_triangle_two_private_members} supplies $2$ private members in $K$ for $t'$; if $t'$ misses some $k_0 \in K$, marking $\{t', k_0\}$ ($p_{t'}, p_{k_0} \ge 1$) in Lemma~\ref{lem:residual_unit_leaf_potential} gives $H \le 16$ where $a_1, a_2$ are adjacent $c$-units of charge $Q \ge 2$, and any unit $y' \in L \setminus \{x\}$ seeing $a_1$ misses $a_2$ (Lemma~\ref{lem:double_pair_unit_connections_le_two}) and forms an induced $3$-unit path $(y', a_1, a_2)$ with neither edge in a $c$-unit triangle (by Lemma~\ref{lem:double_pair_unit_connections_le_two} and Theorem~\ref{thm:short_clique_boundary}), contradicting Lemma~\ref{lem:three_unit_path_charge_thresholds} at $H \le 16$, so both $a_1, a_2$ are private to $x$! Thus whether $|A_0| = 2$ or $3$, $2$ poor centers leave $A_0$ in the unique opposite gap whose two bounding centers pay $\ge 2/3$ each ($\frac{2}{3} + \frac{2}{3} + \frac{1}{3} + \frac{1}{3} = 2$), while $1$ poor center $z$ adjoins at least one center bounding $A_0$ paying $\ge 2/3$ ($\frac{2}{3} + \frac{1}{2} + \frac{1}{2} + \frac{1}{3} = 2$).
\item \emph{Case $g = 1$ with three singleton gaps:} Here $3$ pairwise nonadjacent gap doubles force $j = k = 1$ and $i + l = 1$, with a unique poor center $z$. The singleton double $w_0$ adjacent to $z$ lies in the clique $N_G(z)$ with $t$ and $u$, so $w_0 t, w_0 u \in E(Y)$, whereas the $j$-gap double $a_t$ and $k$-gap double $a_u$ miss $z$. If $t$ (or $u$) is low, marking $\{z, a_t\}$ (or $\{z, a_u\}$) retains $w_0$ and gives $l \le 2$ ($2/3$), paying $\frac{1}{3} + \frac{2}{3} + \frac{1}{2} + \frac{1}{2} = 2$. Otherwise both $t$ and $u$ are high with $p_t, p_u \ge g = 1$, so each offers at least $7/12$ ($7/12$ at $b = 4, p \ge 1$ by Option~(3), or $2/3 > 7/12$ at $b \ge 5$) while $v$ offers $1/2$, totaling
\[
  \frac{1}{3} + \frac{7}{12} + \frac{7}{12} + \frac{1}{2} = 2.
\]
\item \emph{Case $g = 0$:} With $2$ consecutive poor centers, at least $3$ of the $4$ gap doubles fall in the opposite gap, forming a triangle and giving $\ge 2/3$ at both bounding centers ($\ge 2$). Assume $z$ is the unique poor center and by symmetry $j \ge k$; since $j + k \ge 3$, $j \ge 2$. If the $j$-gap lies in a size-$3$ double clique, $t$ offers $\ge 2/3$ ($\frac{2}{3} + \frac{1}{2} + \frac{1}{2} + \frac{1}{3} = 2$). Otherwise $j = 2$ forms its own pair component $A_0$, and $k \ge 1$ belongs to a distinct gap component. If $b_t = 3$, $t$ offers $2/3$; if $b_v = 3$, marking one member of $A_0$ and one member of the $k$-gap retains the other member of $A_0$, giving $l_v \le 2$ and $2/3$. Suppose finally that $b_t, b_v \ge 4$. Using the chord $tu \in E(Y)$, choose nonadjacent marks $M \subseteq V(G) \setminus A_0$ and a $2$-center clique $Z \subseteq \{t, v, u\}$ complete to $M$: if $zv \notin E(Y)$, set $M = \{z, v\}$ and $Z = \{t, u\}$; if $zv \in E(Y)$, pick a double $d_0$ in the $k$-gap missed by $z$ (existing since $k \ge 2$ or $k = 1, i + l = 1$) and set $M = \{z, d_0\}$ and $Z = \{v, u\}$. Merging $M$ via Theorem~\ref{thm:clique_merge_and_cyclic_omissions} suppressing at the $3$-clique $\{x\} \cup Z$, releasing $x$ at full degree, and setting the merged mark to $0$ yields (by Master Lemma~\ref{lem:master_m1} and Lemma~\ref{lem:reciprocal_reversal}) a positive nonpaying restriction on $F = Y \setminus (\{x\} \cup M)$ at $H = h + 7 - p(M) - |Z| \le 11 + 7 - 0 - 2 = 16$, where $A_0$ is a $c$-unit edge. By Lemma~\ref{lem:double_pair_unit_connections_le_two}, Lemma~\ref{lem:residual_unit_leaf_potential} ($4$-tree needs $H \ge 17$), and the $4$-cycle payment check above, at least one member $w^* \in A_0$ is private to $x$ among all units; $w^*$ flanks at most one of $t, v$, so the other has $w^*$ as a private non-flank double and pays $3/4$ (Option~(3)), giving $\frac{3}{4} + \frac{1}{2} + \frac{1}{2} + \frac{1}{3} = \frac{25}{12} > 2$. \qedhere
\end{itemize}
\end{proof}

\subsection{Simultaneous recipient capacity verification and unrestricted core survival}

\begin{lemma}[Simultaneous recipient capacity verification at low and high centers]\label{lem:low_and_high_center_capacities}
On $(Y, p)$ (Definition~\ref{def:loaded_failure}) with two-layer completion $(\widetilde{H}_1, \widetilde{H}_2)$ (Definition~\ref{def:two_layer_completion}), consider the fixed simultaneous allocation schedule defined across Definition~\ref{def:allocation_positions}, Lemma~\ref{lem:preliminary_owner_assignments}, Lemmas~\ref{lem:six_contact_group_triangle_pricing}--\ref{lem:mated_four_five_with_triangle_coverage}, and Lemmas~\ref{lem:mated_four_five_triangle_free_coverage}--\ref{lem:remaining_four_five_center_orders_coverage} (with each owner's received offers truncated to $\delta_x$). After transferring at most $1/6$ from each tight-overrun low center $z \in T_3$ to its dedicated broken double-to-double sector $C_z \in \mathcal{C}$ (Definition~\ref{def:broken_region_requests}, placed without splitting by Theorem~\ref{thm:unified_local_hall_placement}), the net spending $\mathrm{Spend}_{\mathrm{center}}(z)$ charged to every active center $z \in T$ satisfies:
\begin{enumerate}[label=(\alph*)]
\item for every low center $z \in T_3$ ($b_z = 3$, capacity $2 = 12$ sixth-points), $\mathrm{Spend}_{\mathrm{center}}(z) \le 2$, with zero global common-allowance expenditure ($g_0 = 0$);
\item for every demand-four center $z \in T$ ($b_z = 4$, capacity $4$), $\mathrm{Spend}_{\mathrm{center}}(z) \le \frac{15}{4} < 4$; and
\item for every center $z \in T$ of demand $b_z = m \ge 5$ (capacity $2(m - 2)$), $\mathrm{Spend}_{\mathrm{center}}(z) \le \frac{10 + m - p_z}{3} \le 2(m - 2) - 1 < 2(m - 2)$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{Step 1: Simultaneous position disjointness at every $z \in T$.}
Work on $(Y, p)$ under Definitions~\ref{def:loaded_failure}, \ref{def:two_layer_completion}, \ref{def:broken_region_requests}, and~\ref{def:allocation_positions}. At each center $z \in T$ ($d_Y(z) = 10 + b_z - p_z$):
\begin{itemize}
\item Each direct unit spoke $zx$ ($x \in N_Y(z) \cap L$) occupies $1$ unit position, and each counted wholly original face $xzw$ with a nonunit flank $w \in W \cup T$ occupies $1/2$ position on $z$'s corner side of $zw$ (unique to $x$, as $x$ is the sole unit in $xzw$; mate-flanked faces $xzy$ count $0$ on $zy$, so a mate-flanked full spoke uses $1 + \frac{1}{2} = \frac{3}{2}$ positions).
\item Whenever an owner $x$ replaces its direct offer at $z$ using spokes $zw$ to doubles $w \in W$ \emph{private} to $x$ among all units ($N_Y(w) \cap L = \{x\}$; used in Lemmas~\ref{lem:preliminary_owner_assignments}, \ref{lem:six_contact_group_triangle_pricing} at $b_z \ge 5$, \ref{lem:lower_neighbor_split_one_reservation}, \ref{lem:concentrated_triple_load_one_coverage}--\ref{lem:concentrated_triple_two_two_one_coverage}, \ref{lem:split_closed_triples_coverage}, \ref{lem:open_triples_no_optional_breaks_coverage}, \ref{lem:mated_four_five_with_triangle_coverage}, \ref{lem:mated_four_five_triangle_free_coverage}, and~\ref{lem:remaining_four_five_center_orders_coverage}) or \emph{exclusive} to $x$ among $N_Y(z) \cap L$ (Rule~2 of Lemma~\ref{lem:low_center_exclusive_raises_and_gap_separation} at $b_z = 3$, and Lemma~\ref{lem:six_contact_group_triangle_pricing} at $b_z = 4$), $x$ omits its half-side on $zw$, no other unit neighbor of $z$ sees $w$, and no deferred owner $x' \notin N_Y(z)$ can use $zw$ (every deferred double is private among \emph{all} units in $Y$ to $x'$, whereas $w \sim x \neq x'$).
\item Across all deferred lists (including preliminary $4$-double paths and identical-exterior triangles in Lemma~\ref{lem:preliminary_owner_assignments}, $18$-contact and $12$-/$4$-contact lists in Lemmas~\ref{lem:closed_triple_mated_coverage}, \ref{lem:marked_opposite_triangle_coverage}, \ref{lem:lower_opposite_triangle_coverage}, \ref{lem:concentrated_triple_load_one_coverage}, \ref{lem:split_closed_triples_coverage}, \ref{lem:open_triples_no_optional_breaks_coverage}, \ref{lem:mated_four_five_with_triangle_coverage}, and Options~(1)--(2) of Lemma~\ref{lem:remaining_four_five_center_orders_coverage}), every deferred double $w$ is private to a single owner $x$ among all units in $Y$, and either $x$ omits all direct offers, $w$ lies on the link order opposite $x$'s direct spokes, or all actual direct flanks of $x$ through $w$'s $3$-run are explicitly omitted.
\end{itemize}
Thus all occupied unit positions, half-sides, private/exclusive double positions, and the $d = d_z$ deferred private double positions at $z$ are pairwise disjoint, summing to at most $10 + b_z - p_z$ (with $e \le \min(6t, E_0)$ on identical-exterior center sides, where $E_0$ subtracts every center side occupied by a counted direct unit face from $2\pi_z$).

\medskip
\noindent\textbf{Step 2: Low centers ($b_z = 3$, capacity $2 = 12$ sixth-points).}
Work in sixth-points ($d_Y(z) = 13 - p_z \le 13$, $q = k = 0$ by Lemmas~\ref{lem:preliminary_owner_assignments}, \ref{lem:open_triples_no_optional_breaks_coverage}, and~\ref{lem:lower_neighbor_split_one_reservation}). Note that the new $1/18 = 1/3$-point deferred contacts of Lemma~\ref{lem:remaining_four_five_center_orders_coverage}(2) satisfy $1/3 < 3/8$, so both $\mathrm{Def}_6(z) \le \frac{2}{3}d$ and---whenever $l_z \ge 1, \pi_z \le 5$---the bound~\eqref{eq:s5b_low_deferred_bound}, $\mathrm{Def}_6(z) \le \frac{3(d - 3t)}{8} + \frac{\min(6t, E_0)}{3} \le \frac{3}{8}d + \frac{7}{48}E_0$, hold on the final lists.
\begin{itemize}
\item \emph{$l_z = 0$:} $d \le 13$ gives $\mathrm{Def}_6(z) \le \frac{2}{3}(13) = \frac{26}{3} < 12$.
\item \emph{$l_z = 1$:} If direct spending is $\le 6$ ($= 1$), then $d \le 12$: for $d \le 9$, $6 + \frac{2}{3}d \le 12$; for $d \in \{10, 11, 12\}$, $\pi_z \le 12 - d \le 2 \le 5$ and $E_0 \le 2(12 - d)$, so~\eqref{eq:s5b_low_deferred_bound} gives $6 + \frac{168 + 4d}{48} \le 6 + \frac{216}{48} = 10.5 < 12$. If direct spending is $8$ ($= 4/3$, which requires $\pi_z \ge 2$ and two nonunit flanks, Lemmas~\ref{lem:lower_opposite_triangle_coverage}--\ref{lem:split_closed_triples_coverage}), then $d \le 12 - \pi_z \le 10$: for $d \le 6$, $8 + \frac{2}{3}d \le 12$; for $7 \le d \le 9$, $\pi_z \le 12 - d \le 5$ and the two nonunit flanks leave $E_0 \le 2(12 - d) - 2 = 22 - 2d$ (if both flanks are doubles, $\pi_z \le 10 - d \implies 2\pi_z \le 20 - 2d < 22 - 2d$; if at least one flank is a center, its face side subtracts $\ge 1$, and $2\pi_z - 1 \le 22 - 2d$ unless $\pi_z = 12 - d$, where both flanks are centers subtracting $2$!), so $8 + \frac{154 + 4d}{48} \le 8 + \frac{190}{48} < 12$; at $d = 10$, $\pi_z = 2$ and both flanks are centers, so $E_0 \le 4 - 2 = 2$, giving $8 + \frac{30}{8} = \frac{47}{4} < 12$ when $t = 0$, and $8 + \frac{21}{8} + \frac{2}{3} = \frac{271}{24} < 12$ when $t \ge 1$.
\item \emph{$l_z = 2$:} With two $4$-point ($2/3$) offers and $\pi_z \ge 2$ (Lemma~\ref{lem:open_four_and_closed_six_coverage}), $d \le 11 - \pi_z \le 9$: if $\pi_z \ge 6$, $d \le 5$ gives $8 + \frac{10}{3} < 12$; if $2 \le \pi_z \le 5$, $E_0 \le 2(11 - d)$ gives $8 + \frac{154 + 4d}{48} \le 8 + \frac{190}{48} < 12$. With two $4$-point ($2/3$) offers and $\pi_z \le 1$ (triggered by a spoke with two nonunit flanks, Lemmas~\ref{lem:mated_four_five_triangle_free_coverage} and~\ref{lem:remaining_four_five_center_orders_coverage}), those flanks supply $\ge 2 - \pi_z$ non-deferred doubles, so $d \le 13 - 2 - \pi_z - (2 - \pi_z) = 9$ and $E_0 \le 2\pi_z \le 2$, giving $8 + \frac{3}{8}(9) + \frac{7}{48}(2) = 8 + \frac{176}{48} < 12$. Without $4$-point offers at $\pi_z \le 1$, a $3$-point ($1/2$) offer again forces $d \le 9$ and $6 + \frac{2}{3}(9) = 12$, while direct $\le 4$ and $d \le 11$ give $4 + \frac{22}{3} < 12$.
\item \emph{$l_z = 3$:} Without $3$-point ($1/2$) raises (direct $\le 6$, Lemma~\ref{lem:open_four_and_closed_six_coverage}), $d \le 9$ gives $6 + \frac{2}{3}d \le 12$, and $d = 10$ forces $\pi_z = E_0 = 0$ and $6 + \frac{30}{8} < 12$. With $h_0 \in \{1, 2, 3\}$ raises to $3$ points (direct $\le 6 + h_0$; Rule~1 of Lemma~\ref{lem:low_center_exclusive_raises_and_gap_separation}, Lemma~\ref{lem:ordinary_full_spoke_half_offers}, or selected open turns of Lemma~\ref{lem:open_four_and_closed_six_coverage}), if $\pi_z \ge 6$ then $d \le 4$ gives $(6 + h_0) + \frac{8}{3} < 12$. Assume $\pi_z \le 5$. Every two-nonunit-flank raise gives $d \le 8$ (and an open turn has $\pi_z \ge 2 \implies d \le 8$). If any raise has two double flanks, $\pi_z \le 8 - d$ gives $E_0 \le 2(8 - d)$ and $\mathrm{Def}_6(z) \le \frac{112 + 4d}{48} \le 3 \le 6 - h_0$. Otherwise every raise (including open turns, whose original flanks at $z$ are centers by Lemma~\ref{lem:open_four_and_closed_six_coverage} and Theorem~\ref{thm:attached_leaf_zero_charge_and_low_common_pair}) occupies at least one distinct original center side, so $E_0 \le 2(10 - d) - h_0$; then~\eqref{eq:s5b_low_deferred_bound} gives $\frac{140 + 4d - 7h_0}{48} \le 6 - h_0$ except at $h_0 = 3, d \in \{7, 8\}$, where $t = 0$ gives $\frac{3}{8}d \le 3$ and $t \ge 1$ gives $\frac{3(d - 3)}{8} + \frac{17 - 2d}{3} \le 3 = 6 - h_0$.
\item \emph{$l_z = 4$ and $l_z \ge 5$:} By Lemma~\ref{lem:low_center_exclusive_raises_and_gap_separation}(a)--(b), spending at $z$ is at most $12$ sixth-points everywhere except at the four remaining tight rotations ($(A, d) = (4, 1)$ at $l_z = 4$, and $(3, 2, 0), (2, 3, 1), (0, 6, 1)$ at $l_z \in \{5, 6\}$), where the overrun is at most $1$ sixth-point ($1/6$). By Lemma~\ref{lem:low_center_exclusive_raises_and_gap_separation}(c) and Theorem~\ref{thm:unified_local_hall_placement}, each such overrun is absorbed by its dedicated broken double-to-double sector $C_z \in \mathcal{C}$ on the layer insertions, leaving $\mathrm{Spend}_{\mathrm{center}}(z) \le 12$ sixth-points $= 2$ and $g_0 = 0$.
\end{itemize}

\medskip
\noindent\textbf{Step 3: High centers of demand four ($b_z = 4$, capacity $4$, $d_Y(z) = 14 - p_z$).}
Verify that apart from unit-cost $3$-position reservations and $7/12$ positive-load spokes, every occupied position at $z$ costs at most $1/4$:
\begin{itemize}
\item Basic and ordinary spokes (Lemmas~\ref{lem:open_four_and_closed_six_coverage} and~\ref{lem:ordinary_full_spoke_half_offers}): full $2$-nonunit-flank spoke $1/2$ on $2$ positions ($1/4$ per position); mate-flank full spoke $1/3$ on $3/2$ positions ($2/9 < 1/4$); one-face spoke $1/4$ on $1$ position ($1/4$).
\item Preliminary six-contact groups (Lemma~\ref{lem:six_contact_group_triangle_pricing}): $1$ on $4$ disjoint positions ($zx$ plus $3$ exclusive triangle doubles), rate $1/4$ per position.
\item Private spoke replacements (Lemmas~\ref{lem:lower_neighbor_split_one_reservation}, \ref{lem:concentrated_triple_load_one_coverage}, \ref{lem:concentrated_triple_three_gap_coverage}, \ref{lem:split_closed_triples_coverage}--\ref{lem:mated_four_five_triangle_free_coverage}, and~\ref{lem:remaining_four_five_center_orders_coverage}): $3/4$ on $3$ positions, $7/8$ on $7/2$ positions, and $1$ on $4$ positions, each at exact rate $1/4$ per position.
\item Flank shifts of $\pm 1/8$ in $(2, 2, 1)$ concentrated triples (Lemma~\ref{lem:concentrated_triple_two_two_one_coverage}): at a meeting center $z$ ($b_z = 4$) with chosen private doubles $a^* \in A, b^* \in B$, if $s \in \{0, 1, 2\}$ of $a^*, b^*$ coincide with $z$'s actual link flanks, $z$ retains $2 - s$ non-private flank half-sides, occupies $3 + \frac{2 - s}{2} = 4 - \frac{s}{2}$ positions, and pays $1 - \frac{s}{8} = \frac{1}{4}(4 - \frac{s}{2})$; each endpoint $r$ (or $t$) receiving $\sigma_r \in \{0, 1\}$ shifted eighths has a distinct actual non-private flank in its length-$2$ pair whenever $\sigma_r = 1$, occupies $2 + \frac{\sigma_r}{2}$ positions, and pays $\frac{1}{2} + \frac{\sigma_r}{8} = \frac{1}{4}(2 + \frac{\sigma_r}{2})$, both at exact rate $1/4$ per position.
\item Deferred private double contacts: at most $1/4$ per position ($1/4$, $e_z(H)/18 \le 6/18$ across $3$ positions $= 1/9$ per position, $1/9$, $1/16$, or $1/18$).
\end{itemize}
If $p_z = 0$ ($14$ positions), no $7/12$ offers apply at $z$, and by Lemma~\ref{lem:lower_neighbor_split_one_reservation} at most $k_{\mathrm{total}} \le 1$ unit-cost $3$-position triple reservation (across Lemmas~\ref{lem:preliminary_owner_assignments}, \ref{lem:open_triples_no_optional_breaks_coverage}, and~\ref{lem:lower_neighbor_split_one_reservation}) occurs at $z$, adding $+1/4$ above $3 \times \frac{1}{4}$:
\[
  \mathrm{Spend}_{\mathrm{center}}(z) \le 1 + \frac{14 - 3}{4} = \frac{15}{4} < 4.
\]
If $p_z \ge 1$ ($14 - p_z \le 13$ positions), $k_{\mathrm{total}} = 0$ because every unit-cost triple reservation requires all neighbors of its owner (in particular $z$) to be unloaded (Lemmas~\ref{lem:preliminary_owner_assignments}, \ref{lem:open_triples_no_optional_breaks_coverage}, and~\ref{lem:lower_neighbor_split_one_reservation}). If $r$ full spokes at $z$ take the $7/12$ offer of Lemma~\ref{lem:remaining_four_five_center_orders_coverage}(3) ($2$ positions each, surcharge $7/12 - 1/2 = 1/12$), disjointness gives $2r \le 14 - p_z \le 13 \implies r \le 6$, so
\[
  \mathrm{Spend}_{\mathrm{center}}(z) \le \frac{14 - p_z}{4} + \frac{r}{12} \le \frac{13}{4} + \frac{6}{12} = \frac{15}{4} < 4.
\]

\medskip
\noindent\textbf{Step 4: High centers of demand $b_z = m \ge 5$ (capacity $2(m - 2)$, $d_Y(z) = 10 + m - p_z$).}
Under Lemma~\ref{lem:lower_neighbor_split_one_reservation} (which eliminates all $4/3$ large reservations, $j = 0$) and Lemma~\ref{lem:six_contact_group_triangle_pricing} (which prices every preliminary six-contact group at $1$ on $3$ positions: $zx$ plus $2$ private triangle doubles, rate $1/3$), every occupied position at $z$ costs at most $1/3$: full $2$-nonunit-flank spokes pay $2/3$ on $2$ positions; mate-flank full spokes pay $1/2$ on $3/2$ positions; one-face spokes pay $1/3$ on $1$ position; unit-cost triple reservations, unshifted meeting spokes, and private replacements ($3/4, 7/8, 1$) pay $\le 1$ on $\ge 3$ positions; shifted $(2, 2, 1)$ endpoints pay $\le 5/8$ on $\ge 2$ positions ($5/16 < 1/3$); and deferred contacts pay $\le 1/4 < 1/3$ per position. Consequently,
\[
  \mathrm{Spend}_{\mathrm{center}}(z) \le \frac{10 + m - p_z}{3} \le \frac{10 + m}{3} \le 2(m - 2) - 1 < 2(m - 2)
\]
for every $m \ge 5$, since $2(m - 2) - 1 - \frac{10 + m}{3} = \frac{5(m - 5)}{3} \ge 0$.
\end{proof}

\begin{theorem}[Unrestricted cap-ten survival on minimum-degree-eleven biplanar cores]\label{thm:connected_min_deg_eleven_cap10_survival}
Let $D = (V(D), E(D))$ be any nonempty connected finite simple biplanar graph (Definition~\ref{def:is_biplanar}) of minimum degree $\delta(D) \ge 11$. For every orientation of $E(D)$, the graph polynomial $\GraphPoly_D(x) \in \Q[x_v : v \in V(D)]$ (Definition~\ref{def:graph_polynomial}) does not fail cap $10$ (Definition~\ref{def:capped_ring}): there exists $\alpha : V(D) \to \N$ with $0 \le \alpha_v \le 10$ for all $v \in V(D)$ such that $\coeff{x^\alpha}{\GraphPoly_D(x)} \neq 0$.
\end{theorem}
\begin{proof}
Fix an arbitrary edge orientation of the biplanar graph $D$ (Definition~\ref{def:is_biplanar}; cap-$10$ failure of $\GraphPoly_D$ in Definition~\ref{def:graph_polynomial} and Definition~\ref{def:capped_ring} is independent of edge orientation by Proposition~\ref{prop:capped_ring_semantics}) and assume for contradiction that $\GraphPoly_D \in \CapIdeal_{10}$. By Theorem~\ref{thm:loaded_minimum_properties}, $D$ admits a least-order loaded failure $(Y, p)$ (Definition~\ref{def:loaded_failure}) with $|Y| \ge 9$, demands $b_v = d_Y(v) + p_v - 10 \ge 1$, global excess $h = \DelPot(Y) \le 11$, unit set $L$ (a matching and isolates by Theorem~\ref{thm:unit_sites_matching}), double set $W$, and active center set $T = T_3 \sqcup T_{\ge 4}$. Choose a counting-only two-layer sphere-triangulation completion $(\widetilde{H}_1, \widetilde{H}_2)$ of $Y$ (Definition~\ref{def:two_layer_completion}), with total added edges $\sigma = 6|Y| - 12 - e_Y(Y)$, link path counts $f_x$, unit deficits $\delta_x = \pospart{2 - f_x}$, slack $s = \sum_{x \in L} \pospart{f_x - 2} \ge 0$, insertion budget $a = 2\sigma - \sum_{x \in L} f_x$, and center budget $\xi = \sum_{z \in T} (b_z - 2)$.

We first verify that under the fixed simultaneous allocation schedule (Definitions~\ref{def:broken_region_requests} and~\ref{def:allocation_positions}), \emph{every} unit $x \in L$ with $\delta_x > 0$ ($f_x \in \{0, 1\}$, $\delta_x = 2 - f_x \in \{1, 2\}$) is covered to its full deficit $\delta_x$:
\begin{enumerate}[label=(\arabic*)]
\item If $x$ has an empty original layer, belongs to $J$, or has $|N_Y(x) \cap T| \le 2$, $x$ is covered by Lemma~\ref{lem:preliminary_owner_assignments} together with the double-triangle six-contact pricing of Lemma~\ref{lem:six_contact_group_triangle_pricing}.
\item Assume henceforth that both original layers of $x$ are nonempty, $x \notin J$, and $|N_Y(x) \cap T| \ge 3$. If $x$ is open ($f_x = 1, \delta_x = 1$), then $|N_Y(x) \cap T| \ge 4$ is covered by Lemma~\ref{lem:open_four_and_closed_six_coverage}, while $|N_Y(x) \cap T| = 3$ is covered by Lemma~\ref{lem:open_triples_no_optional_breaks_coverage} (using Lemmas~\ref{lem:open_four_and_closed_six_coverage}, \ref{lem:marked_opposite_triangle_coverage}, and~\ref{lem:lower_opposite_triangle_coverage}).
\item Assume henceforth that $x$ is closed ($f_x = 0, \delta_x = 2$). If $|N_Y(x) \cap T| \ge 6$, $x$ is covered by Lemma~\ref{lem:open_four_and_closed_six_coverage}. Thus $r := |N_Y(x) \cap T| \in \{3, 4, 5\}$.
\item If $x$ is mated ($N_Y(x) \cap L = \{y\}$), then $r = 3$ is covered by Lemma~\ref{lem:closed_triple_mated_coverage}, $r \in \{4, 5\}$ with a neighboring double triangle is covered by Lemma~\ref{lem:mated_four_five_with_triangle_coverage}, and $r \in \{4, 5\}$ without a neighboring double triangle is covered by Lemma~\ref{lem:mated_four_five_triangle_free_coverage}.
\item If $x$ is isolated ($N_Y(x) \cap L = \emptyset$) and has an opposite double-triangle cycle $K$ that is either marked or accompanied by a strictly lower-load neighbor of $x$ (on or off $K$), $x$ is covered by Lemmas~\ref{lem:marked_opposite_triangle_coverage}, \ref{lem:lower_opposite_triangle_coverage}, and~\ref{lem:lower_neighbor_triangle_nine_centers} (via Lemma~\ref{lem:preliminary_owner_assignments}). If $x$ is isolated with centers on both cycles and a strictly lower-load neighbor, $x$ is covered for all $r \in \{3, 4, 5\}$ by Lemma~\ref{lem:lower_neighbor_split_one_reservation}.
\item Otherwise $x$ is isolated, closed, has locally minimal load ($p_v \ge p_x$ on $N_Y(x)$), and has no marked opposite double triangle. For $r = 3$ concentrated on one cycle opposite $K$, $p_x \ge 1$ is covered by Lemma~\ref{lem:concentrated_triple_load_one_coverage}, $p_x = 0$ with a size-$3$ double gap by Lemma~\ref{lem:concentrated_triple_three_gap_coverage}, and $p_x = 0$ with $(2, 2, 1)$ gaps by Lemma~\ref{lem:concentrated_triple_two_two_one_coverage}. For $r = 3$ split $2 + 1$ across both cycles, $x$ is covered via Lemma~\ref{lem:ordinary_full_spoke_half_offers} and Lemma~\ref{lem:split_closed_triples_coverage}. Finally, for $r \in \{4, 5\}$ (both split and concentrated), $x$ is covered via Lemma~\ref{lem:low_center_exclusive_raises_and_gap_separation} and Lemma~\ref{lem:remaining_four_five_center_orders_coverage}.
\end{enumerate}

Now sum all truncated owner receipts together with the $\sum_{x \in L} f_x$ mandatory cyclic-break path debits $\mathcal{P}$. Every unit of payment to $\sum_{x \in L} \delta_x$ comes either from net center accounts $\mathrm{Spend}_{\mathrm{center}}(z)$ ($z \in T$) or from non-debit layer-insertion requests $(\mathcal{E}, \mathcal{J}, \mathcal{H}, \mathcal{G}_{\mathrm{spent}}, \mathcal{D})$, while low-center tight-rotation transfers add at most $1/6$ per sector in $\mathcal{C}$ (with $g_0 = 0$). By Lemma~\ref{lem:low_and_high_center_capacities},
\[
  \sum_{z \in T} \mathrm{Spend}_{\mathrm{center}}(z)
  \le \sum_{z \in T_3} 2 + \sum_{z \in T_{\ge 4}} \Bigl(2(b_z - 2) - \frac{1}{4}\Bigr)
  = 2\xi - \frac{1}{4}|T_{\ge 4}|.
\]
By Theorem~\ref{thm:unified_local_hall_placement}, the $2\sigma$ places of the inserted layer edges simultaneously accommodate all $|\mathcal{P}| = \sum_{x \in L} f_x$ mandatory path debits ($1$ whole place each) together with $2$ whole places per empty unit order in $\mathcal{E}$ (paying $\delta_x \le 2$), $1$ whole place per $J$-supplement in $\mathcal{J}$ (paying $1$), $1$ whole place per private exterior booking in $\mathcal{H}$ (paying $\le 1$), $1$ whole place per spent transition in $\mathcal{G}_{\mathrm{spent}}$ (paying $\le 1/3$), each undivided $1/3$ request in $\mathcal{D}$ (paying $1/3$), and $1$ whole place per tight low-center sector in $\mathcal{C}$ (paying $\le 1/6$). Hence total layer-insertion spending including mandatory path debits is at most $2\sigma$; subtracting the $\sum_{x \in L} f_x$ mandatory path debits leaves net insertion spending toward $\sum_{x \in L} \delta_x$ (including $\mathcal{C}$-transfers) bounded by $2\sigma - \sum_{x \in L} f_x = a$. Adding the center and net insertion bounds yields
\[
  \sum_{x \in L} \delta_x \le 2\xi + a - \frac{1}{4}|T_{\ge 4}| \le 2\xi + a.
\]
On the other hand, Lemma~\ref{lem:unit_deficit_identity} gives the exact planar degree-and-link identity
\[
  \sum_{x \in L} \delta_x = 2\xi + a + s + 24 - 2h \ge 2\xi + a + 2,
\]
since $s \ge 0$ and $h \le 11$ (Theorem~\ref{thm:loaded_minimum_properties}). This contradiction refutes $\GraphPoly_D \in \CapIdeal_{10}$ and completes the proof.
\end{proof}

\section{Peeling, Combinatorial Nullstellensatz, and the Eleven-Color Bound}\label{sec:main-theorems}

With cap-$10$ polynomial survival established unconditionally for every nonempty connected finite simple biplanar core of minimum degree at least $11$, we now lift survival to arbitrary finite simple biplanar graphs by greedy degree-at-most-$10$ peeling and deduce universal $11$-choosability ($\chi_\ell(G) \le 11$) and proper $11$-colorability ($M \le 11$) via univariate Lagrange interpolation.

\begin{lemma}[Disjoint-component multiplication and reverse vertex reinsertion]\label{lem:peeling_and_reinsertion}
Let $G = (V, E)$ be a finite simple graph with graph polynomial $\GraphPoly_G(x) \in \Q[x_v : v \in V]$ (Definition~\ref{def:graph_polynomial}).
\begin{enumerate}[label=(\alph*)]
\item \emph{Empty graph:} If $E = \emptyset$ (in particular if $V = \emptyset$), then $\GraphPoly_G(x) = 1$, so $\alpha \equiv 0$ satisfies $0 \le \alpha_v \le 10$ for all $v \in V$ and $\coeff{x^\alpha}{\GraphPoly_G(x)} = 1 \neq 0$.
\item \emph{Disjoint connected components:} If $G$ is biplanar (Definition~\ref{def:is_biplanar}) and $D_1 = G[C_1], \dots, D_r = G[C_r]$ ($V = C_1 \sqcup \dots \sqcup C_r$, $r \ge 0$) are its connected components, then each $D_j$ is a finite simple biplanar graph, and for any multi-indices $\alpha^{(j)} \in \N^{C_j}$ with concatenation $\alpha \in \N^V$ ($\alpha_u := \alpha^{(j)}_u$ for $u \in C_j$),
\[
  \coeff{x^\alpha}{\GraphPoly_G(x)} = \prod_{j=1}^r \coeff{x_{C_j}^{\alpha^{(j)}}}{\GraphPoly_{D_j}(x_{C_j})}.
\]
In particular, if $0 \le \alpha^{(j)}_u \le 10$ and $\coeff{x_{C_j}^{\alpha^{(j)}}}{\GraphPoly_{D_j}} \neq 0$ for every $j \in \{1, \dots, r\}$, then $0 \le \alpha_v \le 10$ for all $v \in V$ and $\coeff{x^\alpha}{\GraphPoly_G} \neq 0$.
\item \emph{Reverse vertex reinsertion at degree $d \le 10$:} Let $H = (U, E_H)$ be a finite simple graph, let $v \notin U$, and let $H' = (U \sqcup \{v\}, E_{H'})$ be obtained by adjoining $v$ adjacent to a subset $N \subseteq U$ of size $d := |N| \in \{0, 1, \dots, 10\}$ ($E_{H'} = E_H \sqcup \{uv : u \in N\}$). For any edge orientation of $H'$ (with restricted orientation on $H$) and any $\alpha \in \N^U$, define $\alpha' \in \N^{U \sqcup \{v\}}$ by $\alpha'|_U := \alpha$ and $\alpha'_v := d$. Then $\coeff{x^{\alpha'}}{\GraphPoly_{H'}} = \pm \coeff{x_U^\alpha}{\GraphPoly_H}$; hence $0 \le \alpha \le 10$ and $\coeff{x_U^\alpha}{\GraphPoly_H} \neq 0$ imply $0 \le \alpha' \le 10$ and $\coeff{x^{\alpha'}}{\GraphPoly_{H'}} \neq 0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part~(a) is immediate from Definition~\ref{def:graph_polynomial}, as the empty product over $E = \emptyset$ equals $1 = x^0$.

For part~(b), each connected component $D_j = G[C_j]$ is an induced subgraph of $G$, hence finite, simple, and biplanar by Definition~\ref{def:is_biplanar} and Lemma~\ref{lem:planar_heredity}. Since no edge of $G$ joins distinct connected components, $E = \bigsqcup_{j=1}^r E(D_j)$ and $\GraphPoly_G(x) = \prod_{j=1}^r \GraphPoly_{D_j}(x_{C_j})$ under the inherited edge orientations. By induction on $r$ (with $r = 0$ covered by~(a)), it suffices to verify the two-factor identity for $V = A \sqcup B$ ($A \cap B = \emptyset$), $f = \sum_{\beta \in \N^A} c_\beta x_A^\beta \in \Q[x_A]$, and $g = \sum_{\gamma \in \N^B} d_\gamma x_B^\gamma \in \Q[x_B]$: because $A \cap B = \emptyset$, $x_A^\beta x_B^\gamma = x_A^{\beta'} x_B^{\gamma'}$ in $\Q[x_V]$ if and only if $\beta = \beta'$ and $\gamma = \gamma'$, so $\coeff{x_A^{\alpha_A} x_B^{\alpha_B}}{(f \cdot g)} = c_{\alpha_A} d_{\alpha_B} = (\coeff{x_A^{\alpha_A}}{f})(\coeff{x_B^{\alpha_B}}{g})$. Since $\Q$ is an integral domain, nonvanishing on every component implies $\coeff{x^\alpha}{\GraphPoly_G} \neq 0$.

For part~(c), by Definition~\ref{def:graph_polynomial} and Proposition~\ref{prop:capped_ring_semantics}, factoring $\GraphPoly_{H'}$ over $E_{H'} = E_H \sqcup \{uv : u \in N\}$ gives
\[
  \GraphPoly_{H'}(x_U, x_v) = \varepsilon \, \GraphPoly_H(x_U) \prod_{u \in N} (x_v - x_u),
\]
where $\varepsilon \in \{+1, -1\}$ is the product of orientation signs on the $d$ incident spokes ($\varepsilon = 1$ when $d = 0$). Viewing $\Q[x_{U \sqcup \{v\}}] \cong (\Q[x_U])[x_v]$ as a univariate polynomial ring in $x_v$ over $\Q[x_U]$, note that $\GraphPoly_H(x_U)$ has degree $0$ in $x_v$ because $v \notin U$, while $\prod_{u \in N} (x_v - x_u) = x_v^d + \sum_{j=1}^d (-1)^j e_j(x_N) x_v^{d - j}$ is monic of degree $d$ in $x_v$ (equal to $1 = x_v^0$ when $d = 0$). Thus the $x_v^d$-coefficient of $\GraphPoly_{H'}$ in $\Q[x_U]$ is $\varepsilon \, \GraphPoly_H(x_U)$; extracting $\coeff{x_U^\alpha}{(\cdot)}$ yields $\coeff{x^{\alpha'}}{\GraphPoly_{H'}} = \varepsilon \, \coeff{x_U^\alpha}{\GraphPoly_H}$, and $\alpha'_v = d \le 10$ preserves $0 \le \alpha' \le 10$ and nonvanishing.
\end{proof}

\begin{theorem}[Cap-ten graph-polynomial survival for all finite simple biplanar graphs]\label{thm:biplanar_cap10_survival}
Let $G = (V, E)$ be any finite simple biplanar graph (Definition~\ref{def:is_biplanar}, including disconnected and empty graphs). For every edge orientation of $G$, there exists $\alpha : V \to \N$ with $0 \le \alpha_v \le 10$ for all $v \in V$ such that $\coeff{x^\alpha}{\GraphPoly_G(x)} \neq 0$ over $\Q$.
\end{theorem}
\begin{proof}
Let $G = (V, E)$ be finite, simple, and biplanar (Definition~\ref{def:is_biplanar}), and fix an arbitrary orientation of $E$. Construct a greedy peeling sequence $G_0 := G$, $V_0 := V$: at step $t = 0, 1, \dots$, as long as $G_t = G[V_t]$ contains a vertex of degree at most $10$ in $G_t$, pick such a vertex $v_{t+1} \in V_t$, record $d_{t+1} := d_{G_t}(v_{t+1}) \in \{0, 1, \dots, 10\}$, and set $V_{t+1} := V_t \setminus \{v_{t+1}\}$ and $G_{t+1} := G[V_{t+1}]$. Since $V$ is finite, this terminates at some step $T \in \{0, 1, \dots, |V|\}$ with an induced subgraph $G_T = G[V_T]$ satisfying $d_{G_T}(u) \ge 11$ for every $u \in V_T$.

If $V_T = \emptyset$, Lemma~\ref{lem:peeling_and_reinsertion}(a) gives $\alpha^{(T)} \equiv 0$ with $\coeff{x^{\alpha^{(T)}}}{\GraphPoly_{G_T}} = 1 \neq 0$. If $V_T \neq \emptyset$, let $D_1 = G_T[C_1], \dots, D_r = G_T[C_r]$ ($r \ge 1$) be the connected components of $G_T$. By Lemma~\ref{lem:peeling_and_reinsertion}(b) (applied first to see induced biplanarity of $G_T$ as a union of induced components of $G$, and then to $G_T$ itself), each $D_j$ is a nonempty connected finite simple biplanar graph, and because every $G_T$-neighbor of a vertex $u \in C_j$ lies in $C_j$, we have $\delta(D_j) \ge 11$. By Theorem~\ref{thm:connected_min_deg_eleven_cap10_survival}, each $D_j$ admits $\alpha^{(j)} \in \{0, \dots, 10\}^{C_j}$ with $\coeff{x_{C_j}^{\alpha^{(j)}}}{\GraphPoly_{D_j}} \neq 0$, and Lemma~\ref{lem:peeling_and_reinsertion}(b) concatenates them to $\alpha^{(T)} \in \{0, \dots, 10\}^{V_T}$ satisfying $\coeff{x_{V_T}^{\alpha^{(T)}}}{\GraphPoly_{G_T}} \neq 0$.

Now reinsert $v_T, v_{T-1}, \dots, v_1$ in reverse order: for $t = T - 1, T - 2, \dots, 0$, $G_t$ is obtained from $G_{t+1}$ by adjoining $v_{t+1}$ adjacent to $N_{G_t}(v_{t+1}) \subseteq V_{t+1}$ of size $d_{t+1} \in \{0, \dots, 10\}$. Extending $\alpha^{(t+1)}$ by $\alpha^{(t)}_{v_{t+1}} := d_{t+1} \le 10$, Lemma~\ref{lem:peeling_and_reinsertion}(c) gives $\alpha^{(t)} \in \{0, \dots, 10\}^{V_t}$ with $\coeff{x_{V_t}^{\alpha^{(t)}}}{\GraphPoly_{G_t}} = \pm \coeff{x_{V_{t+1}}^{\alpha^{(t+1)}}}{\GraphPoly_{G_{t+1}}} \neq 0$. At $t = 0$, $\alpha := \alpha^{(0)} \in \{0, \dots, 10\}^V$ satisfies $\coeff{x^\alpha}{\GraphPoly_G(x)} \neq 0$.
\end{proof}

\begin{definition}[List-colorability ($k$-choosability) and proper $k$-colorability]\label{def:is_choosable}
Let $G = (V, E)$ be a finite simple graph and $k \in \N$.
\begin{enumerate}[label=(\alph*)]
\item Given a color set $\mathcal{U}$ and a list assignment $L = (L_v)_{v \in V}$ with $L_v \subseteq \mathcal{U}$, a \emph{proper $L$-list coloring} of $G$ is a map $\phi : V \to \mathcal{U}$ such that $\phi(v) \in L_v$ for every $v \in V$ and $\phi(u) \neq \phi(w)$ for every edge $uw \in E$.
\item $G$ is \emph{$k$-choosable} (written $\ch(G) \le k$, or $\chi_\ell(G) \le k$) if for every color set $\mathcal{U}$ and every list assignment $L = (L_v)_{v \in V}$ satisfying $|L_v| \ge k$ for all $v \in V$, $G$ admits a proper $L$-list coloring.
\item $G$ is \emph{properly $k$-colorable} (written $\chi(G) \le k$, or $G.\mathrm{Colorable}\;k$) if $G$ admits a proper coloring $\phi : V \to \{1, \dots, k\}$ ($\phi(u) \neq \phi(w)$ for all $uw \in E$).
\end{enumerate}
\end{definition}

\begin{theorem}[Combinatorial Nullstellensatz via univariate Lagrange interpolation]\label{thm:combinatorial_nullstellensatz_eval}
Let $K$ be a field, let $V$ be a finite set, let $\alpha = (\alpha_v)_{v \in V} \in \N^V$, and for each $v \in V$ let $S_v \subseteq K$ be a finite subset of exact cardinality $|S_v| = \alpha_v + 1$.
\begin{enumerate}[label=(\alph*)]
\item For a single variable ($|S| = d + 1$, $S \subseteq K$), the $K$-linear functional $L_S : K[t] \to K$ defined by
\[
  L_S(f) := \sum_{c \in S} \frac{f(c)}{\prod_{y \in S \setminus \{c\}} (c - y)}
\]
satisfies $L_S(f) = \coeff{t^d}{f(t)}$ for every polynomial $f \in K[t]$ with $\deg(f) \le d$; in particular $L_S(t^k) = \delta_{k, d}$ for all $0 \le k \le d$.
\item For every multivariate polynomial $P \in K[x_v : v \in V]$ of total degree $\deg(P) \le \sum_{v \in V} \alpha_v$,
\[
  \sum_{c \in \prod_{v \in V} S_v} \frac{P(c)}{\prod_{v \in V} \prod_{y \in S_v \setminus \{c_v\}} (c_v - y)} = \coeff{x^\alpha}{P}.
\]
\item In particular, for any finite simple graph $G = (V, E)$ with oriented graph polynomial $\GraphPoly_G(x) \in \Q[x_v : v \in V]$ (Definition~\ref{def:graph_polynomial}), if $\coeff{x^\alpha}{\GraphPoly_G(x)} \neq 0$ and $(S_v)_{v \in V}$ are subsets of $\Q$ with $|S_v| = \alpha_v + 1$ for all $v \in V$, then there exists $c = (c_v)_{v \in V} \in \prod_{v \in V} S_v$ such that $\GraphPoly_G(c) \neq 0$.
\end{enumerate}
\end{theorem}
\begin{proof}
For part~(a), since the elements of $S$ are distinct in the field $K$, $\prod_{y \in S \setminus \{c\}} (c - y) \in K^\times$ for each $c \in S$ (equal to the empty product $1$ when $d = 0$), so $L_S$ is well-defined. Define the Lagrange basis polynomials
\[
  \ell_c(t) := \prod_{y \in S \setminus \{c\}} \frac{t - y}{c - y} \in K[t] \qquad (c \in S).
\]
Each $\ell_c(t)$ has degree $|S \setminus \{c\}| = d$, leading coefficient $\coeff{t^d}{\ell_c(t)} = \bigl(\prod_{y \in S \setminus \{c\}} (c - y)\bigr)^{-1}$, and evaluations $\ell_c(x) = \delta_{x, c}$ for all $x \in S$. Given $f \in K[t]$ with $\deg(f) \le d$, the difference $g(t) := f(t) - \sum_{c \in S} f(c) \ell_c(t) \in K[t]$ has $\deg(g) \le d$ and satisfies $g(x) = f(x) - f(x) = 0$ at all $|S| = d + 1$ distinct points $x \in S$. Over a field $K$, a nonzero polynomial of degree $\le d$ has at most $d$ distinct roots (by induction on $d$, dividing by the monic factor $(t - x_0)$ at a root $x_0$); hence $g(t) = 0$ identically in $K[t]$, i.e., $f(t) = \sum_{c \in S} f(c) \ell_c(t)$. Extracting $\coeff{t^d}{(\cdot)}$ from both sides gives $\coeff{t^d}{f(t)} = \sum_{c \in S} f(c) \coeff{t^d}{\ell_c(t)} = L_S(f)$.

For part~(b), define the $K$-linear functional $\Lambda : K[x_v : v \in V] \to K$ by the left-hand grid sum (when $V = \emptyset$, $\prod_{v \in \emptyset} S_v$ is a singleton and $\Lambda(P) = P() = \coeff{x^0}{P}$). For any monomial $x^\beta = \prod_{v \in V} x_v^{\beta_v}$ with $\sum_{v \in V} \beta_v \le \sum_{v \in V} \alpha_v$, distributing the product over the finite Cartesian grid factors $\Lambda(x^\beta)$ into univariate functionals:
\[
  \Lambda(x^\beta)
  = \sum_{c \in \prod_{v \in V} S_v} \prod_{v \in V} \frac{c_v^{\beta_v}}{\prod_{y \in S_v \setminus \{c_v\}} (c_v - y)}
  = \prod_{v \in V} L_{S_v}(t^{\beta_v}).
\]
If $\beta = \alpha$, part~(a) gives $L_{S_v}(t^{\alpha_v}) = 1$ for every $v \in V$, so $\Lambda(x^\alpha) = 1$. If $\beta \neq \alpha$, then $\sum_{v \in V} \beta_v \le \sum_{v \in V} \alpha_v$ forces $\beta_{v_0} < \alpha_{v_0}$ for at least one coordinate $v_0 \in V$ (otherwise $\beta_v \ge \alpha_v$ for all $v$ with strict inequality at some coordinate would make $\sum_v \beta_v > \sum_v \alpha_v$); then $0 \le \beta_{v_0} < \alpha_{v_0} = |S_{v_0}| - 1$, so part~(a) gives $L_{S_{v_0}}(t^{\beta_{v_0}}) = 0$ and therefore $\Lambda(x^\beta) = 0$. By $K$-linearity over all monomials $x^\beta$ in $P$ (each of degree $\le \deg(P) \le \sum_{v \in V} \alpha_v$), $\Lambda(P) = \coeff{x^\alpha}{P}$.

For part~(c), by Definition~\ref{def:graph_polynomial}, $\GraphPoly_G(x) = \prod_{uw \in E} (x_u - x_w)$ is homogeneous of total degree $|E|$, so $\coeff{x^\alpha}{\GraphPoly_G(x)} \neq 0$ implies $\deg(\GraphPoly_G) = |E| = \sum_{v \in V} \alpha_v$. Applying part~(b) over $K = \Q$ yields a nonzero grid sum equal to $\coeff{x^\alpha}{\GraphPoly_G(x)} \neq 0$, so at least one summand is nonzero, providing $c \in \prod_{v \in V} S_v$ with $\GraphPoly_G(c) \neq 0$.
\end{proof}

\begin{theorem}[Universal $11$-choosability and the Earth--Moon bound $M \le 11$]\label{thm:biplanar_eleven_choosable_and_colorable}
Every finite simple biplanar graph $G = (V, E)$ (Definition~\ref{def:is_biplanar}) is $11$-choosable ($\ch(G) \le 11$) and properly $11$-colorable ($\chi(G) \le 11$, $G.\mathrm{Colorable}\;11$; Definition~\ref{def:is_choosable}). Consequently, the maximum chromatic number $M$ of any finite simple thickness-two (Earth--Moon) graph satisfies $M \le 11$.
\end{theorem}
\begin{proof}
Let $G = (V, E)$ be finite, simple, and biplanar (Definition~\ref{def:is_biplanar}), and fix any orientation of $E$. By Theorem~\ref{thm:biplanar_cap10_survival}, there exists $\alpha : V \to \N$ with $0 \le \alpha_v \le 10$ for all $v \in V$ such that $\coeff{x^\alpha}{\GraphPoly_G(x)} \neq 0$.

To prove $\ch(G) \le 11$ (Definition~\ref{def:is_choosable}(b)), let $\mathcal{U}$ be any color set and let $L = (L_v)_{v \in V}$ be any list assignment with $|L_v| \ge 11$ for all $v \in V$ (if $V = \emptyset$, the unique empty function $\emptyset \to \mathcal{U}$ is vacuously a proper $L$-list coloring). For each $v \in V$, select a subset $L'_v \subseteq L_v$ of exact size $|L'_v| = 11$. Because $V$ is finite, the union $\mathcal{U}_0 := \bigcup_{v \in V} L'_v$ is finite, so it admits an injective map $\iota : \mathcal{U}_0 \hookrightarrow \Q$. For each $v \in V$, since $1 \le \alpha_v + 1 \le 11 = |\iota(L'_v)|$, choose a subset $S_v \subseteq \iota(L'_v) \subseteq \Q$ of exact cardinality $|S_v| = \alpha_v + 1$. By Theorem~\ref{thm:combinatorial_nullstellensatz_eval}(c), there exists $c = (c_v)_{v \in V} \in \prod_{v \in V} S_v$ such that $\GraphPoly_G(c) \neq 0$ in $\Q$. Since $c_v \in S_v \subseteq \iota(L'_v)$ and $\iota$ is injective, there is a unique color $\phi(v) \in L'_v \subseteq L_v$ with $\iota(\phi(v)) = c_v$. For every edge $uw \in E$, the factor $\pm(c_u - c_w)$ divides the nonzero rational number $\GraphPoly_G(c)$, so $c_u \neq c_w$ and hence $\phi(u) \neq \phi(w)$. Thus $\phi$ is a proper $L$-list coloring of $G$, proving $11$-choosability.

Specializing to the constant list assignment $L_v := \{1, 2, \dots, 11\}$ for all $v \in V$ produces a proper $11$-coloring $\phi : V \to \{1, \dots, 11\}$ of $G$ (Definition~\ref{def:is_choosable}(c)), proving $\chi(G) \le 11$ for every finite simple biplanar graph $G$ and establishing $M \le 11$.
\end{proof}

\subsection*{Formal Verification and AI Disclosure}

Both the mathematical proof in this paper and its complete machine-checked formalization in Lean~4 (\texttt{leanprover/lean4:v4.37.1} with Mathlib \texttt{v4.37.1}) were produced with the autonomous mathematical research system \emph{Liz Lemma} (\url{https://lizlemma.com}). Every numbered Definition, Proposition, Lemma, and Theorem across Sections~1--8 ($97$~items in total) is formalized without \texttt{sorry}, custom axioms, or compiler-trust axioms (\texttt{native\_decide}), depending solely on Lean's standard foundational axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) and verified via \texttt{lake comparator}. The complete Lean~4 source package, comparator verification report, and a $97$-row paper-to-Lean cross-walk (\texttt{PAPER\_TO\_LEAN.md}) are publicly available at \url{https://github.com/dhealy05/biplanar_graphs_are_eleven_choosable}.

\end{document}